\documentclass[10pt,oneside,openany]{book}
\usepackage[paperwidth=178mm,paperheight=252mm,left=20mm,right=20mm,top=22mm,bottom=22mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{etoolbox}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{mathpazo}
\usepackage[scaled=.92]{helvet}
\usepackage{courier}
\usepackage{booktabs,tabularx,xcolor,tikz,fancyhdr,enumitem,needspace,microtype,titlesec}
\usetikzlibrary{calc,positioning,arrows.meta}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{132F43}
\definecolor{accent}{HTML}{006E64}
\definecolor{muted}{HTML}{526678}
\definecolor{pale}{HTML}{C2DBDA}
\definecolor{warm}{HTML}{98441D}
\definecolor{paper}{HTML}{F3F6F2}
\definecolor{mint}{HTML}{64DDC4}
\hypersetup{pdftitle={Mathematical Foundations of SparseFlag},pdfauthor={Xizhi Liu},pdfsubject={Counting, certificates and Turán exponents. SparseFlag V1.0. Internal mathematical review. © 2027 Xizhi Liu. CC BY 4.0.},pdfkeywords={SparseFlag V1.0, extremal graph theory, Turán exponents, CC BY 4.0},colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,bookmarksopen=false,bookmarksdepth=1}
\newcommand{\blocktitle}{Foundations}
\fancypagestyle{plain}{\fancyhf{}
\fancyfoot[L]{\footnotesize\sffamily\color{muted}Mathematical Foundations of SparseFlag}
\fancyfoot[R]{\sffamily\bfseries\color{ink}\thepage}}
\titleformat{\chapter}[display]{\color{ink}\bfseries}{\sffamily\small\color{accent}\MakeUppercase{\blocktitle}\quad/\quad\thechapter}{6pt}{\fontsize{23}{27}\selectfont\raggedright}
\titleformat{name=\chapter,numberless}[display]{\color{ink}\bfseries}{}{0pt}{\fontsize{23}{27}\selectfont\raggedright}
\titleformat{\section}{\sffamily\bfseries\color{accent}\fontsize{13.2}{16}\selectfont}{\thesection}{.7em}{\raggedright}
\titleformat{\subsection}{\sffamily\bfseries\color{ink}\fontsize{11.4}{14}\selectfont}{}{0pt}{\raggedright}
\titlespacing*{\chapter}{0pt}{0pt}{12pt}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{4pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{3pt}
\setlist{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.7em}
\setlist[enumerate]{label=\textcolor{accent}{\sffamily\bfseries\arabic*.}}
\setlist[itemize]{label=\textcolor{accent}{\textbullet}}
\newcommand{\code}[1]{{\color{ink}\ttfamily\footnotesize #1}}
\newcommand{\term}[1]{\par\noindent{\bfseries\color{ink}#1}}
\newsavebox{\mathbox}
\newcommand{\displaymathline}[1]{\sbox{\mathbox}{$\displaystyle #1$}\[\ifdim\wd\mathbox>\linewidth\resizebox{.99\linewidth}{!}{\usebox{\mathbox}}\else\usebox{\mathbox}\fi\]}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\Ent}{\operatorname{Ent}}

\newcommand{\one}{\mathbf 1}

\newcommand{\EE}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Tr}{\mathcal T}
\newcommand{\Nbr}{\mathrm N}
\newcommand{\cc}{\mathsf c}
\newcommand{\where}[1]{\par\smallskip\noindent{\footnotesize\color{muted}\sffamily Example\quad #1\par}}
\newcommand{\partline}[1]{\clearpage\renewcommand{\blocktitle}{#1}\addtocontents{toc}{\protect\vspace{4pt}\protect\noindent\protect\textcolor{accent}{\protect\textsf{\protect\textbf{#1}}}\protect\par\protect\nopagebreak}}
\newtheoremstyle{sf}{7pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{accent}}{.}{.5em}{}
\theoremstyle{sf}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{exercise}[theorem]{Exercise}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\reviewguide}{%
\par\vspace{12pt}
\noindent{\large\sffamily\bfseries\color{ink}A guide to the proofs}\par\smallskip
\begingroup\normalsize\linespread{1.06}\selectfont
\noindent\textbf{Which inequalities can be combined?}\par
\noindent One draw can preserve several cycles. The same moment can also occur in two unrelated draws. The first question concerns a probability law, the second the graph on which that law is defined.\par
\smallskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr@{}}
Uniform completion and its weighted version & \pageref{sf42:complete}, \pageref{lem:weightedblock11}\\
A single host and two incompatible choices of cut & \pageref{prop:common11}, \pageref{prop:twocuts11}\\
Eliminating variables from different graphs & \pageref{prop:extend11}\\
Two examples sharing a fourth moment & \pageref{sec:audit-inverse16}\\
\end{tabular*}\par
\bigskip
\noindent\textbf{Which exponent does the marked star prove?}\par
\noindent For four roots the weighted proof gives $7/5$. The proposed change of centre gives $11/8$. Read the two proofs separately before comparing their consequences.\par
\smallskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr@{}}
Pairing paths and changing the centre & \pageref{lem:pair10}, \pageref{lem:centre10}\\
The weighted argument and its lower count & \pageref{prop:weighted10}, \pageref{sec:weightedmass11}\\
Why admissibility matters & \pageref{prop:sharp11}\\
Conditional consequences for the archive & \pageref{sec:impact11}\\
Original and recomputed certificates & \pageref{thm:cases16}, \pageref{thm:cases21}, \pageref{thm:cases14}\\
\end{tabular*}\par
\endgroup}
\begin{document}
\color{ink}\frontmatter
% Begin chapters/cover.tex
\thispagestyle{empty}\pdfbookmark[0]{Mathematical Foundations of SparseFlag}{start}
\begin{tikzpicture}[remember picture,overlay,x=1mm,y=1mm]
\begin{scope}[shift={(current page.south west)}]
\fill[ink] (-1,-1) rectangle (179,253);
\draw[mint!70!ink,line width=.5pt] (19,225)--(159,225);
\node[anchor=west,font=\sffamily\bfseries\small,text=mint,inner sep=0] at (19,232) {EXTREMAL GRAPH THEORY};
\node[anchor=east,font=\sffamily\small,text=white,inner sep=0] at (159,232) {SparseFlag V1.0};
\node[anchor=north west,align=left,font=\bfseries\fontsize{32}{37}\selectfont,text=white,inner sep=0] at (18,211) {Mathematical\\Foundations of\\\textcolor{mint}{SparseFlag}};
\node[anchor=west,font=\sffamily\fontsize{13.2}{16}\selectfont,text=white,inner sep=0] at (19,160) {Counting, certificates and Turán exponents};
\node[anchor=west,font=\sffamily\bfseries\fontsize{14}{17}\selectfont,text=mint,inner sep=0] at (19,147) {Xizhi Liu};
% The Chapter 9 cube.  Opposite rungs 06 and 17 form M_1.  The
% circled vertices are the overlap of two three-rung ladders, a shorter
% instance of the decomposition illustrated for the prism in Chapter 6.
\begin{scope}[shift={(89,97)},line cap=round,line join=round]
  % Top square 0-4-1-5.  The opposite square is 6-2-7-3.
  \coordinate (q0) at (-47,20);
  \coordinate (q4) at ( -9,46);
  \coordinate (q1) at ( 47,28);
  \coordinate (q5) at (  9, 2);
  \foreach \a/\b in {0/6,4/2,1/7,5/3}
    \coordinate (q\b) at ($(q\a)+(0,-48)$);

  % Three planes, with the back edges still visible through them.
  \fill[mint!13!ink] (q0)--(q4)--(q1)--(q5)--cycle;
  \fill[mint!6!ink]  (q0)--(q5)--(q3)--(q6)--cycle;
  \fill[black!13!ink] (q1)--(q5)--(q3)--(q7)--cycle;
  \draw[mint!67!ink,line width=1pt] (q6)--(q2)--(q7) (q2)--(q4);
  \draw[mint,line width=1.2pt] (q0)--(q4)--(q1);
  \draw[white,line width=1.2pt] (q6)--(q3)--(q7);
  \draw[mint,line width=1.65pt] (q0)--(q6) (q1)--(q7);
  % A narrow break where projected edges cross prevents false vertices.
  \draw[preaction={draw=ink,line width=4.8pt},white,line width=1.35pt]
        (q0)--(q5)--(q1) (q5)--(q3);

  % Rows and columns alternate along every edge.
  \foreach \i in {0,1,2,3} \fill[white] (q\i) circle (2.5);
  \foreach \i in {4,5,6,7} \filldraw[fill=ink,draw=mint,line width=1.45pt]
                           (q\i) circle (2.5);
  \foreach \i in {0,1,6,7} \draw[mint,line width=.65pt] (q\i) circle (4.3);
\end{scope}
\node[text=white,font=\sffamily\small,inner sep=0] at (89,38)
  {The cube $Q_3$\enspace\textcolor{mint}{\textperiodcentered}\enspace Two ladders with shared end rungs};
\draw[mint!70!ink,line width=.5pt] (19,29)--(159,29);
\node[anchor=west,font=\sffamily\small,text=white,inner sep=0] at (19,21) {\textcopyright\ 2027 Xizhi Liu\enspace\textcolor{mint}{\textperiodcentered}\enspace CC BY 4.0};
\node[anchor=east,font=\sffamily\small,text=mint,inner sep=0] at (159,21) {2 January 2027};
\end{scope}
\end{tikzpicture}\null\clearpage
% End chapters/cover.tex
\begingroup\setlength{\parskip}{1pt}\linespread{1.00}\selectfont% Begin chapters/preface.tex
\chapter*{Preface}\vspace{-3pt}\markboth{Preface}{}
SparseFlag gives the cube an upper exponent of $8/5$. Which configurations does it count? Which coincidences must it remove? This book follows the proof from labelled counts to the final inequality. A proof sketch shows the main steps. The matching JSON certificate records the data needed to check them.

\section*{Four ways into the book}
\term{The mathematics.} Start with the square in Chapter~\ref{ch:targets}. Chapters~\ref{mom:chapter} and~\ref{ch:logic} explain why we keep diagonal terms and which operations survive taking logarithms. Chapter~\ref{ch:fibres} shows how to change roots while preserving the records we need.

\term{The examples.} For the hexagonal prism, see Chapter~\ref{ch:joint}. For the cube on the cover, see Chapter~\ref{ch:collision}. Chapter~\ref{ch:local} shows how the same six-cycle leads to different estimates.

\term{Verification.} Start with \code{F34} in Chapter~\ref{ch:register}. Chapter~\ref{kp:tips} proves its missing inequality. Chapters~\ref{kp:fork} and~\ref{kp:projadapter} explain what changes when a root must remain fixed. Chapter~\ref{kp:audit} traces the arguments back to the original inputs.

\term{Random extensions.} Part IX follows an expansion from a single square to four distinct flags. Chapter~\ref{sf42:dual} derives a linear program. Chapter~\ref{sf42:threshold} determines its exact threshold.

\section*{Where does the saving come from?}
For the eight-vertex graph with rows \code{0011/1101/1101/1110}, a stationary walk gives $11/7$. A square extension gives $3/2$. Why can we save $1/14$? Read the proofs in Chapters~\ref{ch:local} and~\ref{exd:chapter}, then compare how they account for collisions in Chapter~\ref{ch:register}. Theorem~\ref{reg:cases} examines this and 53 other archived equality claims individually.

\section*{SparseFlag V1.0 and the proof index}
The Atlas shows one graph from each matrix class. A reference on a graph card leads to the corresponding argument here. Historical comparisons use the same certificates at different stages of review. The original search settings and the recorded bounds are preserved.

Chapters 50--58 cover LP-guided search, earlier proofs and external results. Chapter~59 relates the proof records to the graph classes in the Atlas.

The review is internal. The verifier checks finite witnesses and arithmetic. The general arguments still require independent review. Theorem~\ref{thm:centre10} remains a proposal.

\vfill
{\small\sffamily\raggedright \textbf{Acknowledgments.} This work was supported by the Excellent Young Scientists Fund (Overseas) of the National Natural Science Foundation of China and the 2026 Innovation Team Cultivation Fund (AI+ category) of the University of Science and Technology of China.\par}\smallskip
\noindent\textcolor{pale}{\rule{\linewidth}{.6pt}}\par\nobreak
{\small\sffamily\raggedright
\textbf{\textcopyright\ 2027 Xizhi Liu}\enspace\textcolor{accent}{\textperiodcentered}\enspace
Creative Commons Attribution 4.0 International (CC BY 4.0)\\
Credit Xizhi Liu, link the licence and note changes. The software uses the MIT License.\\
\url{https://creativecommons.org/licenses/by/4.0/}\par}
% End chapters/preface.tex
\par\endgroup
\begingroup
\setlength{\parskip}{0pt}
\makeatletter
\patchcmd{\l@chapter}{\vskip 1.0em}{\vskip .08em}{}{}
\makeatother
\linespread{.90}\small\tableofcontents
\endgroup
\mainmatter
\partline{I\enspace Counts and exponents}
% Begin chapters/targets.tex
\chapter{What does the answer mean?}\label{ch:targets}
For the square the answer is $3/2$. For the cube one calculation gives $8/5$. These fractions have different logical meanings. We will prove the first is exact and derive the second as an upper bound. The distinction persists even when the computer performs every arithmetic operation with exact rational numbers.

\section{A graph, a matrix and an assertion}
Graphs are finite, simple and undirected unless we specify a multigraph. The forbidden graph (or target) $F$ is bipartite with at least one edge. In its $p\times q$ biadjacency matrix, rows have labels $0,\ldots,p-1$ and columns $p,\ldots,p+q-1$. For $i,j$ starting at zero, the interface labels $i$ and $p+j$ as $R_{i+1}$ and $C_{j+1}$. A one at $(i,j)$ requires the edge $i(p+j)$. A zero imposes no restriction. Embeddings are injective and respect the designated shores whenever an orientation is specified.

Let $\ex(n,F)$ be the maximum number of edges of an $n$-vertex graph containing no copy of $F$. The host need not be bipartite. We study
\[
 \alpha(F)=\limsup_{n\to\infty}\frac{\log(1+\ex(n,F))}{\log n}.
\]
An upper certificate with value $u\ge0$ proves that, for every $\epsilon>0$, $\ex(n,F)=O_{F,\epsilon}(n^{u+\epsilon})$. This assertion is equivalent to $\alpha(F)\le u$ by the definition of limsup. A constant-factor estimate at $u$ is stronger. For a single edge $\ex(n,F)=0$ and $\alpha(F)=0$. A generic linear bound still holds but misses that value.

If $F\subseteq H$, every $F$-free graph is $H$-free, so $\alpha(F)\le\alpha(H)$. Thus adding edges to a target is safe for an upper bound. To obtain a lower bound one can use a subgraph of the target.

\section{A first proof on paper}
\begin{theorem}\label{target:square}
For the square $C_4$ one has $\ex(n,C_4)=\Theta(n^{3/2})$.
\end{theorem}
\begin{proof}
In a square-free graph, two distinct vertices have at most one common neighbour. Counting unordered paths of length two by their centres and using convexity gives
\[
 n\binom{2e/n}{2}\le \sum_v\binom{\deg v}{2}\le\binom n2 .
\]
Consequently $2e/n\le(1+\sqrt{4n-3})/2$. The linear term in the binomial on the left removes the choices with identical endpoints.

For the other direction take a field of order $q=2^a$ and the bipartite incidence graph between its $q^2$ affine points $(x,y)$ and the $q^2$ lines $y=mx+b$. Two distinct points share at most one of these lines, yet there are $q^3$ edges. For large $n$ choose the largest power of two with $2q^2\le n$ and add isolated vertices. Then $n<8q^2$.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x in {0,4,8}{
\fill[ink] (\x,1) circle (2pt) node[above] {$u$};
\fill[ink] (\x+2,1) circle (2pt) node[above] {$v$};}
\draw[accent,thick] (0,1)--(1,0)--(2,1);
\fill[accent] (1,0) circle(2pt) node[below] {$w$};
\foreach \a in {.5,1.5}{\draw[accent,thick] (4,1)--(4+\a,0)--(6,1);\fill[accent] (4+\a,0) circle (2pt);}
\draw[warm,very thick] (8,1)--(9,0)--(10,1);
\draw[warm] (9,0) circle (4pt);
\node[font=\sffamily\small] at (1,-.83){one choice};
\node[font=\sffamily\small] at (5,-.83){two distinct choices};
\node[font=\sffamily\small] at (9,-.83){a repeated choice};
\end{tikzpicture}
\end{center}
\noindent If $c$ counts the first choices over a fixed pair of roots, then $c^2=c(c-1)+c$. Only the middle picture forces a square. In Chapter~\ref{mom:chapter} we generalize this observation to families of flags.

\section{Initial estimates, components and relabelling}

\term{trivial.} A host has at most $\binom n2$ edges.

\term{forest.} Put $h=|V(F)|$. Repeatedly peel a host vertex of degree less than $h$, costing at most $hn$ edges. A nonempty remaining graph has at least $h+1$ vertices and minimum degree at least $h$. If a target label was removed when it had at most one surviving neighbour, restore it in reverse order. At most $h-1$ images have been used. For an isolated label choose any unused vertex. An empty target core therefore gives exponent at most one. See \code{hierarchy/\allowbreak{}core.\allowbreak{}\_\allowbreak{}strip} and \code{size/\allowbreak{}atoms.\allowbreak{}\_\allowbreak{}base}.

\term{components.} Given upper exponents $u_i\ge1$ for all core components, start with $n^{\max_i u_i+\epsilon}$ edges. Prune the host as above. Place the components successively outside earlier images. These exclusions together cost at most $hn$ edges. By monotonicity in host order the remaining edges exceed the extremal number for each next component for large $n$. Restore peeled labels in the original pruned host. \code{size/\allowbreak{}diagram.\allowbreak{}\_\allowbreak{}pieces} computes all components of the core, \code{solver.\allowbreak{}\_\allowbreak{}split} creates their matrices and \code{solver.\allowbreak{}\_\allowbreak{}make} reconstructs every child. This graph traversal does not invoke the separate legacy theorem dispatcher named \code{diagram}.

\term{relabel.} A permutation of all vertices with each shore contiguous allows swapping shores. \code{size/\allowbreak{}gluing.\allowbreak{}part} rebuilds the actual reordered matrix. \code{size/\allowbreak{}relabel.\allowbreak{}verify} checks the full child. The inverse permutation transports an embedding back. Factor sizes are unchanged.

\section{Bounded degrees on one shore}

\term{star.} Let every vertex in target shore $A$ have degree at most $s\ge2$. A random cut retains at least half the host edges in expectation. In a prescribed orientation, put $A$ in $X$ and its opposite in $Y$. Suppose $e(X,Y)>C n^{2-1/s}$, both sides having size at most $n$. Pad each side with isolates to size $n$ before sampling. Draw $s$ vertices from $X$ independently with replacement. For their common neighbourhood $U$ in $Y$, convexity gives
\displaymathline{\mathbb E|U|=\sum_{y\in Y}(d(y)/n)^s\ge e(X,Y)^s/n^{2s-1}>C^s.}
The expected number of $s$-sets in $U$ with fewer than $h$ common neighbours is at most $\binom ns(h/n)^s\le h^s$. Choose $C$ so the difference exceeds $h+s$. Delete one vertex from every bad set. Place the second shore among the survivors. Every prescribed set of at most $s$ neighbours extends to an $s$-set there. Place $A$ greedily using the common neighbours, avoiding earlier images. Isolates of the target can instead be handled by peeling. The argument works simultaneously for disconnected components. In \code{size/\allowbreak{}atoms.\allowbreak{}\_\allowbreak{}base} the maximum degree is taken over the entire designated side of the core. See Chapter~\ref{ch:structural} for an exceptional vertex.

\section{Choosing a common degree scale}

A dense graph can have a few extremely large degrees. Simply discarding those vertices need not preserve the edge count. The choice of subgraph before the deletion is essential.

\begin{proposition}[Almost regular host]\label{prop:regular}
Fix $1<b<2$. A graph with at least $C n^b$ edges, $C>0$, has a bipartite subgraph $G$ and numbers $N\le n$, $d\ge(C/4)N^{b-1}$ such that
\[
 |V(G)|\le N,\qquad e(G)\ge Nd/2,\qquad
 d\le\delta(G)\le\Delta(G)\le A_b d .
\]
Here $A_b$ depends only on $b$, and $A_b=512$ suffices for $b\ge3/2$.
\end{proposition}
\begin{proof}
Pass to a cut with at least half the edges. If a bipartite host with prescribed shores is already given, keep it with these shores. Among the resulting nonempty subgraphs maximize $M/N^b$, with $M$ edges on $N$ vertices. Then $M/N^b\ge C/2$. Choose $K\ge4$ with $2^b(2/K)^{b-1}\le1/4$. The choice $K=256$ works on $[3/2,2)$. Let $S$ be the vertices of degree greater than $KM/N$ and put $s=|S|\le2N/K$.

If $s>0$, adjoin to $S$ a uniform $s$-subset of its complement. Each edge incident to $S$ appears with probability at least $s/N$. Maximality bounds every resulting edge count by $M(2s/N)^b$. Hence deleting $S$ costs at most
\[
 (N/s)M(2s/N)^b\le M/4.
\]
The same cost bound is immediate when $s=0$. Put $d=M/(2N)$. Peeling vertices of degree below $d$ now costs at most $Nd=M/2$. At least $M/4=Nd/2$ edges remain, and $A_b=2K$ suffices.
\end{proof}

In particular both shores have size at least $N/(2A_b)$, by dividing the surviving edge count by the maximum degree. Here $N$ is the order before the two deletions. These conclusions concern $G$ itself. When passing to a link or to an edge subset we retain the upper degree bound, but any new lower degree bound needs a proof. Along a contradiction sequence with $C\to\infty$ we have $N\to\infty$ since $d\le N$. For a limsup contradiction one can first choose a fixed exponent strictly between the proposed bound and the limsup. This supplies a power margin, which absorbs any fixed power of $\log N$. For an endpoint big-O claim such a margin is unavailable.

\begin{exercise}
Suppose the only information obtained on this host is $d^5\le C_1 N^3(\log N)^4$. Show that the upper exponent is at most $8/5$. Explain why the argument alone does not give a constant-factor bound at $8/5$.
\end{exercise}
% End chapters/targets.tex
% Begin chapters/moments.tex
\chapter{Rooted counts before taking logarithms}
\label{mom:chapter}

How much does the exponent of a count tell us about the exponent of
its collision-free part? Consider two extensions of the same roots.
Their product counts two choices, but those choices may use the same
vertex. The cost of removing this overlap can be as large as the
product itself. We begin with a case in which every overlap can be
written down.

\section{A square and its diagonal}
\label{mom:square}

Let $G$ be a simple bipartite graph with shores $A,B$ of size $N$.
We count labelled copies, preserving the shores and allowing extra
edges. For distinct $x,y\in A$, let
\[
 z(x,y)=|N_G(x)\cap N_G(y)|,\qquad
 S=\sum_{x\ne y}z(x,y),\qquad T=\sum_{x\ne y}z(x,y)^2 .
\]
The roots are the ordered pair $(x,y)$. An extension chooses one
common neighbour. Two such choices either agree or form the other
shore of a square. If $Q$ counts labelled copies of $K_{2,2}$, then
\begin{equation}\label{mom:square-split}
 T=S+Q,\qquad Q=\sum_{x\ne y}z(x,y)(z(x,y)-1).
\end{equation}
There is no symmetry factor because both the roots and the two
choices are ordered.

Write $m=e(G)$. Applying Cauchy--Schwarz first to the degrees on $B$
and then to the extension counts gives
\[
 \frac{m^2}{N}-m
 \ \le\ \sum_{v\in B}\deg(v)(\deg(v)-1)=S,
 \qquad S^2\le N(N-1)(S+Q).
\]
When $G$ is square-free, $Q=0$, so $S\le N(N-1)$, including the
case $S=0$. Solving the resulting quadratic yields
\[
 m\le \frac N2\bigl(1+\sqrt{4N-3}\bigr).
\]
This proves the upper exponent $3/2$ also for arbitrary $N$-vertex
hosts. A random cut keeps half of the edges in expectation, and each
shore of the resulting bipartite graph can be padded with isolates.
The term $S$ in \eqref{mom:square-split} is essential. Suppressing
it would count only pairs of distinct extensions when forming a square
of a number.

\section{Products of flags and positive semidefiniteness}
\label{mom:flags}

Fix a labelled root graph $R$ and a finite collection of flags
$F_1,\ldots,F_s$. Each flag contains the same labelled roots and a
list of additional vertices. All flags here have fixed shores and contain every edge of $R$ on the common roots. For now only edges are required. Let
$\Omega$ consist of the injective placements of $R$ in $G$. For
$\omega\in\Omega$ let $Z_i(\omega)$ count injective extensions to
$F_i$. A single extension avoids the roots at all its new vertices.

\begin{lemma}[Collision expansion]\label{mom:partition}
Take $t\ge1$ flags with repetitions allowed. Give the copies
separate labels outside their common roots. For a partition $\pi$
of these labels and roots, require each block to lie on one shore
and contain at most one vertex from each copy, counting its roots
among its vertices. Form $U_\pi$ by identifying the labels of each
block and keeping each required edge once. Then
\[
 \sum_{\omega\in\Omega}\prod_{\ell=1}^t Z_{i_\ell}(\omega)
     =\sum_{\pi}\operatorname{inj}(U_\pi,G),
\]
where $\operatorname{inj}$ counts all labelled injections preserving
the shores and required edges.
\end{lemma}

\begin{proof}
A tuple of extensions partitions its labels by equality of images.
Its restriction to the blocks is injective. Conversely, an injection
of the quotient gives exactly one tuple with that equality pattern.
These two operations are inverse, including when two different
partitions give isomorphic quotients.
\end{proof}

The roots belong to every copy, so each is a singleton block.
For instance, if two extensions each have two new slots on the
same shore, one may match no slots, one pair in four ways, or both
pairs in two ways. These are seven equality patterns before any
graph-specific exclusions. Identifying a single pair without requiring
the other images to be distinct would count some patterns twice.

The partition into singletons counts copies with all new vertices
distinct. Every other partition records a specific collision.
If nonedges are prescribed, carry those requirements into the
quotient as well and discard inconsistent patterns. For a forbidden
graph problem a quotient containing the forbidden pattern has count
zero.

Let $Z_0=1$ denote the empty extension. The matrix of products
$H_{ij}=\sum_\omega Z_i(\omega)Z_j(\omega)$ satisfies
\[
 u^{\mathsf T}Hu
 =\sum_{\omega\in\Omega}\left(\sum_{i=0}^s u_iZ_i(\omega)\right)^2
 \ge 0 .
\]
In particular $H_{ij}^2\le H_{ii}H_{jj}$. This argument also works
with a common nonnegative weight on the records. Deleting the
collision terms from each entry separately need not preserve
positive semidefiniteness. For a single record with one available
extension, the matrix on $1,Z$ would change from the all-ones
matrix to $\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$,
whose determinant is $-1$.

\section{Which operations survive the logarithm?}
\label{mom:log}

Consider a sequence of hosts with $N\to\infty$. Write $\nu(X)=x$
if $X=N^{x+o(1)}$, and set $\nu(X)=-\infty$ if $X$ eventually
vanishes. For any fixed finite list of polynomially bounded integer
counts one can pass to a common subsequence with these alternatives.
First fix the zero pattern and then take limits of the bounded ratios $\log X/\log N$ for the positive entries. When studying a limsup, begin
with a sequence attaining that limsup. The same subsequence argument
works for finitely many weighted sums if every positive sum lies
between $N^{-C}$ and $N^C$ for some fixed $C$. For example, in
Chapter~\ref{ch:joint} a surviving placement contributes at least
$N^{-m}$ when there are $m$ reciprocal codegree factors. A polynomial
upper bound alone permits positive weights as small as $e^{-N}$.

For nonnegative counts on this subsequence and fixed $c_i>0$,
\[
 \nu(XY)=\nu(X)+\nu(Y),\qquad
 \nu\Bigl(\sum_i c_iX_i\Bigr)=\max_i\nu(X_i).
\]
Indeed, the sum lies between fixed positive multiples of its largest
summand. We use $-\infty+x=-\infty$ and treat zero terms separately
before subtracting exponents. A Gram inequality becomes
$2\nu(H_{ij})\le\nu(H_{ii})+\nu(H_{jj})$. In contrast, if
$X=Y+Z$ for integer counts and $\nu(X)=\nu(Y)$, the equation permits every
admissible $\nu(Z)\in\{-\infty\}\cup[0,\nu(X)]$ for finite $\nu(X)$ at this level of information.

\begin{example}[Equal leading terms]\label{mom:matching}
Use one root in $A$ and let $Z$ count its neighbours. Start with a
perfect matching. On each of $s$ disjoint pairs of matching edges
$a_ib_i,a_jb_j$, replace $a_jb_j$ by $a_ib_j$. There are now $s$
roots of degree two, $s$ of degree zero and $N-2s$ of degree one.
For every fixed integer $k\ge1$,
\[
 \sum_{a\in A} Z(a)^k=N+(2^k-2)s,\qquad
 \sum_{a\in A}(Z(a)-1)^2=\sum_{a\in A}Z(a)(Z(a)-1)=2s.
\]
The last equality uses $\sum_a Z(a)=N$. For $s=0$ and for
$s=\lfloor N^\theta\rfloor$ with $0<\theta<1$, all fixed positive
moments have exponent one and leading coefficient one. The exponent
of the centred square is respectively $-\infty$ and $\theta$.
\end{example}

There are two useful ways to preserve such information. One can form
a signed linear combination of flag counts and keep its squared norm
as a separate nonnegative quantity. Alternatively, one can record
the exact equality patterns in Lemma~\ref{mom:partition}. In the
example both methods recover the same count. In general a signed
square requires its own argument relating it to the other counts.

\section{An exact test for one array of records}
\label{mom:arrays}

Temporarily forget that different root placements belong to a common
graph. A record now consists of $m$ nonnegative integers $Z_i$ with
$Z_i\le\lfloor N^{q_i}\rfloor$ for fixed $q_i>0$. Records may repeat.
For a multi-index $a$ consider the two kinds of moments
\[
 M_a=\sum_\omega\prod_i Z_i(\omega)^{a_i},\qquad
 B_a=\sum_\omega\prod_i (Z_i(\omega))_{a_i},
 \qquad (z)_k=\prod_{h=0}^{k-1}(z-h).
\]
Use $z^0=(z)_0=1$. For disjoint classes of vertices, $(Z_i)_k$
counts ordered choices of $k$ distinct members of class $i$.
For overlapping classes, factorials alone do not enforce distinctness
between classes. One may refine the classes by their exact membership
patterns and sum over the allowed refinements.

The two moment lists are related by a positive expansion. Group the
functions from $k$ labelled positions to $z$ possible values by the
partition into their nonempty fibres. If $S(k,h)$ counts partitions
of $k$ positions into $h$ blocks, assigning distinct values to the
blocks gives
\[
 z^k=\sum_{h=0}^k S(k,h)(z)_h.
\]
Apply this identity in each coordinate. Taking exponents now gives
a maximum over factorial moments. The inverse change of basis uses
signs, as the example $(z)_2=z^2-z$ already shows.

For a finite list of moments $P_j$, each either $M_{a(j)}$ or
$B_{a(j)}$, include the record count $P_0=M_0$. Write $d_{ji}$ for
the minimum value of $Z_i$ making its factor positive. Thus
\[
 d_{ji}=
 \begin{cases}
  \mathbf{1}_{\{a(j)_i>0\}} & \text{for an ordinary moment},\\
  a(j)_i & \text{for a factorial moment}.
 \end{cases}
 \qquad D_i=\max_j d_{ji}.
\]
Discard unused coordinates. A capacity vector $h$ has integer
coordinates $0\le h_i\le D_i$. Say that $j$ is active at $h$ when
$d_{ji}\le h_i$ for every $i$.

\begin{theorem}[Finite realization of joint moment exponents]
\label{mom:witness}
Prescribe $\lambda_j\in[0,\infty)\cup\{-\infty\}$, with
$\lambda_0=r$ finite. These are the exponents of the prescribed
moments of some sequence of arrays if and only if the following test
holds for every $j$ with finite $\lambda_j$.

Choose a capacity vector $h$ at which $j$ is active and real numbers
$b,z_1,\ldots,z_m$, all allowed to depend on $j$, such that
\[
 0\le b\le r,\qquad 0\le z_i\le q_i,\qquad
 h_i<D_i\ \Longrightarrow\ z_i=0.
\]
Require
\begin{equation}\label{mom:block}
 b+\sum_i a(j)_i z_i=\lambda_j,\qquad
 b+\sum_i a(\ell)_i z_i\le\lambda_\ell
 \quad\text{for every active }\ell .
\end{equation}
In particular, an active entry cannot have prescribed exponent
$-\infty$. At most one distinct record vector per finite entry is
needed at each sufficiently large $N$.
\end{theorem}

\begin{proof}
Group the records by $h_i=\min(Z_i,D_i)$. When $h_i<D_i$, the
coordinate is fixed. Otherwise subdivide it into dyadic intervals
$[2^u,2^{u+1})$. There are $O((1+\log N)^m)$ boxes in total.
On any box the inactive terms vanish. For an active term its factor
on a saturated coordinate is comparable to $Z_i^{a(\ell)_i}$, even
for factorials. Indeed, for $z\ge k\ge1$ every factor in $(z)_k$
is between $z/k$ and $z$.

Fix a finite entry $j$. Some box contributes at least its total
divided by the number of boxes. Along a subsequence fix the capacity
vector and take limiting base-$N$ logarithms $b$ of the box size and
$z_i$ of the dyadic lower endpoints. Put $z_i=0$ on the fixed
coordinates. The box is nonempty, hence $b\ge0$. Its contribution
to each active entry $\ell$ has exponent $b+\sum_i a(\ell)_i z_i$.
For $j$ the logarithmic loss tends to zero. For every other entry
the box contributes at most the total. This proves
\eqref{mom:block}.

Conversely, for each finite entry make $\lfloor N^b\rfloor$ copies
of one vector using its chosen parameters. Set
\[
 Z_i=\begin{cases}
       h_i & h_i<D_i,\\
       \max\{D_i,\lfloor N^{z_i}\rfloor\} & h_i=D_i .
      \end{cases}
\]
The caps hold for large $N$ since $q_i>0$. This block attains its
designated exponent, never exceeds any other prescribed exponent,
and contributes zero to every prescribed zero. Take the disjoint
union of the blocks. The maximum rule proves the claim, including
the exponent of the record count.
\end{proof}

If the record count eventually vanishes, all moments vanish. For a
fixed zero pattern the theorem otherwise reduces the question to
finitely many choices of capacities and linear inequalities. The
construction prescribes the exponent of the number of records.
An exact number of records or consistency across overlapping root
placements would impose further conditions.

\section{The limits of a matrix test}
\label{mom:hankel}

For ordinary moments a natural matrix has entries
$H^c_{ab}=M_{a+b+c}$. It is a Gram matrix with weight
$\prod_i Z_i^{c_i}$. How much can positive semidefiniteness alone
certify if the entries are allowed to be arbitrary nonnegative reals?

\begin{proposition}\label{mom:lift}
Fix finitely many such matrices with distinct multi-indices within
each index set. Impose only the repeated-entry identities, so all
occurrences of index $j$ use a single value $m_j$. Nonnegative
values of prescribed exponents $\lambda_j$ giving positive
semidefinite matrices exist precisely when
\[
 2\lambda_{a+b+c}\le\lambda_{2a+c}+\lambda_{2b+c}
\]
for all required pairs, with a zero diagonal forcing a zero row.
\end{proposition}

\begin{proof}
Necessity follows from the two-by-two principal minors. For the
converse put $m_j=0$ at prescribed zeros. At finite entries take
\[
 m_j=N^{\lambda_j}\exp\bigl(\sqrt{\log N}\,\|j\|_2^2\bigr).
\]
The extra factor is $N^{o(1)}$ for fixed $j$. Remove zero rows
and columns and scale to unit diagonal by congruence. Since $a+b+c$
is the midpoint of $2a+c$ and $2b+c$, the normalized entries satisfy
\[
 \frac{m_{a+b+c}}{\sqrt{m_{2a+c}m_{2b+c}}}
 \le \exp\bigl(-\sqrt{\log N}\,\|a-b\|_2^2\bigr).
\]
Thus every off-diagonal row sum tends to zero.
The inequality $2|uv|\le u^2+v^2$ now gives a positive quadratic
form on every nonzero vector for all sufficiently large $N$.
\end{proof}

Even actual positive measures can fail the array test. Give the
point $1$ mass $N-N^{-1/2}$ and the point $N$ mass $N^{-1/2}$.
All weighted Gram tests with nonnegative weights hold. The second
and third moments have exponents $3/2$ and $5/2$, respectively.
For an unweighted array,
\[
 M_3\le (\max_\omega Z(\omega))M_2\le M_2^{3/2},
 \qquad 2\lambda_3\le3\lambda_2 .
\]
The measure violates this inequality because its large point has
mass smaller than one record. In Theorem~\ref{mom:witness} the
condition $b\ge0$ prevents exactly this phenomenon.

The distinction matters when reading a SparseFlag certificate.
The original verifier checks particular counting rules and their recorded
premises. The array construction and the matrix lift describe two
abstract relaxations. Neither constructs a host graph or establishes
that the implemented search exhausts all valid inequalities.
% End chapters/moments.tex
% Begin chapters/logic.tex
\chapter{From a count to a certificate}\label{ch:logic}
An inequality between counts gives a finite family of linear systems. Each system yields a rational deduction. A proof tree specifies which deductions may be used together. Let us follow the same calculation through these three changes of language.

\section{Keeping a common scale}
Write $A\lesssim B$ if $A\le C B$ with $C$ independent of the host size. It may depend on the fixed target and the proof. A degree $D$ on the host of Proposition~\ref{prop:regular} has exponent $x=\log_N D$ and an edge count comparable to $ND$ has exponent $1+x$ up to $o(1)$.

Suppose $1\le u<\alpha(F)$ and choose $u<b<\alpha(F)$. On a sequence of $F$-free hosts with $e/n^b\to\infty$, Proposition~\ref{prop:regular} gives a new scale $N$ on which $\liminf\log_N d\ge b-1>u-1$. It suffices to force every limiting degree exponent down to $u-1$. This argument does not require $\log N/\log n\to1$. Choose a common subsequence as in Chapter~\ref{mom:chapter}. Counts used together must refer to this sequence, with any changes of host or normalization justified. For example, take $X_N=N$ on even $N$ and $1$ otherwise, and $Y_N=N/X_N$. Both individual logarithmic limsups are one. Their product has exponent just one. Taking separate limsups and adding gives the wrong equality.

\begin{lemma}[Positive branches]\label{lg:branch}
On a fixed positive stratum suppose
\[
 N^{a_0}\prod_i X_i^{a_i}\le N^{o(1)}
    \sum_{j=1}^r c_j N^{b_{j0}}\prod_i X_i^{b_{ji}}
\]
with $r$ fixed, $c_j>0$ fixed and finite limits $z_i=\lim\log_N X_i$. For some $j$ we have
\[
       a_0+\sum_i a_i z_i\le b_{j0}+\sum_i b_{ji}z_i.
\]
\end{lemma}
\begin{proof}
The sum is at most $(\sum_j c_j)$ times the largest monomial. Take logarithms and use continuity of the maximum of finitely many real numbers.
\end{proof}
Deal with zeros first. Delete zero summands, discharge a zero left side when appropriate and require every denominator to be positive. Rearrange signed identities or count the remainder directly. A term which vanishes identically in a forbidden graph can be removed exactly. A smaller signed difference cannot be found by subtracting the two larger exponents.

\section{How a proof splits}
The cube calculation in Chapter~\ref{ch:collision} supplies the following inequality by counting in the host, independently of the elimination illustrated here.
\[
                    D^4\lesssim ND^2+(ND)^{3/2}.
\]
The first possible controlling term gives $4x\le 1+2x$ and the second gives $4x\le 3(1+x)/2$, writing $x$ now for the limiting exponent. Either term could control the sum. The valid common conclusion uses the larger bound.
\begin{center}
\begin{tikzpicture}[font=\small,box/.style={draw=pale,fill=paper,rounded corners=2pt,minimum width=39mm,minimum height=8mm},>=stealth]
\node[box] (a) at (0,0) {$D^4\lesssim ND^2+(ND)^{3/2}$};
\node[box] (b) at (-2.7,-1.35) {$D^2\lesssim N$};
\node[box] (c) at (2.7,-1.35) {$D^5\lesssim N^3$};
\node[box,fill=ink,text=white] (e) at (0,-2.75) {$1+\max\{1/2,3/5\}=8/5$};
\foreach \a/\b in {a/b,a/c,b/e,c/e}\draw[->,accent] (\a)--(\b);
\end{tikzpicture}
\end{center}

Two independently proved upper bounds for the \emph{same} target can be combined by taking their minimum. A third operation occurs when constructing several pieces of one target. If all pieces are needed, the largest of their thresholds often controls the cost, provided a separate gluing lemma applies.

\begin{proposition}[Rational certificate]\label{lg:dual}
Suppose all possibilities have been covered by finitely many systems $A_j z\le b_j$ with rational data. In each system exhibit either
\[
 \lambda\ge0,\quad \lambda^\top A_j=c^\top,\quad \lambda^\top b_j\le u
\]
or a nonnegative multiplier with $\lambda^\top A_j=0$ and $\lambda^\top b_j<0$. Then every possible vector satisfies $c^\top z\le u$.
\end{proposition}
\begin{proof}
Multiply the rows and sum. In the second case the result is a contradiction. Equalities can be supplied in both directions. A verifier may check all signs and all coordinates in rational arithmetic.
\end{proof}

For instance, a list argument below supplies $D^4\lesssim J$, $D^2\lesssim N\mu$, $J\mu^2\lesssim W$ and $WD\lesssim N^3$. Multiply with powers $1,2,1,1$ respectively. The auxiliary factors cancel, leaving $D^9\lesssim N^5$. A normalized certificate divides these four powers by nine. This checks the elimination. A separate proof must construct the \emph{same} $W$ on both sides.

\section{What the size parameter controls}

\begin{definition}[Order of a proof]
Fix a language of proof rules and a policy for admitting evidence, for instance the A1 rules of the size-based format. Each primitive flag has size equal to its number of vertices, including all roots. The order of a derivation is the maximum size of any primitive flag it uses after the prescribed transformations. The largest object in an auxiliary theorem need not itself occur as a primitive flag.
\end{definition}
Here use $r$ for the order, called $d$ in the user interface, to avoid confusion with the degree scale. Relabelling preserves sizes. Combining lists of factors takes a maximum. Adding two distinct fresh roots to each factor of a child increases each of those sizes by two. A sequence of arbitrarily many small operations can therefore have small order. A historical budget or an elimination bag has to be translated using its own rule before any size comparison.

For the fixed language write
\[
 U_r(F)=\inf\bigl(\{2\}\cup\{u(P):P\text{ derives an upper bound for }F,\ 
                        \operatorname{ord}(P)\le r\}\bigr).
\]
The number $2$ is always available since every host has fewer than $n^2$ edges. This is a definition over finite derivations. A run of a search procedure produces only the best value it found among the derivations it actually visited.

\begin{theorem}[Conditional soundness and monotonicity]\label{lg:soundness}
Suppose each admitted leaf proves its asserted statement, all transformations check their full hypotheses, and all internal implications are valid for the types of their children. Then
\[
    \alpha(F)\le U_{r+1}(F)\le U_r(F)\le 2,
 \qquad \lim_{r\to\infty}U_r(F)=\inf_P u(P)
\]
where the last infimum includes the trivial derivation.
\end{theorem}
\begin{proof}
Induct from the leaves. At a positive branching node Lemma~\ref{lg:branch} covers every possibility and Proposition~\ref{lg:dual} proves the indicated linear deductions. A graph operation uses its corresponding implication, preserving any required shore assignments and endpoint identifications. Thus each complete proof supplies a true upper bound. Nested proof sets give monotonicity. Every finite proof occurs at a finite order, which gives the equality of infima.
\end{proof}

In a recursive certificate the induction parameter is the height of the finite derivation tree. A relabelling, for example, preserves the number of target vertices and may preserve the order as well. A pointer back to an ancestor would supply no base case. A common subproof may be used twice if its dependencies can be expanded to a finite tree.

Whether the last infimum equals $\alpha(F)$ is a separate completeness problem. The argument provides no rate, no algorithm for attaining the infimum and no guarantee that a more expensive fresh search visits all earlier candidates. For a stored sequence of independent improvements the best value through a given order is nonincreasing by construction.

\section{An independent test from below}
For any subgraph $H\subseteq F$ on $v$ vertices with $e\ge2$ edges and $v>2$, choose each edge independently with probability $p=c n^{-(v-2)/(e-1)}$. The expected edge count minus the expected number of labelled copies of $H$ is at least
\[
 \binom n2 p-n^vp^e\ \ge\ (c/3-c^e)n^{2-(v-2)/(e-1)}
\]
for $n\ge3$. Choose $c$ small and remove one edge per surviving copy. This gives the corresponding lower exponent when positive. Taking $H=K_{4,4}$ gives $8/5$. A purported upper certificate at $17/11$ for this target must therefore fail. The failure can be detected without ever running the upper-bound search.

\begin{exercise}
A certificate records $x\le 1/2$ in one branch and $3x+y\le2$, $-y\le0$ in another. Find the rational multipliers and the common upper bound. What extra premise would make the first bound valid in both branches?
\end{exercise}
% End chapters/logic.tex
% Begin chapters/fibres.tex
\chapter{Pruning fibres across changes of roots}\label{ch:fibres}
Suppose that a witness has many extensions on average. One may want to change the roots, make a second choice and then return to the first fibre. Which extensions will still be available? The following principle keeps only records on which all the requested choices remain possible. It belongs to the mathematical toolkit. Its full generality is not a claim about the language accepted by the executable.

\section{A simultaneous pruning principle}\label{sec:prune}

For a finite set of positions $V$ let $\mathcal R$ be a nonempty finite set
of injective assignments of these positions to vertices. For
$S\subseteq V$ call the restriction to $S$ a label, and the set of
assignments with that label its fibre. Conditioning below is on a label
occurring in the retained family. All logarithms for entropy are natural.

\begin{lemma}[Pruning with simultaneous recovery]\label{lem:prune}
Let $0<\epsilon<1$. There is a subfamily $\mathcal U$ of size at least
$c(V,\epsilon)|\mathcal R|$ with the following property. For every
$S\subseteq V$ and $i\notin S$, either $X_i$ is an exact function of
$X_S$ on $\mathcal U$, or
\[
  \max_{s,a}\Pr[X_i=a\mid X_S=s]\le\epsilon
         \qquad (X\text{ uniform on }\mathcal U).
\]
The choice of alternative may depend on $(S,i)$ but is uniform over
the labels $s$.
\end{lemma}
\begin{proof}
Start with all $m=|V|2^{|V|-1}$ pairs unmarked, assuming $V$ nonempty.
In a round, beginning with a family $\mathcal A$, repeatedly erase a
whole nonempty current fibre of an unmarked pair when one value has
more than an $\epsilon$ fraction of that fibre. Charge the erased
records to this pair, remembering that value. If at least half of
$\mathcal A$ remains when no such erasure is possible, finish.
Otherwise one pair was charged at least $|\mathcal A|/(2m)$ records.
Keep, from its charged fibres, just the records at the remembered
values. Each label was charged at most once to that pair in the round,
so we have made it functional on a family of size at least
$\epsilon|\mathcal A|/(2m)$. Mark it and restart on this family.
Previously marked pairs stay functional. There are at most $m$
restarts, so $\frac12(\epsilon/(2m))^m$ suffices. The empty set
of positions is trivial.
\end{proof}

\paragraph{A layout.}
Fix a seed graph $T$ on $V$. A layout for a graph $F$ is a sequence
of nonempty bags of its vertices covering all vertices and edges. Each bag is
mapped injectively into positions of $T$, and each required edge is
mapped to an edge in at least one bag containing it. At every step
after the first, the vertices of the bag already used must occur
together in a single earlier bag with exactly the same position labels.
Call their positions $S$ and the newly introduced positions $D$.
No consistency between different disjoint parts of the host is
assumed. All labels in a particular bag are provided by one record.

\begin{theorem}[A tropical constraint from a layout]\label{thm:layout}
Suppose $\mathcal R$ is a nonempty set of embeddings of $T$ into an $F$-free
graph. Take $\epsilon<(1+v(F)v(T))^{-1}$ in Lemma~\ref{lem:prune}
and put $h(A)=\Ent(X_A)$ on the retained family. Every layout for $F$
has a step after the first and an $i\in D$ for which
\[
                     h(S\cup\{i\})=h(S).
\]
If the first bag alone already embeds $F$, then $\mathcal R$ is empty.
\end{theorem}
\begin{proof}
If all listed increments were positive, begin with any retained
record. At a new step, the parent record certifies that its label on $S$
occurs. Draw afresh from the uniform law on that whole retained
fibre. Earlier choices specify the label and the set of images to
avoid. We have not conditioned this draw on avoiding those images. Each required fresh coordinate is in the second
case of Lemma~\ref{lem:prune}. The probability that any of them hits
any previously used vertex is at most $|D|v(F)\epsilon<1$.
They are distinct within a record. We can therefore choose a record
and continue. The resulting embedding contradicts $F$-freeness.
This uses one family for all steps, including when a step changes
which coordinates are roots.
\end{proof}

\paragraph{Linear programming.}
Entropy is monotone and submodular, by nonnegativity of conditional
entropy and conditional mutual information. Write $H=\log N$ and
$L=\log d$ for a host on at most $N$ vertices of maximum degree $O(d)$.
For the uniform retained records,
\begin{align*}
 h(\varnothing)&=0,\qquad h(A)\le |A|H,\\
 h(B+i)-h(B)&\le L+O(1) \quad\text{if $i$ has a neighbour in $B$},\\
 \log|\mathcal R|-O(1)&\le h(V)\le\log|\mathcal R|.
\end{align*}
Each layout supplies a disjunction of equalities. These are ordinary
rational LP branches once constant errors are dropped at the exponent
scale. For a bounded seed size only finitely many layouts need be
tested. Delete steps introducing no vertices, transferring their edge
coverage and parent links to their own parent. One can then bound
the number of bags by $v(F)$. The pruning cost is independent of $N$.
In particular, a fixed LP dual proof with $O(1)$ errors in unnormalized
logs yields a constant-factor bound by exponentiation.

\section{A finite fibre argument for theta graphs}
\label{app:theta}

Write $\Theta_{k,t}$ for the graph formed by $t$ internally vertex-disjoint
paths of length $k$ with the same two distinct ends. We use two different
types of roots on the very same set of path records. A projection bound
controls the number of labels of each type. A second bound controls the
cost of fixing one internal coordinate within a fibre. These bounds
can be combined by a finite deletion rule.

\begin{lemma}
Let $\mathcal R$ be a nonempty finite set of records. For $i=0,1$
fix a label map $\lambda_i$ on $\mathcal R$, set $L_i=\lambda_i(\mathcal R)$
and take $c_i\ge0$. For each $\ell\in L_i$ let $\mathcal B_{i,\ell}$
be a family of subsets of $\lambda_i^{-1}(\ell)$, each of size at
most $c_i$. Let $b$ be a positive integer. If
\[
       |\mathcal R|> b c_0 |L_0|+ b c_1 |L_1|,
\]
there is a nonempty subfamily $\mathcal R'$ such that, for either label
of any surviving record, its surviving fibre contains a record outside
any prescribed union of at most $b$ members of $\mathcal B_{i,\ell}$.
\end{lemma}

\begin{proof}
Repeatedly delete an entire nonempty current fibre if it is covered
by such a union. Each label is charged at most once. If $I_i$ is
the set of labels charged for map $i$, we delete at most
$\sum_{i=0}^1 bc_i|I_i|\le\sum_{i=0}^1 bc_i|L_i|$ records, since
$c_i\ge0$. Thus some record survives, and the stopping condition
gives the conclusion.
\end{proof}

The lemma is a finite inference rule. The exceptional sets may depend
on the label, and the forbidden union at a surviving label can be chosen
after previous records have been exposed. A useful specialization takes
the exceptional sets to be fibres of single coordinates, or unions of
the fibres for the same vertex in several positions.

\begin{theorem}
Fix integers $k,t\ge 2$ and a real $D\ge 1$. There is a constant
$C=C(k,t,D)$ such that a simple graph on $N$ vertices with all degrees
between $d$ and $Dd$ and with $d^k\ge CN$ contains $\Theta_{k,t}$.
Consequently Proposition~\ref{prop:regular} at $b=1+1/k$ gives
$\operatorname{ex}(n,\Theta_{k,t})=O_{k,t}(n^{1+1/k})$.
\end{theorem}

\begin{proof}
We use ordered paths, always with distinct vertices. Both directions
are counted. When the graph is bipartite, both starting shores are
included. All extensions below keep the first vertex fixed, so they
automatically respect its shore.

\paragraph{Constants.}
Put $b=2tk+2$ and $\varepsilon_k=2^{-k-2}$. Choose positive numbers
$\varepsilon_{k-1},\ldots,\varepsilon_2$ in decreasing order of indices
so that
\[
 k^2D^k\varepsilon_{i-1}\le\varepsilon_i/2
       \qquad(3\le i\le k).
\]
Starting with $M_1=1$, take increasing integers $M_2,\ldots,M_k$
such that
\[
 b(i-1)M_{i-1}^2D^i/M_i\le \varepsilon_i/8
       \qquad(2\le i\le k).
\]
Finally take $C\ge 2^{k+1}M_k$ sufficiently large that
$d^k\ge CN$ implies $d\ge 2k$ and
$bM_{i-1}D^{i-1}/d\le \varepsilon_i/8$ for every $2\le i\le k$.

\paragraph{A shortest abundant heavy length.}
Let $p_i(v,x)$ count ordered paths of length $i$ from $v$ to $x$.
Call such a path heavy if $p_i(v,x)>M_i$. No single edge is heavy.
There are at least $N(d/2)^k$ ordered paths of length $k$ by greedy
extension, of which at most $N^2 M_k$ are light. Thus there is a
least $h\in\{2,\ldots,k\}$ for which the number of heavy paths of
length $h$ is at least $\varepsilon_h Nd^h$.

Discard heavy paths of length $h$ containing a shorter heavy segment.
For a specified segment of length $2\le i<h$, at most
$\varepsilon_i Nd^i(Dd)^{h-i}$ paths are lost by the minimality of
$h$ and greedy extension at both ends. There are fewer than $k^2$
segments to consider. The remaining family $\mathcal R$ satisfies
\[
                    |\mathcal R|\ge \varepsilon_h Nd^h/2 .
\]
Every proper segment of every path in $\mathcal R$ is light with
respect to path counts in the original graph.

\paragraph{Two projections and their costs.}
For a record $P=(v,\ldots,u,x)$ of $\mathcal R$ use the two labels
\[
             \lambda_0(P)=(v,u),\qquad \lambda_1(P)=(v,x).
\]
Take their actual ranges for $L_0,L_1$. Each first label is realized
by a path of length $h-1$. Each second label has more than $M_h$
witnesses of length $h$ in the original graph. This lower bound
is used only to count labels. It need not hold in the family after
discarding paths. Hence
\[
      |L_0|\le N(Dd)^{h-1},\qquad |L_1|\le N(Dd)^h/M_h .
\]
At $(v,u)$, the exceptional set for a vertex $a$ consists of the
records with $x=a$. Its size is at most $c_0=M_{h-1}$, because
the prefix ending at $u$ is light.

At $(v,x)$, the exceptional set for $a$ consists of the records
containing $a$ internally. If such a path has $a$ at position
$j\in\{1,\ldots,h-1\}$, both subpaths ending or starting there are
light. There are at most $M_jM_{h-j}$ paths with this specified
coordinate, since the two subpaths determine the record. Thus one
may take $c_1=(h-1)M_{h-1}^2$.
The choices of the constants give
\[
 b c_0 |L_0|+b c_1 |L_1|\le\varepsilon_h Nd^h/4<|\mathcal R|.
\]
Apply the deletion lemma and denote the surviving family by $\mathcal R'$.

\paragraph{Transport of the terminal vertex.}
Choose a first vertex $v$ represented in $\mathcal R'$. Form a bipartite
auxiliary graph with left labels $(v,u)$ and right labels $(v,x)$.
Join labels of each surviving record. Such a join projects to an edge
$ux$ of the original graph. At any occupied left label we may choose
the vertex of the next right label outside any prescribed set of at
most $b$ vertices. At any occupied right label we may choose the
next left vertex with the same freedom, since $u$ is internal in the
record. Moreover, at a right label $(v,x)$ we may choose a full
surviving path from $v$ to $x$ avoiding any prescribed set of at most
$b$ vertices internally. The two copies of a vertex as left and right
labels are always treated as the same vertex for avoidance purposes.

Put $q=k-h$. Choose any occupied label of a vertex $z$ on the right
if $q$ is even, and on the left otherwise. We build the $t$ paths
from $z$ to $v$ successively. For each path start at this label and
take $q$ auxiliary steps, avoiding $v,z$, all previously used internal
vertices, and all vertices already used on the current path. Every
step adds a fresh vertex. The final label is on the right, say $(v,x)$.
Choose a surviving $h$-edge path from $v$ to $x$ whose interior
avoids the vertices of the current auxiliary path and those of all
previously completed paths. The number of forbidden vertices in
each choice is at most $2tk+2$. Concatenating the projected auxiliary
path and the reversed $h$-edge path gives a simple $k$-edge path from
$z$ to $v$. If $q=0$ the final label is the starting label and $x=z$.
The same avoidance argument applies. The $t$ resulting paths have
pairwise disjoint interiors.

Finally, failure of the claimed extremal bound would give, by
near-regular reduction, a sequence with fixed $D$ and
$d^k/N\to\infty$, a contradiction.
\end{proof}

\paragraph{Scope of the rule.}
The endpoint estimates above use constants chosen in a strict order.
Pure exponent comparisons would lose the distinction between a large
constant fibre and a bounded obstruction. There is an immediate
extension to any fixed list of path lengths of the same parity and
minimum $k\ge2$. Use that minimum for the heavy-length split and
use twice the sum of the lengths plus two for $b$. The starting side
is common to all the auxiliary paths, so the same proof yields the
upper bound $O(n^{1+1/k})$ for their internally disjoint union with
common ends.

\section{What the path verifier needs}
The usual upper bound for $\Theta_{k,t}$ is the Faudree--Simonovits theorem. The elementary argument in this chapter gives a way to read the bound without using it as a black box. The \code{theta} rule checks the input after peeling. Components must use disjoint labels. Within each, the indicated internally disjoint paths must have common distinct endpoints, the same length $k\ge2$ and multiplicity at least two. Each edge is removed exactly once and the residual adjacency sets must be empty. For several components the smallest $k$ governs the common exponent, while the largest $k+1$ gives the maximum size of the recorded path factors.
\par\smallskip
% End chapters/fibres.tex
\partline{II\enspace Embedding arguments}
% Begin chapters/structural.tex
\chapter{Structural embeddings and theorem inputs}\label{ch:structural}
A certificate often specifies a finite inclusion in a graph family whose Turán bound is known. There are then two issues. One must check the direction of inclusion and verify every parameter in the cited theorem. We start with operations for which the argument can be given internally.

Let $F$ be a fixed bipartite graph with an edge and $f=|V(F)|$. Copies are injective ordinary subgraphs. In particular, edges may be added to a target when proving an upper bound. If $H\subseteq S$, then $\operatorname{ex}(n,H)\leq\operatorname{ex}(n,S)$. An exponent bound $b$ means that for every $\delta>0$ the extremal number is $O_{F,\delta}(n^{b+\delta})$.

The function \code{\_strip} removes specified vertices first, then repeatedly deletes a remaining vertex of degree at most one. Write $H$ for the resulting 2-core when no vertices were specified. An upper bound $b\geq1$ for a nonempty $H$ transfers to $F$. Indeed, delete vertices of degree less than $f$ from the host, losing at most $fn$ edges. If the remainder contains $H$, restore the peeled vertices of $F$ in reverse order. At each step at most one neighbor is already embedded and fewer than $f$ images are in use. An isolated request can be placed anywhere unused. In a bipartite host with a prescribed orientation, each shore of a nonempty remainder has at least $f$ points, so this argument also works with specified shores.

The order of a step is the largest vertex count of an individual primitive flag, including its roots. It need not equal the order of the target graph or the size of the largest configuration in the background theorem.

\section{Lifting at two opposite roots}

\term{Rule \code{compose}.} Delete opposite-shore vertices $x,y$ of $F$, then peel to obtain a connected nonempty 2-core $H$. For a child upper exponent $1\leq\beta<2$, the claimed exponent is

\displaymathline{T(\beta)=1+\frac{1}{3-\beta}.}

The roots need not be adjacent in $F$. The argument constructs an adjacent pair with every needed incidence.

\term{Degree reduction.} Fix $\beta<b<2$ so that $\operatorname{ex}(N,H)=O(N^b)$. Set $a=T(b)$. From a host containing at least one edge, choose a nonempty subgraph maximizing $m/N^a$, with $N$ vertices and $m$ edges. Write $D=m/N$. Let $S$ be the vertices of degree above $KD$, with $t=|S|\leq 2N/K$. Choose $K>4$. If $t>0$, keep $S$ and $t$ uniformly chosen other vertices. Each edge incident with $S$ survives with probability at least $t/N$. Maximality bounds the edges in this sample by $m(2t/N)^a$. Consequently at most $2^a(t/N)^{a-1}m$ edges meet $S$. This is at most $m/2$ for a fixed large $K$. Remove $S$ and take a bipartite subgraph $G$ with at least $m/4$ edges by a random cut. The maximum degree of $G$ is at most $KD$.

\term{Counting links.} If $D^2\leq C N$ for a sufficiently large fixed $C$, then $m=O(N^{3/2})=O(N^a)$. Otherwise the sum of pair codegrees on one side of $G$ equals the sum of $\binom{d(v)}2$ on the other. By convexity, padding with zero degrees to $N$ terms, this is $\Omega(ND^2)$. Applying the same discrete convexity to the at most $N^2$ codegrees gives $\Omega(D^4)$ four-cycles, since the padded average codegree exceeds two for large enough $C$.

For each edge $uv$ let $L_{uv}$ be the graph between $N_G(u)\setminus\{v\}$ and $N_G(v)\setminus\{u\}$. It has at most $2KD$ vertices. If it has more than $C' D^b$ edges for sufficiently large $C'$, pruning vertices of degree less than $f$ costs only $O_F(D)$ edges, and the remainder contains $H$. Since $H$ is connected and bipartite, choose which endpoint of $uv$ represents $x$ so that its two shores agree with the child image. Restore the removed vertices of $F-\{x,y\}$ as above. The two endpoints then complete a copy of $F$. Thus an $F$-free host satisfies

\displaymathline{4\,\#C_4(G)=\sum_{uv\in E(G)}e(L_{uv})=O(ND^{1+b}).}

The lower bound gives $D^{3-b}=O(N)$, hence $m=O(N^a)$. Maximality transfers this estimate to the original host. Taking $b\downarrow\beta$ proves the exponent claim.

\term{Replay.} In the composition check, \code{\_\allowbreak{}roots} checks the ordered shores, \code{\_\allowbreak{}core} checks connectivity, and \code{\_\allowbreak{}read} checks a contiguous ordering of the two shores, allowing a global interchange. The function \code{verify} checks the exact surviving set, peel and child matrix, reconstructs \code{child}, and applies \code{lift\_\allowbreak{}bound} using fractions. Each child factor acquires two roots by \code{atoms.\allowbreak{}lift}. Certifying this rule requires certifying that particular child, including nested children.

\term{Orientation detail for \code{link}.} The related \code{atoms.\allowbreak{}\_\allowbreak{}lifted} starts with a cycle, forest or one-sided degree bound after deleting all anchor pairs. A connected cycle permits a global reversal. A forest embeds in either prescribed orientation by the minimum-degree argument. The star bound works in a prescribed bipartite orientation even if the residual core is disconnected. In the dependent random choice proof below, choose the random set on the host shore receiving the bounded-degree side, and count common neighbors on the other shore. After adjoining a universal adjacent anchor pair and its incidences, the resulting augmented graph is connected. The successive applications of $T$ therefore have no conflicting orientation choices. An arbitrary disconnected child proved only for uncolored copies would need an extra argument. Indeed, two components may appear in opposite orientations in the same link. Switching the host endpoints reverses both at once. The connectedness test in \code{compose} and the prescribed-shore arguments in \code{link} address this problem in different ways.

\section{Joining two pieces}

\term{Rule \code{glue}.} Let $H,D$ be two connected pieces with $h=|V(H)|$. Their union covers the core, possibly after adding the designated common edge. There are no required edges between their two private vertex sets. Write $M_H=\operatorname{ex}(n,H)$ and $M_D=\operatorname{ex}(n,D)$. Work in a host $G$ avoiding their specified union.

\term{Edge intersection.} Suppose the pieces share exactly one edge and its two ends, and an automorphism of $D$ interchanges its ends. Call a host edge $e$ bad if a set $S_e$ of at most $h-2$ vertices outside its ends meets every copy of $D$ taking its designated edge to $e$. An empty family permits $S_e=\varnothing$. The subgraph of good edges avoids $H$, since otherwise the $h-2$ other vertices could be avoided by a copy of $D$ at the designated edge. Reverse its ends by the automorphism if necessary.

Independently sample each vertex with probability $1/2$. Retain bad edges whose endpoints were sampled and whose blocking sets were avoided. The retained subgraph is $D$-free, since the designated edge of a putative copy would have a blocking set disjoint from the entire copy. Each bad edge survives with probability at least $2^{-h}$. Therefore $e(G)\leq M_H+2^h M_D$.

\term{Vertex intersection.} Suppose the pieces share exactly one vertex and its orbit in $D$ is all of $V(D)$. Let $\mathcal D_v$ consist of the copies of $D$ rooted at $v$. Call $v$ bad if there is a set $S_v\subseteq V(G)\setminus\{v\}$ of size at most $h-1$ such that $S_v\cap V(D')\ne\varnothing$ for every $D'\in\mathcal D_v$. Fix one such set for each bad vertex and put $S_v=\varnothing$ at each good vertex. A copy of $H$ on good vertices would extend at its designated vertex $v$, since some member of $\mathcal D_v$ avoids the other $h-1$ vertices. Ignore the at most $(h-1)n$ edges $uv$ with $u\in S_v$ or $v\in S_u$. Sample each vertex independently with probability $1/2$, and retain each sampled vertex whose blocking set was avoided. Each nonignored edge remains with probability at least $2^{-2h}$. Any retained copy of $D$ consists solely of good vertices, since the designated vertex can be sent to any bad vertex of the copy by an automorphism. Among the retained edges, those joining two good vertices number at most $M_H$. The graph of the other edges avoids $D$ and contributes at most $M_D$. Consequently

\displaymathline{e(G)\leq(h-1)n+2^{2h}(M_H+M_D).}

Both cases yield the maximum of the two child exponents since each is at least one.

\term{Replay.} The function \code{gluing.\allowbreak{}verify} checks the two proper sets in \code{parts}, their union and intersection, absence of edges between private vertices, the optional edge completion and the connectivity of both local graphs. The function \code{part} rebuilds each matrix in its listed order. The function \code{\_\allowbreak{}auto} checks the entire adjacency relation of each displayed permutation. Exactly one piece supplies the end swap or a full list of images of the shared vertex. Both \code{parts[i].\allowbreak{}child} steps must pass review. The extra common factor is an edge with one or two roots, so the order is the maximum child order.

\section{Dependent random choice}

\term{Rule \code{drc}.} Suppose $F$ has shores $X,Y$. Let $1\le r\le\min(|X|,|Y|)$ be an integer such that at most $r$ vertices of $X$ have degree greater than $r$. Then $\operatorname{ex}(n,F)=O_F(n^{2-1/r})$.

For the proof, pass to a bipartite host with $m\geq Cn^{2-1/r}$ edges by taking a cut, absorbing its constant loss into the threshold. Designate its two shores $A,B$. Pad both to $n$ vertices by isolates. Choose a uniform $r$-set $S\subseteq A$ and let $U\subseteq B$ be its common neighborhood. Discrete convexity gives

\displaymathline{\mathbb E |U|=\frac{\sum_{v\in B}\binom{d(v)}r}{\binom nr}
\geq\frac{n\binom{\lfloor m/n\rfloor}r}{\binom nr}.}

Take $C$ sufficiently large that this exceeds $f+\binom fr$ for large $n$. This includes $r=1$. Each fixed $r$-set in $B$ having fewer than $f$ common neighbors lies in $U$ with probability at most $\binom fr/\binom nr$. The expected number of such bad sets in $U$ is at most $\binom fr$. Thus some $S$ allows removal of one point per surviving bad set while preserving at least $f$ points of $U$. Every subset of at most $r$ points of this remainder has at least $f$ common neighbors by extending it to an $r$-set, since the verifier imposes $r\leq f$.

Embed the exceptional vertices into $S$ and $Y$ in the cleaned set. Each remaining vertex of $X$ has at least $f$ potential images before excluding used vertices. The padding does not pose a problem. No isolated host vertex is needed for a positive-degree target vertex. Any isolated target vertices can instead be placed last on unused original vertices, in arbitrary shores for ordinary copies. For the oriented star application, the unpadded shores each have at least $f$ vertices after minimum-degree pruning or for sufficiently large $m/n$.

The function \code{drc.\allowbreak{}verify} checks the shore, $1\le r\le\min(|X|,|Y|)$, the full degree vector and precisely the exceptional labels even in the presence of isolated vertices. It returns the exponent $2-1/r$ and a star of order $r+1$. Minimality of $r$ is immaterial.

\section{Expansion in batches}

\term{Rule \code{growth}.} Fix a positive integer $r$ and partition $V(F)$ into nonempty same-shore batches $Y_1,\ldots,Y_k$. For each $i>1$, the union of all earlier neighbors of vertices of $Y_i$ is a nonempty subset $X_i$ of a single earlier batch $Y_{p(i)}$ and $|X_i|\leq r$. Then $\operatorname{ex}(n,F)=O_F(n^{2-1/r})$.

To invoke [GJN, Definition 1.8 and Theorem 1.9], take $t=\max(r,|Y_1|,\ldots,|Y_k|)$. Pad each batch to size $t$, add a disjoint initial set $Y_0=X_1$ of $r$ vertices and enlarge each $X_i$ for $i>1$ to $r$ members of its own parent batch. Add every edge from $X_i$ to $Y_i$. Each original edge is covered when its later endpoint is processed. This gives precisely an $(r,t)$-blownup tree in the cited definition. Overlaps of root sets in the same earlier batch are permitted.

For completeness, the archived counting argument can be written as follows. In a cut with $m\ge Cn^{2-1/r}$ edges make an auxiliary bipartite graph on the $r$-sets of each side, joining pairs that span a complete bipartite graph. For an $r$-set $U$, write $d(U)$ for its common-neighbor count in the cut and $w(U)=\binom{d(U)}r$ for its auxiliary degree. On one shore alone, convexity gives

\displaymathline{\sum_U d(U)=\sum_v\binom{d(v)}r
\ge n\binom{\lfloor m/n\rfloor}r
\ge c_r C^r n^r.}

Pad the list of $d(U)$ to $n^r$ terms with zeros. Convexity again gives total auxiliary degree $W\ge c'_r C^{r^2}n^r$ for sufficiently large $C,n$.

Put $T=t+|V(L)|$, where $L$ is the padded tree, and $\epsilon=1/(2\binom Tr)$. Write $B_0=\{U:d(U)<T\}$ and let $B_{j+1}$ be $B_0$ together with the sets having more than an $\epsilon$ fraction of their auxiliary neighbors in $B_j$. With $w(B)=\sum_{U\in B}w(U)$, counting the incident edges yields

\displaymathline{w(B_0)\le 2n^r\binom Tr,\qquad
w(B_{j+1})\le w(B_0)+\epsilon^{-1}w(B_j).}

The constants are fixed before $C$ is chosen, so $w(B_k)<W$. Start with an $r$-set outside $B_k$. Given a root group outside $B_j$ for $j\ge1$, a uniform $T$-set in its common neighborhood contains an expected number at most $\epsilon\binom Tr=1/2$ of $r$-sets in $B_{j-1}$. Choose a sample containing none. Even after deleting all previously used vertices, there are at least $t$ available points. They form the new batch, and every root group it can supply is outside $B_{j-1}$. The greatest depth is at most $k$, so this embeds all batches injectively.

For shores $X,Y$, \code{growth.\allowbreak{}\_\allowbreak{}added} requires $2\le r\le\min(|X|,|Y|)$ and checks the partition, the parent of each batch, the joint neighborhood condition and the added edges on actual vertices. The function \code{growth.\allowbreak{}verify} reconstructs a star of order $r+1$ and $2-1/r$. Checking earlier degrees separately without taking their union would be insufficient.

\section{Powers rooted at the leaves}

\term{Rule \code{power}.} Let $T$ be a tree with $q\ge3$ vertices, $e=q-1$ edges, $r$ leaves and $i=q-r$ internal vertices. Write $S$ for $p\ge2$ disjoint copies of $T$ with corresponding leaves identified. The input core must embed into $S$. By the initial reduction it suffices to check the displayed upper bound for $S$.

The function \code{powers.\allowbreak{}\_\allowbreak{}theory} verifies the tree by checking connectivity and edge count, verifies that the roots are exactly the leaves, and requires $2\le p\le64$. The function \code{powers.\allowbreak{}verify} checks the image of every surviving vertex. A shared leaf has label $(0,u)$ and an internal position has label $(j,u)$ with $1\le j\le p$. Pairs are distinct. Every required edge projects to an edge of $T$ and any two internal endpoints must occupy the same copy. Requiring every copy label to occur restricts discovery without weakening the proof.

The first four alternatives below justify $e\alpha\le e+r-1$, equivalently $\alpha\le2-i/e$, for exactly the stated families. The final alternative uses a different denominator. The order of the only primitive factor is $q$.

\begin{enumerate}
\item \term{\code{JQ-\allowbreak{}spider}.} For $r\ge3$ there is exactly one branching vertex. Its leaf distances, in increasing order, must be $b,k,\ldots,k$ with $1\le b\le k$. For $r=2$ the base is a path, split into legs of lengths $\lfloor e/2\rfloor,\lceil e/2\rceil$. With $s=r$ and $t=p$, [JQ, Definition 1.14 and Theorem 1.15] gives the exponent $1+(r-1)/((r-1)k+b)$. Its denominator is exactly $e$.
\item \term{\code{JMY-\allowbreak{}double-\allowbreak{}star}.} There are exactly two internal vertices, necessarily adjacent, each with $s$ leaves, and $p\ge s\ge2$. The $p$ copies of the central edge form a matching. The two sets of shared leaves can be joined by an extra $s$-matching so that the resulting graph is $H_{s,p}$ of [JMY, Section 1.2]. Theorem 1.6 gives $2-2/(2s+1)$, and subgraph monotonicity gives the same bound for $S$.
\item \term{\code{CJ-\allowbreak{}height-\allowbreak{}two}.} The internal vertices induce a star with $t\ge1$ arms. Its center has $h$ additional leaves and each outer internal vertex has $s\ge1$ leaves. The parameters in [CJ] are $(r_{\rm paper},s_{\rm paper},s_0,t_{\rm paper})=(t,s,h,p)$. When $h=0$, Theorem 1.5 applies for $t\ge s+2$. When $h\ge1$, Theorem 3.1 applies for $s\ge h-1$ and $t\ge s-h+1$. Both give $2-(t+1)/(ts+t+h)$, as $i=t+1$ and $e=ts+t+h$. The test considers both possible centers if the internal tree is a single edge.
\item \term{\code{KKL-\allowbreak{}comb4}.} The four internal vertices induce a connected tree of maximum degree two and hence a path. Each carries exactly one leaf. This is $T_{4,7}$ with its prescribed four roots in [KKL, Appendix A, Proposition A.1], which gives $10/7$ for every copy number.
\item \term{\code{GJN-\allowbreak{}tree-\allowbreak{}blowup}.} For every allowed $T$, embed $S$ into the ordinary $p$-fold blow-up $T[p]$ by selecting clone $j$ for each internal position in copy $j$ and a single fixed clone for each shared leaf. Theorem 1.6 of [GJN] gives $\alpha\le2-1/p$. No balancedness assumption enters this alternative.
\end{enumerate}

The implementation picks the smallest available rational bound and recomputes its theorem identifier, parameters and coefficients. The density formula $2-i/e$ has no general approval for other trees.

\section{Additional common path}

\term{Rule \code{rootpath}.} The verifier constructs the paths $x u_j v_j y$ for $1\le j\le p$, forming $\theta_{3,p}$. The shore containing $x$ is $\{x,v_1,\ldots,v_p\}$. The new point $z$ joins $x$ via $w_0$ and each $v_j$ via $w_j$, all the intermediate vertices distinct and new. This is exactly $L_3(\theta_{3,p})$ of [JMY, Section 5, Theorem 5.2]. Its exponent is at most $7/5$ for every $p\ge2$.

In \code{rootpath.\allowbreak{}\_\allowbreak{}host} these are the only template edges. The function \code{rootpath.\allowbreak{}verify} checks $p$, the surviving labels and peel, the injection, each edge of the core, the theorem label \code{JMY-\allowbreak{}L3} and the integer coefficients $5,7$. Requiring every $v_j$ to be used is harmless. The factors consist of a six-vertex rooted tree and a three-vertex path, hence order six. This citation does not cover arbitrary path lengths or arbitrary additional identifications.
% End chapters/structural.tex
% Begin chapters/joint.tex
\chapter{Gluing copies of a weighted support}\label{ch:joint}
The hexagonal prism can be covered by two overlapping pieces. A large number of embeddings of the first piece is useless if they all require the same private vertex. The \code{joint} rule controls the largest such concentration after the shared labels have been fixed. Throughout this chapter take the host from Proposition~\ref{prop:regular} with $A=512$ and $d/\sqrt N\to\infty$. For an endpoint bound we argue by contradiction with $e(G_{\mathrm{initial}})/n^b$ unbounded, taking $b=2-1/K$ as determined below. Thus $C\to\infty$ in that proposition.

\section{The common weighted support}
Write $\cc(a,b)=|\Nbr_G(a)\cap\Nbr_G(b)|$ for codegree, allowing $a=b$ in preliminary counts. The support consists of $r\ge1$ core blocks $K_{2,h}$ with $h\ge2$, followed by optional arm squares. In each block name its two distinguished slots $y,z$ and its $h$ common-neighbour slots witnesses. The weight of a placement is the product of its block weights. Each block contributes $\cc(y,z)^{1-h}$, evaluated at the images. After the first, each block meets the previous union in exactly one edge.

An arm $(x,y,z,a,b')$ requires an existing block with pair $y,z$ and witness $x$. Two fresh slots $a,b'$ give edges $ya,ab',b'x$, completing the square on $xy$, of weight $1/\cc(x,a)$. All central $x$ slots lie on the same shore. Require
\[
                  \cc(x,a)\ge \cc(y,z)\ge \cc(b',z).
\]
Let $L$ count all blocks including arms, and $m$ count reciprocal factors with multiplicity. There are $2+L+m$ slots. A fork is an alternative comparison with no arms, treated in the next section.

\subsection{Mass lemma}
For a sufficiently small fixed $\gamma>0$ and large $C$, injective maps obeying all required comparisons, with each denominator codegree at least $T=\gamma d^2/N$, have total weight $W\gtrsim Nd^{L+1}$. We first allow coincidences.

\term{Uniform upper marginals.} From one prescribed block edge, choose the other pair endpoint in at most $Ad$ ways. The remaining $h-1$ witness sums cancel the denominator. Connect each block to an earlier block owning its attachment edge. When a new block contains an old slot, its parent contains that slot as part of the attachment edge. Induction therefore shows that the blocks using any one slot form a subtree. Each tree edge has precisely its two common slots, so rerooting preserves the one-edge attachment property. The weight of $s$ blocks at any fixed support edge image is at most $(Ad)^s$. Fixing the pair and one witness in one block gives $(Ad)^{s-1}$.

\term{Uniform lower bound.} Fix any edge set $J\subset E(G)$ with $|J|\ge Nd/4$. For $J'\subset J$ of size at least $\lambda Nd$, put $c'=\cc_{J'}$ and $c=\cc_G$. With the pair on either prescribed shore, Hölder gives
\[
 \sum_{y,z:c>0}\frac{(c')^h}{c^{h-1}}
 \ge\frac{(\sum c')^h}{(\sum c)^{h-1}}
 \ge \lambda^{2h}A^{-2(h-1)}Nd^2 .
\]
Indeed $\sum c'\ge |J'|^2/N$ and $\sum c\le NA^2d^2$. All denominators are measured in $G$. For any fixed edge role, fewer than $\lambda Nd$ images in $J$ have extension mass in $J$ below $c_\lambda d$, where $c_\lambda=\lambda^{2h}A^{-2(h-1)}/(2A)$. Otherwise use these exceptional edges as $J'$ and sum by that role.

\par\smallskip

\section{Comparisons and injectivity}
If $s$ core blocks have mass $\ge a_sNd^{s+1}$ in $J$, choose $\lambda\le a_s/(2A^s)$. Exceptional attachment edges lose at most $\lambda Nd(Ad)^s$. Extension therefore permits $a_{s+1}=a_sc_\lambda/2$. The preceding Hölder estimate starts the induction. These constants are uniform over $J$.

\subsection{The two arm comparisons}
For $xy$ let $p_{xy}$ be the entry of rank $\lceil\epsilon\deg(y)\rceil$ in the decreasing list of $\cc(x,a)$ for $a\in\Nbr_G(y)$. Choose the common orientation of the host shores so that $J=\{xy:p_{xy}\ge p_{yx}\}$ contains at least half the edges. Reversing the orientation reverses the inequality.

For each arm discard cores with $\cc(y,z)>p_{yx}$. At most $\epsilon Ad$ choices of $z$ per $xy$ cause this, hence the fixed-triple bound loses $O(\epsilon Nd^{r+1})$ per arm. Fix $\epsilon$ small. There are at least $\epsilon d$ choices of $a$ with $\cc(x,a)\ge p_{xy}$. Initially summing all $b'\in\Nbr_G(x)\cap\Nbr_G(a)$ cancels the reciprocal.

Fix $x,a,z$ and sort the common neighbours of $x,a$ by $\cc(\cdot,z)$ in increasing order. Fewer than $\delta\cc(x,a)$ choices of $y$ have fewer than $\delta\cc(x,a)$ allowed partners $b'$ with $\cc(b',z)\le\cc(y,z)$, including ties. Discard these bad choices. Before the other arms the loss is bounded by
\[
 (Ad)^{r-1}\delta\sum_{x,a}\cc(x,a)\deg(x)=O(\delta Nd^{r+2}).
\]
Each other arm costs at most $Ad$. Fix $\delta$ small after $\epsilon$, then restrict all $b'$ independently, retaining at least a $\delta$ fraction per arm. This proves the unscreened lower bound.

\subsection{Fork case and last deletions}
With no arms, a nonempty fork is allowed only if its source $\cc(L',B)$ occurs in the denominator list and a valid insertion order exists. The fork uses exactly $OL',OM,OB,MC'$ on its five seed slots. Use medians $m_{xy}$ in the same lists. Orient to have $m_{xy}\le m_{yx}$ on at least half the edges directed from the shore of $O$. Choose two such edges $OL',OM$ with $m_{OL'}\ge m_{OM}$. Cauchy--Schwarz and interchanging the two tips give $\gtrsim Nd^2$ triples. At least half the choices at each of $O,M$ give
\[
 \cc(L',B)\ge m_{L'O}\ge m_{OL'}\ge m_{OM}\ge\cc(O,C').
\]
The seed has mass $\gtrsim Nd^4$. In the checked order each slot has one or two earlier neighbours. Two earlier neighbours have a previous common witness, so summing over all their common neighbours cancels one listed reciprocal. All $m$ factors are used. The other $L-3$ insertions each contribute at least $d$.

Reroot at a block with small denominator. Its mass is at most $N^2T$ by summing its witnesses. Other blocks cost at most $Ad$ each. This costs $O(\gamma Nd^{L+1})$ by the marginal bound. Take $\gamma$ small. It remains to remove coincidences. For this upper estimate drop all comparisons but keep the lower cutoff $T$. Start by exposing a fixed edge of the first block in at most $NAd$ ways. Its ends are distinct. The first block now has the same exposure rule as each later block with a given attachment edge.

Expose the other pair endpoint and then the $h-1$ remaining witnesses. If this endpoint must equal a particular earlier image, its $Ad$ choices drop to at most one. If a witness must equal an earlier image, including one just exposed in the same block, the witness sum for fixed pair codegree $c\ge T$ is at most
\[
                        c^{h-2}c^{1-h}=1/c\le1/T .
\]
The other blocks still have the uniform upper bound $Ad$ each. Every coincidence is detected when the later of its two slots is exposed. Summing over the fixed list of slot pairs loses $O(Nd^{L+1}(1/d+1/T))$. Now $T\ge\gamma C^2/16$. Large $C$ proves the mass lemma.

\section{Projection bounds and gluing}
A certificate covers the peeled target with copies of the same support. Each new copy meets the preceding union exactly in the labels at its root slots $R$, with those labels occupying the same slots in a designated parent. Fix the screened family of original mass $W$. For each root set and each private slot $i$ control the load
\[
 B_{R,i}=\sum_\rho\max_v W(\phi|_R=\rho,\ \phi(i)=v).
\]

\subsection{What the elimination order justifies}
Replace each used reciprocal by an authorized larger reciprocal via the comparisons already imposed. Replace each unused one by $1/T$. For a slot $w$ paid for by a pair $a,b$ still present at that step, retain the kernel
\[
 P(w\mid a,b)=\frac{\one_{\{w\sim a,\ w\sim b\}}}{\cc(a,b)}
 \quad\text{with value zero when }\cc(a,b)=0.
\]
Its sum over $w$ is at most one. A degree step retains the indicator of adjacency to one later slot and sums to at most $Ad$. A free step costs $N$. Their product times the unused factors dominates the original weight pointwise, including outside its support. No reciprocal is used twice, even if its numerical value coincides with another one. Later kernels never depend on an eliminated slot.

The \emph{pin} is the slot $i$ whose image is optimized in the definition of $B_{R,i}$. The marker in the order specifies when this optimization is performed. Before dropping the pin, only private variables may be summed. At the marker, remaining private sums can be moved outside the maximum by $\max_v\sum_s f(v,s)\le\sum_s\max_v f(v,s)$. No later kernel depends on $v$. Thus dropping the pin costs one, even in delayed orders. If $u$ steps are free and $\ell$ factors unused, the degree steps number $2+L+m-1-u-(m-\ell)$. Hence
\[
 B_{R,i}\lesssim N^u d^{L+1-u+\ell}T^{-\ell},
 \qquad B_{R,i}/W\lesssim N^{-1}(N/d)^{u+\ell}.
\]

\subsection{A closed form for the recorded linear program}
Put $K=\max(\{2\}\cup\{u+\ell\text{ over all orders}\})$. The rows require $\eta\le\theta_j$, $\eta+\theta_j\le1$ and $u\eta+\sum_{\rm unused}\theta_j\le1$. There is at least one factor. These imply $\eta\le 1/K$, and taking every variable equal to $1/K$ attains it. The last slot after the pin must be free, since the root set is nonempty and no later slot is available. Thus $1\le j=u+\ell\le K$. At $b=2-1/K$ the estimated ratio is at most a fixed multiple of
\[
              N^{-1}(N/d)^j\le(4/C)^j N^{j/K-1}.
\]
This tends to zero even when $j=K$, where the power of $N$ alone gives no saving. The screening constants were fixed before letting $C$ grow.

\term{Simultaneous deletion.} For $f=|V(F)|$, delete a nonempty fibre $(R,\rho)$ when its current mass is at most $f\sum_{i\notin R}\max_v W(\rho,i=v)$, using original loads. Each fibre is charged once, so loss is at most $f\sum B_{R,i}<W$. Follow the cover from a surviving copy. The already embedded parent supplies the required fibre, since its restriction has exactly the same slot labels. All cover labels belong to the target, so at most $f$ host vertices have been used. All collisions with old images cost at most the threshold, leaving a fresh extension. Restore the peeled slots. Thus $\ex(n,F)=O_F(n^{2-1/K})$ for the fixed proof.

\par\smallskip

\section{The hexagonal prism}
The matrix rows are \code{110001/111000/011100/001110/000111/100011}. Row labels run from $0$ to $5$ and column labels from $6$ to $11$. The support consists of the square with pair $(0,1)$ and witnesses $(6,7)$, and two arms $(6,0,1,11,5)$ and $(7,1,0,8,2)$. Thus $L=3$, $m=3$ and $W\gtrsim Nd^4$.

\begin{center}
\begin{tikzpicture}[x=1.15cm,y=1.22cm,every node/.style={font=\small\sffamily}]
\foreach \i/\a/\b in {0/5/11,1/6/0,2/1/7,3/8/2,4/3/9,5/10/4}{
 \coordinate (U\i) at (\i,1);\coordinate (V\i) at (\i,0);
 \draw[muted,thick] (U\i)--(V\i);
}
\foreach \i/\j in {0/1,1/2,2/3}{
\draw[accent,very thick] (U\i)--(U\j) (V\i)--(V\j);}
\foreach \i/\j in {3/4,4/5}{
\draw[warm,very thick] (U\i)--(U\j) (V\i)--(V\j);}
\draw[warm,thick] (U5) .. controls (5.55,1.9) and (-.55,1.9) .. (U0);
\draw[warm,thick] (V5) .. controls (5.55,-.9) and (-.55,-.9) .. (V0);
\foreach \i/\a/\b in {0/5/11,1/6/0,2/1/7,3/8/2,4/3/9,5/10/4}{
 \foreach \u/\v in {U/\a,V/\b}{
  \node[circle,draw=ink,fill=white,inner sep=1pt,minimum size=6mm] at (\u\i) {\v};
 }}
\foreach \i in {0,3}{\foreach \u in {U,V}{\draw[accent,line width=.85pt] (\u\i) circle (3.7mm);}}
\end{tikzpicture}

{\small\color{muted}The circled pairs of slots give the two shared edges. The other edges of the first and second supports are shown in green and brown along the two rails.}
\end{center}
The first image in slot order is $(0,1,2,5,6,7,8,11)$ and the second is $(4,3,2,5,10,9,8,11)$. They agree at $R=\{2,5,8,11\}$. Each support has ten edges. The two common edges leave $10+10-2=18$ edges, exactly the required set.

The factors numbered $0,1,2$ are reciprocals of $\cc(0,1),\cc(6,11),\cc(7,8)$, respectively. Write $w[j;a,b]$ for summing $w$ against pair $a,b$ using factor $j$.

\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}crrr@{}}
\toprule
Pin & First sum & Second sum & Third sum\\ \midrule
$0$ & $6[0;0,1]$ & $1[2;7,8]$ & $7[1;0,2]$\\
$1$ & $7[0;0,1]$ & $0[1;6,11]$ & $6[2;1,5]$\\
$6$ & $1[2;7,8]$ & $7[0;0,2]$ & $0[1;6,11]$\\
$7$ & $0[1;6,11]$ & $6[0;1,5]$ & $1[2;7,8]$\\
\bottomrule
\end{tabular*}
\end{center}
For instance $\cc(6,11)\ge\cc(0,1)\ge\cc(0,2)$ authorizes the last sum with pin $0$. For pin $1$, the first sum may instead use $7[0;0,2]$ by the same chain. Both implementations accept this alternative. Drop the pin. Sum $2,5$ against $8,11$ and then $8,11$ freely. Each row gives $u=2$, $\ell=0$, so the ratio is $O(N/d^2)$ and $K=2$.

For the reverse bound, the target contains a square. For prime $q$, take the incidence graph on $q^2$ points and $q^2$ lines $y=ax+b$ over $\mathbb F_q$. Two points lie on at most one such line, so it has no square and has $q^3$ edges. Hence $\alpha(C_6\mathbin{\Box}K_2)=3/2$.

\par\smallskip
% End chapters/joint.tex
% Begin chapters/local.tex
\chapter{Two anchors and a walk in a link}\label{ch:local}
The \code{local} rule puts part of the target into the link across an edge. Some vertices are set aside. A cycle in the link is useful only if one can still choose images for those vertices. We first construct links with enough room on both shores and then study the walks in them.

\section{Cleaning both sides of a link}
We first reproduce the dyadic proof used for the exponent.
For $d\ge N^{1/2+\epsilon}$ with fixed $\epsilon>0$, a constant
number of intervals of ratio $d^2/N$ covers the relevant scales.
Lemma~\ref{pr:projclean} then gives $D\gtrsim J/(Nd^2)$ and
$B=O(N/d)$ with the level-zero marks precisely the light wedges.
The walk estimates work with either cleaning.

Use the host of Proposition~\ref{prop:regular} with $d\ge N^{1/2+\epsilon}$, $\epsilon>0$ fixed. A distinct same-shore pair is \emph{light} if it has fewer than $K_0>|V(F)|$ common neighbours in the original $G$, and \emph{rich} otherwise. All richness tests refer to $G$ throughout.

\subsection{First deletion and choice of squares}
For each directed edge $uy$, count the light partners of $u$ in $\Nbr_G(y)$. The sum is $O_{K_0}(N^2)$ by first choosing an ordered light pair and then its common neighbour. Delete an edge if either directed count exceeds
\[
                         B=(N/d)\log N .
\]
This costs $O_{K_0}(N^2/B)=o(Nd)$ edges. In the remaining graph let $h$ denote codegree. Let $J$ count ordered squares $(x,u,y,v)$ with $x,u$ on the first shore. On either shore,
\[
 \sum_{x\ne u}h(x,u)=\Theta(Nd^2),\qquad
 J=\sum_{x\ne u}h(x,u)(h(x,u)-1)\gtrsim d^4 .
\]
The first estimate follows by summing $\deg(w)(\deg(w)-1)$ and using the surviving edge count and maximum degree. The second follows by Cauchy--Schwarz since $Nd^2=o(d^4)$. Thus $\sum_{x\ne u} h(x,u)^2=O(J)$.

Choose dyadic ranges $[X,2X)$ for $h(x,u)$ and $[Y,2Y)$ for $h(y,v)$ carrying $M\gtrsim J/\log^2 N$ squares. Since $M\le 2X\sum h(x,u)$ and similarly for $Y$, both $X,Y\gtrsim M/(Nd^2)$. At each edge $xy$ form the bipartite link with edges $uv$ of selected squares. Vertices exclude the two roots. Counting separately over links and omitting isolates, the number of row vertices is at most $\sum_{h\ge X}h\lesssim J/X$, since $y$ must be a common neighbour of $x,u$. The column count is $O(J/Y)$.

\subsection{Thinning the links}
A wedge $u,v,u'$ with light tips has fewer than $K_0$ choices each for $y,v$ given the tips, then fewer than $2Y$ choices for $x$. The total is $O_{K_0}(N^2Y)$. Opposite wedges cost $O_{K_0}(N^2X)$. Retain rows and columns independently with probabilities
\[
 p=\min(1,cM/(N^2Y)),\qquad q=\min(1,cM/(N^2X)).
\]
Delete an edge of every surviving bad wedge. Expected loss is at most a constant times $p^2qN^2Y+pq^2N^2X$, hence at most $pqM/2$ for small $c>0$. For $\lambda$ a small multiple of $pqM/(pJ/X+qJ/Y)$ the expected surviving edge count minus $\lambda$ times the vertex count is positive. Some realization has a link with positive difference. This inference uses the sum of the differences over links. The two expectations need not be attained separately, and no degree concentration in the thinned links is assumed.

\section{Recovery of the target}
In that link iteratively remove degrees below $\lambda$. The positive difference persists. Write $D$ for the resulting minimum degree. With $d^2\ge N$ we have
\[
 D\gtrsim \frac M J\min(qX,pY)
 \gtrsim\frac{M^2}{JNd^2}\gtrsim\frac{d^2}{N\log^4 N}.
\]
Indeed $qX=\min(X,cM/N^2)$, and both entries are $\gtrsim M/(Nd^2)$, as for $pY$. Each shore of this link has at most $Ad$ vertices because it lies in the neighbourhood of a root. Every vertex has at most $B$ light partners there by the first deletion. Any pair sharing a neighbour in the link is rich. A vertex and the root on its shore share at least $D$ neighbours in $G$.

\subsection{Which graph is forbidden inside the link?}
Place the two target anchors on the root edge. This works even when the target omits that edge. Every link vertex is adjacent to the opposite root. The postponed set $P$ must be independent, disjoint from the anchors and consist of degree-two vertices. Let $L$ be the target without $P$ and the anchors. Each $z\in P$ asks that its two neighbours form a rich pair, so that it can be inserted later while avoiding all used images. A pair involving a root or sharing a neighbour in $L$ is automatically rich. All other pairs are called distant.

\term{Plain mode.} With no distant demands use $H$, the 2-core of $L$. From an embedding of $H$ restore deleted vertices in reverse peeling order. At each step at most one neighbour in $L$ is already placed. There are at least $D$ choices before excluding old images.

\term{Greedy mode.} If $L$ has nonempty core $H$ and distant demands, every such pair must have a peeled endpoint. Consequently the second endpoint is placed during restoration, even if the two endpoints are both peeled. On placing the second endpoint avoid at most $B$ light partners per demand. This works when $D/B\to\infty$. The extra condition $d\ge N^{2/3+\epsilon}$ suffices since $D/B\gtrsim d^3/(N^2\log^5N)$. The checker enforces this extra threshold.

\term{Forest and stationary modes.} If $L$ is a forest with distant demands, add one postponed centre per distinct distant pair. Take $H$ to be the 2-core of this enlarged graph. A copy of $H$ extends greedily to the enlargement. Its new wedges guarantee richness even for duplicate demands. Discard temporary centres and insert all postponed vertices using $G$. An empty $H$ suffices immediately. In every mode, insert the postponed vertices one at a time. Fewer than $|V(F)|$ images are forbidden, and no two of these vertices need to be adjacent. When $L$ is a forest and the enlargement has nonempty core, the stationary argument below applies.

Thus, in an $F$-free host in the stated range, a nonempty $H$ is absent with either \emph{global} assignment of its two shores. Swapping the two anchors gives the second assignment. No independent flips of different components are needed.

\par\smallskip

\section{Why the fan witnesses work}
For each $2\le j\le k$ the record gives a shore-preserving injection of the same $H$ into a fan. From a centre grow $t$ disjoint arms of length $a$ and $t$ of length $j-a$, with $1\le a<j$. For every pair of tips of opposite types add $p'$ internally fresh paths of length $j$. All interiors are mutually disjoint and avoid the arms. Write
\[
 v_j=1+tj+t^2p'(j-1),\qquad
 h_1=1,\qquad h_j=v_j\sum_{i=1}^{j-1}h_i h_{j-i}.
\]
The parameters may vary by stage. Stage $j$ bounds the number of admissible paths through a given vertex using the already established bounds for strictly shorter lengths. A witness for length $k$ alone does not justify this recursion. The replay requires exactly $k-1$ stages, and checks a witness for each $j$ in order. For a nonempty core the ordinary path test requires $k\ge2$. A stationary test may use $k=1$.

\subsection{Controlling intersections}
Edges are good. A simple $j$-path is admissible if every proper nonempty segment is good. An ordered pair is heavy at length $j$ if more than $h_j$ admissible paths join it. An admissible path is good when its endpoints are not heavy. At fixed endpoints at most $h_j$ good $j$-paths exist. Splitting at the position $i$ of a specified internal vertex bounds its contribution by $h_i h_{j-i}$, and the total through that vertex by $h_j/v_j$.

If all arms are disjoint outside the centre and all cross pairs are heavy, choose the required bridges successively. At most $v_j$ previously used images each rule out at most $h_j/v_j$ bridges by internal intersection. Strict heaviness leaves a choice. This would embed the fan, hence $H$, a contradiction. The two possible global assignments established in the recovery argument above allow the same witness to serve a walk starting on either shore.

\subsection{A quantitative probability bound}
Start on either prescribed shore with probability proportional to degree and move to uniform neighbours. At time $a$ the law is again proportional to degree on its shore. Conditional on this centre, the two arms of the walk are independent walks away from it, by reversibility. Let $r_j$ be the probability that a $j$-walk has heavy endpoints. Sample $t$ independent arms of each type. For the conditional tip laws and heavy indicator $f$, Jensen twice gives
\[
 \EE_{x_1,\ldots,x_t}\Big(\EE_y\prod_i f(x_i,y)\Big)^t
 \ge\Big(\EE_y(\EE_x f(x,y))^t\Big)^t
 \ge(\EE_{x,y} f(x,y))^{t^2}.
\]
Average over the centre and use convexity once more. All cross pairs are heavy with probability at least $r_j^{t^2}$. Such a sample needs a collision in the arms. The $tj$ new images each have at least $D$ options, giving
\[
                 r_j^{t^2}\le (tj)(tj+1)/(2D).
\]
\par\smallskip

\section{Stationarity and the exponent}
Use the larger of the two starting-shore bounds for $r_j$. If a simple path has no heavy segment then it is good, by induction on length. A stationary $k$-walk is bad with probability at most
\[
  e_k=\frac{k(k+1)}{2D}+\sum_{j=2}^k(k-j+1)r_j=o(1).
\]
The first term bounds collisions. On the other hand, for each \emph{specified} starting vertex the probability of being good and ending at a specified vertex is at most $h_k/D^k$. This follows by counting good paths and bounding each path probability by $D^{-k}$. The general bound $e_k$ averages over starts. Proposition~\ref{pr:uniform} gives a bound from each start for three particular cores when $k=3$.

\subsection{Ordinary and stationary tests}
For an ordinary test there are at most $Ad$ endpoints. Thus $1-e_k\le Adh_k/D^k$ and $D^k\lesssim d$.

For the stationary test, $L$ is a forest. Every distant pair has distance at least $k$ in $L$, with infinity allowed. The distance is measured before adding the temporary centres. In the original search the starting cap is six. For each pair the procedure tests distances strictly below the current cap and lowers it at the first success. Thus the final cap is the smaller of six and the minimum of these distances. Six is an implementation limit of this test. Join components in a tree pattern by fresh paths of lengths $k$ or $k+1$ consistent with the shores. Distances inside each component are unchanged. Sample the resulting tree $\Tr$ from a root proportional to degree on its prescribed shore and grow each child independently given its parent. If the link has $m_0$ edges, any specific shore-preserving homomorphism $\phi$ has probability
\[
     \frac{1}{m_0}\prod_{v\in V(\Tr)}
             \deg(\phi(v))^{\,1-\deg_{\Tr}(v)}.
\]
This follows by multiplying the root law and all transition probabilities. It is independent of the root. Consequently every directed path has the stationary walk law.

For one demand reroot at its first endpoint. Expose the path up to its last $k$ steps, writing $\mathcal F$ for this prefix information. The light endpoint set $S$ is now fixed and $|S|\le B$. For suffix endpoint $Z$ and suffix goodness $E$ we have $\Prb(E\cap\{Z\in S\}\mid\mathcal F)\le Bh_k/D^k$. Average over prefixes and add the unconditional bound $e_k$ for a bad suffix. Conditioning also on $E$ can invalidate the bound (Example~\ref{pr:trap}). A one-edge suffix is always good. With $s$ demands the failure probability, including collisions, is at most
\[
     O_F(1/D)+s e_k+sBh_k/D^k.
\]
If $D^k>2sBh_k$ this is less than one for large $N$. A successful tree gives $L$ and all demands, hence $F$. Thus $D^k\lesssim B$ in an $F$-free host, including $k=1$.

\subsection{Elimination}
With dyadic cleaning, ordinary tests give $d^{2k-1}\lesssim N^k\log^{4k}N$. Stationary tests give $d^{2k+1}\lesssim N^{k+1}\log^{4k+1}N$. The degree exponents are $k/(2k-1)$ and $(k+1)/(2k+1)$, respectively. For greedy recovery take the maximum of the ordinary exponent and $2/3$. An empty final test graph $H$ gives $1/2$. A forest $L$ may still have nonempty $H$ after adding the temporary centres. Add one in all cases for the edge exponent, using Proposition~\ref{prop:regular} to absorb logarithms. These arguments establish upper bounds on $\alpha(F)$. The logarithmic estimates alone do not give $\ex(n,F)=O(n^b)$ at the endpoint.

\section{Two uses of a six-cycle}
\subsection{A recorded stationary step}
The main case \code{g44\_11\_06} uses rows \code{0011/1101/1101/1110}. The anchors are $(1,4)$ and the postponed vertex is $0$. After removing them, the remaining graph is the path $6,3,5,2,7$. The demand $(6,7)$ is at distance four. Restoring $0$ as its centre makes the closure a six-cycle.

\begin{center}
\begin{tikzpicture}[x=1.06cm,y=.85cm,every node/.style={font=\small\sffamily}]
\foreach \i/\v in {0/6,1/3,2/5,3/2,4/7}{
   \node[circle,draw=ink,minimum size=5.5mm] (a\i) at (\i,0) {\v};}
\foreach \i/\j in {0/1,1/2,2/3,3/4}{\draw[accent,very thick] (a\i)--(a\j);}
\node[circle,draw=warm,minimum size=5.5mm,text=warm] (z) at (2,1.25){0};
\draw[warm,dashed,thick] (a0)--(z)--(a4);
\node[text=muted,align=left,anchor=west] at (4.7,.59) {Solid edges form the forest.\\Dashed edges close the demand.};
\end{tikzpicture}
\end{center}
The stage witnesses map the core labels $(0,2,3,5,6,7)$ into the indexed fans of the previous fan construction. Number the centre first, then the arms of each type, then the internal vertices of the bridges in lexicographic tip order. The following injections may be checked directly.
\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}cccccl@{}}
\toprule
$j$ & $(a,t,p')$ & $v_j$ & $h_j/v_j$ & $h_j$ & Image in label order\\\midrule
$2$ & $(1,2,1)$ & 9 & 1 & 9 & $(1,2,3,7,5,0)$\\
$3$ & $(1,1,1)$ & 6 & 18 & 108 & $(1,2,5,3,4,0)$\\
\bottomrule
\end{tabular*}
\end{center}
Here $h_3=6(h_1h_2+h_2h_1)=108$. The path test uses $k=3\le4$, so absence gives $D^3\lesssim B$, or $d^7\lesssim N^4\log^{13}N$. The step proves $\alpha(F)\le11/7$. Its order is six. The anchored walk has six slots and the demand flag five.

\subsection{A synthetic control where the greedy gate matters}
For rows \code{11110/11101/10110/11010/10001}, take anchors $(0,5)$ and postpone vertex $9$. The pair $(1,4)$ is distant. Peeling vertex $4$ leaves a six-cycle on labels $(1,2,3,6,7,8)$. This cycle is already present before adding any demand centre.

For $k=3$ the ordinary path inequality alone suggests degree exponent $3/5$. But in restoring $4$, the demand with $1$ may forbid $B$ choices. At $d=N^{3/5}$ the lower estimate on $D$ is only of order $N^{1/5}/\log^4N$, whereas $B=N^{2/5}\log N$. A power margin above $N^{2/3}$ suffices here. With weighted cleaning, $d/N^{2/3}\to\infty$ suffices since $B/D=O(N^2/d^3)$. Its certified upper bound is therefore $1+\max(3/5,2/3)=5/3$. This test makes no claim about the true optimal exponent of the example.
% End chapters/local.tex
\partline{III\enspace Generating inequalities}
% Begin chapters/walks.tex
\chapter{Walks, subdivisions and unequal arms}\label{ch:walks}
For each generator we describe the finite object certifying the inequality. A walk, a folded support and a filtered tuple give different explanations for the positive terms in a calculation. The proofs also identify where previous graph theorems enter.

This chapter and the next cover the seven rule tags \code{moment}, \code{shadow}, \code{generator}, \code{asymmetric}, \code{collision}, \code{multi} and \code{book} in the original size-based certificate format. All seven have a mathematical justification for their exponent bounds under the checks below. These names identify the corresponding rules in the verifier. The active rules do not accept additional user-supplied inequalities. In particular, identities from quotient or Gram routines with external premises are insufficient on their own.

The target $F$ is a finite simple bipartite graph with an edge. Let $F_0$ be its 2-core after removing vertices of degree at most one. An empty core is already covered by the forest argument, even when a replay allows an empty injection. In what follows assume $F_0$ is nonempty. If the core lies in a fixed support $J$, every $F_0$-free graph is $J$-free. To transfer any bound for $F_0$ to $F$, delete host vertices of degree less than $|V(F)|$ until no such vertices remain, at a cost of at most $|V(F)|n$ edges. A copy of $F_0$ in the remaining graph extends in reverse peeling order. Each step needs at most one previously placed neighbour and avoids fewer than $|V(F)|$ vertices. The same argument handles isolated vertices. Every bound below has exponent greater than one.

Quantities hidden by $\lesssim$ may depend on the fixed graph and certificate. A count is labelled unless otherwise stated. Host graphs are simple. For positive counts, multiplication becomes addition after taking logarithms to base $N$, and a fixed multiplicative constant contributes $O(1/\log N)$. The certificate column \code{n} represents the constant 1, while \code{x} represents $\log_N D$. An upper bound $x\le b+o(1)$ gives exponent at most $1+b$ on the regularized scale. Zero counts are never needed inside logarithms. When a sum of finitely many nonnegative terms controls a positive quantity, at least one term controls it up to a constant. The bound must hold in every possible controlling branch.

We write $D$ for the degree scale $d$ in Proposition~\ref{prop:regular}, taking the comparison constant there for the exponent under consideration. The host has order comparable with $N$ by the degree bounds and the surviving edge count. In a contradiction to a proposed big-O bound, $D/N^{b-1}$ can be taken arbitrarily large.
\section{Shared deletion argument for covers}

For \code{moment}, \code{asymmetric} in walk mode and \code{generator}, a fixed support $H$ has labelled slots. The certificate covers $F_0$ by a union $J$ of copies of $H$. Each bag after the first reuses a nonempty proper set $R$ of slots in a single earlier parent, in exactly the same positions. All other vertices of that bag are new, including any dummy vertices. The replay checks this for every reused label and checks coverage of every core edge.

Consider all injective images of $H$. For a used root set $R$ and ordered image $r$, if its nonempty surviving fibre is blocked by a set of at most $|V(J)|$ vertices outside $r$, delete the entire fibre and record the set $L_R(r)$. Blocking means that every surviving image of that fibre places some nonroot in the set. Continue until no deletion is possible. A given fibre is deleted at most once. Put $L_R(r)=\varnothing$ for uncharged root images. If an injection survives, use it for the first bag. For every child the parent's injection belongs to a surviving fibre with the required root image. Previously used vertices outside the root image cannot block that fibre, so an injection exists avoiding all of them. This constructs $J$, impossible in a $J$-free graph. With just one bag there are no injections to start with. Consequently the full homomorphism count is bounded by the sum of noninjective losses and terms for slots $z\notin R$ with image in $L_R(r)$. Each such term aggregates over all root images. The number of terms depends only on the certificate.

\section{Closed walks and unequal paths}

\term{Code.} \code{moment35.\allowbreak{}verify}, \code{moment35.\allowbreak{}\_\allowbreak{}cuts}, \code{walk38.\allowbreak{}\_\allowbreak{}cover}, \code{walk38.\allowbreak{}\_\allowbreak{}splits} and \code{asymmetric38.\allowbreak{}verify} for \code{kind=walk}. The walk rule has $k\ge3$, the moment rule $k\ge2$. Here $H=C_{2k}$.

Use the host of Proposition~\ref{prop:regular}. Let $A$ be the adjacency matrix, $\Delta\lesssim D$ its maximum degree, $M_i=\operatorname{tr}(A^{2i})$, and $W=M_k$. Then $M_1\lesssim ND$ and $W\ge D^{2k}$ by the Rayleigh quotient of the all-ones vector. A noninjective walk has two equal positions. Rotate the walk so one is position zero, use the other as the only root and take its singleton image as the forbidden list. This accounts for every collision up to a fixed factor.

For any controlling loss $B$ put the lost slot at internal offset $j$ of an arc of length $\ell$, where $1\le j<\ell\le k$. No root lies inside this arc. The recorded cuts check these conditions for every lost slot. Diagonals use $\ell=k$. To see why this is possible, let $p,q$ be the backward and forward distances from the lost slot to the first root in each direction, capped at $k$. For one root, $p+q\ge k$. More generally the code takes $\ell=\min(k,p+q)$ and $j=\max(1,\ell-q)$. Then $1\le j<\ell$, $j\le p$ and $\ell-j\le q$. A root at an endpoint is harmless. The complementary arc of length $h=2k-\ell$ determines the forbidden list. At endpoints $u,v$ the number of offending inner arcs is bounded by

\displaymathline{|V(J)| \max_y (A^j)_{uy}(A^{\ell-j})_{yv}.}

The maximum is uniform over complementary walks, even when their lists differ. Sum over endpoints and apply Cauchy–Schwarz to the complementary walk count and the maximum. Bound the squared maximum by a sum of squares. With $b_i(y)=(A^{2i})_{yy}$ this gives

\displaymathline{W^2\lesssim B^2\lesssim M_h\sum_y b_j(y)b_{\ell-j}(y)
 \le M_h\Delta M_{\ell-1}.}

The diagonal moments are nonnegative weighted moments of squared eigenvalues, hence log-convex. In particular $b_j b_{\ell-j}\le b_1 b_{\ell-1}$, with isolated vertices contributing zero. The spectral norm bound gives $M_h\le \Delta^{2(k-\ell)}W$. Cancel $W>0$ to obtain $W\lesssim D^{2(k-\ell)+1}M_{\ell-1}$. Log-convexity also gives

\displaymathline{M_{\ell-1}^{k-1}\le M_1^{k-\ell+1}W^{\ell-2}.}

Combining with $W\ge D^{2k}$ and $M_1\lesssim ND$ yields $D^{2k-\ell}\lesssim N^{k-\ell+1}$. Take the largest of $1+(k-\ell+1)/(2k-\ell)$ over the recorded lengths. The moment rule uses direct interpolation. The walk rule derives it by adjacent log-convexity rows, which also follow by pairing paths of lengths $i-1,i+1$ at common endpoints. Their product sums to $M_i$ and their squared norms are $M_{i-1},M_{i+1}$. Each mode replays all lengths and checks the rational combination. The registered factors differ because \code{moment} includes the polygon itself and the walk variant registers the paths.

\section{Clean tuples for one-subdivisions}

\term{Code.} \code{flag36.\allowbreak{}\_\allowbreak{}base}, \code{\_\allowbreak{}bags}, \code{\_\allowbreak{}branch} and \code{verify}. The selected shore consists of the vertices of a simple graph $L$. Each opposite vertex represents one distinct unordered pair of those vertices and has exactly two core neighbours. Thus $F_0$ is obtained by subdividing every edge of $L$ once. In the elimination order each later neighbourhood $R_v$ is filled to a clique before removing $v$. Put $t=\max|R_v|\ge2$. The earliest later neighbour $w$ satisfies $R_v\subseteq\{w\}\cup R_w$ whenever $R_v$ is nonempty.

Work in the bipartite minimum-degree version of the reduction with shores $A,B$ and maximum degree at most $KD$ for a fixed $K$. Write $h=|V(L)|$, $M=|E(L)|+1$ and $\rho=D^2/N$. Pairs in $A$ of codegree between 1 and $M-1$ are light. No $h$ vertices can have all pair codegrees at least $M$, since then distinct middle vertices can be chosen greedily for all original edges. For $U\subseteq A$ let $\Lambda(U)$ count ordered light pairs. Then

\displaymathline{\rho |U|^2 \lesssim \Lambda(U)+D|U|.}

Indeed $k_b=|N(b)\cap U|$ satisfies $\rho |U|^2\lesssim\sum_{b\in B} k_b^2$ by Cauchy–Schwarz. For $k_b\ge h$, every $h$-subset in that neighbourhood has a light pair. Double counting supplies at least $k_b(k_b-1)/(h(h-1))$ such pairs. A light pair occurs at most $M-1$ times. For smaller $k_b$ use $k_b^2\le h k_b$.

Call a tuple clean if its vertices are distinct, all pairs are light and no triple shares a neighbour. Write $C_i$ for the ordered counts, $C_0=1$, $C_1\asymp N$. For a clean $(i-1)$-tuple $T$ let $U_T$ be the possible next vertices. A light pair $u,v$ in $U_T$ fails to extend $T$ together only if $u,v$ and a point of $T$ share a neighbour. Fixing $u$ leaves at most $(i-1)(M-1)KD$ offending choices for $v$. Apply the displayed inequality to each $U_T$, sum and use $C_i^2\le C_{i-1}\sum_T|U_T|^2$ to obtain

\displaymathline{\rho C_i^2\lesssim C_{i-1}(C_{i+1}+D C_i).}

To see $C_{t+1}\lesssim D C_t$, repeatedly delete all clean $(t+1)$-sets containing a given $t$-set of current positive multiplicity at most $K'D$, with $K'>h+K|E(L)|$. Each $t$-set pays once. If sets remain, embed the filled graph in reverse order. For $v$, the containment involving $w$ places the images of $R_v$ inside a surviving set, or take any surviving set for empty $R_v$. Complete these images to a $t$-subset inside it. Of more than $K'D$ completions choose a new branch vertex avoiding all used branch vertices and all neighbours of previously used middle vertices. For each original edge to earlier images choose a middle vertex. The candidate sets are nonempty and disjoint by cleanliness, and avoid earlier middle vertices. Fill edges need no middle vertex. This would embed $F_0$, so deletion exhausts the sets and proves the estimate.

Let $j$ be the first index in $\{1,\ldots,t\}$ with $C_{j+1}\le C D C_j$ for a fixed sufficiently large $C$. It exists by the last estimate. All counts through $C_j$ are positive. For $i<j$ absorb $D C_i$ into $C_{i+1}$. At $j$ cancel $C_j$ to get $\rho C_j\lesssim D C_{j-1}$. Multiplying those inequalities gives $\rho^j C_1\lesssim D$, hence $D^{2j-1}\lesssim N^{j-1}$. This includes $j=1$. The weakest branch has $j=t$, giving exponent $1+(t-1)/(2t-1)$. Replay reconstructs the entire list and verifies the elimination.

\section{Folding generators}

\term{Code.} \code{generator37.\allowbreak{}\_\allowbreak{}cuts}, \code{\_\allowbreak{}proof}, \code{\_\allowbreak{}cover}, \code{\_\allowbreak{}fold}, \code{\_\allowbreak{}orbit} and \code{verify}. The support $H$ is connected with $e$ edges and $v$ vertices, $e\ge v$. Each cut partitions the slots into $A,S,B$ and gives a shore-preserving involutive automorphism $\phi$ fixing $S$ and exchanging $A$ with $B$. No edge runs from $A$ to $B$. Use a bounded-degree bipartite host with an edge and write $W=\operatorname{hom}(H,G)$.

For $T\subseteq E(H)$, let $t_T$ be the probability that independent uniform images of all $v$ slots respect every edge of $T$. All these probabilities are positive. Let $T_A$ be the pullback of $T$ under the map fixing $A\cup S$ and folding $B$ onto $A$, and define $T_B$ symmetrically. Condition on the images of $S$, placing edges inside $S$ in both halves since their indicators are idempotent. Cauchy–Schwarz gives $t_T^2\le t_{T_A}t_{T_B}$ and $|T_A|+|T_B|=2|T|$. Hence a maximizer of $\log t_T-(|T|/e)\log t_{E(H)}$ has both children maximizing as well. A recorded sequence spreads one edge to all edges. As a composite pullback it sends every starting set to the empty set or the full set. Both give value zero, so the maximum is zero. Apply this to a single edge to obtain $W\gtrsim N^{v-e}D^e$.

For a partition $P$ into same-shore classes, let $M_P$ count homomorphisms constant on each class. Values on different classes may coincide. Partition classes meeting $S$ or touching both halves are common parameters. Condition on their images and sum products of the counts of the two halves. Cauchy–Schwarz gives $M_P^2\le M_{P_A}M_{P_B}$. In $P_A$ the common classes share their images in both copies of the retained half. Classes private to that half are copied independently. This distinction is enforced in \code{\_\allowbreak{}fold}. As $0<M_P\le W$, an estimate $W\lesssim M_P$ propagates to either child. In normalized variables $Z_P=M_P/W$, the inequality $Z_P^2\le Z_{P_A}Z_{P_B}$ gives $Z_P^2\le Z_{P_A}$ and even $Z_P\le Z_{P_A}$ when $P_B=P$ or $P_B=P_A$, as encoded.

Noninjectivity entails a same-shore collision because $H$ is connected and the host bipartite. For losses from the cover deletion argument, replay requires a cut with $R\subseteq A\cup S$ and lost slot $z\in B$. For fixed separator images $u$ and host vertex $y$, count left fillings $a(u,y)$ putting $y$ on the forbidden list and right fillings $b(u,y)$ mapping $z$ to $y$. If $a_0(u)$ counts all left fillings, then $\sum_y a(u,y)^2\le |V(J)|a_0(u)^2$. Mirroring the right half with common $y$ gives a collision between $z$ and $\phi(z)$. Cauchy–Schwarz therefore bounds the squared loss by $|V(J)| W M_{z=\phi(z)}$. A controlling loss gives $W\lesssim M_{z=\phi(z)}$. Missing separation for even one such slot precludes this argument and \code{\_\allowbreak{}cover} rejects it.

The recorded orbits use only verified automorphisms. For each representative a fold path ends at $c<v$ classes. The quotient is connected, so exposing a spanning tree gives $M_P\le N\Delta^{c-1}$. Consequently $D^{e-c+1}\lesssim N^{e-v+1}$. The maximum of $1+(e-v+1)/(e-c+1)$ across representatives is valid. Replay reconstructs the paths and exact row weights.

\section{Asymmetric fans}

\term{Code.} \code{asymmetric38.\allowbreak{}\_\allowbreak{}structure}, \code{\_\allowbreak{}compile}, \code{\_\allowbreak{}program}, \code{\_\allowbreak{}crosscheck} and \code{verify} for \code{kind=fan}. A certificate gives a disjoint edge decomposition of the entire core into simple paths of length $s\ge2$. The interiors are pairwise disjoint and disjoint from all endpoints. Suppression gives a connected loopless multigraph $L_0$. There are two cases.

\begin{itemize}
\item \term{Simple mode.} The checker requires a simple bipartite $L_0$ with part sizes $2\le t\le b$. Complete it to $K_{t,b}$ and use fresh internal vertices for all missing paths. The core is a subgraph of the resulting length-$s$ subdivision. Thus Janzer [J1, Theorem 1.4] gives exponent $1+(t-1)/(st)$, with paper parameters $(t,b,s)$ in that order.
\item \term{Multigraph mode.} The checker requires even $s=2k$. Janzer [J2, Theorem 1.6] gives exponent $1+1/s$ for the subdivision of $L_0$ with paths of length $s$. That paper calls this the $(s-1)$-subdivision, counting \emph{inserted vertices}. Parallel edges are allowed. Here the stored moment order 2 makes no assertion about the part sizes of $L_0$.
\end{itemize}

Write $\alpha$ for the exponent in the applicable case. To justify the recorded inequalities we use the path and spider lemmas of the same papers directly. Let $L$ denote the threshold in the relevant lemma.

For the recorded rows let $f(v)$ count allowed length-$s$ arms from $v$, and $M_i=\sum_v f(v)^i$, including $M_0=N$. A common centre, with one common arm when $i-j$ is odd, gives $M_i^2\le M_{i-j}M_{i+j}$ by Cauchy–Schwarz. The other arms are independent. The following verifies the boundary conditions used with these inequalities.

Suppose $\operatorname{ex}(n,F_0)/n^\alpha$ is unbounded. After reduction let $D$ be minimum degree and $N$ the current order, with $D/N^{\alpha-1}\to\infty$ and maximum degree $O(D)$. In simple mode count all walks. Then $M_1\ge ND^s$ and $M_t\ge ND^{st}$. Repetitions cost $O(ND^{st-1})$ by exposing the arms in order and fixing one repeated image. The host omits the completed subdivision, so [J1, Definition 2.4 and Lemma 2.7] bounds the number of bad injective spiders by $c_L ND^{st}$ with $c_L\to0$ as the threshold $L$ increases. Absorb the fixed labelling factor into $c_L$ and fix $L$ sufficiently large. Good spiders have bounded multiplicity per ordered vector of leaves. Absorbing repetitions and bad spiders yields $M_t\lesssim N^t$. Combining with $M_1^t\le N^{t-1}M_t$ gives $D^{st}\lesssim N^{t-1}$.

In multigraph mode $D^s/N\to\infty$, so we may let $L\to\infty$ slowly enough that $L^{100k|V(F_0)|}\le D$ and $C_L=L^{5^s}=o(D^s/N)$. In [J2, Lemma 2.6] take all vertices as the set of endpoints. Its size dominates both $N/\sqrt D$ and $N/\sqrt L$ by unbounded factors. Count only good paths, so $M_1\gtrsim ND^s$ and $M_2\le C_L N M_1$ by [J2, Definition 2.4]. Cancel $M_1>0$ in $M_1^2\le NM_2$ to obtain $D^s\lesssim C_L N$, a contradiction. In the exponent rows the threshold can be chosen with $\log_N C_L=o(1)$. This error need not be $O(1/\log N)$. The constant-factor bound uses the argument before passing to logarithms. Good paths define an arm weight, so the product identity counts independent filtered arms after fixing their common data.
% End chapters/walks.tex
% Begin chapters/collisions.tex
\chapter{Collision losses and matching roots}\label{ch:collision}
Two copies drawn independently over the same roots can meet outside those roots. In a sparse graph it is dangerous to treat these meetings as a negligible error. The first argument bounds their mass by a sum of terms. The second performs this accounting at two successive levels. The first estimate uses average degree directly. The later estimates use the degree reduction of Chapter~\ref{ch:targets}.

\section{Collision projection with elimination bags}

\term{Code.} \code{collision39.\allowbreak{}\_\allowbreak{}decomposition}, \code{\_\allowbreak{}record}, \code{\_\allowbreak{}branch} and \code{verify}. The elimination order must list the core exactly once. Fill each set of later neighbours to a clique. The bag of $v$ consists of $v$ and its later neighbours. Each nonempty later-neighbour set lies in the bag of its earliest member. Let $a,b$ be the maximum respective shore sizes of a bag, each raised to at least two. The verifier assigns slots from $K_{a,b}$, preserving inherited slots. Same-shore fill edges only record membership in a bag. Every original edge is present in the complete bipartite support of its earlier endpoint's bag.

Let the original core-free host have order $N$ and average degree $D>0$. Put $W=\operatorname{hom}(K_{a,b},G)$ and write $C_0,C_1$ for the corresponding counts with one fewer row or column, respectively. A collision pair is on one shore, and its identification has exactly the appropriate quotient count. Among injections repeatedly remove any nonempty fibre of at most $f=|V(F_0)|$ images at a used new-vertex slot, fixing all other slots. A fixed projection is charged at most once per slot. Its count is at most the corresponding $C_i$. A surviving injection would extend through all bags in reverse order, copying the parent injection or taking any survivor when there is no parent, then changing just the new slot. More than $f$ choices remain, so all previously used images can be avoided. Only the images of actual target vertices are reserved across bags. Unoccupied slots in the copied injection are auxiliary, and its injectivity already keeps the new vertex distinct from them. Thus

\displaymathline{W\le \left(\binom a2+fa\right) C_0+
       \left(\binom b2+fb\right) C_1 .}

Take a controlling quotient $C_i$, with $k$ slots on the affected shore \emph{before} identification and $s$ on the other. If $d(\mathbf y)$ is the common neighbourhood size of an ordered $s$-tuple, then $W=\sum d(\mathbf y)^k$ and $C_i=\sum d(\mathbf y)^{k-1}$. The tuples range over all $N^s$ possibilities, including repetitions, and $\sum_{\mathbf y}d(\mathbf y)=\sum_v\deg(v)^s\ge ND^s$. Power means and Hölder give

\displaymathline{W\ge N^{a+b-ab}D^{ab},\qquad C_i^k\le N^s W^{k-1}.}

Since $W\lesssim C_i$ and $W>0$, cancellation gives $W\lesssim N^s$. Hence $D\lesssim N^{1-1/s}$. Both branches give the combined exponent $2-1/\max(a,b)$. This uses only the supplied order. Neither the exact dynamic program nor a heuristic must establish optimal width for this proof.

\section{Multiple roots formed by matchings}

\term{Code.} \code{multi40.\allowbreak{}\_\allowbreak{}pairs}, \code{\_\allowbreak{}record}, \code{matching\_\allowbreak{}partitions}, \code{\_\allowbreak{}systems} and \code{verify}. The checked core is divided into two groups. Within each group all edges form a matching, so isolated vertices can be paired, adding fresh dummy vertices as necessary. Distinct occurrences of a dummy stand for different vertices. The first matching has $2\le s\le5$ edges, the second has $t\ge s$. Adding every possible opposite-shore edge across groups gives $H_{s,t}$ containing the core. This is precisely the hypothesis of Jiang, Ma and Yepremyan [JMY, Theorem 1.6]. Its exponent $2-2/(2s+1)=4s/(2s+1)$ agrees with the following derivation. In particular $Q_3$ has $s=t=2$, which gives the upper exponent $8/5$.

Here change to the bipartite host of Proposition~\ref{prop:regular}, with degree scale $D$, maximum degree $\Delta=O(D)$ and retained edge count $m\asymp ND$. For a matching $M$ with shore sets $A_M,B_M$, let $J(M)$ be the graph induced between the common neighbours of $B_M$ outside $A_M$ and the common neighbours of $A_M$ outside $B_M$. Compatibility of $M$ and $L$ means $L\subseteq J(M)$, equivalently $M\subseteq J(L)$. Sums use ordered matchings.

\subsection{Losses within a local graph}

Take $j$ ordered, possibly repeated edges in a bipartite graph with $E$ edges and $V$ vertices. Partition the $j$ row endpoints and the $j$ column endpoints independently according to equality. The replay enumerates both restricted-growth words. Only the pair of discrete partitions represents a matching. As a check before grouping, the number of discarded types is $\operatorname{Bell}(j)^2-1$. For $j=1,\ldots,5$ this gives $0,3,24,224,2703$. The grouped multiplicities must sum to these numbers. Each multiplicity counts equality patterns. The number of embeddings depends on the host. Every other type has a quotient with $c\le j-1$ components, no isolated vertices and $2c+u$ vertices. A spanning forest needs $c+u\le j$ edges. Choose one edge in each component, then expose the other vertices along the forest. There are at most $E^c V^u$ assignments. If $E>V$ this is at most $E^{j-1}V$ by $c+u\le j$ for $u\ge1$ and $c\le j-1$ for $u=0$. If $E\le V$ use $E^j$ directly. Empty local graphs contribute zero. Thus all collisions cost $O_j(E^{j-1}V)$.

If the same bound holds for additional discarded tuples, let $G_i$ count those retained in local graph $i$. From $E_i^j\lesssim E_i^{j-1}V_i+G_i$ obtain $E_i\lesssim V_i+G_i^{1/j}$. For $h$ local graphs, Hölder gives

\displaymathline{\sum E_i\lesssim \sum V_i+h^{1-1/j}\left(\sum G_i\right)^{1/j}.}

At $j=1$ without additional losses the two totals of edges and retained tuples coincide.

\subsection{The two layers}

Let $W$ count $C_4$ homomorphisms, $R=\sum_{e} e(J(e))$, $k=s-1$, and $T=\sum_{|M|=k}e(J(M))$. The power-mean bound for a four-cycle and the two possible same-shore collisions give

\displaymathline{D^4\lesssim W\lesssim ND^2+R.}

Indeed each collapsed count is at most $\sum_v\deg(v)^2\le 2m\Delta=O(ND^2)$, and an injective cycle is a compatible pair of edges up to fixed labelling. In $J(e)$ use $j=k$. The total number of retained matchings equals $T$ by compatibility. The sum of local vertex counts is at most $2m\Delta$. Hence $R\lesssim ND^2+m^{1-1/k}T^{1/k}$, with $R=T$ for $k=1$.

For $J(M)$ use $j=s$. Discard compatible $s$-matchings $L$ for which some endpoint $x$ of $M$ has degree at least $2t$ in $J(L)$. Fix $x\in A_M$, the first $s-1$ edges $L'$ and the column endpoint $y$ of the last edge. Suppose $t$ distinct row endpoints $u_i$ give such a matching $L_i=L'\cup\{u_i y\}$ heavy at $x$. Choose distinct $v_i$ adjacent to $x$ in $J(L_i)$ avoiding $B_M$. At most $(s-1)+(t-1)<2t$ vertices are excluded each time. The edge $xy$ and a matching from $A_{L'}$ to $B_M$ form an $s$-matching. All the edges $u_i v_i$ exist since $v_i$ lies in $J(L_i)$. They form a disjoint $t$-matching compatible with the first one, since the $u_i$ see $B_M$ and $y$, and the $v_i$ see $A_{L'}$ and $x$. This gives the forbidden $H_{s,t}$. Thus there are fewer than $t$ choices. The opposite shore follows by interchange. Summing over endpoints gives the required $O_{s,t}(E^{s-1}V)$ extra loss. This is the switching argument of [JMY, Lemma 3.1].

If $P$ denotes the retained pair count, then

\displaymathline{T\lesssim ND^{2k}+m^{k(1-1/s)}P^{1/s},\qquad P\lesssim m^s .}

For the first inequality sum the local vertex counts by choosing a vertex in $J(M)$, then the $k$ opposite endpoints and their partners, at most $N\Delta^{2k}$ choices. There are at most $m^k$ root matchings. For the second, fix $L$. A maximal matching in $J(L)$ has fewer than $t$ edges, and its endpoints cover all edges. Every retained edge of $M$ touches one of these cover vertices with degree below $2t$ in $J(L)$. There are only boundedly many possibilities per $L$.

The first two loss branches give $D^2\lesssim N$, with the second omitted at $k=1$. If the next loss dominates, $D^{4k}\lesssim (ND)^{k-1}ND^{2k}$ gives $D^{k+1}\lesssim N^k$. Otherwise $D^{4ks}\lesssim m^{s(k-1)+k(s-1)+s}=m^{k(2s-1)}$. Thus $D^{2s+1}\lesssim N^{2s-1}$. All branches imply the asserted exponent. The code verifies every branch before taking the largest upper bound.

\section{Reading the cube certificate}\label{q3case}
The ordered matrix and the two matching groups for the cube are
\[
 \begin{pmatrix}1&1&1&0\\1&1&0&1\\1&0&1&1\\0&1&1&1\end{pmatrix},
 \qquad M_1=\{06,17\},\quad M_2=\{24,35\}.
\]
Here $06$ denotes the edge joining row $0$ to column $6$. Each row endpoint of one group sees both column endpoints of the other group. There are four matching edges and eight cross edges, accounting for all twelve required edges. In the picture each vertical edge belongs to a matching.

\begin{center}
\begin{tikzpicture}[x=1.38cm,y=1.52cm,font=\sffamily\small]
\foreach \a/\b/\c in {0/0/6,1/1/7,3/2/4,4/3/5}{
\coordinate (q\b) at (\a,1);
\coordinate (q\c) at (\a,0);
\draw[line width=1.5pt,accent] (q\b)--(q\c);}
\foreach \a in {0,1}{\foreach \b in {4,5}{\draw[muted,line width=.62pt] (q\a)--(q\b);}}
\foreach \a in {2,3}{\foreach \b in {6,7}{\draw[muted,line width=.62pt] (q\a)--(q\b);}}
\foreach \a in {0,...,3}\node[circle,fill=ink,text=white,inner sep=2pt,minimum size=5mm] at (q\a){\a};
\foreach \a in {4,...,7}\node[circle,fill=paper,draw=accent,inner sep=2pt,minimum size=5mm] at (q\a){\a};
\node[accent] at (.5,-.42) {$M_1$};
\node[accent] at (3.5,-.42) {$M_2$};
\end{tikzpicture}
\end{center}

Substitute $s=t=2$ and $k=1$ in the preceding proof. An edge $e$ is itself the root matching, so $R=T$. The first possible loss is a repeated vertex of a four-step walk, with cost $O(ND^2)$. The second calculation draws two edges in $J(e)$ and removes collisions and heavy choices. Its remaining mass $P$ is bounded by fixing an ordered two-matching and recovering $e$ in boundedly many ways. The three rows are
\[
 D^4\lesssim ND^2+R,\qquad R\lesssim ND^2+m^{1/2}P^{1/2},
 \qquad P\lesssim m^2 .
\]
Substitution with $m\asymp ND$ gives exactly the two branches of Chapter~\ref{ch:logic}. Thus $\alpha(Q_3)\le8/5$. The constant-factor proof above also applies here. A square inside the cube gives a lower bound of $3/2$ by Theorem~\ref{target:square}. These two arguments do not determine equality.

\term{Why level four?} The stored link flag has rows \code{11/11} and roots $0,2$. The second flag has row \code{111} and roots $1,2,3$. Both have four vertices. The supplied history keeps the trivial value through level three and records $8/5$ at level four. This says nothing about the optimum of all possible level-three proofs.
\par\smallskip

\section{The book rule}

Here we use the book construction with private edges and no extra decorations. Each page shares the same four roots, and vertices outside the roots are distinct across pages. A book with $s$ pages has roots $x,y,a,t$ with edges $xa,ya,yt$. Each page adds fresh $z,b'$ and edges $za,zt,zb',xb',yb'$. The replay accepts $2\le s\le\max(2,|V(F_0)|-2)$ and checks an injection of the core into the book with a single choice of orientation. All required edges must be present. Extra edges are allowed.

The earlier verifier has one boundary case. The search in \code{atoms.book} skips an empty core. The replay in \code{atoms.replay\_book} accepts an empty image in that case if the remaining evidence checks. For example, the one-entry matrix $(1)$ with two pages admits this replay. Its output $8/5$ is a valid upper bound by the forest argument. The exact exponent is zero by Chapter~\ref{ch:targets}. No book is needed in the host for this case.

Apply Proposition~\ref{prop:regular} at $b=8/5$ to a sequence contradicting the endpoint bound. Then $d/\sqrt N\to\infty$ and $\Delta=O(d)$. Set $\mu=d^2/N$. On either shore let $S_U$ denote the common neighbourhood of a distinct ordered pair $U$. Summing over $U$, $\sum |S_U|=\Theta(Nd^2)$. The ordered square count $J=\sum |S_U|(|S_U|-1)\gtrsim d^4$ follows by Cauchy–Schwarz, and $\sum |S_U|^2=O(J)$.

\term{Triple bound.} If the book is absent, on either shore
\displaymathline{\sum_{X,z:\,T\ge s+2}T^2=O_s(J),\qquad T=|S_X\cap N_G(z)|,}
where $X=(x,y)$ and $z$ is distinct from both. For fixed $X$ and distinct $a,t\in S_X$, at most $s-1$ such $z$ can have $a,t$ in their triple neighbourhood. Otherwise choose a fresh column $b'$ per $z$, avoiding $a,t$ and previous choices. Each triple has at least $s+2$ common neighbours so this gives the forbidden book. Sum the resulting bound on $T(T-1)$ and use $T^2\le2T(T-1)$.

Keep squares on rows $y,z$ and columns $a,b'$ for which both opposite codegrees are at least $c\mu$. Small pairs on either shore lose $O(c^2N^2\mu^2)$ squares, so $\Omega(J)$ remain. For each ordered square choose $x$ from a fixed list of $\lfloor c\mu/2\rfloor$ common neighbours of $a,b'$ outside $y,z$, and independently choose $t$ from a list of the same size for $y,z$ outside $a,b'$. Discard records with triple codegree at least $s+2$ on $(x,y,z)$ or $(a,b^{\prime},t)$. By the triple bound this costs $O_s(J\mu)$ records, since a triple permits at most $T^2$ choices for the opposite square pair and $O(\mu)$ for the other extra vertex.

There remain $R\gtrsim J\mu^2$ records. For each fixed root path $x,a,y,t$, regard its $(z,b')$ as edges of a bipartite graph. Each degree is at most $s+1$ by the triple restrictions. Its matching number is below $s$, so endpoints of a maximal matching cover all edges and there are $O_s(1)$ edges. Hence $R=O_s(Nd^3)$. Combining gives $d^8/N^2\lesssim Nd^3$, or $d^5\lesssim N^3$, proving the exponent upper bound $8/5$. Absence of the peeled target implies absence of the book in either orientation. Since $d/N^{3/5}\to\infty$ on the chosen sequence, the contradiction also gives the endpoint big-O estimate.
% End chapters/collisions.tex
\partline{IV\enspace Historical proof trees}
% Begin chapters/transfer.tex
\chapter{Transferring bounds through a proof tree}
\label{tr:chapter}

A proof for a residual graph supplies a number and a statement about
embeddings. The statement matters. If two graphs meet along an edge,
the embedding of the first graph already decides which end of that
edge is the row vertex of the second graph. We examine the three
operations of the historical \code{tree} adapter with this distinction
in view.

\section{Two kinds of upper bound}

For a fixed bipartite pattern $H$ with designated row and column
classes, write $U_a(H)$ for the ordinary assertion
$\ex(n,H)\le n^{a+o(1)}$. Write $S_a(H)$ for the following assertion
about a bipartite host with named shores $X,Y$. If there is no copy
mapping rows into $X$ and columns into $Y$, the host has at most
$n^{a+o(1)}$ edges, where $n=|X|+|Y|$. Equivalently one can take
the supremum over all hosts of order at most $n$. Indeed, for each
$\epsilon>0$ a bound $C_\epsilon s^{a+\epsilon}$ at order $s$ holds
uniformly for $s\le n$ after increasing the constant. We use
$1\le a\le 2$. All copies are injective and excess edges are allowed.

Swapping the names $X,Y$ applies $S_a$ in the other direction.
Taking a bipartite cut retaining at least half the edges gives
$S_a(H)\Rightarrow U_a(H)$. An ordinary copy of a connected pattern
in a bipartite host respects one of two global orientations. This
does not specify which orientation occurs.

The archived proof format stores strict improvements
at increasing costs. It starts with the bound $2$. A proof node carries
its own matrix, witnesses, children and arithmetic transcript. The
costs of \code{prune}, \code{join} and \code{lift} are respectively
$0$, $1$ and $1+|P|$ in addition to the maximum child cost, where
$P$ is the set of postponed labels in a lift. The historical budget
is at most six and the target has at most fourteen labels. When
imported as a single unrooted factor, its order is the number of
vertices of the imported pattern. A decomposition into components
of a peeled core takes the maximum of their bounds. Indeed, at
any strictly larger exponent one may place the components
successively, deleting $O_F(n)$ edges at each step, and then
reverse the peeling in a host of large minimum degree.

\begin{lemma}[Pruning]\label{tr:prune}
Remove vertices of current degree at most one from $F$, leaving
$H$. A bound of either kind for $H$ implies the same kind of bound
for $F$ with the same exponent $a\ge1$. If nothing remains, use $a=1$.
\end{lemma}
\begin{proof}
Put $m=|V(F)|$. In the host iteratively remove vertices of degree
less than $m$, losing at most $mn$ edges. If any edges survive, embed
$H$ there whenever its bound is exceeded, and restore the deleted
labels in reverse order. Each label has at most one prescribed
neighbour already placed. There are at least $m$ choices even for
a prescribed shore, and fewer than $m$ images have been used.
For the empty remainder start directly with the restoration.
\end{proof}

\section{Attaching a graph along an edge}

\begin{proposition}[Shared edge]\label{tr:join}
Let $F=A\cup B$, where the intersection consists of one edge $rc$
and its endpoints, with $r$ a row and $c$ a column. Then
\[
 U_a(A),\ S_b(B)\quad\Longrightarrow\quad U_{\max\{a,b\}}(F).
\]
If the hypothesis for $A$ is $S_a(A)$, the conclusion also holds
with prescribed shores.
\end{proposition}
\begin{proof}
Work in a bipartite host $G$ on at most $n$ vertices. Fix one
assignment of the shores of $B$. For $e=xy$ place $r,c$ at its
ends in the prescribed order. Call $e$ bad if there is a set
$T_e\subseteq V(G)\setminus\{x,y\}$ of size at most $m=|V(F)|$
meeting every copy of $B$ with this placement. If no copy exists,
the empty set suffices. Choose one blocking set per bad edge.

Sample the vertices independently with probability $1/2$. On the
sampled vertices keep precisely the bad edges with both ends sampled
and their blocking sets entirely outside the sample. This graph avoids
the prescribed copy of $B$. Indeed, the image of $rc$ in such a
copy would be a retained edge, whereas every corresponding copy in
$G$ meets its excluded set. A bad edge survives with probability at
least $2^{-m-2}$. Taking expectations and applying $S_b(B)$ bounds
the number of bad edges by $n^{b+o(1)}$.

For the ordinary conclusion take a bipartite cut first. Remove
the bad edges for both assignments. Above exponent $\max\{a,b\}$,
a copy of $A$ remains. Its placement of $r,c$ chooses one direction
for $B$. In the original bipartite host the images of
$V(A)\setminus\{r,c\}$ cannot block all extensions in that direction,
so some extension gives $F$. For the prescribed conclusion remove
bad edges for just the required direction and use $S_a(A)$.

The argument preserves constant factors. Let $M_A(n)$ be the
ordinary extremal number maximized over orders at most $n$, and
let $M_B(n)$ be its prescribed analogue. Each direction costs at
most $2^{m+2}M_B(n)$ bad edges. Including the cut, we obtain
\[
              \ex(n,F)\le 2M_A(n)+2^{m+4}M_B(n).
\]
\end{proof}

\begin{remark}\label{tr:direction}
In a \code{join} record the parts must cover all labels, each with
a private vertex, with no edge between the private sets. Their
intersection must be an actual edge. The program requires an
unpeeled parent, a connected first child and a second child of type
\code{core}. Connectedness of the first child is harmless and is
not needed in Proposition~\ref{tr:join}. Direction matters for
the second child. For instance, every edge of $K_{2,t}$ with $t$
large supports many copies of $K_{2,3}$ in one direction and none
in the reverse direction.

Some outer attachments instead supply an automorphism of $B$
interchanging $r,c$. In that case an ordinary bound on $B$ suffices
for the ordinary conclusion. Call an edge bad if one set blocks all
ordinary copies sending $rc$ to that edge in \emph{either} order.
The sampled graph avoids $B$ outright. At a good edge, extend the
copy of $A$ and precompose with the automorphism if the endpoints
arrive in reverse order. This also works for disconnected $B$.
When $B$ is connected, the same symmetry exchanges its two shores,
so $U_b(B)$ even implies $S_b(B)$.
\end{remark}

\section{Why the core child supplies a prescribed orientation}

We justify the stronger invariant for the \code{core} grammar.
The only path construction needed is the following one.

\begin{lemma}[Antipodal insertions]\label{tr:polygon}
Start with a cycle of length $2h$, $h\ge2$. Repeatedly join an
antipodal pair of any present $2h$-cycle by a path with fresh
internal vertices of length $h$. Every fixed resulting graph $T$
has prescribed extremal number $O_T(n^{1+1/h})$.
\end{lemma}
\begin{proof}
Set $b=1+1/h$. Regularize the bipartite host, preserving its shores.
For clarity, when $b<3/2$ the degree constant in the host reduction
can be enlarged. In the maximizing subgraph with $M$ edges on $N$
vertices choose a fixed $K_b$ so large that
$2^b(2/K_b)^{b-1}\le1/4$. At most $s\le2N/K_b$ vertices have
degree above $K_b M/N$. If $s>0$, keep these vertices and $s$
random others. Maximality of $M/N^b$ bounds the edges touching
them by $2^b(s/N)^{b-1}M$. Peeling as before leaves degrees between
$d=M/(2N)$ and $2K_b d$. If the prescribed extremal number
divided by $n^b$ were unbounded, so would be $d/N^{1/h}$.

Let $A$ be the resulting adjacency matrix and $Z_i=\operatorname{tr}
(A^{2i})$. Count closed walks with a distinguished start and direction.
Then $Z_1=O(Nd)$, $Z_h\ge d^{2h}$ and the $Z_i$ are log convex by
Cauchy--Schwarz. Let $R$ count walks contributing to $Z_h$ that
repeat a vertex among their $2h$ cyclic positions. A collision at
separation $2i$ contributes
$\sum_v a_i(v)a_{h-i}(v)$, where $a_j(v)=(A^{2j})_{vv}$. These
diagonal moments are log convex by applying Cauchy--Schwarz to
$A^{j-1}e_v,A^{j+1}e_v$. Thus
$a_i(v)a_{h-i}(v)\le a_1(v)a_{h-1}(v)$.
Odd separations are impossible, so $R=O_h(dZ_{h-1})$.

For $p=(A^h)_{uv}>0$ call $(u,v)$ blocked if some set of at most
$m=|V(T)|$ vertices meets the interiors of at least $p/2$ walks
of length $h$ from $u$ to $v$. Some vertex then occurs internally
in at least $p/(2m)$ walks. Concatenating any two of these, the
second reversed, produces a repeated closed walk. At a fixed cut
the two halves are recovered uniquely, whence
$\sum_{\rm blocked} p^2\le4m^2R$.
Initially mark all repeated walks and all walks blocked at some
antipodal cut. There are $O_T(R)$ marks.

Choose $\epsilon>0$ so that the number of simple $h$-paths in any
intermediate template times $\epsilon$ is below $1/2$. In each round
retain old marks. At the reference cut, for each first half from
$u$ to $v$, mark all completions if more than $\epsilon p$ were
previously marked. Include rotations and reversals. The mark count
grows by at most a factor $1+4h/\epsilon$ per round, by charging a
marked class to its old marks. With $t$ insertions, $t$ rounds cost
$O_T(R)$ in total.

An unmarked walk after these rounds would give the seed cycle in
either prescribed orientation by choosing its start. Maintain that
every embedded $2h$-cycle is unmarked at the round indexed by the
number of insertions left. The abstract template has girth $2h$
throughout, since a shorter path between antipodes would already
give a shorter cycle. Distinct simple $h$-paths between the chosen
ends are internally disjoint, since otherwise their union contains
a shorter cycle. Hence each old $h$-path between these ends forms
a cycle with at least one of the original halves. By the marking
rule all such paths together exclude fewer than $p/2$ completions
for the preceding round. Fewer than $p/2$ meet the used vertices
internally, by absence of blocking. A remaining completion is simple
because a repetition would be marked. Every new $2h$-cycle uses
that path and an old half. This maintains the invariant and respects
the assigned shores.

Consequently absence of the prescribed $T$ gives
$Z_h=O_T(dZ_{h-1})$. By log convexity the successive ratios
$Z_j/Z_{j-1}$ for $2\le j\le h$ are nondecreasing, so each is
$O_T(d)$. Multiplying and using the bound on $Z_1$ gives
$d^{2h}\le Z_h=O_T(Nd^h)$, a contradiction.
\end{proof}

\begin{proposition}\label{tr:core}
A valid \code{core} derivation with conclusion $a$ supplies $S_a$.
\end{proposition}
\begin{proof}
For a nonempty peeled core with smaller class of size $s$, a
complete bipartite supergraph on its two classes suffices. If the
other class has size $t$, count $s$-sets in neighbourhoods of
vertices on the opposite host shore. In the absence of the prescribed
supergraph the count is at most $(t-1)\binom ns$. Convexity gives
$O_{s,t}(n^{2-1/s})$ edges. Forests follow from Lemma~\ref{tr:prune}.

For a polygon, two recorded internally disjoint parent halves
supply the required cycle in Lemma~\ref{tr:polygon}. A completion
uses a checked injection into such a template with one consistent
choice of shore assignment. A simultaneous swap is allowed because
the lemma holds for either assignment.

In a cactus record the fundamental cycles of a spanning forest are
edge-disjoint. Every simple cycle is one of these, since its binary
edge vector is a sum of fundamental cycles and a union of several
edge-disjoint cycles cannot be simple. Thus its blocks are bridges
and cycles. Each single bridge has the trivial bound $S_1$.
For two pieces sharing one vertex, apply the blocking argument of
Proposition~\ref{tr:join} to the prescribed root vertices of the
second piece. First disregard edges from each bad vertex to its own
blocking set, at most $mn$ in all. Every other edge incident to a
bad vertex on the required shore survives with probability at least
$2^{-m-2}$ when its ends are sampled and that blocking set is missed.
The retained graph avoids the prescribed second piece by considering
its root. Delete all edges incident to bad roots and find the first
piece, then extend at its good root. To combine disjoint pieces
delete the first copy's vertices at a cost $O_T(n)$ edges.
It follows that the largest cycle bound suffices. Nested edge
splits use the prescribed version of Proposition~\ref{tr:join}.

Finally undo the peel and restore the recorded row--column pairs
in reverse order. For one such pair, on every host edge $xy$ take
the bipartite graph between $N(y)\setminus\{x\}$ and
$N(x)\setminus\{y\}$ with inherited shore names. An oriented copy
of the previous pattern there extends using $x,y$. Hence each link
has at most $d^{a+o(1)}$ edges in a regularized host if $a$ was the
previous bound. The sum over edges counts each square four times.
For $d\ge N^{1/2+\epsilon}$ this sum is $\gg d^4$, by applying
Cauchy--Schwarz to the codegrees of distinct pairs on one shore,
whose sum is $\gg Nd^2$. Thus
$d^4\ll Nd^{1+a+o(1)}$, giving the new upper bound
$1+1/(3-a)\ge3/2$. This argument keeps the assigned shores even for
a disconnected previous pattern.
\end{proof}

\section{Lifting an ordinary child}

\begin{proposition}[Two anchors]\label{tr:lift}
Choose opposite labels $x,y$ and an independent set $P$ of at most
five other degree-two labels. Use the two-anchor frame, requiring
a nonempty connected residual core $H$. Let $g=2/3$ in greedy mode
and $g=1/2$ otherwise. Then
\[
 U_a(H)\quad\Longrightarrow\quad
 U_{\,1+\max\{g,\,1/(3-a)\}}(F).
\]
\end{proposition}
\begin{proof}
The case $a=2$ is automatic. Above the proposed exponent,
regularization gives a degree scale $d$ exceeding both
$N^{g+\epsilon}$ and $N^{1/(3-a)+\epsilon}$ for some fixed
$\epsilon>0$. Use the dyadic link construction and recovery argument
of Chapter~\ref{ch:local}. No walk estimate enters. The cleaned link
has order $s=O(d)$ and minimum degree
$D\gg d^2/(N\log^4 N)$. In particular $s\ge D+1\to\infty$.

A copy of $H$ in this link chooses one global orientation by
connectedness. Assign the two anchors to the ends of the link edge
accordingly, even if $xy$ was absent from $F$. In plain mode
reverse peeling suffices. In greedy mode every distant request has
a peeled endpoint, and $D/((N/d)\log N)\to\infty$ makes the exclusions
at each insertion negligible. In the \code{stationary} mode
the local graph before closure is a forest. Restore the peeled labels of the
closure, including any selected centres removed by that peeling.
One centre per distinct distant pair now witnesses richness. The
other requests are guaranteed by an anchor or a local common
neighbour. Insert all still missing labels of $P$ in the original
host using richness. An empty required core permits direct
restoration and supplies no child for this operation.

Thus the link avoids $H$ as an ordinary graph. Applying the child
at the actual order $s$ gives
\[
 \tfrac12 sD\le\ex(s,H)\le s^{a+o(1)},\qquad
 \frac{d^2}{N\log^4 N}\ll D\le d^{a-1+o(1)}.
\]
Consequently $d^{3-a}\le N^{1+o(1)}$, contradicting the choice of $d$.
\end{proof}

\begin{remark}[What the transcript proves]\label{tr:scope}
One can interpret $J$ in the lift transcript as the ordered square
count after the first cleaning. The inequalities $d^4\ll J$, $J\ll Nd^2D\,N^{o(1)}$ and
$D\le d^{a-1+o(1)}$ give the same elimination. The middle inequality
uses the stronger intermediate estimate
$D\gg J/(Nd^2\log^4 N)$ in the cleaning proof. If only the final
lower bound on $D$ is available, eliminate $D$ directly as above.
Alternatively, Lemma~\ref{pr:projclean} with level-zero marks
gives $D\gtrsim J/(Nd^2)$ in this range.

There is a useful endpoint case. If $P=\varnothing$ and
$\ex(n,H)=O(n^a)$, take an unthinned link at each host edge.
To allow for the return of peeled labels, first peel degrees
below $|V(F)|$ inside that link. This loses $O_F(d)$ edges.
Any copy of $H$ in the remainder would choose a global orientation
by connectedness and extend by greedy restoration. Thus even the
original link has $O_F(d^a)$ edges.
Summing over all edges and retaining the diagonal term gives
$d^4\lesssim Nd^2+Nd^{1+a}$, hence the constant-factor bound
at $1+1/(3-a)$ by Proposition~\ref{prop:regular} for $a<2$.

The three transfers are justified with their stated hypotheses.
In particular, the second-child restriction already imposed at
\code{join} supplies the required orientation. A proof tree can
be read inductively because every child has fewer vertices.
The maximum covers alternative cases, while each successive link
acts on the previous bound. A feasible arithmetic certificate may
give a weaker bound than the displayed transfer. This analysis
does not establish the premises of every other historical leaf,
nor does it change the certification status of imported proofs.
\end{remark}
% End chapters/transfer.tex
% Begin chapters/marked.tex
\chapter{Marked wedges and short lists}\label{ch:marked}
Two rectangles sharing a square will supply the first six labels of a
record. Once those labels exist, a long list of extra rows would force
the forbidden graph. A short list lets us recover two of the original
labels. To get the stronger bound, we also need a short list for the
last column. The return test and the triple test give this second
bound by different arguments.

\section{Three tests on the target}

Start with the target $F$ on $f$ vertices. Each test reduces $F$
separately. It must embed the surviving graph and satisfy every
remaining request. We recall how to read these requests.

\term{Strong reduction.}
Use Definition~\ref{rt:def:reduction} in Chapter~\ref{rt:chapter}.
A label $u$ with two remaining neighbours $a,b$ can be erased at
the cost of requesting a good wedge on $a,b$ with some centre.
For each old demand with tips $u,w$, require $w$ itself as a good
centre on $a,b$ and insert the edges $aw,bw$. Count these edges
when testing later degrees. Erase demands mentioning $u$. A demand
centred at $u$ necessarily had tips $a,b$, since both edges were
present. Keep all specified centres for each pair. Any one of them
subsumes an anonymous request on that pair. A label of degree zero
or one may be erased only if it is absent from all tip pairs.

In the original almost regular host $G_0$, mark wedges as in
Lemma~\ref{rt:lem:marks}, with $K>2(f+1)$ and $\epsilon=1/(4f)$.
Take $L$ equal to the maximum number of degree-two deletions in any
one of the chosen reductions. A good wedge is unmarked at level $L$.
In reversing a reduction, spend one level for each restored
degree-two vertex, by Lemma~\ref{rt:lem:reverse}. Restoring a leaf
or an isolated vertex uses no level since it affects no demand.
For sufficiently large minimum degree all these restorations are
possible in $G_0$. The two lemmas used here are proved directly
by counting marked squares and forbidding occupied images. They
do not use the forest theorem or the short-list bound.

\term{Weak reduction.}
A request on a pair means only that it is rich, with at least $K$
common neighbours in $G_0$. A requested tip cannot be deleted.
A degree-two deletion adds a request on its neighbour pair.
Reverse greedily in $G_0$. At most $f-1$ vertices are occupied
and the minimum degree exceeds $f$.

\begin{definition}[Templates]\label{mk:templates}
All template labels are distinct except where explicitly shared.
The injection may exchange the two shores globally, independently
for each test. A good rectangle specifies every one of its edges
and every wedge within it on both shores.
\begin{enumerate}
\item \textbf{List.} Use a strong reduction. Take good rectangles
$\{D,E\}\times\{X,i,j\}$ and $\{D,E,C\}\times\{X,j\}$.
Add $k\ge1$ fresh rows $b$, each with good wedges
$(X,i;b)$ and $(C,b;X)$, including their edges.
\item \textbf{Return.} Use a strong reduction. Require good rectangles
$\{D,E,C\}\times\{X,j_a\}$ for $r\ge2$ distinct columns $j_a$
different from $X$. Wedges with tips $j_a,j_b$ are unrestricted.
\item \textbf{Triple.} Use a weak reduction. Fix rows $x,y$ and
$p\ge1$ distinct further rows $z_a$. Choose $q\in\{0,1,2\}$
shared columns. For each $a$ add $6-q$ private columns. The block
for $a$ has rows $x,y,z_a$ and the six columns consisting of the
shared columns and its own private columns. Require all edges in each block
and richness of every same-shore pair within that block.
\end{enumerate}
\end{definition}

For list and return, every listed same-shore pair has
at least one displayed good centre. This is why an anonymous
request can be checked by membership in the pair set. A named
request still requires its exact centre. In the triple test there
are no centre requests. Pair membership there certifies
only richness. By reversal, in an $F$-free host a successful test
precludes the corresponding template in either orientation.

\section{A bound for large triple neighbourhoods}

We isolate the estimate used by the triple test. Work in any
bipartite subgraph $G\subseteq G_0$ on at most $N$ vertices.
Write $U(a,b)$ for a common neighbourhood in $G$,
$h(a,b)=|U(a,b)|$, and
\[
 J=\sum_{a\ne b}h(a,b)(h(a,b)-1).
\]
The sum uses ordered distinct pairs on one shore. It counts squares
with both pairs ordered, so either shore gives the same $J$.

\begin{lemma}[Triple neighbourhoods]\label{mk:triple}
Suppose the triple template cannot occur and
$N^2+\sum h(a,b)^2=O(J)$ on the chosen shore. Write
$T=T(D,E,C)$ for the common neighbourhood size in $G$ of three
ordered distinct vertices there. For a sufficiently large fixed
$K'$ one has
\[
                           \sum_{T\ge K'}T^2=O(J).
\]
\end{lemma}
\begin{proof}
Call the chosen shore the rows. Consider only triples with
$T\ge K'$, and take $K'\ge K$. A pair of columns is light here
when its codegree in $G$ is below $K$. Every other pair is rich
in $G_0$. Fix $0<\eta<1/20$. A light pair occurs in at most $K^3$
ordered triple neighbourhoods. Thus those neighbourhoods containing
more than $\eta^2 T^2$ unordered light pairs contribute at most
$K^3N^2/\eta^2$ to the sum.

In each remaining neighbourhood drop the at most $2\eta T$ columns
with more than $\eta T$ light partners. Among the retained columns
there are $\Omega(T^q)$ ordered choices of $q$ distinct shared
columns with no light pair. Indeed there are at least
$(1-2\eta)T$ choices for the first column and at least
$(1-3\eta)T-1$ for a second if needed. The empty choice counts once.

Fix $D,E$ and an ordered choice of shared columns. It is counted
for fewer than $p$ distinct third rows $C$. Otherwise use $p$ of
these rows, with their own retained neighbourhoods. In turn,
extend each shared list to six columns by choosing distinct
private columns. In a neighbourhood of size $T$ at most $6p$
columns have been reserved, and at most $5\eta T$ are light to
a column already chosen for the current block. Take $K'$ large
enough that $(1-7\eta)K'>6p$. The extension succeeds. Within a
block each row pair has at least $T\ge K$ common neighbours in $G$
and all column pairs are rich. This realizes the forbidden template.

For each contributing pair $D,E$ put $h=h(D,E)>0$. There are at most $h^q$
ordered choices of shared columns, with one choice for $q=0$.
Summing over the remaining third rows therefore gives
\[
 \sum_C T^q=O(h^q),\qquad
 \sum_C T^2\le h^{2-q}\sum_C T^q=O(h^2)
\]
because $T\le h$ and $q\le2$. Sum over $D,E$ and include the
previously discarded neighbourhoods.
\end{proof}

\section{Counting records with the same two rectangles}

\begin{theorem}[Short lists]\label{mk:main}
The list test alone gives $\ex(n,F)=O_F(n^{14/9})$.
If the return or the triple test also succeeds, then
$\ex(n,F)=O_F(n^{17/11})$. The tests may use different deletion orders.
\end{theorem}
\begin{proof}
Let $b$ be the proposed exponent. If this estimate fails, take
a sequence with $\ex(n,F)/n^b\to\infty$. Proposition~\ref{prop:regular}
gives $F$-free bipartite graphs $G_0$ on at most $N$ vertices with
$\Theta(Nd)$ edges, minimum degree at least $d$, maximum degree
$O(d)$ and $d/N^{b-1}\to\infty$. In particular $N\to\infty$
and $\mu=d^2/N\to\infty$ since $b>3/2$.

\term{Pruning expensive edges.}
Delete an edge of $G_0$ if at either endpoint more than $C_0N/d$
partners complete a marked wedge with that endpoint as centre.
A marked wedge charges only two edges. By Lemma~\ref{rt:lem:marks}
there are $O_F(N^2)$ marked wedges, so the deletion costs
$O_F(Nd/C_0)$ edges. Choose $C_0$ large and write $G$ for the
remainder. At a surviving edge $XC$ we have
\begin{equation}\label{mk:edge}
 \big|\{B\in N_G(X)\setminus\{C\}:\ (B,C;X)
                   \text{ is marked in }G_0\}\big|\le C_0N/d .
\end{equation}
All codegrees $h$ below are in $G$. Wedge marks remain fixed in $G_0$.
Only $e(G)\gtrsim Nd$ and $\Delta(G)=O(d)$ pass into the next
count. We use no lower bound on individual degrees in $G$.

Summing wedges gives $\sum h=\Theta(Nd^2)$ on either shore by
convexity and the degree bound. Cauchy--Schwarz gives
$\sum h^2\gtrsim d^4$. Since $Nd^2=o(d^4)$,
\[
 J\gtrsim d^4,\qquad N^2+\sum h^2=O(J).
\]
A square fails if any wedge is marked or either diagonal has
$h<K$. There are $O_F(N^2)$ failures, by Lemma~\ref{rt:lem:marks}
and the bound $K^2$ per small diagonal. Fix a small $\delta>0$.
For $h=h(a,b)\ge K$ let $V(a,b)$ consist of the members of $U(a,b)$
with at most $\delta h$ failed partners in that group.
Put $V=\varnothing$ when $h<K$. On either shore
\[
                 \sum h\,|U\setminus V|=O_{F,\delta}(N^2).
\]
Indeed each omission in a large group charges more than $\delta h$
failures, each charged a bounded number of times. The small groups
cost at most $K^2N^2$. Each retained member has a nonfailed partner
since $h-1>\delta h$, so it supplies a good wedge.

\term{Selecting column pairs.}
Name the shores so at least half the squares have column codegree
at least row codegree. For distinct columns $X,i$ put
$h_i=h(X,i)$ and $V_i=V(X,i)$. Call distinct $A,B\in V_i$ eligible
partners if $h(A,B)\le h_i$. Keep $X,i$ if $h_i\ge c\mu$ and
there are at least $ch_i^2$ ordered eligible pairs. Small groups
cost $O(c^2d^4)$ squares, omitted members cost
$O_{F,\delta}(N^2)$, and groups failing the last test contribute
at most $c\sum h_i^2=O(cJ)$ eligible pairs. Thus
$\sum_{\rm kept}h_i^2\gtrsim J$ for small fixed $c$. This choice
of $c$ is independent of $\delta$ because $N^2=o(J)$ for every
fixed $\delta>0$.
In a kept group let the candidates be the rows $B\in V_i$
with at least $ch_i/2$ eligible partners $A$. By averaging
there are at least $ch_i/2$ candidates.

Call a nonfailed square on rows $D,E\in V_i$ and kept columns
$X,i$ a tip $(X,D,E,i)$. The term refers to the variable column
$i$ with the other three labels fixed. Since $|V_i|\ge c h_i$,
each $D\in V_i$ has at least $|V_i|-1-\delta h_i$ possible
partners $E$. Choose $\delta<c/8$ after fixing $c$. This gives
$\Omega(J)$ tips. Each tip admits at least
$|V_i|-2-2\delta h_i=\Omega(h_i)$ choices of $C\in V_i$
outside $D,E$ for which the squares on $D,C$ and $E,C$ over
$X,i$ both succeed.

\term{An optional restriction.}
When using the triple test retain only choices of $C$ with
$T(D,E,C)<K'$ from Lemma~\ref{mk:triple}. At most
$\sum_{T\ge K'}T^2=O(J)$ tuples $(D,E,C,X,i)$ are lost, since
both $X,i$ are common neighbours of the three rows. Discard a
tip if at least half its choices were lost. Each discarded tip
accounts for $\Omega(\mu)$ losses, so only $O(J/\mu)=o(J)$ tips
are discarded. All remaining tips still have $\Omega(h_i)$ choices.
This restriction precedes the grouping of tips below. In the return
case we keep all the original choices of $C$. The bound on $j$ then
comes from the return test alone.

\term{Pairing tips.}
Group the remaining tips by $X,D,E$. Write $g$ for the number
in the group and $h=h(D,E)$. Discard groups with $g<\gamma h$
or $g<\gamma\mu$. They cost $O(\gamma J)$ tips since
\[
 \sum_{X,D,E}h\le\sum_{D,E}h(D,E)^2,\qquad
 \#\{\text{groups}\}\le\sum_{D,E}h(D,E)=O(Nd^2).
\]
Discard row pairs with more than $\beta h^2$ failed ordered pairs
of columns in $U(D,E)$. This costs $O_F(N^2/\beta)$ tips since
each such row pair accounts for at most $h^2$ tips over all $X$.
Choose $\gamma$ small, then $\beta<\gamma^2/4$. We retain
$\sum g\gtrsim J$. At least
$g(g-1)-\beta h^2=\Omega(g^2)$ ordered pairs $i,j$ in each
retained group make all three squares on $D,E$ and two of $X,i,j$
nonfailed, since $g\ge\gamma\mu\to\infty$. Choose $C$ from the
retained choices for $j$, in $\Omega(h_j)$ ways. The resulting
squares together certify every wedge in both rectangles of the
list template. Only $j$ has supplied $C$. We do not require
$C\in V_i$ or even the edge $Ci$.

\term{Recovering two rows.}
For fixed $X,C,i$ define
\[
 \mathcal B(X,C,i)=\{b\in V_i\setminus\{C\}:(b,C;X)\text{ is good}\}.
\]
We need a bound only when $X,C,i$ occur in the construction above.
Fix one realization with roots $D,E$ and second column $j$.
Its good rectangles give $D,E\in\mathcal B(X,C,i)$.
If the list had at least $k+2$ members, we could take $k$ outside
$D,E$ and obtain the list template. Each such $b\in V_i$ supplies
the good wedge $(X,i;b)$. Thus $|\mathcal B(X,C,i)|\le k+1$.
This one set works for the roots of every realization with these
three fixed inputs.

Choose a candidate $B$ outside this list and outside $C$, still
in $\Omega(h_i)$ ways. Count each resulting tuple
\[
                           (X,C,B,i,D,E,j)
\]
once. There are $O(Nd)$ choices for $XC$ and then $O(N/d)$ choices
for $B$ by \eqref{mk:edge}, since $(B,C;X)$ is marked.

\term{Recovering the first column.}
Fix $X,C,B$ and let $I$ be the set of possible values of $i$.
For each $i\in I$, let $A_i$ denote the eligible partners of $B$
outside $\mathcal B(X,C,i)$ and $C$. Then
$|A_i|\ge ch_i/2-k-2\gtrsim h_i$. Although the excluded list varies
with $i$, every member $A$ of the union makes $(A,C;X)$ marked.
Thus $|\bigcup_{i\in I}A_i|=O(N/d)$ by \eqref{mk:edge}.
Interchanging the two finite sums gives
\[
 |I|\lesssim\sum_{i\in I}\sum_{A\in A_i}\frac1{h_i}
 =\sum_{A\in\bigcup A_i}\ \sum_{i:\ A\in A_i}\frac1{h_i}
 \le \sum_{A\in\bigcup A_i}\frac{h(A,B)}{h(A,B)}
 =O(N/d).
\]
Indeed each contributing $i$ belongs to $U(A,B)$, and eligibility
gives $h_i\ge h(A,B)>0$. This counts distinct $i$ only. The partner
$A$ is an auxiliary choice and never a label of a counted tuple.
Once $i$ is known the bounded list recovers $D,E$ at constant cost.

\term{The last column.}
In general there are at most $h$ choices for $j$. Give each tuple
weight $1/h$ in this case. With the return test there are fewer
than $r$ choices given $X,D,E,C$, since each $j$ gives a good
rectangle on $D,E,C$ and $X,j$, and the test requires no further
conditions among these columns. With the triple test there are
fewer than $K'$ choices because $j$ belongs to the restricted
triple neighbourhood. Give each tuple weight one in either improved
case. The resulting totals $W_1$ in the list-only case and $W_0$
in the improved cases satisfy the same upper bound
\[
                       O\bigl(Nd(N/d)^2\bigr)=O(N^3/d).
\]

Every ordered pair of tips selected above supplies
$\Omega(h_jh_i)=\Omega(\mu^2)$ choices of $C,B$. Each tuple
identifies both tips and both choices. Thus
\[
 W_1\gtrsim\mu^2\sum g^2/h\gtrsim\mu^2 J\gtrsim d^8/N^2
\]
since $g\ge\gamma h$. In the improved cases put $P=\sum g^2$.
Cauchy--Schwarz over the $O(Nd^2)$ retained groups gives
\[
 J^2\lesssim Nd^2 P,\qquad
 W_0\gtrsim\mu^2P\gtrsim\mu^2J^2/(Nd^2)\gtrsim d^{10}/N^3.
\]
Combining yields $d^9\lesssim N^5$ or $d^{11}\lesssim N^6$.
Either contradicts $d/N^{b-1}\to\infty$ at the corresponding
exponent.
\end{proof}

\term{Checking the finite hypotheses.} The independent verifier rebuilds the graph after each deletion, the named and anonymous requests, the injection into each template and the rational linear combination. Across 97 benchmark keys it checks 135 occurrences, including earlier improvements. Of these, 36 use only a list, 42 use a return and 57 use a triple. These are 98 distinct leaf records and 234 reduction plans. All 1,091 deliberately invalid variants were rejected. The counting argument above is a mathematical premise of that check.
\section{Three roots and a matching}\label{match:section}

A separate argument settles three cases in which the archived
\code{match} leaf supplied an equality. We will use the final map
directly on the input graph. This avoids any dependence on the
earlier improvements stored in the same proof tree.

Fix an integer $s\ge1$. The template has rows $x,y,z_0,\ldots,z_{s-1}$
and columns $t,b_0,\ldots,b_{s-1}$. Its required edges are
\[
             xb_i,\quad yb_i,\quad z_i b_i,\quad z_i t
                 \qquad(0\le i<s).
\]
Thus removing $x,y,t$ leaves a matching. Require every pair of
distinct vertices on the same shore of the template to be rich,
including pairs in different matching edges. A pair is rich if it has
at least $K$ common neighbours in the original bipartite host.
Otherwise it is light.

\begin{theorem}\label{match:theorem}
For fixed $s,K$ the template with all these requirements occurs
in the bipartite subgraph of Proposition~\ref{prop:regular} at
$b=3/2$ whenever $d/\sqrt N$ is sufficiently large.
\end{theorem}

\begin{proof}
Suppose to the contrary that $d^2/N\to\infty$ along a sequence
avoiding the template. Let $G$ be the bipartite host. For each
oriented edge $ac$, count the light partners of $a$ inside $N_G(c)$.
The sum over oriented edges is at most $KN^2$, by counting common
neighbours of ordered light pairs. Delete each edge where either
count exceeds $d/64$. This costs $O_K(N^2/d)=o(Nd)$ edges. Next
peel vertices of degree below $d/8$, at cost at most $Nd/8$.
The remaining graph $G'$ has $\Omega(Nd)$ edges, minimum degree at
least $d/8$ and maximum degree $O(d)$. Richness still refers to $G$.

Write $D(a,b)$ for codegree in $G'$, with $D(a,a)=\deg_{G'}a$.
Sum over ordered row pairs, including the diagonal, to set
\[
 S=\sum_{x,y}D(x,y)^2 .
\]
The same sum over column pairs equals $S$, by exchanging the two
pairs in a closed four-step walk. Since
$\sum_{x,y}D(x,y)=\sum_c\deg_{G'}(c)^2\asymp Nd^2$,
Cauchy--Schwarz gives $S\gtrsim d^4$. Diagonal terms and terms with
$D(x,y)<K$ together contribute $O_K(Nd^2)=o(S)$.

\term{The second moment.}
Fix distinct rows $x,y$ with $D(x,y)\ge K$. For a column $t$,
list the pairs $(b,z)$ giving a single matching edge of the
template in $G'$. Require five distinct vertices and rich pairs
$xz,yz,bt$. Denote the length of the list by $M_{xyt}$.
Each common neighbour $b$ of $x,y$ allows at least
$d/8-2d/64-2$ choices for $z$, by applying the deletion test
to $xb,yb$. Each $z$ then allows at least $d/8-d/64-1$
choices for $t$ by the test at $bz$. Consequently
\[
 \sum_t M_{xyt}\gtrsim D(x,y)d^2,\qquad
 W=\sum_{x,y,t} M_{xyt}^2\gtrsim S d^4/N ,
\]
where the second inequality uses Cauchy--Schwarz separately for
each retained row pair.

\term{The four possible conflicts.}
Two entries $(b,z),(b',z')$ of a list conflict if a coordinate
coincides or if one of the new same-shore pairs is light. We bound
the number of ordered conflicts over all lists. A single entry
already avoids the roots and meets every richness requirement
involving a root. The two coordinates lie on opposite shores,
so there are no further cross-entry collisions to test.
\begin{enumerate}
\item If $b=b'$, choose $z,z'$ and then $b,t$ in their common
neighbourhood. Summing costs at most $S$. Choosing $x,y$ among
neighbours of $b$ gives $O(Sd^2)$.
\item If $z=z'$, fix $x,y$ and write $m=D(x,y)$. For each $z$
let $T_z$ count common neighbours of $x,y,z$ in $G'$.
There are at most $T_z^2$ choices of $b,b'$ and $O(d)$ of $t$.
Since $T_z\le m$ and $\sum_z T_z=O(dm)$, the total after summing
over $x,y$ is $O(Sd^2)$.
\item If $z,z'$ are distinct and light, choose $x,y,b,b'$ in
at most $S$ ways, then $z,z'$ in $O(d^2)$ ways. There are fewer
than $K$ choices of $t$.
\item If $b,b'$ are distinct and light, they allow fewer than $K^2$
ordered pairs $x,y$. Given $t,b,b'$, the number of choices of
$z,z'$ is at most $D(t,b)D(t,b')$. The total is at most
\[
 K^2\sum_t\left(\sum_b D(t,b)\right)^2=O_K(Nd^4)
\]
because each inner sum counts two-step walks from $t$.
\end{enumerate}

For $s=1$ the lower bound on $W$ already suffices. For $s\ge2$,
draw $s$ independent uniform entries with replacement from a
nonempty list. If no two conflict, these entries give the entire
template. Hence in an avoiding host the conflict probability
for two draws is at least $1/\binom{s}{2}$ by the union bound.
Multiplying by the square of the list length and summing gives
\[
 S d^4/N\lesssim W\lesssim Sd^2+Nd^4\lesssim Sd^2 .
\]
The last step uses $S\gtrsim d^4$ and $N\le d^2$. This contradicts
$d^2/N\to\infty$.
\end{proof}

\begin{corollary}\label{match:examples}
Each of the following three targets satisfies
$\ex(n,F)=\Theta(n^{3/2})$.
\end{corollary}

\begin{proof}
Use $s=3$ and $K>12$. The slashes below separate consecutive rows.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Target & Input matrix\\ \midrule
\code{extra57\_002} & \code{1001101/1110100/1000110/0010010/0101011}\\
\code{h166\_distinct\_cap} & \code{1110000/1110000/1001110/0101101/0011011}\\
\code{t55\_14\_082} & \code{00011/00111/11001/11010/11100}\\
\bottomrule
\end{tabular}
\end{center}
Number rows before columns, starting at zero. In the same order
of targets the following table gives the deleted labels, the images
of the remaining labels in increasing order, and two rows and two
columns spanning a square in the original input.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Deleted & Images & Square\\ \midrule
$3,6,8$ & $b_0,b_1,b_2,t,x,z_1,y,z_2,z_0$ & $0,1\,|\,5,9$\\
$9,10,11$ & $x,y,z_0,z_1,z_2,b_0,b_1,b_2,t$ & $0,1\,|\,5,6$\\
$0$ & $t,b_0,b_1,b_2,x,y,z_2,z_1,z_0$ & $0,1\,|\,8,9$\\
\bottomrule
\end{tabular}
\end{center}
Each deleted set is independent and consists of degree-two vertices.
All remaining edges map to required template edges, with a global
exchange of shores in the first and last examples. The pairs to
restore are respectively
\[
 \{(7,10),(1,4),(0,4)\},\quad
 \{(2,3),(2,4),(3,4)\},\quad
 \{(8,9)\}.
\]
Each pair is rich, so choose a fresh common neighbour in $G$ at
each restoration. The theorem and Proposition~\ref{prop:regular}
give the claimed upper bound. The indicated squares and
Theorem~\ref{target:square} give the matching lower bound.
\end{proof}

The independent check of the three direct certificates uses the displayed maps and
does not certify any other branch of the historical dispatcher.
% End chapters/marked.tex
% Begin chapters/expand.tex
\chapter{Square extensions and overlapping copies}
\label{exd:chapter}

The historical rule \code{expand} counts squares and projects one
chosen extension of each square onto a small set of labels.
Many extensions in a fibre need not be disjoint off the prescribed
labels. They might all agree at one more label. The certificate
allows the set of shared labels to grow, and supplies a different
map of the target when the overlap changes. We prove the rule and
examine the exact exponents in the archive that use it.

\section{Growing from any square}

A \emph{seed} $T$ starts with the square on shores $\{0,1\}$
and $\{2,3\}$. Each step adds a fresh vertex adjacent to exactly
two earlier vertices $u,v$ that already have at least two common
neighbours. Call a pair of positions \emph{marked} if it has at
least two common neighbours in the final seed. Fix a square $Q$
of $T$ and put $s=|V(T)|$.

\begin{lemma}\label{exd:restart}
There is a growth order of $T$ starting with $Q$.
\end{lemma}
\begin{proof}
Induct on the number of additions. Let $w$ be the last vertex
of the given order, with neighbours $u,v$. If $w$ lies outside
$Q$, grow $T-w$ first. Otherwise $Q$ uses $u,v,w$ and an earlier
common neighbour $z$ of $u,v$. Choose another such earlier vertex
$z'\ne z$. Starting with $Q$, add $z'$ at $u,v$, using $w,z$
as the two witnesses. Now grow $T-w$ from the square on
$u,v,z,z'$ by induction. The extra vertex $w$ has no required
neighbours beyond $u,v$.
\end{proof}

Work in a bipartite host $G$ obtained by regularization at exponent
$3/2$, with at most $N$ vertices, $\Theta(Nd)$ edges and degrees
between $d$ and $512d$. The degree scale can be taken arbitrarily
large. Count labelled copies of $Q$ in a fixed assignment of its
shores. Write $J$ for their number and $h(u,v)$ for host codegree.
If $X$ denotes the first shore, then
\[
 J=\sum_{u\ne v\in X}h(u,v)(h(u,v)-1),\qquad
 d^4\ll J+Nd^2 .
\]
Indeed the sum of the codegrees over ordered distinct pairs is
$\Theta(Nd^2)$ by counting wedges centred on the other shore.
Apply Cauchy--Schwarz over at most $N^2$ pairs.

\begin{lemma}[Cleaning all marked pairs]\label{exd:clean}
Fix $K>2s$. All but $O_{s,K}(N^2)$ of the labelled squares
extend to injective copies of $T$ in which every marked pair
has host codegree at least $K$.
\end{lemma}
\begin{proof}
At round zero discard squares with either opposite pair of
codegree below $K$. Each such pair contributes at most $K^2$
choices of the other two positions. Fix $\epsilon=1/(4s)$.
Keep all discards from previous rounds. For each of the four
positions, group squares by the other three entries. The two
neighbours of the varying position have codegree $h$, so each
group has at most $h$ entries. Discard a whole group if more than
$\epsilon h$ entries were discarded by the previous round. For a
given position the groups are disjoint. Thus the discard count
increases by a factor at most $1+4/\epsilon$ per round. The test
is invariant under every symmetry of the square, since it includes
all four positions. Equivalently one may view the discards as sets
of unlabelled squares and count their ordered representations.

Begin with a square surviving $s-4$ rounds and use
Lemma~\ref{exd:restart}. With $j$ additions left, require that
every square already built has survived round $j$. When adding a
vertex to $u,v$, let $h$ be their host codegree. Their images
lie opposite in an old square, so $h\ge K$. For each earlier
common neighbour $z$, use a second one to exhibit an old square
through $u,v,z$. Vary the fourth slot. At most $\epsilon h$
eligible choices fail the round $j-1$ test for this triple.
Every new square of the seed has this form, since the new label
has just two earlier neighbours. Extra host edges impose no
conditions. At most $s\epsilon h+s<h$
choices are excluded in total, including reused images.
At the end every marked pair lies on a square surviving round zero.
\end{proof}

\section{When a colouring gives an embedding}

Let $F$ be the input graph and $p=\max\{2,|V(F)|\}$. Choose
$K>ps+p$ and assume $d>K$. A colouring assigns each label of $F$
a position of $T$ or the symbol $*$, encoded by $-1$. The starred
vertices are independent and have degree at most two. All edges
between unstarred vertices must map to edges of $T$. The two
neighbours of a starred degree-two vertex must map to a marked
pair. On the unstarred vertices form a graph $L$ consisting of
their original edges and an extra edge between the two neighbours
of each starred degree-two vertex.

For $S\subseteq V(T)$ say that the colouring \emph{passes} $S$ if
\begin{enumerate}
\item every position in $S$ occurs as a colour at most once,
\item in each component left in $L$ after removing all vertices
coloured in $S$, the colours are distinct.
\end{enumerate}
In particular the extra edges must be inserted before the
components are computed.

\begin{lemma}[Private components]\label{exd:private}
Suppose $p$ cleaned copies of $T$ agree on $S$ and their sets
of images outside $S$ are pairwise disjoint. A colouring passing
$S$ forces an ordinary copy of $F$ in $G$.
\end{lemma}
\begin{proof}
Use the common images for colours in $S$. Assign a different
copy of $T$ to each remaining component of $L$ and place each
vertex at its colour in that copy. The two conditions and
disjointness give an injection. Every edge of $L$ has both
ends represented together in at least one copy, including edges
with one or both ends shared. Consequently each demand for a
degree-two centre has at least $K$ possible images. A starred leaf
has at least $d$ choices and an isolated label can be placed freely.
Even avoiding all $ps$ seed images and all previously added labels
leaves a choice at every step.
\end{proof}

\section{A bounded fibre over the roots}

\begin{theorem}[Overlap coverage]\label{exd:overlap}
Choose as root set $R$ either two positions or the three vertices
of a two-edge path of $T$. Suppose there is a passing colouring for
each set
\[
 R\subseteq S\subseteq V(T),\qquad Q\not\subseteq S .
\]
Then $\ex(n,F)=O(n^{3/2})$, with $F$ and the certificate fixed.
The same upper bound holds if one colouring passes $V(T)$.
\end{theorem}
\begin{proof}
Suppose $G$ avoids $F$. For every surviving labelled square choose
\emph{one} cleaned extension with that restriction to $Q$. Denote
the family by $\mathcal A$ and put $P=\max\{1,|\mathcal A|\}$.
Thus $J\ll N^2+P$. If a colouring passes $V(T)$, all its unstarred
colours are distinct and a single cleaned extension suffices by
the placement argument above. In this case $\mathcal A$ is empty.

For the other case fix the images of $S\supseteq R$. We show that
the corresponding fibre has size at most
\[
 C^{s-|S|},\qquad C=(p-1)s^2.
\]
If $Q\subseteq S$ the fibre has at most one member by the choice
of extensions. Otherwise take a maximal subfamily with disjoint
sets of images outside $S$. It has at most $p-1$ members by
Lemma~\ref{exd:private}. The union of these private image sets
has size at most $(p-1)s$ and meets every private set in the
fibre. Each member therefore fixes some additional position at
some image in this union. The position is read in the member
being counted. The same image may occupy a different position in
the maximal subfamily. There are at most $C$ such choices.
Induction on $s-|S|$ bounds the union of the corresponding
smaller fibres as claimed.

The number of root placements is at most $N^2$ for two positions
and at most $N(512d)^2$ for a two-edge path, by fixing the middle
vertex first. In all cases
\[
 d^4\ll J+Nd^2\ll N^2+Nd^2.
\]
Setting $t=d^2/N$ gives $t^2\ll1+t$, hence $d=O(\sqrt N)$.
The host reduction gives the stated bound.
\end{proof}

\begin{remark}\label{exd:code}
The record chooses a nonadjacent pair with zero or one common
neighbour, adding that neighbour to $R$ when present. A zero
root mask denotes the single-copy test. Otherwise the number of
required overlap sets is
\[
 2^{s-|R|}-2^{s-|R\cup Q|}.
\]
At each set at least one colouring must pass. The list of
counts records the first successful colouring in each case.
The generator may use a small number of trial copies to find
colourings. The proof uses up to $p$ copies and checks all the
overlaps. The historical cost is $s-3$, at most six, and this
leaf accepts targets of order at most twelve. The colouring need
not impose a prescribed orientation on a disconnected target.
\end{remark}

\section{A complete eight-vertex calculation}

Consider the archive record \code{g44\_11\_06} with matrix
\[
 \begin{pmatrix}
 0&0&1&1\\ 1&1&0&1\\ 1&1&0&1\\ 1&1&1&0
 \end{pmatrix}.
\]
Start at $Q=\{0,1,2,3\}$. Add position $4$ at $0,1$ and position
$5$ at $2,3$. Take $R=\{4,5\}$. The middle columns below give the
colours of the rows and columns of the matrix, in order.
The last column lists $S\setminus R$ as strings of positions,
assigning each set to its first passing map.
\[
\begin{array}{c|cc|l}
 &\text{Rows}&\text{Columns}&S\setminus R\\ \hline
1&0015&2324&\varnothing,\ 1,\ 3,\ 13\\
2&1015&2324&0,\ 03\\
3&{*}015&2324&01,\ 013\\
4&0015&2334&2,\ 12\\
5&1015&2334&02\\
6&{*}015&2334&012\\
7&0015&23{*}4&23,\ 123\\
8&1015&23{*}4&023
\end{array}
\]
For the first map, removing the vertices of colours $4$ and $5$
leaves a single edge with colours $0,2$ and a square with colours
$0,1,2,3$. Sharing either repeated colour $0$ or $2$ fails, while
$1$ and $3$ may be shared independently. In the third map the
starred row requires the pair $2,4$, witnessed by $0,1$. In the
seventh map the starred column requires $0,5$, witnessed by $2,3$.
The table covers all fifteen proper subsets of $Q$. Theorem~\ref{exd:overlap}
gives the upper bound, and the two equal rows contain a square,
giving the matching lower exponent.

\section{Scope of the archive check}

In the $1{,}575$ main records at budget $100$, counting the
improving steps once each and omitting duplicate winner fields,
there are $41$ occurrences of this leaf in $40$ records.
Reconstructing the seeds, checking the colour constraints and
enumerating the overlap sets gives $406$ listed colourings and
$876$ required tests. Thirty seeds have six positions, seven have
seven and four have eight. Forty occurrences use two-position roots.
The only three-position root is the path on $\{0,4,6\}$, with
middle vertex $0$, in \code{sample\_034}. Its fourteen cases use
thirteen colourings. The independent archive check
requires a nonzero root mask. The
single-copy case is justified separately by the theorem.

Among the $54$ rows whose equality is lost under the original
A1 review filter, $37$ have a final proof using this rule. In $25$
the theorem applies directly. Eleven attach a square to a pattern
covered by the theorem, in five cases first adding the shared edge
to the target. The remaining record \code{R03-R02} uses two
such patterns. Each of these twelve attachments has an
endpoint-interchanging automorphism on one piece.

To verify this last use of ordinary bounds, consider the piece
with the automorphism. In the blocking argument for a shared edge,
allow its root to land in either direction. The sampled graph
then avoids the piece as an ordinary graph. A good host edge
supports an extension avoiding the other piece's private vertices.
If the ends are reversed, precompose with the recorded automorphism.
An added edge can be forgotten after embedding. All $37$ original
matrices contain a square. For each sufficiently large $n$, choose
the largest power of two $q$ with $2q^2\le n$. The incidence graph
of the $q^2$ points and the $q^2$ lines $y=ax+b$ over the field of
order $q$ has $q^3$ edges and no square, since two distinct points
lie on at most one such line. Add isolated vertices to reach $n$.
Since $q>\sqrt{n/8}$, all $37$ targets have extremal number
$\Theta(n^{3/2})$.

This calculation concerns the final deductions. Earlier steps in
the same records can invoke different historical lemmas. The
argument leaves their review status and the software's acceptance
policy unchanged.
\section{A tip exclusion proved by the same square argument}
\label{exd:excluded}

One further equality has a different historical label.
The last inner step for \code{sample\_077} has rule \code{keys},
mode \code{tips}, three arms and a positive \code{base} test.
Its only counting row is $d^2\le N$ on the exponent scale.
The word \code{excluded} records the outcome of the test.
The following argument supplies the missing implication.

\begin{proposition}\label{exd:base}
A positive \code{base} test in tip mode gives an ordinary upper
bound $O_F(n^{3/2})$. The same holds for the \code{pair} test
in this mode.
\end{proposition}
\begin{proof}
Write $X,i_1,\ldots,i_r$ for the named columns, with $r=2$ or $3$.
Begin with rows $D,E$ on columns $X,i_1$. Append the remaining
columns at $D,E$, which already have two common neighbours.
We now have all incidences between $D,E$ and the named columns.

For each tip $i_a$ append the required distinct rows on $X,i_a$.
For each pair of tips $i_a,i_b$ append the required distinct rows
on $i_a,i_b$. Every addition is legal because the chosen columns
have the two witnesses $D,E$. This realizes the row classes of
the base test with any prescribed finite supplies. The pair test
uses just two tips and the first kind of additional row.

Every row pair declared rich by either test is marked in this
seed. Indeed $D,E$ see all the columns, two members of the same
first kind of class share $X,i_a$, and every added row shares its
two columns with each of $D,E$. No richness between different
additional classes is needed. Assign the target rows injectively to
the indicated classes, respecting their capacities. The finite test
places some target columns injectively on named columns. Each
remaining column has at most two neighbours, and a pair of required
neighbours is declared rich. Giving those remaining columns colour
$*$ therefore passes the single-copy test of
Theorem~\ref{exd:overlap}. We use the cleaning and the single
extension from that theorem. With only one copy there is no
overlap to check. Transposing the target is harmless for an
ordinary bound.
\end{proof}

\begin{example}[The twelve labels of \code{sample\_077}]
The archived row strings are
\[
 \mathtt{011110/011000/010100/011011/100110/110001}.
\]
Read the transpose. In the original order the rows become columns
$(X,U,V,i,j,k)$ and the columns become rows $(C,D,A,B,E,T)$.
The two shared rows are $D,E$. The first two tip classes supply
$A,B$ on $X,i$ and $X,j$. The other two rows $C,T$ lie on
$j,k$ and $i,k$. The remaining columns $U,V$ require $D,A$
and $D,B$, respectively.

Here is a shorter finite witness. Give positions $0,1,2,3$ to
$D,E,X,i$. Append $j,k,A,B$ as positions $4,5,6,7$ at the
successive pairs
\[
 (0,1),\quad (0,1),\quad (2,3),\quad (2,4).
\]
The single colouring, now listed in the original matrix order, is
\[
 (2,*,*,3,4,5\mid *,0,6,7,1,*).
\]
To check the four stars directly, the middle column below lists
their two neighbours and the last column gives two earlier
witnesses.
\[
\begin{array}{c|c|c}
 \text{Label}&\text{Required pair}&\text{Common neighbours}\\ \hline
 C&4,5&0,1\\
 T&3,5&0,1\\
 U&0,6&2,3\\
 V&0,7&2,4
\end{array}
\]
Restoring all four positions gives exactly the eighteen input
edges together with $jD$ and $kE$. The square on $D,E,X,i$
already belongs to the input. The square-free incidence graphs
used above give the matching lower bound. Thus
$\ex(n,F)=\Theta(n^{3/2})$.

The alternative single-copy witness has historical expansion cost
five. The recorded tip proof has cost three. This example lies
outside the preceding count of $37$ because that count follows
the stored rules. The argument here concerns the two specified
tip tests only. Other uses of the name \code{excluded}, in
particular the fork cases, require separate arguments.
\end{example}
% End chapters/expand.tex
% Begin chapters/roots.tex
\chapter{Forest embeddings in weighted edge links}
\label{rt:chapter}

Suppose we must place two trees in a link and then join one vertex
from each tree by a path of length two in the host. An embedding of
the forest need not put the two endpoints in a pair with a spare
common neighbour. Weighting a link edge by an inverse codegree gives
enough freedom to avoid this obstruction. The two endpoints must lie
on a particular shore and in different trees.

This chapter treats the \code{roots} rule of the historical unified
proof trees. We prove a bound with a constant depending on the target
and give finite witnesses for eleven archived examples. The distinction
between this particular rule and the full \code{diagram} importer is
important. A proof of one rule gives no information about the other
imported rules.

\section{A reduction of the target}

All graphs are simple. We want an injective copy of a fixed bipartite
graph $F$ with $f$ vertices and at least one edge. Additional edges
between images are allowed. The labels of $F$ have prescribed shores.
For two distinct vertices $a,b$ on one shore of a host $G$, write
\[
       h(a,b)=|N_G(a)\cap N_G(b)|.
\]
A \emph{wedge} $(a,b;c)$ consists of the unordered tip pair $\{a,b\}$
and a common neighbour $c$. We shall define a sequence of increasingly
restrictive goodness conditions on wedges.

\begin{definition}[States and reductions]\label{rt:def:reduction}
A state consists of the surviving labels, a bipartite graph on them,
and a set of demands. A demand $(a,b;c)$ requires a good wedge at
the specified centre $c$, so the graph must include $ac$ and $bc$.
A demand $(a,b;*)$ requires the existence of a good centre in the
host. This centre need not be a new vertex. Start with $F$ and no
demands.

Delete a label $u$ of current degree at most two. Count all edges,
including auxiliary edges. Erase its incident edges and all demands
mentioning it. Update the state using the demands just before deletion.
\begin{enumerate}
\item If $u$ has degree at most one, it must occur in no demand as
a tip.
\item If $N(u)=\{a,b\}$, add $(a,b;*)$. For each former tip pair
$\{u,w\}$, add $(a,b;w)$ and both edges $aw,bw$.
\end{enumerate}
For each pair keep every named centre. An anonymous demand may be
discarded when at least one named centre remains for that pair.
\end{definition}

The rule preserves the incidence condition on named demands.
In particular, if a deleted tip $u$ belonged to a named demand,
its former centre must have been one of its current neighbours.

\begin{definition}[Terminal configuration]\label{rt:def:terminal}
Choose surviving anchors $x,v$ on opposite shores. The graph
remaining after deleting both anchors must be a forest $L$. Its
labels on the shore of $x$ form $Z$, and those on the shore of $v$
form $T$. We may add the edges $xv$, $xt$ for all $t\in T$, and
$vz$ for all $z\in Z$. Every outstanding demand must have one of
the following forms.
\begin{enumerate}
\item The tip pair is $\{x,z\}$ or $\{v,t\}$. A named centre must
be adjacent to both tips.
\item The tips are $z,z'\in Z$ in distinct components of $L$.
Only $v$ or $*$ is allowed as centre.
\end{enumerate}
Isolated labels count as components.
\end{definition}

\begin{theorem}[Forest rule]\label{rt:thm:forest}
If a finite sequence of reductions of $F$ reaches a terminal
configuration, then
\[
                      \ex(n,F)=O_F(n^{3/2}).
\]
In a bipartite host the conclusion holds even if the two target
shores must map to prescribed host shores.
\end{theorem}

We first establish two auxiliary facts. The first concerns the
reversal of a reduction. The second constructs a distribution on
forest embeddings.

\section{Good wedges and the return of a vertex}

Fix constants $K>2(f+1)$ and $\epsilon=1/(4f)$. We shall increase
$K$ when selecting the forest. The host and all its codegrees stay
fixed during the construction. Mark at level zero every wedge with
$h(a,b)<K$. At level $j+1$ keep all previous marks and mark
$(a,b;c)$ if more than $\epsilon h(a,b)$ other common neighbours
$c'$ form with $a,b,c$ a square containing a level-$j$ marked wedge.
A wedge is good at level $j$ if it is unmarked at that level.

\begin{lemma}[Cost of marking]\label{rt:lem:marks}
For a host on at most $N$ vertices, let $M_j$ be the sum of $h(a,b)$
over the level-$j$ marked wedges $(a,b;c)$ on both shores. Then
\[
                     M_j\le K^2(1+4/\epsilon)^j N^2 .
\]
There are at most $M_j$ marked wedges and at most $M_j$ squares
containing a marked wedge.
\end{lemma}
\begin{proof}
At level zero, a tip pair of codegree $h<K$ contributes $h^2$.
Each marked wedge lies in $h-1$ squares, and $h\ge1$ for a wedge.
Hence the two cardinality bounds follow. A new mark at level $j+1$
charges more than $\epsilon h$ incidences with squares containing
a level-$j$ mark. Each such square can be charged by at most four
wedges. The mass of new marks is at most $4M_j/\epsilon$.
\end{proof}

\begin{lemma}[Reversal]\label{rt:lem:reverse}
Suppose both shores have more than $f$ vertices and the minimum
degree exceeds $f$. If the state after one reduction embeds with
all demands good at level $j\ge1$, then the state before the
reduction embeds with all demands good at level $j-1$. For a
deletion of degree zero or one the same level $j$ suffices on
both sides, even when $j=0$.
\end{lemma}
\begin{proof}
Identify the surviving labels with their images. A label of degree
zero or one can be restored greedily. It was neither a tip nor a
named centre, since a centre has at least two incident edges.

For degree two let $a,b$ be the two neighbours. Use every named
centre required for $a,b$ in the reduced state. If none is named,
choose one good centre supplied by the anonymous demand. Let $P$
be the resulting nonempty set. We have $|P|\le f$ and $h=h(a,b)\ge K$.
For each $c\in P$, at most $\epsilon h$ alternative centres make a
square with $c$ that has a level-$(j-1)$ mark. Exclude all these
alternatives, all used images and the selected centres. At most one
selected centre lies outside the used images. The number of choices
remaining is at least
\[
                    (1-f\epsilon)h-(f+1)>0 .
\]
Take one for the restored $u$. Every square on $a,b,u,c$ with
$c\in P$ has all four wedges good at level $j-1$. In particular
$(a,b;u)$ is good, which recovers any demand centred at $u$.
For each old tip pair $u,w$ we have $w\in P$ and both $(u,w;a)$
and $(u,w;b)$ are good. These cover every possible old named centre
as well as an anonymous request. The surviving demands remain good
by nesting. If an old anonymous request was suppressed by a new
named one, that named centre also certifies existence.
\end{proof}

Thus after $r$ deletions we need only embed the terminal state
with level-$r$ goodness. In the remaining argument put $M=M_r$.
All constants may depend on $F$ and the chosen reductions.

\section{Constructing the weighted links}

Suppose the asserted upper bound fails. A random bipartite cut
keeps at least half the edges in expectation, so it suffices to
treat bipartite hosts. In the case of prescribed shores, start
directly with such a host. On a sequence of counterexamples choose
a subgraph maximizing $m/N^{3/2}$, where $m$ and $N$ are its numbers
of edges and vertices. This ratio tends to infinity.

Set $d=m/(4N)$. There are $s\le N/128$ vertices of degree
above $256m/N$. If $s>0$, keep them and a uniformly chosen set of
$s$ other vertices. Each edge incident to the high-degree set survives
with probability at least $s/N$. Maximality bounds the expected
number of edges by $m(2s/N)^{3/2}$. Deleting the high-degree set
therefore costs at most $2^{3/2}m\sqrt{s/N}\le m/4$. Peeling vertices
of degree below $d$ costs at most another $Nd=m/4$ edges. The
remaining bipartite graph $G$ satisfies, with $H=1024$,
\[
  2Nd\le e(G)\le4Nd,\qquad
  d\le\delta(G)\le\Delta(G)\le Hd,\qquad
  d/\sqrt N\longrightarrow\infty .
\]
Use this $G$ for every marking and codegree, including the
denominator of each weight throughout link peeling. Write $A,B$
for its shores, taking $A$ to be the prescribed shore for $x$.
Fix $\rho=1/(16(2H+1))$ and $K>\max\{2(f+1),4f^2/\rho\}$ before
marking. Then $M=O_F(N^2)=o(Nd^2)$.

For every $X\in A$, $V\in B$ with $XV\in E(G)$ form a link between
$N_G(V)\setminus\{X\}$ and $N_G(X)\setminus\{V\}$. Its edges are the
pairs $zt\in E(G)$ with $z$ in the first set and $t$ in the second.
Retain only edges for which every wedge on the square $XVztX$ is
good at level $r$. Give each such edge weight
\[
                         w(zt)=1/h(X,z).
\]
Every first-shore vertex has weighted degree at most one, since
$t$ must be a common neighbour of $X,z$. Every retained edge has
weight at most $1/K$.

\begin{lemma}[Total mass]\label{rt:lem:mass}
There is a constant $\rho>0$ depending only on $H$ such that after
further deletions every remaining link has total weight at least
$\rho d$ and minimum weighted degree at least $\rho$. If the sum
of the remaining weights is $W$, then
\[
                   W\ge \tfrac34 Nd^2-N^2-4M
\]
for all sufficiently large $N$ in the sequence.
\end{lemma}
\begin{proof}
Before testing the four wedges, sum first over ordered distinct
$X,z\in A$. The $h(h-1)$ ordered choices of $V,t$ contribute
$h-1$ when $h=h(X,z)>0$. Thus the original mass is
\[
 \sum_{\substack{X\ne z\in A\\h(X,z)>0}}\bigl(h(X,z)-1\bigr)
 \ \ge\ \sum_{V\in B}\deg_G(V)(\deg_G(V)-1)-N^2
 \ \ge\ Nd^2-N^2 .
\]
The last step uses $e(G)\ge2Nd$ and $d\ge2$. Each rejected square
contributes to at most four choices of anchor edge, each of weight
at most one. This costs at most $4M$ by Lemma~\ref{rt:lem:marks}.

In each link peel vertices of current weighted degree below $\rho$.
Discard the entire remainder if its weight is less than $\rho d$.
There are at most $4Nd$ links, each on at most $2Hd$ vertices.
The additional loss is at most $4(2H+1)\rho Nd^2$.
This equals $Nd^2/4$ by the choice of $\rho$.
\end{proof}

\section{Choosing the forest and controlling collisions}

Fix a surviving link of weight $w_0$. For each vertex $s$ write
$w_s$ for its weighted degree. On either shore the masses $w_s/w_0$
sum to one. Independently for each component of $L$, root that tree
at an arbitrary label and choose its image according to these masses
on the required shore. Given the image $s$ of a parent, send each
child independently to a neighbour $t$ with probability $w(st)/w_s$.
A component of size one is sampled by the same root law.

\begin{lemma}[Two bounds on point probabilities]\label{rt:lem:points}
Each label has marginal probability $w_s/w_0$ of mapping to a given
vertex $s$ of its shore. Every individual choice in parent-first
order has conditional point probabilities at most $1/(K\rho)$.
In addition, each label in $Z$ has marginal point probabilities
at most $1/(\rho d)$.
\end{lemma}
\begin{proof}
The transition takes the distribution on one shore to the
distribution on the other because
\[
              \sum_{s\sim t}\frac{w_s}{w_0}\frac{w(st)}{w_s}
                   =\frac{w_t}{w_0}.
\]
This proves the marginal formula by induction. Each transition
is bounded by $1/(K\rho)$, since $w(st)\le1/K$ and $w_s\ge\rho$.
The displayed identity expresses each root law as a mixture of such
transitions. Roots are independent of earlier components. Finally
$w_z\le1$ on the first shore and $w_0\ge\rho d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rt:thm:forest}]
Expose the forest in parent-first order without rejecting any
sample. The probability of a collision is at most
$\binom f2/(K\rho)<1/4$. Neither anchor can be hit.

For $V\in B$ let $b(V)$ count ordered pairs of distinct neighbours
$z,z'$ for which $(z,z';V)$ is marked at level $r$. Hence
$\sum_{V\in B}b(V)\le2M$. For a demanded pair from distinct
components of $L$, the images are independent conditional on the
fixed link. The probability that they are distinct and make a
marked wedge at $V$ is at most
\[
                         \frac{b(V)}{(\rho d)^2}.
\]
This step uses the sharper marginal bound on the first shore.
It would not follow for two labels in a single tree. Conditioning
on injectivity could also couple different trees, so both failure
probabilities are computed under the original sampling law.

If $b(V)<\rho^2 d^2/(4f^2)$, a union bound over at most $f^2$
requests and the collision event gives positive probability of an
injective placement with every cross-component demand good at $V$.
The anchor demands also hold. A demanded centre $t$ for $X,z$
requires the forest edge $zt$, whose retained square certifies the
wedge. A demand at $V$, or an anonymous one, uses any retained
edge incident to $z$. Such an edge exists even for an isolated
forest label because the weighted degree is positive. The argument
for $V,t$ is symmetric. We have realized all required edges and
demands. Lemma~\ref{rt:lem:reverse} now restores $F$.

In a counterexample each surviving link must therefore satisfy
$b(V)\ge\rho^2d^2/(4f^2)$. There are at most
$8f^2M/(\rho^2d^2)$ possible vertices $V$. Each permits at most
$Hd$ choices of $X$ and each link has weight at most $Hd$, by
summing first-shore degrees. It follows that
\[
                 W\le \frac{8f^2H^2}{\rho^2} M=O_F(N^2).
\]
Lemma~\ref{rt:lem:mass} forces $d^2=O_F(N)$, contradicting the
choice of the sequence.
\end{proof}

\section{Eleven finite witnesses}

The function \code{\_drop}
implements Definition~\ref{rt:def:reduction},
using $-1$ for $*$. The two edges incident with a newly named centre
are added before computing the next degree. The function
\code{\_terminal} uses a component
partition to reject a local cycle and to check the two kinds of
demands in Definition~\ref{rt:def:terminal}. The historical cost
is the maximum of one, the number of deletions, the number of trees
and the largest number of edges of a tree. Here every deletion
counts. The \code{marks} plans in Chapter~\ref{ch:marked} charge
only those of degree two, as allowed by Lemma~\ref{rt:lem:reverse}. The two accounting rows
$Nd^2\lesssim W+N^2$ and $W\lesssim N^2$ use constants that may
depend on the target. The proof above supplies these constants
independently of the arithmetic transcript.

\begin{example}[A component consisting of one label]\label{rt:ex:isolated}
For \texttt{t55\_14\_070} the certificate starts from
\[
 \begin{pmatrix}
 0&0&0&1&1\\
 0&0&1&0&1\\
 1&1&0&1&0\\
 1&1&1&0&0\\
 1&1&1&1&0
 \end{pmatrix}.
\]
Rows are numbered $0$ to $4$ and columns $5$ to $9$.
Delete $0,1$ in that order. This leaves demands $(8,9;*)$ and
$(7,9;*)$. Choose $x=5$, $v=4$. The remaining forest consists
of the path $8,2,6,3,7$ and the isolated label $9$. Both demands
use the independent image of $9$. In this matrix the edge $(4,9)$
is absent. We may impose it when choosing the link because the
copy sought is a subgraph. The lower bound follows from the square
on rows $2,3$ and columns $5,6$.
\end{example}

\begin{example}[Two prescribed centres]\label{rt:ex:two}
For \texttt{h165\_partial\_wide}, the successive reductions give
the following complete demand lists.
\begin{center}
\small
\begin{tabular}{ccl}
Deleted label & Current neighbours & Demands remaining\\
\hline
$9$ & $0,2$ & $(0,2;*)$\\
$0$ & $5,7$ & $(5,7;2)$\\
$7$ & $1,2$ & $(1,2;5)$\\
$10$ & $1,3$ & $(1,2;5),\ (1,3;*)$\\
$1$ & $5,6$ & $(5,6;2),\ (5,6;3)$
\end{tabular}
\end{center}
Set $x=2$ and $v=6$. The forest is the path $5,3,8,4,11$.
The two demands on the final line share the tips $5,6$. The
centre $2$ is an anchor and $3$ lies on the path. To put back
$1$ one must avoid the bad choices for \emph{both} centres.
A single anonymous request would lose this information.
\end{example}

\subsection*{A compact list of the inputs}

For each row in the table, turn the integers in the third column
into binary strings of width $b$, padding with zeros on the left.
These are the matrix rows of the forest-rule input $H_i$. Labels
start at zero with the rows, then continue through the columns.
Apply the listed deletions from left to right before choosing the
ordered anchors. The last column gives two row labels and two
column labels forming a square in $H_i$.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cc l l c l@{}}
$i$ & $b$ & Row values & Deletions & $(x,v)$ & Square\\
\hline
1 & 6 & $28,41,36,46,11,26$ & $7,11$ & $(3,8)$ & $0,3\,;\,8,9$\\
2 & 6 & $17,7,24,39,38,44$ & $0,2$ & $(9,3)$ & $1,3\,;\,9,10$\\
3 & 7 & $43,21,84,126,66$ & $4,6,8,0$ & $(7,3)$ & $0,3\,;\,6,8$\\
4 & 7 & $83,30,85,36,58$ & $5,6,11$ & $(1,7)$ & $0,1\,;\,7,10$\\
5 & 7 & $108,111,17,26,69$ & $2,6,10,3$ & $(5,1)$ & $0,1\,;\,5,6$\\
6 & 7 & $84,114,125,106,41$ & $9,0,7,10,1$ & $(2,6)$ & $0,1\,;\,5,7$\\
7 & 6 & $14,10,33,54,21,56$ & $1,2,10,0$ & $(7,3)$ & $0,1\,;\,8,10$\\
8 & 5 & $6,26,21,27,9$ & $0,4$ & $(5,3)$ & $1,3\,;\,5,6$\\
9 & 5 & $3,5,26,27,28$ & $0,1$ & $(5,3)$ & $0,3\,;\,8,9$\\
10 & 5 & $3,5,26,28,30$ & $0,1$ & $(5,4)$ & $2,3\,;\,5,6$\\
11 & 5 & $3,12,21,23,26$ & $0,1$ & $(5,3)$ & $0,3\,;\,8,9$
\end{tabular}
\end{center}

Here are the terminal data. Each sequence is a path in traversal
order, a singleton denotes an isolated label, and a vertical bar
separates components. In every row these are all edges left after
removing the anchors from the final state. The symbol $*$ marks an anonymous centre.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cll@{}}
$i$ & Forest paths & Outstanding demands\\
\hline
1 & $0,9,2,6,1\mid4,10,5$ & $(0,5;*),(1,4;*)$\\
2 & $11,1,10,4,6,5,8\mid7$ & $(7,8;*),(7,11;*)$\\
3 & $11,1,9,2,5\mid10$ & $(5,10;*),(10,11;3)$\\
4 & $0,10,4,8\mid2,9,3$ & $(0,2;*),(3,4;*)$\\
5 & $8,0,9,4,11\mid7$ & $(0,1;*),(7,8;1),(7,11;*)$\\
6 & $5,3,8,4,11$ & $(5,6;2),(5,6;3)$\\
7 & $9,4,11\mid6,5,8$ & $(6,11;*),(8,9;3)$\\
8 & $6,1,8\mid7,2,9$ & $(6,9;*),(7,8;*)$\\
9 & $8,2,6,4,7\mid9$ & $(7,9;*),(8,9;*)$\\
10 & $8,2,6,3,7\mid9$ & $(7,9;*),(8,9;*)$\\
11 & $7,2,9\mid6,4,8$ & $(6,7;*),(8,9;*)$
\end{tabular}
\end{center}

The following archive keys identify the eleven inputs in table order.\par
\begingroup\small\raggedright\noindent
\texttt{R02-C09}, \texttt{R04-C02}, \texttt{extra57\_020},
\texttt{extra57\_025}, \texttt{extra57\_032},
\texttt{h165\_partial\_wide}, \texttt{sample\_033},
\texttt{sample\_057}, \texttt{t55\_14\_069},
\texttt{t55\_14\_070}, and \texttt{t55\_14\_088}.\par\endgroup
All eleven terminal configurations satisfy the forest rule.
For indices $2$ and $8$ the archived target has one additional
square. We give the argument for these two inputs explicitly.

\section{The two larger targets and the lower bound}

\begin{lemma}\label{rt:lem:square}
Suppose $H$ has $h$ vertices and $F$ is obtained by attaching
a square to an edge of $H$, with two fresh vertices. Then
\[
       \ex(n,F)\le\ex(n,H)+2^h\ex(n,C_4).
\]
\end{lemma}
\begin{proof}
In an $F$-free host call an edge bad if all squares containing
it can be hit outside its endpoints by some set of at most $h-2$
vertices. Fix such a set for each bad edge. An edge on no square
may use the empty set. The other edges form an $H$-free graph,
since otherwise the $h-2$ remaining vertices of $H$ could be
avoided when extending its distinguished edge to a square.

Sample each vertex independently with probability $1/2$. Keep a
bad edge if both endpoints were sampled but its chosen hitting
set was missed. A surviving square would contradict the hitting
property of each of its edges. The surviving graph therefore has
at most $\ex(n,C_4)$ edges. Each bad edge survives with probability
at least $2^{-h}$. Taking expectations proves the claim.
\end{proof}

In the original label order, the copy of $H_2$ occupies
\[
          (1,2,3,4,5,6,7,8,10,11,12,13).
\]
The additional square has rows $0,1$ and columns $8,9$.
The shared edge is $(1,8)$. The copy of $H_8$ occupies
\[
                    (0,1,2,3,4,6,7,9,10,11).
\]
The additional square has rows $3,5$ and columns $7,8$.
The shared edge is $(3,7)$. Both unions give exactly the original
required edges. No target labels outside the indicated unions
need to be restored.

\begin{proposition}\label{rt:prop:eleven}
For each of the eleven archived targets $F_i$ listed above,
\[
                          \ex(n,F_i)=\Theta(n^{3/2}).
\]
\end{proposition}
\begin{proof}
Theorem~\ref{rt:thm:forest} gives the upper bound for $H_i$.
In a square-free graph any two vertices have at most one common
neighbour, so $\sum_u\binom{\deg(u)}2\le\binom n2$. Convexity
gives $\ex(n,C_4)=O(n^{3/2})$. Apply Lemma~\ref{rt:lem:square}
to indices $2$ and $8$.

For the lower bound let $q$ be the largest power of two with
$2q^2\le n$. Use the incidence graph of points $(a,b)$ and lines
$y=sx+t$ over the field with $q$ elements. It has $q^3$ edges
and no square, because two distinct points lie on at most one
of these lines. Add isolated vertices to reach $n$. For large $n$
we have $q>\sqrt{n/8}$, and every target contains a square by the
first table. The construction therefore avoids every $F_i$.
\end{proof}

\begin{remark}[Scope of this conclusion]
The proof uses only the last forest witness of each imported
tree. Earlier roots of the same archived tree may use other rules.
Neither those earlier inequalities nor the remaining adapters are
needed for Proposition~\ref{rt:prop:eleven}. The historical labels
and acceptance policy of the original A1 register are unchanged.
The arguments for the reductions and weighted links come from
the cleaning lemma and the rooted forest construction.
\end{remark}
\section{Two hubs sharing one or two positions}
\label{rt:sec:hubs}

Two other historical records admit a short direct proof by counting
matchings. We can handle them together even though their archived
proofs used different rules. The key is to count pairs of positions
that have two possible hubs, each with enough room for the remaining
positions.

\begin{definition}\label{rt:def:hubs}
Take two left anchors $x,y$ and two right hubs $u,v$. Each
\emph{position} consists of a right vertex $t$ and a left vertex $z$
with edges $xt,yt,zt$. All labels are distinct. In $P_{s,a,b}$,
exactly $s$ positions have both edges $zu,zv$, another $a$ have
the edge $zu$, and the remaining $b$ have the edge $zv$.
\end{definition}

\begin{theorem}\label{rt:thm:hubs}
For $s\in\{1,2\}$ and fixed nonnegative integers $a,b$,
\[
                  \ex(n,P_{s,a,b})=O_{a,b}(n^{3/2}).
\]
If $s+a+b\ge2$, the order of magnitude is $\Theta_{a,b}(n^{3/2})$.
\end{theorem}

\begin{proof}
If the upper bound fails, the regularization argument in this
chapter supplies bipartite counterexamples $G$ with shores $A,B$,
at most $N$ vertices, at least $2Nd$ edges, degrees between $d$ and
$Hd$ for a fixed constant $H$, and $d/\sqrt N\to\infty$.
Let $D$ denote common degree in $G$, allowing equal arguments.
Count closed walks of length four from the two shores. This gives
\[
 S=\sum_{x,y\in A}D(x,y)^2=\sum_{t,u\in B}D(t,u)^2 .
\]
We have $\sum_{x,y\in A}D(x,y)=\sum_{t\in B}\deg(t)^2\ge 2Nd^2$,
so $S\ge4d^4$ by Cauchy--Schwarz. The diagonal on the left
contributes at most $NH^2d^2=o(S)$.

For the moment fix distinct $x,y\in A$ with $m=D(x,y)>0$.
Let $\mathcal I$ consist of the possible positions $(t,z)$ with
$t\in N(x)\cap N(y)$ and $z\in N(t)\setminus\{x,y\}$.
For a hub $u\in B$ let $C_u$ be the bipartite graph with edge set
\[
          \{(t,z)\in\mathcal I : z\sim u,\ t\ne u\}.
\]
Put $c_u=|E(C_u)|$ and let $B_u$ count ordered pairs of edges
of $C_u$ sharing an endpoint, including an edge paired with itself.
Uniformly in the roots,
\begin{equation}\label{rt:eq:positions}
 |\mathcal I|\le Hmd,\qquad
 \sum_u c_u\ge m(d-2)(d-1).
\end{equation}
Indeed, after choosing $t$ we have at least $d-2$ choices for $z$
and then at least $d-1$ choices for $u$.

\subsection*{A choice of anchors with few collisions}

Sum over the ordered root pairs just described. We claim that
\[
                    \sum_{x,y}\sum_u B_u\le2H^2d^2S .
\]
For a repeated $t$, choose the ordered pair $t,u$ and two possibly
equal common neighbours $z,z'$. There are at most $S$ choices.
Both anchors belong to $N(t)$, giving at most $H^2d^2$ possibilities.
For a repeated $z$, keep the roots fixed and let $q_z$ count its
possible partners $t$ in $\mathcal I$. We have $q_z\le m$ and
$\sum_z q_z=|\mathcal I|$. The hub has at most $Hd$ choices once
$z$ is fixed, so this contribution for the fixed roots is at most
\[
                    Hd\sum_z q_z^2\le H^2m^2d^2 .
\]
Summing over the roots proves the claim. Since the sum of $m^2$
over eligible pairs is $(1-o(1))S$, some pair satisfies
\begin{equation}\label{rt:eq:collisions}
                      \sum_u B_u\le4H^2m^2d^2 .
\end{equation}
Fix that pair henceforth.

\subsection*{Keeping hubs with large matchings}

Put $L=2(a+b)+5$. Call a hub good if $C_u$ has a matching of
size at least $L$. For any other hub the endpoints of a maximal
matching cover every edge and there are at most $2L$ such endpoints.
Assign each edge to one of its covering endpoints. The sum of the
squares of the sizes of the assigned classes is at most $B_u$,
so $c_u^2\le2L B_u$. Consequently
\[
       \sum_{u\ \mathrm{not\ good}}c_u
            \le\left(2LN\sum_u B_u\right)^{1/2}
            = O_{a,b}(md\sqrt N)=o(md^2).
\]
By \eqref{rt:eq:positions} the good hubs have at least $md^2/2$
incidences for sufficiently large $N$. Their total number of
ordered disjoint pairs of positions, counted with the hub, is at least
\[
 \sum_{u\ \mathrm{good}}(c_u^2-B_u)
       \ \ge\ \frac{m^2d^4}{4N}-4H^2m^2d^2
       \ >\ H^2m^2d^2
       \ \ge\ |\mathcal I|^2 .
\]
Here the strict inequality follows from $d^2/N\to\infty$.
The same ordered pair must therefore occur at two distinct good
hubs $u,v$. Neither right endpoint of this pair equals either hub.
Keep $s$ of its two positions.

Choose the $a+b$ private positions successively from fixed
matchings of size $L$ at the appropriate hubs. Before any choice,
at most $s+a+b-1$ positions have already been used. Each used
position rules out at most two matching edges. Also avoid the
other hub as a right endpoint, at a cost of at most one more edge.
The current hub is excluded by the definition of $C_u$ or $C_v$.
Since $2(s+a+b-1)+1<L$, a fresh position exists. The resulting
copy contradicts avoidance. For the lower bound two positions
supply a square with $x,y$, so the point--line construction used
in Proposition~\ref{rt:prop:eleven} applies.
\end{proof}

\subsection*{Reading the two archived matrices}

Column labels here are the global labels following the rows.
The first columns of each matrix have neighbourhoods
$\{0,1,i\}$, with $i$ running through all remaining row labels
in increasing order. They supply the positions. The last two
columns supply the hubs.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccc@{}}
Archive key & First hub & Second hub & $(s,a,b)$\\
\hline
\texttt{h169\_weighted\_base} & $12:\{2,3,4\}$ & $13:\{4,5,6\}$ & $(1,2,2)$\\
\texttt{h170\_weighted\_two}  & $10:\{2,3,4\}$ & $11:\{3,4,5\}$ & $(2,1,1)$
\end{tabular}
\end{center}
For example, in the second input the common positions are
$(7,3)$ and $(8,4)$, and the private ones are $(6,2)$ and $(9,5)$.
Thus both targets have extremal number $\Theta(n^{3/2})$ by
Theorem~\ref{rt:thm:hubs}. This direct argument bypasses the
historical \code{early.assembly} and \code{mid.mid} proofs.
Their broader validity and the acceptance policy remain separate
questions.
% End chapters/roots.tex
\partline{V\enspace Conditional counts}
% Begin chapters/tips.tex
\chapter{Weighted reconstruction from tips}\label{kp:tips}

A single ordered square offers two ways to continue a count.
We can fix two rows and add further columns, or fix two columns
and add further rows. The useful records in this chapter permit
both operations. They also allow a third estimate. If a row has
many partners whose common neighbourhood is small, the number of
possible columns supporting that row can be bounded by counting
the partners.

We prove the counting rules of \code{keys} in mode \code{tips}
for $r=2,3$. There are $r$ distinct columns called tips, each with
one additional row called a satellite. The argument for short
lists in Chapter~\ref{ch:marked} suggests how to choose the
squares. The finite hypotheses here are different. In particular
the \code{triple} test below gives a matching on the column shore.
We will use it to check the last improvement for \code{F34}.

\section{The finite hypotheses}

Let $F$ be a fixed bipartite graph given by a binary matrix and
let $m$ be the larger shore size. In a bipartite host $G_0$ call a
pair of distinct vertices on the same shore \emph{rich} if it has
at least $K$ common neighbours in $G_0$, and \emph{light} otherwise.
Here $K$ is a sufficiently large constant depending on $m,r$.

A template specifies distinct named columns and disjoint classes
of rows with given sizes. It prescribes incidences and richness of
certain pairs of rows. All unmentioned incidences and pairs are
unrestricted. A positive test consists of the following data.
\begin{enumerate}
\item Choose the matrix or its transpose. Assign each row to a
class, using each class at most as often as its size.
\item Map some columns injectively to named columns. Every required
incidence there must be prescribed by the assigned row class.
\item Give each remaining column the symbol $-1$. Such a column has
degree at most two. At degree two its two rows must be prescribed
rich, including when both belong to the same class.
\end{enumerate}
Whenever the template occurs, a positive test embeds $F$ provided
$\delta(G_0)>m+r+1$ and $K>m+r+1$. First assign distinct rows.
Each $-1$ denotes a separate fresh column. Choose these one at a
time avoiding all named columns and every earlier choice, using
richness, minimum degree or the size of the shore according as
the demand has size two, one or zero. Extra edges are harmless.
Different tests may transpose independently because the conclusion
is an ordinary extremal bound. The historical interface imposes
$|V(F)|\le12$, a restriction unnecessary for this implication.

\term{The wing templates.}
Name columns $X,i_1,\ldots,i_r$, numbered $0,1,\ldots,r$.
The \code{base} template has the following rows.
\begin{itemize}
\item Two shared rows $D,E$ meet every named column and are rich
to each other.
\item For each $i_a$, a wing of $m$ rows meets $X,i_a$. Its rows
are pairwise rich and rich to $D,E$.
\item For each $a<b$, a further $m$ rows meet $i_a,i_b$ and are
rich to $D,E$. No richness within this class is required.
\end{itemize}
Both \code{list} and \code{light} extend this template. Write
$i=i_1$, $j=i_2$. Add one external row $B$ on $X,j$, rich to
$D,E$ and to the wing at $j$. On $X,i$ add candidate rows rich to
$B$ and to the wing at $i$. For \code{list} there are $m$ such
rows, with no required richness to each other or to $D,E$.
For \code{light} there is one such row, also rich to $D,E$.

\term{The junction templates.}
Use three columns $X,i,j$. Take $s$ pairwise rich rows meeting all
three, and two separate pools of $m$ rows on $X,i$ and $X,j$,
respectively. Each pool is internally rich and rich to all $s$
rows. The values $s=2,3$ give \code{pair} and \code{triple},
respectively.

\section{Choosing squares with enough partners}

Work in an $F$-free bipartite host $G_0$ on at most $N$ vertices
with at least $Nd/2$ edges and degrees between $d$ and $512d$.
Write
\[
                         \mu=d^2/N .
\]
We prove finite inequalities whenever $\mu$ exceeds a sufficiently
large constant depending on $F,r$. All implicit constants below
are independent of $N,d$. Proposition~\ref{prop:regular} will
supply such hosts if the proposed bound fails.

For each oriented edge $xv$, count the neighbours of $x$ light
to $v$. The sum is at most $KN^2$ by counting common neighbours
of ordered light pairs. Delete an edge if either orientation has
count exceeding $C_0 N/d$. Taking $C_0\ge 4K$ leaves a graph $G$
with at least $Nd/4$ edges. Thus every surviving $XB$ satisfies
\begin{equation}\label{kp:tipclean}
 \#\{A\in\Nbr_G(X): A\text{ is light to }B\}\le C_0 N/d .
\end{equation}
Richness and the minimum degree used to supply fresh columns both
refer to $G_0$. Write $U(a,b)$ for the common neighbourhood in
$G$ and $h(a,b)$ for its size. We use only the edge count and
maximum degree of $G$ in the next estimate.

Summing over ordered distinct pairs on either shore gives
\[
 \sum h=\Theta(Nd^2),\qquad
 J=\sum h(h-1)\gtrsim d^4,\qquad \sum h^2=O(J).
\]
Indeed the first sum counts ordered wedges and is bounded by
convexity and the maximum degree. The two descriptions of $J$
count the same ordered squares. Cauchy--Schwarz gives
$\sum h^2\gtrsim d^4$, while $\sum h=O(d^4/\mu)$.

For $h=h(a,b)\ge K$ call a member of $U(a,b)$ usable if it has
at most $\varepsilon h$ light partners in that set. Write $V(a,b)$
for the usable members, with $V=\varnothing$ when $h<K$. Then
\begin{equation}\label{kp:omissions}
             \sum h\,|U\setminus V|=O_{K,\varepsilon}(N^2).
\end{equation}
Small sets cost at most $K^2$ each. In the others charge each
omitted vertex to its more than $\varepsilon h$ ordered light
pairs. A given light pair belongs to fewer than $K^2$ ordered
common neighbourhoods.

Orient the shores so that at least half the ordered squares have
column codegree at least row codegree. For columns $X,i$ write
$h_i=h(X,i)$ and $V_i=V(X,i)$. Retain the unordered pair $Xi$
if $h_i\ge c\mu$ and at least $ch_i^2$ ordered pairs of distinct
members $A,A'\in V_i$ satisfy
\begin{equation}\label{kp:eligible}
                         h(A,A')\le h_i .
\end{equation}
Call such partners eligible. There is a fixed small $c>0$ with
\[
                  \sum_{X,i:\ Xi\ \mathrm{retained}} h_i^2
                         \gtrsim J .
\]
In fact, among the selected half of the squares the first cutoff
loses at most $c^2d^4$, omitted members lose at most twice
\eqref{kp:omissions}, and pairs failing the last test cost at most
$c\sum h_i^2=O(cJ)$. Here $N^2/J=O(\mu^{-2})$.

Set $c'=c/3$. In each retained pair at least $c'h_i$ rows in
$V_i$ have at least $c'h_i$ eligible partners, since otherwise
the total is at most $2c'h_i^2$. Denote these rows by $P_i$.
Take $\varepsilon$ sufficiently small compared with $c'$ and
the reciprocal of the total template size, then $K$ sufficiently
large. These choices are consistent since the constants comparing
$J$ with $d^4$ and $\sum h^2$ above are absolute.

\term{Completing pools.}
On a retained pair $Xi$ a fixed set of usable rows can be
supplemented by $m$ fresh rows from $P_i$ rich to that set and
to one another. At each step each specified or previously added
member excludes at most $\varepsilon h_i$ rows by lightness,
and we avoid all occupied labels as well. We use this only with
bounded sets of size at most the total template size.
On a pair $i,j$ with $D,E\in V(i,j)$ we can similarly choose $m$
fresh rows of $U(i,j)$ rich to $D,E$, since at least
$(1-2\varepsilon)h(i,j)$ choices remain before coincidences and
$h(i,j)\ge K$. This last selection requires no mutual richness.

\section{Joining tips at the same roots}

Call $(X,D,E,i)$ a mark if $Xi$ is retained and $D,E$ are
distinct rich partners in $V_i$. There are $\Omega(J)$ marks,
since $|V_i|\ge c'h_i$ and each usable row loses at most
$1+\varepsilon h_i$ partners. Group them by $(X,D,E)$ and put
\[
 g=\#\{i:(X,D,E,i)\text{ is a mark}\},\qquad q=h(D,E).
\]
Call an ordered choice of $r$ distinct tips in the group
compatible if $D,E\in V(i_a,i_b)$ for every $a<b$.

\begin{lemma}\label{kp:groups}
There is a collection of $O(Nd^2)$ groups with
$\sum g\gtrsim J$, $g\ge\gamma\max\{q,\mu\}$ and
$\Omega(g^r)$ compatible choices in each group, for some fixed
$\gamma>0$.
\end{lemma}
\begin{proof}
There are at most $\sum_{D,E}q=O(Nd^2)$ groups, and the sum of
$q$ over groups is at most $\sum_{D,E}q^2=O(J)$. Deleting groups
with $g<\gamma q$ or $g<\gamma\mu$ therefore costs $O(\gamma J)$
marks. For fixed $D,E$ let $b(D,E)$ count ordered distinct pairs
$i,j$ in $U(D,E)$ for which either row lies outside $V(i,j)$.
Interchanging the two pairs gives
\[
          \sum_{D,E}b(D,E)\le
          2\sum_{i,j} h(i,j)|U(i,j)\setminus V(i,j)|
          =O_{K,\varepsilon}(N^2).
\]
Drop all groups at row pairs with $b(D,E)>\beta q^2$. Each such
row pair accounts for at most $q^2$ marks, so this costs
$O_{K,\varepsilon}(N^2/\beta)$. Among $g^r$ ordered choices with
replacement, at most
\[
               \binom r2\bigl(g^{r-1}+\beta q^2g^{r-2}\bigr)
\]
have a coincidence or an incompatible pair. Choose $\gamma$
small, then $\beta$ small compared with $\gamma^2/r^2$, and
finally take $\mu$ large. This proves the lemma.
\end{proof}

A compatible choice realizes \code{base} by completing the pools,
and its first two tips suffice for \code{pair}. Thus a positive
test of either kind excludes these hosts, giving
$\ex(n,F)=O_F(n^{3/2})$ by Proposition~\ref{prop:regular}.
This also proves the exclusion directly from the present count.

\begin{lemma}[Two consequences of positive tests]\label{kp:lists}
Fix a compatible choice and distinguish any ordered pair $i,j$
of its tips. Let $B\in V_j\setminus\{D,E\}$ be rich to $D,E$.
Define
\[
 \mathcal L(X,i;B)=
 \{A\in V_i\setminus\{B\}: A\text{ is rich to }B\}.
\]
A positive \code{list} test gives $D,E\in\mathcal L(X,i;B)$
and $|\mathcal L(X,i;B)|\le m+1$. A positive \code{light} test
implies that every $A\in V_i\setminus\{D,E,B\}$ rich to $D,E$
is light to $B$.
\end{lemma}
\begin{proof}
The order of the tips can be permuted so that $i,j$ occupy the
first two places. The list contains $D,E$. If it has at least
$m+2$ members, fix $m$ others as candidate rows. Complete the
wing at $i$ requiring richness to these candidates as well as to
$D,E$, and the wing at $j$ requiring richness also to $B$.
Complete the other pools avoiding all occupied labels. This
realizes the \code{list} template and yields $F$. For the second
assertion a single offending $A$ serves as the candidate for
\code{light}, with the same completion.
\end{proof}

The set $\mathcal L$ depends only on the three displayed labels
in the fixed host. Its size bound therefore controls the union
of possible ordered root pairs over all completions with those
labels. In the \code{light} case no such size bound is needed.

\begin{lemma}[Matching]\label{kp:matching}
Assume a positive \code{triple} test. Fix three distinct pairwise
rich rows $D,E,A$. The graph on columns whose edges are retained
pairs $Xi$ with $D,E,A\in V(X,i)$ is a matching.
\end{lemma}
\begin{proof}
Two incident edges $Xi,Xj$ would supply the three shared rows on
$X,i,j$. Complete the two respective pools avoiding coincidences
between them. This realizes the \code{triple} template. The edge
condition is symmetric in the columns, so uniqueness holds from
either endpoint.
\end{proof}

\section{The common count and the cost of a projection}

Assume a positive \code{list} or \code{light} test. In the groups
of Lemma~\ref{kp:groups} count the ordered records
\[
          (X,D,E,i_1,\ldots,i_r,A_1,\ldots,A_r)
\]
with compatible tips. Choose the satellite $A_a\in P_{i_a}$ rich
to $D,E$. Require all labels distinct and all pairs of satellites
light. There are no extra labels for witnesses of the finite tests.

\begin{proposition}[Weighted counts]\label{kp:weight}
For each integer $0\le\ell\le r-1$, the same family of records
satisfies
\[
          W_\ell=\sum_{\rm records} q^{-\ell}
                         \gtrsim Nd^2\mu^{2r-\ell}.
\]
\end{proposition}
\begin{proof}
Each tip initially offers at least $c'h_i$ choices. The two roots
exclude at most $2\varepsilon h_i$ by lightness. For each
previously chosen satellite, Lemma~\ref{kp:lists} excludes at
most $m+1$ choices by richness in the list case, and none among
the remaining choices in the light case. Avoiding coincidences
costs at most $r+2$ more at each step. Thus a compatible choice
of tips gives at least a constant times $\prod_a h_{i_a}$ records,
hence $\Omega(\mu^r)$ records.
Since $q\le g/\gamma$, convexity with $r-\ell\ge1$ gives
\[
 \begin{aligned}
 W_\ell &\gtrsim \mu^r\sum_{\rm groups}g^{r-\ell}
 \gtrsim \mu^r\frac{J^{r-\ell}}{(Nd^2)^{r-\ell-1}}\\
 &\gtrsim \mu^r Nd^2\left(\frac{d^4}{Nd^2}\right)^{r-\ell}
 = Nd^2\mu^{2r-\ell}.
 \end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Mass transfer]\label{kp:tipmass}
Write $A,B$ for satellites at distinct positions $i,j$. For fixed
$X,A,B$ there are $O(N/d)$ possible values of $i$ over all records.
\end{lemma}
\begin{proof}
For each possible $i$ choose just one witnessing record. Its
$D,E,j$ may vary with $i$. Since $A\in P_i$, at least $c'h_i$
rows $A'\in V_i$ are eligible partners of $A$. Remove occupied
labels and partners light to $D$ or $E$, losing at most
$O_r(1)+2\varepsilon h_i$. We can also insist that $A'$ be light
to $B$. By Lemma~\ref{kp:lists} this costs at most $m+1$ further
choices in the list case and none in the light case. The partners
need not themselves belong to $P_i$.

Send mass $1/h_i$ from $i$ to each remaining $A'$. Each $i$ sends
at least a fixed positive amount. A recipient $A'$ gets mass
from at most $h(A,A')$ columns, since every such $i$ is a common
neighbour in $G$ of $A,A'$. Each contribution is at most
$1/h(A,A')$ by \eqref{kp:eligible}. Thus each recipient receives
at most one. Every recipient is adjacent to $X$ in $G$ and light
to $B$ in $G_0$. The edge $XB$ survived, so \eqref{kp:tipclean}
bounds the number of recipients by $C_0N/d$.
\end{proof}

\section{From an order to an inequality}

An instruction uses revealed labels to reveal one or more further
labels. Each row of the table bounds the number of joint outputs
for fixed inputs, up to a constant. In the table $A,B$ are
satellites at different tips, $i$ is the tip of $A$, and $uv$
is a required edge between $\{X,i\}$ and $\{D,E,A\}$ in either
direction. Apply the table at every choice of the positions.

\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Instruction & Given & Reveal & Bound\\
\midrule
Choose a vertex & $\varnothing$ & any label & $N$\\
Edge & $u$ & $v$ & $d$\\
Few centres & $A,B$ & $X$ & $1$\\
Cleaning & $X,B$ & $A$ & $N/d$\\
Mass transfer & $X,A,B$ & $i$ & $N/d$\\
Bounded list, with \code{list} & $X,i,B$ & $D,E$ & $1$\\
Matching, with \code{triple} & $D,E,A,X$ & $i$ & $1$\\
Matching, with \code{triple} & $D,E,A,i$ & $X$ & $1$\\
Inverse weight, $a\ge2$ & $D,E$ & $i_a$ & $q$\\
\bottomrule
\end{tabular}
\end{center}

The first two rows use host size and maximum degree. Lightness
of $A,B$ gives fewer than $K$ common centres. Cleaning uses
\eqref{kp:tipclean}, followed in the table by Lemmas~\ref{kp:tipmass},
\ref{kp:lists} and~\ref{kp:matching}. The final row uses the
actual number of common neighbours of $D,E$ in $G$.

\Needspace{9\baselineskip}
\begin{theorem}[Reconstruction inequality]\label{kp:order}
Assume a positive \code{list} or \code{light} test and the
additional positive tests required by the chosen instructions.
Fix one order for the whole family of records, starting with no
labels and finishing with all labels. At each instruction
require all its inputs and reveal at least one new label. Multiply
the displayed bounds, replacing each inverse weight entry $q$ by
$\mu=d^2/N$, and denote the resulting monomial by $N^a d^b$.
Then
\[
                   N^{1-2r}d^{2+4r}\lesssim N^a d^b .
\]
Consequently $\ex(n,F)=O_F(n^{1+\theta})$, where
\[
          \theta=\max\left\{\frac12,
                    \frac{a+2r-1}{2+4r-b}\right\}.
\]
\end{theorem}
\begin{proof}
Let $\ell$ count the inverse instructions. Only $i_2,\ldots,i_r$
can use them, so $\ell\le r-1$. First bound $W_\ell$. In the
tree of partial assignments admitting a completion, charge a
factor $1/q$ at each inverse instruction. At that point $D,E$
are fixed, hence the sum of these factors over the children of
the node is at most one. Along each complete path the factors
multiply to $q^{-\ell}$. Each record gives exactly one leaf,
since the order exposes its labels and none of the auxiliary
choices in the pool or mass transfer arguments. At all other nodes the joint output
bound remains valid when some outputs have already been fixed.
Multiplication, or induction from the leaves, bounds $W_\ell$
by a constant times the product of the noninverse entries.
Multiply this bound and Proposition~\ref{kp:weight} by $\mu^\ell$.
This gives the stated inequality because
$Nd^2\mu^{2r}=N^{1-2r}d^{2+4r}$. In particular the replacement
of $q$ by $\mu$ applies to a complete order. Individual root
pairs may have $q$ much larger than $\mu$.

There are at most $3+2r$ instructions. Each contributes at most
one power of $d$ except the $\ell$ inverse entries contributing
two. Thus $b\le 3+2r+\ell<2+4r$. The inequality gives
$d=O(N^\theta)$. If $\theta<1$ and the claimed bound failed,
Proposition~\ref{prop:regular} would yield hosts with
$d/N^\theta\to\infty$ and hence $\mu\to\infty$, a contradiction.
For $\theta\ge1$ the bound is immediate.
\end{proof}

Every valid order gives its own inequality on the same host.
One can therefore use several orders simultaneously. No claim
about the completeness of the search for orders is needed.

\section{The last improvement for F34}\label{kp:f34}

The inner graph $H$ has rows
\[
                  \mathtt{11110/10011/10110/11001/11010}.
\]
Take $r=2$, $m=5$ and use the given orientation in both tests.
Name its rows in order $D,B,R,P,E$. For both tests the column
assignment is
\[
                   (X,i,[D,R],j,[B,P]),
\]
where brackets denote fresh columns on the indicated pair.
The required named incidences, in row order, are
\[
                      Xij,\quad Xj,\quad Xj,\quad Xi,\quad Xij .
\]
For \code{list}, use $D,E$ as shared rows, $B$ as external row,
$R$ in the wing at $j$ and $P$ as one candidate at $i$.
The wing gives richness of $D,R$ and the candidate gives
richness of $B,P$. For \code{triple}, use $D,B,E$ as the three
shared rows, $R$ in the pool at $j$ and $P$ in the pool at $i$.
Both required rich pairs now come from the pools. The additional
edge $Bi$ in this second realization is allowed. In particular
the two injections meet the stated tests without any reduction
of $H$.

In the records use $A,B$ for the satellites of $i,j$.
Choose $X$, follow an edge to $A$, then use cleaning to choose
$B$. Mass transfer bounds $i$ given $X,A,B$. The list gives both
$D,E$ given $X,i,B$, and the matching gives $j$ given $D,E,B,X$.
Thus
\[
             \frac{d^{10}}{N^3}\lesssim W_0
                \lesssim N d (N/d)^2=\frac{N^3}{d}.
\]
This proves $\ex(n,H)=O(n^{17/11})$. The calculation uses the
two injections above, independently of Theorem~\ref{mk:main}.

\begin{corollary}\label{kp:outer}
For the original graph $F$ of \code{F34}, with matrix
\[
 \mathtt{1111100/1100101/0101100/1000011/1110011/1110100/1011101},
\]
one has $\ex(n,F)=O(n^{27/16})$.
\end{corollary}
\begin{proof}
Use row and column numbers starting at zero on each shore.
Remove row $6$ and column $0$. The remaining matrix is
\[
            \mathtt{111100/100101/101100/000011/110011/110100}.
\]
Renumber each shore from zero. Deleting row $3$ and column $4$
now gives $H$. The removed row and column lie in the square on
rows $3,4$ and columns $4,5$. Hence the remainder before this
second deletion is the union of $H$ and a square along the edge
at row $4$, column $5$. Call this union $L$.

The square has a prescribed-shore $O(n^{3/2})$ bound in either
direction. The proof of Proposition~\ref{tr:join} preserves
constant factors here. For each prescribed direction it removes
$O(n^{3/2})$ edges with a bounded blocking set, since each
survives its sampling step with probability bounded below by a
positive constant. The remaining graph must avoid $H$ in either
orientation. Thus $\ex(n,L)=O(n^{17/11})$.

Finally use a host from Proposition~\ref{prop:regular} at $27/16$.
For each edge $xy$ consider the bipartite graph between
$\Nbr(x)\setminus\{y\}$ and $\Nbr(y)\setminus\{x\}$. A copy of
the connected graph $L$ there would extend to $F$ by assigning
the two removed anchors to $x,y$ in the appropriate order.
All extra incidences are permitted. Each such graph therefore
has $O(d^{17/11})$ edges. Summing counts each square four times.
For $\mu$ sufficiently large the square estimate above gives
\[
                   d^4\lesssim Nd\cdot d^{17/11},
          \qquad d^{16/11}\lesssim N .
\]
Failure of the bound would give $d/N^{11/16}\to\infty$, a
contradiction. This proves only the upper bound for \code{F34}.
\end{proof}
% End chapters/tips.tex
% Begin chapters/fork.tex
\chapter{Three ways to extend a marked square}\label{kp:fork}

A square has two pairs of opposite vertices. If we can arrange that
one of these pairs has the smaller codegree, its two vertices are
relatively cheap to use as roots. We will arrange this many times,
join squares at three labels, and count the resulting objects in two
directions. A difficulty is that some triples of labels may support
very few joins. The other two branches of the argument use paths
inside a common neighbourhood to make up the loss.

This chapter treats the \code{fork} construction in the keys search.
We reconstruct the marked squares from the capacity calculation
and the projections used in the keys search.
All containment statements concern ordinary subgraphs. In particular
we may choose which shore to call the columns after counting squares.

\section{The record and its finite tests}

Write $ab$ for a pair of distinct labels on the same shore when
discussing codegrees. In a bipartite host $G_0$, call $ab$ \emph{rich}
if its codegree is at least $K$, and \emph{light} otherwise.
A flag specifies incidences and a list of rich pairs. Its realization
as a finite graph adds one new private common neighbour per distinct
listed pair, on the appropriate shore. A test is positive when we
have an injective edge-preserving map of $F$ into this finite graph.

Choose $K$ larger than the orders of all the finite test graphs under
consideration. If the old labels of a positive test can be placed
injectively in $G_0$ with all the stated incidences and richness
conditions, place the private vertices last, each time avoiding every
vertex used so far. This embeds $F$. Thus in an $F$-free host such a
placement is impossible. A failed search imposes no condition.

\begin{definition}[Base record]\label{kp:record}
A record has columns $X,i,j$ and rows $D,E,C$. Its required incidences
and rich pairs are
\[
\begin{array}{c|ccc}
 & X&i&j\\ \hline
D&1&1&1\\
E&1&1&1\\
C&1& &1
\end{array}
\qquad
\begin{array}{ll}
\text{rows}& DE,\ DC,\ EC,\\
\text{columns}& Xi,\ Xj .
\end{array}
\]
All labels are distinct. The blank leaves $Ci$ unrestricted.
The roots are $D,E$. We shall obtain the two squares at $X,i$ and
$X,j$ from selected root pairs called marks.
\end{definition}

The \code{record} test uses this flag, with optional extra rows
specified below. A positive test already gives an upper exponent
of $3/2$. We will prove this before using the other tests. Otherwise
the argument requires three positive tests. In their descriptions
put $p=4$.

\begin{enumerate}
\item Start with the square on $D,E$ and $X,i$, with $DE,Xi$ rich.
For $1\le s\le p$ add a new row $a_s$ adjacent to $X,i$, a new column
$z_s$ adjacent to $D,E$, and the edge $a_sz_s$. All new labels are
distinct. The \code{cutoff\_column} test also requires $Xz_s$ rich
for every $s$.
\item The \code{cutoff\_row} test uses the same incidences and base
richness. Its extra rich pairs are $Da_s,Ea_s$ for each $s$.
\item The \code{one\_root} test takes $p$ copies of the record
sharing precisely $X,i,C,E$. Use fresh $D_s,j_s$ in the copies.
For $s=2,\ldots,p$ also add a fresh row at $X,j_s$ rich to $E$.
\end{enumerate}
These three tests have no optional rows. The additional rows in the
last test are part of its definition.

\section{Two cleanings and three host graphs}

Suppose the proposed upper exponent, at least $3/2$, is violated.
Choose $b$ strictly between it and $\alpha(F)$. Along a sequence
of $F$-free hosts the ratio of edge count to the $b$th power of
order tends to infinity. We may work with a bipartite $G_0$ of order
at most $N$ such that
\[
 N\to\infty,\quad e(G_0)\asymp Nd,\quad
 \Delta(G_0)=O(d),\quad d\ge N^{b-1},\quad \mu=d^2/N.
\]
In particular $\mu$ grows at least as a positive power of $N$.

For completeness, take a cut retaining at least half the edges
and a subgraph of the cut maximizing $m/N^b$ over its nonempty
subgraphs of size $m$ and order $N$. Put $d=m/N$. The maximizing
ratio tends to infinity, so $N\to\infty$. If $s>0$ vertices have
degree above $Md$, then $s\le 2N/M$. Adjoin a random $s$-subset of
their complement for a large fixed $M$. Every edge incident to these
vertices survives with probability at least $s/N$, while maximality
allows at most $m(2s/N)^b$ edges. Deleting the high degree vertices
therefore costs at most $2^b(2/M)^{b-1}m<m/2$. The result is a
suitable $G_0$.

Fix a common threshold parameter $0\le x\le1$ for the entire
argument, and let $H=\lceil L\mu^x\rceil$. Choose $L$ larger than
$K$ and large enough for the fixed finite bounds below. For a
column $X$ and two distinct rows $B,C$ adjacent to it we use the
following two successive deletions. Perform each deletion with
both choices of shore, using the same graph for all tests in that
deletion.

\begin{lemma}[Edge bounds]\label{kp:clean}
There are nested graphs $G\subseteq G_1\subseteq G_0$ each with
$\Theta(Nd)$ edges having the following properties.
\begin{enumerate}
\item At an edge $XC$ of $G_1$, at most $O(N/d)$ other neighbours
$B$ of $X$ in $G_1$ have $BC$ light in $G_0$.
\item Write $U^1_k=N_{G_1}(X)\cap N_{G_1}(k)$ for $k\ne X$.
A triple $(X,B,C)$ in $G_1$ is \emph{strong} if at least $H$
distinct $k$ have $B,C\in U^1_k$ and $|U^1_k|\ge H$. Otherwise
it is \emph{weak}. There are $O(N^2H)$ weak triples in $G_1$.
At an edge $XC$ of $G$ at most $O(NH/d)$ other neighbours $B$
of $X$ in $G$ form a weak triple.
\end{enumerate}
\end{lemma}

\begin{proof}
Every light pair has fewer than $K$ choices for $X$ in $G_0$.
Thus at most $O_K(N^2)$ ordered triples use a light pair. Remove
edges $XC$ with more than $C_0N/d$ light partners $B$ there, at
cost $O_K(Nd/C_0)$, to form $G_1$.

In $G_1$, pairs of codegree at most $4H$ account for at most
$4HN^2$ triples. For a weak triple on a pair of higher codegree,
at least $H$ common neighbours $k\ne X$ satisfy $|U^1_k|<H$.
Over all $(X,k)$ the number of ordered squares of this kind is at
most $N^2H^2$. Each such square, with the order specified, charges
one triple. Division by $H$ gives the required global estimate.
Delete edges $XC$ with more than $C_1NH/d$ weak partners at cost
$O(Nd/C_1)$. Taking $C_0,C_1$ sufficiently large proves the claim.
\end{proof}

Richness stays fixed in $G_0$ and strength stays fixed in $G_1$.
Neither deletion has to preserve a minimum degree. Both retain
the upper degree bound needed to count wedges.
All subsequent marks use $G$. This distinction matters when an
extra column witnessing strength survives only in $G_1$.

\section{From squares to many marked pairs}

Write $q(u,v)$ for codegree in $G$. Count ordered squares by ordering
both opposite pairs. On either shore the count is
\[
 J=\sum_{u\ne v}q(u,v)(q(u,v)-1)\gtrsim d^4 .
\]
Indeed $\sum q(u,v)=\sum_w\deg_G(w)(\deg_G(w)-1)\asymp Nd^2$
by Cauchy--Schwarz and the maximum degree bound. Squaring the
first sum and dividing by $N^2$ gives a lower bound of order $d^4$
on the sum of squares. The subtracted term is smaller by a factor
of order $\mu$. In particular $\sum q(u,v)^2=O(J)$.

Choose the column shore so that in at least half the ordered squares
the column codegree is at least the row codegree. For distinct
columns $X,i$ put
\[
 U_i=N_G(X)\cap N_G(i),\qquad h_i=|U_i|.
\]
A member of $U_i$ is \emph{usable} there if at most $\epsilon h_i$
other members form a light pair with it.

\begin{lemma}[Marks]\label{kp:marks}
There are $\gtrsim J$ distinct marks $(X,i,\{D,E\})$. In each
mark, $h_i\ge c\mu$, the roots are usable in $U_i$, $DE$ is rich
and $q(D,E)\le h_i$. In either order of the roots at least
$\rho h_i^2$ ordered pairs $A,B$ give a simple path $D,A,B,E$
of usable members in $U_i$ satisfying
\[
 q(D,A),\ q(A,B),\ q(B,E)\ \le h_i .
\]
All six pairs among the four members are rich. Here $c,\rho>0$
are fixed constants.
\end{lemma}

\begin{proof}
First remove squares with an unusable member. In a group $U_i$,
each such member destroys at most $2h_i$ squares and charges
more than $\epsilon h_i$ ordered light pairs. A light pair belongs
to fewer than $K^2$ ordered groups $(X,i)$. The total loss is
$O_K(N^2/\epsilon)=o(J)$.

Discard groups with $h_i<c\mu$, losing at most $c^2d^4$ squares.
In each remaining group join two usable members when their
codegree is at most $h_i$. Discard groups with fewer than $c h_i^2$
ordered edges in this auxiliary graph. They account for at most
$c\sum h_i^2=O(cJ)$ of the squares we were counting. For small
fixed $c$ the retained sum of $h_i^2$ is $\gtrsim J$.

In each retained graph, with $t=h_i$, the sum of the numbers of
common neighbours over ordered distinct vertex pairs is
$\gtrsim_c t^3$ by Cauchy--Schwarz applied to degrees. A second
application, subtracting $O(t^3)$ to remove repeated common
neighbours, gives $\gtrsim_c t^4$ ordered simple four-cycles.
At most $6\epsilon t^4$ ordered quadruples of usable members
have some light pair. Choose $\epsilon$ sufficiently small after
$c$. At least $\eta t^4$ cycles $D,A,B,E,D$ remain for a fixed
$\eta>0$. Each ordered closing edge $ED$ supports at most $t^2$
paths. Hence $\gtrsim_c t^2$ edges support at least
$\rho t^2$ paths each, taking $\rho=\eta/2$. Reversal preserves
all conditions. Mark the corresponding unordered edges.
\end{proof}

Group the marks by $(X,\{D,E\})$. There are $O(Nd^2)$ such groups
by the degree bound. Removing groups of size below $\gamma\mu$
costs $O(\gamma d^4)$ marks, affordable for small fixed $\gamma$.
Pair distinct marks in each remaining group, ordering their columns
so that $h_i\le h_j$ and resolving ties once. The number of pairs is
\begin{equation}\label{kp:paircount}
 \gtrsim \frac{J^2}{Nd^2}\gtrsim N^2\mu^3
\end{equation}
by Cauchy--Schwarz, since all retained sizes tend to infinity.

For every such pair there are $\gtrsim h_j$ choices of a usable
$C\in U_j$ outside $D,E$ rich to both roots. Indeed $U_j$ has
at least $c h_j$ usable members by the ordered edge count, and
the two roots exclude at most $2\epsilon h_j$ by lightness.
Take $\epsilon$ small enough also for this estimate.
Now $Xi,Xj$ are rich since their codegrees tend to infinity.
This constructs the base record without any cutoff assumption.

\subsection{The optional rows}
At levels five and six add one fresh row for each marked group
$U_t$ of a flag. It is adjacent to $X,t$ and rich to the specified
members of $U_t$. The following lists give those members, with
the new branch labels defined fully in Section~\ref{kp:trichotomy}.
\[
\begin{array}{l|ccc}
 &i&j&k\\ \hline
\text{record}&D,E&D,E,C&\\
\text{paired}&D,E,P,Q&D,E,C&P,Q,C\\
\text{strong}&D,E,B&D,E,C&\\
\text{weak}&D,E,A,B&D,E,C&
\end{array}
\]
Every listed member is usable in the indicated group. At most
$4\epsilon |U_t|$ choices are lost to lightness and $O(1)$ to
earlier labels. This permits greedy selection, even among usable
members. No such row is requested at the strong witness $k$.
Level four omits these rows. Consequently a positive
\code{record} test is already contradictory in the host above,
proving the asserted upper exponent $3/2$.

\section{Three positive tests bound the fibres}

Assume henceforth that both square tests and the fixed-root test
are positive. Write $q(u,v,w)$ for the common neighbourhood size
of a triple in $G$.

\begin{lemma}[Cutoffs]\label{kp:cut}
One can retain a set of distinct records satisfying
\[
 q(X,i,j)\le p+2,\qquad q(D,E,C)\le p+2,\qquad
 W=\sum_{\text{records}}\frac{1}{h_i}\gtrsim N^2\mu^3 .
\]
For fixed $X,i,C$, each specified root and each specified second
column $j$ occurs in only $O(1)$ of the records.
\end{lemma}

\begin{proof}
Fix a first mark. If $p$ distinct possible second columns $j$
satisfied $q(X,i,j)>p+2$, choose them as $z_s$ in the column
test. Greedily choose a common row $a_s$ of $X,i,z_s$ avoiding
$D,E$ and the earlier rows. The pairs $Xz_s$ are rich by the
second marks. The positive test rules this out. Thus at most
$p-1$ partners per first mark must be discarded. There are
$O(J)$ marks by $\sum h_i^2=O(J)$, and $J/(Nd^2)\gtrsim\mu$,
so the loss is negligible in \eqref{kp:paircount}.

For each surviving mark pair consider the choices of $C$ just
constructed. If $p$ distinct choices had $q(D,E,C)>p+2$, use them
as $a_s$ with base columns $X,j$ in the row test. Choose $z_s$
through $D,E,a_s$ greedily avoiding $X,j$ and earlier columns.
Here $Da_s,Ea_s$ are rich by construction. This contradicts the
row test. Retain all other choices, still $\gtrsim h_j$ of them.
Their weight per mark pair is $\gtrsim h_j/h_i\ge1$ up to a fixed
factor. Each unordered root pair is counted once.

Now fix $X,i,C$. For a given $j$, both roots come from a set of
size at most $p+2$. For fixed root $E$, consider the bipartite
graph of possibilities $(D,j)$. A fixed $D$ has at most $p+2$
choices for $j$ by the row cutoff, and a fixed $j$ has at most
$p+2$ choices for $D$ by the column cutoff. More than
$2(p-1)(p+2)$ edges would give a matching of size $p$ by greedy
selection. In these records choose the extra row required at
each later $j_s$ outside all reserved labels, using the usability
of $E$ in $U_{j_s}$. This realizes the positive fixed-root test.
The same conclusion holds for the other root by symmetry.
\end{proof}

\section{The trichotomy}\label{kp:trichotomy}

A class consists of the surviving records with the same $X,i,C$.
A class of bounded size gives a useful instruction for recovering
$D,E,j$. A large class gives enough compatible pairs to count a
different object.

\begin{theorem}[Combined mass]\label{kp:mass}
The following three families of labelled tuples have combined
weight $\gtrsim N^2\mu^3$. Each contains the base record. Their
additional labels and individual weights are
\[
\begin{array}{l|l|l}
 &\text{extra labels}&\text{weight}\\ \hline
\text{paired}& P,Q,k& h_i^{-1}\\
\text{strong}& B,k& H^{-1}h_i^{-2}\\
\text{weak}& A,B& h_i^{-3}
\end{array}
\]
The paired family uses two records in the same class with disjoint
root pairs and different second columns. The strong and weak
families use only bounded classes. Their extra conditions are
given in the proof.
\end{theorem}

\begin{proof}
By Lemma~\ref{kp:cut}, a record conflicts with at most a constant
number $R$ of records in its class, including itself, through a
root or its second column. In a class of size $m>2R$ there are
at least $m^2/2$ ordered compatible pairs. Name the second record
$(X,i,C,P,Q,k)$. It has exactly the requirements of
Definition~\ref{kp:record} with $P,Q,k$ replacing $D,E,j$.
In particular $h_k\ge h_i$ and $q(P,Q)\le h_i$.
The weight produced dominates a constant times $m/h_i$.

Take a record in a class of size at most $2R$. Look at the paths
of Lemma~\ref{kp:marks} in its first mark. For either orientation
of the roots consider the distinct vertices $B\ne C$ next to $E$
on these paths for which $(X,B,C)$ is strong.

If some orientation gives at least $\rho h_i/10$ such vertices,
fix one such orientation. For each of these $B$ choose in turn
every qualifying $k$ outside $X,i,j$. There are at least $H-2$
choices. Count each $(B,k)$ once, regardless of how many paths
witness $B$. The extra incidences are $XB,iB$ in $G$ and $kB,kC$
in $G_1$. The pairs $BD,BE$ are rich by the path. Also $BC,Xk$
are rich since the definition of strength supplies at least $H$
common neighbours for each in $G_1$. We have $q(B,E)\le h_i$.
The resulting weight is at least a constant times
$h_i H/(H h_i^2)=1/h_i$.

Otherwise fix an orientation. At most $2h_i$ paths meet $C$.
At most $2(\rho h_i/10)h_i$ further paths have an internal
vertex strong with $C$ at $X$, using the reversed orientation
for the internal vertex next to $D$. At least $\rho h_i^2/2$
paths remain for large $N$. Count their ordered internal labels
$A,B$. Both belong to $U_i$, all six pairs among $D,A,B,E$ are
rich and both triples $(X,A,C),(X,B,C)$ are weak. The three
path codegree bounds hold. Their weight again contributes
$\gtrsim 1/h_i$.

The displayed labels determine the original record or ordered
pair of records. Orientations can be fixed once whenever there
is a choice. There is no multiplicity from private witnesses,
optional rows or unused path vertices. Summing and applying
Lemma~\ref{kp:cut} proves the theorem.
\end{proof}

The incidences and rich pairs in this proof are precisely the ones
needed for the three branch flags. The table of optional rows
applies because both marks use usable roots, $C$ was chosen usable
at each second mark, and the extra path vertices are usable in
$U_i$. A positive test on a branch flag with its optional rows
therefore removes that branch.

\section{What the remaining probes imply}

\begin{lemma}[Projection onto a set of inputs]\label{kp:projection}
Fix a branch. Choose nonempty sets $U,V$ of its labels on opposite
shores. Adjoin $r$ fresh vertices on the shore of $V$, each adjacent
to all of $U$ and rich to all of $V$. If this test is positive,
then fixing $U,V$ leaves $O(1)$ choices jointly for any fixed list
of branch labels satisfying these same conditions.
\end{lemma}
\begin{proof}
For fixed images of $U,V$, form the full set of candidates in $G_0$
satisfying just the stated conditions. If the inputs never occur
in the branch there is nothing to prove. Otherwise take one
occurrence and choose its optional rows. Outside this bounded set
of reserved vertices there can be at most $r-1$ candidates, since
$r$ of them would realize the test with private neighbours chosen
last. Thus the full candidate set is bounded. It depends only on
the input images, so it works even for outputs in other occurrences.
A bounded tuple drawn from it has boundedly many possibilities.
\end{proof}

The search uses this argument on both shores. At every fork level
it can take one incidence and one rich partner with $r=4$.
At level six it can also take two incidences and one rich partner
with $r=1$. In each case the search omits trials where the partner
already has all the incidences in the flag. The omission supplies
no deduction. Common inputs can reveal several labels simultaneously
by Lemma~\ref{kp:projection}.

\subsection{Light pairs}
For two distinct named members $a,b$ at $X,i$ whose richness is
unspecified, add the condition that $ab$ be rich. A positive test
makes $ab$ light in every tuple of this branch. Thus fixing $a,b$
allows $O(1)$ choices of either common column $t\in\{X,i\}$.
From $t,a$ there are $O(N/d)$ choices for $b$ and conversely
by the first cleaning. With nothing given the triple costs
$O(N^2)$ by the global light-pair count.

\subsection{Local tests and the two directions of counting}

Let $t$ be a column of the branch other than $X,i$. Choose a named
member $a$ at $X,i$ whose incidence with $t$ is not required.
The local test adds four fresh rows at $X,t$ rich to $a$.
Alternatively the search can reuse a positive three-input row
test on these same inputs. In either case the proof of
Lemma~\ref{kp:projection} bounds the \emph{entire} candidate set.
In particular
\begin{equation}\label{kp:exception}
 |\{y\in U^1_t:\ y\ne a,\ ay\text{ rich}\}|\le M_0
\end{equation}
for a constant $M_0$ bounded by the number of reserved labels plus
three. This bound is independent of the strong threshold $H$.
Call such a triple $(X,a,t)$ exceptional.

\begin{proposition}[Local costs]\label{kp:local}
Consider only exceptional triples that occur in the branch. In a
bucket $h\le h_i<2h$ put $s=h$ for the paired branch and $s=H$
for the other two. The following bounds hold.
\begin{enumerate}
\item Given $X,a$, there are $O(N)$ choices for $(t,y)$ together
where $y\in U^1_t$, and $O(N/s)$ choices for $t$ alone.
\item Given $X,t$, there are $O(N/d)$ choices for $a$.
\item Given $X,a,t$, each required member $y$ at $X,t$ rich to
$a$ has $O(1)$ choices.
\end{enumerate}
\end{proposition}

\begin{proof}
For fixed $X,a$, sum $|U^1_t|$ over the exceptional columns.
The row $a$ itself and all rich partners contribute at most
$(M_0+1)N$. By the first cleaning at $Xa$ the other rows have
$O(N/d)$ choices and each belongs to $O(d)$ groups by the degree
cap. This proves the incidence bound. Every marked second group
has $|U^1_t|\ge h_i\ge h$ and $h_i\ge c\mu\gtrsim H$.
The extra strong column satisfies $|U^1_k|\ge H$ by the definition
of strength. It need not be marked, and we have no corresponding
lower bound for its group in $G$. Thus $|U^1_t|\gtrsim s$ in all
the indicated cases, proving the column bound.

Conversely, fix $X,t$. Each $y\in U^1_t$ has $O(N/d)$ light partners
at $X$ by the first cleaning at $Xy$ in $G_1$. Each possible anchor
$a$ accounts for at least $|U^1_t|-M_0-1$ of those ordered pairs
$(y,a)$. This is at least $|U^1_t|/2$ for large $N$, choosing
$L\ge 2(M_0+1)$ even at $x=0$. Double counting gives the second
assertion. The third follows from \eqref{kp:exception}.
\end{proof}

In a single unpaired record the marked column $j$ could use the
stronger bound $O(N/h)$ for the first direction. The uniform
$O(N/H)$ used there by the program remains valid. The third
direction requires the particular rich pair $ay$ in the flag.

\section{All other reconstruction instructions}

Within a fixed branch and bucket, costs bound the number of choices
of the indicated labels given the preceding labels. Constants are
uniform in the bucket. A vertex costs $N$ or $O(d)$ given a neighbour,
since even the strong incidences hold in $G_0$. From $X,i$ every
named member of $U_i$ costs $O(h)$ by the bucket definition.

For $(a,b,t)=(D,E,j)$ and also $(P,Q,k)$ in the paired branch, the
remaining mark instructions are
\[
\begin{array}{lll}
\text{given}&\text{recover}&\text{cost}\\ \hline
a,b &\text{any one of }X,i,t &O(h)\\
X,i,t &a,b &O(1)\\
a,b,C &t &O(1)\\
X,i,C,a &b,t &O(1)\\
X,i,C,b &a,t &O(1).
\end{array}
\]
The first row uses $q(a,b)\le h_i$, including the second mark
of a paired tuple. The next two use the triple cutoffs and the
last two use the fixed-root bound in Lemma~\ref{kp:cut}.
In strong and weak tuples, $X,i,C$ alone recover $D,E,j$ at
bounded cost by the class size.

In the strong family $B,E$ recover either $i$ or $X$ at cost
$O(h)$ since $q(B,E)\le h_i$. In the weak family each of
$DA,AB,BE$ recovers $i$ at cost $O(h)$. For $u=A$ or $B$, the
weak triple $(X,u,C)$ costs $O(N^2H)$ without inputs, and either
edge $Xu$ or $XC$ recovers the other row at cost $O(NH/d)$.
Both assertions use Lemma~\ref{kp:clean} on edges that survived
the second deletion. This exhausts the ordinary instructions.
The additional instructions are the projections, light pairs and
local costs proved above.

\section{One bucket must pay for the mass}

For any complete order of recovery multiply the conditional costs
and include the weight in Theorem~\ref{kp:mass}. Thus the weighted
count of the branch in the bucket is $O(N^a d^b H^c h^e)$ for
each resulting cost vector $(a,b,c,e)$. In this section $b$ denotes
the power of $d$. Even when some outputs are known already, the
bound for the whole output tuple remains valid for its projection.

There is a useful test independent of $x$. Up to fixed factors,
\[
 N^{1/2}\le d\le N,\qquad 1\le H\le d^2/N\le h\le d.
\]
The region of base-$N$ logarithms of $d,H,h$ has vertices
\[
 (1/2,0,0),\quad (1/2,0,1/2),\quad(1,0,1),\quad(1,1,1).
\]
Indeed at fixed first coordinate the other two vary over intervals
whose endpoints are affine in the first coordinate. A monomial is
bounded by a constant times $d^4$ throughout if its logarithmic
ratio to $d^4$ is nonpositive at all four vertices. Fixed factors
in the domain only change the resulting constant, as one may
clamp each scale to its displayed interval. The first two tests
are doubled to use integer arithmetic. Such a plan makes its
branch negligible because
\[
 O(d^4\log N)=o(N^2\mu^3),\qquad N^2\mu^3=d^4\mu.
\]
If no branch survives, the contradiction proves $\alpha(F)\le3/2$.

Otherwise there is a surviving branch and a dyadic bucket carrying
$\gtrsim N^2\mu^3/\log N$. Every plan for this same branch bounds
the same count from above. On a subsequence with fixed branch,
write $\delta,v$ for limits of $\log_N d,\log_N h$ and put
$u=2\delta-1$. We obtain simultaneously
\[
 0<u\le v\le\delta,\qquad
 2+3u\le a+b\delta+cxu+ev
\]
for every plan in that branch. These are the reconstruction
inequalities of the fork scopes. An upper bound must cover every
surviving branch with the same $x$. Changing $x$ after observing
the branch could change the second deletion and hence the
branch itself. The proof uses only the
admissibility of this value and the validity of the orders,
irrespective of how they were found. The logarithmic loss here
permits an exponent conclusion.

\section{A worked three-input example}

Consider the four rows
\[
 \mathtt{00111},\qquad \mathtt{01111},\qquad
 \mathtt{11001},\qquad \mathtt{11110}.
\]
Write $[uv]$ for a private common neighbour. In the fixed-root
test let $D',j'$ be the fresh root and column of the second copy.
The following lists specify the images of the four target rows
and the five target columns in order. Only the first two petals
are needed in the cutoff tests.
\[
\begin{array}{l|l|l}
 &\text{row images}&\text{column images}\\ \hline
\text{row cutoff}& a_2,D,a_1,E &[Ea_1],z_1,z_2,i,X\\
\text{column cutoff}&z_2,i,z_1,X &[Xz_1],a_1,a_2,E,D\\
\text{one root}&D,E,D',C &[CD'],j',X,j,i\\
\text{paired}&k,X,j,i &E,D,P,Q,C
\end{array}
\]
For example, in the second line $z_2$ sees $a_2,E,D$ and $i$
sees $a_1,a_2,E,D$. The last two rows use the private neighbour
of $X,z_1$. Reading the other lines in the same way verifies all
three required tests and removes the paired family.

In the strong flag add a row $Y$ at $i,k$ rich to $C$, or in a
separate test a column $z$ at $B,C$ rich to $i$. The two maps are
\[
\begin{array}{l|l|l}
 &\text{row images}&\text{column images}\\ \hline
Y&j,X,k,i&Y,B,D,E,C\\
z&j,X,z,i &[iz],B,D,E,C .
\end{array}
\]
For the first test $B$ itself satisfies the candidate conditions.
For the second $X$ does, since $Xi$ is rich. We therefore recover
$B$ from $i,k,C$ and then $X$ from $B,C,i$ at bounded cost.
Choose $C,k$ along an edge and $i$ freely, perform the two
recoveries and use the bounded class. The weighted upper bound is
\[
 W_{\mathrm{strong}}(h)\lesssim N d\cdot N\cdot H^{-1}h^{-2}.
\]
For weak tuples take $X,A,C$ together, then $B$ from $X,C$,
then $i$ through $A,B$, then the bounded class. This gives
\[
 W_{\mathrm{weak}}(h)
 \lesssim (N^2H)(NH/d)h\cdot h^{-3}
 =N^3H^2/(dh^2).
\]
Comparing with the required mass and using $h\gtrsim\mu$ yields
respectively $\mu^5 H\le dN^{o(1)}$ or
$\mu^6\le dH^2N^{o(1)}$. At $x=1/3$ both give
$\mu^{16/3}\le dN^{o(1)}$, hence $d^{29}\le N^{16+o(1)}$.
Thus the target has upper exponent $1+16/29=45/29$.

\par\smallskip
\par\smallskip
% End chapters/fork.tex
% Begin chapters/projection.tex
\chapter{Three proofs behind the projection rule}
\label{kp:projadapter}

There are three different reasons a partial configuration might have
few completions. A walk can have few admissible paths to the same
endpoint. Too many extensions of a rim can produce disjoint copies
off a small fixed set. A choice of roots can also make a missing
label recoverable from a bounded list. Each argument needs its own
count of the configurations on which recovery works.

The historical \code{projection} entry in the diagram adapter
dispatches to all three arguments. Among the 31 calls in the primary
proof trees considered here, 14 use \code{transfer}, 13 use
\code{cuts} with the \code{partners} test, and four use \code{weight}.
Throughout, $F$ denotes the matrix \emph{at that call}. For example,
the call for \code{extra57\_021} has four rows and six columns.
Restoring any earlier deletions is a separate step of the proof tree.
We prove the implications needed by these calls. The finite hypotheses
are edge-preserving injections, with different images allowed in
different tests. Extra host edges are harmless.

\section{Common counting conventions}

Use Proposition~\ref{prop:regular} to pass to a bipartite $F$-free
host $G_0$ on at most $N$ vertices, with $\Theta(Nd)$ edges,
minimum degree at least $d$ and maximum degree $O(d)$. For an upper exponent $1+b$ with $b>1/2$, a violation
allows us to work with $d\ge N^{b+\delta}$ for some $\delta>0$.
All fixed powers of $\log N$ can then be absorbed. For the direct
big-$O$ bounds below we use the same reduction at $1+b$ itself and
assume $d/N^b\to\infty$.

In any spanning subgraph $G$ retaining $\Omega(Nd)$ edges, write
$U(a,b)$ for a common neighbourhood and $h(a,b)=|U(a,b)|$. We
sum over ordered distinct pairs on one shore. On either shore
\[
 \sum h=\Theta(Nd^2),\qquad
 J=\sum h(h-1)\gtrsim d^4,\qquad \sum h^2=O(J).
\]
Indeed the first sum counts wedges by their centres. Cauchy--Schwarz
gives both its lower bound and $\sum h^2\gtrsim d^4$, and
$Nd^2=o(d^4)$. The count $J$ is the number of ordered squares with
rows $x,u$ and columns $y,v$. Equivalently it counts edges $uv$ in
all links rooted at $xy$, with $x$ on a prescribed shore. The full
link at $xy$ is the graph of host edges between
$N_G(y)\setminus\{x\}$ and $N_G(x)\setminus\{y\}$.

\clearpage
% Begin chapters/transfer14.tex
\section{Fourteen bounds from cleaned links}\label{pr:transfer}

\begin{theorem}[Transfer at the endpoint]\label{pr:fourteen}
Let $F$ be one of the fourteen input graphs listed in
Section~\ref{pr:finite}. Then
\[
 \ex(n,F)=
 \begin{cases}
   O_F(n^{11/7}) & \text{for \code{extra57\_044}},\\
   O_F(n^{8/5})  & \text{for the other thirteen inputs}.
 \end{cases}
\]
\end{theorem}

Two edges of a link can be individually safe to use and still
produce a marked wedge together. Even after all such conflicts
are resolved, two distant labels in a tree may have to satisfy a
common-neighbour condition. We address the first problem by sampling
vertices in many links and the second by sampling a tree in one
\emph{fixed} link.

Take a counterexample sequence at the indicated power $1+b$.
By Proposition~\ref{prop:regular} take an $F$-free bipartite
graph $G_0$ with $\Omega(Nd)$ edges on at most $N$ vertices, degrees
between $d$ and $O(d)$ and
\[
                d/N^b\to\infty,\qquad b\in\{3/5,4/7\}.
\]
We do not assume a fixed power saving beyond $b$. Write
$\mu=d^2/N$. In both cases $\mu\to\infty$.

Perform the reductions of Definition~\ref{rt:def:reduction}.
If there are $r$ degree-two deletions, mark wedges in $G_0$ to
level $r$ as in Lemma~\ref{rt:lem:marks}. A good wedge is unmarked
at this level. With $h_0$ denoting codegree in $G_0$ we have
\[
    M_r=\sum_{(a,b;c)\ {\rm marked}} h_0(a,b)\le C_F N^2.
\]
All marks remain fixed, even when we delete edges. An embedding
of the surviving labels meeting the demands with good wedges
suffices by Lemma~\ref{rt:lem:reverse}.

\subsection{Two squares can conflict}
In $K_{k,\ell}$ with $k\ge3$ rows and $\ell\ge2$ columns, mark
just $(u,u';c)$. Of the squares on rows $u,u'$, precisely the
$\ell-1$ using $c$ are discarded. The two squares below survive.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,pt/.style={circle,fill=white,draw=ink,minimum size=6mm,inner sep=0pt}]
\draw[accent,line width=1.05pt] (0,1.75)--(1.65,1.75)--(1.65,0)--(0,0)--cycle;
\draw[warm,line width=1.05pt] (1.65,1.75)--(3.3,1.75)--(3.3,0)--(1.65,0);
\draw[ink,line width=1.3pt] (1.65,1.75)--(1.65,0);
\foreach \x/\y/\s in {0/1.75/u,1.65/1.75/c,3.3/1.75/u',0/0/v,1.65/0/x,3.3/0/v}
  \node[pt] at (\x,\y) {$\s$};
\node[anchor=west,text width=7.5cm,font=\small] at (4.1,.87)
{The two copies of $v$ are the same column. With root $xc$ both link edges $uv,u'v$ remain. Their row tips form a marked wedge at $c$.};
\end{tikzpicture}
\end{center}
There are $2(\ell-1)(k-2)$ such conflicts before further restrictions.
Choose a third row $x$, the other column $v$, and which of $c,v$
is the root column. This example uses arbitrary marks.

\clearpage
\section{Weighted cleaning of an edge link}\label{pr:weighted}

We separate the host assumptions from the rule for marking wedges.
Let $G_0$ be bipartite with at most $N$ vertices, at least $\gamma Nd$ edges and maximum degree at most $Kd$. Here $\gamma,K>0$ are fixed, and $\mu:= d^2/N\to\infty$. A wedge $(u,u';v)$ consists of an unordered pair of distinct tips and a common neighbour. Write $h_0$ for codegree in $G_0$. Call the unmarked wedges good. Marking is arbitrary subject to
\[
 W:=\sum_{\text{marked }(u,u';v)}h_0(u,u')\le C N^2,\qquad C\ge1.
\]
Use both shores in this sum. The argument uses only this bound on the fixed marks. In our application $W=M_r$ and $C$ depends only on $F$.

Delete $yu$ if more than $B:= C_B N/d$ other tips $u'$ make $(u,u';y)$ marked, testing both orientations in $G_0$. Each marked wedge contributes to two tests, so at most $2W/B$ edges are lost. Take $C_B\ge4C/\gamma$. The remaining graph $G$ has at least $\gamma Nd/2$ edges. From now on $h$ denotes codegree in $G$. A deleted edge never changes the mark on a surviving wedge.

An ordered square with rows $x,u$ and columns $y,v$ counts the
edge $uv$ in the link at $xy$. Each square has four occurrences.
Write $J$ for the total number and put $T:=J/(Nd^2)$.
On either shore, sum over ordered pairs of distinct vertices. Counting wedges at their centres and applying Cauchy--Schwarz give
\[
 \sum h=\Theta(Nd^2),\qquad
 J=\sum h(h-1)\gtrsim d^4,\qquad \sum h^2=J+\sum h\le2J
\]
for large $N$. Indeed the first sum is $\sum_z\deg_G(z)(\deg_G(z)-1)$ over the opposite shore, with the lower bound following from $e(G)^2/N-e(G)$. The correction $\sum h$ in the second estimate is $o(d^4)$. In particular
\begin{equation}\label{pr:balance}
                  T\gtrsim\mu,\qquad J/N^2=\mu T .
\end{equation}
No minimum degree assertion about $G$ has been used.

Discard occurrences containing any marked wedge. This costs at most $4W=o(J)$ since a marked wedge lies in at most $h_0-1$ squares. Fix $0<a\le1/(8K^2)$. Discard those with $h(x,u)<aT$ or $h(y,v)<aT$. On either shore this costs at most $aT\sum h\le aK^2J$. Write $M$ for the total number of retained occurrences across all intervals. Then $M\ge J/2$.

\term{The pieces at a root.}
Partition each diagonal codegree by the intervals
\[
                  [aT\mu^i,aT\mu^{i+1}),\qquad i\ge0 .
\]
A \emph{piece} $P$ consists of the retained edges at a fixed root
$xy$ for which $h(x,u)$ and $h(y,v)$ belong to a fixed pair of
intervals. Keep only nonempty pieces and omit isolated vertices.

\clearpage
Define the \emph{local multiplicity} $\rho$ to be the maximum
number of pieces at one root containing the same link vertex.
For a row $u$ at $xy$ the first interval is fixed by $h(x,u)$.
Only the second can vary. Thus $\rho\le s$ if each shore uses
at most $s$ intervals, even though there can be $s^2$ interval pairs.

\begin{lemma}[Weighted link cleaning]\label{pr:projclean}
Under the assumptions and with the partition just described,
some edge $xy$ of $G$ has a link subgraph $L$ of minimum degree
\[
                D\ge\frac{\min\{a,1/(16C)\}}{16\rho}\,T .
\]
The following hold on both shores.
\begin{enumerate}
\item Every link edge $uv$ forms a square with $xy$ all four
of whose wedges are good.
\item If distinct rows $u,u'$ have a common neighbour $v$ in
$L$, both $(u,u';v)$ and $(u,u';y)$ are good.
\item Each row $u$ in $L$ has at most $B$ other rows $u'$ in $L$
for which $(u,u';y)$ is marked.
\end{enumerate}
\end{lemma}
\begin{proof}
The first and third properties already hold in every piece. To
enforce the second, let $A_R$ count two-edge paths in $P$ with
unordered row tips for which at least one of the two required
wedges is marked. Let $A_C$ count the corresponding conflicts with
column tips. Write $n_R,n_C$ for the numbers of rows and columns
in $P$, and $X,Y$ for the lower endpoints of its intervals.
All these quantities may depend on $P$. We claim
\begin{align}
 S&:=\sum_P (X n_R+Y n_C)\le4\rho J,\label{pr:size}\\
 \mathcal A&:=\sum_P (A_R/Y+A_C/X)\le 2\mu W.\label{pr:charge}
\end{align}
For fixed $x,u$ there are at most $h(x,u)$ choices of $y$.
For each, the row $u$ contributes at most $\rho h(x,u)$.
This gives $2\rho J$ on the row side by the sum of squares
bound, and the columns contribute at most as much.

Charge a row conflict to one of its marked wedges, breaking ties arbitrarily. For a fixed marked $(u,u';c)$, the centre $c$ can play either $v$ or $y$. The other centre has at most $h_0(u,u')-1$ choices. With $y,v$ fixed, there are at most $h(y,v)-2$ roots $x$. Every compatible root contributes at most $\mu/h(y,v)$ since $h(y,v)<\mu Y$. A pair of incident edges is counted in at most one piece. Summing the two roles gives at most $2\mu h_0(u,u')$. The transpose uses marks on the other shore, proving \eqref{pr:charge}.

\clearpage
\term{An asymmetric sample.}
Put $t=\min\{aT,M/(4\mathcal A)\}$, omitting the second term when $\mathcal A=0$. In each piece retain each row with probability $p=p_P=t/Y$ and each column with probability $q=q_P=t/X$, independently within the piece. Both numbers belong to $(0,1]$. A row conflict needs two distinct rows and one column, hence has probability $p^2q$. A column conflict has probability $pq^2$. Delete one edge of each remaining conflict, skipping those already destroyed. If $e'_P$ counts surviving edges and $v'_P$ counts all sampled vertices, including isolates, then
\[
 \frac{\EE e'_P}{pq}\ge e(P)-pA_R-qA_C,\qquad
 \frac{\EE v'_P}{pq}=\frac{Xn_R+Yn_C}{t}.
\]
These formulas explain the order of $X,Y$. After division by $pq$,
the extra factor for a row conflict is $p$. It compensates for
the choices of the root row controlled by the \emph{column} codegree.

Take $\lambda=tM/(2S)$. Summing gives
\begin{equation}\label{pr:score}
      \EE\sum_P\frac{e'_P-\lambda v'_P}{p_Pq_P}
          \ge M-t\mathcal A-\lambda S/t\ge M/4>0.
\end{equation}
Thus there is a realization and a single piece with positive difference. Delete vertices of degree less than $\lambda$. The difference cannot decrease, so a nonempty subgraph remains. Restriction preserves every cleaning condition. Finally, \eqref{pr:charge} and $M\ge J/2$ give $t\ge\min\{a,1/(16C)\}T$ by $J=\mu TN^2$. By \eqref{pr:size}, $\lambda\ge t/(16\rho)$.
\end{proof}

The sum in \eqref{pr:score} runs over all roots. Positivity yields
one suitable piece. It does not give a sampling law on the selected
link, so any subsequent walk uses fresh randomness.

\term{Which scales can occur?}
If $\mu^{s+1}/d\to\infty$, then $aT\mu^s>Kd$ eventually. The
first $s$ intervals suffice. For the sequences in
Theorem~\ref{pr:fourteen} this gives
\[
\begin{array}{c|c|c|c}
 b & s & \mu^{s+1}/d & \rho\\\hline
 3/5&2&d^5/N^3&\le2\\
 4/7&3&d^7/N^4&\le3
\end{array}
\]
The third column diverges by the counterexample assumption alone.
Consequently $D\gtrsim T\gtrsim d^2/N$. More generally, for fixed
$\delta>0$, the condition $d\ge N^{1/2+\delta}$ permits a bounded
$s$ depending only on $\delta$. Section~\ref{pr:localwidth}
illustrates the advantage of counting intervals locally.

\clearpage
\section{Three cores and a uniform walk estimate}\label{pr:cores}

Resume the proof of Theorem~\ref{pr:fourteen}. Fix the link $L$
from Lemma~\ref{pr:projclean}. Place the two surviving anchors on
its root edge. Write $A$ for the remaining target after removing
the anchors. Every vertex in $L$ sees the opposite anchor.

All surviving demands in Section~\ref{pr:finite} have both tips in
$A$. For seventeen of them the tips already have a common neighbour
in $A$. An embedding of $A$ in $L$ supplies a good wedge at every
such common neighbour and at the opposite anchor, by the second
conclusion of Lemma~\ref{pr:projclean}. These choices cover all
the prescribed centres for these seventeen demands.

For each remaining demand adjoin one temporary common neighbour
to $A$. Call the resulting graph $A^+$ and take its $2$-core $H$
by repeatedly removing vertices of degree at most one. A copy of
$H$ in $L$ extends to $A^+$ by reversing these removals since
$D\to\infty$. The temporary neighbours would ensure goodness of
the two distant pairs, even at a prescribed anchor. Forget the
temporary vertices and reverse the reductions in $G_0$. This
would give $F$. Every $H$ below is connected, so a copy fixes one
global orientation, which we can accommodate by exchanging the
anchors. Thus $L$ is $H$-free as an ordinary graph.

Write $\Theta(a,b,c)$ for three internally disjoint paths of the
indicated lengths with common endpoints. The drawings show the
three possibilities for $H$. Hollow dots mark internal vertices.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,tip/.style={circle,draw=ink,fill=ink,inner sep=2.8pt},
 mid/.style={circle,draw=accent,fill=white,line width=.85pt,inner sep=2.1pt}]
\foreach \at in {0,4.28}{
 \begin{scope}[shift={(\at,0)}]
 \foreach \side in {-1,1}{
   \draw[accent,thick] (0,0)--(.93,.78*\side)node[mid]{}--(2.15,.78*\side)node[mid]{}--(3.08,0);
 }
 \node[tip] at (0,0){}; \node[tip] at (3.08,0){};
 \end{scope}
}
\draw[accent,thick](4.28,0)--(5.21,0)node[mid]{}--(6.43,0)node[mid]{}--(7.36,0);
\begin{scope}[shift={(8.56,0)}]
\foreach \side in {-1,1}{
  \draw[accent,thick] (0,0)--(.68,.78*\side)node[mid]{}--(1.54,.78*\side)node[mid]{}--(2.4,.78*\side)node[mid]{}--(3.08,0);
}
\draw[warm,thick] (0,0)--(1.54,0)node[mid,draw=warm]{}--(3.08,0);
\node[tip] at (0,0){}; \node[tip] at (3.08,0){};
\end{scope}
\node at (1.54,-1.23) {$C_6$};
\node at (5.82,-1.23) {$\Theta(3,3,3)$};
\node at (10.1,-1.23) {$\Theta(2,4,4)$};
\end{tikzpicture}
\end{center}
The first two graphs consist of two or three paths of length three.
In the last graph the middle path has length two. This difference
will matter when two heavy pairs are used together.

\begin{center}
\begin{tabular*}{.8\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Excluded core $H$ & Records & $h_2$ & $h_3$\\\midrule
% UNIFORM
$C_6$ & 12 & 9 & 108\\
$\Theta(3,3,3)$ & 1 & 16 & 256\\
$\Theta(2,4,4)$ & 1 & 9 & 270\\
\bottomrule
\end{tabular*}
\end{center}
The last two columns are thresholds for path counts in $L$.
They have no role in the marking procedure in $G_0$.

\clearpage
\subsection{A bound from every starting vertex}
A pair of distinct vertices is heavy at length two if its codegree in $L$ exceeds $h_2$. A simple three-edge path is admissible if neither two-edge segment has heavy endpoints. A pair is heavy at length three if it supports more than $h_3$ admissible paths. A three-step walk is good if it is admissible and its endpoint pair is not heavy at length three.

\begin{proposition}[Uniform three-step estimate]\label{pr:uniform}
Let $L$ be a bipartite graph of minimum degree $D\ge1$ containing
no copy of a core $H$ in the table. Use the thresholds in its row.
A walk moves uniformly to a neighbour at each step. For every
fixed starting vertex $x$,
\[
 \Prb_x(\text{bad three-step walk})\le \frac{67}{9D},\qquad
 \Prb_x(\text{good three-step walk ending in }S)
 \le\frac{h_3 |S|}{D^3}
\]
for every fixed vertex set $S$.
\end{proposition}
\begin{proof}
There are at most $h_3$ good paths per endpoint, each of probability
at most $D^{-3}$. This proves the second bound.

\term{The two equal-length cases.}
Fix $x$, put $Y=N_L(x)$, and let $Z$ consist of the vertices $z\ne x$ forming a heavy length-two pair with $x$. If $H=C_6$ or $\Theta(3,3,3)$, put $k=2$ or $3$, respectively. Any $y\in Y$ has at most $k-1$ neighbours in $Z$. Otherwise choose distinct $z_i\in N_L(y)\cap Z$ and distinct $y_i'\in Y\cap N_L(z_i)$ avoiding $y$. Each $z_i$ has at least $h_2+1$ neighbours in $Y$, so these choices are possible. The $k$ paths $x,y_i',z_i,y$ give $H$. Thus the two-step probability of a heavy pair is at most $(k-1)/D$.

For all three cores, at fixed endpoints a given vertex in the first internal position leaves at most $h_2$ choices for the next vertex, since the final two-edge segment is not heavy. The same bound applies in the second position, so a forbidden vertex excludes at most $2h_2$ admissible paths. For the two equal-length cases, after choosing fewer than $k$ paths, the interiors therefore exclude at most $4(k-1)h_2<h_3$ candidates. Thus a heavy pair would give $k$ internally disjoint paths and hence $H$.

\term{The unequal path lengths.}
Now suppose $H=\Theta(2,4,4)$. Call $y\in Y$ popular if it has at least three neighbours in $Z$. No $z\in Z$ meets two popular $y_1,y_2$. Indeed, choose $y_0\in Y\cap N_L(z)$ distinct from both. Choose distinct $z_i\in Z\cap N_L(y_i)$ avoiding $z$, and then distinct $y_i'\in Y\cap N_L(z_i)$ avoiding all three $y_j$. There are at least ten choices before exclusions for each $y_i'$. The paths $x,y_0,z$ and $x,y_i',z_i,y_i,z$ give $H$. Hence
\[
 e(Y,Z)\le 2|Y|+|Z|\le2|Y|+e(Y,Z)/10 .
\]
A uniform first step and a second step of point probability at most $1/D$ give a heavy-pair probability at most $20/(9D)$.

\clearpage
\term{The last transition.}
Fix any two-step path $x,y,z$ with $z\ne x$. At most one $w\in N_L(z)\setminus\{y\}$ is three-step heavy from $x$. Otherwise take two such $w_i$ and select admissible paths from $x$ to each $w_i$ avoiding $y,z$, the other endpoint and the interiors already used. At most five forbidden internal vertices exclude at most $5\cdot18<270$ paths. Appending $w_i z$ yields $H$ together with $x,y,z$.

In a bipartite graph a repeated vertex in three steps requires one of two immediate reversals, of total probability at most $2/D$. Apply the two-step bound to both segments, averaging over the intermediate start for the second. The heavy final pair on a simple walk costs at most $1/D$. Together these bounds give
\[
 \Prb_x(\text{bad})\le
 \underbrace{\frac{2}{D}}_{\text{reversals}}+
 \underbrace{2\cdot\frac{20}{9D}}_{\text{two-edge segments}}+
 \underbrace{\frac{1}{D}}_{\text{final pair}}
 =\frac{67}{9D}.
\]
\end{proof}

\section{The two endpoint arguments}\label{pr:return}

For the thirteen ordinary inputs, use Proposition~\ref{pr:uniform}
with $S$ the entire opposite shore. As $|S|\le Kd$, we have
\[
  1-\frac{67}{9D}\le\frac{Kd h_3}{D^3},
  \qquad D^3\lesssim d,\qquad
  d^5\lesssim N^3 .
\]
The last step uses $D\gtrsim d^2/N$. This contradicts $d/N^{3/5}\to\infty$.

\subsection{Two paths sharing edges}
For \code{extra57\_044} the remaining graph $A$ is already a tree.
Delete $9$ with neighbours $1,2$, then $2$ with neighbours $6,8$,
and finally $10$ with neighbours $3,4$. The demand $(1,2;*)$
created at the first step forces $(6,8;1)$ at the second. Take
anchors $1,5$. The demands concern the endpoints of these two paths in $A$, before any temporary centres are added.

\begin{center}
\begin{tikzpicture}[x=1.52cm,y=1.12cm,
 dot/.style={draw=ink,circle,fill=white,minimum size=6.5mm,inner sep=0pt,font=\sffamily\small}]
\foreach \j/\xx/\yy in {3/0/0,7/1/0,0/2/0,11/3/0,4/4/0,6/5/0,8/2/1.08}
 \coordinate (u\j) at (\xx,\yy);
\draw[draw=accent,line width=1.4pt] (u3)--(u7)--(u0)--([yshift=-1.6pt]u0)--([yshift=-1.6pt]u4);
\draw[draw=warm,line width=1.4pt] (u6)--(u4)--([yshift=1.6pt]u4)--([yshift=1.6pt]u0)--(u8);
\foreach \j in {3,7,0,11,4,6,8}{\node[dot] at (u\j) {\j};}
\node[anchor=west,text=warm,font=\small] at (2.55,1.08) {$(6,8;1)$};
\node[anchor=west,text=accent,font=\small] at (-.18,-.68) {$(3,4;*)$ via anchor $5$};
\end{tikzpicture}
\end{center}

The two paths share the edges $0,11$ and $11,4$. We shall estimate
each failure under the same probability law, without requiring
independence.

\clearpage
\subsection{Conditioning on a prefix}\label{pr:condition}

Sample the seven labels by choosing an arbitrary root of $A$,
giving it the degree distribution on its prescribed shore of $L$,
and choosing each child independently and uniformly among the
neighbours of its parent's image. For a fixed shore-preserving
homomorphism $\phi$ its probability is
\[
       \frac{1}{e(L)}\prod_{z\in V(A)}
          \deg_L(\phi(z))^{1-\deg_A(z)} .
\]
The root contributes its degree once in the numerator. Each edge
contributes the reciprocal of the degree of its parent image.
The formula is independent of the root. Rerooting separately at
$3$ and at $6$ shows that each path in the drawing is a walk
started with the degree distribution on its shore.

For either path write $X_0,\ldots,X_4$ for its images. Expose only
$X_0,X_1$ and put $\mathcal F=\sigma(X_0,X_1)$. Let $S(X_0)$ be
the set of other tips in $L$ making a marked wedge with $X_0$
at the indicated anchor. We choose $5$ for the anonymous demand
on $3,4$ and must use $1$ for the demand on $6,8$. By
Lemma~\ref{pr:projclean} this set has size at most $B$.

Let $E$ be the event that $X_1,\ldots,X_4$ is a good three-step
walk. Given a prefix of positive probability, $S(X_0)$ is fixed and
the suffix has the walk law from $X_1$. Proposition~\ref{pr:uniform}
gives both
\begin{equation}\label{pr:joint}
 \Prb(E^c\mid\mathcal F)\le \frac{67}{9D},\qquad
 \boxed{\Prb\big(E\cap\{X_4\in S(X_0)\}\mid\mathcal F\big)
        \le \frac{270B}{D^3}.}
\end{equation}
The event $E$ stays inside the probability. Adding the two
bounds and averaging controls a failure of this demand on an
injective map. We never condition on injectivity or on success
of the other path.

In a parent-first exposure, the $i$th new label has at most $i$
previous images to avoid, $1\le i\le6$. Thus the probability
of any collision or failed demand is at most
\[
      \frac{21}{D}+\frac{134}{9D}+\frac{540B}{D^3}
      =o(1),\qquad \frac{B}{D^3}\lesssim\frac{N^4}{d^7}=o(1).
\]
Restore $10,2,9$ in that order. The named centre $1$ makes the
insertion of $2$ recover the required good wedge on $1,2$ one
level lower. This gives $F$, contradicting the original choice
of $G_0$. The finite checks in Section~\ref{pr:finite} complete
the proof of Theorem~\ref{pr:fourteen}.

\term{If a conditional estimate is wanted.}
For $D>67/9$ each prefix of positive probability satisfies
\[
 \Prb(X_4\in S(X_0)\mid\mathcal F,E)
  =\frac{\Prb(E\cap\{X_4\in S(X_0)\}\mid\mathcal F)}
          {\Prb(E\mid\mathcal F)}
  \le\frac{270B}{D^3(1-67/(9D))}.
\]
The denominator tends to one. Omitting it can still make the
finite inequality false, even when $S$ is fixed in advance.

\clearpage
\section{What changes if we condition on success?}\label{pr:counter}

The joint estimate in \eqref{pr:joint} is sharp for singleton sets.
The distinction between conditioning on the prefix and conditioning
also on $E$ matters even in a graph with the required excluded core.

\begin{example}[The effect of an extra condition]\label{pr:trap}
For arbitrarily large $D$ there is a $\Theta(2,4,4)$-free bipartite
graph of minimum degree $D$, a prefix $(a,p)$ and a vertex $q$ for
which
\[
 \Prb(E\cap\{X_4=q\}\mid a,p)=\frac{270}{D^3}
      <\Prb(X_4=q\mid a,p,E).
\]
Here $(a,p)$ abbreviates $X_0=a,X_1=p$, and we use the thresholds
$h_2=9$, $h_3=270$.
\end{example}
\begin{proof}
Join $p$ to $q$ by exactly $270$ internally disjoint paths of
length three, with no other edges between their vertices. At each
vertex attach a graph of girth at least eight, meeting the original
graph only there. We specify the attachments below. Every original
vertex has degree $D$ in the resulting graph and every other vertex
has degree at least $D$.

Every six-cycle uses two complete branches. Two distinct six-cycles
therefore share zero or three edges. A copy of $\Theta(2,4,4)$ would
give two sharing exactly two edges. There is no four-cycle, so every
branch is admissible. All $270$ are good since heavy means
\emph{more than} $270$. With $a$ a neighbour of $p$ in its attachment,
the prefix $(a,p)$ has positive probability under the stationary law.
Each branch then has probability $D^{-3}$. A return at the second
step of the suffix is possible, so
\[
 \Prb(X_4=q\mid a,p,E)=\frac{270/D^3}{\Prb(E\mid a,p)}>270/D^3 .
\]

\term{The attachments.}
Take a prime $u>271$, set $D=u-1$, and use two copies of $\mathbb F_u^3$ with adjacency
\[
          (x,y,z)\sim(a,b,c)
       \quad\Longleftrightarrow\quad y+b=ax,\quad z+c=a^2x .
\]
The graph is $u$-regular. Two distinct points have at most one common neighbour, and two points on a line have distinct first coordinates. In a six-cycle the three successive line parameters $a_i$ would be distinct since two lines through a point with the same parameter coincide. The equations imply
$\sum_{i=1}^3(x_i-x_{i+1})(1,a_i,a_i^2)=0$ with cyclic indices. The Vandermonde determinant gives a contradiction. For each core vertex $v$ identify it with one point of a fresh copy, choosing the shore appropriately. Retain just $D-\deg_{\rm core}(v)$ attachment edges there. Every other vertex loses at most one edge.
\end{proof}
This example concerns the walk estimate for a fixed set $S=\{q\}$.
It makes no assumption about realizing $S$ by marks in a larger host.

\clearpage
\section{The fourteen finite tests}\label{pr:finite}

Rows are numbered from $0$, followed by columns. Each string gives
the successive rows of a bipartite adjacency matrix. The keys refer
to the original inputs. None requires a further lift or gluing step.

\begin{center}
\small\renewcommand{\arraystretch}{1.01}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}
\toprule
 & Key & Matrix\\\midrule
% INPUTS
1 & \code{F36} & \code{0111101/1011000/0101111/0001110/1010011}\\
2 & \code{extra57\_044} & \code{1011001/1111101/0101100/1010010/0100011}\\
3 & \code{extra57\_065} & \code{1110010/0110000/1101110/0101111/1111001}\\
4 & \code{extra57\_066} & \code{1011101/0111010/0011011/1001100/0101111}\\
5 & \code{h119\_conflict150\_t55\_17\_013} & \code{00011/01101/10111/11011/11101}\\
6 & \code{sample\_103} & \code{110000/001111/001110/011000/110011/101101}\\
7 & \code{sample\_137} & \code{010100/111010/010101/011011/111001/100101}\\
8 & \code{sample\_141} & \code{100110/110010/111101/110011/000011/001101}\\
9 & \code{sample\_147} & \code{011110/110001/111110/110000/011001/001101}\\
10 & \code{sample\_174} & \code{001010/011110/111110/111000/101011/100011}\\
11 & \code{sample\_177} & \code{100101/111111/011110/011001/001001/001101}\\
12 & \code{sample\_184} & \code{100101/011101/000101/101101/011011/011110}\\
13 & \code{t55\_17\_013} & \code{00011/01101/10111/11011/11101}\\
14 & \code{t55\_17\_017} & \code{00011/01111/10111/11100/11101}\\
\bottomrule
\end{tabular*}
\end{center}

Read the deletions from left to right. All 39 deletions occur
at degree two in the current graph, including the auxiliary edges.
A demand is written $(u,v;c)$, with $*$ for an unspecified centre.

\begin{center}
\small\renewcommand{\arraystretch}{1.01}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}rlllc@{}}
\toprule
 & Deletions & Anchors & Surviving demands & $|H|$\\\midrule
% REDUCTIONS
1 & $5,1,7$ & $2,8$ & $(0,4;8)$ & 6\\
2 & $9,2,10$ & $1,5$ & $(3,4;*),\ (6,8;1)$ & 9\\
3 & $1,7,11$ & $2,6$ & $(0,4;6),\ (3,4;*)$ & 6\\
4 & $5,3,6,9$ & $2,8$ & $(0,4;8),\ (1,4;*)$ & 6\\
5 & $0,8$ & $4,9$ & $(2,3;9)$ & 6\\
6 & $0,3,6,7$ & $1,8$ & $(4,5;8)$ & 6\\
7 & $0,9,10$ & $4,7$ & $(1,3;*),\ (2,5;7)$ & 6\\
8 & $8,5$ & $3,6$ & $(9,11;2)$ & 8\\
9 & $3,6,1$ & $2,8$ & $(7,11;2)$ & 6\\
10 & $11,5$ & $2,8$ & $(6,10;4)$ & 6\\
11 & $6,0$ & $1,8$ & $(9,11;1)$ & 6\\
12 & $2,6,0,10$ & $1,8$ & $(4,5;*),\ (9,11;3)$ & 6\\
13 & $0,8$ & $4,9$ & $(2,3;9)$ & 6\\
14 & $0,8$ & $4,7$ & $(1,2;9)$ & 6\\
\bottomrule
\end{tabular*}
\end{center}

Of the 19 demands, ten specify an anchor, four specify a local
vertex and five leave the centre free. Only the two demands in
row 2 are distant. The identical matrices in rows 5 and 13
represent different archive keys.

\clearpage
\subsection{Reading the cores from the matrices}

Remove the anchors. In row 2 add temporary centres $12,13$ at
$(3,4)$ and $(6,8)$ respectively, with $12$ a column and $13$ a
row. Peel vertices of degree at most one. In every row except
2 and 8 the remaining graph is two-regular on six vertices.
Since every bipartite cycle has length at least four, it is $C_6$.
In the two exceptions the paths between the vertices of degree three are
\[
\begin{array}{c|l|c}
\text{row}&\text{paths with the temporary labels included}&H\\\hline
2 & (0,11,4),\ (0,7,3,12,4),\ (0,8,13,6,4)&\Theta(2,4,4)\\
8 & (10,0,9,2),\ (10,1,7,2),\ (10,4,11,2)&\Theta(3,3,3)
\end{array}
\]
These paths account for every edge of the respective core. For example,
in row 2 the labels are $(0,3,4,13)$ and $(6,7,8,11,12)$.
The matrix $\mathtt{01110/01001/10011/10100}$ shows all three paths
directly. The matrix in row 8 is $\mathtt{0110/1010/1101/0011}$.
This proves the core classifications used in
Proposition~\ref{pr:uniform}.

\subsection{The original fan witnesses}
The archive also supplies two maps per record. They check the older
stationary proof independently of the direct three-step estimate.
For $j=2,3$ grow $t$ arms of length $\ell$ and $t$ of length
$j-\ell$ from a common centre, disjoint outside it.
Join every pair of tips of opposite types by $p'$ paths of length
$j$ with mutually disjoint fresh interiors. The fan has
$v_j=1+tj+t^2p'(j-1)$ vertices. The archived thresholds are
$h_2=v_2$ and $h_3=2v_3h_2$.

In a fan number the centre $0$. Number the $t$ arms of length
$\ell$ successively outwards, then the $t$ of length $j-\ell$.
Finally number the private interiors in lexicographic order of the
two tip indices and copy index, from the first tip to the second.
Tips of the first type are rows. The parameters $(\ell,t,p')$
and the resulting path bounds are
\[
\begin{array}{c|cc|cc|cc}
\text{row} & j=2 & j=3 & v_2 & v_3 & h_2 & h_3\\\hline
\text{except }2,8 &(1,2,1)&(1,1,1)&9&6&9&108\\
8 &(1,3,1)&(1,1,2)&16&8&16&256\\
2 &(1,2,1)&(2,2,1)&9&15&9&270
\end{array}
\]
For the maps on the next page, list the rows of $H$ first, then
its columns, each in increasing label order.

\clearpage
\subsection{Checking the maps and the walk estimate}

The images below are in the order of $H$. In particular both stages
use the same core and the same convention for its shores.
\begin{center}
\small\renewcommand{\arraystretch}{1.09}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}rll@{}}
\toprule
 & Image for $j=2$ & Image for $j=3$\\\midrule
% MAPS
1 & $1,2,3,0,7,5$ & $1,2,5,0,3,4$\\
2 & $1,3,2,4,8,5,6,0,7$ & $0,10,2,8,7,6,5,1,9$\\
3 & $1,2,3,5,7,0$ & $1,2,5,4,3,0$\\
4 & $1,2,3,0,7,5$ & $1,2,5,0,3,4$\\
5 & $1,2,3,7,5,0$ & $1,2,5,3,4,0$\\
6 & $1,2,3,5,0,7$ & $1,2,5,4,0,3$\\
7 & $1,2,3,5,0,7$ & $1,2,5,4,0,3$\\
8 & $5,4,1,6,7,8,0,9$ & $2,5,1,7,4,0,3,6$\\
9 & $1,2,3,0,5,7$ & $1,2,5,0,4,3$\\
10 & $1,2,3,7,0,5$ & $1,2,5,3,0,4$\\
11 & $1,2,3,0,5,7$ & $1,2,5,0,4,3$\\
12 & $1,2,3,7,5,0$ & $1,2,5,3,4,0$\\
13 & $1,2,3,7,5,0$ & $1,2,5,3,4,0$\\
14 & $1,2,3,7,5,0$ & $1,2,5,3,4,0$\\
\bottomrule
\end{tabular*}
\end{center}

For example, row 2 has core matrix
$\mathtt{01110/01001/10011/10100}$. Its first row is adjacent
to columns $7,8,11$. For $j=3$ their images $6,5,1$ are
neighbours of $0$. The other edges are checked in the same way.

\term{Why the archived tests use a stationary start.}
For each $j$ an internal vertex lies on at most $h_j/v_j$
admissible paths with given endpoints. This follows by splitting
the path there, giving at most one choice at length two and
$2h_2$ at length three. If disjoint arms have every cross pair
heavy, choose the bridges greedily. At most $v_j$ used vertices
forbid at most $h_j$ paths. A fan and hence $H$ would result.

Start a walk with the degree distribution on a prescribed shore.
Given its vertex at time $\ell$, the two arms are independent
outward walks by reversibility. If their conditional probability
of heavy endpoints is $z$, write $f$ for the heavy-pair indicator.
For $t$ independent arms of each kind the conditional probability
that all cross pairs are heavy satisfies
\[
 \EE_{x_1,\ldots,x_t}\Big(\EE_y\prod_i f(x_i,y)\Big)^t
 \ge\Big(\EE_y(\EE_x f(x,y))^t\Big)^t
 \ge z^{t^2}.
\]
Average over the centre and apply Jensen once more. The event
requires a collision among the $tj$ new images, of probability
at most $tj(tj+1)/(2D)$. Thus the stationary heavy-pair
probabilities tend to zero. A uniform bound on the bad-walk
probability from a specified start requires a further argument,
supplied here by Proposition~\ref{pr:uniform}.
\par\smallskip

\clearpage
\section{Local and global numbers of intervals}\label{pr:localwidth}
A single interval pair need not contain a fixed fraction of the
squares, even if each root sees at most two intervals. The
weighted sum in \eqref{pr:score} can still give $D\gtrsim T$.

Let $Q$ tend to infinity through powers of two and put $m=Q$. Set
\[
 d=Q^{2m},\qquad t_i=Q^{2i-1},\qquad q_i=d/t_i,\qquad 1\le i\le m .
\]
For each $i$ take the incidence graph of the points and the nonvertical lines of the affine plane over $\mathbb F_{q_i}$. Replace every vertex by $t_i$ independent twins and every edge by a complete bipartite graph between the corresponding sets of twins. Take the disjoint union of these $m$ graphs. Its parameters are
\[
 \deg=d,\qquad N=2d^2\sum_i 1/t_i,\qquad \mu\sim Q/2 .
\]
No recursive marks occur for any fixed initial threshold once $Q$ is large. Indeed every positive codegree in component $i$ equals $t_i$ or $d$. Distinct points share at most one line, and distinct lines share at most one point. Thus every square has two twin rows or two twin columns.

With $q=q_i$ and $t=t_i$, the ordered square counts in one component are
\[
\begin{array}{c|c}
 (h(x,u),h(y,v)) & \text{number of occurrences}\\ \hline
 (t,d) & q^3(q-1)t^3(t-1)\\
 (d,t) & q^3(q-1)t^3(t-1)\\
 (d,d) & q^3 t^2(t-1)^2
\end{array}
\]
For the first line, choose two ordered base points with different first coordinates, a twin for each, and two ordered distinct twins of the unique joining line. The second line follows by counting ordered lines of different slopes. The last counts base incidences with two ordered twin pairs.

Each of the first two counts is $(1+O(1/Q))d^4$. The last is at most $d^4/q_i$. Thus $J\sim 2md^4$. Different $t_i$ differ by a factor at least $Q^2$ and $d/t_m=Q>\mu$. Any two intervals of ratio $\mu$, even with arbitrary lower endpoints, capture at most an $O(1/m+1/Q)$ fraction of $J$. Deleting small codegrees cannot increase this fraction of the original $J$.

This disproves uniform concentration in a single pair when $\mu$ grows slowly. It also illustrates Lemma~\ref{pr:projclean}. Each root sees at most two positive scales, so $\rho\le2$ and the minimum degree conclusion still holds.

\clearpage
\subsection{Why aggregate conflict counts alone are insufficient}
The next example is an abstract bipartite graph with forbidden pairs of incident edges. We make no claim that the graph and its conflicts come from a common host and its marks.

Take a full $k$-ary rooted tree of height $l$, where $k=l^2$ and $l\ge2$. Form a bipartite graph with the leaves $U$ as rows and all internal vertices as columns. Join a leaf to every ancestor. At a column $v$ forbid any two incident edges whose leaves are in the same child subtree of $v$. There are no conflicts with column tips. This graph has $m_0=l|U|$ edges and minimum degree $l$. At a column of degree $b_v$ there are $k\binom{b_v/k}{2}$ forbidden pairs. In particular
\[
      \sum_v\frac{k\binom{b_v/k}{2}}{b_v}
          \le\frac{m_0}{2l^2}.
\]
With $m_0$ in the role of $J$ and $\mu=T=l$, this is at most
$J/(2\mu T)$. The weight here is the reciprocal of the actual
column degree. Rounding each degree down to the left endpoint of
a band starting at $l^j$ makes no difference, since $b_v$ is a
power of $l^2$.

Yet every subgraph respecting all conflicts is a forest. Otherwise choose a column $v$ of minimum depth on a cycle. Starting at either incident leaf, every other column along the remaining path must be a strict descendant of $v$, since ancestors of a leaf are linearly ordered. The path therefore stays in one child subtree of $v$. The two edges at $v$ form a forbidden pair.

Here a single leaf sees degrees $k,k^2,\ldots,k^l$ on the other shore. The number of occupied intervals at that leaf grows linearly with $l$ for ratio $l$. A proof that removes all dependence on $\rho$ would have to use more than these abstract bounds on conflicts and degrees.

\subsection{What is still undetermined}
In the regular host, a large number of global scales is harmless
because any one root uses at most two. In the tree example, the
obstruction is local, but only an abstract list of conflicts has
been specified. Neither example decides whether $\mu\to\infty$
alone guarantees $D\gtrsim T$ for all marked hosts satisfying the
hypotheses of Lemma~\ref{pr:projclean}.

For the fourteen applications the covering argument gives
$\rho\le3$ before we sample a single link. It uses the degree
scale of the original counterexample sequence. Thus the endpoint
bounds are independent of the question for unbounded $\rho$.
% End chapters/transfer14.tex
\clearpage
\section{Paths with disjoint partners}

Use the full host $G_0$ for all codegrees in this section. At
an oriented edge $Dy$ let a \emph{rim} be a six-cycle
$B,i,C,x,E,z,B$ in its link. Write $T$ for the resulting eight
vertices with the required edges. In row order $B,C,D,E$ the
neighbour lists are
\[
  \{i,y,z\},\quad \{i,x,y\},\quad \{i,x,y,z\},\quad \{x,y,z\}.
\]
For a graph $R$ write $A_t(R,S)$ for $t$ copies identified exactly
on $S$, with every other label private to its copy.

\begin{theorem}\label{pr:partners}
Fix $t\ge2$. Suppose $F$ injects into each of the following ten
graphs.
\begin{enumerate}
\item Take $T$ and add $t$ new copies each of $C$ and $i$, giving
each copy the three original neighbours of its label.
\item Let $R$ consist of $B,C,D,E,y,z$ with $y$ meeting all four
rows and $z$ meeting $B,D,E$, together with $t$ more columns meeting
all four rows. Use $A_t(R,S)$ where
$S=\{B,D,y,z\}$ with at most one of $C,E$ added.
\item Use $A_t(T,S)$ where $S=\{B,D,i,x\}$ with at most one of
$C,E$ added and with $z$ optional.
\end{enumerate}
Then $\ex(n,F)=O_F(n^{8/5})$. All 13 applications here use $t=2$.
\end{theorem}

\begin{proof}
Assume $d/N^{3/5}\to\infty$. Write $h$ also for common degrees
of larger sets. Put $K=t^2+2$. Call a rim good when
\[
 h(B,C,D,E)<K,\qquad h(i,x,y,z)<K.
\]

\term{Bounding a set of extensions.}
At fixed $Dy,Bz$ in their indicated roles there are at most
$L=O_t(1)$ ordered pairs of other distinct link rows $C,E$ with
$Ez$ present and $h(B,C,D,E)\ge K$. Indeed, if $t$ assignments
are disjoint on the free labels, test 2 applies. We can fill the
$t^2$ private columns successively avoiding $y,z$. Otherwise a
maximal disjoint collection on $r$ free labels gives a set of
at most $(t-1)r$ vertices meeting every assignment. Split into at
most $(t-1)r^2$ families by fixing one vertex in one free position.
Repeat until all labels are fixed. The allowed shared sets in test 2
cover each invocation with a free label. This argument also applies
on exchanging shores.

Take $M>L+t+10$. Link rows $B,C$ are heavy if $h(B,C,D)\ge M$.
Link columns $i,x$ are heavy if $h(i,x,y)\ge M$. Other distinct
pairs are light. In every rim at least one of these two pairs is
light, since otherwise we could add the two families of copies
in test 1.

\term{An upper count.}
An injective path $B,i,C,x$ has a partner when a second path
$B,z,E,x$ has disjoint interior, making a rim. Let $P$ count
paths in all oriented links which have a partner giving a good rim
and have $(i,x)$ light. Count a path only once per rooted link.
Fix $B,D,i,x$ and keep one good completion for each possible $y$.
Apply the disjoint collection argument to the free labels using
test 3. Stop when $y$ is fixed, leaving at most one completion,
or when both $C,E$ are fixed, leaving fewer than $K$ choices of
$y$ by goodness. All intermediate shared sets occur in test 3.
Thus there are $O_t(1)$ values of $y$. Lightness then gives fewer
than $M$ choices of $C$. Choosing $D$, its neighbours $i,x$ and
a neighbour $B$ of $i$ proves
\[
                          P\lesssim Nd^3 .
\]

\term{Where many pairs are heavy.}
Fix $Ci$ in a full link. In this link take the bipartite graph
on the other neighbours $E$ of $i$ heavy with $C$ and the other
neighbours $x$ of $C$ heavy with $i$, retaining all edges between
these sets. A three-edge path $E',x',E,x$ in this graph gives the
rim $E',i,C,x,E,x',E'$ with both positions heavy. Therefore its
components are stars or isolated vertices. In particular each row
has at most one neighbour of degree at least two.

Fix one subgraph per link, chosen below. Measure degrees in that
subgraph but heaviness and all partner tests in the full link.
Suppose $i$ has degree $a$ in the subgraph and at least
$\eta a^2$ ordered pairs of its neighbours are heavy, for fixed
$\eta>0$. For large $a$, there are $\Omega_\eta(a^2)$ ordered heavy
pairs $C,E$ with $E$ having at least $\eta a/2$ heavy partners there.
Indeed the other choices contribute at most $\eta a^2/2$ pairs.
Choose a single common column $x\ne i$ of $C,E$ in the full link.
There are at least $M-2$ choices before imposing the following rule.
When $(i,x)$ is heavy require $x$ to have degree one in the star
forest just constructed at $Ci$. At most one choice is lost. Now
$i,C,x$ allow at most $M$ values of $E$, by either this rule or
lightness of $(i,x)$.

For each such choice take $B\ne C$ among the heavy partners of $E$
at $i$ with $h(B,C,D,E)<K$. The bound $L$ at $Ei$ excludes at most
$L$ possibilities. In test 2 use $(B',z',C',E')=(E,i,B,C)$.
The required edge $E'z'$ is $Ci$. There are $\Omega_\eta(a)$
choices left. Take one $z$ outside $\{y,i,x\}$ adjacent to $B,D,E$
with $h(i,x,y,z)<K$. Heaviness of $(B,E)$ and the transposed bound
$L$ at $Ex$, using $Ei$, guarantee a choice. In this transposed
test $(B',z',C',E')=(x,E,z,i)$, with the anchor roles exchanged.
Count $B,i,C,x$ if $(i,x)$ is light, and its reverse in the transposed
link otherwise. Reversing both paths swaps the two pair positions
and preserves goodness. For a counted path there are at most two
original orientations, at most $M$ choices of $E$ for each, and
just one selected $z$. Thus the multiplicity is at most $2M$.
The choices of $x,z$ need not survive pruning. The definition of
$P$ in the full links permits us to sum the $\Omega_\eta(a^3)$
constructions over the chosen subgraphs.

\term{Where most pairs are light.}
Put $Q=J/(Nd^2)$. Peel each link in one orientation at minimum
degree $q=cQ$. This tends to infinity and leaves $\Omega(J)$
edges in total for small fixed $c$, since all links together have
$O(Nd^2)$ vertex occurrences. In a surviving $m$-edge subgraph
choose a uniformly random directed middle edge $iC$, taking the
shores accordingly. Choose neighbours $B$ of $i$ and $x$ of $C$
independently and uniformly, allowing repetitions. The probability
of each walk is $1/(2m a_i a_C)$, with $a_v$ the subgraph degree.
This is a stationary walk, also in reverse. Given $Bi$, the next
vertex $C$ is uniform over the $a_i$ neighbours of $i$. Each
specified walk has probability at most $1/(2mq^2)$.

If $(B,C)$ is heavy with probability at least $1/8$, the vertices
$i$ with heavy fraction at least $1/16$ have total degree
$\Omega(m)$ by averaging. The star argument supplies at least a
constant times $\sum_i a_i^3\gtrsim mq^2$ constructions over these
vertices. Otherwise reversal and a union bound make both positions
light except with probability at most $1/4+O(1/q)$, allowing for
repetitions. Given the first edge $Bi$, at most $L$ next vertices
$C$ can participate in a partner with $h(B,C,D,E)\ge K$. This
uses the bound at $Bi$ with $C$ as the other row meeting $i$.
The reverse bound handles $h(i,x,y,z)\ge K$. Thus after another
$O(L/q)$ loss there are $\Omega(mq^2)$ distinct light paths whose
partners, if any, all give good rims.

For fixed ordered endpoints $B,x$, if one such path has no partner,
every path between these endpoints in the link shares its $i$ or
its $C$. There are at most $2M$ of these, by lightness at the two
positions of the chosen path. Hence we lose $O(d^2)$ paths per
link from this last obstruction.

\term{Elimination.}
Summing the two alternatives, including the possible reversals,
gives
\[
 JQ^2\lesssim P+Nd^3\lesssim Nd^3,\qquad
 d^{12}\lesssim J^3\lesssim N^3d^7 .
\]
This contradicts $d/N^{3/5}\to\infty$.
\end{proof}

The last two inequalities give $8/5$ directly. The separate stored
trace giving $21/13$ and the auxiliary moment rows in the
\code{cuts} records play no role in this implication.

\par\smallskip

\section{Weighted records and a change of roots}

We now turn to the four \code{weight} calls. We give the mathematical
meaning of the injections, then use a sufficient selection of their
counting orders. The finite reconstruction checks all the supplied
images. The argument will also explain why one can change the roots
twice before asking for more witnesses.

\subsection{Two successive deletions}

Let $\mu=d^2/N$ grow polynomially. A pair is \emph{rich} if its
common degree in $G_0$ is at least $K$, a fixed constant exceeding
the order of every finite test used below. Each prescribed rich pair
in a test stands for a private common neighbour. These neighbours
can be chosen last in $G_0$, avoiding all previously reserved labels.
Put $H=\lceil C_0\mu^\xi\rceil$ with $C_0$ a sufficiently large constant exceeding
$K$. The values of $\xi$ used below are $0$ and $1/3$.

Use Lemma~\ref{kp:clean} of Chapter~\ref{kp:fork}, writing
$G\subseteq G_1\subseteq G_0$ for its three graphs, each with
$\Theta(Nd)$ edges. At $Xu$ in $G_1$, the tip $u$ has $O(N/d)$
nonrich partners through $X$. Rows $B,C$ meeting $X$ are strong
at $X$ when at least $H$ further columns $k$ meet both and have
codegree at least $H$ with $X$, all in $G_1$. Otherwise the triple
is weak. There are $O(N^2H)$ weak triples in $G_1$, and at $XC$
in $G$ there are $O(NH/d)$ weak partners $B$ in $G$. Apply the
deletions on both shores. Hereafter $h,U,J$ refer to $G$. Richness
always refers to $G_0$ and strength to $G_1$.

\subsection{Finding many compatible marks}

We strengthen Lemma~\ref{kp:marks} by requiring usability on
both shores and at a third pair of roots. A member of $U(a,b)$ is usable there if at most $\epsilon h(a,b)$
other members are nonrich to it. On either shore
\[
 \sum_{a\ne b} h(a,b)\,|U(a,b)\setminus U_{\rm usable}(a,b)|
       =O_{K,\epsilon}(N^2).
\]
Each unusable member charges more than an $\epsilon$ fraction of
its group to ordered nonrich pairs. Any such pair occurs in fewer
than $K^2$ groups. Given a bounded list of usable members, there
is a fresh member rich to all of them when the group is sufficiently
large and $\epsilon$ sufficiently small. This follows by deleting
the reserved vertices and the union of the exceptional sets. We
call this operation taking a \emph{pool witness}.

Orient the host so that at least half its ordered squares with
rows $D,E$ and columns $X,i$ satisfy
\[
                     h_i=h(X,i)\ge m=h(D,E).
\]
Require $m,h_i\ge c\mu$ and each of the four labels usable in
the common neighbourhood of the opposite pair. The loss is
$O(c^2 d^4)+O_{K,\epsilon}(N^2)$ by summing small codegree squares
and the preceding bound. At fixed $X,i$, put an edge on $D,E$
in $U(X,i)$ whenever this square qualifies. Keep groups having
at least $\delta h_i^2$ ordered edges. Their total number of edges
is $\Omega(J)$ for $c,\delta$ small, since $\sum h_i^2=O(J)$.

Each retained graph has $\Omega_\delta(h_i^4)$ simple four-cycles.
Indeed the ordered wedge count is $\Omega_\delta(h_i^3)$ by
Cauchy--Schwarz, so the sum of squares of codegrees is
$\Omega_\delta(h_i^4)$, and degenerate choices cost $O(h_i^3)$.
Discard cycles with any nonrich pair among their four vertices.
Usability bounds the loss by $O(\epsilon h_i^4)$. Choose $\epsilon$
small after $\delta$. Since an ordered edge supports at most $h_i^2$
paths of length three to its other endpoint, at least
$\Omega_\delta(h_i^2)$ ordered edges $DE$ support $\rho h_i^2$
or more such paths $D,A,B,E$ for a fixed $\rho>0$. Call these
edges \emph{marks} at $X,i$. The four rows on each path are
mutually rich and usable at $X,i$, and each path edge has
codegree at most $h_i$ in $G$.

Group marks by $X,D,E$, writing $g$ for the number of tips $i$.
Discard groups with $g<\gamma m$ or $g<\gamma\mu$. The loss is
$O(\gamma J)$ since the sum of $m$ over groups is bounded by
$\sum m^2$, and there are $O(Nd^2)$ groups. Next discard $D,E$
if more than $\beta m^2$ ordered distinct $i,j\in U(D,E)$ fail
at least one of the two compatibility conditions below.
\begin{itemize}
\item $h(i,j)$ exceeds a fixed constant large enough for all pool
choices and at least $K$.
\item $D,E$ are usable in $U(i,j)$.
\end{itemize}
The total number of failures is $O_{K,\epsilon}(N^2)$, by counting
bounded codegrees and applying the weighted omission estimate above.
A discarded pair supports at most $m^2$ marks, so this costs
$O_{K,\epsilon}(N^2/\beta)=o(J)$. Taking $\gamma$ small and then
$\beta\ll\gamma^2$, we retain $\Omega(J)$ marks with
$\Omega(g^2)$ compatible pairs per group. Order their tips so that
$h_i\le h_j$, breaking ties by a fixed order of columns. The
conditions are symmetric in $D,E$, so we now keep one copy per
unordered root pair. This costs at most a factor of two and lets
us choose its orientation later.

\term{Switching roots.}
For a compatible pair $(D,E;X,i,j)$ we have all edges from $D,E$
to $X,i,j$, richness of $DE,Xi,Xj,ij$, and the following choices.
Take a pool row in $U(i,j)$ rich to $D,E$ and a pool column in
$U(D,E)$ rich to $X,i,j$. Call these two witnesses and the richness
of $ij$ the switch. The latter pool is justified because $X,i,j$
are all usable there by the two marks. The former uses precisely the
compatibility check. Additional pools at $X,i$ and $X,j$ will be
specified separately. Reserve all main labels first. Even for a
bounded family of overlapping records, each requested pool can
then be chosen privately. Rich pairs involving the pool witnesses
receive their private neighbours last.

\subsection{Three finite tests for bounded lists}

Each of the four calls gives injections of $F$ into the three
templates described here. The base for a single mark consists of
the square on rows $D,E$ and columns $X,i$, with $DE,Xi$ rich.
Pool instructions describe extra vertices of the template. Letters
for different roles denote distinct vertices unless explicitly
shared.

\term{Column test.}
Fix a first mark and suppose three different compatible partners
$j$ each have more than a large constant number of common rows
at $X,i,j$. For each partner add a fresh row meeting $X,i,j$,
distinct from the other rows, and take its switch. Take one pool
row at $X,i$ rich to $D,E$ and one at each $X,j$ rich to $D,E$.
Together with the three compatible pairs this realizes the column
template. Consequently at most two partners per first mark must
be dropped to ensure that $X,i,j$ have bounded common degree.
This costs $O(g)$ pairs per group. In particular, given $X,i,j$
there are boundedly many possibilities for $D,E$.

\term{Row test.}
At a second mark $X,j,D,E$ choose a new row $C$ usable in $U(X,j)$
and rich to $D,E$. There are $\Omega(h_j)$ choices since the
eligible graph there has positive density and hence linearly many
usable vertices, and $D,E$ are themselves usable. Call $C$ bad if
there are more than a large constant number of columns $j'$ for
which $X,j',D,E$ is a mark and $C$ qualifies by the same conditions.
If there were more than $4\epsilon h_j+O(1)$ bad rows, choose three
pairwise rich such rows $C_s$ by usability and distinct $j'_s$
outside $\{X,j\}$, one for each. In the row template the base
column called $i$ is now $j$. Each $C_s$ meets $X,j,j'_s$, each
$j'_s$ meets $D,E$ and is rich to $X$, and each $C_s$ is rich to
$D,E$. Take a pool row at $X,j$ rich to $D,E$ and all three $C_s$,
and a row at each $X,j'_s$ rich to $D,E,C_s$. This realizes the
row template. Discarding bad rows still leaves $\Omega(h_j)$
choices for sufficiently small $\epsilon$. Thus $X,D,E,C$ now
determine $j$ up to bounded choice. Conditioning on $X$ is
essential. The three candidate second marks all have to keep the
same column $X$ in order to supply the edges to $C_s$ and the pool
at $X,j$. A count of $j'$ after forgetting $X$ would not give this
configuration.

\term{One fixed row.}
A record is the surviving tuple $(X,i,C,D,E,j)$. Fix $X,i,C,E$.
Each specified $D$ costs boundedly many records by the row test,
and each specified $j$ does so by the column test. A sufficiently
large class thus contains three records with distinct $D$ and
distinct $j$. Take a switch for each, one pool row at $X,i$ rich
to $E$ and all three $D$, and one at each $X,j$ rich to its
$D,E,C$. This realizes the template called \code{many}. The class
is therefore bounded. The same assertion holds on interchanging
$D,E$, as all conditions on these rows are symmetric.

\begin{example}[Two images for the same target]
For \code{t55\_16\_041} the required rows are
\[
            \mathtt{00011/00111/11001/11011/11110}.
\]
In the row test write $c_s$ for $j'_s$ and name the base column
$i$ as in the template. Take $u$ private for the rich pair $X,c_1$
and $v$ private for $C_0,C_1$. Restrict the row test to the following
labels in the indicated orders.
\[
  (u,C_1,E,D,C_0),\qquad (c_0,i,v,X,c_1).
\]
The guaranteed rows include
$\mathtt{00011/01111/11011/11011/11110}$. In particular the second
and fifth rows both use $v$, which is why the chosen rows had to be
pairwise rich.

For the one-fixed-row test take two of its extensions, with labels
$(D,j)$ and $(R,c)$, say. Now let $u$ be private for $i,c$ and $v$
private for $C,R$. In the orders
\[
                  (u,R,D,E,C),\qquad(X,j,v,c,i)
\]
the guaranteed rows include
$\mathtt{00011/10111/11001/11011/11110}$. Here $u$ exists by the
switch on the second extension. The first mark alone could not
justify it. Each display dominates the target entry by entry.
\end{example}

\subsection{Paying for the extra labels}

Give each record weight $1/h_i$. As $h_j\ge h_i$, the available
choices of $C$ give total weight at least a constant times
\[
 \sum g^2\gtrsim \frac{J^2}{Nd^2}\gtrsim \frac{d^6}{N}.
\]
The first inequality uses Cauchy--Schwarz on the retained groups.
Split the records into classes at $X,i,C$. The argument of Theorem~\ref{kp:mass}
now applies to the surviving tuples with the new cutoffs. We check
that the three alternatives preserve a constant fraction of this lower bound in total.

\begin{enumerate}
\item \emph{Paired.} In a large class, pair records with disjoint
root pairs $D,E$ and $P,Q$ and distinct second columns $j,k$.
Given one record, only boundedly many others are excluded, by the
one-fixed-row and column tests. Give such pairs weight $1/h_i$.
\item \emph{Strong.} In a bounded class, suppose at least $\tau h_i$
distinct path neighbours $B$ of one endpoint, called $E$, are
strong with $C$ at $X$. Use these $B$ and their qualifying $k$
outside $\{X,i,j\}$ with weight $1/(Hh_i^2)$. At least a constant
times $H$ choices of $k$ remain. Only $B,k$ are recorded in addition
to the original record.
\item \emph{Weak.} Otherwise take paths $D,A,B,E$ avoiding $C$
with both $A,B$ weak with $C$ at $X$. The loss is at most
$2h_i+2\tau h_i^2$, so $\Omega(h_i^2)$ paths remain for $\tau$
small compared with $\rho$. Use weight $1/h_i^3$.
\end{enumerate}

Thus for some alternative and dyadic range $h\le h_i<2h$ the
weight $W$ satisfies
\[
               W\gtrsim \frac{d^6}{N\log N},\qquad h\gtrsim \mu .
\]
In each case a base record has its compatible pair and switch, and
$C$ meets $X,j$ and is rich to $D,E$. The paired case adds the
second such record and its switch with the same $C$. In the strong
case $B$ meets $X,i,k$, $C$ meets $k$, and $BD,BE,BC,Xk$ are
rich. In the weak case $A,B$ meet $X,i$ and all pairs among
$A,B,D,E$ are rich. In each case take one pool row at $X,i$ rich
to all the named rows required there, a pool row at $X,j$ rich to
$D,E,C$ and in the paired case one at $X,k$ rich to $P,Q,C$.
These are exactly the extra pool requirements used below. No
richness across the two root pairs is presumed.

\term{Reading an injection.}
Apply the argument of Lemma~\ref{kp:projection} with all switched
witnesses available. If the base template already contains $F$, this alternative is
impossible. If adding richness of a pair forces $F$, the pair is
nonrich. Finally, adding one fresh point adjacent to a list $U$
and rich to a list $V$ may force $F$. At any realized values of
$U,V$ there are then only boundedly many such points, even allowing
adjacency in $G_1$. Indeed fix one tuple realizing the values.
An unbounded list would give a point outside its main labels.
Reserve it before choosing pools and private neighbours. This proves
a bounded list for the specified inputs alone. In particular a
\code{star} test $ak$ bounds the rows meeting $X,k$ and rich to
$a$. A \code{recover} test gives the analogous bound with the
stated incidence and richness lists on either shore. These rules
apply to the extended tuples. The bounded class condition by itself
only bounds the original records at $X,i,C$.

\subsection{Two different orders for the same count}

For \code{sample\_085} and \code{sample\_114} set $\xi=0$, so
$H$ is constant. In the paired case the light test for $DP$ makes
this a nonrich pair. We use two counting orders in the same bucket.

\begin{enumerate}
\item Choose $D,k$ arbitrarily. The recovery test on columns meeting
$D$ and rich to $k$ bounds the choices of $X$. The star test $Dk$
bounds $C$, since $C$ meets $X,k$ and is rich to $D$. At $XD$
there are $O(N/d)$ nonrich partners $P$ by the first deletion.
Now $i$ has bounded choice since it meets $D,P$. The first record
is completed by fixing $X,i,C,D$, and $X,i,k$ allow boundedly
many $P,Q$. Including the weight gives $W\lesssim N^3/(dh)$.
\item Choose $X,D,P$ in $O(N^2)$ ways by the global nonrich
wedge bound. Again $i$ has bounded choice. Choose $E$ in $U(X,i)$
and $j$ in $U(D,E)$, each in $O(h)$ ways. The star test $Pj$
bounds $C$. Complete the second record at $X,i,C,P$. Thus
$W\lesssim N^2h$.
\end{enumerate}
Taking a geometric mean cancels $h$. We obtain
$d^{13}\lesssim N^7\log^2 N$.

In the strong case choose $E,k$ arbitrarily. A column meeting $E$
and rich to $k$ is on a bounded list by the recovery test, giving
$X$. The star test $Ek$ bounds both $B,C$. Since $BE$ is a path
edge, $i$ has $O(h)$ choices in $U(B,E)$. Complete the record at
$X,i,C,E$. Hence $W\lesssim N^2/(Hh)$, impossible when $\mu$
grows polynomially, as $d^6/N=N^2\mu^3$.

In the weak case, for either value of $\xi$, choose $X,A,C$ in
$O(N^2H)$ ways and $B$ at $X,C$ in $O(NH/d)$ ways by the two
weak triple estimates. Since $AB$ is a path edge, $i$ has $O(h)$
choices. The bounded class at $X,i,C$ completes the record, giving
\[
                        W\lesssim N^3H^2/(dh^2).
\]
For $\xi=0$ this implies $d^{11}\lesssim N^6\log N$. The larger
of $7/13$ and $6/11$ is $6/11$. Thus both calls give
$\alpha(F)\le17/11$.

\subsection{When the paired alternative is impossible}

For \code{extra57\_021} and \code{t55\_16\_041} the paired base
template already contains $F$. In the strong case choose the edge
$Ck$ and then $i$ arbitrarily in $O(N^2d)$ ways. There are boundedly
many rows meeting $i,k$ and rich to $C$, by the first recovery test.
This gives $B$. There are boundedly many columns meeting $B,C$ and
rich to $i$, by the second. This gives $X$. The bounded class at
$X,i,C$ completes the count. Consequently
\[
          W\lesssim \frac{N^2d}{Hh^2}\quad\text{or}\quad
          W\lesssim \frac{N^3H^2}{dh^2}
\]
according as the case is strong or weak. Balancing these expressions
requires $H^3\asymp d^2/N$, explaining $\xi=1/3$. Substituting
$h\gtrsim d^2/N$ gives
\[
  \frac{d^6}{N\log N}\lesssim N^{13/3}d^{-11/3},
  \qquad d^{29}\lesssim N^{16}\log^3 N .
\]
Thus both calls give $\alpha(F)\le45/29$.

The finite maps and these counting arguments have separate roles.
An injection answers a question about one prescribed graph. The
counting argument proves that a violation produces that graph with
all its private vertices simultaneously available. The implications
above cover the three families occurring in the 31 calls. They make
no assertion about other dispatch options, unused inequalities or
the optimality of any exponent.

\par\smallskip
% End chapters/projection.tex
% Begin chapters/guard.tex
\chapter{Protecting a square in a link}\label{m3:guard}

Suppose we have placed a square and want to attach a new vertex
to a corner. There may be many free neighbours. But if the new
vertex must also have many common neighbours with an earlier image,
ordinary minimum degree says little about which choice to make.

We will delete edges of a link until each remaining edge offers
enough choices for such an attachment. A square in the remaining
link then gives the required embedding. If every square under
consideration loses an edge, its first loss gives an upper bound on
the number of squares. The crucial estimate is how often a deletion
can be the first loss of a square that we count.

\section{Two tests on the same target}

Let $F$ be a fixed bipartite target with $f$ vertices. As in
Chapter~\ref{ch:marked}, a pair of distinct vertices on one shore
is \emph{rich} when its common degree in the host is at least a
fixed integer $K>f$, and \emph{light} otherwise. A weak reduction
deletes a vertex of current degree at most two that is not an
endpoint of a pending request. At degree two it requests richness
of the neighbour pair. Keep all previous requests, counting
duplicates once. If the remaining graph has an injective placement
satisfying the requests, restore the vertices in reverse order.
A returning vertex with two neighbours has at least $K$ choices.
Minimum degree at least $K$ handles the other returns. Fewer than
$f$ images are occupied at any step.

Both tests below start at $F$ and use weak reductions. Their
deletion orders may be different. Additional edges in any
placement are permitted.

\term{The guard test.}
After reduction choose opposite anchors $\xi,\tau$ with no edge
between them. Call all other surviving labels local. Select two
local rows and two local columns for an initial square. Any missing
edges of this square may be inserted. Give an order on the remaining
local labels. At the step for $u$, the four square labels and all
previous steps count as earlier. Require the following.
\begin{enumerate}
\item At most one earlier local label $c$ is adjacent to $u$.
\item At most one earlier local label $w$ is paired with $u$ in
a richness request.
\item If both $c$ and $w$ occur, then $cw$ must be an edge of
the reduced graph or an edge of the initial square.
\end{enumerate}
No such restriction is needed for incidences or requests with
anchors. The third condition is the guard. It gives an already
placed edge to use when satisfying two requirements at once.

\term{The triple test.}
Use the triple template of Definition~\ref{mk:templates}. There
are two fixed rows $u,v$, another $p\ge1$ rows $z_s$ and $p$
sets of six columns. The sets share $j\in\{0,1,2\}$ columns
and have otherwise disjoint members. The $s$th block is the
complete rectangle between $u,v,z_s$ and the $s$th set of columns.
All same-shore pairs within each block are declared rich.
The reduced graph must inject into the union, with each
request mapped to a declared pair. A global exchange of shores
is allowed.

\begin{theorem}[Guard and triple]\label{m3:guardbound}
If both tests succeed, then
\[
                          \ex(n,F)=O_F(n^{14/9}).
\]
\end{theorem}

\term{Setting for the proof.}
Suppose the estimate fails. Proposition~\ref{prop:regular} gives
a sequence of $F$-free bipartite graphs $G$ on at most $N$ vertices,
with $\Theta(Nd)$ edges, degrees between $d$ and $512d$, and
$d/N^{5/9}\to\infty$. Put $\mu=d^2/N$, so $\mu\to\infty$.
For distinct vertices on one shore write $U(a,b)$ for their
common neighbourhood in $G$ and $h(a,b)$ for its size. All
codegrees in this chapter refer to $G$, even while edges of
auxiliary graphs are being deleted.

Write $J$ for the number of ordered squares $(y,z;a,b)$, with
distinct rows $y,z$ and distinct columns $a,b$. Summing over
ordered distinct pairs on either shore gives
\[
 \sum h=\Theta(Nd^2),\qquad J=\sum h(h-1)\gtrsim d^4,\qquad
                       \sum h^2=O(J).
\]
The first sum counts wedges by their centres. Cauchy--Schwarz
gives $\sum h^2\gtrsim d^4$, and $\sum h=O(d^4/\mu)$.
In particular $N^2=o(J)$.

\section{Selecting six vertices}

\subsection{A bound for large triple neighbourhoods}

For three distinct vertices $u,v,z$ on one shore let $T(u,v,z)$
be their common degree. We need the following estimate on both
shores, including when the template injection exchanges them.

\begin{lemma}\label{m3:guardtail}
If the triple test succeeds, then for a constant $K'$ depending
only on $K,p$,
\[
                 \sum_{u,v,z:\ T(u,v,z)\ge K'} T(u,v,z)^2=O(J).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{mk:triple} with the present $G$ in both roles
$G_0$ and $G$, and with $q=j$. The absence of the triple template
in either orientation follows from weak reversal. The hypothesis
$N^2+\sum h^2=O(J)$ was verified on both shores above.
For example, take $\eta=1/40$ and $K'\ge\max\{K,24p+12\}$.
Then $(1-7\eta)K'>6p$, as required when completing the private
columns in that proof. All triples are estimated before we discard
any edge of a link. Only the triple neighbourhood lemma enters
here. Its proof counts shared columns directly and does not use
the short-list theorem.
\end{proof}

\subsection{Good pairs and two independent choices}

For two distinct vertices $a,b$ on the same shore let $c(a,b)$
count the ordered light pairs in $U(a,b)$. We have
$\sum c(a,b)\le K^2 N^2$, since a light pair can occur in fewer
than $K^2$ ordered common neighbourhoods. Call $a,b$ good if
\[
        h(a,b)\ge c_0\mu,\qquad
        c(a,b)\le A\bigl(h(a,b)/\mu\bigr)^2 .
\]
Choose $c_0>0$ small and $A$ large so that at most $J/100$
ordered squares have a diagonal which is not good. Indeed, on
either shore the two reasons for failure account for at most
\[
             c_0^2N^2\mu^2+\frac{\mu^2}{A}\sum c(a,b)
\]
squares, and $N^2\mu^2=d^4\lesssim J$. In what follows take $N$
large enough that $c_0\mu\ge\max\{6K,8\}$. Every good pair is rich.

From a square $(y,z;a,b)$ choose two additional vertices
\[
     x\in U(a,b)\setminus\{y,z\},\qquad
     t\in U(y,z)\setminus\{a,b\}.
\]
They will be the images of the anchors $\xi,\tau$. There is no
condition on $xt$. We want all three pairs among $x,y,z$ and
all three pairs among $t,a,b$ good.

A row extension succeeds if both new row pairs are good. Define
column success analogously. Choose the central square uniformly
\emph{before} imposing goodness of its diagonals. When $h(a,b)\ge3$, choose
$x$ uniformly from the displayed set. Conditional on $a,b$, the
ordered rows $y,z,x$ are uniform without replacement. Thus replacing
$y$ by $x$ preserves the uniform distribution of the square on the
event $h(a,b)\ge3$. The probability of this event \emph{and} a replacement
diagonal that is not good is at most $1/100$. The same holds for replacing
$z$ by $x$. Declare failure also when $h(a,b)<3$. Its probability
is at most $1/100$. The average conditional failure probability for
the row extension is therefore at most $3/100$. The column extension
has the same estimate, with its own availability condition.

By Markov's inequality, outside a fraction at most $12/100$ of the
squares each extension succeeds with conditional probability at least
$1/2$. Require the original two diagonals good as well. We are still
left with $\Omega(J)$ squares. For each keep exactly
$s=\lfloor c_0\mu/4\rfloor$ successful row choices and as many
successful column choices. Keep their entire Cartesian product.
Goodness within the row triple places no condition on the choice
of $t$, and conversely.

Finally discard a six-vertex record when
$T(x,y,z)\ge K'$ or $T(t,a,b)\ge K'$. For a fixed ordered row
triple there are at most $T(x,y,z)^2$ choices of $a,b$ and then
at most $s$ choices of $t$ on the list of this particular square.
Lemma~\ref{m3:guardtail} bounds the cost by $O(Js)$, and similarly
for column triples. Thus the number $R$ of remaining ordered
records satisfies
\begin{equation}\label{m3:guardlower}
                             R\gtrsim J\mu^2 .
\end{equation}
Truncating both lists before removing large triples is what makes
the cost of this last step negligible.

\section{Deleting edges inside each link}

For every row $x$ and column $t$ form the full link
\[
  L_{x,t}=G\bigl[\Nbr_G(t)\setminus\{x\},\,
                 \Nbr_G(x)\setminus\{t\}\bigr].
\]
The square of each record is in its link. Perform the following
deletions independently in each link. At a current edge $yw$,
regard $w$ as centre. If fewer than $K$ other current neighbours
of $w$ are rich to $y$, delete $yw$. Either endpoint may serve as
centre. Fix a single order for the link and assign each deletion
to one offending centre, resolving ties once. Continue until
there is no such edge.

\begin{lemma}\label{m3:guardgrow}
Every counted record loses at least one of its four square edges.
\end{lemma}
\begin{proof}
Suppose a square survives. Discard isolated vertices of the final
link. The remaining graph has minimum degree at least $K+1$, since
for each incident edge there are at least $K$ other neighbours
passing the richness test. Place $\xi,\tau$ on $x,t$ and the four
initial labels on the surviving square in the indicated shores.
The square diagonals are rich. Each local vertex sees the opposite
anchor in $G$. It is also rich to the anchor on its own shore,
since every one of its link neighbours is a common neighbour.

Grow the other local labels in the guard order, always using edges
of the final link. If $u$ only needs an earlier neighbour $c$,
use any unused neighbour of $c$. If it only needs richness to
an earlier $w$, choose any surviving edge $wc$ and use a neighbour
of $c$ rich to $w$. The centre $c$ need not represent a label
and may already be occupied. When both requirements occur the
guard ensures that the prescribed $c$ and $w$ are already joined
in the final link. Use that edge in the same way. In both richness
cases at least $K$ choices are available before exclusions. With
neither requirement choose any fresh vertex on the prescribed
shore, which has at least $K+1$ vertices by minimum degree on
the other shore. Thus we can avoid every used image. Weak reversal
in $G$ gives $F$, a contradiction.
\end{proof}

\subsection{The total number of deletions}

A centre occurrence means a vertex in a specified link. For a
column centre $w$ in $L_{x,t}$ the initial degree is between
$h(t,w)-1$ and $h(t,w)$. A deletion assigned to $w$ at current
degree $k$ consumes at least $(k-K)_+$ ordered light pairs from
$U(t,w)$. Indeed, among the $k-1$ other neighbours, at most $K-1$
are rich to the lost neighbour $y$. Pair $y$ with each light one,
in that order. The edge to $y$ is gone afterwards, so no ordered
pair is charged twice at this occurrence.

Sum these charges over all links. For fixed $t,w$ there are
$O(d)$ choices of $x$ since $xw$ is an edge. The total charge
at column centres is therefore $O(d\sum c(t,w))=O(N^2d)$. The
same bound holds for row centres, using the pair consisting of
$x$ and the centre. There are $O(N^2d)$ centre occurrences on
both shores together. At any occurrence, at most $K$ assigned
deletions take place at degree at most $K$. Every other assigned
deletion consumes at least one light pair. Consequently the total
number of deletions, across all links, is $O(N^2d)$.

\subsection{The extra factor for good pairs}

Call a centre occurrence good when the centre and the anchor on
its shore are a good pair. We claim that only
\begin{equation}\label{m3:guardcharge}
                          O(N^2d/\mu)
\end{equation}
deletions are assigned to good occurrences. Write $h,c$ for the
codegree and light-pair count of this pair. At degree $k\ge h/2$
a deletion consumes at least $h/2-K\ge h/3\gtrsim\mu$ charges,
so the total charge bound proves the claim for these deletions.

At smaller degrees the same reasoning would give too little.
Let $a$ be the number of deletions assigned to this occurrence
over its whole history. Their degrees form a strictly decreasing
sequence of positive integers, possibly skipping degrees when
the opposite endpoint was chosen. Thus
\[
    \frac{(a-K)_+^2}{2}\le\sum_{\rm assigned}(k-K)_+\le c,
    \qquad
    a\le K+\sqrt{2c}
        \le \left(\frac K{c_0}+\sqrt{2A}\right)\frac h\mu .
\]
If any assigned deletion takes place below degree $h/2$, at least
$h/2-1\ge h/3$ incident edges have already disappeared before the
first such deletion, since the initial degree was at least $h-1$.
These earlier deletions include those assigned to the opposite
endpoint. The number of later low-degree assignments is at most
$a$, hence at most $O(1/\mu)$ times the number of earlier losses.
On summing over occurrences, any lost edge in its link can occur
in at most two such earlier counts, one per endpoint. The total
deletion bound proves \eqref{m3:guardcharge} also in this case.

\subsection{Which records can be lost at one edge?}

\begin{proof}[Conclusion of the proof of Theorem~\ref{m3:guardbound}]
By Lemma~\ref{m3:guardgrow} each record can be assigned to its
first deleted square edge. Suppose the centre is a column $w$ and
the deleted neighbour a row $y$. The link specifies $x,t$. Since
$w$ is one of the square columns, $t,w$ form a good pair. The
second square row $z$ is still a neighbour of $w$ and is rich to
$y$. At this very deletion fewer than $K$ such neighbours are
possible. The last column must meet $x,y,z$, leaving fewer than
$K'$ choices by the triple cutoff. There are at most four orders
for the two square rows and columns together. Thus a deletion
accounts for at most $4KK'$ records. The opposite orientation
uses the column triple cutoff. The first-loss convention is essential
here. At any later deletion the edge to the second row may already
be missing and the bound of $K$ choices would no longer follow.

Combining \eqref{m3:guardlower} and \eqref{m3:guardcharge} gives
\[
          d^4\mu^2\lesssim J\mu^2\lesssim R
             \lesssim N^2d/\mu,\qquad d^9\lesssim N^5 .
\]
This contradicts $d/N^{5/9}\to\infty$. The estimate retains a
constant factor at the endpoint $14/9$.
\end{proof}

\term{Reading the stored certificate.}
The four analytical rows in the \code{guard\_triple} case are,
in their stored order,
\[
 d^4\lesssim J,\qquad d^2\le N\mu,\qquad
 J\mu^2\lesssim R,\qquad R\mu\lesssim N^2d .
\]
The second holds with equality by our choice of $\mu$. Raise the
four bounds to the powers $1/9,1/3,1/9,1/9$ respectively and
multiply. Both counts $J,R$ cancel. The power of $\mu$ on each
side is $1/3$, leaving $d^{10/9}\lesssim N^{5/9}d^{1/9}$.
The initial degree threshold $1/2$ ensures that a violation of
the claimed bound takes place in the regime where these counts
apply. The rational multipliers certify the elimination once the
four estimates have been justified.

\Needspace{22\baselineskip}
\section{Two different reductions of one matrix}\label{m3:guardexample}

Consider the matrix in the \code{sample\_102} call,
\[
       \mathtt{101010/101010/110000/011001/111101/010110}.
\]
Rows are numbered $0,\ldots,5$ and columns $6,\ldots,11$.

\term{Guard.}
Delete row $2$ and column $11$, leaving requests on $6,7$ and
$3,4$ respectively. Take anchors $5,8$, which are nonadjacent.
The initial square has rows $0,1$ and columns $6,10$.

\begin{center}
\begin{tikzpicture}[x=1.6cm,y=1.65cm,
rr/.style={circle,draw=ink,fill=paper,inner sep=2pt,minimum size=6mm},
cc/.style={rectangle,draw=accent,fill=pale,inner sep=2pt,minimum size=6mm}]
\node[rr] (r0) at (0,1) {$0$};
\node[cc] (c10) at (0,0) {$10$};
\node[rr] (r1) at (1,0) {$1$};
\node[cc] (c6) at (1,1) {$6$};
\node[rr] (r4) at (2,1) {$4$};
\node[cc] (c7) at (2,0) {$7$};
\node[rr] (r3) at (3,0) {$3$};
\node[cc] (c9) at (3,1) {$9$};
\draw[accent,very thick] (r0)--(c10)--(r1)--(c6)--(r0);
\draw[ink,thick] (c6)--(r4)--(c7)--(r3);
\draw[ink,thick] (r4)--(c9);
\draw[warm,dashed,thick] (c6)--(c7) (r4)--(r3);
\node[anchor=west,align=left,font=\small] at (3.36,.5) {Circles are rows.\\
Boxes are columns.\\Dashed pairs must be rich.\\The anchors are omitted.};
\end{tikzpicture}
\end{center}

Place $4,7,3,9$ in that order. First attach $4$ to $6$. Then
$7$ must meet $4$ and be rich to $6$, so use the edge just
placed. Now $3$ must meet $7$ and be rich to $4$, so use the
edge $4,7$ just placed. Finally attach $9$ to $4$. Each of the
two successive richness requirements thus uses a different
guard. Restore $11$ on $3,4$ and then $2$ on $6,7$ in the host.

\term{Triple.}
Start again and delete only column $9$, leaving the request on
$4,5$. Use $p=3$, $j=2$ and exchange shores. Write $c_0,c_1$
for the shared template columns and $b_{s,a}$ for private column
$a$ of block $s$, numbering from zero. The two fixed template
rows are $u,v$. In the order of surviving target labels use
\[
\begin{array}{c|cccccc}
 \text{row}&0&1&2&3&4&5\\ \hline
 \text{image}& b_{1,0}&b_{1,1}&b_{0,1}&c_1&c_0&b_{0,0}
\end{array}
\qquad
\begin{array}{c|ccccc}
 \text{column}&6&7&8&10&11\\ \hline
 \text{image}&u&z_0&z_1&v&z_2
\end{array}
\]
Indeed, the private images of rows $0,1$ meet $u,z_1,v$.
Those of $2,5$ meet $u,z_0$ and $z_0,v$ respectively. The
shared images of $3,4$ meet every displayed template row. The
pair $c_0,b_{0,0}$ lies in block zero and is rich, so column $9$
can return. The two tests together give the bound in
Theorem~\ref{m3:guardbound}.

\term{An inner matrix.}\label{m3:guard106}
For the \code{sample\_106} call the matrix is
\[\mathtt{10110/11001/11011/01111/00110}.\]
Delete $4$ for the guard, requesting richness of $7,8$.
Use anchors $3,5$, square rows $1,2$, square columns $6,9$
and order $8,0,7$. The edge from $0$ to $8$ guards the last
step. For the triple test keep all labels and use the same
template notation and parameters as above, preserving shores.
The row images are $(z_1,v,u,z_0,z_2)$ and the column images
are $(b_{1,0},b_{0,0},c_1,c_0,b_{0,1})$.
This certifies the matrix at the call. Its use in a larger graph
requires the corresponding outer transfer.

\par\smallskip
% End chapters/guard.tex
% Begin chapters/fan.tex
\chapter{Fans and disjoint squares}\label{m3:fan}

Start with a square on rows $y,z$ and columns $a,b$. Choose a
third row $x$ adjacent to $a,b$ and a third column $t$ adjacent
to $y,z$. This gives eight edges of a three by three rectangle.
The ninth edge $xt$ is optional. Which labels should we fix to
count repetitions of this configuration?

Fixing $x,y,t$ leaves a row and two columns free. Several such
extensions can give a fan, provided the columns of different
extensions have enough common neighbours. Fixing only $x,t$ leaves
a whole square free. We can now ask for vertex-disjoint squares.
In both arguments a reciprocal weight pays for the many ways in
which an extension can meet an earlier one.

\section{The two tests}

Let $F$ be the input graph. A weak reduction as in
Chapter~\ref{ch:marked} may delete a label of degree at most two
unless that label is an endpoint of a pending request. At degree
two put a request on the pair of neighbours. A request requires
a \emph{rich} pair, meaning at least $K$ common neighbours in the
host, where $K>|V(F)|$ is fixed. Other distinct pairs on a shore
are \emph{light}. A positive test maps the surviving labels
injectively into its template, preserving required edges and
mapping every requested pair to a prescribed rich pair. One
global exchange of shores is allowed.

\begin{definition}\label{m3:templates}
Fix an integer $s\ge2$. In each template labels with different
names or indices are distinct. The indices run from $0$ to $s-1$.
\begin{enumerate}
\item The \code{fan} template has roots $x,y,t$. For each $i$
take the two complete rectangles
\[
       \{x,y,z_i\}\times\{a_i,b_i\},\qquad
       \{y,z_i\}\times\{t,a_i,b_i\}.
\]
Require all three pairs in $\{x,y,z_i\}$ to be rich, and
\emph{every} pair of columns to be rich, including pairs from
different petals. There is no request on $z_i,z_j$ for $i\ne j$.
\item The \code{pack} template has roots $x,t$. For each $i$
take the same two rectangles with $y$ replaced by a private
row $y_i$. No pair is prescribed rich.
\end{enumerate}
\end{definition}

\begin{theorem}\label{m3:both}
A positive fan test gives $\ex(n,F)=O_F(n^{8/5})$.
A positive packing test gives $\ex(n,F)=O_F(n^{39/25})$.
Here the template size is fixed.
\end{theorem}

The historical tests use $2\le s\le6$. To prove the theorem
it suffices to force the indicated template. In the almost regular
host of Proposition~\ref{prop:regular}, restore the deleted labels
in reverse order using a fresh common neighbour, a fresh neighbour,
or any unused vertex on the required shore. Richness pays for every
two-neighbour insertion, including repeated requests on the same
pair. The minimum degree tends to infinity. Extra edges never
interfere. In particular a successful packing test cannot have a
pending pair when the injection is made.

\term{The common count.}
For either proposed edge exponent $1+\beta$, a failure of the
estimate supplies $F$-free bipartite hosts on at most $N$ vertices
with degrees in $[d,512d]$, at least $Nd/2$ edges, and
$d/N^\beta\to\infty$. Write $\mu=d^2/N$. For a pair $U=(u,v)$
of distinct vertices on one shore write $S_U$ for its common
neighbourhood and $h_U=h(u,v)=|S_U|$. The sums on either shore
over ordered distinct pairs satisfy
\begin{equation}\label{m3:square}
 \sum_U h_U\asymp Nd^2,\qquad
 J=\sum_U h_U(h_U-1)\gtrsim d^4,\qquad
 \sum_U h_U^2=O(J).
\end{equation}
The first sum counts wedges. Cauchy--Schwarz gives the lower
bound on the second moment and $Nd^2=o(d^4)$. The two counts
of $J$ agree since they count the same ordered squares.
Pairs with $h_U<c\mu$ account for at most $c^2 d^4$ squares on
each shore.

\section{The fan and its column pairs}

Write $c_U$ for the number of unordered light pairs in $S_U$.
On either shore
\begin{equation}\label{m3:light}
                        \sum_U c_U\le K^2 N^2 ,
\end{equation}
because a light pair can occur in fewer than $K^2$ such sets.
We assume the fan absent and first control triples of rows.

\begin{lemma}\label{m3:large}
For $X=(x,y)$ put $L_X=1+\lceil\sqrt{c_X}\rceil$. For a row
$z\notin\{x,y\}$ put $T_X(z)=|S_X\cap\Nbr(z)|$. There exists
a constant $C$ depending only on $K,s$ such that
\[
            \sum_X\ \sum_{z:\ T_X(z)\ge C L_X} T_X(z)^2=O(J).
\]
\end{lemma}
\begin{proof}
Fix $X$ and abbreviate $L=L_X$. Call a column in $S_X$ good
if it has at most $L$ light partners there. At most $2L$ columns
are exceptional, by summing the light degrees. Call $z$ large
at $X$ when $T_X(z)\ge CL$.

A good column $t$ meets fewer than $s$ large rows. Otherwise
use these rows as the $z_i$ and choose $a_i,b_i$ successively
in $S_X\cap\Nbr(z_i)$. Avoid the exceptional columns, $t$,
previous choices and all their light partners, including those of
$t$. At most $2L+(2s+1)(L+1)$ choices are forbidden at a step.
Taking $C$ larger than $4s+5$ and $K$ suffices. Within each row
triple the $T_X(z_i)$ common neighbours ensure richness of each
pair. This would realize the fan, with the permitted extra edge
$xt$.

At least half of every large neighbourhood consists of good
columns. Counting incidences with these columns gives
$\sum_{z\ {\rm large}} T_X(z)\le 2(s-1)h_X$.
Use $T_X(z)\le h_X$ and sum over $X$ by \eqref{m3:square}.
\end{proof}

\subsection{Choosing the denominator}

Consider the six labels $x,y,z,t,a,b$ from the opening square.
We count only records with all three row pairs rich and all three
column pairs rich, with $z$ not large at $X=(x,y)$, and with
\begin{equation}\label{m3:maximum}
                    p=h(a,b)\ge\max\{h(a,t),h(b,t)\}.
\end{equation}
Give each record weight $1/p$ and let $Q$ be the total weight.

\begin{lemma}\label{m3:lower}
These records satisfy $Q\gtrsim J\mu$.
\end{lemma}
\begin{proof}
Begin with $Y=(y,z)$, putting $M=h_Y$. Keep $M\ge c\mu$ and
$c_Y\le\epsilon M^2$. The lost square count is at most
$c^2d^4+K^2N^2/\epsilon$ by \eqref{m3:light}. For fixed small
$\epsilon,c$ this leaves $\Omega(J)$ squares.

In $S_Y$ at least a constant times $M^3$ triples of distinct
columns have all three pairs rich. Indeed at most $c_Y M$
unordered triples contain a light pair. In each remaining triple
choose a pair of maximum codegree, breaking ties by a fixed order.
Call it $a,b$ and call the other column $t$. Each pair allows at
most $M$ choices of $t$, so $\Omega(M^2)$ pairs allow
$\Omega(M)$ choices each. We have obtained $\Omega(J)$ groups
$(y,z,a,b)$ satisfying \eqref{m3:maximum} for all their retained
choices of $t$.

Now impose $p\ge c'\mu$ and require each of $y,z$ to have at
most $p/8$ light partners in $S_{(a,b)}$. The first restriction
costs at most $(c')^2d^4$ groups. For fixed $a,b$ at most
$16c_{(a,b)}/p$ rows violate the second restriction, costing
at most $32c_{(a,b)}$ groups when $p>0$. By \eqref{m3:light}
the total second loss is $O_K(N^2)$. Choose $c'$ sufficiently
small after the earlier constants. Each of the $\Omega(J)$
remaining groups admits $\Omega(p)$ fresh rows $x$ rich to
$y,z$. Also $y,z$ are rich since $M\ge c\mu$.

By Lemma~\ref{m3:large} only $O(J)$ tuples $(x,y,z,a,b)$ have
$z$ large at $(x,y)$, since $a,b$ belong to the triple
neighbourhood. Groups losing at least half their choices of
$x$ therefore number $O(J/\mu)$. In every surviving group the
choices of $x$ and $t$ are independent. They yield total weight
$\gtrsim pM/p\gtrsim\mu$, as claimed.
\end{proof}

\subsection{How much weight can one column block?}

Fix $X=(x,y)$ and $t$ and put $L=L_X$. A specified $z$ carries
$O(L^2)$ weight, since $a,b$ lie among fewer than $CL$ common
neighbours of $x,y,z$. A specified $a$ carries only $O(L)$ weight.
Indeed $z$ must meet $a,t$, giving at most $h(a,t)$ choices, then
$b$ has fewer than $CL$ choices, and \eqref{m3:maximum} bounds
the weight by $1/h(a,t)$ whenever such a record exists. The same
holds with $b$ specified. This is the reason for choosing the
maximum in \eqref{m3:maximum}.

Remove records with an exceptional $a$ or $b$, at total weight
$O(L^2)$ by the definition of good columns in
Lemma~\ref{m3:large}. From the remaining records take a maximal
family with distinct rows $z$, distinct private columns $a,b$
and no light pair among those columns. Its size is less than $s$,
since every record already requires richness to $t$. Here $t$
need only meet $y$ and the selected $z$'s. In particular we do
not require $t\in S_X$.

Every remaining record uses a selected $z$ or uses a selected
column or one of its light partners in $S_X$. These alternatives
involve $O_s(1)$ rows and $O_s(L)$ columns. The two weight
estimates bound the entire contribution at $X,t$ by $O(L^2)$.
There are $O(d)$ choices of $t$ at $y$. Thus, with
$P=\sum_X(1+c_X)$, the fan inequalities are
\[
            J\mu\lesssim Q\lesssim dP,\qquad P=O_K(N^2).
\]
By \eqref{m3:square} we obtain $d^5\lesssim N^3$, contradicting
$d/N^{3/5}\to\infty$. This proves the first assertion of
Theorem~\ref{m3:both}.

\begin{example}[A request across two petals]\label{m3:fanexample}
The matrix of \code{t55\_17\_012} is
\[
                   \mathtt{00011/01101/10110/11011/11111}.
\]
Number rows before columns starting at zero. Delete row $0$,
requesting richness of columns $8,9$. Put the surviving rows and
the five columns in their original orders on
\[
                 (z_0,z_1,x,y),\qquad(a_1,a_0,t,b_1,b_0).
\]
The rectangles of Definition~\ref{m3:templates} give exactly
the last four rows of the matrix. The pair to restore is
$b_1,b_0$. These columns belong to different petals, so richness
only within each petal would leave the first row unjustified.
The maximal family argument is what supplies this extra condition.
\end{example}

\section{A cover in each link}

For the rest of the chapter suppose the packing is absent.
For a row $x$ and a column $t$, let $L(x,t)$ be the bipartite
graph of host edges between
$\Nbr(t)\setminus\{x\}$ and $\Nbr(x)\setminus\{t\}$.
We use every opposite pair of roots, whether or not adjacent.
Each ordered square $(y,z\,;\,a,b)$ in this link gives a
six-label record. Put
\[
       W=\max\{h(x,y),h(x,z),h(t,a),h(t,b)\}.
\]
Each entry is at least two on a record. Write $Z(x,t)$ for the
sum of $W^{-2}$ over its ordered squares and $Z$ for the sum
over all roots.

\begin{lemma}\label{m3:cover}
One has $Z(x,t)=O_s(1)$ and hence $Z=O_s(N^2)$.
\end{lemma}
\begin{proof}
The vertices of a maximal family of disjoint squares in the link
form a set of at most $4(s-1)$ vertices meeting every square.
Classify each square by the positions and images in this cover.
There are boundedly many classes.

If the cover meets the square only at $y$, choose $a,b$ in
at most $h(x,y)^2$ ways. At most one uncovered $z$ is possible,
since two would form a square off the cover together with $a,b$.
If $y,z$ are both specified, the same bound on $a,b$ suffices.
For two specified vertices $y,a$ on opposite shores there are at most
$h(x,y)h(t,a)$ choices for $b,z$. Each bound cancels against
$W^{-2}$ in the corresponding class. Interchanging the shores
or the two positions on a shore covers the other cases.
\end{proof}

Exchanging the two roots and transposing the square leaves the
packing template and $W$ unchanged. Thus the same estimate holds
when naming the first root on either shore.

We first use the crude estimate $W=O(d)$. A positive fraction of
the $J$ central squares have $p=h(y,z)$ and $q=h(a,b)$ both
at least $c\mu$. Each has $(p-2)(q-2)\gtrsim\mu^2$ extensions
by $x,t$. Thus
\[
                 d^4\mu^2/d^2\lesssim Z\lesssim N^2,
                 \qquad d=O(N^{2/3}).
\]
This preliminary estimate will ensure enough choices of three
distinct neighbours in the next argument.

\section{Large codegrees on both shores}

Set $H=A\sqrt N\,d^{-1/4}$, where $A$ is a sufficiently large
fixed constant. The preliminary estimate gives $H\gtrsim A\sqrt d$.
For a vertex $y$ and a dyadic number $P$ let $B_y(P)$ count
vertices $z\ne y$ with $P\le h(y,z)<2P$.

\begin{lemma}\label{m3:tailstep}
Let $P\ge H/2$, $U\ge 2P$. Suppose each vertex on the shore
opposite $y$ has at most $\epsilon P^2/d$ partners of codegree
greater than $U$. For a sufficiently small fixed $\epsilon$,
\[
                        B_y(P)\le C d^2 U/P^3.
\]
\end{lemma}
\begin{proof}
All bounds are uniform in $A,P,U$ once $A$ is large.
Write $B=B_y(P)$ and assume $B>0$, so $P\le512d$. If
$BP\le 1024d$ the bound follows directly from $U\ge2P$.
Otherwise the $B$ vertices have at least $BP$ incidences into
$\Nbr(y)$. Denote the incidence counts there by $n_w$ and their
sum by $I$. For two distinct vertices $u,v$ among the $B$, write
$r_{uv}$ for their common degree with $y$. Then
\[
           \sum_{u\ne v} r_{uv}
            =\sum_w n_w(n_w-1)
            \ge I^2/(512d)-I
            \ge B^2P^2/(1024d).
\]
Restrict to $r=r_{uv}\ge \kappa P^2/d$ with
$\kappa=1/2048$. At least half the last lower bound remains.

Choose three distinct common neighbours $t,a,b$ of $y,u,v$.
After choosing $t$, exclude its partners of codegree greater
than $U$ when choosing $a,b$. With $\epsilon<\kappa/4$
and $A$ large, $r\gtrsim\kappa A^2$ and at least a constant
times $r^3$ ordered choices remain. These give a square on
$u,v,a,b$ in the link rooted at $y,t$. Its four codegrees
in the definition of $W$ are bounded by $U$.

By convexity over at most $B^2$ ordered pairs, the number $R$
of these records satisfies
\[
          R\gtrsim\sum_{r_{uv}\ge\kappa P^2/d}r_{uv}^3
          \gtrsim\frac{(B^2P^2/d)^3}{B^4}
          =\frac{B^2P^6}{d^3}.
\]
On the other hand $t\in\Nbr(y)$ has $O(d)$ choices, and
Lemma~\ref{m3:cover} allows only $O(U^2)$ such records per
root pair. Comparing and taking square roots gives the claim.
\end{proof}

\begin{lemma}\label{m3:tail}
The number of ordered squares with a diagonal of codegree greater
than $H$ is
\[
                  O_s\bigl(Nd^2\log d+Nd^{7/2}/H^2\bigr).
\]
\end{lemma}
\begin{proof}
First consider dyadic $P\ge H/2$ with $P\ge C_1 d^{3/4}$.
We show $B_y(P)\le 2Cd^2/P^2$ simultaneously on both shores,
descending from empty scales above $512d$. At scale $P$ we use
only estimates already proved at scales $2P,4P,\ldots$ on the
opposite shore. The larger scales give
at each vertex at most
\[
        \sum_{j\ge1}\frac{2Cd^2}{(2^jP)^2}
                   \le \epsilon P^2/d
\]
partners of codegree greater than $2P$ for $C_1$ large.
Apply Lemma~\ref{m3:tailstep} with $U=2P$.

For $H/2\le P<C_1 d^{3/4}$ use $U=C_2d^{3/2}/P$.
Take $C_2$ large enough that $U\ge2P$ and
$U/2\ge C_1d^{3/4}$. Every dyadic class meeting $(U,\infty)$
has left endpoint greater than $U/2$ and is covered by the first
estimate, since $U/2\ge P\ge H/2$. Summation gives
$O_s(d^2/U^2)$ partners per
vertex there, at most $\epsilon P^2/d$ by increasing $C_2$.
The lemma now gives $B_y(P)=O_s(d^{7/2}/P^4)$.

A class contributes at most $4P^2\sum_y B_y(P)$ squares with
this choice of diagonal. Sum both estimates over the relevant
classes on both shores. The first gives the logarithmic term,
the second a geometric sum dominated by its smallest scale.
\end{proof}

Here $d/N^{14/25}\to\infty$, so $Nd^2\log d=o(d^4)$.
The second term is $d^4/A^2$. Choose $A$ sufficiently large,
then $c>0$ sufficiently small and write $\ell=c\mu$. By
\eqref{m3:square} and Lemma~\ref{m3:tail}, the fraction of
ordered squares with either diagonal outside $[\ell,H]$ is
at most $10^{-5}$. In particular $\ell\le H$ and $\ell\to\infty$.

\section{Changing a corner of the square}

Choose an ordered central square uniformly. If $q=h(a,b)\ge3$,
choose $x$ uniformly from $S_{(a,b)}\setminus\{y,z\}$.
If $p=h(y,z)\ge3$, choose $t$ uniformly from
$S_{(y,z)}\setminus\{a,b\}$. Make the choices independently
given the square. Allow the failure of either extension when
its set is empty.

Conditional on $a,b$ with $q\ge3$, the triple $x,y,z$ is uniform
among distinct ordered rows in $S_{(a,b)}$. Replacing $y$ or $z$
by $x$ therefore gives a uniform square conditional on $q\ge3$.
In particular the probability that this replacement exists and
has a given property is at most the original probability of that
property. The same holds for either column replacement. These
four comparisons involve no independence among the replacement
squares. We have not restricted the sampling law to squares
whose diagonals lie in $[\ell,H]$. Such a restriction could destroy
the symmetry used next.

\begin{lemma}\label{m3:exchange}
With probability bounded below by a positive constant, both
extensions exist, $p,q\in[\ell,H]$, and
\[
                            \frac{pq}{W^2}\ge\frac{\ell}{H}.
\]
\end{lemma}
\begin{proof}
Call a value high if it is at least $\sqrt{\ell H}$.
\begin{enumerate}
\item If both $p,q$ are high with probability at least $10^{-3}$,
exclude out-of-range originals and any existing out-of-range
replacement, at total cost at most $5\cdot10^{-5}$. Then
$pq\ge\ell H$ and $W\le H$.
\item Otherwise suppose the probability that $p$ alone is high
is at least $1/20$. Intersect this event with $q\ge3$, losing
at most $10^{-5}$. By symmetry of the ordered triple $x,y,z$,
at least a third of the resulting probability remains if we
require $p$ to be maximal among
$h(y,z),h(x,y),h(x,z)$. Indeed, conditional on $a,b$ and the
unordered triple, whenever any of the three values is high a
maximum occupies the original position with probability at
least $1/3$.

If $h(t,a)$ or $h(t,b)$ is high, a column replacement has two
high diagonals, costing at most $2\cdot10^{-3}$ in total.
Also discard out-of-range originals. A positive probability
remains with $W\le p$ and $q/p\ge\ell/H$. The case in which
$q$ alone is often high follows by exchanging the shores.
\item In the remaining case each marginal is high with probability
at most $0.051$. Exclude out-of-range originals and high values
among the four changed diagonals. The loss is at most
$10^{-5}+4\cdot0.051$. Now $W^2\le\ell H$ and $pq\ge\ell^2$.
\end{enumerate}
In all three cases the original diagonals in range guarantee
both extensions for large $N$.
\end{proof}

Every record has a unique ordered central square. Conditional on
that square it is sampled with probability $1/((p-2)(q-2))$ when
both extensions exist. Consequently
\[
 Z=J\,\EE\left[\frac{(p-2)(q-2)}{W^2}
                     \one_{\{\text{both extensions exist}\}}\right],
\]
where the integrand is defined to be zero on a failure. On the
event of Lemma~\ref{m3:exchange} the numerator is at least $pq/4$.
Combining with the cover estimate gives the two packing inequalities
\[
                   J\mu\lesssim N^2 H,\qquad H^4 d=A^4N^2.
\]
Hence $d^6\lesssim N^3H$ and $d^{25}\lesssim N^{14}$.
This contradicts $d/N^{14/25}\to\infty$, proving the second
assertion of Theorem~\ref{m3:both}. The logarithm in the
codegree estimate has already been absorbed by a strictly smaller
power, so no logarithmic factor is needed at the endpoint.

The row $H^4d\lesssim N^2$ in the recorded calculation
records an exponent inequality. Its multiplicative constant here
is $A^4$, fixed before taking the host size to infinity. The
preliminary bound $d=O(N^{2/3})$ used to choose $A$ follows from
the cover alone.

\section{The sixteen final tests}

All sixteen tests here have $s=2$ and act on the original matrix.
There are nine distinct ordered matrices in the thirteen fan cases.
The table gives the images of surviving rows and columns in order.
Number all labels from zero, rows first. An entry $0$ in the
deletion column removes the first row and requests richness of
the last two columns. The entry $5$ removes the first column and
requests richness of the last two rows. The dash means no deletion.

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcll@{}}
\toprule
Key & Input & Delete & Rows & Columns\\
\midrule
\code{t55\_17\_012} & \code{00011/01101/10110/11011/11111} & $0$ & $z_0z_1xy$ & $a_1a_0tb_1b_0$\\
\code{t55\_16\_064} & \code{00011/01101/10110/11011/11101} & $0$ & $z_0z_1xy$ & $b_1a_0ta_1b_0$\\
\code{t55\_17\_005} & \code{00011/00111/11001/11110/11111} & $0$ & $z_0z_1xy$ & $b_1a_1a_0b_0t$\\
\code{t55\_16\_044} & \code{00011/00111/11001/11110/11110} & $0$ & $z_0z_1xy$ & $b_1a_1a_0b_0t$\\
\code{t55\_17\_006} & \code{00011/00111/11011/11100/11111} & $0$ & $z_0xz_1y$ & $b_1a_1tb_0a_0$\\
\code{t55\_16\_045} & \code{00011/00111/11011/11011/11100} & $0$ & $z_0xyz_1$ & $b_1a_1tb_0a_0$\\
\code{g55\_16\_02} & \code{00011/01101/01110/11101/11110} & $5$ & $ta_1a_0b_1b_0$ & $xyz_0z_1$\\
\code{g45\_14\_23} & \code{00111/11001/11110/11110} & -- & $z_0z_1xy$ & $b_1a_1b_0a_0t$\\
\code{g45\_15\_03} & \code{00111/11001/11110/11111} & -- & $z_0z_1xy$ & $b_1a_1b_0a_0t$\\
\bottomrule
\end{tabular*}
\end{center}

The images in every requested pair are columns of the fan.
In particular \code{g55\_16\_02} exchanges the shores. The second,
third, eighth and ninth rows of the table also give the maps for
\code{h092\_derive\_t55\_16\_064}, \code{h093\_joint110\_F1},
\code{h172\_discovery\_g45\_14\_23} and
\code{h090\_derive\_g45\_15\_03}, respectively.

\begin{example}[Two squares in one link]\label{m3:packexample}
For \code{t55\_16\_072} and \code{h105\_force120\_t55\_16\_072}
the common input is
\[
                      \mathtt{00111/00111/11001/11001/11110}.
\]
Read its rows as $(z_0,y_0,z_1,y_1,x)$ and columns as
$(b_1,a_1,b_0,a_0,t)$. The first two rows and the next two
rows give disjoint squares in $L(x,t)$. The last row and last
column supply exactly the root incidences. Exchanging the first
and second pairs of columns gives the third packing input,
\code{h049\_local\_TwoSquares}. No deletion is needed in any of
the three cases.
\end{example}

These certificates establish the stated upper bounds on all
sixteen inputs. They leave their sharpness open.
% End chapters/fan.tex
\partline{VI\enspace Verification}
% Begin chapters/register.tex
\chapter{Reading a proof backwards}\label{ch:register}

A printed number raises three different questions. Does the conclusion hold for this particular matrix? Does the lemma in the recorded proof hold uniformly for every admissible input? Does the checker enforce all of that lemma's hypotheses? A different proof can settle the first question and leave the other two unanswered.

\section{The frozen rules}
The following index covers all names in the size-based review policy \code{A1}. The first six rows account for the 22 admitted names. The final name imports historical proofs. Within a chapter look for the mathematical operation, since several operations can share one proof.

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Chapters & Identifiers & A1 treatment\\\midrule
1, 3 & \code{trivial}, \code{forest}, \code{star}, \code{components}, \code{relabel} & admitted\\
4, 5 & \code{theta}, \code{link}, \code{compose}, \code{glue} & admitted\\
5 & \code{drc}, \code{growth}, \code{power}, \code{rootpath} & admitted\\
6, 7 & \code{joint}, \code{local} & admitted\\
8 & \code{moment}, \code{shadow}, \code{generator}, \code{asymmetric} & admitted\\
9 & \code{collision}, \code{multi}, \code{book} & admitted\\
10--18, 22--24 & \code{diagram} and selected imported premises & held\\
\bottomrule
\end{tabularx}
\end{center}

Admission is conditional on successful replay and the recursive checks. A1 checks every retained improvement and every child that it requires. An independent earlier improvement can be omitted when rebuilding the history. A premise of a retained step cannot be omitted. The policy also holds legacy formats outside the size-based schema.

\term{What went wrong in the earlier release?} A missing stage witness could pass an old check for a local proof. On $K_{4,4}$ this allowed a spurious value $17/11$, below the elementary lower bound $8/5$ from Chapter~\ref{ch:logic}. The A1 guard rejects the missing witness. A useful regression test must reach the relevant branch and fail on the missing proof obligation. Testing an unrelated malformed matrix would tell us little about this repair.

\section{A dependency census}

The primary corpus contains 1,575 records at archive budget $B=100$. These are benchmark keys, including repetitions. Traversing the outer size-based proof steps gives 4,126 nodes. The A1 register accepts 1,340 complete records and holds 235, corresponding to 206 distinct ordered matrices. All 235 have a weaker retained bound. In 200 records a held rule occurs at the top level and in 35 it is nested. Checking just the name of the winning method misses these nested premises.

For this census retain the final improvement with all its premises and, inside a unified tree, its final improving root with all its children. This measures what one would have to prove for the last bound alone. It leaves the original A1 history untouched.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Imported adapter & All improvements & Final deductions\\\midrule
\code{tree} &204&189\\
\code{projection} &31&31\\
\code{early} &14&14\\
\code{mid} &3&3\\\midrule
Total calls &252&237\\
\bottomrule
\end{tabular}
\end{center}

Two records each have two final imports. The 189 final tree roots have six further child nodes. The root labels are \code{marks} (96), \code{expand} (39), \code{keys} (35), \code{roots} (11), \code{lift} (4), \code{arcs} (2), \code{join} (1) and \code{rim} (1). The children contribute three \code{marks} and one each of \code{expand}, \code{keys} and \code{core}. A list proof in Chapter~\ref{ch:marked} covers only its indicated tests. The same rule name can dispatch to another theorem.

\term{A different population.} The independent review of \code{joint} and \code{local} traverses a larger historical corpus. It encountered 730 and 8,523 occurrences respectively, or 99 and 858 distinct matrix--step pairs. All 4,360 and 14,519 deliberately invalid controls were rejected. In the primary corpus alone there are 12 and 427 occurrences. Counting each call at its own input prevents a step on a small part of a proof from being misreported as a conclusion on the full graph.

\section{Returning to F34}\label{reg:f34}
The original matrix is
\[
 \mathtt{1111100/1100101/0101100/1000011/1110011/1110100/1011101}.
\]
The recorded improvements have values $7/4,12/7,17/10,27/16$ at orders $5,6,8,12$. Follow the last step. A two-anchor lift uses a gluing step. The two children claim $17/11$ and $3/2$. The first is a historical import whose input is
\[
             \mathtt{11110/10011/10110/11001/11010}.
\]
The final operation in that import is a two-arm \code{keys} test in tip mode. Above the degree threshold $1/2$ the recorded counting row, up to subpolynomial factors, is
\[
                       N^{-3}d^{10}\le N^3d^{-1}.
\]
Assuming the row, $d^{11}\le N^6$ on the exponent scale and the child exponent is at most $1+6/11=17/11$. Taking the maximum at the gluing step and applying $T(a)=1+1/(3-a)$ gives
\[
                  T(\max\{17/11,3/2\})=27/16 .
\]
The preceding derivation uses a \code{local} child of value $11/7$ and a star bound of $3/2$, giving $T(11/7)=17/10$. The gap is $1/80$.

The exponent $17/11$ also appears in Theorem~\ref{mk:main}. To use that theorem here one would need actual list and return or triple embeddings for this matrix. Equality of two numerical rows supplies no such evidence. The implication needed here follows from Lemma~\ref{kp:tipmass}, the list and matching tests, and the actual injections in Section~\ref{kp:f34}. Together they prove a constant-factor upper bound by Corollary~\ref{kp:outer}. We have kept the two derivations separate because the lists used in the two arguments have different hypotheses.
\par\smallskip

\section{The 54 equality records}\label{reg:54}
Originally 646 records carried equality. The A1 filter retained 592. All 54 differences concern the value $3/2$. The filtered upper values on those records were $11/7$ in 32 cases, $14/9$ in 15, $8/5$ in four, $17/11$ in two and $5/3$ in one.

\begin{theorem}[Finite case register]\label{reg:cases}
For every matrix in the two lists below, representing 54 keys, 49 distinct ordered matrices and 46 graphs up to ordinary isomorphism,
\[
                         \ex(n,F)=\Theta_F(n^{3/2}).
\]
\end{theorem}
\begin{proof}
The list includes two rows and two columns witnessing a square in each matrix. The lower bound therefore follows from Theorem~\ref{target:square}. For the upper bounds partition the keys into the following disjoint classes.
\begin{enumerate}
\item The 37 expansion cases use Theorem~\ref{exd:overlap}. Twenty-five applications are direct, eleven attach a square and one joins two expansions. The finite tests check the extra edge, if any, and the endpoint interchange on the piece used for the attachment.
\item The eleven forest cases use Proposition~\ref{rt:prop:eleven}, including the two specified square attachments.
\item The three matching cases use Corollary~\ref{match:examples}.
\item The additional square witness for \code{sample\_077} is given after Proposition~\ref{exd:base}. It uses the transpose and then the single-copy case of Theorem~\ref{exd:overlap}.
\item The two hub cases use Theorem~\ref{rt:thm:hubs} with parameters $(1,2,2)$ and $(2,1,1)$.
\end{enumerate}
The archived checks verify the finite hypotheses and that the keys form exactly the claimed partition. The upper bounds apply to the original matrices, including the private labels of any attached pieces.
\end{proof}

\term{Scope.} This is a computer-assisted argument for a finite list. In particular the last three keys in the last two classes have separate proofs that bypass the full historical dispatchers. The count of exact records in the unmodified A1 release remains 592. The other 181 held records did not lose an exact value under the filter. This says nothing by itself about their upper bounds.

\section{One graph with four names}
Consider \code{g44\_11\_06}. This is the graph for which the stationary walk in Chapter~\ref{ch:local} produced $11/7$. The difference between this bound and $3/2$ is $1/14$. One can locate the saving without comparing search times or implementation details.

In the local proof the final demand joins the two ends of a four-edge path. For a length-three suffix one controls each possible bad endpoint separately. There may be $B=(N/d)\log N$ of them. The inequality $D^3\lesssim B$ for the link degree $D$ is precisely where that cost enters. Using $D\gtrsim d^2/(N\log^4 N)$ leads to $d^7\lesssim N^4\log^{13}N$. At the $11/7$ endpoint use Lemma~\ref{pr:projclean} with level-zero marks and $\rho\le3$. Proposition~\ref{pr:uniform} for $C_6$ gives the same $D^3\lesssim B$, now yielding $d^7\lesssim N^4$.

In the expansion proof in Chapter~\ref{exd:chapter} choose a single extension of every surviving square. Keep only the two new positions as roots. There are at most $N^2$ root pairs. Each fibre is bounded by a constant because the eight listed colourings cover all fifteen proper overlap sets. Thus
\[
                d^4\lesssim J+Nd^2\lesssim N^2+Nd^2 .
\]
Writing $z=d^2/N$ gives $z^2\lesssim1+z$ and therefore $d=O(\sqrt N)$. The saving comes from bounding the entire fibre at once. The upper and lower estimates now agree.

\term{The four keys.} The first two matrices below become the third by a permutation of the columns in the first case and of both shores internally in the second.
\[
\begin{array}{r@{\qquad}l}
 \mathtt{1100/1011/1011/0111} & (0,1,2,3,7,6,4,5)\\
 \mathtt{0111/1011/1011/1100} & (3,1,2,0,7,6,4,5)\\
 \mathtt{0011/1101/1101/1110} & (0,1,2,3,4,5,6,7)
\end{array}
\]
The right column gives the image of each label in order. The keys are \code{h031\_local\_r3dde}, \code{h132\_screen\_bounded\_face} and \code{g44\_11\_06}. A fourth key, \code{h171\_discovery\_g44\_11\_06}, already has the third matrix. These are four records of just one extremal problem.

\term{How to read the lists.} A tuple $(a,b,c,d)$ means the four entries between row labels $a,b$ and column labels $c,d$ are ones. Labels are global and start at zero. The equivalence test ignores the names of the two shores. It refines vertex colours by neighbour-colour multisets, then examines every remaining compatible bijection until it finds one or exhausts all choices. Every displayed identification in the case register includes a map checked on the full adjacency sets.

\clearpage
\section*{Case register \enspace 1--27}
\noindent\small The matrix, archived signature, vertex map and checker for each key are in the case register. All rows have exponent $3/2$.
\begin{center}
\small\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrlc@{}}
\toprule
Key & Chapter & Upper bound argument & Square\\\midrule
\code{extra57\_002} & 11 & rich matching & $(0,1,5,9)$\\
\code{h166\_distinct\_cap} & 11 & rich matching & $(0,1,5,6)$\\
\code{t55\_14\_082} & 11 & rich matching & $(0,1,8,9)$\\
\code{sample\_077} & 12 & new square witness & $(0,1,7,8)$\\
\code{R03-R02} & 12 & square expansion & $(0,1,9,13)$\\
\code{extra57\_015} & 12 & square expansion & $(0,3,7,9)$\\
\code{extra57\_019} & 12 & square expansion & $(0,2,5,7)$\\
\code{g44\_11\_06} & 12 & square expansion & $(1,2,4,5)$\\
\code{g45\_13\_16} & 12 & square expansion & $(1,2,5,6)$\\
\code{g45\_13\_17} & 12 & square expansion & $(1,2,5,6)$\\
\code{g45\_13\_21} & 12 & square expansion & $(0,1,6,7)$\\
\code{h031\_local\_r3dde} & 12 & square expansion & $(1,2,4,6)$\\
\code{h096\_joint110\_t55\_14\_068} & 12 & square expansion & $(1,4,7,9)$\\
\code{h097\_joint110\_t55\_15\_073} & 12 & square expansion & $(0,1,8,9)$\\
\code{h102\_cross130\_t55\_14\_083} & 12 & square expansion & $(0,1,8,9)$\\
\code{h132\_screen\_bounded\_face} & 12 & square expansion & $(0,1,6,7)$\\
\code{h168\_distinct\_path} & 12 & square expansion & $(0,1,5,6)$\\
\code{h171\_discovery\_g44\_11\_06} & 12 & square expansion & $(1,2,4,5)$\\
\code{h173\_discovery\_t55\_14\_065} & 12 & square expansion & $(2,3,5,6)$\\
\code{sample\_034} & 12 & square expansion & $(0,5,7,8)$\\
\code{sample\_052} & 12 & square expansion & $(0,2,6,9)$\\
\code{sample\_087} & 12 & square expansion & $(1,2,8,9)$\\
\code{sample\_096} & 12 & square expansion & $(1,2,7,8)$\\
\code{t55\_13\_048} & 12 & square expansion & $(2,3,5,6)$\\
\code{t55\_13\_049} & 12 & square expansion & $(2,3,5,6)$\\
\code{t55\_13\_053} & 12 & square expansion & $(2,3,5,7)$\\
\code{t55\_14\_065} & 12 & square expansion & $(2,3,5,6)$\\
\bottomrule
\end{tabular*}
\end{center}
\normalsize

\clearpage
\section*{Case register \enspace 28--54}
\noindent\small The matrix, archived signature, vertex map and checker for each key are in the case register. All rows have exponent $3/2$.
\begin{center}
\small\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrlc@{}}
\toprule
Key & Chapter & Upper bound argument & Square\\\midrule
\code{t55\_14\_066} & 12 & square expansion & $(1,4,7,9)$\\
\code{t55\_14\_068} & 12 & square expansion & $(1,4,7,9)$\\
\code{t55\_14\_083} & 12 & square expansion & $(0,1,8,9)$\\
\code{t55\_14\_086} & 12 & square expansion & $(0,4,8,9)$\\
\code{t55\_14\_087} & 12 & square expansion & $(1,4,6,7)$\\
\code{t55\_15\_014} & 12 & square expansion & $(0,1,8,9)$\\
\code{t55\_15\_015} & 12 & square expansion & $(0,1,8,9)$\\
\code{t55\_15\_027} & 12 & square expansion & $(0,2,8,9)$\\
\code{t55\_15\_037} & 12 & square expansion & $(0,3,8,9)$\\
\code{t55\_15\_053} & 12 & square expansion & $(1,3,7,9)$\\
\code{t55\_15\_057} & 12 & square expansion & $(0,1,8,9)$\\
\code{t55\_15\_073} & 12 & square expansion & $(0,1,8,9)$\\
\code{t55\_15\_082} & 12 & square expansion & $(0,3,8,9)$\\
\code{t55\_15\_085} & 12 & square expansion & $(0,3,8,9)$\\
\code{h169\_weighted\_base} & 13 & two hubs & $(0,1,7,8)$\\
\code{h170\_weighted\_two} & 13 & two hubs & $(0,1,6,7)$\\
\code{R02-C09} & 13 & weighted forest & $(0,3,8,9)$\\
\code{R04-C02} & 13 & weighted forest & $(0,1,8,9)$\\
\code{extra57\_020} & 13 & weighted forest & $(0,3,6,8)$\\
\code{extra57\_025} & 13 & weighted forest & $(0,1,7,10)$\\
\code{extra57\_032} & 13 & weighted forest & $(0,1,5,6)$\\
\code{h165\_partial\_wide} & 13 & weighted forest & $(0,1,5,7)$\\
\code{sample\_033} & 13 & weighted forest & $(0,1,8,10)$\\
\code{sample\_057} & 13 & weighted forest & $(1,3,6,7)$\\
\code{t55\_14\_069} & 13 & weighted forest & $(0,3,8,9)$\\
\code{t55\_14\_070} & 13 & weighted forest & $(2,3,5,6)$\\
\code{t55\_14\_088} & 13 & weighted forest & $(0,3,8,9)$\\
\bottomrule
\end{tabular*}
\end{center}
\normalsize
% End chapters/register.tex
% Begin chapters/kpaudit.tex
\chapter{Testing the last deduction}\label{kp:audit}

There are two different ways to lose a hypothesis while reading a proof
backwards. A bounded list may depend on a root that the reader has
already forgotten. A numerical bound may refer to a smaller graph than
the one at the top of the page. We examine one instance of each before
giving the list of results.

\section{What does a conditional instruction cost?}

Fix a family $\mathcal R$ of labelled tuples. For disjoint coordinate
sets $I,J$ let $c_{\mathcal R}(J\mid I)$ be the maximum, over
realized values of $I$, of the number of \emph{distinct} possible
values of $J$. Ignore an empty family. For $I\subseteq I'$ disjoint
from $J$,
\[
 c_{\mathcal R}(J\mid I')\le c_{\mathcal R}(J\mid I)
 \le c_{\mathcal R}(I'\setminus I\mid I)\,c_{\mathcal R}(J\mid I').
\]
The first inequality restricts a fibre. For the second, cover the
larger fibre by the fibres over its refinements. Overlaps only help.
Iterating this argument gives the product of the costs in a
reconstruction order. It bounds the number of tuples if all their
coordinates have been exposed. An extra weight still has to be paid
on each tuple, and further witnesses require a separate multiplicity
bound.

\term{The cost of forgetting one root.}
In the switched row test of Chapter~\ref{kp:projadapter}, relabel
$D,E,j$ as $P,Q,k$. The test gives
\[
                   c_{\mathcal R}(k\mid X,P,Q,C)=O_F(1).
\]
Deleting $X$ can cost as much as the number of its possible images.
For a simple illustration fix $P,Q,C$ and take just the tuples
$(X_s,P,Q,C,k_s)$, $1\le s\le m$, with all $2m$ moving labels
distinct. The conditional costs with and without $X$ are $1$ and
$m$. This is a counterexample to a formal inference on relations.
It makes no claim that these tuples pass the graph tests. To save
the factor one must prove a stronger statement about the graph, as
in the separate unswitched argument of Chapter~\ref{kp:fork}.

The switched instruction occurs in the first paired order for
\code{sample\_085} and \code{sample\_114}. First expose $X,D,P$,
then $i,Q,E,j,C$, and finally $k$ from $X,P,Q,C$. The light
pairs $DQ,PE$ pay for $Q,E$ by cleaning. The local test on $Pj$
bounds $j$ given $X,P$, then $C$ given $X,P,j$. The successive
costs, including the final weight, give
\[
 W\lesssim N^2\cdot 1\cdot (N/d)^2\cdot (N/h)\cdot 1\cdot 1
                 \cdot h^{-1}=N^5/(d^2h^2).
\]
This is an additional order beyond the two used in
Chapter~\ref{kp:projadapter}. In each occurrence deleting $X$
from the last instruction is rejected both by the independent
check and by A1 replay.
\par\smallskip

\clearpage
\section{When the input changes}

Write $G[M]$ for the bipartite graph with ordered matrix $M$.
Consider \code{extra57\_021}. Number rows $0,\ldots,4$ and columns
$5,\ldots,11$. The two matrices used in its proof are
\[
 M=\begin{pmatrix}
 0&0&0&1&1&0&0\\
 1&1&0&\color{warm}0&1&1&0\\
 1&1&0&0&0&1&1\\
 1&0&1&0&0&0&1\\
 0&1&1&1&0&1&1
 \end{pmatrix},
 \qquad
 M'=\begin{pmatrix}
 1&1&0&\color{accent}1&1&0\\
 1&1&0&0&1&1\\
 1&0&1&0&0&1\\
 0&1&1&1&1&1
 \end{pmatrix}.
\]
First fill the missing edge $1,8$. The square on rows $0,1$ and
columns $8,9$ meets the remaining graph exactly on that edge.
Deleting row $0$ and column $9$ now gives $M'$. The last part of
Chapter~\ref{kp:projadapter} applies to $M'$ and yields
$d^{29}\lesssim N^{16}\log^3 N$ in the relevant range. Its conclusion
is $U_{45/29}(G[M'])$. A square admits both orientations at exponent
$3/2$. Proposition~\ref{tr:join} and inclusion therefore give
\[
 \alpha(G[M])\le \alpha(G[M]+(1,8))
     \le\max\{45/29,3/2\}=45/29.
\]
This argument uses no claim that the weighted tests hold on $M$.
Nor can one drop the logarithm in the displayed degree estimate
merely by taking an exponent. Section~\ref{kp:sum} returns to the
finite counts and removes the loss by summing over the scales.

\subsection{The other seven changes of matrix}
Six of the seven gluing steps in the register have a square for the
other piece. In \code{R09-R01} the second piece instead has an
expansion proof at $3/2$. In its own order of labels
\[
 (5,0,1,6,15,11,14,9)
\]
the permutation $(0\,7)(1\,5)(2\,6)(3\,4)$ preserves the edge set
and reverses the common edge. This supplies the prescribed
orientation by Remark~\ref{tr:direction}. A filled edge is used in
\code{sample\_070}, \code{extra57\_021} and \code{R09-R01} only.

The other operation is a plain two-anchor lift. Both residual graphs
are connected. Neither proof postpones a vertex. In \code{F32} the
input to the lift comes from a fork. In \code{F34} it comes from a
two-tip argument followed by gluing. Proposition~\ref{tr:lift}
gives $1+1/(3-17/11)=27/16$ for each. The direct argument for
\code{F34} in Corollary~\ref{kp:outer} also keeps the constant factor.
\par\smallskip
\clearpage
\section{The finite conclusions}

\begin{theorem}[Upper bounds on the original inputs]\label{kp:cases}
For every one of the 67 records in the two lists below,
$\alpha(F)\le b$, where $F$ is the graph of the original input
and $b$ is given in the column headed \emph{Input}. These are 60
different ordered matrices. Each bound is strictly below the value
retained by A1 on that record.
\end{theorem}

\begin{proof}
We use the primary archive identified in Chapter~\ref{ch:register}.
The following inventory counts occurrences. The last four columns
count finite assignments or injections, reconstruction orders,
individual instructions and systems of multipliers, respectively.
A repeated occurrence contributes again. We omit auxiliary witnesses
for the outer gluing steps from these counts.
\begin{center}\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Argument & All & Final & Maps & Orders & Steps & Systems\\ \midrule
Two tips &46&25&92&46&276&46\\
Three tips, exclusion &1&1&1&0&0&1\\
Fork &11&10&188&49&278&27\\ \midrule
Transfer &14&14&28&0&0&14\\
Partners &13&13&130&0&0&26\\
Weight &4&4&78&17&104&10\\ \midrule
Total &89&67&517&112&658&124\\
\bottomrule
\end{tabular*}
\end{center}

For the first two rows, check distinct columns, row capacities and
every incidence in the designated tip tests. In the first row this
gives the list and matching conditions of Chapter~\ref{kp:tips}.
Each six-step order has the hypotheses of Theorem~\ref{kp:order}.
The three-tip test rules out the base configuration outright.

For a fork, form the finite patterns, including private neighbours
of rich pairs. Check each proposed injection before using the
corresponding cutoff. In each surviving case multiply the available
costs, including the weight. A negligible case must have a strict
loss in the polynomial range in question. Otherwise use the common
threshold and the indicated nonnegative combination of the bounds.
Theorem~\ref{kp:mass} ensures that at least one case accounts for
enough mass. Taking the maximum over the surviving cases gives
the stated leaf bound. The same procedure for the weighted records
of Chapter~\ref{kp:projadapter} uses the switched hypotheses. The
two choices of the threshold exponent there are $0$ and $1/3$.

\clearpage
For transfer, rebuild the demands, distances and cores. The twelve
six-cycles and one $\Theta(3,3,3)$ give $8/5$. The tree argument
for \code{extra57\_044} uses $\Theta(2,4,4)$ and gives $11/7$.
Theorem~\ref{pr:fourteen} gives constant factors. The 28 historical
fan embeddings are checked separately. For partners, all
ten injections with $t=2$ are present for each of the 13 inputs.
Theorem~\ref{pr:partners} suffices. In particular, the inequality
$d^{12}\lesssim N^3d^7$ already implies $d^5\lesssim N^3$.
No intermediate ceiling of $21/13$ or auxiliary moment inequality
is required. The two loss terms are checked separately.

For an independent check, the verifier reconstructs the
patterns from their definitions, verifies images against incidences
and checks the required eliminations over the rationals. It reads
the matrices and evidence from the frozen archive. The accompanying
CSV register is used for comparison after the calculation.

For 59 final occurrences the leaf matrix is already the original one.
For the other eight, apply the preceding section. For each gluing
check coverage of the edges, the exact intersection and reversal.
For the two lifts check the residual matrix and connectivity.
Comparing the resulting fractions with the retained ones proves
the last assertion.
\end{proof}

\section{Coverage after the first two registers}

There are 89 occurrences in 86 records. Exactly 22 occurrences
belong to earlier improvements in 19 records. We checked their
inner statements, leaving the outer result blank. The remaining
67 are on final derivations. Their intersection with the 54 records
of Theorem~\ref{reg:cases} consists only of \code{sample\_077}.
Consequently the two registers give arguments for the final values
of $54+67-1=120$ of the 235 records held by A1. The other 115
lie outside these two lists. This subtraction gives no information
about the truth of their claims.

Among these 115 inputs, 93 have a final \code{tree.marks} import.
Its scopes are \code{list\_return} in 39 cases, \code{list\_triple} in 24,
\code{guard\_triple} in 14, \code{fan} in 13 and \code{pack} in three.
Chapter~\ref{m3:audit} treats all 93, including the steps
from each inner estimate to the original graph.

\term{What was tested?}
The finite checker rejects 1,734 altered inputs to \code{keys}
and 792 to \code{projection}. They include collapsed images, a
missing alternative, a wrong price, a negative multiplier, a
missing root and the use of a ceiling without the necessary cuts.
These are tests of the book's checker. They do not establish
that every malformed input will be rejected by every implementation.
In particular we draw no conclusion about an unused dispatch option
or a redundant intermediate inequality. The A1 policy is
unchanged.

\par\smallskip
% REGISTER START
\clearpage
\section{The 36 final uses of keys}
The leaf is the inner target. Input is the exponent obtained for the original graph. A1 is the value retained in the frozen review. A dash means the matrix was unchanged. An asterisk marks a filled edge.
\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrlrr@{}}
\toprule
Record & Argument & Leaf & Outer step & Input & A1\\ \midrule
\code{F34} & two tips & $17/11$ & glue, lift & $\mathbf{27/16}$ & $17/10$\\
\code{R02-R09} & two tips & $17/11$ & glue & $\mathbf{17/11}$ & $11/7$\\
\code{extra57\_028} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{extra57\_059} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h108\_critical140\_t55\_16\_010} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{h115\_critical140\_t55\_16\_050} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{sample\_070} & two tips & $17/11$ & glue* & $\mathbf{17/11}$ & $11/7$\\
\code{sample\_135} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_031} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_039} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_049} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_050} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_054} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_086} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_006} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_010} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{t55\_16\_015} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_017} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_022} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_024} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_025} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_029} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_047} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_049} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_050} & two tips & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\midrule
\code{sample\_077} & three tips & $3/2$ & -- & $\mathbf{3/2}$ & $11/7$\\
\midrule
\code{F32} & fork & $17/11$ & lift & $\mathbf{27/16}$ & $12/7$\\
\code{g45\_14\_22} & fork & $45/29$ & -- & $\mathbf{45/29}$ & $8/5$\\
\code{h111\_conflict150\_t55\_16\_059} & fork & $45/29$ & -- & $\mathbf{45/29}$ & $8/5$\\
\code{sample\_120} & fork & $45/29$ & glue & $\mathbf{45/29}$ & $8/5$\\
\code{t55\_14\_090} & fork & $17/11$ & -- & $\mathbf{17/11}$ & $14/9$\\
\code{t55\_15\_092} & fork & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_15\_093} & fork & $45/29$ & -- & $\mathbf{45/29}$ & $8/5$\\
\code{t55\_16\_035} & fork & $45/29$ & -- & $\mathbf{45/29}$ & $8/5$\\
\code{t55\_16\_036} & fork & $45/29$ & -- & $\mathbf{45/29}$ & $8/5$\\
\code{t55\_16\_059} & fork & $45/29$ & -- & $\mathbf{45/29}$ & $8/5$\\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\section{The 31 final uses of projection}
The partner rows use the ten embeddings of Theorem~\ref{pr:partners}. The weight rows keep both orders in the same bucket whenever two bounds are combined. The asterisk has the same meaning as above.
\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrlrr@{}}
\toprule
Record & Argument & Leaf & Outer step & Input & A1\\ \midrule
\code{F36} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{extra57\_044} & transfer & $11/7$ & -- & $\mathbf{11/7}$ & $8/5$\\
\code{extra57\_065} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{extra57\_066} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{h119\_conflict150\_t55\_17\_013} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_103} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_137} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_141} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_147} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_174} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_177} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_184} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_013} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_017} & transfer & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\midrule
\code{R09-R01} & partners & $8/5$ & glue* & $\mathbf{8/5}$ & $5/3$\\
\code{h118\_conflict150\_t55\_16\_066} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{h120\_conflict150\_t55\_15\_097} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{h122\_conflict150\_t55\_17\_022} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{sample\_139} & partners & $8/5$ & glue & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_15\_097} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_16\_066} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_16\_076} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_015} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_022} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_023} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_024} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_18\_004} & partners & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\midrule
\code{extra57\_021} & weight & $45/29$ & glue* & $\mathbf{45/29}$ & $8/5$\\
\code{sample\_085} & weight & $17/11$ & -- & $\mathbf{17/11}$ & $14/9$\\
\code{sample\_114} & weight & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_16\_041} & weight & $45/29$ & -- & $\mathbf{45/29}$ & $8/5$\\
\bottomrule
\end{tabular*}
\end{center}
% End chapters/kpaudit.tex
\clearpage% Begin chapters/endpoints.tex
\clearpage
\section{Summing the marked scales}\label{kp:sum}

Choosing one of $O(\log N)$ possible scales can cost a logarithm.
For each of the ten final forks and four final weight arguments the
available orders give a convergent sum over the scales. This gives a constant-factor estimate at the stated power,
including for \code{extra57\_021}.

\begin{theorem}[Fourteen endpoint bounds]\label{kp:endpoints}
For every final record with argument \emph{fork} or \emph{weight}
in Theorem~\ref{kp:cases}, the original input $F$ satisfies
$\ex(n,F)=O_F(n^b)$ at the exponent $b$ in the Input column.
Four inputs have $b=17/11$, nine have $b=45/29$ and one has
$b=27/16$.
\end{theorem}
\begin{proof}
First work with the leaf graph. Write $1+\theta$ for its proposed
bound, with $\theta=6/11$ or $16/29$. If the constant-factor estimate
fails, Proposition~\ref{prop:regular} gives hosts with
$d/N^\theta\to\infty$. In particular $\mu=d^2/N$ grows at least
polynomially, since $2\theta>1$. Use this reduction in place of the intermediate exponent at
the start of Chapter~\ref{kp:fork}. The counting lemmas there only
need the degree cap, retained density and polynomial growth of
$\mu$.

Use $H\asymp\mu^x$ with the fixed threshold of the record, writing
$x$ also for $\xi$ in Chapter~\ref{kp:projadapter}. For each of the
paired, strong and weak families denote the total weight in
$h\le h_i<2h$ by $P_h,S_h,T_h$, respectively. Take dyadic $h$.
Theorem~\ref{kp:mass} and its switched counterpart in
Chapter~\ref{kp:projadapter}, before the choice of a bucket, give
\[
          \frac{d^6}{N}=N^2\mu^3
          \ \lesssim\ \sum_{h\ge c\mu}(P_h+S_h+T_h)
\]
for a fixed $c>0$. The same threshold, host and marked tuples are
used throughout a record. Each tuple belongs to one bucket. Fix the richness cutoff
first. In $H=\lceil L\mu^x\rceil$ take $L$ larger than that cutoff
and $2(M_0+1)$ in Proposition~\ref{kp:local}. Its exceptional-list
bound is independent of $H$. In the switched proof take the analogous
fixed prefactor. Both deletions precede the choice of $h$.

The following bounds hold up to fixed factors, uniformly in $h$.
The counts in the second column give forks and weights in that order.
Each entry uses the costs of complete orders including the individual
tuple weight. For the weak family every record gives
$T_h\lesssim N^3H^2/(dh^2)$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.27}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}ccll@{}}
\toprule
$x$ & Counts & Bound for $P_h$ & Bound for $S_h$\\
\midrule
$0$ & $3+2$ & $\min\{N^2h,N^3/(dh)\}$ & $N^2/(Hh)$\\
$1/3$ & $4+0$ & $\min\{N^2h,N^2d/h\}$ & $N^3/(dHh)$\\
$1/3$ & $3+2$ & $0$ & $N^2d/(Hh^2)$\\
\bottomrule
\end{tabular*}
\end{center}
The first row covers all five leaves with bound $17/11$.
The second covers \code{sample\_120}, \code{t55\_15\_093},
\code{t55\_16\_059} and \code{h111\_conflict150\_t55\_16\_059}.
The remaining five leaves use the last row.

The two bounds inside each minimum concern the same weighted count.
In the last row the paired template contains the target.
Even a strong family marked negligible in the exponent calculation
has its order included here. These are finite counting bounds from
Chapters~\ref{kp:fork} and~\ref{kp:projadapter}. They do not follow
by undoing a logarithm in an exponent inequality.

\clearpage
For $A,B>0$, summing $Ah$ up to $h=\sqrt{B/A}$ and $B/h$ above
it gives
\[
 \sum_{h\ {\rm dyadic}}\min\{Ah,B/h\}\le 4\sqrt{AB}.
\]
Also $\sum_{h\ge c\mu}h^{-r}\lesssim_{c,r}\mu^{-r}$ for dyadic
$h$ and $r>0$. Thus the total of at least one family dominates a
fixed multiple of $d^6/N$, with no factor depending on the number
of buckets.

\term{Threshold zero.}
Here $H\asymp1$. In the order paired, strong, weak the three totals
are bounded up to constants by
\[
            N^2\sqrt{N/d},\qquad N^2/\mu,\qquad N^3/(d\mu^2).
\]
Comparing with $d^6/N$ gives respectively $d^{13}\lesssim N^7$,
$\mu^4\lesssim1$ or $d^{11}\lesssim N^6$. The middle alternative
is impossible. The other two contradict $d/N^{6/11}\to\infty$,
since $7/13<6/11$.

\term{Threshold one third.}
A surviving paired family has total $O(N^2\sqrt d)$, which would
give $d^{11}\lesssim N^6$. For the other families the two strong
bounds after summation agree, and the weak bound has the same order.
Indeed
\[
 \frac{N^3}{dH\mu}
 =\frac{N^2d}{H\mu^2}
 \asymp\frac{N^3H^2}{d\mu^2}
 \asymp N^{13/3}d^{-11/3}.
\]
Here $H^3\asymp\mu$. The comparison gives $d^{29}\lesssim N^{16}$.
Since $6/11<16/29$, all alternatives contradict the choice of host.

\term{Returning to the inputs.}
Eleven leaf matrices are unchanged. The square in
\code{sample\_120} and \code{extra57\_021} has a bound
$O(n^{3/2})$ in both orientations. The blocking-set sampling in
Proposition~\ref{tr:join} loses only a fixed factor, and deleting
the filled edge in \code{extra57\_021} preserves the bound.
In \code{F32} the residual graph after deleting anchors $3,7$ is
connected, with no postponed labels. Its $O(n^{17/11})$ bound
applies to every unthinned link, as in Remark~\ref{tr:scope}.
Thus $d^4\lesssim Nd^2+Nd^{1+17/11}$, giving $d\lesssim N^{11/16}$
and the claimed $O(n^{27/16})$ bound.
\end{proof}

\term{Which summands are essential?}
For each input the program first reconstructs the available
orders including the tuple weight. It checks that each nonempty
family has the required powers and that a missing paired family
has a positive exclusion test. For example the weak vector
$(3,-1,2,-2)$ denotes $N^3d^{-1}H^2h^{-2}$. Its sum costs
$O(N^3d^{-1}H^2\mu^{-2})$. Removing that vector leaves the
recorded fraction in the file but breaks this proof. The check
rejects this deletion in each of the fourteen cases.
\par\smallskip
% End chapters/endpoints.tex
% Begin chapters/register93.tex
\chapter{From marked tests to input bounds}\label{m3:audit}

A single leaf can contain two different proofs of conditional
statements about an $F$-free graph. In one, deleting a row can
force an additional edge. In the other, the same row may have
to stay. What permits us to combine the resulting inequalities?

\section{Two tests need not agree on a deletion order}

Fix $F$. For test $i$, let $\mathcal T_i$ be its template with all
the required incidences and annotations. Let $G$ be an almost
regular bipartite graph with the marking parameters of
Chapter~\ref{ch:marked}. If $F$ passes test $i$, the reversal
argument gives
\[
                 \mathcal T_i\text{ occurs in }G
                    \quad\Longrightarrow\quad F\subseteq G.
\]
Thus, in every $F$-free $G$ all successful templates are absent.
Their images never need to be chosen simultaneously. We can
exchange the two shores separately in the tests. If two strong
tests use different depths, use the larger depth to define the
good wedges. A wedge good there is good at every smaller depth.

This observation still leaves a counting question. When we
multiply lower and upper estimates for a quantity such as $W$,
both estimates must concern the same tuples in the same graph.
In Theorem~\ref{mk:main}, for instance, the triple restriction is
made \emph{before} the tips are paired. Both bounds on $W_0$
then apply to the restricted family. In Theorem~\ref{m3:guardbound}
the triple bound removes exceptional extensions before we count
the first deletion in the link.

In the third register, 77 records use two tests. The number of
different orders is a property of the stored witnesses.
\begin{center}\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Tests & Same deletion order & Different orders & Total\\
\midrule
List and return & 22 & 17 & 39\\
List and triple & 0 & 24 & 24\\
Guard and triple & 7 & 7 & 14\\
\midrule
Total & 29 & 48 & 77\\
\bottomrule
\end{tabular*}
\end{center}
The other sixteen inputs use a single fan or packing test.

\clearpage
\section{A choice between two deletions}\label{m3:078}
In \code{sample\_078}, the part to which the marked argument
applies is the following graph $H$. Use local labels throughout
the calculation.
\[
\begin{array}{c|ccccc}
 &5&6&7&8&9\\ \hline
0&0&0&0&1&1\\
1&1&0&1&0&1\\
2&1&1&1&0&0\\
3&1&0&1&1&1\\
4&0&1&1&1&0
\end{array}
\]
Deleting $0$ requests $(8,9;*)$. Deleting $6$ requests
$(2,4;*)$. Rows $2,4$ are now tips of this second request.
In a strong reduction either can be deleted, since each still
has degree two. Their remaining neighbours are different.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
  state/.style={draw=accent,fill=paper,rounded corners=2pt,align=center,
                inner sep=6pt,font=\small},
  edge/.style={draw=accent,thick,->,>=stealth}]
\node[state] (top) at (0,0) {After deleting $0,6$\\
          $(8,9;*)$, \ $(2,4;*)$};
\node[state] (left) at (-3.17,-2.12) {\textbf{List}\quad delete $2$\\
  add edge $4,5$\\$(8,9;*)$, \ $(5,7;4)$};
\node[state] (right) at (3.17,-2.12) {\textbf{Return}\quad delete $4$\\
  add edge $2,8$\\$(8,9;*)$, \ $(7,8;2)$};
\draw[edge] (top.south) -- (left.north);
\draw[edge] (top.south) -- (right.north);
\end{tikzpicture}
\end{center}

The two maps are as follows, with images listed in the order
of the surviving labels.
\[
\begin{array}{c|c|c}
 &\text{labels}&\text{images}\\ \hline
 \text{List}&1,3,4,5,7,8,9&i,X,j,D,E,C,b_0\\
 \text{Return}&1,2,3,5,7,8,9&E,C,D,j_1,j_0,X,j_2
\end{array}
\]
In the list test, $(5,7;4)$ goes to $(D,E;j)$ and the anonymous
pair goes to $C,b_0$, with centre $X$. Reversal first puts $2$
on a new common neighbour of $5,7$ compatible with $4$. The
resulting square makes $2,4$ a good pair. We can now restore
$6$ and then $0$.

In the return test, $(7,8;2)$ goes to $(j_0,X;C)$ and the
other pair goes to $X,j_2$. Reverse the deletions in order
$4,6,0$. The extra edge needed in either branch was imposed
only to make the named wedge available. Theorem~\ref{mk:main}
gives $\ex(n,H)=O(n^{17/11})$.

\clearpage
\section{From the leaf to the original matrix}
In the next three examples every edge has its \emph{original}
labels unless we specify local labels. Filling a missing edge
makes a supergraph of the target. For a constant-factor upper
bound we can always replace the target by this supergraph.

\begin{lemma}[Attaching a square]\label{m3:glue}
Let $L$ be obtained by identifying one edge of a square with an
edge of $H$, with no further identifications or edges. If
$\ex(n,H)=O_H(n^a)$ and $a\ge3/2$, then
$\ex(n,L)=O_L(n^a)$.
\end{lemma}
\begin{proof}
For a bipartite host use the blocking sets of
Proposition~\ref{tr:join} with the square as the second piece.
The prescribed-shore bound for the square is $O(n^{3/2})$,
since a square has an automorphism exchanging the ends of the
specified edge. A blocked edge survives the random restriction
with probability at least $2^{-|V(L)|-2}$. The union of the
two sets of blocked edges therefore costs $O_L(n^{3/2})$.
In an $L$-free host the remaining edges contain no copy of $H$,
since its other vertices would have to block all square extensions.
A bipartite cut loses at most a factor of two.
\end{proof}

\term{One square.}
For \code{sample\_078} keep the labels
$0,1,2,3,4,6,7,8,9,11$ to get the matrix in
Section~\ref{m3:078}. The other piece is the square with rows
$1,5$ and columns $8,10$. The intersection is the edge $1,8$.
The lemma proves the original bound $O(n^{17/11})$.

\term{Two squares.}
The original rows of \code{sample\_001} are
\[
                 \mathtt{101001/101100/000101/010001/101110/010010}.
\]
Fill the edges $4,7$ and $4,11$. Detach first the square on
$4,5$ and $7,10$ along $4,7$, then the square on $3,4$ and
$7,11$ along $4,11$. The remaining labels are
$0,1,2,4,6,8,9,11$, with matrix $\mathtt{1101/1110/0011/1111}$.

Use local labels $0,\ldots,7$ on this matrix. For the list,
delete $2$ and take images $i,j,X,D,E,C,b_0$ in order.
The request on $6,7$ has centre $X$. For the triple, delete
nothing and take $y,z_0,z_1,x,b_{0,0},b_{0,1},c_0,b_{1,0}$,
where $c_0$ is shared and $b_{s,u}$ belongs to block $s$.
Theorem~\ref{mk:main} and two applications of
Lemma~\ref{m3:glue} give the bound $O(n^{17/11})$.

\clearpage
\section{The only change of exponent}\label{m3:r04}
The matrix of \code{R04-C07} is
\[
       \mathtt{1011000/0111100/1110101/1000011/1100110/1100111/1001101}.
\]
Set aside row $1$ and column $7$. The residual graph $L$ is
connected. Fill the missing edge $2,10$ in $L$. The square
with rows $0,2$ and columns $9,10$ shares precisely this edge
with the part on $2,3,4,5,6,8,10,11,12,13$. In local labels the
latter has matrix
\[
                   \mathtt{11101/00011/10110/10111/01101}.
\]
In both tests delete $1,6,4$ in that order. The first two
deletions request $8,9$ and $0,4$ respectively. On deleting $4$,
the second request becomes $(7,9;0)$. The two incident edges at
$0$ are already present. The images of $0,2,3,5,7,8,9$ are
\[
\begin{array}{c|ccccccc}
 \text{List} & j&i&X&E&D&b_0&C\\
 \text{Return} & E&C&D&j_1&j_0&j_2&X
\end{array}
\]
The prescribed wedge is $(D,C;j)$ or $(j_0,X;E)$ respectively.
The anonymous pair maps to $b_0,C$ or $j_2,X$, respectively.
This time the orders agree although the shore assignments differ.
The short-list bound and Lemma~\ref{m3:glue} yield
$\ex(n,L)=O(n^{17/11})$.

\term{Lifting without an endpoint loss.}
Write $F$ for the full input. If $\ex(n,F)/n^{27/16}$ is unbounded,
use Proposition~\ref{prop:regular} to obtain $F$-free bipartite
hosts with $d/N^{11/16}\to\infty$. For an edge $uv$ take the graph
between $\Nbr(u)\setminus\{v\}$ and $\Nbr(v)\setminus\{u\}$.
A copy of $L$ in this graph would choose a global orientation by
connectedness. Place the two set-aside labels on $u,v$ in the
corresponding order. Every required incidence at a restored label
holds, so this would be a copy of $F$.

Each such graph thus has $O(d^{17/11})$ edges. Summing over $uv$
counts each square four times. Since $d^2/N\to\infty$, there are
$\Omega(d^4)$ squares. Consequently
\[
             d^4\lesssim Nd\,d^{17/11},
       \qquad d^{16/11}\lesssim N,\qquad d\lesssim N^{11/16}.
\]
This contradiction proves $\ex(n,F)=O(n^{27/16})$.
The difference from the retained exponent is
$22/13-27/16=1/208$.
\clearpage
\section{The third register}\label{m3:register}

\begin{theorem}[The 93 marked proofs]\label{m3:main}
For each record in the following register, let $F$ be the graph
of its original matrix and $b$ the exponent in the \emph{Input}
column. Then
\[
                           \ex(n,F)=O_F(n^b).
\]
All 93 values are strictly below the corresponding A1 values.
The records represent 76 ordered input matrices and 72 graphs
up to ordinary graph isomorphism.
\end{theorem}

\begin{proof}
Take the final step of the original size certificate. At every
historical import take the final improving root and all its required
children. Removing the two previous registers leaves precisely
93 records with a final \code{tree.marks} import. Each uses one
marked leaf. In every case the graph passed to the leaf is the
entire graph of that import.

Reconstruct every reduced graph from its deletion order and every
surviving request from the preceding state. The maps into the
templates satisfy all incidences, have distinct images, and
respect a single choice of shores in each test. For a guard,
the initial square and the extension order cover exactly the
nonanchor labels. Both earlier constraints occur together at eight
steps, each with the required incident edge. The finite calculation
is specified below. Applying Theorems~\ref{mk:main},
\ref{m3:guardbound} and~\ref{m3:both} gives the following totals.

\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Tests & Records & Direct & Gluings & Lifts & Leaf bound\\
\midrule
List and return &39&36&3&1&$17/11$\\
List and triple &24&16&9&0&$17/11$\\
Guard and triple &14&13&1&0&$14/9$\\
Fan &13&13&0&0&$8/5$\\
Packing &3&3&0&0&$39/25$\\
\midrule
Total &93&81&13&1&\\
\bottomrule
\end{tabular*}
\end{center}
For the twelve remaining inputs check the exact overlap, coverage
of every original edge, the direction reversal on the square and
the recomputed child matrix. Four of the thirteen gluings involve a
filled edge. Lemma~\ref{m3:glue} and the lift of
Section~\ref{m3:r04} give the input bounds. The final comparisons
use exact fractions. The isomorphism test of Chapter~\ref{ch:register}
is run on the original matrices and checks the displayed vertex
bijections in the electronic register.
\end{proof}

\clearpage
\section{An independent calculation}

The independent check reads the frozen graphs, historical proof trees and A1 index. For example, in \code{sample\_078} one can trace both reductions by following the leaf labels back to the input. Coordinates in the inner plans start
at zero in the leaf matrix. The array \code{leaf\_labels} maps
them back to the original vertices. Each outer operation prints
its anchors in the original coordinates. The standalone CSV has
the same array under \code{original\_labels}.

\term{Finite checks.}
The register uses 170 plans, consisting of 156 injections and 14
guard orders. Of the injections, 61 exchange the shores. The
checker reconstructs 333 degree-two deletions, including 119
steps that require a partner as a named centre. The latter steps
insert 56 previously absent edges. It checks 2,060 required
edges and 193 surviving requests across the reduced graphs.
Of the requests, 84 specify a centre. The 14 guard orders place
56 vertices after the initial squares.

For each leaf the program compares its inequalities with the
proved family, then multiplies by the stored nonnegative
rational powers. It demands coefficient one on $\log d$, the
correct coefficient on $\log N$, and zero on every auxiliary
quantity. The constants implicit in the inequalities are harmless
because the combination has fixed finite size. The endpoint
conclusions depend also on the counting arguments, including
the treatment of the logarithm in the packing proof.

\term{Testing individual hypotheses.}
The checker rejects 2,073 deliberately altered tests. For example,
we keep the image and every template edge but erase one required
annotation. Four fan cases fail specifically on a pair of columns
from different petals. Erasing a named wedge while retaining its
pair tests the distinction between a prescribed and an anonymous
centre. File integrity checks and comparisons with the output CSV
are bypassed in these trials.

\term{Coverage.}
The earlier two registers cover 120 of the 235 held records. The
93 here are disjoint from them, bringing the union to 213.
The remaining 22 final imports consist of 13 early, two middle and
seven tree proofs. Chapter~\ref{d4:reg} collects their bounds. This register concerns the stated final bounds. It does
not certify redundant earlier steps, decide sharpness, or change
the policy of the executable.

\par\smallskip
% MARK REGISTER
\clearpage
\section{List and return}
LR denotes the list and return tests. The letters in the outer column record steps from the leaf outwards. $G$ attaches a square, $G^*$ first fills an edge, and $L$ lifts through two anchors. A dash means the matrix was unchanged.
\begin{center}\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrcrr@{}}
\toprule
Record & Test & Rank & Leaf & Outer & Input & A1\\ \midrule
\code{R04-C07} & LR & 3 & $17/11$ &  $G^*\to L$ & $\mathbf{27/16}$ & $22/13$\\
\code{extra57\_023} & LR & 4 & $17/11$ & -- & $\mathbf{17/11}$ & $14/9$\\
\code{extra57\_043} & LR & 4 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{h103\_force120\_t55\_15\_078} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{h112\_cross130\_t55\_16\_071} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{h116\_critical140\_t55\_16\_051} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h117\_critical140\_t55\_16\_054} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h121\_conflict150\_t55\_16\_042} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{sample\_078} & LR & 3 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $14/9$\\
\code{sample\_080} & LR & 3 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $11/7$\\
\code{sample\_083} & LR & 4 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{sample\_099} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{sample\_100} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $14/9$\\
\code{sample\_113} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{sample\_121} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{sample\_124} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{sample\_125} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{sample\_157} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{sample\_159} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{sample\_160} & LR & 5 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_14\_089} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_064} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_15\_074} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_15\_075} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_077} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_15\_078} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\code{t55\_15\_087} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_088} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_089} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_090} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $14/9$\\
\code{t55\_16\_027} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_16\_032} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\section{The remaining list tests}
The last seven LR records are followed by the 24 list and triple tests (LT). The rank is the larger of the ranks of the two plans. The superscript on $G^*$ denotes a filled edge in the parent graph.
\begin{center}\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrcrr@{}}
\toprule
Record & Test & Rank & Leaf & Outer & Input & A1\\ \midrule
\code{t55\_16\_040} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_16\_042} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{t55\_16\_051} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_054} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_056} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_057} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_16\_071} & LR & 3 & $17/11$ & -- & $\mathbf{17/11}$ & $5/3$\\
\midrule
\code{extra57\_031} & LT & 2 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $11/7$\\
\code{extra57\_036} & LT & 4 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{g44\_12\_05} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{g45\_13\_25} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{g45\_14\_07} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{g45\_14\_11} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{g45\_14\_13} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{g45\_14\_17} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{g45\_14\_18} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{g45\_14\_19} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h033\_local\_r3def} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h101\_cross130\_g45\_13\_25} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h106\_cross130\_g44\_12\_05} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h113\_critical140\_g45\_14\_11} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $8/5$\\
\code{h133\_screen\_disjoint\_face} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{h161\_shared\_remote4} & LT & 2 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{sample\_001} & LT & 2 & $17/11$ &  $G^*\to G^*$ & $\mathbf{17/11}$ & $11/7$\\
\code{sample\_129} & LT & 4 & $17/11$ & -- & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_14\_067} & LT & 2 & $17/11$ &  $G^*$ & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_048} & LT & 2 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_051} & LT & 2 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_076} & LT & 2 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_081} & LT & 2 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $11/7$\\
\code{t55\_15\_083} & LT & 2 & $17/11$ &  $G$ & $\mathbf{17/11}$ & $11/7$\\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\section{Guard, fan and packing}
GT denotes guard and triple, F a fan and P a packing. In \code{sample\_106} the second piece is a square on rows $3,4$ and columns $7,11$ of the original input. The common edge is $3,7$.
\begin{center}\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrcrr@{}}
\toprule
Record & Test & Rank & Leaf & Outer & Input & A1\\ \midrule
\code{extra57\_035} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $11/7$\\
\code{extra57\_045} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $8/5$\\
\code{g55\_16\_01} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $5/3$\\
\code{h104\_force120\_t55\_16\_053} & GT & 2 & $14/9$ & -- & $\mathbf{14/9}$ & $8/5$\\
\code{h109\_critical140\_t55\_16\_026} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $5/3$\\
\code{h110\_cross130\_t55\_16\_055} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $11/7$\\
\code{h114\_critical140\_g55\_16\_01} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $5/3$\\
\code{sample\_102} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $8/5$\\
\code{sample\_106} & GT & 3 & $14/9$ &  $G$ & $\mathbf{14/9}$ & $5/3$\\
\code{sample\_151} & GT & 4 & $14/9$ & -- & $\mathbf{14/9}$ & $8/5$\\
\code{t55\_16\_026} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $5/3$\\
\code{t55\_16\_043} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $5/3$\\
\code{t55\_16\_053} & GT & 2 & $14/9$ & -- & $\mathbf{14/9}$ & $8/5$\\
\code{t55\_16\_055} & GT & 3 & $14/9$ & -- & $\mathbf{14/9}$ & $11/7$\\
\midrule
\code{g45\_14\_23} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{g45\_15\_03} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{g55\_16\_02} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{h090\_derive\_g45\_15\_03} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{h092\_derive\_t55\_16\_064} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{h093\_joint110\_F1} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{h172\_discovery\_g45\_14\_23} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_16\_044} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_16\_045} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_16\_064} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_005} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_006} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\code{t55\_17\_012} & F & 2 & $8/5$ & -- & $\mathbf{8/5}$ & $5/3$\\
\midrule
\code{h049\_local\_TwoSquares} & P & 2 & $39/25$ & -- & $\mathbf{39/25}$ & $5/3$\\
\code{h105\_force120\_t55\_16\_072} & P & 2 & $39/25$ & -- & $\mathbf{39/25}$ & $5/3$\\
\code{t55\_16\_072} & P & 2 & $39/25$ & -- & $\mathbf{39/25}$ & $5/3$\\
\bottomrule
\end{tabular*}
\end{center}
% End chapters/register93.tex
\partline{VII\enspace The last 22 inputs}
% Begin chapters/early.tex
\chapter{Splitting a point in an incidence graph}\label{d4e:early}

In an incidence graph each edge of a hypergraph $H$ needs its own
witness. To see the difficulty, start with a triple $abu$ and make a
second copy $abv$. Can we arrange that $auv$ and $buv$ also have
witnesses? A single common neighbour of $a,b,u,v$ would account for
all four triples. Counting such quadruples without controlling this
coincidence could give no useful information about the incidence graph.

\begin{theorem}\label{d4e:main}
For each of the eleven matrices specified in this chapter, let $F$
be its bipartite graph. Then $\ex(n,F)=O_F(n^q)$ with the following
choices of $q$.
\begin{center}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrcc@{}}
\toprule
Hypergraph & Points & Inputs & Saving $\eta$ & $q=2-1/r-\eta$\\
\midrule
Triples on seven points &7&7&$1/456$&$253/152$\\
Nine triples &5&1&$1/132$&$73/44$\\
Four-element edges &7&3&$81/55948$&$24457/13987$\\
\bottomrule
\end{tabular*}
\end{center}
\end{theorem}

Here $r$ is the edge size. The fractions arise from three comparisons
with counts of forbidden coincidences. We give the calculations
directly, so that no optimality assertion about a linear program is
needed.

\section{Growing the hypergraph}

Read one shore of the matrix as points, numbered from zero in their
given order. Each vertex on the other shore gives an edge of $H$
consisting of its neighbours. In these inputs the edges are distinct.
Write a set of labels as a string and begin with a single edge, the
\emph{seed}. A split $x\to y$ retains every edge, copies each edge
through $x$ with $y$ in place of $x$, and adds specified edges
$Bxy$ called bridges. Our construction can produce more edges than
$H$ requires.

A \emph{seed copy} is the initial edge or one obtained from it
by copying alone. In all eleven constructions we require the face
$Bx$ of each bridge $Bxy$ to lie in an old seed copy.

\term{Host and tuples.}
Suppose that $\ex(n,F)/n^q$ is unbounded. Proposition~\ref{prop:regular}
gives $F$-free bipartite graphs of order at most $N$, with both shores
of order $\Theta(N)$ and all degrees comparable to $d$, where
$d/N^{q-1}\to\infty$. For points on one shore write $D(S)$ for their
common degree. Our tuples assign distinct vertices of this shore to
the point labels. We require $D(E)>0$ for every generated edge $E$.
Call a tuple clean if no $r+1$ entries have a common neighbour.
In a clean tuple the witness sets of distinct edges are disjoint.
Thus a final clean tuple gives the desired copy of $F$.

\clearpage
\section{Starting from one edge}

\begin{lemma}\label{d4e:moment}
On either shore, for $1\le j\le r$,
\[
                         \sum_{|S|=j}D(S)^r\lesssim N^r.
\]
\end{lemma}
\begin{proof}
Let $k=|V(H)|$ and $b=\binom{k}{r}$. Every $k$-set contains an
$r$-set $S$ with $D(S)<b$, for otherwise we could realize $H$
there and choose distinct witnesses greedily. Fix an $r$-set $T$
on the other shore. If $D(T)\ge k$, averaging over $k$-subsets of
its common neighbourhood shows that at least a $1/b$ fraction of
the $r$-subsets there have degree less than $b$. Each such subset
is counted for $O_b(1)$ choices of $T$. This proves the claim for
$j=r$, including the $O(N^r)$ contribution from $D(T)<k$.
For smaller $j$ count pairs of sets spanning a complete bipartite graph,
\[
 \sum_{|S|=j}\binom{D(S)}r
 =\sum_{|T|=r}\binom{D(T)}j\lesssim N^r.
\]
The claim follows from $z^r\lesssim 1+\binom zr$ for integers $z\ge0$.
\end{proof}

After rescaling $d$ by a fixed factor, the case $j=1$ allows us to put
\[
 d=N^{1-1/r}\rho,\qquad 0<\rho\le1,\qquad N^\eta\rho\to\infty .
\]
In particular, for $c>0$ we have the endpoint comparison
\begin{equation}\label{d4e:loss}
 \eta(w-s)\le c\quad\Longrightarrow\quad N^{-c}\rho^s=o(\rho^w).
\end{equation}
Count ordered seeds with weight $D(E)$. Summing stars gives
$\sum_E D(E)\gtrsim Nd^r=N^r\rho^r$. Require every face of size
$r-1$ to have degree at least $L=c_0N^{1/r}\rho^{r-1}$. The lost
weight is $O(N^{r-1}Ld)$, by choosing a witness and the last point.
For $r=4$ also require every pair to have degree at most
$U=C_0N^{1/2}\rho^{-2/3}$. Pairs of larger degree cost at most
\[
 O\left(d^2\sum_{D(B)>U,\ |B|=2}D(B)\right)
 \lesssim d^2 N^4 U^{-3}=C_0^{-3}N^4\rho^4.
\]
Choose $c_0$ small and $C_0$ large. By Hölder and
Lemma~\ref{d4e:moment}, the number of surviving positive seeds is
$\gtrsim N^r\rho^{r^2/(r-1)}$. Indeed, if there are $M$, the
remaining weight is at most $O(M^{1-1/r}N)$. At each split we
impose these restrictions on every copy of the seed in both old
tuples.

The distinction between a seed copy and a bridge matters here.
After cloning $u$ as $v$ in $abu$ and adding $auv,buv$, the pair
$uv$ lies in two edges but in neither seed copy. Indeed, give each
of the four triples one private witness and each of $ab,au,bu,av,bv$
at least $L$ further witnesses adjacent only to that pair. With no other witnesses, both
seed copies meet the face cutoff, yet $D(uv)=2$. Thus for $L>2$
the old edge $auv$ alone would not justify the cutoff on $uv$.

\clearpage
\section{The weighted square and a change of roots}

To check the condition on $Bx$, trace its labels back through the
earlier splits in reverse order. Replace a new label by its
parent at each step. If the labels remain distinct, the resulting
face lies in the seed. Now run the splits forward. Whenever a
replacement was made, take the copy through the new label.
Otherwise keep the old edge. This gives a seed copy containing $Bx$.

Group the old tuples by their entries $\phi$ outside $x$ and let
$U_\phi$ be the possible images of $x$. Choose $u,v\in U_\phi$ as
images of $x,y$. For each bridge $Bxy$, the face $Bx$ lies in a
seed copy, so $D(Bu),D(Bv)\ge L$ by the cutoff in the two tuples.
For $r=4$ the same copy also gives $D(B)\le U$. Put
\[
 R_B(u)=\frac L{D(Bu)}\le1,\qquad
 g_B=D(Buv)R_B(u)R_B(v).
\]
If $D(B)\le U_B$ for each link, the total weight, including $u=v$,
satisfies
\begin{equation}\label{d4e:split}
 W=\sum_\phi\sum_{u,v\in U_\phi}\prod_B g_B
       \ \ge\ \prod_B\frac{L^2}{U_B}\sum_\phi |U_\phi|^2 .
\end{equation}
Indeed, choose an ordered family of witnesses, one neighbour of
each $B$, allowing repetitions. Sum $\prod_B R_B(u)$ over $u$
adjacent to all chosen witnesses. Squaring this sum and summing
over the witness choices gives the weight for the fibre. Its
unsquared sum over the choices is $|U_\phi|\prod_B L$.
Cauchy--Schwarz proves \eqref{d4e:split}. On the diagonal interpret
$Buu$ as $Bu$, so each factor is at most $L$.

\term{The first split for triples.}
Take the seed $abu$, clone $u$ as $v$ and add $auv,buv$.
Each link has degree $O(d)$ and $L^2/d\asymp\rho^3$.
With at most $N^2$ fibres and $\gtrsim N^3\rho^{9/2}$ seeds,
\eqref{d4e:split} gives $W_1\gtrsim N^4\rho^{15}$. The diagonal
costs $O(N^3L^2)$. For a common witness of $a,b,u,v$, fixing
$a,u,v$ leaves $O(dD(auv))$ choices of $b$. Hence the sum of
$g_a^2$ on these coincidences is $O(dN^3)$, and likewise for
$g_b^2$. By Cauchy--Schwarz and \eqref{d4e:loss}, both losses are
negligible for $\eta\le1/132$.

\term{The next split clones $a$.}
Fix $J=buv$ and write $T_J$ for the number of choices of $a$ in
the clean positive relation just obtained. Keep \emph{all} positive
tuples passing the seed cutoffs on both copies and the collision
test. Interchanging $a,b$ preserves these conditions and exchanges
the two links. An arbitrary subfamily of large weight need not
have this symmetry. Bounding $g_ag_b$ by $(g_a^2+g_b^2)/2$ and using Hölder gives
\[
 (N^4\rho^{15})^3\lesssim
 \Big(\sum_J D(J)^3\Big)^2 \sum_J T_J^3R_b(u)^6
 \lesssim N^6dL\sum_J T_J^2 .
\]
Indeed, $T_J\lesssim dD(bu)$ by positivity of $abu$, whence
$T_JR_b(u)^6\le T_JR_b(u)\lesssim dL$.
Since $dL\asymp N\rho^3$, we have
\begin{equation}\label{d4e:exchange}
                         \sum_J T_J^2\gtrsim N^5\rho^{42}.
\end{equation}
We have kept the second moment in the new roots, precisely the
quantity needed in \eqref{d4e:split}.

\clearpage
\section{Seven triples on seven points}

For each input below the first split is as on the preceding page.
The next three splits add no bridges. A pair of digits $xy$ in a
split column means $x\to y$. The letters R and C designate the rows
or columns as points. The columns $P_3,P_4$ give old edges avoiding
the point to be cloned at that step.

\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
Key & Shore & Seed & Splits & $P_3$ & $P_4$\\
\midrule
\code{R03-R03}&R&035&$01,34,16,02$&035&$135,456$\\
\code{R03-R04}&R&025&$01,26,13,04$&025&$125,356$\\
\code{R03-R05}&R&026&$01,23,15,04$&026&$126,356$\\
\code{R03-R06}&C&025&$01,56,23,04$&015&$125,136$\\
\code{R04-R02}&R&034&$01,45,36,02$&014&$134,156$\\
\code{R04-R03}&R&026&$01,23,14,05$&026&$126,346$\\
\code{R04-R04}&C&024&$01,23,15,06$&024&$124,345$\\
\bottomrule
\end{tabular*}
\end{center}

For instance, in \code{R03-R06} the first split produces all triples
on $0125$. Cloning $5$ as $6$ adds $016,026,126$. Cloning $2$ as
$3$ adds $013,035,135,036,136$. The last split copies the edges
through $0$ to $4$. Thus the triples
$013,026,036,125,146,245,345$ required by the rows all occur.
In every line the successive numbers of generated edges are
$4,7,12,20$. The finite check is to retain and copy the edges in the
indicated order and compare with each neighbourhood on the other shore.

With an empty bridge product, \eqref{d4e:exchange} gives
$\gtrsim N^5\rho^{42}$ tuples at the second split before cleaning.
At the third split there are at most $O(N^4\rho^3)$ fibres,
since the three entries of $P_3$ have $O(Nd^3)$ choices by
counting stars. At the fourth split the two triples in $P_4$ meet
in one point. After placing the first, the second has $O(d^3)$
choices by choosing a neighbour of that point and two neighbours of
the witness. This gives $O(N^5\rho^6)$ fibres. Successive applications
of Cauchy--Schwarz therefore give
\[
             N^6\rho^{2\cdot42-3}=N^6\rho^{81},
       \qquad N^7\rho^{2\cdot81-6}=N^7\rho^{156}
\]
as lower bounds up to constants, provided cleaning preserves a
constant fraction at each step.

For $m=5,6,7$ positions the diagonal costs $O(N^{m-1})$.
Each new common witness on four positions costs
$O(N^{m-4}Nd^4)=O(N^{m-1/3}\rho^4)$. Both are negligible at every
step since $(156-4)/456=1/3$. This proves the first assertion.

\clearpage
\section{Nine triples on five points}

The rows of \code{h009\_overlap\_split} are the points. The target
consists of all triples except $012$. Use $(a,b,u,v)=(0,2,3,4)$
in the first split. At the next split clone $a$ as $a'=1$ and add
$uaa',vaa'$. The four old triples, three copies and two bridges
give exactly the required nine triples.

Apply \eqref{d4e:split} with links $u,v$. The faces $ua,va$ inherit
the lower bound from the two copies of the first seed, as do
$ua',va'$. By \eqref{d4e:exchange},
\[
                       W_2\gtrsim \rho^6N^5\rho^{42}
                                      =N^5\rho^{48}.
\]
The diagonal costs $O(N^4L^2)$. For the remaining terms put
$J_s=saa'$ and $G_s=D(J_s)R_s(a)R_s(a')$ for $s=u,v$.
Any new four positions with a common neighbour must include both
$a,a'$, since each of the two old tuples is clean.

\term{A common neighbour of $a,a',u,v$.}
Given $J_u$, there are $O(dD(J_u))$ choices for $v$.
As $abu$ is positive, there are $O(dD(ua))$ choices for $b$.
Consequently
\[
 \sum_{\rm bad}G_u^2
 \lesssim d^2\sum_{J_u}D(J_u)^3D(ua)R_u(a)^2
 \lesssim d^2LN^3.
\]
Exchanging $u,v$ and applying Cauchy--Schwarz bounds the product
sum by the same order.

\term{A common neighbour of $a,a',u,b$.}
Here $b$ occurs in neither bridge. Sum it out first at cost
$O(dD(J_u))$. Write $\sum^*$ for the sum on the remaining four
distinct positions, retaining positivity of $auv$ and the lower
bounds on the four faces. Hölder gives
\[
 \sum_{\rm bad}G_uG_v
 \lesssim d
 \left(\sum\nolimits^* D(J_u)^3R_u(a)^{3/2}\right)^{2/3}
 \left(\sum\nolimits^* D(J_v)^3R_v(a)^3\right)^{1/3}.
\]
In the first sum expose $v$ in $O(dD(ua))$ ways using $auv$.
In the second expose $u$ using the same triple. Each sum is
$O(dLN^3)$. The case with $v$ in place of $u$ is identical.

Thus every error is $O(N^{5-1/3}\rho^4)$, including the diagonal.
Since $(48-4)/132=1/3$, a clean tuple survives by
\eqref{d4e:loss}. This proves the second assertion.

\term{Why change roots?}
On the first clean relation, $\sum g_a^3\lesssim dLN^3$ by
exposing $b$ via $abu$, and likewise for $g_b$. Thus Hölder
gives $\gtrsim N^4\rho^{39}$ tuples from $W_1$.
Squaring this count over $N^3$ fibres would give only
$N^5\rho^{78}$ up to constants. Keeping the weighted sum
through the change of roots gives the power $42$ instead.

\clearpage
\section{Three splits with four-element edges}

The next table records each split as $(xy,B,Z)$. The two digits
$xy$ mean $x\to y$, the sole bridge is $Bxy$, and each $z\in Z$
satisfies $Bxz\in H_{\rm old}$, where $H_{\rm old}$ denotes the
generated edges before that split.
\begin{center}\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
Key & Shore & Seed & First & Second & Third\\
\midrule
\code{R05-R01}&R&0126&$(25,01,6)$&$(14,05,26)$&$(03,24,56)$\\
\code{R05-R02}&R&0146&$(45,01,6)$&$(12,05,46)$&$(03,16,45)$\\
\code{R05-R04}&C&0125&$(23,01,5)$&$(14,05,23)$&$(06,34,25)$\\
\bottomrule
\end{tabular*}
\end{center}

The three stages give $3,7,15$ edges respectively. Each final
family contains the seven input edges. To check that the faces
$Bx$ and $B$ inherit the seed restrictions, identify the earlier
new labels with their originals in reverse order. In each line
the three faces $Bx$ still have size three on reaching the seed.
For instance, the last face $034$ of \code{R05-R04} goes to $013$
and then $012$. The images of $B$ have size two as well.

Let $m$ be the number of labels after the split and let $k=|Z|$,
successively $1,2,2$. Suppose there are
$\gtrsim N^{m-1}\rho^e$ old tuples. Using at most $N^{m-2}$
fibres and $L^2/U\asymp \rho^{20/3}$, we obtain
\begin{equation}\label{d4e:w4}
           W\gtrsim N^m\rho^w,\qquad w=2e+20/3 .
\end{equation}
For the off-diagonal terms write $g=g_B$ and $J=Buv$. Once $J$
is placed, each label of $Z$ has $O(dD(Bu))$ choices from its
old edge. Dropping all other restrictions on the remaining labels
and using $k\le4$ gives
\[
 \sum_{u\ne v,\ \phi}g^4
 \lesssim N^{m-4-k}\sum_J D(J)^4(dD(Bu))^k R_B(u)^4
 \lesssim N^m\rho^{4k}.
\]
Here $dL\asymp N\rho^4$. Distinctness of the labels in $Z$ is
essential when taking the exponent $k$.

If the clean terms keep a constant fraction of $W$ and their
number is $M$, Hölder gives
\[
                  N^m\rho^w\lesssim M^{3/4}N^{m/4}\rho^k .
\]
Thus the next old-tuple exponent is $4(w-k)/3$. We need this
conversion only after the first two splits.

\clearpage
\section{The loss from five coincident positions}

For any specified five positions with a common witness, counting
the witness first gives at most
\[
               O(N^{m-5}Nd^5)=O(N^{m-1/4}\rho^5)
\]
off-diagonal tuples. By the fourth moment just proved, their total
weight satisfies
\begin{equation}\label{d4e:bad4}
 \sum_{\rm bad}g\lesssim
  (N^{m-1/4}\rho^5)^{3/4}(N^m\rho^{4k})^{1/4}
       =N^{m-3/16}\rho^{k+15/4}.
\end{equation}
A new bad set must contain both twins, since deleting either
recovers a clean copy. There are $\binom{m-2}{3}$ candidate sets.
The estimate applies even when the bridge is absent from the set. The diagonal costs $O(N^{m-1}L)=O(N^{m-3/4}\rho^3)$.

Starting with $e=16/3$, the calculation in \eqref{d4e:w4} gives
the following powers of $\rho$.
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}cccccc@{}}
\toprule
Step & $k$ & Old $e$ & $w$ & $k+15/4$ & Next $e$\\
\midrule
1 & 1 & $16/3$ & $52/3$ & $19/4$ & $196/9$\\
2 & 2 & $196/9$ & $452/9$ & $23/4$ & $1736/27$\\
3 & 2 & $1736/27$ & $3652/27$ & $23/4$ & ---\\
\bottomrule
\end{tabular*}
\end{center}
The largest required comparison for \eqref{d4e:bad4} is
\[
 \frac{81}{55948}\left(\frac{3652}{27}-\frac{23}4\right)
   =\frac3{16}.
\]
For the diagonal we have $\eta(3652/27-3)<3/4$.
Thus \eqref{d4e:loss} justifies each cleaning step in turn.
A final clean tuple exists, proving Theorem~\ref{d4e:main}.

\term{Relation to the archived inequalities.}
When all four positions of $J$ occur in the bad set, the stored
proof first removes the fifth label at cost $O(dD(J))$.
If $k'$ of the displayed labels in $Z$ remain, the other
$m-5$ labels have at most
$O(N^{m-5-k'}(dD(Bu))^{k'})$ choices. For $k'=2$ the single ratio $R_B(u)$
must be squared before using it for both labels.
Indeed, writing $\sum'$ for the remaining $m-1$ positions gives
\[
 d\sum' D(J)^2R_B(u)
 \le d\,N^{(m-1)/2}\left(\sum' D(J)^4R_B(u)^2\right)^{1/2}
 \lesssim N^{m-1/4}\rho^{1+2k'}.
\]
This explains the separate removal rows. The uniform estimate
\eqref{d4e:bad4} already suffices for the claimed bound.
\par\smallskip
% End chapters/early.tex
% Begin chapters/middle.tex
\chapter{Four proofs from the earlier searches}\label{d4m:middle}

The four inputs in this chapter have short descriptions in terms of
paths or common neighbours. In each case we identify the graph of
the winning step and prove its bound. This avoids any dependence on
an earlier, weaker bound carried in the same file.

For an asserted exponent $b$, suppose that $\ex(n,F)/n^b$ is
unbounded. Proposition~\ref{prop:regular} gives $F$-free bipartite
graphs with both shores of size $\Theta(N)$, degrees between $d$
and $\Delta=O(d)$, and $d/N^{b-1}\to\infty$. We work in these
graphs throughout. A witness for a set of rows is a column
adjacent to all of them. Different target columns must always be
assigned distinct witnesses.

\section{Two cycles sharing a vertex}\label{d4m:adj}

The last step for \code{R03-A03} gives the following list of
original labels in local order, starting at zero,
\[
                (10,12,8,9,7,11,0,2,6,3,5,1,4).
\]
In local labels put $u=0$, $v=6$ and $w=1$. The entire graph
consists of the edge $vw$ and four internally disjoint paths
\[
\begin{array}{lll}
u\text{ to }v & (0,7,2,6) & (0,8,3,6)\\
u\text{ to }w & (0,9,4,11,1) & (0,10,5,12,1).
\end{array}
\]
The cycles of lengths six and eight share the vertex $u$.
The three operations in the stored path tree have perimeters
$6,8,8$. The following direct argument uses only this particular
tree.

\begin{proposition}\label{d4m:adjthm}
The graph of \code{R03-A03} satisfies $\ex(n,F)=O(n^{4/3})$.
\end{proposition}
\begin{proof}
Call $(x,y)$ rich if twenty internally disjoint simple paths of
length three join $x$ and $y$. Whenever $x\ne z$, at most two
neighbours $y$ of $z$ can make $(x,y)$ rich. Indeed, given three
such neighbours, use two paths to the first and one to each of
the others. At every step avoid $z$, the other endpoints and the
interiors already used. Each excluded vertex blocks at most one path in the current family, and we exclude fewer than twenty vertices. Appending the last
edge to $z$ on the two single paths gives the two paths of length
four. The first neighbour supplies the edge to $z$.

Write $p_j(x,y)=(A^j)_{xy}$ for the number of walks of length $j$
in the host with adjacency matrix $A$, and put
$Z_j=\sum_{x,y}p_j(x,y)^2=\operatorname{tr} A^{2j}$.
We claim that $Z_3=O(\Delta Z_2)$.

For a rich pair separate the summand $z=x$ in
$p_3(x,y)=\sum_{z\in\Nbr(y)}p_2(x,z)$. Cauchy--Schwarz gives
\[
 \sum_{\rm rich}p_3(x,y)^2
 \le 2\sum_x \deg(x)^3+
 2\Delta\sum_{x\ne z} p_2(x,z)^2
 \big|\{y\in\Nbr(z):(x,y)\text{ rich}\}\big|
 \le 6\Delta Z_2 .
\]
Here $\sum_x\deg(x)^2\le Z_2$ accounts for the diagonal.
For every other pair with a three-walk, take a maximal internally
disjoint family of simple three-paths. The set $S$ of its interior
vertices together with $x,y$ has size at most forty. Every three-walk
has an interior vertex in $S$, since a nonsimple three-walk in a
bipartite graph repeats an endpoint. Thus
\[
 p_3(x,y)^2\le
 80\left(\sum_{z\in S\cap\Nbr(y)}p_2(x,z)^2
       +\sum_{z\in S\cap\Nbr(x)}p_2(z,y)^2\right).
\]
Drop the restrictions $z\in S$ and sum over all pairs. Each sum
on the right contributes at most $\Delta Z_2$ before the factor
eighty. This proves the claim.

Cauchy--Schwarz on the eigenvalues gives $Z_2^2\le Z_1Z_3$.
Since $Z_1=O(Nd)$ and the largest eigenvalue is at least $d$,
we get $d^6\le Z_3\lesssim \Delta^2 Z_1\lesssim Nd^3$.
This contradicts $d/N^{1/3}\to\infty$.
\end{proof}

\section{Eight witnesses for a grid}\label{d4m:grid}

In \code{h152\_multiroot\_grid} partition the rows into
$\{0,1\},\{2,3\},\{4,5\}$. Each transversal of these pairs
is the neighbourhood of one column. Thus $F$ is the incidence
graph of the complete tripartite $3$-graph with two vertices
in each part.

\begin{proposition}\label{d4m:gridthm}
The incidence graph above satisfies $\ex(n,F)=O(n^{18/11})$.
\end{proposition}
\begin{proof}
In the neighbourhood of a column, every six rows contain a
triple with fewer than eight witnesses. Otherwise partition the
six rows into three pairs and choose a new witness for each
transversal greedily. Double counting six-sets and their triples
therefore gives a positive proportion of triples with one to
seven witnesses in every such neighbourhood. Counting over
columns and dividing by at most seven, we find $\Omega(Nd^3)$
distinct triples of this kind.

Start with one labelled triple. Double each of its three classes
in turn, retaining all transversals. Count injective row assignments
in which each transversal has one to seven witnesses and the
\emph{whole sets} of witnesses of distinct transversals are disjoint.
Write $P_h$ for their number on $h$ rows. We just proved
$P_3\gtrsim Nd^3$.

At a doubling step fix the images of all rows except the one
to be copied. If the class of assignments so obtained has size
$a$, start with any one of the $a$ choices. Exclude every old
row and every neighbour of every old witness from the choices
for the copy. This costs $O(d)$ choices. The second assignment
certifies disjointness among the newly created transversals.
Each of them contains the new row, so the exclusions give
disjointness also from every old witness set. The resulting
assignment determines both choices. Consequently
\[
           P_{h+1}\ge\sum a^2-O(d)P_h
                \ge P_h^2/N^{h-1}-O(d)P_h .
\]
The growth term can be used whenever $P_h/(N^{h-1}d)\to\infty$.
Here are the successive lower bounds up to constant factors.
\[
\begin{array}{c|ccc}
h &3&4&5\\ \hline
 P_h & Nd^3 &d^6& d^{12}/N^3\\
 P_h/(N^{h-1}d)&d^2/N&d^5/N^3&d^{11}/N^7
\end{array}
\]
For $d/N^{7/11}\to\infty$ each ratio tends to infinity, so the
induction gives $P_6\gtrsim d^{24}/N^{10}>0$. Choosing one
witness per transversal now gives the forbidden graph.
\end{proof}

In the stored order the three pairs are $\{0,5\},\{1,4\},\{2,3\}$.
The block \code{bridge0} uses the three possible failures of growth.
It gives the degree exponent at most $\max\{1/2,3/5,7/11\}=7/11$.
The separate square branch at $1/2$ cannot increase this bound.

\section{One common column and three further triples}\label{d4m:pairs}

The columns of \code{h162\_shared\_remote5}, in input order,
require the following sets of rows, with braces suppressed,
\[
                  01234,\ 012,\ 013,\ 014,\ 23,\ 24,\ 34.
\]
The last three pairs each meet two different triples away from
the common pair $01$. Choosing three witnesses for the triples
alone does not guarantee that these pairs can be completed.

\begin{proposition}\label{d4m:pairsthm}
This graph satisfies $\ex(n,F)=O(n^{8/5})$.
\end{proposition}
\begin{proof}
Put $B=20$. Call a pair of rows light if it has fewer than $B$
witnesses. Summed over all column neighbourhoods, the number
of light pairs is $O(N^2)$, since each light pair occurs
fewer than $B$ times. Averaging over the $\Theta(N)$ columns
gives a column $t$ whose neighbourhood contains $O(N)$ such pairs. Delete from this
neighbourhood the rows with more than $C N/d$ light partners
there. For $C$ large enough the remaining set $S$ has size
$\Theta(d)$. Reserve $t$ for the first column.

For each column $z\ne t$, divide $\Nbr(z)\cap S$ into disjoint
blocks of length $L=\lfloor c d^2/N\rfloor$, dropping a final
short block. There are $\Theta(d^2)$ incidences before division,
using the minimum degree in the original host on the rows
of $S$ and excluding $t$. At most $NL$ are lost, so small fixed $c>0$ gives
$\Theta(d^2/L)$ blocks. Each light pair belongs to fewer than
$B$ blocks. For any fixed $\epsilon>0$, discard blocks with more
than $\epsilon L^2$ light pairs. Their number is
$O(N/(\epsilon L^2))=o(d^2/L)$, since $d/N^{3/5}\to\infty$.
In particular $L\to\infty$.

Fix a small constant $\gamma>0$ and then
$\sqrt\epsilon<\gamma/100$. Suppose first that some surviving
block contains at least $\gamma L^3$ triples with at least $B$
witnesses. Delete the rows with more than $\sqrt\epsilon L$
light partners in the block. This loses at most
$2\sqrt\epsilon L^3$ triples. Some pair of remaining rows
extends to at least $\gamma L$ such triples by averaging over
pairs. Take it as $01$. Choose three distinct extensions,
avoiding the light partners of all previously chosen extensions.
At each step at most $2+2\sqrt\epsilon L$ choices are excluded.
The three triples and the three last pairs each have at least
$B$ witnesses, so we can realize the six remaining columns
greedily.

Otherwise every surviving block has $\Omega(L^3)$ triples
with fewer than $B$ witnesses and no light pair. Indeed at
most $\epsilon L^3$ triples contain a light pair, and we may
take $\gamma<1/100$. Each counted triple occurs in fewer than
$B$ blocks. Keep one block per triple and colour it by the
corresponding column $z$. This gives $\Omega(d^2L^2)$ distinct
triples. Some pair $01$ thus has $\Omega(L^2)$ extensions in
$S$. A single colour supplies at most $L$ extensions of that
pair, since its blocks are disjoint. Select three distinct
extensions, each time avoiding previously used colours, rows
and the light partners of earlier extensions. The total cost
at any step is $O(L+1+N/d)=o(L^2)$, since
\[
                      L^2/(N/d)\asymp d^5/N^3\to\infty .
\]
Use the three selected colours for the triples. The remaining
pair witnesses can be taken greedily, avoiding these colours
and $t$. This completes the embedding in both cases.
\end{proof}

For this input it suffices to choose the single pair with many
extensions. The elimination order in \code{sharedPairs0} puts
the three other rows on this pair. The finite check reconstructs
the order with the last three demands set aside, then checks
all three demands against the original matrix.

\section{Which argument proves the bound for F37?}\label{d4m:f37}

The scalar rule at the bottom of the archive for \code{F37}
has value $5/3$. The last comparison is made in the
\code{critical140} certificate. Its winning argument is
\code{split} with parameter \code{third} equal to zero, and the
winning exponent is $17/11$. We verify the particular injection
and give the counting argument in the language of
Chapter~\ref{ch:marked}.

\begin{proposition}\label{d4m:f37thm}
The graph of \code{F37} satisfies $\ex(n,F)=O(n^{17/11})$.
\end{proposition}
\begin{proof}
Write the six input rows as $(u,i,X,b,j,v)$ and the seven
columns as $(E,s,B,w,C,r,D)$. The archived roles of $u,v$ are
the two extra common neighbours of $D,C$, and $b$ is an extra
common neighbour of $B,C$. The three labels $s,w,r$ have
neighbour pairs $(j,v),(j,u),(X,u)$, respectively.

Apply strong reduction to $s,w,r,b,u,v$ in that order,
or $7,9,11,3,0,5$ in input labels. The first four deletions
request the three pairs just listed and $(B,C)$. Deleting
$u$ requires the pair $C,D$ with both $j$ and $X$ as good
centres. Deleting $v$ requires $j$ again. The surviving
incidences and requests are
\[
\begin{array}{c|ccc}
 & X&i&j\\ \hline
D & 1&1&1\\
E & 1&1&1\\
B & 1&1&0\\
C & 1&0&1
\end{array}
\qquad
 (B,C;*),\qquad (C,D;X),\qquad (C,D;j).
\]
In particular the entry $CX$ was inserted to supply a named
centre. It need not be an edge of the input.

The following maps into Definition~\ref{mk:templates} give the
two tests. Each row of the table uses its own template labels.
\[
\begin{array}{c|ccccccc}
\text{input label}&i&X&j&E&B&C&D\\ \hline
\text{list},\ k=1&i&X&j&E&b_0&C&D\\
\text{return},\ r=3&D&E&C&j_0&j_1&X&j_2
\end{array}
\]
The list supplies the anonymous pair at centre $X$. In the
return test the two named demands have tips $X,j_2$ with
centres $E,C$, and the anonymous one has tips $j_1,X$.
No wedge between two distinct $j_a$ is needed.
Theorem~\ref{mk:main} proves the bound.
\end{proof}

\term{Matching the eight inequalities.}
In the proof of Theorem~\ref{mk:main} take $G_1=\sum g$ after
discarding small groups, $T=\sum g^2$, $W=W_0$ and
$\mu=d^2/N$. Let $A$ count the occurring triples $(X,C,B)$
and $L$ be the maximum number of first columns $i$ per such
triple. The proof gives
\[
\begin{aligned}
d^2&=N\mu, & d^4&\lesssim J, & J&\lesssim G_1,
       &G_1^2&\lesssim Nd^2T,\\
 T\mu^2&\lesssim W, & A&\lesssim N^2, & Ld&\lesssim N,
       & W&\lesssim AL .
\end{aligned}
\]
For the last inequality the list recovers $D,E$ at bounded
cost, and the return test leaves at most two values of $j$.
These are the eight rows of the winning calculation, with
$G_1,A,L$ recorded as \code{G}, \code{bad}, \code{labels}.
Raise them in the displayed order to powers
$(2,2,2,1,1,1,1,1)/11$ and multiply. This gives
$d\lesssim N^{6/11}$. The argument uses the displayed
subgraph of the historical template and requires no assertion
about unused roles or about the weaker competing branches.

\section{Checking the four inputs}\label{d4m:checks}

The verifier reads the last deduction
for each of the four matrices. For the adjacent cycles it compares
the entire path decomposition with the input twice, first in the
new labels and then in the original ones. For the grid it starts
with a singleton edge set, performs the three doublings and
compares the eight resulting triples with the eight columns.
It recomputes the powers of $N$ and $d$ in the fibre estimates,
including the $O(d)$ exclusions. Omitting the latter term would
lose the reason for the stopping conditions.

For the common column it checks both the reserved witness and
the three pair demands even though the latter do not enter the
elimination. For \code{F37} the two maps and the strong reductions
are checked by the same finite routines as in the third register.
The program then checks all eight inequalities against the
displayed formulas and adds them with the recorded rational
multipliers, verifying cancellation of every auxiliary quantity.

A separate test changes one matrix
entry at a time, updating the corresponding input data before
applying the case check. It also changes the witnesses or the
rational calculations while leaving the matrix fixed.
\begin{center}
\small
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Input & Entry changes & Proof changes\\
\midrule
Adjacent cycles & 42 & 2\\
Grid & 48 & 12\\
Common column & 35 & 6\\
\code{F37} & 42 & 16\\
\midrule
Total & 167 & 36\\
\bottomrule
\end{tabular*}
\end{center}
All 203 tests give a rejection. The entry changes test the
identity of the graph for which the proof was written. A change
deleting an edge, for instance, preserves the upper bound by
monotonicity even though the resulting input no longer agrees
with the displayed matrix.
\space% End chapters/middle.tex
% Begin chapters/trees.tex
\chapter{The seven remaining tree proofs}\label{d4t:trees}

The last seven tree records illustrate three different uses of a
cycle. A square transfers a bound from a link to its host. A
six-cycle can serve as a starting graph for a sequence of path
insertions. In the last example we must count six-cycles inside
many links and retain only those that satisfy two further
common-neighbour conditions.

\begin{theorem}\label{d4t:all}
For the original inputs below, $\ex(n,F)=O_F(n^b)$ with $b$ as
in the last column.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Input & Construction & Child bound(s) & $b$\\
\midrule
\code{R03-R07} & Two anchors & $17/11$ & $27/16$\\
\code{R02-B08} & Two anchors & $17/11$ & $27/16$\\
\code{R02-C03} & Two anchors & $3/2$ & $5/3$\\
\code{extra57\_034} & Shared edge & $17/11,\ 3/2$ & $17/11$\\
\code{R03-A01} & Antipodal insertions & --- & $4/3$\\
\code{R10-C07} & Shared edge after completion & $7/5,\ 4/3$ & $7/5$\\
\code{extra57\_054} & Five fixed labels & --- & $13/8$\\
\bottomrule
\end{tabular*}
\end{center}
\end{theorem}

\section{The three lifts and one join}

In the first three cases remove the row and column in the following
display. The residual graphs $H$ are connected. Retain the original
order within each shore and then renumber from zero.
\[
\begin{array}{ccl}
 A&(2,7)&\mathtt{010010/110110/011100/011011/100001/110101}\\
 B&(0,5)&\mathtt{0111/1110/1110/1101}\\
 C&(2,9)&\mathtt{0111/1001/1110/0111}
\end{array}
\]
If $\ex(n,H)=O(n^a)$, then $b=1+1/(3-a)$ suffices. Indeed,
if the bound fails take the sequence in
Proposition~\ref{prop:regular} with $d/N^{b-1}\to\infty$.
For each host edge $uv$ the graph between
$\Nbr(u)\setminus\{v\}$ and $\Nbr(v)\setminus\{u\}$ avoids $H$.
Connectedness gives a single choice of direction for the restored
pair, whether or not the deleted labels were adjacent. Each link
has $O(d^a)$ edges. As $d^2/N\to\infty$, the host has
$\Omega(d^4)$ squares. Summing the link sizes counts each square
four times, giving $d^4\lesssim Nd^{1+a}$, a contradiction.
Equivalently one can take a link with the most edges and peel to
minimum degree at least a constant times its edge count divided
by its order. This justifies the intermediate degree in the
recorded elimination without a logarithmic loss.

\clearpage
\term{The fourth input.}
In \code{extra57\_034} the two ordered parts are
\[
 (0,1,2,4,5,6,7,9,10),\qquad(1,3,5,8,11).
\]
They meet in the edge $(1,5)$ and cover every edge. In this order
the matrices are
\[
 D=\mathtt{11110/11111/00011/01101},\qquad \mathtt{111/111}.
\] For the latter the prescribed-shore
bound is $O(n^{3/2})$ by counting pairs of neighbours. The proof
of Proposition~\ref{tr:join} preserves constants, since each bad
edge survives the restriction with probability bounded away
from zero. Thus the bound for $D$ below suffices.

\term{Short lists for $A,B,D$.}
Here are both tests for each residual matrix. Delete the displayed
local labels in order, then read the images in increasing order of
the survivors. In the triple test $c$ is the unique shared column,
and $b_{aj}$ is private column $j$ in block $a$.
\[
\begin{array}{ccll}
 &\text{test}&\text{deletions}&\text{images}\\ \hline
 A&\text{list}&0,4,6,8,10&D,b_0,C,E,X,i,j\\
  &\text{return}&0,4,6,8,2&D,E,C,X,j_0,j_2,j_1\\
 B&\text{list}&7&C,D,E,b_0,i,X,j\\
  &\text{triple}&\varnothing&c,b_{00},b_{01},b_{10},y,x,z_0,z_1\\
 D&\text{list}&2&i,X,j,b_1,D,E,b_0,C\\
  &\text{triple}&\varnothing&y,x,z_1,z_0,b_{02},b_{00},b_{01},b_{10},c
\end{array}
\]
For example the surviving requests for $A$ are
$(1,3;7),(1,5;11),(2,3;*)$ for the list and
$(1,5;11),(7,9;3),(7,10;*)$ for the return. Substitution gives
the required wedges of Definition~\ref{mk:templates}. The lists
for $B,D$ require only $(0,3;*)$ and $(7,8;*)$, respectively.
Theorem~\ref{mk:main} gives $a=17/11$ in all three cases.

\term{An overlap test for $C$.}
Start with the square $Q$ on $0,1$ against $2,3$. Add $4$ at
$0,1$, then $5$ at $2,3$. With roots $4,5$ there are fifteen
overlaps missing at least one position of $Q$. The following
colourings, written in local input order, cover them. The second
line gives the numbers first covered in this order, by the two
conditions preceding Lemma~\ref{exd:private}.
\begingroup\small
\[
\begin{array}{cccccccc}
 00512234&01154232&0{*}154232&00513234&
 01154233&0{*}154233&0051{*}234&0151{*}234\\
 4&2&2&2&1&1&2&1
\end{array}
\]
\endgroup
Theorem~\ref{exd:overlap} now gives $a=3/2$.

\clearpage
\section{Four insertions in a hexagon}\label{d4t:arcs}

Number a six-cycle cyclically from $0$ to $5$. At each step insert
a path of length three between the ends of the two displayed paths.
Give its internal vertices the next two available labels in order.
The first three steps are common to both inputs.
\[
\begin{array}{c|c|c|c}
 &\text{first half}&\text{second half}&\text{new path}\\ \hline
1&0,1,2,3&0,5,4,3&0,6,7,3\\
2&1,0,5,4&1,2,3,4&1,8,9,4\\
3&0,1,8,9&0,5,4,9&0,10,11,9\\
4\ (\mathrm{A01})&2,1,0,5&2,3,4,5&2,12,13,5\\
4\ (\mathrm{C07})&1,0,6,7&1,2,3,7&1,12,13,7
\end{array}
\]
Each pair of halves is already present and shares just its ends.
The proof of Lemma~\ref{tr:polygon} gives the prescribed-shore
bound $O(n^{4/3})$ at the endpoint. Indeed, in the absence of
the template, $Z_3\lesssim dZ_2$, $Z_2^2\le Z_1Z_3$ and
$Z_1\lesssim Nd$, whence $d^6\le Z_3\lesssim Nd^3$.
The images for \code{R03-A01} in the original order are
\[
           (2,13,4,8,7,11,0,\ 3,10,12,9,5,1,6).
\]

\term{An edge added before splitting.}
In \code{R10-C07} add $(12,28)$ and take the parts in the orders
\[
\begin{aligned}
 I&=(21,24,28,26,20,25,27,\ 12,3,8,16,4,15,0,9,14,13,2),\\
 J&=(28,23,22,19,29,17,18,\ 12,10,11,5,6,7,1).
\end{aligned}
\]
Every edge lies in a part and their intersection is the added
edge with its ends. For $J$ the images in the second template are
\[
             (4,7,0,2,8,11,12,\ 3,9,1,5,6,13,10).
\]
The injection respects a single orientation of the parts. This
gives the bound for either prescribed direction at the shared
edge in the blocking argument.

For $I$ add one more edge $(12,27)$. The result consists of five
spiders with common leaves $12,21,24$. The centres, in order, are
$28,26,20,25,27$. Each centre meets $12$ directly and reaches
$21,24$ by paths of length two. The pairs of intermediate
vertices are $(3,8),(16,0),(4,9),(15,14),(13,2)$.
By [JQ, Theorem 1.15] with $s=3,t=5,k=2,b=1$, the bound for
$I$ is $O(n^{1+2/5})$. Apply the proof of
Proposition~\ref{tr:join} with $J$ as the prescribed second part,
then drop the added edges.

\clearpage
\section{Seven finite tests for the last input}\label{d4t:rim}

It remains to prove the bound $13/8$ for \code{extra57\_054},
whose matrix is
\[
                  \mathtt{1100010/1001100/0101010/1011111/1110101}.
\]
Call this graph $F$. We count copies of a graph $T$ with central
edge $Dy$ and rim $i,C,x,E,z,B$ in cyclic order. Every rim vertex
also sees the opposite centre. The prescribed neighbourhoods are
\[
 \begin{array}{c|cccc}
        &B&C&D&E\\ \hline
        &i,y,z&i,x,y&i,x,y,z&x,y,z
 \end{array}
\]
For a graph $H$ let $A_t(H,S)$ consist of $t$ copies identified
precisely at the labels in $S$, with all other vertices private.

\begin{enumerate}
\item In $T$ add three copies each of $C$ and $i$, with their
original neighbours. Require no edges between the new vertices.
Call this graph $L$.
\item Restrict $T$ to $B,C,D,E,y,z$ and adjoin three columns
meeting all four rows to obtain $H$. For
$U=\varnothing,\{C\},\{E\}$ use
$H_U=A_3(H,\{B,D,y,z\}\cup U)$.
\item For the same $U$ use $T_U=A_t(T,\{B,D,i,x,z\}\cup U)$,
where $t=3$ for $U=\varnothing$ and $t=4$ otherwise.
\end{enumerate}

The following injections show that all seven graphs contain $F$.
Subscripts number private copies from zero. In $p_{aj}$ the
attached column has index $a$ in copy $j$. The entry for
$T_\varnothing$ interchanges the shores.
\begingroup\small
\[
\begin{array}{c|ccccc|ccccccc}
 &\multicolumn{5}{c|}{\text{row images}}&
  \multicolumn{7}{c}{\text{column images}}\\\hline
 L&C_0&D&E&B&C&i&x&i_1&z&i_0&y&i_2\\
 H_\varnothing&C_0&E_1&E_0&B&D&y&p_{00}&p_{02}&z&p_{01}&p_{10}&p_{11}\\
 H_C&D&E_0&E_1&B&C&p_{00}&p_{01}&p_{02}&y&p_{10}&p_{11}&p_{12}\\
 H_E&E&C_0&C_1&B&D&p_{00}&p_{01}&p_{02}&y&p_{10}&p_{11}&p_{12}\\
 T_\varnothing&y_1&y_0&z&x&i&D&B&C_1&E_0&C_0&E_1&C_2\\
 T_C&E_0&D&E_1&B&C&y_0&x&y_2&y_1&i&z&y_3\\
 T_E&C_0&E&C_1&B&D&y_0&x&y_3&y_1&y_2&i&z
\end{array}
\]
\endgroup

To see why a fixed set may have to grow, suppose $r$ labels
are still free and no $t$ assignments have disjoint free images.
A maximal disjoint family uses at most $(t-1)r$ vertices. Every
assignment hits their union at some free label. If $M(S)$ bounds
the number of assignments when $S$ is fixed, we can therefore
take
\[
                 M(S)=(t-1)r\sum_{v\ {\rm free}} M(S\cup\{v\}).
\]
Here the width $t$ may depend on $S$, and the sum runs only
over the remaining free labels.

\clearpage
\section{Two bounded multiplicities}

Suppose the bound for $F$ fails. Use Proposition~\ref{prop:regular}
to obtain $F$-free bipartite hosts $G$ with degrees $\Theta(d)$,
$\Theta(Nd)$ edges and $d/N^{5/8}\to\infty$. Write $h$ for common
degree in $G$ and $J$ for the number of unordered squares. On
either shore $\sum_{a\ne b}h(a,b)\asymp Nd^2$ by counting wedges. Consequently
\[
           J\gtrsim d^4,\qquad
           \sum_{a\ne b}h(a,b)^2\lesssim J
\]
by Cauchy--Schwarz and $d^2/N\to\infty$.

\term{A fixed edge in the link.}
Fix distinct $B,D$ and distinct $y,z$ with all four incidences.
There are at most $16$ ordered pairs $C,E$ of further distinct
rows with $Cy,Ey,Ez$ present and $h(B,C,D,E)\ge18$. Indeed,
whether neither or one of $C,E$ has been fixed, three assignments
disjoint on the remaining labels would give the corresponding
$H_U$. Choose the nine private columns successively from the
respective common neighbourhoods, avoiding $y,z$ and earlier
choices. As $18>2+8$ these choices are possible. Both labels fixed
give multiplicity one. With one free label the recurrence gives
two, and with two free labels it gives $4(2+2)=16$.

\term{A choice of centre.}
Call an injective copy of $T$ good if both
$h(B,C,D,E)$ and $h(i,x,y,z)$ are below $18$.
Fix $B,D,i,x,z$ and retain one good extension for each possible
$y$. If $y$ is fixed the multiplicity is at most one. If $C,E$
are both fixed there are at most $17$ choices by goodness.
Otherwise disjoint assignments of the required width would give
$T_U$. With $C$ or $E$ fixed the bound is $6(1+17)=108$. Thus
the number of possible $y$ is at most $6(1+108+108)=1302$.

\term{Recovering the rim.}
A rim vertex is light if its three prescribed neighbours have
fewer than seven common neighbours. Two adjacent vertices cannot
both fail to be light. By a symmetry of $T$, possibly exchanging
shores, we could then clone $C,i$ three times each after avoiding
the four used vertices per shore, giving $L$. Hence at least
three vertices are light. Two on one shore can be renamed $C,E$
at bounded cost. Count all labelled good copies in both directions,
writing their number as $W$. Given $B,D$, choose $i,z$ in their
common neighbourhood and $x$ at $D$. There are boundedly many
choices of $y$ and then of the light vertices $C,E$. Thus
\begin{equation}\label{d4t:wu}
              W\lesssim d\sum_{B\ne D} h(B,D)^2\lesssim dJ.
\end{equation}

\clearpage
\section{Keeping good cycles in many links}

For each edge $Dy$ take the link between $\Nbr(y)\setminus\{D\}$
and $\Nbr(D)\setminus\{y\}$. Its edge count $m$ sums to $4J$
over all centre edges, taking one orientation per edge. Keep
links with $m\ge cJ/(Nd)$, so that their total $m$ is
$\Omega(J)$ for a small fixed $c>0$. In each such link peel vertices
of degree below $q=c'm/d$. For small $c'>0$ at most half the
edges are lost, since the link has $O(d)$ vertices. Uniformly,
\[
          q\gtrsim Q:=J/(Nd^2)\gtrsim d^2/N,\qquad
          d/q^3\lesssim N^3/d^5=o(1).
\]
For degrees $a_v$ in the pruned link use the symmetric matrix
$P$ whose edge entries are $(a_v a_w)^{-1/2}$ and other entries
zero. Put $Z=\operatorname{tr}(P^6)\ge1$, using the eigenvector
$(\sqrt{a_v})_v$ of eigenvalue one.

\term{Repetitions.}
Equal slots on the six-cycle have cyclic distance two by
bipartiteness. For each possible return point $v$ its contribution
is $(P^2)_{vv}(P^4)_{vv}$. Here $(P^2)_{vv}=\sum_{w\sim v}
1/(a_va_w)\le1/q$, so $\operatorname{tr}(P^2)=O(d/q)$.
Taking a union bound over the slots gives
\[
 \frac6q\operatorname{tr}(P^4)
 \le\frac6q\sqrt{\operatorname{tr}(P^2) Z}
 \lesssim \sqrt{d/q^3}\sqrt Z=o(Z).
\]

\term{Large common neighbourhoods.}
Here $h$ is always measured in the original host. Fix distinct
rim rows $B,C,E$ with $h(B,C,D,E)\ge18$ in $G$.
Write $p,r,u$ for the pruned link codegrees of $(B,C),(C,E),(E,B)$.
Each walk has weight equal to the product of the reciprocal degrees
at its six slots. Since $p\le a_C$ and $r\le a_E$, the weight
summed over $i,x,z$ is at most
\[
            \frac{pru}{a_Ba_Ca_Eq^3}\le\frac{u}{a_Bq^3}.
\]
For fixed $B$, count $z$ first. Each of the $a_B$ choices permits
at most $16$ pairs $C,E$ by the first multiplicity bound, so
$\sum_{C,E}u\le16a_B$ on the offending triples. Summing over $B$
costs $O(d/q^3)=o(1)$. Interchanging shores treats the other
failure. Rotations and directions contribute only fixed factors.

Each remaining walk weighs at most $q^{-6}$ and gives a good
copy with its specified centre. One copy occurs in at most twelve
cyclic orders and directions. Since $\sum q\gtrsim J/d$ over
the retained links, the power mean inequality on $O(Nd)$ links gives
\[
       W\gtrsim\sum q^6 Z\gtrsim
          \frac{J^6}{N^5d^{11}}=\frac{JQ^5}{d}.
\]
Together with \eqref{d4t:wu} this gives $Q^5\lesssim d^2$ and
$d^8\lesssim N^5$, a contradiction. This proves
Theorem~\ref{d4t:all}. The independent finite checks
verify the maps and the rational eliminations separately.
% End chapters/trees.tex
% Begin chapters/finalreg.tex
\chapter{What the four registers prove}\label{d4:reg}

Two graphs in the last register have upper exponent $4/3$.
Their proofs use different families of paths, but their lower
bounds have the same explanation. Both graphs contain a six-cycle.
For comparison, \code{R10-C07} contains the cycle
$(0,24,9,20,12,26)$. The upper bound $7/5$ still leaves a gap
there.

\section{The two matching lower bounds}\label{d4:lower}

\begin{center}
\begin{tikzpicture}[x=1.04cm,y=1.00cm,
  v/.style={circle,draw=ink,fill=white,text=ink,minimum size=5.15mm,inner sep=0pt,font=\sffamily\scriptsize},
  w/.style={v,fill=accent,draw=accent,text=white},
  plain/.style={color=ink!73,line width=.7pt,line join=round},
  cyc/.style={color=accent,line width=1.4pt,line join=round}]
\begin{scope}
\foreach \a/\x/\y in {0/0/3.6,7/2/4.4,2/4/3.6,11/0/1.2,1/0/2,9/0/2.8,10/4/1.2,5/3.37/.93,8/2.7/.66,6/2/.4,12/1.15/2.91,3/2.85/1.89,4/5.28/4.65,13/5.28/.15}
 \coordinate (a\a) at (\x,\y);
\draw[plain] (a2)--(a10)--(a5)--(a8)--(a6)--(a11)
 (a0)--(a12)--(a3)--(a10) (a7)--(a4)--(a13)--(a6);
\draw[cyc,preaction={draw=white,line width=3.7pt}] (a0)--(a7)--(a2)--(a11)--(a1)--(a9)--cycle;
\foreach \a in {0,7,2,11,1,9}\node[w] at (a\a) {\a};
\foreach \a in {10,5,8,6,12,3,4,13}\node[v] at (a\a) {\a};
\node at (2.62,-.53) {\code{R03-A01}};
\end{scope}
\begin{scope}[shift={(6.62,0)}]
\foreach \a/\x/\y in {0/1.27/4.45,8/0/3.68,2/0/2.1,10/1.27/1.35,6/2.54/2.1,9/2.54/3.68,12/5.23/4.13,3/2.75/1.1,7/3.57/1.8,1/3.86/3.20,5/2.9/.1,11/5.16/.22,4/5.57/2}
 \coordinate (b\a) at (\x,\y);
\draw[plain] (b10)--(b3)--(b7)--(b1)--(b12)--(b0)
 (b10)--(b5)--(b11)--(b4)--(b12);
\draw[cyc] (b0)--(b8)--(b2)--(b10)--(b6)--(b9)--cycle;
\foreach \a in {0,8,2,10,6,9}\node[w] at (b\a) {\a};
\foreach \a in {3,7,1,12,5,11,4}\node[v] at (b\a) {\a};
\node at (2.78,-.53) {\code{R03-A03}};
\end{scope}
\end{tikzpicture}

\small The highlighted cycles use the original input labels.
\end{center}

\begin{theorem}\label{d4:exact}
For each of the two graphs above, $\ex(n,F)=\Theta(n^{4/3})$.
\end{theorem}
\begin{proof}
The upper bounds follow from Theorem~\ref{d4t:all} and
Proposition~\ref{d4m:adjthm}. For the lower bound, take the
four-dimensional vector space over the field of order $q=2^a$
with the nondegenerate alternating form
\[
        \langle x,y\rangle=x_1y_2-x_2y_1+x_3y_4-x_4y_3 .
\]
Join each one-dimensional subspace $P$ to the totally isotropic
two-dimensional subspaces containing it. Such planes correspond
to the points of $P^\perp/P$, so each point lies in $q+1$ planes.
Each plane contains $q+1$ points. Both parts therefore have
$M=(q^4-1)/(q-1)$ vertices.

Three distinct points on a six-cycle would be pairwise orthogonal.
They span a totally isotropic space $U$. Since $U\subseteq U^\perp$,
its dimension is at most two. Each pair spans the same plane,
contrary to the three distinct planes on the cycle. The incidence
graph thus avoids both targets. Take the largest power of two
with $2M\le n$ and add isolates. Then $q\asymp n^{1/3}$ and the
number of edges is $(q+1)M=\Omega(n^{4/3})$.
\end{proof}

\clearpage
\section{The fourth register}\label{d4:list}

Read $b$ on the original input, including all necessary outer
steps. Write $a$ for the exponent retained by the frozen A1
policy. The difference $a-b$ is a comparison of upper bounds
for the same matrix. It does not measure the distance to the
true exponent.

\begin{corollary}\label{d4:all}
For every entry in this table, $\ex(n,F)=O_F(n^b)$.
All 22 graphs are pairwise nonisomorphic.
\end{corollary}

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Input & Argument & $b$ & $a$ & $a-b$\\
\midrule
\code{R03-R03} & Seven triples & $253/152$ & $5/3$ & $1/456$ \\
\code{R03-R04} & Seven triples & $253/152$ & $5/3$ & $1/456$ \\
\code{R03-R05} & Seven triples & $253/152$ & $5/3$ & $1/456$ \\
\code{R03-R06} & Seven triples & $253/152$ & $5/3$ & $1/456$ \\
\code{R04-R02} & Seven triples & $253/152$ & $5/3$ & $1/456$ \\
\code{R04-R03} & Seven triples & $253/152$ & $5/3$ & $1/456$ \\
\code{R04-R04} & Seven triples & $253/152$ & $5/3$ & $1/456$ \\
\code{h009\_overlap\_split} & Nine triples & $73/44$ & $5/3$ & $1/132$ \\
\code{R05-R01} & Four-element edges & $24457/13987$ & $7/4$ & $81/55948$ \\
\code{R05-R02} & Four-element edges & $24457/13987$ & $7/4$ & $81/55948$ \\
\code{R05-R04} & Four-element edges & $24457/13987$ & $7/4$ & $81/55948$ \\
\midrule
\code{R03-A03} & Two cycles & $4/3$ & $7/5$ & $1/15$ \\
\code{h152\_multiroot\_grid} & Grid & $18/11$ & $5/3$ & $1/33$ \\
\code{h162\_shared\_remote5} & Common column & $8/5$ & $13/8$ & $1/40$ \\
\code{F37} & List and return & $17/11$ & $11/7$ & $2/77$ \\
\midrule
\code{R03-R07} & Two anchors & $27/16$ & $22/13$ & $1/208$ \\
\code{R02-B08} & Two anchors & $27/16$ & $17/10$ & $1/80$ \\
\code{R02-C03} & Two anchors & $5/3$ & $17/10$ & $1/30$ \\
\code{extra57\_034} & Shared edge & $17/11$ & $11/7$ & $2/77$ \\
\code{R03-A01} & Hexagon & $4/3$ & $14/9$ & $2/9$ \\
\code{R10-C07} & Hexagon and spider & $7/5$ & $3/2$ & $1/10$ \\
\code{extra57\_054} & Six-cycle in a link & $13/8$ & $5/3$ & $1/24$ \\
\bottomrule
\end{tabular*}
\end{center}

\begin{proof}
The first eleven entries follow from Theorem~\ref{d4e:main}.
The next four use Propositions~\ref{d4m:adjthm},
\ref{d4m:gridthm}, \ref{d4m:pairsthm} and~\ref{d4m:f37thm}.
For the last seven use Theorem~\ref{d4t:all}. The isomorphism
test of Chapter~\ref{ch:register} exhausts all compatible
bijections on the original graphs, including exchanges of shores.
None of the 22 graphs occurs in the earlier registers.
\end{proof}

\clearpage
\section{What is checked in a splitting proof?}\label{rev:bridge}

Consider the last split of \code{R05-R04}. In the notation of
Chapter~\ref{d4e:early} its bridge has four labels $0346$.
There are ten possible five-sets containing both $0$ and $6$.
The set $01236$ omits $4$ and must still be checked. A collision
on it need not contain the bridge. The estimate
\eqref{d4e:bad4} pays for all ten sets, including this one.

The split check checks the short proof and reconstructs
the separate inequalities in the archive. Here is how to read a
row of the latter. The stored variable $w_3$ is $\eta$ times the
power of $\rho$, and $a_0=3\eta$ describes the lower cutoff.
With two further labels the ordinary fourth moment gives a gain
$(2/4)(\eta+a_0)$. The remaining share $3/4$ of Hölder gives
a gain $(3/4)5\eta$ from the size of the collision event. The
test for the set above is therefore
\[
 w_3-\tfrac12a_0-\tfrac{17}4\eta \le \tfrac3{16}.
\]
Substituting $w_3=(3652/27)\eta$ gives exactly the last comparison
of Chapter~\ref{d4e:early}. This row is tight. Its positive power
gap and $N^\eta\rho\to\infty$ together give the little-oh estimate.

\term{Why keep the dual?}
Write the reconstructed program as $Ax\le c$, $x\ge0$, with
one coordinate $\eta$ of $x$. The displayed point is feasible.
For each of the eleven programs the stored vector $y$ satisfies
\[
           y\ge0,\qquad A^{\mathsf T}y=e_\eta,\qquad
                        c^{\mathsf T}y=x_\eta .
\]
Thus every feasible $x'$ satisfies
$x'_\eta=y^{\mathsf T}Ax'\le y^{\mathsf T}c=x_\eta$.
This identifies the best saving in that particular program.
It gives no lower bound on $\ex(n,F)$.

\term{Finite checks.}
The eleven proofs contain 39 splits, 189 collision events, 190
inequalities and 95 nonzero dual entries, counted with repetitions.
The checker reads both shores, distinguishes the incidence points
from the witness labels and reconstructs all filter origins,
disjoint exposures within each factor, shares and coefficients.
It rejects 556 changes, including deletion of each collision event
in turn. Together with the 203 changes in Section~\ref{d4m:checks}
and 37 in the seven tree cases this gives 796 rejections.
A rejected change means that the altered witness fails a check.
The modified graph may still satisfy the same bound.

\clearpage
\section{All 235 conclusions}\label{d4:union}

\begin{theorem}[Final upper bounds in the held set]\label{d4:complete}
Let $k$ be any record marked \code{research-only} in the primary
A1 corpus at $B=100$. Let $F_k$ be its input graph and
$b_k$ its original final upper bound. Then
$\ex(n,F_k)=O_{F_k}(n^{b_k})$.
The following table assigns each key to the strongest of the
three types of conclusion distinguished here.
\end{theorem}

\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Conclusion & Records & Ordered matrices & Graphs\\
\midrule
$\ex(n,F_k)=\Theta_{F_k}(n^{b_k})$ &56&51&48\\
$\ex(n,F_k)=O_{F_k}(n^{b_k})$ &179&155&151\\
Exponent bound only &0&0&0\\
\midrule
Total &235&206&199\\
\bottomrule
\end{tabular*}
\end{center}

\begin{proof}
Theorem~\ref{reg:cases} proves 54 matching bounds using a square.
Theorem~\ref{kp:cases} supplies 67 final deductions with one key
already counted, \code{sample\_077}. Of the 66 new keys, 25 use
Theorem~\ref{kp:order} and 13 use Theorem~\ref{pr:partners}.
Both retain constants. For the shared edges the proof of
Proposition~\ref{tr:join} loses only a fixed factor. The other
piece is a square or, for \code{R09-R01}, the expansion with the
edge reversal in Chapter~\ref{kp:audit}. For the one lift in
these 38 cases use Corollary~\ref{kp:outer}. By summing the finite
bounds, Theorem~\ref{kp:endpoints} retains constants in the ten
fork and four weight cases. Theorem~\ref{pr:fourteen} proves
the fourteen transfer bounds, all on the original inputs. Thus all
66 additional keys have constant-factor bounds.

Theorem~\ref{m3:main} adds 93 constant-factor upper bounds.
Corollary~\ref{d4:all} adds 22 more, two with matching lower
bounds by Theorem~\ref{d4:exact}. This gives
\[
  54+2=56,\qquad 38+14+14=66,\qquad 66+93+20=179.
\]
The fourth check checks equality of the union with the
held key set and compares each original matrix and exponent.
The bijections in the combined register are verified on full adjacency
sets. The recorded bound and conclusion type agree within each
isomorphism class.
\end{proof}

\term{Scope of the conclusion.}
The unit of review is the final assertion for a fixed input.
For example, a direct count in Section~\ref{d4m:adj} replaces an
appeal to a general path construction. The theorem does not verify
every earlier competing proof, every use of a historical rule on
new matrices, or the convergence of a hierarchy. The status
assigned by the frozen executable is unchanged.
% End chapters/finalreg.tex
\partline{VIII\enspace Proofs and implementation}
% Begin chapters/reverse.tex
\chapter{Checking the dependencies}\label{ch:reverse}

Start with a single assertion, say $\ex(n,F)=O_F(n^{27/16})$.
What is the first fact one needs to recover? For \code{F32} the
answer is a bound with a constant on a graph of order ten. For
\code{F34} one needs the same exponent on a different graph, obtained
by joining two pieces. The agreement of the fractions explains
neither conclusion. The following checks start at the last line
of each proof.

\section{A claim has more than a number}\label{rev:strength}
For a fixed graph $F$ and $a>1$ write
\[
\begin{aligned}
 E_a(F)&:\quad \text{for every }\epsilon>0,\quad
    \ex(n,F)\le C_{F,\epsilon}n^{a+\epsilon},\\
 B_a(F)&:\quad \ex(n,F)\le C_F n^a,\\
 T_a(F)&:\quad B_a(F)\quad\text{and}\quad
    \ex(n,F)\ge c_F n^a\text{ for all sufficiently large }n .
\end{aligned}
\]
The constants are positive. Prescribing the shores gives a further
condition on upper estimates. The witness for $T_a$ is checked on
the original graph, including when $B_a$ was proved by adding edges.

\begin{proposition}[Keeping the endpoint]\label{rev:types}
Suppose a shared edge meets the hypotheses of
Proposition~\ref{tr:join}, with direction supplied as in
Remark~\ref{tr:direction} if necessary. At $b=\max(a_1,a_2)$
one obtains $B_b$ if each child attaining $b$ supplies $B_b$.
For a connected plain residual graph with no postponed or peeled
labels and $3/2\le a<2$, the two-anchor step sends $B_a$ to
$B_{1+1/(3-a)}$ and $E_a$ to $E_{1+1/(3-a)}$.
\end{proposition}
\begin{proof}
A smaller exponent $a_i<b$ allows the fixed choice
$\epsilon=(b-a_i)/2$. Use the finite blocking-set estimate of
Chapter~\ref{tr:chapter}. For the lift, each unthinned link has
order $O(d)$ and avoids the connected residual graph. The square
count gives $d^4\lesssim Nd^2+Nd^{1+a}$ as in
Chapter~\ref{d4t:trees}. Either $d^2\lesssim N$ or
$d^{3-a}\lesssim N$. The first bound also suffices. For $E_a$
apply this proof at $a+\epsilon<2$ and use continuity.
\end{proof}

Taking logarithms alone cannot yield the reverse implication
$E_a\Rightarrow B_a$. For instance $n^a\log n$ satisfies the
first numerical estimate and violates the second.

\clearpage
\section{Two deductions at the same exponent}\label{rev:two}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
box/.style={draw=accent,rounded corners=2pt,fill=paper,inner xsep=6pt,inner ysep=5pt,align=center,font=\small},
dependency/.style={-latex,thick,draw=muted},annotation/.style={font=\footnotesize\sffamily,text=muted}]
\node[box] (a) at (2.4,0) {\code{F32}\\$27/16$};
\node[box] (b) at (8.7,0) {\code{F34}\\$27/16$};
\node[box] (c) at (2.4,-1.9) {Fork orders\\$17/11$};
\node[box] (d) at (8.7,-1.9) {Shared edge\\$17/11$};
\node[box] (e) at (2.4,-3.8) {Summation over $h$\\Theorem~\ref{kp:endpoints}};
\node[box] (f) at (6.9,-3.8) {Two tips\\$17/11$};
\node[box] (g) at (10.5,-3.8) {Square\\$3/2$};
\draw[dependency](a)--node[annotation,right]{remove $3,7$}(c);
\draw[dependency](b)--node[annotation,right]{remove $6,7$}(d);
\draw[dependency](c)--(e);
\draw[dependency](d)--(f);
\draw[dependency](d)--(g);
\end{tikzpicture}

\small Arrows point to the facts required by a conclusion.
\end{center}

For \code{F32} the residual matrix is
$\mathtt{10100/01111/10011/11001/01011}$. It has ten vertices.
In the fork argument $H$ is constant. At the paired branch the
same weighted count is bounded by $O(N^2h)$ and $O(N^3/(dh))$.
Using their geometric mean in every bucket and then adding could
introduce a logarithm. Taking the smaller bound in each bucket
gives the convergent sum of Section~\ref{kp:sum}. All three
branches now supply the endpoint. The lift uses
\[
       1+\frac{1}{3-17/11}=1+\frac{11}{16}=\frac{27}{16}.
\]

For \code{F34} the common edge in the relabelled residual graph
is $(4,11)$. The child of larger exponent uses the two tip
injections in Chapter~\ref{kp:tips}. A square provides the
second orientation. The shared-edge argument preserves the
constant before the lift. The fork calculation is unnecessary
here, and the two tip injections alone would give no proof
for \code{F32}.

\term{Two ways to avoid a logarithm.}
Section~\ref{kp:sum} counts twice in each dyadic interval and
sums the smaller bounds. In Lemma~\ref{pr:projclean} we sum
over all roots and interval pairs with weights $1/(p_Pq_P)$.
The identity $J/N^2=\mu T$ pays for the interval width, and
$\rho$ controls repeated vertices. Only after \eqref{pr:score}
do we choose a piece. The two lists of fourteen inputs are disjoint.

\clearpage
\section{Does a proof invoke its own conclusion?}\label{rev:order}

Form an arrow $X\to Y$ when the deduction of $X$ needs $Y$.
Book order is a poor guide. A later example may explain an earlier
calculation, and a single section can use induction on a scale
invisible in the table of contents.

\term{The cube.}
Chapter~\ref{ch:logic} eliminates positive variables in a system
of inequalities. Chapter~\ref{ch:collision} proves the inequalities
by counting matching extensions. The count requires no prior
bound $8/5$ on the cube. One may delete the example in
Chapter~\ref{ch:logic} and still derive all three rows in
Section~\ref{q3case}. Theorem~\ref{lg:soundness} assumes sound
leaves. Invoking it to validate any one of these leaves would
be circular.

\term{The short lists.}
Chapter~\ref{ch:marked} calls Lemmas~\ref{rt:lem:marks}
and~\ref{rt:lem:reverse} from Chapter~\ref{rt:chapter}. The
first charges marked wedges at a fixed depth. The second restores
one deleted label at a time. Both are proved without the forest
theorem or the short-list estimate. Thus the apparent forward
reference introduces no cycle. Similarly, the two-hub proof
counts closed walks and matchings without invoking an earlier
numerical improvement.

\term{Bounds on opposite shores.}
In Chapter~\ref{m3:fan} let $P$ be a dyadic scale. Prove both
shore estimates at $P$ only after establishing both at $2P$
and above. Above the maximum degree the assertion is empty.
At fixed host size, the number of larger nonempty dyadic scales
strictly decreases in each recursive appeal. Interchanging the
shores at the same scale would fail this test.

\term{A finite dependency check.}
The lemma index records 63 manually identified groups
of arguments and their main premises. Add one node for each of
235 original assertions and one for their summary. Distinct
premises are counted once per node, with multiplicities retained
in the case traces. The 299 nodes have 714 arrows. For a node $v$
put
\[
 r(v)=1+\max_{v\to w}r(w),\qquad \max\varnothing=-1.
\]
The largest group rank is six and the summary has rank eight.
Along any directed cycle strict decrease would give $r(v)<r(v)$.
The program also checks that the summary has no path to the
conditional soundness theorem. The choice of premises and the
proofs internal to each group still require mathematical reading.

\clearpage
\subsection{Which inputs use a particular lemma?}\label{rev:branches}

Suppose one wants to check every application of
Lemma~\ref{mk:triple}. Theorem~\ref{mk:main} has two ways to bound
the last column $j$. After fixing $X,D,E,C$, the return test
gives fewer than $r$ choices. The triple test gives fewer than
$K'$ choices only because the large triple neighbourhoods were
removed earlier. Only the latter argument uses the lemma.
The guard proof in Theorem~\ref{m3:guardbound} also uses it.

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrc@{}}
\toprule
Tests & Register III & Register IV & Total & Uses Lemma~\ref{mk:triple}\\
\midrule
List and return & 39 & 2 & 41 & No\\
List and triple & 24 & 2 & 26 & Yes\\
Guard and triple & 14 & 0 & 14 & Yes\\
\bottomrule
\end{tabular*}
\end{center}

The two return cases in the fourth register are \code{F37} and
\mbox{\code{R03-R07}}. The two triple cases are \mbox{\code{R02-B08}} and
\mbox{\code{extra57\_034}}. In particular, follow Proposition~\ref{d4m:f37thm}
for \code{F37}, even though its archived deduction has a different
description. Thus $26+14=40$ of these 81 proofs use the lemma.
For a given input, the reverse index records whether the argument uses the triple lemma directly or through another proposition.

\term{A call through another proposition.}
For \code{sample\_077}, Proposition~\ref{exd:base} assigns colour
$*$ to the remaining columns. Finishing that assignment uses
the single-copy case of Theorem~\ref{exd:overlap}. The path in
the index, with ranks underneath, is
\[
 \underset{4}{\text{\code{sample\_077}}}
 \longrightarrow \underset{3}{\text{\code{exclusion}}}
 \longrightarrow \underset{2}{\text{\code{expand}}}
 \longrightarrow \underset{1}{\text{\code{regular}}}.
\]
Consequently the list of uses of \code{expand} includes this key in addition
to the 39 direct users. The square in the original matrix gives
the lower bound independently.

\term{Two sums.}
Theorem~\ref{kp:endpoints} treats ten fork proofs and four weight
proofs. Each input uses the estimates for its own family.
The two branches share a geometric sum. Their separate entries
in the index are \mbox{\code{summation\_fork}} and
\mbox{\code{summation\_weight}}.

\term{How to read the ranks.}
The index records the proof given here. An alternative proof of
the same numerical bound may pass through different lemmas.
In particular, a shorter path in this index says nothing about
the best possible exponent. The rank measures the longest
chain of registered premises, with one step for each arrow.

\clearpage
\section{Which graph has a degree bound?}\label{rev:hosts}

One regularization never gives all later graphs the same
minimum degree. If $G_0=K_{d,d}$, deleting $d-1$ edges at a
single vertex leaves $(1-o(1))e(G_0)$ edges and a vertex of
degree one. Even taking a full link can destroy a degree bound.
In a $d$-regular bipartite graph of girth at least six the link
of every edge is empty, since any link edge would close a square.

\begin{center}
\small\renewcommand{\arraystretch}{1.23}
\begin{tabularx}{\linewidth}{@{}lXX@{}}
\toprule
Object & Available estimate & Reason\\
\midrule
$G_0$ & $d\le\deg\le A_b d$ &
Maximize the normalized edge count, then delete and peel
in Proposition~\ref{prop:regular}.\\
Trimmed host & $e\gtrsim Nd$, $\Delta=O(d)$ &
Bound the cost of deletions. A new minimum needs another argument.\\
A full link & order $O(d)$ & Both sides are subsets of original neighbourhoods.\\
A retained link & $\delta\ge q$ & First retain sufficiently many edges, then peel with the stated threshold.\\
An old witness & Its original cutoffs & Keep the graph where each cutoff was proved, even if the last deletion removed the witness.\\
\bottomrule
\end{tabularx}
\end{center}

\term{A conditional cost.}
For a strong fork, $k$ witnesses a choice of $(B,k)$.
The size bound $|U^1_k|\ge H$ is in the intermediate graph
$G_1$. If the exceptional list has size at most $M_0$, at least
$|U^1_k|-M_0-1$ of these rows are nonrich partners of a possible
anchor. Each row has $O(N/d)$ such partners by the first cleaning.
For $H\ge2(M_0+1)$, dividing the two counts gives $O(N/d)$
choices of the anchor. Replacing $G_1$ by the last trimmed graph
would leave the denominator unjustified.

\term{Why a change of order is harmless.}
After regularizing a counterexample to $B_b$, use the new
$N$ and the ratio $d/N^{b-1}$ throughout. Its divergence follows
directly from Proposition~\ref{prop:regular}. A failure of $E_b$
allows one to regularize at a strictly larger exponent. In
neither case need the retained host occupy a fixed proportion of
the initial vertices.

\clearpage
\section{Where can a collision first occur?}\label{rev:loss}

A useful way of checking a subtraction is to take an arbitrary
failed extension and specify an event charging it. Overlap of
upper estimates for discarded terms is allowed. For a lower count
one must instead bound the number of descriptions of a surviving
object.

\term{Products and paths.}
A pair of injections can share several images. The exact equality
partition of the slots in Lemma~\ref{mom:partition} includes all
such coincidences. For a three-walk in Section~\ref{d4m:adj},
the term $p_2(x,x)$ must be separated in the rich case. In the
other case the hitting set includes the endpoints. Otherwise a
walk $x,u,x,y$ could escape a bound proved only for simple paths.

\term{Different branches.}
The product law on a forest in Chapter~\ref{rt:chapter} is used
before conditioning on success. At exposure of a new label, every
previous image, including those in other components, is forbidden.
In \eqref{pr:joint} the prefix fixes the forbidden set. The suffix
still has its walk law. Conditioning on success of either path
can change that law. Example~\ref{pr:trap} shows this even for
a singleton set. Charge each collision at its later exposure. In the fan argument, the richness test includes
column pairs from different petals.

\term{Two different kinds of diagonal.}
In a split from Chapter~\ref{d4e:early}, the two new positions can
have the same image. This literal diagonal has its own estimate.
Even for distinct images a witness may be shared. A new offending
$(r+1)$-set must contain both twins, since deleting either one
recovers a clean copy. Thus with $m$ positions the number of
tests is $\binom{m-2}{r-1}$. The 39 splits give precisely
\[
 7(1+3+6+10)+(1+3)+3(1+4+10)=189.
\]
The ten tests at the last split of \code{R05-R04} include the
five-set missing a bridge label on page~\pageref{rev:bridge}.

\term{Changing the order of summation.}
The exchange in \eqref{d4e:exchange} uses all clean positive
tuples with the symmetric seed filters. Keeping only a large
subfamily selected for one link could spoil the exchange. In
contrast, the estimate $1302$ in Chapter~\ref{d4t:trees} first
keeps a single completion for each value of $y$. It bounds distinct
centres. Once a centre is fixed, lightness separately bounds the
choices of $C,E$.

\clearpage
\section{From the printed claim back to the file}\label{rev:code}

The four printed registers contain 236 entries with one overlap.
There are 235 distinct held inputs. Their selected improvements
use 237 imports. The two extra calls are essential.

\term{Two shared edges.}
In \code{R03-R02} the two expansions meet at $(3,7)$.
The first piece has a reversal. In \code{R09-R01} fill $(5,9)$
before separating the partner proof from the expansion proof.
In the order of the second piece the ends are $0,7$. The image
list $(7,5,6,4,3,1,2,0)$ preserves adjacency and interchanges
these ends. This permits the prescribed extension at a good edge.
An identity permutation would preserve adjacency but leave this
step unjustified. The two upper bounds are $8/5$ and $3/2$.
Dropping the filled edge preserves their maximum.

\term{Scope differences found by comparison.}
The \code{book} search skips an empty core. On the one-edge
matrix $(1)$, a replay with an empty image and two pages passes
the frozen check at $8/5$. This is a valid but loose bound since
the extremal number is zero. Conversely, the earlier finite
expansion register tested the nonzero masks in its corpus.
The frozen checker also accepts a single-copy zero-mask witness
for \code{sample\_077}. Proposition~\ref{exd:base} supplies its
independent proof. A search, a replay predicate and a proof for
one particular graph answer different questions.

\term{What changed in the manuscript checker.}
For the seven tests of \code{extra57\_054} the previous width
test allowed an interval before checking maps and capacities.
The new check requests three copies for the clone, three for each
bundle, and widths $3,4,4$ for the three rim tests. These are
the widths used in the multiplicity proof. The archive already
has these values. In the switched count the operation recovering
$k$ from $X,P,Q,C$ requires $X$. Both programs reject each of
the two altered orders that omit it.

\term{What did not change.}
The original A1 verifier still classifies all 235 original proofs as
research-only.
Replaying its 1,575 records reproduces its CSV and JSON exactly.
The book establishes particular conclusions, sometimes by another
argument. It does not certify all earlier competing steps, establish
all dispatch rules for arbitrary inputs, or resolve completeness.

\clearpage
\section{Testing the verification scripts}\label{rev:tests}

The independent run uses archived evidence.
The comparison run executes the original A1 verifier. These runs serve different purposes.

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}Xr@{}}
\toprule
Deliberate change & Rejected\\
\midrule
Introduce a dependency cycle or refer to an unknown premise & 2\\
Discard one of the pieces in each outer gluing & 35\\
Replace each reversing permutation by the identity & 35\\
Repeat a label in a lower-bound witness & 56\\
Use one fewer interval than the coverage check permits & 14\\
Change one of the seven widths in the rim proof & 7\\
Alter the completion, permutation, anchor, child value or flag & 5\\
Change a branch or a premise while keeping the graph acyclic & 6\\
Remove all occurrences of the required weak cost in one record & 14\\
Alter a transfer reduction, map, demand or elimination & 158\\
Change a threshold or a displayed walk estimate at one location & 10\\
\midrule
Total & 342\\
\bottomrule
\end{tabularx}
\end{center}

The first eight rows concern the reverse index. The six changes
in row eight preserve acyclicity. Detecting them requires checking
which branch the finite evidence selects. The next two rows
concern summation and transfer. Of the 158 transfer changes,
70 affect historical fan stages unused by Theorem~\ref{pr:fourteen}.

\term{Changing only a statement.}
Replace $67/(9D)$ by $1/D$ in Proposition~\ref{pr:uniform},
leaving its proof intact. In $K_{2,2}$ with the $C_6$ thresholds,
six of the eight walks from a fixed start have a reversal, so
$3/4>1/2$ disproves the altered bound. Searching the whole file
would still find the correct constant. We therefore compare the
threshold table and seven displays at their specified locations,
including the statement and its proof separately.

\term{Comparison with the frozen implementation.}
Across the historical \code{joint} and \code{local} samples the
two implementations agree on 99 and 858 distinct leaves, 15 extra
positive tests and 18,879 rejected changes. For \code{keys} and
\code{projection} the comparison covers all 89 calls. The direct
small-matrix comparison starts with all 512 binary $3$ by $3$
matrices. It checks 30,522 deletion attempts and 59,880 ordered
anchor choices on reachable states. The moment and multiple-root
checks also compare 1,023 and 30,904 cuts, respectively.

\term{Reading a rejection.}
A failed check can indicate a change of notation or a damaged
witness. It takes a mathematical argument to decide whether the
claim is false. The source comparisons check selected \LaTeX{}
expressions without expanding macros or proving the inequalities.

\clearpage
\section{Finite tests for weighted cleaning}\label{rev:weighted}

The finite check reconstructs the fourteen cores directly. It follows the two paths in the exceptional tree, identifies the three shapes and checks the numerical inequalities used in Proposition~\ref{pr:uniform}. Additional tests examine the sampling and conflict counts.

\term{Enumeration.}
Start after the initial edge deletion. On each of the $512$ labelled
three-by-three bipartite graphs mark any subset of the wedges
whose tips have codegree at least two. Other wedges cannot lie in
a square or cause a two-edge conflict. Separately compare the
relevant codegrees in all $3^9$ nested pairs $G\subseteq G_0$.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
Test & Count\\\midrule
Host and mark patterns & 428,846\\
Patterns with surviving squares & 146,536\\
Single-pair selection tests & 298,688\\
Weighted selection tests & 293,072\\
Pieces containing conflicts, counted across tests & 114,858\\
Pieces with unequal retention probabilities & 151,488\\
Vertex masks evaluated after caching identical experiments & 126,828\\\bottomrule
\end{tabular*}
\end{center}

\term{Interval width.}
For every pattern with a surviving square use first $[2,4)$,
then the pair $[2,3)$ and $[3,9/2)$. Write $\eta=2$ or $3/2$ for
the respective ratios. In \eqref{pr:charge} use $\eta$ for the
width. In \eqref{pr:size} use $\rho$ times the exact sum of squared
codegrees on the two shores. No asymptotic density assumption is
made on six vertices.

\term{Sampling.}
Take $t=\min\{2,M/(4\mathcal A)\}$, with $t=2$ for
$\mathcal A=0$. Enumerating vertex subsets with their exact
probabilities checks the expected counts, the lower bound $M/4$
in \eqref{pr:score} after conflict deletion, and the existence of a
positive piece surviving vertex removal. As a separate comparison
the script tests each occupied interval pair of mass $m$ with
probabilities $m/(8\eta WY)$ and $m/(8\eta WX)$ capped at one,
both one for $W=0$.

These computations test the two orientations and the sampling
weights. The bounds as $N\to\infty$ require the proof of
Lemma~\ref{pr:projclean}.
% End chapters/reverse.tex
% Begin chapters/reading.tex
\chapter{Notes on sources}\label{ch:reading}
The following identifiers indicate the mathematical inputs used in the text. Version numbers and statement numbers are included where the precise hypotheses affect the computation. For older SparseFlag arguments the relevant sources are the project notes, the initial mathematical review and its separate review of weighted gluing and local paths.

\begin{itemize}
\item \textbf{[JQ]} T. Jiang and Y. Qiu, \href{https://sites.miamioh.edu/jiangt/files/2025/01/Many-Turan-exponents.pdf\#page=4}{Many Turán exponents via subdivisions}, Combinatorics, Probability and Computing 32 (2023), 134–150.
\item \textbf{[JMY]} T. Jiang, J. Ma and L. Yepremyan, \href{https://arxiv.org/pdf/1806.02838}{On Turán exponents of bipartite graphs}, Sections 1.2 and 5.
\item \textbf{[CJ]} D. Conlon and O. Janzer, \href{https://arxiv.org/pdf/2203.03375}{Rational exponents near two}, Theorems 1.5 and 3.1.
\item \textbf{[KKL]} D. Y. Kang, J. Kim and H. Liu, \href{https://arxiv.org/pdf/1811.06916}{On the rational Turán exponents conjecture}, Appendix A.
\item \textbf{[GJN]} A. Grzesik, O. Janzer and Z. L. Nagy, \href{https://arxiv.org/pdf/1904.07219}{The Turán number of blow-ups of trees}, Theorems 1.6 and 1.9.
\item \textbf{[J1]} Oliver Janzer, \emph{The extremal number of the subdivisions of the complete bipartite graph}, \href{https://arxiv.org/abs/1906.04084v2}{arXiv:1906.04084v2}, Theorem 1.4, Definition 2.4 and Lemma 2.7.
\item \textbf{[J2]} Oliver Janzer, \emph{The extremal number of longer subdivisions}, \href{https://arxiv.org/abs/1905.08001v1}{arXiv:1905.08001v1}, Theorem 1.6, Definition 2.4 and Lemma 2.6.
\end{itemize}

\section{Internal arguments and their scope}
Chapters~\ref{mom:chapter} and~\ref{ch:fibres} develop the earlier notes on factorial moments, simultaneous pruning and theta graphs. The abstract moment theorem concerns one finite array of records. A family of arrays coming from different graph roots must also agree under projection, relabelling and changes of roots. The theorem by itself does not construct a graph sequence with these properties.

The structural and walk chapters draw on the original mathematical review. Chapters~\ref{ch:joint} and~\ref{ch:local} incorporate a second reading of the weighted support and local path arguments. Chapters~\ref{tr:chapter}--\ref{kp:projadapter} revisit the tree proofs, including cleaning, matching and forest embeddings. The short-list proof combines marked rectangles with the pruning procedure. For two earlier examples we give a direct proof with two hubs.

The reconstruction chapters examine capacity, recovery, keys, partners, records, transfers and switches. The split into three projection arguments follows the evidence in the archive. Chapters~\ref{m3:guard} and~\ref{m3:fan} use marked templates in the arguments for link deletion, weighted fans and square covers. Part VII studies splitting, multiple roots, shared witnesses and link estimates. The path decomposition of \code{R03-A03} is used only to identify its graph. Section~\ref{d4m:adj} proves its bound directly. The spider in \code{R10-C07} uses [JQ, Definition 1.14 and Theorem 1.15] on page 137. No priority claim is intended.

The classical theta bound is also recorded by Z. Füredi and M. Simonovits in \href{https://www.renyi.hu/~miki/FureSimSurvC.pdf\#page=68}{The history of degenerate (bipartite) extremal graph problems}, Theorem 7.8. The matching argument in Chapter~\ref{ch:collision} uses [JMY, Theorem 1.6 and Lemma 3.1].

\section{Reproducing the finite calculations}
Start with the original input matrices, the reported bounds and the A1 register. The archived tests for the joint and local rules form a separate collection. Keeping these samples separate allows the same local test to be checked against several different certificates.

To verify a certificate exported from SparseFlag V1.0, save it as \code{certificate.json} and run the following command from the program directory.
\begin{center}
\code{python3 -ISB SparseFlag-Verify.pyz certificate.json --a3}
\end{center}
The broader historical audit uses the archived materials.
It compares the dependency tree with the stored register, checks all five groups of equality arguments, and separately exercises the list, joint and local evidence. It rechecks the key sets and the square witnesses. The second register also checks the conditional counts and finite maps used in the 89 occurrences indexed in Chapter~\ref{kp:audit}, including the full final deductions for 67 inputs. The third register adds 93 final proofs. The trace for \code{sample\_078} includes the original vertex labels. The fourth register compares the last 22 deductions with the archive and checks the union of all four registers. For a split proof see \code{R05-R04}. Testing examples cannot validate an asymptotic counting lemma. Its role is to verify the hypotheses on the finite inputs and the arithmetic explicitly checked by each script.

\section{Checking the reverse index}

For example, trace \code{R09-R01} in the original labelling. Start from the final endpoint and identify each of the steps needed to derive it. In the reverse index read \code{paths} from the last
improvement towards its imports and \code{derivation} in reverse.
The column \code{proof\_branch} distinguishes the alternatives
on page~\pageref{rev:branches}. A blank means that none of those
alternatives applies. The field \code{uses\_triple} equals $1$
exactly when a path reaches Lemma~\ref{mk:triple}. The index of lemmas identifies the premises. A separate test with the original solver replays the
full policy and exercises the examples in Chapter~\ref{ch:reverse}.

\clearpage
\section{Locating the fourteen transfer bounds}
Theorem~\ref{pr:fourteen} gives $\ex(n,F)=O_F(n^b)$ for the
following records. The original matrices, demands and both fan
maps are in Section~\ref{pr:finite}. The last column gives the
bound retained by the frozen A1 policy.

\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.84\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Original key & $b$ & A1\\
\midrule
\code{F36} & $8/5$ & $5/3$\\
\code{extra57\_044} & $11/7$ & $8/5$\\
\code{extra57\_065} & $8/5$ & $5/3$\\
\code{extra57\_066} & $8/5$ & $5/3$\\
\code{h119\_conflict150\_t55\_17\_013} & $8/5$ & $5/3$\\
\code{sample\_103} & $8/5$ & $5/3$\\
\code{sample\_137} & $8/5$ & $5/3$\\
\code{sample\_141} & $8/5$ & $5/3$\\
\code{sample\_147} & $8/5$ & $5/3$\\
\code{sample\_174} & $8/5$ & $5/3$\\
\code{sample\_177} & $8/5$ & $5/3$\\
\code{sample\_184} & $8/5$ & $5/3$\\
\code{t55\_17\_013} & $8/5$ & $5/3$\\
\code{t55\_17\_017} & $8/5$ & $5/3$\\
\bottomrule
\end{tabular*}
\end{center}

The two keys ending in \code{t55\_17\_013} have the same ordered
matrix. For \code{extra57\_044}, inspect the two paths before adding temporary centres. Then recover the fan maps and the multipliers for the stationary input. At each step use the original vertex labels to compare the two maps with the matrix.
Section~\ref{rev:weighted} checks the sampling
calculation independently of the archived fan maps.

\section{How to add a proof to the book}
Begin with the exact quantified statement, including the orientation, injectivity convention and type of upper bound. State which count changes when a root is removed. Prove every inequality before giving it a name in the software. Compute at least one small example to the final rational number, and change one hypothesis to see which step no longer follows. Record a new proof of a particular graph separately from any claim about a general rule. Only after these steps can a reader decide whether the existing acceptance policy needs reconsideration.
% End chapters/reading.tex
\partline{IX\enspace Flag marginals}
\newcommand{\HomS}{\operatorname{hom}}
\newcommand{\InjS}{\operatorname{inj}}
\newcommand{\ImgS}{\operatorname{im}}
% Begin chapters/batch42.tex
\chapter{Batch Common-Neighbour Extensions}\label{sf42:batch}

Suppose many pairs of vertices need common neighbours at the same time. Some pairs meet. Some of the new neighbours will themselves be roots for later steps. A separate estimate for each pair does little to explain why they can all be served in one embedding. We start with a random map on which all the requirements can be tested together.

\section{From a square to a schedule}
Take a labelled square with left vertices $a,b$ and right vertices $u,v$. Add $c$ adjacent to $u,v$. Now use $a,c$ as roots to add $w$. Both $u$ and $v$ witness that the second pair is available. The two arrows in the figure denote operations on labels before we have chosen a host.

\begin{center}
\begin{tikzpicture}[x=.92cm,y=.86cm,thick,
 lab/.style={circle,draw=ink,fill=white,minimum size=6.5mm,inner sep=0pt},
 fresh/.style={lab,draw=warm,text=warm,fill=paper}]
\foreach \j/\off in {1/0,2/5,3/10}{
\begin{scope}[shift={(\off,0)}]
\coordinate (a) at (0,0);\coordinate (b) at (0,-1.1);\coordinate (c) at (0,-2.2);
\coordinate (u) at (2.3,0);\coordinate (v) at (2.3,-1.1);\coordinate (w) at (2.3,-2.2);
\foreach \x in {a,b}\foreach \y in {u,v}\draw[ink!55] (\x)--(\y);
\ifnum\j>1 \draw[accent] (u)--(c)--(v);\fi
\ifnum\j=3 \draw[warm] (a)--(w)--(c);\node[fresh] at (w) {$w$};\fi
\foreach \x in {a,b,u,v}\node[lab] at (\x) {$\x$};
\ifnum\j>1 \node[lab,draw=accent,text=accent] at (c) {$c$};\fi
\end{scope}}
\draw[->,ink!60](3.1,-.7)--(4.2,-.7);
\draw[->,ink!60](8.1,-.7)--(9.2,-.7);
\end{tikzpicture}
\end{center}

\begin{definition}\label{sf42:schedule}
Fix $r\ge 2$. Start with a $K_{r,r}$. In each step choose $r$ old labels on one side, called the pins. They must already have at least $r$ distinct common neighbours in the graph constructed so far. Add a nonempty batch of new labels on the other side, each joined precisely to the pins among the old labels. Write $H$ for the resulting graph. A target $F$ is covered if it is a subgraph of $H$ with the specified sides. We allow extra initial labels and extra edges. The entire schedule is fixed in advance.
\end{definition}

In this part the host $G$ is bipartite with at most $n$ vertices on each side. All maps preserve sides, and $e=e(G)$. We write $\HomS$ for counts of labelled homomorphisms and $\InjS$ for counts of injective ones. In both counts a required edge must map to an edge. There are no constraints on nonedges.

\term{Why allow coincidences?} We shall use a uniform homomorphism on every square in the example. Conditioning the initial map to be injective can spoil this property. For the host with rows \code{111/111/110}, an ordered pair of right images has either three or two common neighbours. The probability of the latter case is $5\cdot 2^2/(4\cdot3^2+5\cdot2^2)=5/14$ under the uniform square law. Conditioning on injectivity changes this to $4\cdot 2/(2\cdot 6+4\cdot 2)=2/5$.

\clearpage
\section{A single inequality for the entire construction}
Write $a,b$ for the side sizes of $H$, $s=a+b-2r$ and $J$ for the number of distinct pin sets used, counting a repeated set only once. Put
\[
 W=\HomS(K_{r,r},G),\quad
 L=\HomS(K_{r-1,r},G),\quad R=\HomS(K_{r,r-1},G).
\]

\begin{theorem}\label{sf42:count}
For every integer $k\ge1$, writing $[u]_+=\max(0,u)$, we have
\begin{equation}\label{sf42:inj}
 \InjS(H,G)\ \ge\
 k^s\left[W-\binom a2L-\binom b2R-Jn^r(k-1)^r\right]_+.
\end{equation}
\end{theorem}
\begin{proof}
We can assume $W>0$. Choose the initial homomorphism uniformly. Given the past, sample the images of a batch independently with replacement from the common neighbourhood of its pin images. This set is nonempty because the old common neighbours have images there.

\term{Invariant.} Each labelled $K_{r,r}$ in the graph constructed so far has the uniform distribution on the $W$ homomorphisms. To prove the induction step suppose we added left labels. Every newly formed $K_{r,r}$ using any of them has to use precisely the right pins. Its old left labels can be enlarged to $r$ old common neighbours. By the induction hypothesis, the ordered pin images $Y$ have law
\[
 \Prb(Y=y)=d(y)^r/W,
\]
where $d(y)$ counts common neighbours, also for tuples with repeated entries. Given $Y=y$, the selected old left images are independent uniform choices from that neighbourhood. Given the entire past, the law of the new images depends only on $y$. Thus the selected old and new images together have the required product law given $y$. This proves the invariant. The other orientation is symmetric.

\term{Losses.} For a new left label and any earlier left label, the conditional probability of equality is at most $1/d(Y)$, even when the earlier label is outside the witnessing biclique. Its expectation is $\sum_y d(y)^{r-1}/W=L/W$. We can expose a batch in any fixed order. Each initial pair on the left has collision probability exactly $L/W$. Charge right pairs in the same way. Each pin set has probability at most $n^r(k-1)^r/W$ of having fewer than $k$ choices. These bounds apply to the original process without conditioning on previous success.

\term{Conclusion.} The union bound gives a lower bound on the probability of avoiding all losses, equal to the bracket in \eqref{sf42:inj} divided by $W$. Each successful assignment has probability at most $1/(Wk^s)$. Counting those assignments proves the result.
\end{proof}
\par\smallskip

\clearpage
\section{Eliminating the counts}
If $G$ has no copy of a covered $F$, take $k=1$ in \eqref{sf42:inj}. Put $A=\binom a2$, $B=\binom b2$. Padding the two host sides with isolated points to size $n$ does not change these three counts. By convexity twice and by Hölder,
\begin{align*}
 W&\le AL+BR,\\
 W&=\sum_y d(y)^r\ge n^r\left(n^{-r}\sum_{u\in V_{\rm left}(G)}d_G(u)^r\right)^r
       \ge n^{2r}(e/n^2)^{r^2},\\
 \max(L,R)&\le n W^{(r-1)/r}.
\end{align*}
For $n>1$ and $e>0$ let $x,w,u$ be base-$n$ logarithms of $e,W,\max(L,R)$ respectively. The larger loss can be either $L$ or $R$. In both cases we have
\[
 r^2 x-w\le 2r^2-2r,\quad w-u\le\log_n(A+B),\quad
 ru-(r-1)w\le r.
\]
The weights $1/r^2,1/r,1/r^2$ give $e\le(A+B)^{1/r}n^{2-1/r}$. A maximum cut retains at least half the edges of an ordinary graph. Consequently $\ex(n,F)=O_H(n^{2-1/r})$. If $r=2$ and $F$ contains a square, the lower bound in Chapter~\ref{ch:targets} gives the matching order.

\section{A schedule to check by hand}
The 15 by 15 input \code{R08-C04} starts with $\{x_1,x_7\}\times\{y_6,y_8\}$. The printed labels start at one. Read down the left half first.

\begin{center}\small
\begin{tabular}{@{}rll@{\qquad}rll@{}}
\toprule Step&New labels&Pins&Step&New labels&Pins\\\midrule
1&$y_9,y_{10}$&$x_1,x_7$&12&$y_{15}$&$x_6,x_{12}$\\
2&$x_6$&$y_9,y_{10}$&13&$y_{13}$&$x_{10},x_{13}$\\
3&$x_5$&$y_9,y_{10}$&14&$x_9$&$y_2,y_{13}$\\
4&$y_3,y_7,y_{11}$&$x_5,x_6$&15&$y_{14}$&$x_9,x_{10}$\\
5&$x_{11}$&$y_8,y_{10}$&16&$y_{12}$&$x_9,x_{10}$\\
6&$x_{10}$&$y_8,y_{10}$&17&$y_5$&$x_2,x_6$\\
7&$y_2,y_4$&$x_{10},x_{11}$&18&$y_1$&$x_1,x_3$\\
8&$x_{12}$&$y_3,y_{11}$&19&$x_{15}$&$y_{13},y_{14}$\\
9&$x_2$&$y_7,y_{11}$&20&$x_{14}$&$y_6,y_9$\\
10&$x_3$&$y_6,y_{10}$&21&$x_8$&$y_8,y_9$\\
11&$x_{13}$&$y_2,y_4$&22&$x_4$&$y_3,y_{11}$\\
\bottomrule
\end{tabular}\end{center}
Steps 2 and 3 create the witnesses needed at step 4. The 56 resulting edges cover all 43 input edges. The counts are $A=B=105$, $s=26$ and $J=18$. Rows $1,3$ and columns $1,6$ give a square of the input itself.
\par\smallskip

\clearpage
\section{How much width can two pins support?}
Take a square $A_0\times B_0$, labelled $x_1,x_2$ and $y_1,y_2$. Add $t\ge3$ labels on each side, each adjacent to the two original labels opposite it. Write $A,B$ for the enlarged sides. Give each pair of $A$ its own new common neighbour, and do the same for $B$. Call the resulting graph $F_t$. To form $D_t$, give $x_3,x_4$ three further common neighbours $p,q,s$. Then give each pair in $\{p,q,s\}$ its own new common neighbour.

\begin{proposition}\label{sf42:width}
For each fixed $t\ge3$, $\operatorname{tw}(D_t)=t+3$ and $\ex(n,D_t)=\Theta_t(n^{3/2})$.
\end{proposition}
\begin{proof}
All steps are legal with two pins. The last three pairs use the witnesses $x_3,x_4$. For the width lower bound contract each degree-two neighbour added for a pair of $A$ or $B$ onto one end of its pair. The minor contains a clique on $A\cup B_0$, of size $t+4$. Treewidth is minor monotone and each clique belongs to one bag, by the Helly property for subtrees.

For an upper bound take adjacent bags $A\cup B_0$ and $B\cup A_0$. Attach each private degree-two vertex with its two neighbours as a leaf at the appropriate bag. Attach $\{x_3,x_4,p,q,s\}$ to the first bag and add three leaves of size three for the last vertices. The largest bag has size $t+4$.
\end{proof}

A scheme that eliminates a vertex at a time and fills its remaining neighbourhood to a clique yields a tree decomposition with the corresponding bags. Indeed, attach each bag with a later neighbour to that of its first later neighbour. If there are at most two positions on each side per bag, its width is at most three. This rules out that scheme for $D_t$. There is a second limitation. In a two-round construction from a square with independent first round and final vertices of degree at most two, every edge whose two ends have degree above two must meet an initial label. Yet
\[
 x_1y_3,\quad x_2y_4,\quad x_3p,\quad x_4y_1,\quad x_5y_2
\]
are disjoint such edges. This obstruction survives adding auxiliary points or edges. The comparison is with these two particular rules.

\term{Search versus verification.} Two-round recognition, reverse deletion and elimination of whole sets on one side can propose schedules. Any auxiliary fill edges on a single side used by the search are discarded. Replay reconstructs the actual bipartite graph and checks the old witnesses, input coverage, losses, both dual branches and any square in the input. The construction is related to [GJN] in Chapter~\ref{ch:reading}.
\where{The graph \code{tower:12} has 216 vertices, 428 edges and width 15.}
% End chapters/batch42.tex
% Begin chapters/marginal42.tex
\chapter{Marginal-Preserving Flag Extensions}\label{sf42:marginal}
Can we replace a square by a six-cycle? The two new vertices of a three-edge path are adjacent, so their images now have to be chosen together. We first work out the precise joint distribution.

\section{A rooted example}
Let $a,b$ be the common endpoints of $t$ internally disjoint paths of length three. Given endpoint images $x,y$ in $G$, let $p(x,y)$ count three-step walks between them. Put $W=\sum_{x,y}p(x,y)^2$. Assume that $G$ has an edge, as throughout this chapter. First sample a uniform homomorphism of the six-cycle formed by paths 1 and 2. Given $x,y$, sample each further path independently and uniformly from the $p(x,y)$ choices.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.96cm,thick,v/.style={draw=ink,fill=paper,circle,minimum size=7mm,inner sep=0pt}]
\node[v] (a) at (0,0) {$a$};\node[v] (b) at (6.6,0) {$b$};
\foreach \j/\y/\c in {1/1.08/ink,2/0/ink,3/-1.08/warm}{
\node[v,draw=\c,text=\c] (u\j) at (2.1,\y) {$u_{\j}$};
\node[v,draw=\c,text=\c] (v\j) at (4.5,\y) {$v_{\j}$};
\draw[\c] (a)--(u\j)--(v\j)--(b);}
\node[anchor=west,font=\sffamily\small,align=left,text=ink] at (7.2,.55) {Uniform six-cycle\\on the first two paths};
\node[anchor=west,font=\sffamily\small,align=left,text=warm] at (7.2,-1.1) {One joint draw\\for the new path};
\end{tikzpicture}
\end{center}

The endpoint probability is $p(x,y)^2/W$, so only positive fibres occur. Given the endpoints, the first two paths are also independent uniform walks. On any two paths each possible complete assignment therefore has mass
\[
  \frac{p(x,y)^2}{W}\frac{1}{p(x,y)^2}=\frac1W.
\]
For $t=10$, eight joint draws preserve all 45 six-cycle laws. In the host with rows \code{11/10}, label each side $0,1$. With both endpoint images zero, the internal images must be $00,01,10$. All have probability $1/3$. Sampling the first vertex uniformly from its two choices and then the second uniformly would give $1/4,1/4,1/2$.

\section{The general requirement}
Let $X$ be a uniform homomorphism of a nonempty bipartite graph $H$ without isolated vertices into $G$. We build a graph $B$ containing the target $F$ as a subgraph. On the assigned labels $S$, the random map $Z$ is a homomorphism of $B[S]$ into $G$. A \emph{marked copy} is a side-preserving, edge-preserving injection $f$ of $H$ into $B[S]$ with $(Z_{f(i)})_i\overset d=X$. Prescribed roots fix the same labels $f(i)$ in all marks. Conditioning on their common images of positive probability preserves the corresponding conditional laws.
\where{\code{Theta:10} uses a six-cycle with fixed roots $x_1,y_1$.}

\clearpage
\section{Comparing ordered overlaps}
\begin{lemma}\label{sf42:auto}
Let $I,J$ be ordered lists of distinct positions of $H$ of the same length and with matching sides. Their projections $X_I,X_J$ have the same law for every bipartite host with an edge if and only if a side-preserving automorphism takes $I$ to $J$ position by position.
\end{lemma}
\begin{proof}
An automorphism permutes the homomorphisms. Conversely, use as hosts all induced subgraphs of $H$ retaining the vertices in $I$. Count maps taking $I$ to $I$ and maps taking $J$ to $I$. The two counts agree in each host because the denominators agree. In an edgeless host both counts vanish. Inclusion-exclusion over the target vertices outside $I$ now shows equality of the two numbers of vertex-surjective maps to $H$. The first includes the identity, so the second contains a bijective endomorphism. Such a map preserves the whole edge set by cardinality. Its inverse proves the assertion.
\end{proof}

Include fixed roots in both lists to compare joint laws with the roots. Remove repeated coordinates in matching positions. Different repetition patterns are distinguished by the identity map to $H$.

A mark valid in every host must induce $H$ in $B$. The mark preserves every edge. In the host $H$ the identity assignment has positive probability under $X$, whereas a chord in $B$ would exclude it. The law alone cannot guarantee edge preservation. Take $B=F=C_4-e$, let $f$ be the identity on labels and sample a uniform $C_4$ homomorphism. This gives the required law and respects all edges of $B$, yet $B$ contains no square.

\begin{lemma}[Simultaneous completion]\label{sf42:complete}
Let $U$ be a nonempty block of new labels disjoint from $S$, and let $K$ consist of all edges of $B[S\cup U]$ meeting $U$. Propose at least one side-preserving, edge-preserving injection $f$ of $H$ into $B[S\cup U]$. Require the following for each proposal.
\begin{enumerate}
\item Its fresh labels are exactly $U$. Its edges incident with $U$ are exactly $K$, and all its old edges have been imposed.
\item Writing $I=f^{-1}(S)$, there is an earlier mark $g$ and a side-preserving automorphism $\sigma$ of $H$ fixing the roots pointwise with $f(i)=g(\sigma(i))$ for all $i\in I$.
\end{enumerate}
Given the full past, choose the images of $U$ uniformly among assignments satisfying $K$. This one draw gives every proposed mark the required law.
\end{lemma}
\begin{proof}
Fix a proposed mark. Its inherited tuple has law $X_I$ by the second requirement. Almost surely it admits a completion. The first requirement says that the conditional kernel of the draw is exactly the uniform completion of that tuple in $H$, even after revealing the full past. Averaging gives the law of $X$. Apply the same proof to each proposed mark, allowing a different witness each time. The old marginals remain unchanged.
\end{proof}
Fix the schedule before sampling. Start with an induced copy of $H$ in $B$ sampled according to $X$, then apply Lemma~\ref{sf42:complete} until every label of $B$ is assigned. The rule is sufficient. A failed search need not exclude other joint laws.

\clearpage
\section{Paying for a collision outside the mark}
Write $h=v(H)$, $m=e(H)$, $W=\HomS(H,G)$ and $U_i=\HomS(H-i,G)$, retaining isolated vertices after deletion. Fix both the exposure order within each batch and all charges before sampling. Charge a seed label to its position in the seed. For each later label choose its position in a mark certified by the draw introducing that label. This mark contains the whole batch. Let $c_i$ sum, over labels charged to $i$, the number of earlier labels on the same side in $B$.

\begin{theorem}\label{sf42:loss}
For a schedule constructed as above with $F\subseteq B$, if $G$ contains no $F$, then
\begin{equation}\label{sf42:losseq}
 W\le\sum_i c_i U_i.
\end{equation}
\end{theorem}
\begin{proof}
When exposing position $i$, let $s$ be the images on the inherited positions of its chosen mark and earlier positions in this batch. Write $b(s)$ for the number of completions in $H$ and $b(s,z)$ for those sending $i$ to $z$. Given the past and the exposed part of the batch, all $b(s)$ completions are equally likely by the sampling rule. Even an earlier label outside the mark has a known image, so the chance of hitting it is at most $\max_z b(s,z)/b(s)$. The unconditional mass of $s$ is $b(s)/W$ by the mark law. Averaging without requiring earlier images to be distinct gives
\[
 \Prb(\text{collision with the specified label})\le \frac{\sum_s\max_z b(s,z)}W\le\frac{U_i}{W}.
\]
For the last inequality choose one maximizing $z$ for each $s$. Deletion of $i$ is injective on this collection of completions since $s$ survives and determines $z$. An assignment injective on both sides would embed $F$. A union bound over all same-side pairs proves \eqref{sf42:losseq}.
\end{proof}

\section{A checkable density comparison}
Pad each host side to $n$ and take $t_T$ to be the homomorphism density of $(V(H),T)$ for $T\subseteq E=E(H)$. A fold partitions $V(H)$ into $A,S,B$ with no edge from $A$ to $B$. A side-preserving involutive automorphism fixes $S$ pointwise and interchanges $A,B$. Fold $B$ onto $A$ by this automorphism, fixing $A\cup S$, to get $\rho$. Let $\rho'$ fold the other way.
\begin{lemma}\label{sf42:fold}
If successive folds of $H$ send the entire edge set to one edge under composition, then $t_T\le t_E^{|T|/m}$ for every $T$.
\end{lemma}
\begin{proof}
Given the images of $S$, separate the internal factors on $S$ from the two conditional averages on $A,B$. The first factor is an indicator. Apply Cauchy--Schwarz over the images of $S$ with this indicator as weight. Squaring the two averages independently duplicates one side at a time. This gives
\[
 t_T^2\le t_{\rho^{-1}T}\,t_{(\rho')^{-1}T},\qquad
 |\rho^{-1}T|+|(\rho')^{-1}T|=2|T|.
\]
Here preimages are taken on $E$, including fixed edges in both terms.

\clearpage
All densities are positive since the host has an edge. A maximum of $\log t_T-(|T|/m)\log t_E$ propagates to both preimages. Take preimages in reverse order of the folds in the certificate. The composition sends every edge to one edge, so its preimage of $T$ is $E$ or the empty set, both of value zero. The maximum is zero.
\end{proof}

\term{Exponent certificate.} Put $C=\sum_i c_i$. For $C>0$, take the largest $U_i$ with $c_i>0$ in the padded host and let $d=\deg_H(i)$. Padding can only enlarge the deletion counts and leaves $W$ unchanged. For $n>1$ let $x,w,u$ be base-$n$ logarithms of $e,W,U_i$. A single edge, \eqref{sf42:losseq} and the edge set left by deletion give, respectively,
\[
 mx-w\le 2m-h,\qquad w-u\le\log_n C,\qquad
 mu-(m-d)w\le hd-m.
\]
Multiply by $1/m,1/d,1/(md)$ and add. Then $e\le C^{1/d}n^{2-1/d}$. Take the largest bound over possible $d$. If $C=0$, no two labels share a side, and a host edge suffices. Without the fold witness the search may return only the finite inequality.

\section{Nine steps from one eight-cycle}
For \code{R05-C06} start with $x_1 y_5 x_2 y_4 x_8 y_6 x_3 y_3 x_1$. The table lists the old labels directly adjacent to fresh labels. A mark may retain further old coordinates.

\begin{center}\small
\begin{tabular}{@{}rllr@{}}
\toprule Step&Fresh&Old neighbours&New marks\\\midrule
1&$y_8$&$x_3,x_8$&1\\
2&$y_{10}$&$x_1,x_3$&2\\
3&$x_7,y_{11}$&$x_1,y_4$&4\\
4&$y_2$&$x_7,x_8$&4\\
5&$x_4$&$y_6,y_{10}$&3\\
6&$x_5,y_{12}$&$x_4,y_4$&2\\
7&$x_6,y_1$&$x_4,y_5$&2\\
8&$y_7$&$x_2,x_6$&2\\
9&$y_9$&$x_2,x_5$&3\\\bottomrule
\end{tabular}\end{center}

After step 2 the four paths $x_1 u x_3 v x_8 y_4$, with $u\in\{y_3,y_{10}\}$ and $v\in\{y_6,y_8\}$, each form a marked eight-cycle with $x_1 y_5 x_2 y_4$. At step 3 a single draw of $x_1 y_{11} x_7 y_4$ completes all four new cycles. Since the target has sides $8,12$, we get $W\le 28L+66R$, where $L,R$ now denote the deletion counts of the eight-cycle. Three folds in the certificate give $e^8/n^8\le W$ and $\max(L,R)\le nW^{3/4}$. Hence $e\le\sqrt{94}\,n^{3/2}$. The input contains the square on $x_1,x_3,y_3,y_{10}$.
\where{The preceding schedule uses eight-cycles for \code{R05-C06}.}

\clearpage
\section{When a six-cycle suffices but a square fails}
Write $C_6=K_{3,3}-M$ for a perfect matching $M$. For every original label add $t\ge1$ clones, initially adjacent just to its two original neighbours. For each pair of clones on one side belonging to different original labels give the pair its own new common neighbour. Do this on both sides and denote the graph by $B_t$. There are $6+6t+6t^2$ labels.

\begin{proposition}\label{sf42:hex}
For fixed $t$, $\ex(n,B_t)=\Theta_t(n^{3/2})$. Its treewidth is at least $2t$. It cannot be covered by the rank-two rule of Definition~\ref{sf42:schedule}.
\end{proposition}
\begin{proof}
Starting with a uniform six-cycle, resample each left slot in turn while keeping the original right side. Keep all marks selecting one label per left slot. Repeat on the right with the original left side. Any desired pair of clones now lies in a marked cycle with their one shared original neighbour. Resample that neighbour's position, retaining the other five positions. This gives each private new neighbour. Three folds suffice on $K_{3,3}-M$. Index both sides by $1,2,3$ with nonedges $ii$. Fold index $3$ to $2$ on the left and $2$ to $3$ on the right. The remaining image has left indices $1,2$, right indices $1,3$. Fold left $1$ to $2$ and right $2$ to $1$, then left $3$ to $1$ and right $1$ to $3$. Each exchanges the specified pair of indices on both sides by the underlying involution. The final edge is $(2,3)$. Apply Lemma~\ref{sf42:fold} and Theorem~\ref{sf42:loss}. A clone and its original yield a square. Contracting private neighbours onto one end of each left pair produces a $K_{t,t,t}$ minor, whose minimum degree is $2t$. A tree decomposition of width $k$ gives a vertex of degree at most $k$ by taking an exclusive vertex in a leaf of a reduced decomposition.

For the obstruction it suffices to test $B_1$. Every rank-two schedule has a tree of complete bipartite bags with one side of size two. Adjacent bags intersect in a square. Every eligible pair and all its common neighbours lie in some bag. Indeed, if the pins occupy an entire side of a witnessing bag, enlarge its opposite side. Otherwise the opposite side consists of exactly two old labels. Attach a leaf consisting of the pins, these two labels and the batch. Only the chosen pair gains common neighbours among old pairs. Any newly eligible pair containing a fresh label is witnessed inside that same bag.

Restrict to target labels and prune leaves, discarding empty differences. A leaf's exclusive labels are on one side. Their remaining exterior neighbours number at most two per side, and fill edges making this boundary a clique are covered by the parent. In the last bag remove the larger side first. Thus one can repeatedly delete a nonempty same-side set with that boundary bound, filling after each deletion. The exhaustive recurrence tries all such sets from $B_1$. It reaches 196 distinct states, tests 50,296 sets and finds no complete order.
\end{proof}
% End chapters/marginal42.tex
% Begin chapters/mixed42.tex
\chapter{Mixed Flag Distributions}\label{sf42:mixed}
What happens if we start from an eight-cycle, attach a six-cycle and a complete bipartite graph, then add a cube? A common overlap shape is easy to arrange. The distribution of its images is the real constraint.

\section{An event with four different probabilities}
Use the host $K_{5,5}-x_1y_1$. In a bipartite template a \emph{root position} is an ordered tuple of distinct vertices. Here we take all pairs of distinct ordered leaves on the left together with a common centre on the right, in that order. Highlight one such position in each of the following templates.

\begin{center}
\begin{tikzpicture}[x=.79cm,y=.76cm,thick]
\foreach \n/\off/\nm in {3/0/C_6,4/4.5/C_8,2/9/{K_{2,3}},5/13/Q_3}{
\begin{scope}[shift={(\off,0)}]
\ifnum\n=3 \def\L{3}\def\R{3}\def\ed{1/1,1/2,2/1,2/3,3/2,3/3}\fi
\ifnum\n=4 \def\L{4}\def\R{4}\def\ed{1/1,2/1,2/2,3/2,3/3,4/3,4/4,1/4}\fi
\ifnum\n=2 \def\L{2}\def\R{3}\def\ed{1/1,1/2,1/3,2/1,2/2,2/3}\fi
\ifnum\n=5 \def\L{4}\def\R{4}\def\ed{1/1,1/2,1/3,2/1,2/2,2/4,3/2,3/3,3/4,4/1,4/3,4/4}\fi
\foreach \i in {1,...,\L}{\coordinate(a\i) at (0,{1.5*(\L+1-2*\i)/(\L-1)});}
\foreach \j in {1,...,\R}{\coordinate(b\j) at (2.4,{1.5*(\R+1-2*\j)/(\R-1)});}
\foreach \i/\j in \ed{\draw[ink!50] (a\i)--(b\j);}
\draw[warm,line width=1.6pt] (a1)--(b1)--(a2);
\foreach \i in {1,...,\L}{\fill[ink] (a\i) circle(2.8pt);}
\foreach \j in {1,...,\R}{\fill[ink] (b\j) circle(2.8pt);}
\foreach \v in {a1,b1,a2}{\fill[warm](\v) circle(3.8pt);}
\node at (1.2,-2.03){$\nm$};
\end{scope}}
\end{tikzpicture}
\end{center}

From now on the local maps are \emph{injective}, even before any two copies are combined. Consider the event that the two leaves go to $x_1,x_2$ in order and the centre goes to $y_2$. The first probability row below uses uniform labelled embeddings. The second uses the weights computed in Chapter~\ref{sf42:dual} at $\varepsilon=4/5$.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule&$C_6$&$C_8$&$K_{2,3}$&$Q_3$\\\midrule
Embeddings&2,736&9,792&912&7,488\\
Positions&6&8&6&24\\
Uniform&$3/304$&$3/272$&$1/152$&$1/104$\\
Weighted&$5/528$&$5/528$&$5/528$&$5/528$\\\bottomrule
\end{tabular}
\end{center}

For instance, for a template on $l$ left and $r$ right vertices with $m$ edges, the number of embeddings is $(5)_l(5)_r(1-m/25)$, using falling factorials. Indeed, the events that distinct edges hit the missing pair are disjoint. For the six-cycle with the indicated triple fixed, the remaining left vertex has three choices. The last right neighbour of the first leaf has three choices, and the other right vertex has three. This gives $27/2736=3/304$.

There are $4\cdot3+4\cdot5\cdot4=92$ possible root images. The weighted law agrees on all 92 images at all 44 positions. Checking only the displayed event would not justify an extension.

\clearpage
\section{Sampling on a tree of copies}
Let $H_i$ be fixed bipartite templates. For each $i$ let $\mathcal R_i$ be a nonempty list of root positions of matching length and side order. For a fixed finite bipartite host $G$, write $\Phi_i$ for the set of labelled side-preserving embeddings of $H_i$ in $G$. The image tuple of a root $R$ is denoted by $\phi R$.

\begin{definition}\label{sf42:coupling}
A family of laws $\mu_i$ on $\Phi_i$ is \emph{compatible} if a single probability law $q$ gives the projection of $\mu_i$ to every $R\in\mathcal R_i$. For $0\le\varepsilon\le1$, require in addition
\begin{equation}\label{sf42:atom}
 \Prb_{\mu_i}\bigl(z\in\ImgS\phi\mid\phi R=s\bigr)\le\varepsilon
 \qquad(q_s>0,\ z\notin s).
\end{equation}
The event concerns any use of a specified host vertex in the whole copy.
\end{definition}

Take an ordered sequence of labelled copies $B_1,\ldots,B_\ell$ of types $i_1,\ldots,i_\ell$ covering the target vertices and edges. Write $S_j=\bigcup_{k<j}V(B_k)$. Each $B_j$ after the first must introduce a new vertex and must intersect $S_j$ in exactly one of its ordered roots, with the same ordered labels occurring as a root in a single earlier copy. Joining each such copy to its earlier witness gives a tree in which the bags containing each label form a connected subtree.

\begin{theorem}[Conditional gluing]\label{sf42:glue}
If the laws satisfy Definition~\ref{sf42:coupling}, there is a random homomorphism of the union with precisely those laws on the individual copies. With $C=\sum_{j\ge2}|S_j\setminus V(B_j)|$, its probability of being injective is at least $1-C\varepsilon$.
\end{theorem}
\begin{proof}
Sample the first copy from $\mu_{i_1}$. At step $j$ the ordered root images $s$ have distribution $q$ by the witness. Given the whole past, assign the new copy according to
\[
 \mathbf1_{\phi R=s}\,\frac{\mu_{i_j}(\phi)}{q_s}.
\]
Zero denominators occur with probability zero. The resulting law is $\mu_{i_j}$ by summing over $s$, and no old assignment changes. Internal injectivity excludes collisions with the root. For each old label outside the root, its already specified image is either in the root or has chance at most $\varepsilon$ of being used by the new copy. A union bound over all these labels and all steps gives the claim.
\end{proof}

The first assertion is the usual conditional gluing on a Markov tree. In particular one need not assume independence between the resulting marks. The estimate on collisions uses the specified conditional kernel, even for histories that already contain collisions.

\clearpage
\section{The four-template example}
Here is the tree recovered from the rows below, with the joint roots on its links. These labels belong to the target, independently of the host labelling on the first page of this chapter.
\begin{center}
\begin{tikzpicture}[thick,box/.style={rounded corners=3pt,draw=accent,fill=paper,minimum width=26mm,minimum height=9mm}]
\node[box](o) at (0,0) {1\quad $C_8$};
\node[box](s) at (-3.35,-1.55) {2\quad $C_6$};
\node[box](b) at (3.35,-1.55) {3\quad $K_{2,3}$};
\node[box](q) at (3.35,-3.1) {4\quad $Q_3$};
\draw[->,warm](o)--node[above left,font=\small]{$x_1,x_3,y_3$}(s);
\draw[->,warm](o)--node[above right,font=\small]{$x_4,x_5,y_6$}(b);
\draw[->,warm](b)--node[right,font=\small]{$x_4,x_5,y_7$}(q);
\node[align=left,anchor=west,font=\small\sffamily,text=ink] at (-4.7,-3.08){The fourth copy uses two old leaves\\and the centre added in step 3.};
\end{tikzpicture}
\end{center}
\begin{center}
\begin{minipage}{.31\linewidth}
\centering\ttfamily
01110000000\\
11000000000\\
10101000000\\
00001111011\\
00010111101\\
00000000111\\
00000010110
\end{minipage}
\begin{minipage}{.66\linewidth}
\centering\small
\begin{tabular}{@{}clr@{}}
\toprule Step&New labels&Cost\\\midrule
1&$x_1,x_3,x_4,x_5,y_3,y_4,y_5,y_6$&0\\
2&$x_2,y_1,y_2$&5\\
3&$y_7,y_8$&8\\
4&$x_6,x_7,y_9,y_{10},y_{11}$&10\\\bottomrule
\end{tabular}
\end{minipage}
\end{center}

We have $C=23$. A map from 18 vertices to the ten-vertex host cannot be injective. Yet the computed weights give an explicit example in a larger host without another optimization.

\begin{proposition}\label{sf42:blow}
Replace each vertex of $G$ by $k$ independent clones and each edge by the corresponding complete bipartite graph. The same schedule works with conditional bound $\varepsilon/k$.
\end{proposition}
\begin{proof}
Sample the base embedding and independently choose a uniform clone for each of its images. A root of length $p$ with base probability $q_s$ splits into $k^p$ tuples of probability $q_s/k^p$. These laws remain compatible. Condition on a lifted root. No fresh vertex can use a clone of a base root image. At any other specified clone the probability is at most $\varepsilon/k$, since there is at most one use of the base vertex in the local embedding.
\end{proof}

With $k=64$ the success probability is at least $1-23(4/5)/64=57/80$. This finite example does not assert that an arbitrary dense graph contains this blow-up. The next chapter works directly with arbitrary hosts.
\where{The chain uses a two-edge star as its root, with parameter $4/5$ and 64 clones.}
% End chapters/mixed42.tex
% Begin chapters/dual42.tex
\chapter{Compatibility Linear Programs and Duality}\label{sf42:dual}
\section{Mass and normalization}
Fix the data of Definition~\ref{sf42:coupling}. For a prescribed $\varepsilon$, replace each probability $\mu_i(\phi)$ by a nonnegative mass $w_{i,\phi}$. With one variable $Q_s$ per possible ordered root image, maximize $M=\sum_s Q_s$ subject to $0\le Q_s\le1$ and
\begin{equation}\label{sf42:lp}
\begin{aligned}
 \sum_{\phi:\phi R=s}w_{i,\phi}&=Q_s&& (i,R,s),\\
 \sum_{\phi:\phi R=s,\ z\in\ImgS\phi}w_{i,\phi}
 &\le\varepsilon Q_s && (i,R,s,\ z\notin s).
\end{aligned}
\end{equation}
Each template has total mass $M$ by summing the first equality for any one position. If $M>0$, dividing by $M$ gives the desired laws including the common projection $q$. Conversely, any compatible laws can be multiplied by $1/\max_s q_s$. Thus the optimum is the reciprocal of the least possible maximum root probability, with value zero if there is no compatible family.

\term{What a solver can certify.} For rational $\varepsilon$ the coefficients are rational. A feasible primal vector and a feasible dual vector of equal value certify optimality by weak duality. A zero dual cost suffices to exclude a probability law. The zero primal vector alone says nothing. Feasibility is increasing in $\varepsilon$. If the set of feasible parameters is nonempty, it is closed by compactness of the product of probability simplices and the undivided inequalities. Bisection can therefore enclose its left endpoint.

\term{Symmetries.} A side-preserving host automorphism permutes all embeddings and common root coordinates simultaneously. A side-preserving automorphism of $H_i$ may permute the designated tuples in $\mathcal R_i$, respecting the order within each tuple. This permutes the constraints for $H_i$. The shore restriction matters even for $K_2$, since interchanging the endpoints of this host sends its prescribed edge embedding outside the allowed set. Averaging over any finite group preserving the full system and objective gives a common variable per orbit. Count orbit multiplicities in sums.

\clearpage
\section{A rational witness}
In the example of Chapter~\ref{sf42:mixed} at $4/5$, one optimal solution has $M=72$. Group the 92 ordered triples by whether a leaf is $x_1$, the centre is $y_1$, or neither event occurs. Their multiplicities are $32,12,48$. The respective probabilities per triple are
\[
 \frac5{528},\qquad\frac1{72},\qquad\frac{35}{3168}.
\]
They sum with these multiplicities to one. For an independent upper bound note that exactly 12 triples have centre $y_1$. The cycle $C_8$ forces their total probability to be at least $1/6$ by Chapter~\ref{sf42:threshold}, so $M/6\le12$. To see that the upper bound is attained one need only specify the weights below. Each entry is mass per labelled embedding, before dividing by 72. Group columns by whether the embedding uses $x_1$ and $y_1$ anywhere in its image.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Template&Neither&Only $x_1$&Only $y_1$&Both\\\midrule
$C_6$&$9/176$&$1/132$&$1/88$&$2/33$\\
$C_8$&$1/88$&$1/132$&$5/528$&$1/176$\\
$K_{2,3}$&$13/264$&$5/44$&$1/12$&---\\
$Q_3$&$1/88$&$1/132$&$5/528$&$1/88$\\
\bottomrule
\end{tabular}
\end{center}
The class sizes in the same order are
\[
\begin{array}{rrrr}
576&864&864&432\\
576&2304&2304&4608\\
288&192&432&0\\
576&2304&2304&2304.
\end{array}
\]
For the eight-cycle the four masses are $72/11,192/11,240/11,288/11$. The total probability of using $x_1$ is $20/33$ and that of using $y_1$ is $2/3$. A fixed first leaf therefore has probability $5/33$ to be $x_1$ and the centre has probability $1/6$ to be $y_1$. Dividing the former by the 16 possible completions of this ordered event gives $5/528$.

To check the atom inequalities by hand, let $l,r$ be the two side sizes, $D$ the joint use probability, $p=5/33$, $b=1/6$ and $u=1-2p-b$. Symmetry gives the conditional use of $y_1$ when a leaf is $x_1$ as $D/(lp)$, and the use of $x_1$ when the centre is $y_1$ as $D/(rb)$. At ordinary roots these two probabilities are respectively
\[
 \frac{(r-1)b-2D/l}{u},\qquad \frac{(l-2)p-D/r}{u}.
\]
Subtract the probability of using the special vertex outside the root from the number of positions remaining on that side, then divide by the remaining ordinary candidates. This gives the ordinary atom probabilities. Substitution yields maximum $4/5$, attained for example by an ordinary right vertex of the eight-cycle when the centre is ordinary. The source check performs the equivalent enumeration on all positions.
\par\smallskip

\clearpage
\section{The dual on stars}
Assume henceforth that the templates have no isolated vertices and each has at least one right-centred star on $t\ge1$ distinct left leaves. Use \emph{all} such ordered stars and suppose the side-preserving automorphisms of each template act transitively on its ordered stars. Fix $0<\varepsilon\le1$. Let $v=\max_i v(H_i)$.

For an embedding $\phi$ let $u_\phi(P)$ be the probability that a uniformly chosen unordered star position maps to the unordered host star $P$. Replace $\mathbf1_{\phi R=s}$ in both sums of \eqref{sf42:lp} by $u_\phi(P)$, using a single constraint of each kind per template and star, with $Q_P\le1$. Call the optimum $M_0$.

\begin{lemma}
The ordered optimum is $t!\,M_0$.
\end{lemma}
\begin{proof}
Average an ordered solution over positions, sum over orderings of each star, then divide all masses by $t!$ to respect the caps. Conversely, average an unordered solution over template automorphisms. A fixed ordered position now has the distribution of a uniformly random ordered position before averaging. Each of the $t!$ orders has the same mass. This remains true with a vertex-use event since the entire image is unchanged. Multiply masses by $t!$.
\end{proof}

Use free prices $f_i(P)$ for the equalities, nonnegative $g_i(P,z)$ for the atom constraints after eliminating $Q_P$ there by equality, and nonnegative $\lambda_P$ for the caps. The dual minimizes $\sum_P\lambda_P$ with
\begin{align}
 \lambda_P-\sum_i f_i(P)&\ge1,\label{sf42:price}\\
 \sum_P u_\phi(P)\bigg[f_i(P)+
 \sum_{z\notin P} g_i(P,z)(\one_{z\in\ImgS\phi}-\varepsilon)\bigg]&\ge0
 \quad(\phi\in\Phi_i).\label{sf42:avoid}
\end{align}
These are the coefficients of $Q_P$ and $w_{i,\phi}$ respectively in a linear combination bounding the objective. Finite LP strong duality applies since the zero solution is feasible and the caps bound the value.

\term{A coloured obstruction.} Call $P$ cheap if $\lambda_P<1$. Choose for it a colour $i$ with $f_i(P)<0$ using \eqref{sf42:price}. Set
\[
 T_P=\left\{z\notin P:g_i(P,z)>\frac{\varepsilon}{v}\sum_{z'\notin P}g_i(P,z')\right\}.
\]
Then $|T_P|\le v/\varepsilon$. There is no embedding of $H_i$ with every star cheap of colour $i$ and its entire image disjoint from each corresponding $T_P$. Otherwise the positive contribution from the used vertices in each bracket in \eqref{sf42:avoid} is at most $\varepsilon\sum_z g_i(P,z)$. Every bracket in the support is strictly negative.

\clearpage
\section{Shared edges}
Write $Z_i(n)$ for the largest possible edge count of a bipartite host with at most $n$ vertices per side and no side-preserving copy of $H_i$. Orientation matters when the template has unequal sides. Write $e=e(G)$.

\begin{theorem}\label{sf42:edge}
For edge roots under the preceding assumptions,
\[
 M_0\ge e-2^{2+\lceil v/\varepsilon\rceil}\sum_i Z_i(n).
\]
\end{theorem}
\begin{proof}
Take an optimal dual. Keep each vertex independently with probability $1/2$. Retain a cheap edge $P$ if both ends survive and no vertex of $T_P$ survives. Each cheap edge has probability at least $2^{-2-\lceil v/\varepsilon\rceil}$ of being retained. The retained colour-$i$ graph contains no copy of $H_i$ in its prescribed orientation. Indeed every vertex of such a copy survives because each lies on an edge, contradicting the coloured obstruction. Take expectations to bound the number of cheap edges. Each remaining edge contributes at least one to the dual objective.
\end{proof}

\term{Passing to a fixed target.} For a schedule of cost $C$ take $\varepsilon=1/(C+1)$. If the right side of the theorem is positive, normalize a solution and apply Theorem~\ref{sf42:glue}. The success probability is at least $1/(C+1)$. For general hosts, an equiprobable independent bipartition keeps half the edges in expectation, so the order of the bound is unchanged.

For edge attachments of $C_6$ and $C_8$ this gives $O(n^{4/3})$ by the even-cycle bounds. Including $K_{2,3}$ and the cube gives $O(n^{8/5})$ using the four exponents $4/3,5/4,3/2,8/5$. These exponents suffice for this deduction. The example in Chapter~\ref{sf42:mixed} has three-vertex intersections, so this calculation concerns a different graph.

\section{A one-sided fallback}
For any fixed template with $a$ left and $b$ right labels and maximum right degree $d\ge1$, one has $Z(n)=O(n^{2-1/d})$. Here is a short proof to fix the orientation. Set $h=\max(a,d)$ and $D_y=|N(y)|$. For each $D_y\ge h$, distribute weight $D_y^d$ equally among the $h$-sets of $N(y)$. A $d$-set with fewer than $b$ common neighbours occurs at fewer than $b$ centres, at each with weight at most
\[
 D_y^d\binom hd\big/\binom{D_y}d=O_h(1).
\]
All such sets account for $O(n^d)$ weight. If $e$ exceeds a sufficiently large multiple of $n^{2-1/d}$, convexity gives more total weight. Place the left labels in an uncovered $h$-set, pad each required neighbourhood to size $d$, and choose distinct right images greedily.

\clearpage
\section{Shared stars}
\begin{theorem}\label{sf42:star}
Under the star assumptions with $t\le d$ and all right degrees at most $d$, there are constants $c,C_0>0$ depending only on the templates, $t,d,\varepsilon$, such that
\[
 e\ge C_0 n^{2-1/d}\quad\Longrightarrow\quad M_0\ge c e^t/n^{t-1}.
\]
\end{theorem}
\begin{proof}
Let $h$ be at least $d$ and every template's left size, $b$ the largest right size, $k$ the number of templates. Choose $L\ge h$ by finite Ramsey theory so every $k$-colouring of the $t$-sets of an $L$-set has a monochromatic $h$-set.

Suppose an optimal dual costs less than $ce^t/n^{t-1}$. Discard right centres with $D_y<e/(4n)$, losing at most $e/4$ edges. Discard also those with at least a $\delta$ fraction of their $t$-stars expensive. For large $C_0$ each such centre costs at least $\delta\binom{D_y}t\ge c_1D_y(e/n)^{t-1}$, for $c_1$ depending on $\delta,t$. Choose $c$ small so this loses at most $e/4$ further edges. The remaining centres $Y'$ satisfy $\sum_{Y'}D_y^d\ge (e/2)^d/n^{d-1}$.

Retain each host vertex independently with small probability $\rho$. For a given $y\in Y'$ consider a uniform $L$-set $S$ in $N(y)$ independently of retention. Require $y,S$ to survive. Require each $t$-star $P$ on $S$ centred at $y$ to be cheap and all its $T_P$ to be omitted. Given survival of $y,S$, a random ordering of $S$ remains uniform among ordered choices. For any specified $t$ positions the conditional failure probability is at most
\[
 \delta+\frac{(L-t)v}{\varepsilon(D_y-t)}+\frac{\rho v}{\varepsilon}.
\]
The terms account for the price, conflicts within the remaining positions after fixing the star, and retained conflicts outside the chosen vertices. Choose $\delta,\rho$ small and $C_0$ large so that multiplying by $\binom Lt$ gives at most $1/2$. Thus with weight $D_y^d/\binom{D_y}L$ on each pair $(y,S)$, some one global sample has good pairs of total weight at least $\rho^{L+1}\sum_{Y'}D_y^d/2$.

In each good pair choose a monochromatic $h$-set of colour $i$. For a $d$-subset $A$ thereof call $(A,i)$ thin if fewer than $b$ retained centres see all of $A$ with every $t$-star on $A$ cheap of colour $i$ and all respective conflicts omitted. A thin pair occurs at fewer than $b$ centres and at each accounts for at most $D_y^d\binom Ld/\binom{D_y}d=O_L(1)$ weight. Summing gives $O(n^d)$, too little for large $C_0$. Choose an $h$-set with no thin pair of its colour. As above, pad neighbourhoods and greedily embed $H_i$ with distinct retained centres. All images survive and avoid each prescribed conflict set, contradicting \eqref{sf42:avoid}.
\end{proof}

For the four-template schedule use $t=2,d=3,\varepsilon=1/24$. This proves an $O(n^{5/3})$ bound for that target independently of the ten-vertex host calculation.
% End chapters/dual42.tex
% Begin chapters/threshold42.tex
\chapter{Collision Thresholds and Obstructions}\label{sf42:threshold}
\section{An exact endpoint}
On a fixed host, how small can the common conditional cap in \eqref{sf42:atom} be? Even if both templates separately admit a small cap, the joint problem also restricts the distribution on their intersections.

\begin{theorem}\label{sf42:exact}
Let $m\ge4$, $r=m-2$, and $G=K_{m+1,m+1}-xy$ with $x$ on the left. Use the templates $C_{2m}$ and $K_{2,m-1}$, the smaller side of the latter on the left. With all ordered two-leaf stars centred on the right the minimum feasible cap is $1-a_0$, where $a_0\in(0,1/m)$ is the unique solution of
\begin{equation}\label{sf42:poly}
 \frac{2r a_0}{r+(r-1)a_0}+\frac{r a_0}{1-a_0}=1.
\end{equation}
\end{theorem}
\begin{proof}
The left side increases strictly from zero and exceeds one at $1/m$. Write $a=1-\varepsilon$. Clearly $\varepsilon=0$ is impossible. Let $p$ be the probability the first leaf maps to $x$, and $b$ the probability the centre maps to $y$. Swapping the leaves gives the same $p$ for the second. The three events are disjoint. Call their complement ordinary, with probability $u=1-2p-b$.

Independently choose a uniform ordered position in the cycle. For each embedding this makes each individual coordinate uniform over its own side of the copy. Thus $x,y$ occur in the image with probabilities $mp,mb$ respectively. Write $D$ for the probability that both occur. In particular $b\le1/m$.

Given a root with centre other than $y$, the $m-1$ fresh right images have only $m-1$ ordinary candidates besides $y$. Each candidate has conditional use probability at most $1-a$. Consequently $y$ has conditional use probability at least $(m-1)a$. Averaging, and then restricting the same estimate to the event that the first leaf is $x$, gives
\[
 (m-1)b\ge(1-b)(m-1)a,\qquad D/m\ge p(m-1)a .
\]
For an ordinary root the analogous lower bound for $x$ is $ra$. Subtracting the two leaf events and the event that $x$ occurs with centre $y$ gives
\[
 rp-D/m\ge ra u,\qquad [r+(r-1)a]p\ge ra(1-b).
\]
In the complete bipartite template, $y$ cannot occur at all when a leaf is $x$. Its total use outside the centre is $rb$, so $rb\le(1-a)u$. Divide by $1-b$ and substitute the last lower bound on $p$ and $b/(1-b)\ge a$. This gives the left side of \eqref{sf42:poly} at $a$ at most one. Hence $a\le a_0$.

\clearpage
\term{Constructing equality.} Set
\[
 a=a_0,\qquad b=\frac a{1+a},\qquad p=\frac{rb}{r+(r-1)a},
 \qquad D=mp(m-1)a .
\]
Partition the embeddings by the occurrence of $x,y$. Use uniform weights within each class, with the following total probabilities.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Template&Neither&Only $x$&Only $y$&Both\\ \midrule
$C_{2m}$& $1-mp-mb+D$ & $mp-D$ & $mb-D$ & $D$\\
$K_{2,m-1}$ & $1-2p-(m-1)b$ & $2p$ & $(m-1)b$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
We have $p\le b<1/(m+1)$, and the first entry factors as $(1-(m-1)a)(1/(1+a)-mp)>0$. Thus all masses are nonnegative. A nonadjacent pair in the cycle can map to $x,y$, so all positive classes exist. Both templates are transitive on the ordered stars. Permuting the ordinary host vertices shows that specifying the masses of the three types $X,Y,N$ (a leaf is $x$, the centre is $y$, neither) determines the root law. These masses are $2p,b,u$ for both templates, with the two leaf orders equally likely.

The entries below give the conditional probabilities of using the indicated vertex anywhere in the image. A dash means the root already contains it.
\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule Template&Vertex&$X$&$Y$&$N$\\\midrule
Cycle&$x$&---&$(m-1)ap/b$&$ra$\\
Cycle&$y$&$(m-1)a$&---&$(m-1)a$\\
Biclique&$x$&---&$0$&$0$\\
Biclique&$y$&$0$&---&$1-a$\\\bottomrule
\end{tabular}
\end{center}
For instance, for the cycle the probability of using $x$ at a $Y$ root is $(D/m)/b$. At an ordinary root it is $(rp-D/m)/u$. The two nontrivial $y$ entries for the cycle follow from $D/(mp)$ and $[(m-1)b-2D/m]/u$. In the biclique $rb/u=1-a$ by \eqref{sf42:poly}.

Since $ra\le(m-1)ap/b\le(m-1)a<1-a$, all indicated atoms satisfy the cap. Ordinary vertices outside the root on each side are exchangeable. In the cycle the ordinary left atom is at most $(r-ra)/r$ when $x$ is absent from the root and $r/(r+1)$ otherwise. The right atom is $1-a$ or $(m-1)/m$ respectively according as $y$ lies outside or inside the root. In the biclique no new left vertex is used and an ordinary right atom is at most $r/(m-1)$. This verifies all constraints.
\end{proof}

\clearpage
\section{Adding the cube and a short cycle}
\begin{corollary}\label{sf42:four}
On $K_{5,5}-xy$, the four templates of Chapter~\ref{sf42:mixed} have exact two-leaf threshold
\[
 \varepsilon_*=\frac{\sqrt{73}-7}2.
\]
\end{corollary}
\begin{proof}
For $m=4$, \eqref{sf42:poly} reduces to $a^2-9a+2=0$, with $p=1/6$. The two-template obstruction still applies. For the cube use the same class masses as for $C_8$. It has the same two side sizes and a nonadjacent pair. Its automorphisms are transitive on ordered stars by viewing it as $K_{4,4}$ minus a matching. Thus the preceding calculation applies unchanged.

For $C_6$ take the probabilities of using $x,y$ to be $3p,3b$, with joint probability $1/4$, again uniformly within classes. These define nonnegative masses since $0.18<b<0.19$. The common root law is preserved. The four relevant entries, obtained by the same subtraction, are
\begin{align*}
 \Prb(x\text{ used}\mid Y)&=1/(12b),&
 \Prb(x\text{ used}\mid N)&=(p-1/12)/u,\\
 \Prb(y\text{ used}\mid X)&=1/2,&
 \Prb(y\text{ used}\mid N)&=(2b-1/6)/u .
\end{align*}
They are all below $0.51$ and ordinary atoms are at most $2/3$. This supplies the matching construction.
\end{proof}

\term{Three different numerical assertions.} At $193/250$ the LP has value zero. At $77201/100000$ a positive solution exists. Twenty bisection steps from $[0,1]$ give the sharper bracket
\[
  \frac{404751}{524288}<\varepsilon_*\le\frac{809503}{1048576}.
\]
These rational statements also follow directly by squaring after isolating the positive radical. Only the preceding argument determines the exact value. In the source check each field element is written $b_0+b_1a$ with rational coefficients. Products use $a^2=9a-2$, and signs follow by comparing $2b_0+9b_1$ against $b_1\sqrt{73}$, handling signs before squaring. No rounding is needed in any of the conditional inequalities.

The case $m=4$ has 20,928 labelled embeddings in total. The independent check counts them directly from the binary matrices, tabulates every ordered projection and every nonzero outside-vertex event, and evaluates both the algebraic construction and the rational witness from Chapter~\ref{sf42:dual}.
\par\smallskip

\clearpage
\section{Four ways that compatibility can fail}
\term{An overlap may have two different laws.} Return to uniform homomorphisms as in Chapter~\ref{sf42:marginal}. In the host \code{11/10}, maps of a labelled cycle correspond to cyclic binary words with no adjacent ones. For $C_8$ there are 47 words. Equality at distance two holds in 31 and equality at distance four in 29. For $C_{10}$ the three counts are 123, 81 and 75. These counts follow by trying $2^8$ or $2^{10}$ words and discarding any adjacent ones, including across the ends.

Two cycles giving these different distances to the same labels cannot both be uniform marks. Each disjoint pair of conflicting cycles costs one mark. The pairs must be disjoint as pairs of cycles, though their vertices may overlap.
\begin{center}
\begin{tabular}{@{}llrrr@{}}
\toprule Input&Flag&Induced copies&Disjoint pairs&Marks attained\\\midrule
\code{R05-C06}&$C_8$&26&2&24\\
\code{R06-C02}&$C_{10}$&75&3&72\\
\code{R07-C01}&$C_{10}$&47&1&46\\
\code{R11-C02}&$C_{10}$&38&1&37\\\bottomrule
\end{tabular}
\end{center}
For instance, the labels $x_4,x_8$ in the first input have distances four and two in the cycles with zero-based vertex sequences $(2,15,7,11,4,19,3,17)$ and $(1,11,7,13,3,8,5,12)$. The first eight labels are left vertices. The upper certificates and schedules together prove optimality for this particular marking question.

\term{Full support does not ensure a common marginal.} In $K_{3,3}-xy$ every edge extends to both a four-cycle and a six-cycle. In every six-cycle four edges touch $x$ or $y$. A four-cycle can contain at most one of those vertices and hence at most two such edges. Averaging over edge positions would force the same event to have probability $2/3$ and at most $1/2$, even with $\varepsilon=1$.

\term{Uniform weights can be far apart.} Take the disjoint union of $s^7$ copies of $K_{s^8,s^8}$ and one $K_{s^9,s^9}$. Here $n\asymp s^{15}$ and $e\asymp s^{23}\gg n^{3/2}$. Uniform homomorphisms of $C_6,C_8$ land in the large component with probabilities $1/(1+s),s/(1+s)$ respectively, by counting powers of the side sizes. A common projection dominated pointwise by $D$ times each projected law would give $1\le 2D/(1+s)$ by considering that component and its complement.

\term{Pairwise agreement need not close a cycle.} In a six-cycle let $AB,BC$ have the left-pair law of a uniform $K_{2,3}$ homomorphism and $AC$ the law of two independent uniform left images. The singleton laws agree, but the first two pairs have diagonal weight $2^3$ per entry and off-diagonal weight one. Thus $\Prb(A=B)=\Prb(B=C)=4/5$, forcing $\Prb(A=C)\ge3/5$ instead of $1/3$. The tree witness in Theorem~\ref{sf42:glue} avoids this obstruction.
% End chapters/threshold42.tex
\clearpage
\renewcommand{\blocktitle}{Research notes}
% Begin chapters/map42.tex
\chapter*{Research routes and sources}\markboth{Research routes and sources}{}
\addcontentsline{toc}{chapter}{Research routes and sources}

\section*{Examples of the different searches}
A search limit restricts discovery. Failure to find a witness gives no obstruction.
The examples below illustrate which data to inspect after each search.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Example & What to inspect\\\midrule
\code{R08-C04} at order 8 & Compare the reviewed upper bound with the candidate.\\
Batch for \code{R08-C04} & Inspect the 22 pin sets with repetitions and the two deletion counts.\\
Cycle marginal for \code{R05-C06} & Check the joint draws of the eight-cycles and identify conflicts.\\
Chain with parameter 4/5 & Compare the finite root law, its capacity and the overlap tree.\\
Four fixed templates & Derive the exact algebraic endpoint.\\
Bisection at 20 bits & Check the rational witnesses bracketing the threshold.\\\bottomrule
\end{tabularx}
\end{center}

Part IX leaves the earlier A2 register unchanged. The finite checks test the displayed examples. General statements about all hosts require the mathematical arguments in the corresponding chapters.

\section*{Reading alongside Part IX}
\small
\term{Expansion.} A. Grzesik, O. Janzer and Z. L. Nagy, \href{https://arxiv.org/abs/1904.07219}{The Turán number of blow-ups of trees}, Theorem 1.5 treats complete $r$-degenerate bipartite graphs of complexity two. For the blown-up trees in Section~5.4 see their Definition 1.8 and Theorem 1.9. Chapter~\ref{sf42:batch} gives the precise pin rule used here.

\term{Marginals.} B. Szegedy, \href{https://arxiv.org/abs/1406.6738}{An information theoretic approach to Sidorenko's conjecture}, Section 3, and D. Conlon, J. Kim, C. Lee and J. Lee, \href{https://arxiv.org/abs/1805.02238}{Sidorenko's conjecture for higher tree decompositions}, Theorem 1, for gluing probability laws. For the folding argument compare D. Conlon and J. Lee, \href{https://arxiv.org/abs/1611.05784}{Finite reflection groups and graph norms}.

\term{Template estimates.} Z. Füredi and M. Simonovits, \href{https://arxiv.org/abs/1306.5167}{The history of degenerate (bipartite) extremal graph problems}, Theorems 3.11, 4.6 and 7.1. The numerical bounds used in Chapter~\ref{sf42:dual} are sufficient for the indicated applications. No priority or best-bound claim is intended.
\normalsize
% End chapters/map42.tex
\addtocontents{toc}{\protect\clearpage}
\partline{X\enspace Inequalities}
% Begin chapters/hosts10.tex
\chapter{Transferring a theorem through a host}\label{ch:hosts10}
\term{The problem.} Suppose a search prints $4/3$ for a graph with thirty-two vertices. Can a reader verify the bound without repeating the search? We begin with a case where the work consists of a path, an injection and a theorem about a different graph. The theorem remains a mathematical input even if every edge of the injection has been checked.

\section{An ordered inclusion}
Let $F$ have ordered rows $0,\dots,a-1$ and columns $a,\dots,a+b-1$. Label the vertices of a finite graph $H$ and write $E_H$ for its unordered edge set. A table $f$ indexed by \emph{all vertices of the current target $F$} is a witness if its entries are distinct labels of $H$ and
\[
                  ij\in E(F)\quad\Longrightarrow\quad
                    \{f(i),f(j)\}\in E_H .
\]
Nonedges impose no restrictions. One may reverse the two shores. For a disconnected target there need be no single orientation across components. The table is checked directly against edges.
\begin{proposition}[Transfer]\label{prop:host10}
If the table is defined on $V(F)$, passes the above tests and $\ex(N,H)\le C N^b(\log N)^p$ for $N\ge 2$, the same bound holds for $F$.
\end{proposition}
\begin{proof}
An embedding of $H$ in an $F$-free graph would compose with $f$ to give an embedding of $F$. Take the maximum over these graphs.
\end{proof}
For instance, mapping both ends of a two-edge path to one vertex of a single edge preserves incidence but fails injectivity. The single edge has extremal number zero and the path admits a matching as an avoiding graph. This small test detects an erroneous homomorphism check.

\term{Which graph is transferred?} If the search first reduces $F$ to $F_0$, the table gives only $\ex(N,F_0)\le\ex(N,H)$. Restore peeled vertices at a cost of $O_F(N)$ by deleting low-degree vertices and extending in reverse order. Restore each shortened path by Lemma~\ref{lem:ear10}. For example, compressing five consecutive edges of $C_6$ to its remaining edge leaves $K_2$. Transferring the zero bound for $K_2$ without paying for the path would contradict the $C_6$ lower bound in Chapter~\ref{ch:lower10}.

\section{The external registry}
Here are the families accepted by the external route. We use the numbering of the linked preprints. In each case the family parameters are fixed before taking $N$ large. The software also restricts the size of a constructed host to 64. This size restriction has no role in the theorems.
\begingroup
\def\src#1#2{\href{https://arxiv.org/abs/#1}{#1}, Thm.~#2}
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Host & Power $b$ & Source\\
\midrule
\code{Prism} $(2k),\,k\ge4$ & $3/2$ & \src{2303.13380}{1.1}\\
\code{H} $(k,l)$ & $4/3$ & \src{2303.13380}{1.2}\\
\code{P} $(k,l)$ & $3/2$ & \src{2303.13380}{1.4}\\
\code{Grid} & $3/2$ & \src{2203.05485}{1.2}\\
\code{Blow} $(k),\,k\ge2$ & $3/2+1/(k+1)$ & \src{2006.01062}{1.15}\\
\code{ThetaBlow} $(t),\,t\ge2$ & $5/3$ & \src{2006.05897}{1.4}\\
\code{Plus} $(s,t),\,4\le s\le t$ & $\frac32-\frac{s-2}{2s(s-1)}$ & \src{2112.13119v3}{1.3}\\
\code{JS} $(r),\,3\le r\le6$ & $2-\frac{1-2^{1-r}}{r-1}$ & \src{2211.02015}{1.4}\\
\bottomrule
\end{tabular}
\end{center}
\endgroup
In this table $p=0$ except for \code{Blow}, where the transferred bound carries $p=2k/(k+1)$. For $k=6$ the pair is $(23/14,12/7)$. The logarithm vanishes after division of the logarithmic inequality by $\log N$ and passage to the limit. That operation gives no constant-factor claim at $23/14$.

\subsection{Constructing the graph in a theorem}
The prism joins corresponding vertices of two disjoint $2k$-cycles. In particular the first row gives no proof for a hexagonal prism. Chapter~\ref{ch:joint} treats that graph by a different argument.

For \code{H} take $k$ odd, $k\ge3$, and $l$ even, $l\ge2$. Draw $k$ horizontal paths of $l$ vertices indexed from one. Join $(i,j)$ to $(i+1,j)$ for $i<k$ and $i+j$ even. Identify all even positions in the top row and all odd positions in the bottom row, separately. Work with the underlying simple graph. A row of length two needs no identification. For \code{P} take $k,l\ge2$ and read the second coordinate modulo $l$. Between layers $i,i+1$ join position $j$ to $j$ and $j+(-1)^i$. The two constructions have different boundary conditions.

The grid in the registry is the Cartesian product of the tree on $0,\ldots,6$ with edges $01,12,13,34,35,56$ and the path on four vertices. In a Cartesian product only one coordinate changes along an edge. A two-fold blow-up instead replaces each vertex by an independent pair and each edge by all four cross edges. The underlying graphs are $C_{2k}$ and $t$ internally disjoint three-edge paths with common ends. The cube uses binary strings with edges at Hamming distance one.

For \code{Plus}, add the marked edge \emph{inside the $s$-part} before subdividing all edges once. Interchanging $s,t$ in the formula without moving the marked edge is invalid. Chapter~\ref{ch:marked10} compares this result with two counting arguments. The primary citation is retained even when a separate argument appears stronger.

\subsection{What belongs to the verifier}
A table should be reconstructed from its named parameters. Reusing a submitted edge set would let an erroneous witness invent a missing edge. The checker reconstructs the graph, tests the surviving labels and the injection, and recomputes the exponent, logarithmic loss and order. Proving the externally quoted theorem and comparing every edition remain human tasks. Native template searches that emit existing tree or rooted certificates are checked by their own rules in Chapter~\ref{ch:structural}. Their appearance in the same search menu does not make them external citations.
\par\smallskip
% End chapters/hosts10.tex
% Begin chapters/reduce10.tex
\chapter{Eliminating paths and attaching pieces}\label{ch:reduce10}
\section{A loss that must be charged}
An odd path can sometimes be replaced by a single edge. The internal vertices must be distinct, must have degree two in the current target, and must differ from both ends. An edge between the ends may already exist. Keep it in that case.

\begin{lemma}[Path reduction]\label{lem:ear10}
Suppose $F'$ results from replacing a path of length $2k-1$, $k\ge2$, by an edge as above. There is a constant $c_F$ such that
\[
           \ex(N,F)\le \ex(N,F')+c_F\ex(N,C_{2k}).
\]
In fact every $F$-free graph has an $F'$-free spanning subgraph after deletion of at most the second term.
\end{lemma}
\begin{proof}
Call an edge usable if it has $|V(F')|+1$ alternative simple paths of length $2k-1$ with disjoint interiors. A copy of $F'$ consisting of usable edges extends along its distinguished edge, since at least one alternative avoids the other vertices of that copy.

For every other edge $e$ fix a maximal disjoint collection of interiors. Their union $B_e$ has size at most $b=|V(F')|(2k-2)$ and misses the ends of $e$. Select vertices independently with probability $1/2$. Retain just the unusable edges whose ends are selected and whose entire $B_e$ is missed. A retained $2k$-cycle would complete any of its edges by a path avoiding that edge's blocker. Each unusable edge survives with probability at least $2^{-2-b}$. Take expectations.
\end{proof}

For clarity we recall a proof that $\ex(N,C_{2k})=O_k(N^{1+1/k})$. Apply the maximal-density selection of Chapter~\ref{ch:structural} at exponent $1+1/k$, keeping a bipartite graph on $n$ vertices with $\Theta(nD)$ edges and maximum degree $O_k(D)$. With adjacency matrix $A$ put $Z_j=\operatorname{tr} A^{2j}$. If no simple $2k$-cycle occurs, every closed $2k$-walk has two equal cyclic positions at a positive even separation less than $2k$. Rotation and a union bound give
\[
 Z_k\le 2k\sum_{i=1}^{k-1}\sum_v(A^{2i})_{vv}(A^{2k-2i})_{vv}
       \lesssim D Z_{k-1}.
\]
The diagonal sequence at each vertex is a moment sequence on the squared eigenvalues and so is log-convex. The product is largest at an endpoint and $(A^2)_{vv}=d_v$. Interpolation between $Z_1$ and $Z_k$ gives $Z_k\lesssim D^{k-1} Z_1\lesssim nD^k$. The Rayleigh quotient of the constant vector gives $Z_k\gtrsim D^{2k}$. Thus $D^k\lesssim n$, as required.

\begin{example}[A compressed inclusion]
In \code{R07-B09} a seven-edge path loses six internal vertices. The resulting 26 labels inject into the honeycomb host of Chapter~\ref{ch:hosts10}. Restoring the path costs a cycle of length eight, hence power $5/4$. The resulting bound is $\max(4/3,5/4)=4/3$. A three-edge path would cost $3/2$ and the same conclusion would no longer follow. The charged order of one compression is $k+1$.
\end{example}

\section{When the pieces can be combined}
For sequential reductions, check each path in the graph present at that step. For a joint argument about several reduced targets, start with a common $F$-free host. Delete the blocked edges for one reduction sequence, then the next. Earlier exclusions persist under deletion. This justifies sharing statistics after all prunings when every deletion costs lower order than the starting edge count.

\term{Gluing.} Suppose two pieces meet in exactly the distinguished edge and its ends. The second piece must admit an automorphism swapping the ends for the following unoriented test. Declare an edge bad if it can be stopped from extending to that second piece at the prescribed edge by excluding at most $|V(H_1)|-2$ other vertices. Retain bad edges after the random selection of the proof above. A selected second piece would contradict the blocker at its distinguished edge. The remaining edges avoid the first piece since otherwise the second piece could be attached avoiding all its additional vertices, with the orientation corrected by the automorphism. The exponent is at most the larger of the two. A temporary joining edge can be dropped at the end.

\term{Residual graph.} Delete opposite roots and peel the vertices of degree at most one. If the nonempty connected remainder has a proof at $\beta$, Chapter~\ref{ch:structural} gives $1+1/(3-\beta)$ at a cost of two additional roots. Indeed the edge links have order $O(D)$, and counting their edges gives $D^4\lesssim ND^{1+\beta}$ at a constant-factor endpoint once $D^2\gg N$. In the other range the exponent is at most $3/2$. For exponent-only inputs use $\beta+\epsilon$ first. In \code{R11-A05} the residual graph has 26 vertices and 41 edges. A six-cycle marginal schedule gives $3/2$ there and the lift gives $5/3$ at order eight. In \code{R07-B06} the eight-cycle side can reverse a common edge. Its bound and that of the 24-vertex side are both $3/2$. These examples use different composition rules.

\par\smallskip
% End chapters/reduce10.tex
% Begin chapters/square10.tex
\chapter{The weighted square}\label{ch:square10}

Two constructions can constrain the same graph statistic. A schedule starting from a square gives an upper bound on a fourth moment. The next chapter obtains a lower bound on that moment from a different schedule. The random maps can be sampled separately, provided the underlying host is the same.

\section{A probability law on squares}

Take a cut with $e_0>0$ edges retaining at least half the edges of an $N$-vertex host. Delete vertices of current degree less than $D=e_0/(2N)$ until none remain. The bipartite graph $G=(X,Y)$ left over has $e$ edges with $ND\le e\le 2ND$. Its degrees $d_v$ satisfy $d_v\ge D$. No upper degree bound is needed. Put
\[
 a_v=1/d_v,\qquad S_{uv}=\one_{uv\in E(G)}\sqrt{a_u a_v},
 \qquad T_m=\tfrac12\operatorname{tr}(S^m)\quad(m\text{ even}).
\]
For $y,w$ on the same side set $q(y,w)=\sum_{z\sim y,\,z\sim w}a_z$. Then
\[
 W=T_4=\sum_{y,w\in Y}a_y a_w q(y,w)^2.
\]
Indeed each term of the trace is a closed walk weighted by the product of the $a_v$ over its positions. Rotation by one step exchanges the starting sides. Expanding the square sums over the other two positions independently, including repetitions. For every positive even $m$, $T_m\ge1$ since $S$ has eigenvectors $\sqrt{d_v}$ and its signed version on the two sides, with eigenvalues $1$ and $-1$.

\begin{theorem}[Square schedule]\label{thm:square10}
Start with a square on four distinct labels. Each additional label is joined to two older labels on the opposite side, called pins. Before the addition the pins must have at least two distinct common neighbours. If the resulting graph contains $F$ and $G$ is $F$-free, then
\[
                         D^2W\le AN,
\]
where $A$ counts unordered pairs of distinct labels on the same side, including auxiliary labels.
\end{theorem}

\begin{proof}
Fix the schedule before sampling. Sample a side-preserving homomorphism of the seed with probability proportional to the product of the four position weights. At a step with pin images $y,w$, draw the new image $z$ among their common neighbours with probability $a_z/q(y,w)$. An old witness ensures positive denominator, even when the two pins coincide in the image. A batch using the same pins can be drawn successively.

Every labelled square present at any step has the seed law. Indeed an old square keeps its distribution. A new square uses the two pins and some old common neighbour $u$. Choose another old common neighbour distinct from $u$. These two labels and the pins form an old square. By induction the ordered pin images have law $a_y a_w q(y,w)^2/W$ and, given just those images, the image of $u$ has law $a_z/q(y,w)$ on their common neighbourhood. The fresh draw uses only the pins and independent randomness. Thus it is independent of the image of $u$ given the pins, proving the assertion.

\term{A comparison with the full history.}
Given the past, the chance of hitting a specified old image on the new side is at most $1/(Dq(y,w))$. The old image can depend arbitrarily on the pins. For a seed pair condition on the opposite two positions and expose one member of the pair first. Averaging in either case bounds the collision probability by
\begin{align*}
 \frac{1}{DW}\sum_{y,w\in Y}a_y a_w q(y,w)
 &=\frac{1}{DW}\sum_{z\in X}a_z\Big(\sum_{y\sim z}a_y\Big)^2\\
 &\le \frac{1}{DW}\sum_{y\in Y}d_y a_y^2
 \le \frac{N}{D^2W}.
\end{align*}
Cauchy--Schwarz cancels $a_z d_z=1$. Interchanging the sides gives the same bound. An injective outcome would embed $F$. The union bound over all $A$ pairs proves the inequality.
\end{proof}

\section{Changing one position of a cycle}

Start with an even cycle of $m\ge4$ labels. Replace one active position at a time by a fresh label joined to its two current neighbours. Keep all historical labels and edges for the final embedding test.

\begin{proposition}\label{prop:onecycle10}
If a fixed finite sequence of these operations covers $F$, then $\ex(N,F)\lesssim N^{3/2}$.
\end{proposition}
\begin{proof}
Use the weighted cycle law of total mass $T_m$ on a prescribed starting side. Redraw a position from its conditional law given the remaining positions. Averaging restores the cycle law at every step. Conditional on the history, a collision with any one old image costs at most the largest conditional atom. For a seed comparison expose all but one of the two positions first. Summing over the retained path cancels the conditional denominator and gives at most
\[
 \frac{1}{D T_m}\sum_{v_1\sim\cdots\sim v_{m-1}}\prod_{i=1}^{m-1}a_{v_i}
 \le \frac{N}{D^2 T_m}.
\]
The sum can include paths admitting no completion. The first $m-2$ factors are walk transition probabilities and the last is at most $1/D$. Since $T_m\ge1$, a union bound in the $F$-free host gives $D^2\lesssim N$.
\end{proof}
\par\smallskip

\clearpage
\section{One draw for several marked cycles}

Recall the three paths with common endpoints in Chapter~\ref{sf42:marginal}. In the graph \code{11/10}, fix both endpoint labels at zero on their respective shores. The internal pairs $00,01,10$ have inverse-degree products $1/4,1/2,1/2$. To preserve the weighted six-cycle on either pair of paths the new draw must have probabilities $1/5,2/5,2/5$.

\begin{lemma}[Weighted cycle marginals]\label{lem:weightedblock11}
Fix an even $m\ge4$. Start with a marked $m$-cycle and fix a finite schedule satisfying the simultaneous completion conditions of Lemma~\ref{sf42:complete} for $C_m$. Each step creates at least one mark. Suppose the union of the marked cycles contains $F$ and $G$ is a nonempty $F$-free bipartite graph of order at most $N$ and minimum degree at least $D>0$. If $A$ counts all unordered pairs of distinct labels on the same shore of the union, then
\[
                              D^2 T_m\le AN.
\]
\end{lemma}
\begin{proof}
Sample the seed with probability $\prod_{i=1}^m a_{x_i}/T_m$ for each homomorphism respecting the prescribed shores. Here $x_i$ is the image at position $i$. The weight counts every occurrence of a vertex. Each permitted automorphism of the cycle preserves this law.

Let $U$ be the fresh labels of one step and $K$ the edges introduced at that step. Given the entire past, draw all images on $U$ together with probability proportional to
\[
             \prod_{u\in U}a_{x_u}\prod_{uv\in K}\one_{\{x_u x_v\in E(G)\}} .
\]
Fix any new mark. By hypothesis its old positions agree, after a permitted permutation, with the corresponding positions of an earlier mark. Their joint distribution is therefore correct by induction, and the old filling witnesses a positive normalizer. The edges incident with the fresh positions are exactly $K$ for every new mark. All remaining factors in its weight are fixed. Hence this one draw gives the required conditional law for each mark. Averaging restores every marked cycle's marginal.

Compare a fresh label with an older label or another label in its batch on the same shore. Reveal the past and all other images in the batch, including the comparison image if fresh. In a new mark the two neighbours of the chosen label have images $y,w$. Its conditional mass at $z\sim y,w$ equals $a_z/q(y,w)$, so the collision probability is at most $1/(Dq(y,w))$. This bound depends only on the exterior of the chosen position in that mark. The exterior has marginal weight $q(y,w)\prod_{i=1}^{m-1}a_{v_i}/T_m$, where $v_1,\ldots,v_{m-1}$ form the remaining walk. Cancelling on its support gives
\[
 \Prb(\text{collision of this pair})
 \le \frac{1}{D T_m}\sum_{v_1\sim\cdots\sim v_{m-1}}\prod_{i=1}^{m-1}a_{v_i}
 \le \frac{N}{D^2 T_m}.
\]
The last estimate is the walk calculation in Proposition~\ref{prop:onecycle10}. For a seed pair expose all positions except one of the pair. The same bound applies. We continue sampling after every collision. An injective outcome would embed $F$, so summing over the $A$ pairs proves the lemma.
\end{proof}
\par\smallskip
% End chapters/square10.tex
% Begin chapters/bridge10.tex
\chapter{A stationary three-edge bridge}\label{ch:bridge10}

Use $G,N,D,e,a_v,q,W$ from Chapter~\ref{ch:square10}. A path starts with distinct labels. Its images follow a simple random walk starting on the prescribed side with probability $d_x/e$ at $x$. Each oriented edge then has probability $1/e$, so the same degree law holds on alternating sides. The walk is reversible with the starting side changed when necessary.

\begin{theorem}[Two schedules]\label{thm:bridge10}
Suppose $F$ has a square schedule as in Theorem~\ref{thm:square10}. On a path repeatedly replace both interior labels of a three-edge segment by two fresh labels, retaining its endpoints. Use the current path for every move. If the union of all paths contains $F$, then $\ex(N,F)\lesssim N^{4/3}$. Both schedules are fixed and finite.
\end{theorem}

\begin{proof}
Redraw the two images jointly from the walk law conditional on the two ends. Given the exterior of the segment the same conditional law holds, by factoring the walk probability along edges. Thus every current path has the stationary law after averaging over the past. No draw is conditioned on earlier injectivity.

For $x\in X,w\in Y$ a valid segment $x,y,z,w$ has mass $a_y a_z/e$. Set $Z(x,w)=\sum_{y\sim x} a_y q(y,w)$. The end pair has mass $Z(x,w)/e$. Given the past, the first new image has probability $a_y q(y,w)/Z(x,w)$ at $y\sim x$. Bounding by its largest atom before averaging shows that the chance $P$ of hitting any one prescribed old image satisfies
\begin{align*}
 eP &\le \sum_{x,w}\max_{y\sim x}a_y q(y,w),\\
 e^2P^2 &\le \Big(\sum_{x,w}d_w\Big)
       \sum_{x,w}a_w\sum_{y\sim x}a_y^2 q(y,w)^2=|X|eW .
\end{align*}
Zero-mass end pairs contribute zero. The last step uses $d_ya_y^2=a_y$. Reversal treats the other position, and the new pair occupies opposite sides.

Expose the seed in order. Each earlier image costs at most $1/D$ per comparison. With $B$ seed comparisons and $C$ later comparisons on matching sides, $F$-freeness forces
\[
 1\le B/D+C\sqrt{NW/e}.
\]
This step uses only the path schedule. It gives $e\le 4C^2NW$ if $D>2B$, and otherwise $e\le 4BN\le4BNW$. Thus the path alone gives $D\lesssim W$. Now apply the square schedule on this very $G$. Substituting $W\le AN/D^2$ in the displayed inequality and using $e\ge ND$ gives $1\le B/D+C\sqrt{AN/D^3}$. Either $D\le2B$ or $D^3\le4AC^2N$, proving the bound.
\end{proof}

\term{The three logarithmic rows.}
Write $x,n,d,w$ for the logs of $e,N,D,W$. The expressions $x-n-d$, $x-n-w$ and $w+2d-n$ are bounded above by constants. For the middle one use the first collision inequality when $D>2B$, and $W\ge1$ otherwise. Combining with multipliers $2/3,1/3,1/3$ gives $x-4n/3\le O(1)$.

\section{Longer paths and single replacements}

\term{A cycle from two paths.}
For $r\ge3$, a square schedule covers $C_{2r}$. Start with two cycle labels on one side and two auxiliary pins opposite. Add the other $r-2$ labels on the first side at those pins. Now every required pair has the two auxiliary witnesses, so insert the remaining cycle labels at their designated pairs.

Take a stationary path of $r$ edges and redraw its entire interior conditional on its ends. The two paths together cover the cycle. Each fresh position lies inside some three-edge subpath. Given the old path and the new positions outside those two interior slots, the missing pair has the three-edge bridge law. After averaging, the new path is stationary, so the same end-pair computation bounds a comparison with any old image by $\sqrt{NW/e}$. For comparisons within either path its unconditional walk law gives $1/D$. The preceding union bound proves the $4/3$ estimate also for this longer redraw.

\term{One position on a path.}
Redrawing the middle of $x,y,z$ at fixed ends preserves the walk by the same factorization. Each realization has mass $a_y/e$. Cancelling the end-pair normalizer bounds a comparison against one historical image by
\[
      \frac1e\sum_{x,z}\max_{y\sim x,\,y\sim z} a_y\le\frac{N^2}{eD},
\]
with empty maxima zero. A fixed program covering $F$ therefore forces $D=O(1)$ or $eD\lesssim N^2$. Since $e\ge ND$, the exponent is $3/2$.

\term{Sweeping a row.}
Prepend a uniform neighbour $y_0$ to a stationary row $x_0,\ldots,x_{m-1}$. Reversibility gives an extended stationary path, at cost $1/D$ per old comparison. For $i=0,\ldots,m-2$ replace $x_i$ by $y_{i+1}$ conditional on $y_i,x_{i+1}$. Just before replacement the edge $y_i x_i$ is present. At the end $y_{m-1}x_{m-1}$ is present too. Drop $x_{m-1}$ from the active row. The new row remains stationary and all vertical edges survive in the union. Any earlier row can serve as parent in a fixed tree of sweeps. The one-position bound still applies, with active order $m+1$.

\term{Path reductions.}
Apply Lemma~\ref{lem:ear10} before taking the cut. Odd lengths at least five cost at most $4/3$, so the path program may cover the reduced target while the square schedule covers the original. For a single replacement on a path or cycle, or a sweep, lengths at least three cost at most $3/2$. All losses are additive over a fixed sequence.
\par\smallskip
% End chapters/bridge10.tex
% Begin chapters/reflection10.tex
\chapter{Reflections and collisions}\label{ch:reflection10}

A random homomorphism can identify two vertices. For certain templates a positive probability of one such identification forces a positive probability of identifying an entire shore. This stronger event is inexpensive to count. We isolate the implication because the joint construction in Chapter~\ref{ch:block10} obtains its initial collision from several overlapping copies.

Our starting point is the reflection argument of O. Janzer and B. Sudakov, \emph{On the Turán number of the hypercube}, \href{https://arxiv.org/abs/2211.02015}{arXiv:2211.02015}, especially Lemma~2.14. We prove the precise sufficient conditions used here, including the separate test for pairs on opposite halves of a reflection.

\section{Two finite tests}

Fix a simple bipartite graph $H$ with shores $P,Q$ of sizes $a,b\ge 2$, minimum degree at least two and $m$ edges. A \emph{reflection} partitions its vertices into $A,S,B$. A shore-preserving involutory automorphism $\sigma$ exchanges $A$ and $B$, fixes $S$ pointwise and there are no edges from $A$ to $B$. The \emph{fold} $\rho$ fixes $A\cup S$ and sends each $v\in B$ to $\sigma v$. The opposite fold $\rho'$ exchanges the roles of the halves. Both maps take edges to edges.

\begin{definition}[Reflection certificate]\label{def:cert37}
Supply a finite collection of oriented folds together with the following data.
\begin{enumerate}
\item An \emph{edge word} whose successive images send $E(H)$ to a singleton.
\item For each distinct pair on the same shore, either a direct word or a split. A direct word starts at that pair and ends at the whole shore. Each step requires $X\cap S\ne\varnothing$ and replaces the current set by
\[
             \rho^{-1}X=(X\setminus B)\cup\sigma(X\cap A).
\]
A split places one endpoint in each half. At least one endpoint $i$ must have a direct word for the pair $\{i,\sigma i\}$.
\end{enumerate}
\end{definition}

The two words act in different directions. An edge word folds the template down. A direct word takes inverse images of the equality set. The set can shrink at intermediate steps. A split costs one step and can only lead to a direct word. Write $D$ for the maximum number of steps in any of these pair routes, counting that first step when present.

\section{Counting homomorphisms by folding}

Let $G$ be a bipartite graph with $N$ vertices on each shore and $E>0$ edges. Write $W$ for the number of shore-preserving homomorphisms $H\to G$. Mapping each shore to one endpoint of a single edge gives $W>0$.

\begin{lemma}[Density from the edge word]\label{lem:density37}
The first test alone implies
\[
                   W\ge N^{a+b}(E/N^2)^m.
\]
\end{lemma}
\begin{proof}
Choose the images of all labels independently and uniformly on the corresponding shores. For $T\subseteq E(H)$ let $t_T$ be the probability of satisfying the edges of $T$. All $t_T$ are positive by the single-edge construction. Write $\rho^{-1}T=\{e\in E(H):\rho(e)\in T\}$, so the domain of the inverse image is always $E(H)$.

Given the images of $S$, let $I$ indicate satisfaction of the edges of $T$ inside $S$. Let $u$ and $v$ be the conditional probabilities of satisfying all edges of $T$ meeting $A$ and $B$, respectively. Independence of the two sets of free coordinates gives $t_T=\EE[Iuv]$. Folding copies one half's requirements onto the other, and the fixed requirements occur only once. Thus
\[
  t_{\rho^{-1}T}=\EE[Iu^2],\qquad t_{(\rho')^{-1}T}=\EE[Iv^2],
  \qquad t_T^2\le t_{\rho^{-1}T}t_{(\rho')^{-1}T}.
\]
A fixed edge is counted once in each child. Every other edge in $T$ contributes twice to one child. Hence the two cardinalities sum to $2|T|$.

Set $h(T)=\log t_T-(|T|/m)\log t_{E(H)}$. Its value is at most the average of its children's values. If $T$ maximizes $h$, both children do too. Follow inverse images in \emph{reverse} order along the edge word. The composite sends all edges to one edge, so the last inverse image is either $\varnothing$ or $E(H)$. Both have value zero. Thus $h(T)\le0$ everywhere. Applying this to a single edge gives the result, since $t_{E(H)}=W/N^{a+b}$.
\end{proof}

\section{Propagating an identification}

Now let $X$ be a uniform shore-preserving homomorphism $H\to G$. For a nonempty set $T$ on one shore let $\delta(T)$ be the probability that all its images are equal. Given any supported value of $X_S$, the valid assignments on the two halves form a Cartesian product. Uniform sampling gives conditional independence, and reflection identifies the two conditional laws. No injectivity restriction is imposed.

\begin{lemma}[Two propagation steps]\label{lem:pair37}
For a direct step $\delta(\rho^{-1}T)\ge\delta(T)^2$. For a split $i\in A$, $j\in B$,
\[
 \delta(\{i,j\})^2\le
 \delta(\{i,\sigma i\})\,\delta(\{j,\sigma j\}).
\]
In particular, either mirror pair has probability at least $\delta(\{i,j\})^2$.
\end{lemma}
\begin{proof}
Let $p$ denote the conditional probability, given $X_S$, of equality on $T\setminus B$. We have $\EE p\ge\delta(T)$. Some vertex of $T$ lies in $S$, so equality on the retained set and its reflection forces agreement at the \emph{same} value. Conditional independence gives $\delta(\rho^{-1}T)=\EE p^2\ge(\EE p)^2$.

For the split write $p_z=\Prb(X_i=z\mid X_S)$ and $q_z=\Prb(X_j=z\mid X_S)$. Conditional independence gives $\delta(\{i,j\})=\EE\sum_z p_z q_z$. Cauchy--Schwarz over the boundary and $z$ bounds the square by $(\EE\sum_z p_z^2)(\EE\sum_z q_z^2)$. The factors are the two mirror probabilities, each at most one.
\end{proof}

\begin{example}[Why the anchor matters]
In $K_{4,2}$ let $S$ be the two-vertex shore and split the other shore into two pairs $A,B$ interchanged by reflection. In $G=K_{N,N}$ every coordinate is independent. Starting at $T=A$ gives $\delta(T)=N^{-1}$, whereas $\delta(\rho^{-1}T)=N^{-3}<N^{-2}$ for $N>1$. Each half can agree internally at a different value. The anchor test excludes this step.
\end{example}

\section{The exponent and the degree reduction}

Define
\[
 \beta_P=2-\frac{a-1}{m-b},\qquad
 \beta_Q=2-\frac{b-1}{m-a},\qquad
 \beta=\max\{\beta_P,\beta_Q\}.
\]
Both denominators are positive and both exponents exceed one, since $m\ge 2\max(a,b)\ge a+b$.

\begin{theorem}[An exponent from one collision]\label{thm:reflect10}
Suppose $H$ has a reflection certificate. Fix $C\ge1$ and $0<\kappa\le1$. If $\Delta(G)\le CE/N$ and some distinct same-shore pair collides under $X$ with probability at least $\kappa$, then $E\le C' N^\beta$, where $C'$ depends only on the certificate, $C$ and $\kappa$.
\end{theorem}
\begin{proof}
Follow the certified route from the pair. Lemma~\ref{lem:pair37} yields $\delta(P)\ge c$ or $\delta(Q)\ge c$ with $c=\kappa^{2^D}$. In the first case there are at most $N$ choices for the common image and at most $\Delta(G)$ choices for each of the $b$ remaining labels, since each has a neighbour. Lemma~\ref{lem:density37} now gives
\[
 cN^{a+b-2m}E^m\le cW\le N\Delta(G)^b
                  \le C^b E^b N^{1-b}.
\]
Thus $E^{m-b}\le (C^b/c)N^{2m-a-2b+1}$, yielding $\beta_P$. The other case interchanges $a,b$ and yields $\beta_Q$. Taking the larger exponent covers the alternative.
\end{proof}

\term{Reading the local linear inequalities.}
For $N>1$ put $x=\log_N E$ and $w=\log_N W$. In the first branch the two rows are
\[
 mx-w\le 2m-a-b,\qquad
 w-bx\le 1-b+\log_N(C^b/c).
\]
Adding them with weight $1/(m-b)$ each eliminates $w$. The rational coefficient in the exponent calculation is exact. Dropping the last logarithm is justified in the limit for a fixed certificate. The preceding finite estimate retains the constant.

\begin{lemma}[Reduction from arbitrary hosts]\label{lem:reduction37}
Let $\beta>1$ be fixed. From any graph of order $n$ with $e_0>0$ edges one can obtain a bipartite subgraph on $N\le n$ vertices and then pad each shore to $N$ by isolates so that
\[
 \frac{E}{N^\beta}\ge\frac{e_0}{4n^\beta},
 \qquad \Delta(G)\le 2K E/N
\]
for a constant $K$ depending only on $\beta$.
\end{lemma}
\begin{proof}
Take a cut retaining at least half the edges, then maximize $e/N^\beta$ over its nonempty subgraphs, counting both shores in $N$. Let $s$ vertices have degree above $Ke/N$, so $s\le 2N/K$. For $K\ge4$ and $s>0$, keep these vertices and choose $s$ others uniformly without replacement. Each of the $h$ edges incident to the first group survives with probability at least $s/N$. By maximality,
\[
 h\,s/N\le e(2s/N)^\beta,\qquad
 h\le 2^\beta(2/K)^{\beta-1}e.
\]
Choose $K$ so the last bound is at most $e/2$. For $s=0$ we already have $h=0$. Delete these edges, retain all vertices and pad. Then $E\ge e/2$ and the two estimates follow.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}\label{cor:reflect37}
If $F$ embeds as a subgraph of a certified $H$, then $\ex(n,F)=O(n^\beta)$.
\end{corollary}
\begin{proof}
Apply the reduction to an $F$-free graph with an edge. An injective copy of $H$ cannot use padded isolates because $H$ has positive minimum degree. It would contain $F$ in the original graph. Every homomorphism must therefore have a collision, so some pair has probability at least $1/(\binom a2+\binom b2)$. Theorem~\ref{thm:reflect10} and the reduction give the bound.
\end{proof}

\section{A cube certificate by hand}\label{sec:cube37}

Use rows $0,1,2,3$ and columns $4,5,6,7$ of the matrix
\[
 \begin{pmatrix}
 1&1&1&0\\1&1&0&1\\1&0&1&1\\0&1&1&1
 \end{pmatrix}.
\]
This is $Q_3$. Row $p$ misses column $7-p$. For $p\ne q$ write $p\to q$ for the fold mapping $p$ to $q$ and $7-q$ to $7-p$, fixing everything else. Its reflection exchanges both pairs. The two possible cross-edges between the moving halves are precisely missing edges.

The following edge word gives the indicated image sizes.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Fold & start & $3\to2$ & $3\to1$ & $0\to1$ & $0\to3$ & $2\to1$\\
\midrule
Edges &12&7&5&4&2&1\\
\bottomrule
\end{tabular}
\end{center}
The final edge is $\{1,7\}$. For the row pair $\{0,1\}$ take the inverse images under $3\to1$ and then $2\to3$. These give $\{0,1,3\}$ and then $P$, with $0$ fixed throughout. Permuting the four missing edges and exchanging shores gives a direct word for every other pair. Consequently $a=b=4$, $m=12$ and $\beta=13/8$. Chapter~\ref{ch:block10} uses this same certificate on a target with fourteen vertices.

\par\smallskip
% End chapters/reflection10.tex
% Begin chapters/traces10.tex
\chapter{Intersection traces and rectangles}\label{ch:traces10}

A walk through sets of vertices can close without yielding a copy of the desired graph. Two sets in different positions may share even a single vertex. We first count these coincidences, keeping their multiplicities. A second argument, for graphs with two distinguished vertices, will instead cover all four-cycles in a small rectangle.

\section{An auxiliary graph on subsets}

Write $C_{2k}[r,s]$ for a cycle with alternate vertices replaced by disjoint sets of sizes $r,s$ and consecutive sets joined completely. Put $C_{2k}[r]=C_{2k}[r,r]$. All embeddings below are injective and allow extra edges. Constants in $\lesssim$ can depend on the fixed graphs and integer parameters.

\begin{theorem}[Intersection trace]\label{thm:trace10}
For $k,r\ge2$, every $F\subseteq C_{2k}[r]$ satisfies
\[
 \ex(n,F)\lesssim n^{\,2-1/r+1/(k+r-1)}.
\]
\end{theorem}

We prepare the estimates also for unequal sizes $1\le r\le s$. Take a bipartite host $G$ with $n$ vertices on each side and $e$ edges. A cut retains at least half the edges of an arbitrary graph, and we may pad with isolated vertices since every vertex of the required blow-up has a neighbour. Join a left $r$-set $X$ to a right $s$-set $Y$ when $X\times Y\subseteq E(G)$. Write $d(X)$ for the size of its common neighbourhood in $G$, and similarly for $Y$. The degrees in the auxiliary graph are $\binom{d(X)}s$ and $\binom{d(Y)}r$.

If $e\ge C n^{2-1/s}$ for a sufficiently large fixed $C$, its edge count $M$ satisfies
\begin{equation}\label{eq:M10}
 n^{r+s}(e/n^2)^{rs}\lesssim M\le n^{r+s}.
\end{equation}
Indeed $\sum_X d(X)=\sum_y\binom{\deg(y)}r\ge n\binom{\lfloor e/n\rfloor}r$ by discrete convexity. The mean of $d(X)$ is thus at least a constant times $n(e/n^2)^r$, which exceeds $2s$ by the choice of $C$. Applying the same convexity argument to $\binom{d(X)}s$ proves the claim. Below the threshold all the upper bounds using this estimate hold immediately.

\term{Keeping track of the mass.}
Group nonisolated sets by $u\le d(X)<2u$ and $v\le d(Y)<2v$, where $u,v$ are powers of two. Let $x=x_u$ and $y=y_v$ be the fractions of all $M$ edges incident to the respective classes. Let $p=p_{uv}$ be the fraction with both ends in those classes. Thus $\sum_{u,v}p_{uv}=1$ and $p\le\min(x,y)$. Put
\[
 U=(M/n^r)^{1/s},\qquad V=(M/n^s)^{1/r}.
\]
Then $V\le U$ since $M\le n^{r+s}$. Counting the full degrees gives
\begin{equation}\label{eq:mass10}
 x\lesssim\min(1,(u/U)^s),\qquad y\lesssim\min(1,(v/V)^r).
\end{equation}
The two classes have sizes $O(Mx/u^s)$ and $O(My/v^r)$ since $d(X)\ge s$ and $d(Y)\ge r$ on the nonisolated sets.

Fix a pair of classes with $p>0$. Let $A$ be the symmetric adjacency matrix restricted to their union. Define $Z_a=\operatorname{tr}(A^{2a})$ for integers $a\ge1$, and $W=Z_k$. These count rooted directed closed walks. Testing the adjacency block on unit constant vectors gives a singular value at least $Mp$ divided by the geometric mean of the class sizes. Consequently
\begin{equation}\label{eq:W10}
 Z_1=2Mp,\qquad W\gtrsim (u^sv^r)^k p^{2k}/(xy)^k.
\end{equation}
The lower bound requires no minimum degree inside the selected pair of classes.

\section{Turning a collision into a short return}

On the union of the classes put $C_{XY}=|X\cap Y|$, including the diagonal. This matrix is the Gram matrix of the incidence vectors in the disjoint union of the two host parts. For $1\le i<a$ define
\[
 f_i(a)=\sum_{X,Y} C_{XY}(A^{2i})_{XY}(A^{2a-2i})_{XY},
 \qquad D_*=\frac{u^sv^r}{\min(u,v)} .
\]
Thus $f_i(a)$ counts closed walks of length $2a$ weighted by the size of the intersection of their sets at times $0$ and $2i$.

\begin{lemma}\label{lem:collision10}
For each nonempty pair of classes,
\[
  f_i(a)\le f_1(a)\lesssim D_* Z_{a-1}.
\]
\end{lemma}
\begin{proof}
Use an orthonormal eigenbasis $w_b$ for $A$, with real eigenvalues $\lambda_b$. Writing $\circ$ for entrywise product, the expansion of $f_i(a)$ is
\[
 \sum_{b,h}(\lambda_b^2)^i(\lambda_h^2)^{a-i}
 (w_b\circ w_h)^{\!T}C(w_b\circ w_h).
\]
The last factor is nonnegative. For $a>2$ the weighted arithmetic-geometric mean inequality bounds each term by the linear interpolation between its values at $1$ and $a-1$. The endpoint sums coincide by symmetry. For $a=2$ there is only one term in the choice of $i$.

Now $B=C\circ A^2$ has nonnegative entries. In a row indexed by $X$ on the left there are $O(u^s)$ choices for the first step. For each of the $r$ marked vertices of $X$, a return set containing it has at most $O(v^{r-1})$ choices after that step. This counts every overlap with its multiplicity. Right rows have sum $O(v^r u^{s-1})$. Therefore the operator norm of the symmetric matrix $B$ is $O(D_*)$. Since $A^{2a-2}$ is positive semidefinite, $f_1(a)=\operatorname{tr}(B A^{2a-2})\lesssim D_* Z_{a-1}$.
\end{proof}

\term{Why multiplicity is needed.}
The matrix of indicators of nonempty intersections can fail the Gram test. Take $\{1,2\},\{3,4\},\{1,3\},\{2,4\}$ in that order. Its quadratic form on $(1,1,-1,-1)$ is $-4$. Counting the intersection size restores positive semidefiniteness while still dominating the collision indicator.

\term{A summation convention.}
For $P,T,m,h>0$ and $0<b<mh$,
\begin{equation}\label{eq:dyad10}
 \sum_{z\in 2^{\mathbb Z}/T}
 \left(\frac{\min(1,z^m)^h}{z^b}\right)^{1/P}\lesssim_{m,h,b,P}1 .
\end{equation}
Splitting at $1$ gives geometric series with decay exponents $(mh-b)/P$ and $b/P$. Uniformity in $T$ allows the centres $U,V$ to depend on $M$.

\begin{lemma}[Equal sizes]\label{lem:sum10}
Let $r=s\ge2$. If every nonempty pair of classes satisfies
$W\lesssim\max_{1\le i<k}f_i(k)$ with a common constant, then
$M^{k+r-1}\lesssim n^{r(k+2r-1)}$.
\end{lemma}
\begin{proof}
Hölder's inequality on the squared eigenvalues gives
$Z_{k-1}^{k-1}\le Z_1 W^{k-2}$, with equality for $k=2$.
Lemma~\ref{lem:collision10} yields $W\lesssim D_* Z_{k-1}$ and hence
$W\lesssim MpD_*^{k-1}$. In the region $u\ge v$, comparison with \eqref{eq:W10} gives
\[
 p^{2k-1}\lesssim\frac{M x^k y^k}{u^r v^{k+r-1}} .
\]
Interchange the two powers in the other region. Both $r$ and $k+r-1$ lie strictly between $0$ and $rk$, since $rk-(k+r-1)=(r-1)(k-1)$. Apply \eqref{eq:mass10} and \eqref{eq:dyad10} separately in the two coordinates, enlarging each sum to all scales. With $U=V=M^{1/r}/n$ we get
\[
 1=\sum_{u,v}p_{uv}\lesssim (M/U^{k+2r-1})^{1/(2k-1)} ,
\]
which gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trace10}]
If a walk has disjoint sets at all $2k$ positions it exhibits the required blow-up. In an $F$-free host some pair must overlap. Opposite shores cannot overlap. Rotating the starting position and summing over even distances gives $W\le2k\sum_{i=1}^{k-1} f_i(k)$. Apply Lemma~\ref{lem:sum10}. In the coordinates $(\log e,\log M,\log n)$, \eqref{eq:M10} and the lemma have rows with right sides $O(1)$ given by
\[
 \begin{pmatrix}
 r^2&-1&2r-2r^2\\
 0&k+r-1&-r(k+2r-1)
 \end{pmatrix}.
\]
Multipliers $1/r^2$ and $1/(r^2(k+r-1))$ cancel $\log M$. Exponentiation gives the asserted bound with a constant independent of $n$.
\end{proof}

\begin{remark}
For $r=2$ the exponents at $k=7,8$ are $13/8,29/18$. The positive tail exponents in \eqref{eq:dyad10} account for the zero logarithmic power. Simply choosing a most populated pair of classes could introduce a logarithmic loss. The checker reconstructs the embedding, both summations and the two rational multipliers, subject to $2kr\le64$.
\end{remark}
\par\smallskip

\section{Two roots and a rectangle}

\begin{theorem}[Rectangles and one lift]\label{thm:rect10}
Let $H$ be bipartite with two nonadjacent roots on opposite sides. Suppose deleting them leaves $t\ge1$ components with at most two vertices on each side per component. For every $\eta>0$,
\[
 \ex(n,H)=O_{H,\eta}(n^{8/5+\eta}).
\]
If deleting two further opposite-side vertices from $F$ and repeatedly removing vertices of degree at most one leaves such a \emph{connected} $H$, then
$\ex(n,F)=O_{F,\eta}(n^{12/7+\eta})$. The two outer vertices may be adjacent.
\end{theorem}

\begin{proof}
Place each component in a separate $K_{2,2}$ and join each root to every block vertex on the opposite side. Call this larger graph $J_t$. We first exclude $J_t$.

\term{Controlling the maximum degree.}
Suppose the ratio of edges to the $(1+\gamma)$-th power of the number of vertices is unbounded for graphs avoiding the target, with $1/2<\gamma<1$. Choose a sequence with ratio tending to infinity. Within each graph maximize this ratio over nonempty subgraphs. Denote the resulting order by $n$, its size by $m$ and put $D=m/n$. Then $n\to\infty$ and $D\ge n^\gamma$ eventually. There are $h\le2n/K$ vertices of degree greater than $KD$ for any fixed large $K$. If $h>0$, keep these vertices and sample $h$ others uniformly without replacement. Each edge incident to a high vertex survives with probability at least $h/n$, and maximality bounds the surviving edge count by $m(2h/n)^{1+\gamma}$. Thus deleting all edges incident to the high vertices costs at most $2^{1+\gamma}(h/n)^\gamma m\le m/2$ for $K$ large. A cut gives a bipartite graph $G$ of maximum degree at most $KD$ with at least $nD/4$ edges.

Write $d_{ab}$ for the common degree of vertices $a,b$ on the same side. There are $\gtrsim D^4$ ordered four-cycles $(a,b;c,d)$, with distinct left vertices $a,b$ and distinct right vertices $c,d$. Indeed $S=\sum_{a\ne b}d_{ab}\ge e(G)^2/n-e(G)\gtrsim nD^2$, and their count is at least $S^2/n^2-S$ by Cauchy--Schwarz. Here $D^2/n\to\infty$.

\term{Selecting a scale.}
Take $\gamma>3/5$. Denote by $W(A,B)$ the number of these cycles with $d_{ab}\in[A,2A)$ and $d_{cd}\in[B,2B)$ for dyadic $A,B$. For a small fixed $\delta>0$ choose a maximum of $W(A,B)(AB)^\delta$. Write $W=W(A,B)$, $M_0=\max(A,B)$ and $m_0=\min(A,B)$. With $O(\log^2 n)$ bins, $AB\le n^2$, and at most $n^2$ ordered pairs on the smaller codegree scale,
\[
 \frac{D^4 n^{-2\delta}}{\log^2 n}\lesssim W\le4n^2m_0^2,\qquad
 m_0\gtrsim \frac{D^2}{n^{1+\delta}\log n},\qquad M_0\le KD.
\]
Choose $\delta<2\gamma-1$, so $m_0\to\infty$.

Append a left vertex $x$ adjacent to $c,d$ outside $\{a,b\}$, and a right vertex $y$ adjacent to $a,b$ outside $\{c,d\}$. At least $W(A-2)(B-2)\gtrsim WAB$ choices result. For $L=n^\varepsilon$ retain those with
\[
 d_{ax},d_{bx}\le LA,\qquad d_{cy},d_{dy}\le LB .
\]
If $d_{ax}>LA$, replacing $b$ by $x$ produces a cycle in $(A',B)$ with $A'>LA/2$. Recover $b$ in fewer than $2B$ ways and, after checking the original bin, $y$ in fewer than $2A$ ways. The loss is at most
\[
 4AB\sum_{A'>LA/2}W(A',B)
 \le4ABW\sum_{A'>LA/2}(A/A')^\delta=O_\delta(WAB L^{-\delta}).
\]
Exchanging the two left vertices, the two right vertices or the two shores gives the other three estimates. The union bound leaves $\gtrsim WAB$ extensions satisfying all four conditions jointly.

\term{Counting inside the rectangle.}
For fixed $x,y$ restrict to the graph between
\[
 \{u\in\Nbr(y)\setminus\{x\}:d_{ux}\le LA\},\qquad
 \{v\in\Nbr(x)\setminus\{y\}:d_{vy}\le LB\}.
\]
The degrees on the two sides are at most $LA,LB$ respectively. Every retained cycle lies in this graph. A maximal packing of vertex-disjoint four-cycles has fewer than $t$ members, since $t$ members would give $J_t$, even if $xy$ is present. Their union is a set $S_0$ of size at most $4(t-1)$ meeting every four-cycle.

Choose an edge of the cycle incident to $S_0$ in $O_t(LM_0)$ ways. Its opposite edge lies in the rectangle formed by the two neighbourhoods in the restricted graph, omitting the chosen ends. Its side sizes are at most $a_0=Lm_0$, $b_0=LM_0$ after ordering. Deleting $S_0$ leaves a four-cycle-free graph. For its edge count $E$ within the rectangle, counting pairs of neighbours of vertices on the larger side gives $E^2/b_0-E\le a_0^2$, hence $E\le b_0+a_0\sqrt{b_0}$. Restoring $S_0$ adds at most $|S_0|b_0$ edges. The two opposite edges determine the cycle up to bounded multiplicity. Sum over $x,y$ to obtain
\[
 WAB\lesssim n^2 LM_0\big(LM_0+Lm_0\sqrt{LM_0}\big).
\]
Divide by $AB=M_0m_0$ and insert the scale bounds. Then
\[
 \frac{D^4 n^{-2\delta}}{\log^2 n}\lesssim W
 \lesssim n^{2+3\varepsilon}\left(\sqrt D+\frac{n^{1+\delta}\log n}{D}\right).
\]
This contradicts $D\ge n^\gamma$ when $2\delta+3\varepsilon<7\gamma/2-2$ and $3\delta+3\varepsilon<5\gamma-3$. Both right sides are positive, proving the first assertion.

\term{Lifting through an edge.}
Apply the same bounded-degree reduction to $F$ with $8/5<\beta<2$ and $1/(3-\beta)<\gamma<1$. For each edge $uv$ take the link between $\Nbr(v)\setminus\{u\}$ and $\Nbr(u)\setminus\{v\}$. It has at most $2KD$ vertices. If it contains more than $C D^\beta$ edges, removing vertices of degree below $|V(F)|$ costs at most $2KD|V(F)|$ edges. For $C$ large the remainder contains $H$ by the first assertion. Connectedness allows the two outer vertices to be assigned to $u,v$ in the orientation prescribed by this copy. Reinsert the removed target vertices in reverse peeling order. Each requires at most one neighbour already present inside the link. Minimum degree supplies an unused choice on the required side, and the link supplies all required edges to the outer pair.

Thus each link has $O(D^\beta)$ edges. Counting a four-cycle by a designated edge and its opposite edge gives $D^4\lesssim nD^{1+\beta}$, contradicting the choice of $\gamma$. Letting $\beta$ decrease to $8/5$ gives the exponent $1+1/(3-8/5)=12/7$ with arbitrary positive slack.
\end{proof}

\begin{example}
The limiting inequality for $q=\log_n D$ is $4q\le\max(2+q/2,3-q)$. The larger of $4/7,3/5$ determines the direct bound. On the $12$ by $12$ input \code{R14-A04}, numbering rows then columns from zero, delete $1,13$ and peel $12$. In the connected remainder remove $11,21$. One block has sides of sizes $2,1$ and four have sizes $2,2$. The cover cap is $16$. The recorded order is $8+2=10$, counting the two inner roots, an edge, a four-cycle test and the outer pair. This finite replay encodes the exponent only. The factors involving $\delta,\varepsilon$ prevent reading an endpoint estimate from its rational rows.
\end{example}
\par\smallskip
% End chapters/traces10.tex
% Begin chapters/lp10.tex
\chapter{Which rows can be added?}\label{ch:lp10}
\section{A common realization}
Let $x=1+\delta\ge1$ be the limiting edge exponent of a sequence of $F$-free graphs of order $N$. Two schedules may use independent random maps and still constrain the same graph $G$. Write $t_j$ for the limit of $\log_N T_{2j}(G)$ along a common subsequence. Proposition~\ref{prop:common11} gives the choice of $G$ and the low-density convention. In the linear program \code{d} is $\delta$, independently of the search order. Section~\ref{sec:private11} treats arguments that change the host.

\section{The certificate for one example}
For \code{R12-C01} at order 14, disable citation templates. Initially the bound is $3/2$ and the relaxed point has $t_2=\delta=1/2$. Theorem~\ref{thm:square10} gives $2\delta+t_2\le1$. The optimum can remain $3/2$ with $t_2=0$. At that point the path estimate in the proof of Theorem~\ref{thm:bridge10} gives a violated constraint. At finite scale it comes from $e^2\lesssim NeW$ once the bounded-degree case is removed. We may divide by $e>0$ before taking logarithms.

\begin{center}
\begin{tikzpicture}[x=6.6cm,y=5.1cm]
\fill[pale!65] (0,0)--(0,.62)--(.19,.62)--(.333333,.333333)--cycle;
\draw[->,muted] (0,0)--(.68,0) node[right] {$\delta$};
\draw[->,muted] (0,0)--(0,.70) node[above] {$t_2$};
\draw[thick,accent] (.19,.62)--(.5,0);
\draw[thick,warm] (0,0)--(.62,.62);
\draw[densely dotted] (.333333,0) node[below] {$1/3$}--(.333333,.333333)--(0,.333333) node[left] {$1/3$};
\fill[ink] (.333333,.333333) circle(1.65pt);
\fill[ink] (.5,0) circle(1.65pt) node[below] {$1/2$};
\fill[ink] (.5,.5) circle(1.65pt);
\node[anchor=west,font=\small,text=warm] at (.67,.56) {Bridge \quad $t_2\ge\delta$};
\node[anchor=west,font=\small,text=accent] at (.67,.34) {Square \quad $t_2\le1-2\delta$};
\node[anchor=west,font=\small] at (.67,.12) {Rightmost point \quad $(1/3,1/3)$};
\end{tikzpicture}

{\footnotesize\color{muted}The shaded region satisfies the two displayed inequalities. Other rows are omitted.}
\end{center}
The exact arithmetic is short. With the size exponent normalized to one,
\[
 \tfrac23(x-1-\delta)+\tfrac13(x-1-t_2)
 +\tfrac13(2\delta+t_2-1)=x-\tfrac43 .
\]
The first term vanishes by the reduction. The other two are nonpositive by the separate witnesses. The point $\delta=t_2=1/3$ certifies sharpness for these rows alone. It gives no lower bound for $F$. With citations enabled the same power follows from a honeycomb embedding. The register lists just the selected proof.

\clearpage
\section{Branch arithmetic}
\begin{proposition}\label{prop:sum10}
Assume every relevant sequence has a subsequence on which at least one of finitely many systems $A_i z\le0$ holds, with $n=1$ a coordinate. If each system admits $\lambda_i\ge0$ with
$\lambda_i^\top A_i z=x-b_i n$ identically, the upper exponent is at most $\max_i b_i$.
\end{proposition}
\begin{proof}
Choose a sequence approaching the upper limit. On its selected branch multiply and add the rows. The limit is at most that branch's bound. A finite number of branches ensures that the maximum covers every selection.
\end{proof}
Use both signs of an equality, or an unrestricted multiplier. When two lemmas each give alternatives, take the Cartesian product of the alternatives. A branch may be discarded only upon proving it impossible. A numerical timeout cannot serve this purpose. A primal point checks the value in one relaxation, while the rational dual proves the asserted upper inequality. Neither operation validates the sources of its rows.

\section{A private count with one full centre}
\begin{proposition}[The older spoke rule]\label{prop:spokes10}
Let $R$ be a cover by $h\ge3$ vertices of a simple graph $J$. Assume $J[R]$ has at most one edge and at most one vertex outside $R$ is adjacent to all of $R$. Its one-subdivision has upper power $1+(h-2)/(2h-3)$ with a constant factor.
\end{proposition}
\begin{proof}
Add the marked edge and a full centre if absent. Extend every other centre to all roots except one it misses. This enlarged subdivision embeds in $H_{h,t}$ of Chapter~\ref{ch:marked10} for a sufficiently large fixed $t$. A host avoiding the original subdivision therefore avoids $H_{h,t}$. Use the maximum-degree reduction of that chapter at the claimed power. Small $D^3/N$ suffices immediately. Use just the weighted \emph{lower} count on page~\pageref{sec:weightedmass11}, giving mass at least a constant times $ND^{2h-1}$. It depends on the absence of a heavy clique and the degree cap, independently of the weighted upper bound.

Call an ordered list of $h-1$ roots deficient if at most $B(1+KD)$ centres support light legs in distinct colours to these roots. Here $B$ exceeds the enlarged order and $KD$ bounds the maximum degree. If every list obtained from a counted star by dropping one root is nondeficient, attach the other centres greedily. An old centre forbids one vertex and an old colour forbids at most $KD$ possible centres, so the greedy procedure succeeds. This would realize the enlarged subdivision.

If a marked endpoint was dropped, choose the remaining list and centre in $O(N^{h-1}D)$ ways. The fixed legs have bounded colour choices by lightness. Choose the mark $y$ next to the other endpoint in $O(D)$ ways. The missing path has at most $P(c,y)$ choices, cancelling its reciprocal weight. If an unmarked root was dropped, choose the marked path in $O(ND^2)$ ways, then the other $h-3$ roots, a deficient centre and a missing leg in $O(N^{h-3}D^3)$ ways. Each weight is $O(N/D^3)$. Both cases cost $O(N^{h-1}D^2)$. Hence $D^{2h-3}\lesssim N^{h-2}$, as claimed.
\end{proof}
For $h=4$ this gives $7/5$. A second full centre invalidates the deficient-list argument. Chapter~\ref{ch:marked10} uses a different upper count. Its proof never invokes the present proposition.
\par\smallskip

\clearpage
\section{Choosing a single graph for the moment inequalities}

\begin{proposition}[One host for several schedules]\label{prop:common11}
Fix a finite family of schedules from the table below. Each covers $F$ or a graph obtained from $F$ by a fixed sequence of path reductions as in Lemma~\ref{lem:ear10}, all of odd lengths at least five. Let $N$ tend to infinity along a sequence of $F$-free graphs with $N^{1+\delta+o(1)}$ edges, $\delta\ge0$.

For any fixed interval $1\le i\le k$, $k\ge2$, containing all required indices, there is one assignment of the $t_i$ satisfying
\[
 t_1+\delta\le1,\qquad 0\le t_{i+1}\le t_i,\qquad
 2t_i\le t_{i-1}+t_{i+1}\quad(i\ge2)
\]
where the indices are available, and all rows supplied by the schedules. When $\delta>1/3$ these values are simultaneous limits of normalized log moments on one sequence of bipartite subgraphs.
\end{proposition}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Xl@{}}
\toprule
Schedule & Row supplied\\
\midrule
Square in Theorem~\ref{thm:square10} & $2\delta+t_2\le1$\\
Marked $2j$-cycles in Lemma~\ref{lem:weightedblock11} & $2\delta+t_j\le1$\\
Three-edge path updates in Theorem~\ref{thm:bridge10} & $\delta\le t_2$\\
Closed updates in Theorem~\ref{thm:closure10}, either width & $2\delta+t_j\le1$\\
Width two, $j\ge3$, $j\le h\le2j-3$ & $\delta+2t_j\le t_2+t_h$\\
\bottomrule
\end{tabularx}
\end{center}

\begin{proof}
Suppose $\delta>1/3$. In the original graph carry out the edge deletions of Lemma~\ref{lem:ear10} along the first reduction sequence. The graph left over is still $F$-free, so we can start the next sequence there. All exclusions already obtained persist under deletion. The total cost is $O(N^{4/3})$, negligible here. A three-edge reduction would cost $O(N^{3/2})$ and requires separate justification.

Only now take one cut retaining at least half the remaining edges. With $e_0$ edges in this cut put $D=e_0/(2N)$. Delete vertices of current degree below $D$ until the minimum degree is at least $D$. The resulting $G$ has $ND\le e(G)\le2ND$ and $D=N^{\delta+o(1)}$. Every schedule applies to this $G$. No random map has to serve two schedules.

The normalized adjacency matrix $S$ is similar to the walk matrix and has spectral radius one, with both $1$ and $-1$ present. Thus $1\le T_{2i}\le N$. Pass to a single subsequence where all the required logarithms converge. The eigenvalue bound gives monotonicity and Cauchy--Schwarz gives log-convexity. Also $T_2=\sum_{uv\in E(G)}a_ua_v\le |X|/D$, summing first over neighbours of each vertex of $X$. The finite estimates cited in the table now give the stated rows. For the open path we use only $D\lesssim T_4$ from the bridge calculation. The last two rows use only the finite part of Theorem~\ref{thm:closure10}, proved independently of this proposition.

If $0\le\delta\le1/3$, set $t_1=2\delta$, $t_2=\delta$ and $t_i=0$ for $i\ge3$. The successive differences are $-\delta,-\delta,0,\ldots$ and $3\delta\le1$. All the rows follow by substitution. These formal values need not describe an actual graph.
\end{proof}

\term{A consequence at the endpoint.}
Suppose a square and a width-two $2j$-cycle schedule both apply, possibly after different admissible reductions. Before taking logs, the latter gives $DT_{2j}^2\lesssim T_4 T_{4j-6}$. Since $4j-6\ge 2j$ and $T_{2j}\ge1$, this gives $D\lesssim T_4$. The square gives $D^2T_4\lesssim N$ on the very same graph, so $D^3\lesssim N$. Adding back the $O(N^{4/3})$ deleted edges preserves the constant-factor bound. If the deletions exhaust the graph, this bound already holds.

\clearpage
\section{How much can the choice of cut change?}

\begin{proposition}[Two cuts of one graph]\label{prop:twocuts11}
There are $K_{3,3}$-free graphs of unbounded order $N$ and edge count $\Theta(N^{3/2})$ with two cuts each retaining exactly half the edges. After pruning as in Chapter~\ref{ch:square10}, the two graphs have the same order, the same regular degree and the same $T_2$, whereas their fourth moments are $\Theta(1)$ and $\Theta(N^{1/4})$.
\end{proposition}

\begin{proof}
Let $r$ tend to infinity through prime powers. Put $q=r^2$, $d=q-1$ and $n_0=qd$. We construct two $d$-regular bipartite graphs with $n_0$ vertices on each shore. Writing $c(u,v)$ for codegree, including $c(u,u)=d$, we have in each case
\[
 T_2=n_0/d=q,\qquad
 T_4=d^{-4}\sum_{u,v\text{ on the left}}c(u,v)^2.
\]
Indeed the left block of $S^2$ has entries $c(u,v)/d^2$.

For $A$, take two copies of $\mathbb F_q^\times\times\mathbb F_q$ and join $(x,y)$ to $(m,b)$ when $y=mx+b$. Both degrees are $d$. Distinct points have at most one common line, so $A$ has no four-cycle. Off the diagonal the codegrees sum to $n_0d(d-1)$ by counting ordered paths of length two. Hence
\[
 T_4(A)=\frac{n_0d^2+n_0d(d-1)}{d^4}
       =\frac{q(2d-1)}{d^2}.
\]

For $B$, take $r+1$ disjoint copies of the quadratic norm graph in the proof of Theorem~\ref{thm:lower10}. Each has two shores $\mathbb F_{r^2}\times\mathbb F_r^\times$ and incidence $\operatorname{Norm}(x+y)=ab$ between $(x,a)$ and $(y,b)$. Each copy is $K_{3,3}$-free by the three-neighbour calculation there, which holds in every characteristic. Each vertex has degree $d$, and $(r+1)r^2(r-1)=n_0$.

Two distinct vertices $(x_i,a_i)$ on the left of a copy have no common neighbour if $x_1=x_2$. Otherwise such a neighbour requires
\[
 \operatorname{Norm}\big((x_1+y)/(x_2+y)\big)=a_1/a_2 .
\]
The fraction is injective in $y$, which then determines $b$. Each nonzero norm value has at most $r+1$ preimages since the norm is the $(r+1)$st power. Thus $c(u,v)^2\le(r+1)c(u,v)$ off the diagonal, giving
\[
 r+1\le T_4(B)\le
 \frac{n_0\{d^2+(r+1)d(d-1)\}}{d^4}=O(r).
\]
The lower bound counts at least one unit per copy.

In $A\sqcup B$ cut $A$ along its shores and put all of $B$ on one side. Interchanging $A$ and $B$ gives the other cut. Here $N=4n_0$, $e_0=n_0d$ and $D=d/8$, so pruning removes exactly the isolated vertices. The two limits of $\log_N T_4$ are $0$ and $1/4$, since $N=4r^2(r^2-1)$.
\end{proof}

\term{What the example rules out.}
A pair of existential statements, each producing a cut with a specified fourth moment, gives no reason for those moments to coincide. Proposition~\ref{prop:common11} avoids this problem because every finite estimate applies to the graph left by a single cut and deletion process.

\clearpage
\section{Extending the shared coordinates}\label{sec:private11}

\begin{proposition}[Extension by private coordinates]\label{prop:extend11}
Let $z$ be a fixed assignment of the shared coordinates. Suppose each of finitely many arguments $i$ gives a finite family of systems
\[
                    A_{i,b}z+B_{i,b}w_i\le0,
\]
where the blocks $w_i$ are pairwise disjoint and disjoint from $z$. There is a simultaneous solution for some tuple of branches if and only if for each $i$ there is a branch $b$ and a value of $w_i$ solving that system at this same $z$.
\end{proposition}
\begin{proof}
Restrict a simultaneous solution for necessity. Conversely choose one solution for each $i$ and concatenate its private coordinates, keeping $z$ fixed.
\end{proof}

The work lies in proving that each argument admits an extension at the \emph{original} exponent $x$. For a reduction that changes the order, first prove the projected bound on $x$. Then solve the private inequalities at $n=1$, $x=1+\delta$. Such an assignment may exist even when a local count is zero. We give the assignments explicitly.

\term{Reflections.}
Use $a,b,m$ from Chapter~\ref{ch:reflection10}. If $\beta_P\ge\beta_Q$, Corollary~\ref{cor:reflect37} gives $x\le\beta_P$. Set
\[
             w=mx+a+b-2m\le bx+1-b.
\]
The inequality is exactly $(m-b)x\le 2m-a-2b+1$. This satisfies the two rows for collapse on $P$. When $\beta_Q$ is larger interchange $a,b$. The private coordinate is unrestricted in sign.

\term{Intersection traces and stars.}
For Theorem~\ref{thm:trace10} take $w^\prime=r^2 x+2r-2r^2$. The upper row $(k+r-1)w^\prime\le r(k+2r-1)$ follows by substitution. For Proposition~\ref{prop:spokes10} use a separate coordinate $s=1+(2h-1)\delta$. Its upper row $s\le h-1+2\delta$ follows from $(2h-3)\delta\le h-2$. Neither coordinate is a stationary moment.

\term{A lifted rectangle.}
Put $u=\max\{0,2\delta-1\}$. The alternatives $7u\le4\delta$ and $5u\le3\delta$ give $\delta\le7/10$ and $\delta\le5/7$, respectively. Conversely the bound $x\le12/7$ of Theorem~\ref{thm:rect10} ensures the second alternative is feasible. Taking the larger branch bound in Proposition~\ref{prop:sum10} is essential. Keeping only the first would give an unsupported $17/10$.

\term{An edge link.}
For \code{R13-A09}, Section~\ref{sec:lift16} proves $x\le8/5$ by using the square and path schedules in the same pruned link. Introduce private coordinates $v$ and $u^\prime$ for its degree and fourth moment. With $v=\max\{0,2\delta-1\}$ and $u^\prime=v$, we obtain
\[
         2\delta-1\le v\le\delta,\quad v\le u^\prime,\quad 2v+u^\prime\le\delta.
\]
Indeed $3v\le\delta$ since $\delta\le3/5$. A child second-moment coordinate equal to $u^\prime$ gives the required monotonicity and satisfies $u^\prime+v\le\delta$. No moments of the parent graph enter these inequalities.

A single local variable must satisfy \emph{all} rows in its block. If two arguments use the same symbol for quantities on different graphs, give them distinct coordinates before applying Proposition~\ref{prop:extend11}. For the parent graph, on the other hand, Proposition~\ref{prop:common11} justifies using the very same $t_2$ wherever it occurs in the table.
\par\smallskip
% End chapters/lp10.tex
\partline{XI\enspace Inverse search}
% Begin chapters/inverse10.tex
\chapter{Inverse search and closed walks}\label{ch:inverse10}

A point surviving the current LP tells us which additional rows would change the answer. For example, at $\delta=t_2=t_5=1/2$, both $2\delta+t_2\le1$ and $\delta+t_5\le t_2$ fail. The first asks for a square construction. The second asks for a construction on ten cyclic positions. The two searches have quite different completeness guarantees.

\section{An exact test for ordered square extensions}

Fix the two shores of $F$. Start with a square and choose two distinct vertices on the same shore, called pins, already having two distinct common neighbours. Add a nonempty batch of fresh vertices to the opposite shore, each adjacent to just those pins at birth. Retain all earlier edges. Coverage means an injective shore-preserving map of $F$ taking edges to edges. Auxiliary vertices are allowed.

For a nonempty connected vertex set $C$ put $\partial C=N_F(C)\setminus C$, computed in the original graph. Call $C$ \emph{feasible} if its boundary has at most two vertices per shore and one can remove a nonempty set $U\subseteq C$ on one shore leaving only feasible components. An empty remainder passes the test.

\begin{proposition}[Batch decomposition]\label{prop:batch10}
The ordered process covers $F$ exactly when every component of $F$ is feasible.
\end{proposition}
\begin{proof}
For sufficiency take an auxiliary square. Enter each component with a complete bipartite bag containing its boundary and at least two labels on each shore. Choose a square in this bag containing the whole boundary. Introduce $U$ using the opposite pair as pins. All required edges to older labels are present. The square together with $U$ is a complete bag containing the boundary of each remaining component. Recurse separately, since different components need no cross-edges.

Conversely, move all batches with identical pins to their first use, merging them there. Their birth edges use just these two pins. Advancing these births preserves every later supporting square and introduces no additional edges. Just before its unique use, each pin pair has exactly two common neighbours. At the later pin's birth it had at most two, also true for simultaneous births and seed pairs. Any subsequent increase requires an operation on precisely that pair. Support supplies the matching lower bound.

Make the seed square the root bag. Each operation creates a bag consisting of its supporting square and the new batch. Attach it to an older bag containing that square. Such a bag exists by induction. A new square uses a new vertex, hence both of its pins. The fourth vertex is fresh or one of the two old common neighbours. Thus the new bag contains every square just created. Each label occurs in a connected subtree because the new bag uses exactly the four old labels of the parent square.

Insert a root above the seed containing only one seed shore. Each node now introduces labels on just one shore. Restrict the bags to the embedded target. Occurrence subtrees stay connected and adjacent intersections have at most two labels per shore. For a component $C$ the union of its occurrence subtrees is connected, since each edge occurs in some bag. Its highest node introduces the nonempty set $U$ of labels of $C$ present there. After removing $U$, each child component has its highest node strictly below. Inductively, its external neighbours were introduced at ancestors. Each such neighbour occurs on an edge to the component and therefore crosses the parent intersection at the component's highest node. This proves the boundary bound at every stage.
\end{proof}

\term{Recovering the batch without listing all subsets.}
An inner query on $(C,A)$ asks for a nonempty contribution from shore $A$ to the current batch, requiring feasibility only of the finished children. The outer query also tests $\partial C$. The distinction matters when a partial batch already contributes several boundary vertices on $A$.

If $C$ misses $A$, the inner query fails. If $C\subseteq A$, take it all. Otherwise select $v\in C\setminus A$. In a successful split let $D$ be the child containing $v$. Its separator $S=\partial D\cap C$ is a nonempty subset of the batch of size at most two. Removing just $S$ exposes $D$ as the component of $v$. Enumerate these singleton and pair choices, require every member to touch $D$, and check feasibility of $D$. Each remaining component of $C\setminus(D\cup S)$ either passes the outer test or must contribute to the current batch through another inner query. Taking the union of those contributions with $S$ proves sufficiency. These other components have no edges into $D$ or each other, so accepting a feasible child immediately loses no solution.

If $v$ touches an old boundary vertex on $A$, only a singleton separator fits. When two old vertices on $A$ are joined by a path through $C$, choose its first internal vertex as $v$. The separator must meet that path, since otherwise $D$ would touch both old vertices as well as $S$. These are the additional restrictions in the implementation. A budget stop leaves the decision open. A completed negative test excludes only this ordered process.

\section{A weighted cycle update}

Let $m=2j\ge6$. Begin with a labelled cycle of length $m$. Replace one position, or two consecutive positions, by fresh labels on the corresponding shores. The width is fixed throughout a program. Indices are cyclic. Each step uses the current cycle, and its edges join the cumulative union. Fix this entire program and an edge-preserving injection of a target $H$ into the union. Let $L$ count unordered pairs of different labels on the same shore, including the initial labels.

Work on a nonempty $H$-free bipartite host $G$ of order at most $N$ and minimum degree at least $D>0$. Set $a_v=1/\deg(v)$ and $S_{uv}=\one_{\{uv\in E(G)\}}\sqrt{a_ua_v}$. Use
\[
 R_\ell(u,v)=\frac{(S^\ell)_{uv}}{\sqrt{a_u a_v}},\qquad
 T_{2k}=\tfrac12\operatorname{tr}(S^{2k}).
\]
The walk sum $R_\ell$ weights every internal occurrence by its inverse degree. On either fixed starting shore,
\[
 \sum_{u,v}a_u a_v R_\ell(u,v)^2=T_{2\ell}.
\]
Indeed the two diagonal blocks of $S^{2\ell}$ have equal trace by cyclicity. By similarity to the walk matrix and bipartiteness, the spectrum lies in $[-1,1]$ and contains $\pm1$.

Thus $1\le T_{2k+2}\le T_{2k}$, and Cauchy--Schwarz gives log-convexity. Also $T_2=\sum_{uv\in E(G)}a_u a_v\le N/D$.

\begin{theorem}[Closed updates]\label{thm:closure10}
Either width gives $D^2 T_m\le LN$. Width two also gives
\[
         D T_m^2\le L^2 T_4 T_{2m-6}
                    \le L^2 T_4 T_{2h}\qquad(j\le h\le 2j-3).
\]
\end{theorem}
\begin{proof}
Give each shore-preserving cycle homomorphism weight equal to the product of inverse degrees over its positions, counting repetitions. Its total mass is $T_m$ by the trace formula. Sample proportionally and at each step redraw the changed positions jointly from the same conditional law given the remaining positions, using fresh randomness. The old assignment guarantees positive support. Summing over the exterior proves inductively that the active cycle has the original unconditional law. All old images are retained. Sampling continues after collisions.

For width two, write $u,y,z,w$ for the images on a three-edge arc. Given its exterior, a valid pair has mass $a_y a_z/R_3(u,w)$. Given the whole past, the chance of matching a specified earlier image at $y$ is at most the largest marginal atom
\[
      \frac{\max_{y\sim u}a_y R_2(y,w)}{R_3(u,w)}.
\]
The unconditioned endpoint probability is $a_u a_w R_3(u,w)R_{m-3}(u,w)/T_m$. Multiplication cancels the denominator on the support. Thus for the collision probability $P$,
\[
 T_m P\le\sum_{u,w}a_u a_w R_{m-3}(u,w)
                               \max_{y\sim u}a_y R_2(y,w).
\]
Cauchy--Schwarz gives a first squared norm $T_{2m-6}$. For the second use
\[
 \begin{aligned}
 \sum_{u,w}a_u a_w\max_{y\sim u} a_y^2 R_2(y,w)^2
 &\le\sum_{w,y}a_w a_y^2 R_2(y,w)^2\sum_{u\sim y}a_u\\
 &\le T_4/D,
 \end{aligned}
\]
since the inner sum is at most $\deg(y)/D$. Reversing the arc handles $z$. The two new positions are on opposite shores. For an initial pair enclose the first position inside a three-edge arc. The other interior position is on the opposite shore, so the second compared label is exterior, possibly an endpoint. The identical conditional estimate applies. An injection of the whole union would give $H$. A union bound over the $L$ possible pairs therefore gives the width-two inequality, followed by monotonicity.

For the first inequality apply Lemma~\ref{lem:weightedblock11} on the same host. Each move creates one mark, inherited from the preceding active cycle by the identity on the retained positions. Both widths satisfy the hypotheses. No earlier edge between two retained positions can be a chord, since every label stays at its own cyclic position until replaced. The fresh edges are precisely those of the new cycle incident with the fresh labels. This proves $D^2T_m\le LN$ directly. The signed estimate above uses the additional fact that the two positions are consecutive and hence on opposite shores.
\end{proof}

\section{The low-density assignment}

Apply Proposition~\ref{prop:common11} to the finite inequalities just proved. If eligible odd paths of length at least five have been contracted before embedding, enforce their exclusions on that same host by the preliminary deletions. Above edge exponent $4/3$ the fixed total cost $O(N^{4/3})$ is negligible. A cut with $e_0$ edges followed by deletion of vertices of current degree below $D=e_0/(2N)$ loses at most $ND$ further edges. Along a common subsequence put $x=1+\delta$, with $\delta=\lim\log_N D$, and $t_k=\lim\log_N T_{2k}$. The finite list of logs is bounded. Theorem~\ref{thm:closure10} gives
\[
  2\delta+t_j\le1,\qquad
  \delta+t_j\le t_2,\qquad
  \delta+2t_j\le t_2+t_h\quad(j<h\le2j-3).
\]
Only the first applies to width one. For the second, choose $h=j$ and cancel $T_m>0$ \emph{before} taking logs. The last retains a longer moment. The square and open path rows require their own witnesses from Chapters~35 and~36.

For $0\le\delta\le1/3$ the common formal assignment is
\[
             t_1=2\delta,\qquad t_2=\delta,\qquad t_k=0\quad(k\ge3).
\]
It gives $t_1+\delta\le1$, decreasing nonnegative coordinates and convex successive slopes $-\delta,-\delta,0,\ldots$. Both signed rows above hold with equality. The square row $2\delta+t_2\le1$ and open row $\delta\le t_2$ also hold. Setting all $t_k=\delta>0$ would violate closure. These coordinates certify LP feasibility at low density without asserting that individual host traces take these values. Private moments retain their separate assignments.

\term{Testing a request.}
The search takes a violating row at a current optimum, provisionally resolves all branches with that row, and ranks requests by the largest conditional optimum. A structural provider is sought only for a recognized form. For example, the signed row at $j=5$ calls for two consecutive positions of a ten-cycle. A width-one witness alone cannot supply it. On success the checked row enters the LP and the next requests use the new optimum. A conditional calculation without a witness gives no bound on the target.

\term{A boundary case.}
At $j=3$ the interval $j\le h\le2j-3$ consists just of $3$. There is a closure row but no strictly longer projection. The bound below then reduces to $4/3$. In all cases the complementary moment eliminated by monotonicity is internal to the proof, so it need not appear as a coordinate of the final LP.

\clearpage
\section{Two ten-cycle certificates}

With literature templates disabled the archived \code{B032} and \code{B048} runs use $j=5$. Neither ordered target passes the batch test. Number cycle positions from zero. Repeat the starts $1,5,3,7$ with width two, stopping after the indicated number of steps. Neither example contracts paths.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Target & Vertices & Edges & Steps & Union labels & Union edges\\
\midrule
\code{B032} & 32 & 42 & 13 & 36 & 49\\
\code{B048} & 30 & 39 & 10 & 30 & 40\\
\bottomrule
\end{tabular}
\end{center}
For example, the first change adds the path $0,10,11,3$ and keeps the path $0,1,2,3$. The next adds $4,12,13,7$. The saved images of the target rows and columns, each in input order, are given below.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
\code{B032} rows & $13,4,0,27,23,11,31,29,8,25,35,17,21,33,15,19$\\
Columns & $28,9,18,14,30,7,20,22,3,34,24,12,26,10,32,16$\\
\midrule
\code{B048} rows & $22,9,28,26,16,14,1,10,3,12,7,20,24,18,5$\\
Columns & $17,25,27,0,4,8,19,6,2,21,23,15,11,13,29$\\
\bottomrule
\end{tabular}
\end{center}
 An independent reconstruction checks each edge and both negative batch decisions.

For general $j$, convexity gives $t_j\ge(j-1)t_2-(j-2)t_1$. Closure and nonnegativity imply $t_2\ge\delta$, hence
\[
 \delta\le(j-2)(t_1-t_2)\le(j-2)(1-2\delta).
\]
Thus $x\le1+(j-2)/(2j-3)$, giving $10/7$ for both targets. No additional open path row is needed in this calculation.

\term{Keeping the constant.}
In these two cases $D T_{10}\le L^2T_4$ and $T_{10}\ge T_4^4/T_2^3$. Hence $D\le L^2T_4$ and $D T_4^3\le L^2 T_2^3$. Combining them gives $D^7\le L^8N^3$. Applying the cut and degree reduction directly proves $\ex(N,F)=O_F(N^{10/7})$. This is the autonomous route. The archived runs with literature templates enabled report the stronger $4/3$.

A provisional LP optimum prices a proposed inequality. Only a checked positive witness supplies its structural premise. The cyclic search tries selected schedules and does not decide their general existence.

\par\smallskip
% End chapters/inverse10.tex
% Begin chapters/lower10.tex
\chapter{Lower witnesses and pruning}\label{ch:lower10}

A proposed inequality can look attractive precisely because it is too strong. For the square, a global upper exponent $7/5$ contradicts a construction of exponent $3/2$. The same $7/5$ may be valid on a restricted branch. To distinguish these situations we need both a lower witness for the input and a precise account of what the proposed inequality would imply.

\section{Witnesses inside the input}

For a vertex set $X$ write $e(X)$ for the number of edges of $F$ with both ends in $X$. For $F$ with at least two edges put
\[
 m_2(F)=\max_{X\subseteq V(F),\ e(X)\ge2}\frac{e(X)-1}{|X|-2}.
\]
Every denominator is positive because the graph is simple.

\begin{theorem}[Lower witnesses]\label{thm:lower10}
For a fixed bipartite graph $F$ with at least two edges, let $\ell$ be the maximum of $1$, $2-1/m_2(F)$ and the following applicable entries.
\[
 \begin{array}{c|ccc}
 \text{subgraph of }F&C_4&C_6&K_{3,3}\\ \hline
 \text{lower exponent}&3/2&4/3&5/3
 \end{array}
\]
There exists $c_F>0$ such that $\ex(n,F)\ge c_F n^\ell$ for all sufficiently large $n$.
\end{theorem}

\begin{proof}
For every $J\subseteq F$, each $J$-free host avoids $F$, so $\ex(n,F)\ge\ex(n,J)$. Extra edges among the image vertices are allowed. If two edges of $F$ meet, a matching with $\lfloor n/2\rfloor$ edges avoids $F$. If the edges of $F$ are disjoint, a star avoids $F$.

\term{Deletion in a random graph.}
Take any $J\subseteq F$ on $v$ vertices with $e\ge2$ edges. Include each host edge independently with probability $\rho=c n^{-(v-2)/(e-1)}$. The expected edge count minus the expected number of labelled copies of $J$ is at least
\[
 \binom n2\rho-n^v\rho^e
 \ge (c/4-c^e)n^{\,2-(v-2)/(e-1)}
\]
for $n\ge2$. Choose a small fixed $c>0$ making the coefficient positive. In a realization attaining at least this difference, select an edge of each original copy and delete the union of the selected edges. All copies disappear and no new copy is created. For a fixed vertex set, including every available edge of $F$ can only raise this exponent. Maximizing over vertex sets therefore gives the asserted term $2-1/m_2(F)$.

\term{Two incidence constructions.}
Let $q$ be a power of two. In $\mathbb F_q^r$ take all points and all affine lines in the $q$ directions
\[
 (1,a,\ldots,a^{r-1}),\qquad a\in\mathbb F_q .
\]
Each direction gives $q^{r-1}$ lines with $q$ points per line. The bipartite incidence graph has $2q^r$ vertices and $q^{r+1}$ edges. Two distinct points have at most one common line, proving the $C_4$ assertion with $r=2$. For $r=3$ a six-cycle would give three distinct lines meeting in three distinct points. The lines would have distinct directions, since distinct parallel lines are disjoint. Traversing the three points gives a vanishing sum of three nonzero displacements, each a multiple of the corresponding direction vector. The Vandermonde determinant of the three directions is nonzero. This proves the $C_6$ assertion.

\term{The quadratic norm construction.}
In $K=\mathbb F_{q^2}$ put $\bar z=z^q$, $M(z)=z\bar z$ and $\operatorname{Tr}(z)=z+\bar z$. On two copies of $K\times\mathbb F_q^\times$ join $(x,a)$ to $(y,b)$ when $M(x+y)=ab$. Each left vertex has degree $q^2-1$, because every $y\ne-x$ determines a unique $b$. The graph has $2q^2(q-1)$ vertices and $q^2(q-1)(q^2-1)$ edges.

Suppose three distinct left vertices $(x_i,a_i)$ have a common neighbour $(y,b)$. Their $x_i$ are distinct, since $x_i,y,b$ determine $a_i$. Set $z=(x_1+y)^{-1}$ and $d_i=x_i-x_1$ for $i=2,3$. Division of the norm equations gives $M(1+d_i z)=a_i/a_1$. Expand and divide by $M(d_i)$ to obtain
\[
 M(z)+\operatorname{Tr}(z/\bar d_i)=
 \frac{a_i/a_1-1}{M(d_i)} .
\]
Subtracting the equations fixes the value of the linear functional
$z\mapsto\operatorname{Tr}((1/\bar d_2-1/\bar d_3)z)$. Its coefficient is nonzero. The trace is nonzero even in characteristic two, since $w+w^q\ne0$ whenever $w\notin\mathbb F_q$. The possible $z$ thus lie on an affine line $z_0+th$ over $\mathbb F_q$, with $h\ne0$. Substitution in either remaining equation gives a polynomial of degree two in $t$ with leading coefficient $M(h)\ne0$. At most two values are possible. Each determines $y$ and then $b$, proving the graph contains no $K_{3,3}$.

In each construction the orders for successive powers of two have bounded ratio. Choose the largest order at most $n$ and pad by isolated vertices. These additions cannot create any of the three forbidden subgraphs. This extends the lower bounds to all sufficiently large orders and concludes the proof.
\end{proof}

\begin{example}
For $K_{6,6}$ together with two disjoint extra edges the whole graph gives $2-14/37$ by deletion. The $K_{6,6}$ alone gives $2-10/35=12/7$. This beats both the whole-graph calculation and the $5/3$ supplied by a $K_{3,3}$.
\end{example}

\section{A strict improvement as a cut}

The search keeps a vertex set attaining its current density $\lambda=p/q$, where $p,q$ are positive integers. If $F$ is a matching, two edges attain $m_2=1/2$, since $e$ disjoint edges need at least $2e$ vertices. Otherwise a two-edge path gives the initial value $1$. All subsequent thresholds are at least one. We use $G$ for the graph on the currently active vertices.

\begin{lemma}[Anchored test]\label{lem:cut10}
For a specified edge $uv$ of $G$, an integer network decides whether there exists $X\supseteq\{u,v\}$ satisfying
\begin{equation}\label{eq:strict10}
 q(e_G(X)-1)>p(|X|-2).
\end{equation}
If one exists, the source side of a minimum cut, augmented by the two ends of the edge, gives such a set.
\end{lemma}
\begin{proof}
Remove $uv$ to form $G'$. Give each edge of $G'$ a directed arc of capacity $q$ in each direction. Define
\[
 b_i=q\deg_{G'}(i)-2p\,\one_{\{i\notin\{u,v\}\}},
 \qquad B=\sum_i\max(b_i,0).
\]
Supply each positive $b_i$ from the source with capacity $b_i$, and connect each negative $b_i$ to the sink with capacity $-b_i$. For any cut whose original vertices on the source side form $Y$, write $\kappa(Y)$ for its capacity. Exactly one arc crosses outwards for each edge of the boundary in $G'$. Hence
\begin{align*}
 B-\kappa(Y)
 &=\sum_{i\in Y}b_i-q|\partial_{G'}Y|\\
 &=2q e_{G'}(Y)-2p|Y\setminus\{u,v\}|.
\end{align*}
If this quantity is positive, adding either missing endpoint to $Y$ incurs no penalty and can only increase the edge term. Restoring the anchor gives $X=Y\cup\{u,v\}$ with $e_G(X)-1=e_{G'}(X)$, proving \eqref{eq:strict10}. Conversely, any anchored set satisfying \eqref{eq:strict10} gives a cut of capacity less than $B$.

A flow saturating all source arcs certifies that no such cut exists. Otherwise augment along residual source-to-sink paths until the sink is unreachable. Capacities are integral and each augmentation increases the flow value. At termination the reachable set defines a cut with every outgoing arc saturated and zero flow on incoming arcs after cancellation, so its capacity equals the flow value. If this is less than $B$ the preceding construction supplies the witness.
\end{proof}

\begin{example}
Anchor one edge of a square at threshold $1$. Deleting the edge leaves a path of length three. The two ends each have supply one and both interior vertices have balance zero. The cut containing all four vertices has capacity zero, giving surplus two. At threshold $3/2$ the same cut has surplus zero. Equality supplies no strict improvement.
\end{example}

\section{Why a partial list of edges suffices}

\begin{proposition}\label{prop:density10}
The peeling, size bounds and representative edge tests below find a set attaining $m_2(F)$.
\end{proposition}
\begin{proof}
Fix an inclusion-minimal strictly improving set $X$. Since a three-vertex bipartite graph has at most two edges and $\lambda\ge1$, $|X|\ge4$. If a vertex of $X$ has internal degree at most $\lambda$, deleting it preserves
$e_G(X)-1-\lambda(|X|-2)>0$. The smaller set still has at least three vertices and consequently at least two edges, contradicting minimality. Thus every vertex of $X$ has degree greater than $\lambda$ within $X$. Repeated deletion of vertices of degree at most $\lambda$ in the active graph preserves all such minimal sets.

For a remaining vertex $u$ choose any $\deg_G(u)-\lfloor\lambda\rfloor$ incident edges. Any minimal improving set containing $u$ must use one of them, since only $\lfloor\lambda\rfloor$ neighbours were omitted. Neighbours with equal neighbourhoods in the active graph are interchangeable by an automorphism fixing $u$. One anchor per such class among the chosen edges suffices. Apply Lemma~\ref{lem:cut10} at each anchor, increasing $\lambda$ to the density of every improvement and retesting that anchor until it fails. A failure persists when the threshold increases. The original list continues to suffice, since the omitted count remains at most the new floor. Now no minimal improving set needs $u$, so delete it and continue.

There is also an early stopping test. Let the active sides have sizes $s,t$, with $M$ active edges. Write $A_i,B_j$ for the sums of the $i$ and $j$ largest degrees on the respective sides. Any selection of $i,j$ vertices spans at most
\[
 \min\{ij,A_i,B_j,A_i+B_j-M+(s-i)(t-j)\}
\]
edges. Indeed the two selected degree sums minus $M$ count internal edges less the edges between the two omitted sets. There are at most $(s-i)(t-j)$ such omitted edges. If no positive sizes $i,j$ can satisfy \eqref{eq:strict10} under this bound, no improvement remains.

The initial sequence of minimum-degree deletions only supplies a better starting witness. The exact search restarts on every nonisolated vertex. There are at most $|E(F)|\,|V(F)|$ possible improving fractions, since both edge and vertex counts are integral. Each successful cut strictly raises the threshold and each final failed anchor is discarded. Thus the process terminates, and a better set at termination would contain a minimal one surviving every permitted deletion, a contradiction.
\end{proof}

\section{The scope of the pruning rule}

\begin{proposition}[Global screening]\label{prop:prune10}
Suppose a witness gives $\ex(n,F)\ge c n^\ell$ for all large $n$, with $c>0$. Assume that a proposed inequality together with the current premises would bound all $F$-free hosts through finitely many exhaustive branches of exponents $U_i$. If $U=\max_i U_i<\ell$, the premises and proposal cannot all be valid for this purpose.
\end{proposition}
\begin{proof}
Take $\epsilon=(\ell-U)/2>0$. The branch constants have a finite maximum, so the conclusion would be $\ex(n,F)=O(n^{U+\epsilon})=o(n^\ell)$. This contradicts the witness.
\end{proof}

The comparison is strict. A proposal attaining $\ell$ may complete the exponent calculation. A single branch with $U_i<\ell$ may be valid, for example when the host has no edges. The lower bound concerns the maximum over hosts. It supplies no lower bound on every branch or every host. If the hypotheses include a faulty research lemma, a conflict does not identify the faulty step.

\term{Replay.}
The checker recounts edges and short witnesses on a matrix of at most $64$ vertices, without optimizing density. In the absence of a square, each pair of rows shares at most one neighbour. The three pairs of a six-cycle require distinct neighbours. A square supersedes this test and triggers the $K_{3,3}$ check. With fewer than two edges, \code{0} and an empty witness list assert no positive lower bound.

The inverse search rejects a branch count exceeding its cap. Blocking a request proves no upper bound and leaves the audit status unchanged. On \code{H042} at order $14$ with literature disabled, the square $(0,12,5,16)$ gives $3/2$. Eleven proposals fall strictly below this value. All seven at exactly $3/2$ remain open.
\par\smallskip
% End chapters/lower10.tex
\partline{XII\enspace Joint extensions}
% Begin chapters/block10.tex
\chapter{Joint resampling}\label{ch:block10}

In the cube, replace the two ends of a single edge by fresh labels and keep the four neighbours outside that edge. The two new images must themselves be adjacent. Sampling them independently can break this constraint. A joint conditional draw keeps the edge and recovers the marginal law of the entire cube. The difficulty is to bound the chance of meeting any old label, even one outside the parent cube.

\section{The finite construction}

Fix $H$ with a reflection certificate as in Definition~\ref{def:cert37}. Keep the notation $P,Q,a,b,m,\beta$ of Chapter~\ref{ch:reflection10}. A \emph{bag} assigns distinct formal labels to the positions of $H$. Its edges are those of $H$ on these labels. The labels have no host images yet.

\begin{definition}[A schedule of joint draws]\label{def:schedule42}
Start with bag zero, a labelled copy of $H$. At each of finitely many steps choose an earlier bag as parent and a nonempty set $U$ of positions. Keep the parent's labels on the complement. Assign distinct, previously unused labels to all positions of $U$. Add the new bag, keeping every old bag and edge. Let $J$ be the union of the bags and let $L$ be its number of labels.

Write $R=N_H(U)\setminus U$ for the exterior neighbourhood in the template. For each $y\in U$, require a certified reflection with fixed set $S$ such that
\[
                       R\subseteq S,\qquad y\notin S .
\]
Different positions may use different reflections. The schedule and reflections are fixed before any random choices.
\end{definition}

\begin{theorem}[Joint extension]\label{thm:block10}
For a fixed schedule as above, suppose there is an injective edge-preserving map $F\to J$. Then
\[
              \ex(n,F)=O(n^\beta),\qquad
   \beta=\max\left\{2-\frac{a-1}{m-b},\,2-\frac{b-1}{m-a}\right\}.
\]
The constant may depend on the template, its reflection certificate and the schedule. Extra edges of $J$ are allowed.
\end{theorem}

\section{The law of a bag}

Let $G$ be a bipartite host with an edge and let $\mu$ be the uniform law on shore-preserving homomorphisms $X:H\to G$. Start with this law on bag zero. At a given step write $\overline U=V(H)\setminus U$ and let $x$ be the parent's current assignment. For a possible vector $u$ of new images, respecting shores, put
\[
 w(u,x_R)=
 \prod_{\substack{ij\in E(H)\\i,j\in U}}
 \one_{\{u_i u_j\in E(G)\}}
 \prod_{\substack{ij\in E(H)\\i\in U,\ j\in R}}
 \one_{\{u_i x_j\in E(G)\}} .
\]
The second product orients each crossing edge from $U$ to $R$. The first product counts each internal edge once. Given the entire history, use fresh randomness to draw the whole vector with probabilities
\[
                K(u\mid x_R)=\frac{w(u,x_R)}{\sum_t w(t,x_R)} .
\]
The old vector $x_U$ contributes one to the denominator. Constraints internal to $\overline U$ already hold. Thus the kernel is exactly $\mu(X_U=u\mid X_{\overline U}=x_{\overline U})$. Since this expression depends only on $x_R$, averaging over the other exterior positions gives the same formula for $\mu(X_U=u\mid X_R=x_R)$.

\begin{lemma}[Preserved marginal]\label{lem:bag42}
Every bag has unconditional law $\mu$, and the accumulated assignment is a homomorphism from $J$ to $G$.
\end{lemma}
\begin{proof}
By induction the predetermined parent has law $\mu$. For fixed exterior values $t$ in its support, the probability that the child has exterior $t$ and interior $u$ equals
\[
       \mu(X_{\overline U}=t)\,K(u\mid t_R)
       =\mu(X_{\overline U}=t,\ X_U=u).
\]
Indeed the kernel is the same for every history with that exterior. This proves the induction step. Shared labels retain their values and every new edge is satisfied by the kernel. All old edges remain satisfied.
\end{proof}

\begin{example}[An internal edge changes the distribution]
Take the cube of Section~\ref{sec:cube37} with $U=\{0,4\}$. Give the host two vertices per shore, indexed $0,1$ on each, with all edges except $(1,1)$. Condition on the remaining six positions having index zero. The three valid vectors $(0,0),(0,1),(1,0)$ each have conditional probability $1/3$. Independent draws from the two correct coordinate marginals would assign probability $1/9$ to the forbidden edge.
\end{example}

\section{Comparing a new label with the past}

Write $\eta$ for the largest same-shore collision probability between distinct positions under the single-bag law $\mu$. A label from another bag can be strongly correlated with the boundary.

\begin{lemma}[An arbitrary old image]\label{lem:history42}
Fix a new position $y\in U$ and an old label on the same shore. Let $Y$ be its new image at $y$ and $Z$ the old label's image. For any reflection witnessing the requirement at $y$,
\[
                \Prb(Y=Z)^2\le \Prb_\mu(X_y=X_{\sigma y})\le\eta .
\]
\end{lemma}
\begin{proof}
Let $\mathcal H$ be the entire history before drawing the block. Write $T$ for the parent's images on $R$ and $p_v(t)=\Prb_\mu(X_y=v\mid X_R=t)$. The history determines $Z,T$. By the kernel formula,
\[
 \Prb(Y=Z\mid\mathcal H)=p_Z(T).
\]
Consequently
\[
 \Prb(Y=Z)^2\le \big(\EE\max_v p_v(T)\big)^2
      \le\EE\sum_v p_v(T)^2
      =\EE_\mu\sum_v p_v(X_R)^2,
\]
where the last equality uses Lemma~\ref{lem:bag42} for the parent.

Work now entirely with a single draw $X\sim\mu$. Put $q_v=\Prb_\mu(X_y=v\mid X_S)$. Since $R\subseteq S$, the tower property gives $p_v(X_R)=\EE_\mu(q_v\mid X_R)$. Conditional Jensen and the independent reflected halves yield
\[
 \EE_\mu\sum_v p_v(X_R)^2
       \le\EE_\mu\sum_v q_v^2
       =\Prb_\mu(X_y=X_{\sigma y}).
\]
The mirror is distinct from $y$ and on the same shore. The comparison with $X_S$ is an inequality between two averages under $\mu$. It remains valid when some positions of $S$ belong to $U$ and are themselves redrawn.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:block10}]
Take an $F$-free graph with at least one edge and apply Lemma~\ref{lem:reduction37} with this $\beta$. Run the schedule on the resulting padded $G$. Every label lies in a bag and has a neighbour there, so none can map to a padded isolate. If all $L$ images were different, the given map $F\to J$ would yield a copy of $F$ in the original graph. Thus some collision occurs with probability one.

Two distinct labels born together, including two initial labels, collide with probability at most $\eta$ by their bag marginal. A pair born at different times has collision probability at most $\sqrt\eta$ by Lemma~\ref{lem:history42}. Opposite shores are disjoint. A union bound over the predetermined labels gives
\[
             1\le \binom L2\sqrt\eta,\qquad
             \eta\ge \binom L2^{-2}.
\]
Apply Theorem~\ref{thm:reflect10} with this fixed lower bound as $\kappa$. It gives $E=O(N^\beta)$, and the reduction transfers the estimate back to the original graph.
\end{proof}

\term{What the argument permits.}
The original graph may contain copies of $H$. The obstruction is the injective copy of $F$ in the union. The random process continues after every collision. Conditioning on successful past draws would already change the initial law on a complete bipartite host, where equality of two fixed same-shore images has probability $1/N$ before the condition and zero afterwards. An adaptive choice of parent would also require a separate marginal argument.

\clearpage
\section{A fourteen-vertex example}\label{sec:exampleblock42}

The archived target \code{R03-C07} has the following ordered rows. Its columns follow its rows in the vertex order.
\[
 \begin{pmatrix}
 0&1&0&0&0&0&1\\
 1&0&0&0&1&1&1\\
 0&0&1&1&0&1&1\\
 1&0&1&0&1&1&0\\
 1&1&1&1&0&0&0\\
 1&0&0&1&0&1&0\\
 0&0&1&0&1&0&1
 \end{pmatrix}
\]
Start with the cube in Section~\ref{sec:cube37}. Each row below uses bag zero as its parent. New labels are assigned in the displayed order of $U$. One reflection per step suffices here.
\begin{center}
\begin{tabular}{@{}clllc@{}}
\toprule
Step & $U$ & New labels & $R$ & Fold\\
\midrule
1 & $0,4$ & $8,9$   & $1,2,5,6$ & $0\to3$\\
2 & $0,6$ & $10,11$ & $2,3,4,5$ & $0\to1$\\
3 & $2,4$ & $12,13$ & $0,1,6,7$ & $3\to2$\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 old/.style={circle,draw=muted,fill=paper,minimum size=6mm,inner sep=1pt},
 fresh/.style={circle,fill=accent,text=white,minimum size=6mm,inner sep=1pt}]
 \node[old] (a) at (0,.58) {$5$};
 \node[old] (b) at (0,-.58) {$6$};
 \node[fresh] (x) at (2,0) {$8$};
 \node[fresh] (y) at (4.5,0) {$9$};
 \node[old] (c) at (6.5,.58) {$1$};
 \node[old] (d) at (6.5,-.58) {$2$};
 \draw[accent,thick] (a)--(x)--(b) (c)--(y)--(d);
 \draw[accent,very thick] (x)--(y);
\end{tikzpicture}

{\small\color{muted}The five edges added at step one. The old edge $\{0,4\}$ remains in the union.}
\end{center}

At step one the reflection swaps $0,3$ and $4,7$, so it fixes all four boundary positions. The other steps can be checked in the same way. There are now $8+3\cdot 2=14$ labels and $12+3\cdot 5=27$ edges. The images of rows and columns, respectively, are
\[
        (8,0,3,1,2,10,12),\qquad(4,9,7,11,13,5,6).
\]
For example, the first row needs edges from $8$ to $9$ and $6$, both introduced at step one. The sixth row needs edges from $10$ to $4,11,5$, introduced at step two. Checking all rows gives the required 24 edges. The images are distinct. Theorem~\ref{thm:block10} gives $13/8$ for the exponent on this target.

\term{Extracting the exponent for this example.}
Here $L=14$, so $\eta\ge 1/91^2$. The cube's two direct steps give a shore collision probability at least $91^{-8}$. Writing $\Delta\le CE/N$ as in Chapter~\ref{ch:reflection10}, we obtain
\[
  91^{-8}E^{12}N^{-16}\le W/91^8\le C^4 E^4 N^{-3}.
\]
Thus $E^8\le 91^8 C^4 N^{13}$. The finite coefficient remains in this estimate even though the normalized LP records only $8x\le13$.

\clearpage
\section{What the archive verifies}

The following counts select the \code{block} records with a strict improvement in the archived regression sample. They count target records, including repeated use of the same seed. The exponent column comes from the two collapse branches, without a search over the larger union.

\begin{center}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Seed & $a=b$ & $m$ & Records & Exponent\\
\midrule
Cube & 4 & 12 & 31 & $13/8$\\
$K_{5,5}$ minus a perfect matching & 5 & 20 & 24 & $26/15$\\
$K_{6,6}$ minus a perfect matching & 6 & 30 & 2 & $43/24$\\
$C_8$ & 4 & 8 & 4 & $5/4$\\
$C_{10}$ & 5 & 10 & 4 & $6/5$\\
$C_{12}$ & 6 & 12 & 4 & $7/6$\\
\midrule
Total & & & 69 & \\
\bottomrule
\end{tabular}
\end{center}

The 325 draws use blocks of sizes two through five, with respective counts $247,26,27,25$. The replay reconstructs the union, boundaries, mirrors and target image. All 325 archived steps happen to use a single common reflection per step. The proof allows separate witnesses because Lemma~\ref{lem:history42} is applied to one position at a time.

The archived checker requires a self-certified seed of order at most $\min(d,64)$, between one and 96 steps, at most 512 total labels and a target image using a fresh label. Each block must be proper and contain an edge. The search considers a smaller family of schedules. These bounds govern finite enumeration. The asymptotic theorem fixes the entire witness before varying $n$. Successful replay leaves the software's research status unchanged.

\subsection{Independent checks and their scope}

Counting each occurrence of a seed separately, the 69 records contain 1,032 direct routes and 128 splits. In each split at least one mirror pair occurs among the direct routes. All direct words have length at most four. Reconstructing the two local rows and their weights from $a,b,m$ reproduces both branch prices. Reconstructing every new label from its parent gives a union containing every required target edge. Of the 69 targets, 56 retain a nonempty subgraph after recursively removing vertices of degree below three. None of the arguments here requires such a deletion order.

A separate check concerns the probability law itself. For the first step of Section~\ref{sec:exampleblock42}, enumerate the 15 nonempty ordered binary host matrices of size $2$ by $2$. In each case list all cube homomorphisms and distribute each parent's mass uniformly over assignments with the same exterior. Exact rational sums recover the uniform child marginal and the two mirror collision identities. This test covers one block on small hosts. The conditional calculation in Lemma~\ref{lem:history42} handles arbitrary finite histories.

\term{Audit record.}
The review also checks the reconstruction and the finite probabilities independently. Eight further block certificates in the archived blind cohorts bring the index to 77 records and 381 updates. These counts measure archive coverage.

\par\smallskip
\par\smallskip
% End chapters/block10.tex
% Begin chapters/fibres10.tex
\chapter{Joint expansion along half-cycles}\label{ch:fibres10}

On a long path, conditioning on every other vertex may leave each missing vertex with only one choice. Retaining just the ends gives room to change the whole interior. A second independent path with the same ends will measure the risk of meeting \emph{any} previously used group.

\section{The combinatorial construction}

Fix integers $k\ge3$ and $r\ge2$. A bag consists of $2k$ distinct group labels in cyclic order. Each label represents $r$ separate vertices. Consecutive groups are completely joined. Start with a single bag. At each step choose a previous bag and a starting position $a$ in it. Keep the endpoints at $a,a+k$ and the entire complementary half. Replace positions $a+1,\ldots,a+k-1$ modulo $2k$ by fresh group labels. Record the resulting bag. All earlier bags and all their edges remain available. Specify the entire finite sequence before sampling.

\begin{theorem}[Half-cycle expansion]\label{thm:fibres10}
If $F$ embeds into the union of the bags, then
\[
 \ex(n,F)\lesssim n^{\,2-1/r+1/(k+r-1)} .
\]
The constant can depend on the chosen construction.
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1.13cm,y=1.15cm,thick]
\foreach \h/\c/\txt in {1/ink/old half,0/accent/retained half,-1/warm/new half}{
 \draw[\c] (0,0)--(1,\h)--(6,\h)--(7,0);
 \foreach \i in {1,...,6} \filldraw[fill=white,draw=\c] (\i,\h) circle (2.7pt);
 \node[anchor=west,font=\sffamily\footnotesize,text=\c] at (7.45,\h) {\txt};
}
\fill[ink] (0,0) circle(3pt) node[left] {$X$};
\fill[ink] (7,0) circle(3pt) node[below=5pt] {$Y$};
\end{tikzpicture}

{\small\color{muted}Each dot represents an entire group. The two bags share the middle path.}
\end{center}

\begin{example}
For $k=7,r=2$ one step gives three internally disjoint paths of length seven between two terminals at the group level. The blow-up has $2(2+3\cdot6)=40$ vertices and $4\cdot3\cdot7=84$ edges. Its minimum degree is four. The order charged for one bag is $28$, and the exponent is $13/8$. The union cannot fit back into the seed, already by its vertex count.
\end{example}

\section{Fresh randomness and old labels}

\begin{proof}[Proof of Theorem~\ref{thm:fibres10}]
Use the auxiliary graph and notation of Chapter~\ref{ch:traces10} with $s=r$ in each nonempty pair of degree classes. Choose a uniform rooted directed closed walk of length $2k$ from all $W$ possibilities, allowing either starting side and all repetitions. Its positions assign sets to the seed labels. The two opposite positions of any fixed cut have joint law
\[
 \Prb(X=P,Y=Q)=\frac{((A^k)_{PQ})^2}{W}.
\]
Indeed a bridge of length $k$ is a walk from $P$ to $Q$ of that length. Reading one half in reverse makes the two halves conditionally independent uniform bridges. Only endpoints with a positive number of bridges have positive probability.

At each step draw a new uniform bridge given the selected ends, with fresh randomness independent of the past. The new bag again has the uniform closed-walk law. To see this, the parent has this law by induction, so keeping the complementary half and redrawing the other from its conditional law leaves the joint law unchanged. The induction concerns each bag separately. We keep sampling even if labels have collided.

Consider distinct group labels born together, including any pair in the seed. Positions on opposite sides cannot intersect. At separation $2i$ the expected intersection size is $f_i(k)/W$ by a cyclic shift of the uniform walk. This bounds their collision probability.

Now take the fresh group at interior position $i$ measured from the first end, $1\le i<k$, and any group $B$ already present, even outside the chosen parent. Given the history, write $p_z(P,Q)$ for the probability that host vertex $z$ belongs to this fresh group. This probability depends only on the two ends. Conditional on the history the probability of meeting $B$ is at most
\[
 \sum_{z\in B}p_z(P,Q)
 \le \left(r\sum_z p_z(P,Q)^2\right)^{1/2}.
\]
The right side depends only on the ends even when $B$ is correlated with them. Two independent bridges with these ends have expected intersection $\sum_z p_z(P,Q)^2$ at position $i$. Average over the ends with the displayed law. Concatenating the first bridge with the reverse of the second now gives a uniform closed walk. The two tested positions $i,2k-i$ have cyclic separation $2i$. Thus
\[
 \EE\sum_z p_z(X,Y)^2=f_i(k)/W,\qquad
 \Prb(\text{fresh group meets }B)\le\sqrt{r f_i(k)/W}.
\]
The last step uses Cauchy--Schwarz after averaging.

If all distinct labels receive disjoint sets, arbitrary bijections within the groups realize the entire union and hence $F$. In an $F$-free host at least one pair collides. With $b$ the fixed number of labels and $h=\max_i f_i(k)/W$, a union bound gives
$1\le\binom b2(h+\sqrt{rh})$. Hence $W\lesssim\max_i f_i(k)$ uniformly over the classes. Lemma~\ref{lem:sum10} and \eqref{eq:M10} finish the proof.
\end{proof}

\term{Why the history matters.}
In a bipartite star, a walk with prescribed endpoints may have its next step forced to the centre. Thus a uniform bound on every conditional collision probability would be too strong. The proof uses the average under the actual endpoint law. Conditioning on previous success, or choosing a parent after seeing its realized walk, would require a fresh justification.

\term{What finite replay checks.}
The verifier rebuilds group labels from earlier bag indices and cyclic starts. It checks an injection on individual vertices and verifies every target edge in the union. It requires a target with an edge, at most $64$ target vertices, $2kr\le\min(d,64)$, between one and $64$ moves and at least one image vertex outside the seed. The no-move case is covered separately by Theorem~\ref{thm:trace10}. The stored rational rows are those of the intersection trace.
\par\smallskip
% End chapters/fibres10.tex
% Begin chapters/arcs10.tex
\chapter{Unequal arcs and ordered gluing}\label{ch:arcs10}

If two endpoints on a cycle divide it into unequal lengths, exchanging the two paths by a symmetry is impossible. We can still resample an entire path. The extra cost appears in a second trace moment. For graphs assembled along small separators, a different argument uses vertex sampling to keep the two sides of the bipartition in the prescribed order.

\section{Redrawing unequal arcs}

Use the bag convention of Chapter~\ref{ch:fibres10}. Give even positions $r$ vertices each and odd positions $s$ vertices each. A move chooses an earlier bag and a cyclic arc of length $\ell$ in edges, keeps its ends and complementary path, and replaces every internal group by a fresh group of the same size. Keep all previous vertices and edges.

\begin{theorem}[Arc expansion]\label{thm:arcs10}
Fix integers $1\le r\le s$ and $3\le j\le k$. Suppose a fixed finite construction starting from $C_{2k}[r,s]$ uses only moves with $j\le\ell<2k$. If $F$ embeds into the union, then
\[
 \ex(n,F)\lesssim n^{\,2-(k-1)/[s(r(k-j+1)+k-1)]}.
\]
The implicit constant may depend on the construction.
\end{theorem}

\begin{example}
On the cyclic positions $0,\ldots,11$, add a fresh path of length five from $0$ to $5$, then another from $1$ to $6$, both using the initial bag as parent. For $r=s=2$ this makes $40$ vertices and $88$ edges. Each move replaces eight vertices of a bag of order $24$. The complementary path has length seven. Doubling the short path produces walks of length ten, while doubling the complementary path gives length fourteen. For $k=6,j=5$ the exponent is $2-5/(2(4+5))=31/18$.
\end{example}

\begin{proof}
Use Chapter~\ref{ch:traces10} with the given $r,s$, fixing a nonempty pair of classes. Define
\[
 q=2k-j,\qquad c=k-j+1,\qquad t=k-1,\qquad q=c+t .
\]
We first prove a collision bound in an $F$-free graph,
\begin{equation}\label{eq:arc10}
 W^2\lesssim D_* Z_{j-1} Z_q .
\end{equation}
Start with a uniform rooted directed closed walk of length $2k$ starting on the left. There are $W/2$ such walks by rotation through one step. At each move sample the full arc uniformly among walks with its given ends and length, using fresh randomness. Given the complementary path of a uniform bag, its missing path is uniform among exactly these choices. Induction therefore gives each bag the same unconditional distribution. Collisions never stop the sampling.

There is a fixed pair of distinct labels whose assigned sets intersect with probability at least the reciprocal of the number of pairs. Otherwise a disjoint realization would embed $F$. The pair may depend on the two classes.

\term{Labels born together.}
These labels belong to one uniform bag, and their separation must be even, say $2i$. Their collision probability is at most $2f_i(k)/W$, by enlarging the sum from one starting side to both. Lemma~\ref{lem:collision10} gives $W\lesssim D_* Z_{k-1}$. The sequence $Z_a$ is log-convex by Cauchy--Schwarz on the squared eigenvalues. Since $j-1\le k-1\le k\le q$ and $(j-1)+q=(k-1)+k$, this gives $Z_{k-1}Z_k\le Z_{j-1}Z_q$, proving \eqref{eq:arc10}.

\term{A new label and a historical label.}
Let $B$ be the older assigned set. Inside the fresh arc choose a subpath of length $j$ containing the new position in its interior. For position $a$ from the beginning of the arc, starting the subpath at $\max(0,a-j+1)$ works because $1\le a\le\ell-1$. Denote its ends by $L,R$ and the interior offset by $i$. First reveal the history and the part of the new arc outside this interior. The subpath remains a uniform $j$-step bridge. Indeed each possible filling gives exactly one completion of the sampled arc.

Let $p_z(L,R)$ be the probability that vertex $z$ belongs to the set at offset $i$ in such a bridge, taken as zero for impossible endpoints. The conditional probability of meeting $B$ is at most
$\sqrt{s\sum_z p_z(L,R)^2}$ by Cauchy--Schwarz. The unconditional law of the ends in the new bag, on the appropriate starting side, is
\[
 2(A^j)_{LR}(A^q)_{LR}/W .
\]
In particular the two factors need not coincide. For the unconditional collision probability $P$, enlarge the resulting nonnegative sum to both starting sides and apply Cauchy--Schwarz to get
\begin{align*}
 W^2P^2
 &\le 4s\left(\sum_{L,R}((A^q)_{LR})^2\right)
         \left(\sum_{L,R}((A^j)_{LR})^2\sum_z p_z(L,R)^2\right)\\
 &=4s Z_q f_i(j).
\end{align*}
The first sum is a trace by symmetry. In the second sum the square counts ordered pairs of $j$-step bridges with the same ends. The remaining sum weights each pair on average by the intersection size at offset $i$. Reversing the second bridge identifies the sum with the overlap count at cyclic distance $2i$ on a walk of length $2j$. Since $P$ is bounded below, Lemma~\ref{lem:collision10} proves \eqref{eq:arc10} in this case as well.

\term{Interpolating the two moments.}
Hölder's inequality and monotonicity of the $\ell^p$ norms of the squared eigenvalues give
\[
 Z_{j-1}^{t}\le Z_1^c W^{j-2},\qquad Z_q^k\le W^q .
\]
Raise \eqref{eq:arc10} to power $kt$ and these inequalities to powers $k,t$ respectively. Since $2kt-k(j-2)-qt=q$ and $Z_1=2Mp$, cancellation gives
\[
 W^q\lesssim D_*^{kt}(Mp)^{kc}.
\]
Insert the lower bound \eqref{eq:W10}, take the $k$-th root and use $q-t=c$ to find
\[
 p^{2q-c}\lesssim\frac{M^c(xy)^q}{u^{sc}v^{rc}\min(u,v)^t}.
\]
Multiply by $p^2\le xy$ to obtain
\begin{equation}\label{eq:arcMass10}
 p^{2q-c+2}\lesssim\frac{M^c(xy)^{q+1}}{u^{sc}v^{rc}\min(u,v)^t}.
\end{equation}
This extra inequality matters when $r=1$. Without it, on $v\le u$ the denominator exponent $rc+t$ could equal $rq$ and leave a constant summand on every small scale.

\term{Summing and eliminating.}
The exponents on $u,v$ in the denominator are either $(sc+t,rc)$ or $(sc,rc+t)$. Both pairs are strictly positive and strictly below $(s(q+1),r(q+1))$ coordinatewise. Apply \eqref{eq:mass10} and \eqref{eq:dyad10} to \eqref{eq:arcMass10} after taking the $(2q-c+2)$-th root. Since $V\le U$ and $\sum p=1$, this gives
\[
 1\lesssim\frac{M^c}{U^{sc}V^{rc+t}},\qquad
 M^{rc+t}\lesssim n^{(r+s)rc+st}.
\]
Together with \eqref{eq:M10} the log rows, in the order $(\log e,\log M,\log n)$, are
\[
 \begin{pmatrix}
 rs&-1&r+s-2rs\\
 0&rc+t&-(r+s)rc-st
 \end{pmatrix}.
\]
Multiplying by $1/(rs)$ and $1/(rs(rc+t))$ respectively and adding gives the claimed exponent. The argument also covers an empty sequence of moves, using only the first collision case.
\end{proof}

\begin{remark}
When $r=s$ and $j=k$, the exponent reduces to $2-1/r+1/(k+r-1)$. Unequal sizes affect both the row sums and the reference scales. For instance $k=j=4$, $r=2$, $s=3$ gives $9/5$, even for a move of length six. A move of that length starting at position one replaces groups of sizes $2,3,2,3,2$.
\end{remark}

\term{Finite replay.}
The checker rebuilds the parent, start, length, endpoints, replaced slots and new labels, then checks the injection and every target edge. It charges $k(r+s)\le\min(d,64)$ for a bag and permits $1$ to $64$ moves, at most $512$ cumulative vertex labels and a target of at most $64$ vertices with an edge. At least one new vertex must be used. The moment multipliers are $kt,k,t$. The window rows use $q,1,k$ before division by $k$, including the row for $p^2\le xy$. A failed bounded search carries no converse.
\par\smallskip

\section{Gluing with prescribed sides}

Write $z(n,H)\lesssim n^\beta$ to mean that sufficiently many edges, more than $C n^\beta$, force a side-preserving embedding of $H$ into any bipartite host with $n$ vertices on each side, for all sufficiently large $n$. This formulation includes edgeless targets. A bound of this kind implies the ordinary Turán bound by taking a cut and padding the sides. Any isolated target vertices using padding can be placed on unused original vertices. A proof for an unoriented copy alone need not put a specified root on the required side.

\begin{theorem}[Ordered gluing]\label{thm:ports10}
Partition the vertices of a bipartite $F$ into $A,R,B$ with $A,B$ nonempty, no edges from $A$ to $B$, and at most one vertex of $R$ on each side. If $|R|=2$, add the edge between its vertices. Let $H_1,H_2$ be the resulting induced graphs on $A\cup R,B\cup R$. If $z(n,H_i)\lesssim n^{\beta_i}$ for $\beta_i\ge1$, then
\[
 z(n,F)\lesssim n^{\max(\beta_1,\beta_2)} .
\]
\end{theorem}

\begin{proof}
For $R$ empty, embed $H_1$ and remove its image. At most $|V(F)|n$ edges are lost. The bound for $H_2$ then gives a disjoint copy for a sufficiently large initial constant. When invoking a bound on smaller sides, pad by isolates and move isolated positions back to distinct unused vertices. This works whenever both sides have at least $|V(F)|$ remaining vertices.

If $R$ is a singleton isolated in one child, remove that occurrence from that child and leave it in the other. The resulting graphs are disjoint, and deleting an isolated position preserves the stated forcing bound. This reduces to the preceding case. Henceforth every root is nonisolated in both children.

Fix an integer $T>|V(F)|$. A root image is an ordered host edge for two roots, or a vertex on the prescribed side for one root. Call it good if it admits $T$ side-preserving copies of $H_2$ with that image of the specified roots and pairwise disjoint images outside the roots. For any bad image $a$, take a maximal such packing. The union $S_a$ of its nonroot images has size less than $T|V(H_2)|$, avoids the roots, and meets every copy with root image $a$ outside its roots.

Select each host vertex independently with probability $1/2$. In the two-root case keep only bad edges whose endpoints are selected and whose $S_a$ is entirely unselected. Each bad edge survives with probability at least $2^{-2-T|V(H_2)|}$. A surviving copy of $H_2$ on selected vertices is impossible. Its specified root edge would have survived despite all vertices of its blocking set being absent. If either selected side has fewer than $|V(F)|$ vertices, there are only $O(n)$ surviving edges. Otherwise padding as above and applying the $H_2$ bound gives $O(n^{\beta_2})$ edges. Taking expectations bounds the total number of bad edges by $O(n^{\beta_2})$.

In the one-root case count edges incident to a bad root $a$. First set aside edges from $a$ to its own $S_a$, at most $T|V(H_2)|n$ edges in total. For each remaining such edge keep it if its ends are selected and $S_a$ is absent. The same probability lower bound now holds. A copy would have a nonisolated root on the specified side, necessarily a surviving bad root, contradicting its blocking set. The expectation argument again bounds all bad-root incidences by $O(n^{\beta_2})$, including the edges set aside.

Delete the bad edges or all bad-root incidences. Sufficiently many edges remain for $H_1$. Its designated root image is good, because the edge between two roots is required, or because the single root has positive degree in $H_1$. Among the $T$ copies in the original host, at most $|A|$ use an already occupied nonroot vertex. Choose another, and forget the added root edge if necessary.
\end{proof}

\section{Leaves of the decomposition}

\begin{lemma}\label{lem:leaves10}
An ordered cycle $C_{2k}$, $k\ge2$, has exponent at most $1+1/k$. A bipartite graph $H$ with at most $a$ vertices of degree greater than $a$ on one specified side, for an integer $a\ge1$, has ordered exponent at most $2-1/a$. Both estimates hold with constant factors.
\end{lemma}
\begin{proof}
For $k\ge3$ take $r=s=1,j=k$ and no moves in Theorem~\ref{thm:arcs10}. A cycle can switch sides by a one-step rotation. For $k=2$, in a four-cycle-free graph each pair on one side has at most one common neighbour. Thus $e^2/n-e\le n(n-1)$ by counting pairs, giving the required exponent.

For the second assertion choose an integer $h>|V(H)|+a$. Sample $a$ distinct vertices uniformly on the designated side of the host. Let $U$ be their common neighbourhood. If $e>Cn^{2-1/a}$, discrete convexity gives
\[
 \EE|U|=\frac{\sum_v\binom{\deg v}a}{\binom na}
 \gtrsim_a e^a/n^{2a-1}.
\]
Call an $a$-set on the opposite side bad if it has fewer than $h$ common neighbours. Each is contained in $U$ with probability at most $\binom ha/\binom na$. Thus the expected number of bad sets inside $U$ is at most $\binom ha$. For $C$ sufficiently large there is a choice leaving at least $h$ vertices after deleting one point from each bad set. Put all exceptional vertices on distinct sampled vertices and embed the entire opposite side in this remaining set. For each further vertex extend its required neighbour set to an $a$-set in the remaining set. At least $h$ common neighbours are available, so one is unused.
\end{proof}

\begin{example}
Identify an edge of an ordered six-cycle with one of an ordered eight-cycle, respecting the two sides. Theorem~\ref{thm:ports10} gives exponent $\max(4/3,5/4)=4/3$ at leaf order eight. The same bound holds if the shared edge is then deleted. Adding it back before computing the two children is essential to this argument.
\end{example}

\term{Replay and scope.}
At each split the program checks both sides of the separator, the absence of crossing edges and both augmented children. Connected $2$-regular leaves use the cycle bound. For the other leaves it tries each side with $a$ equal to the larger of one and the greatest integer $i$ for which at least $i$ vertices have degree at least $i$. Then at most $a$ vertices have degree greater than $a$. The smaller available rank determines the row $a\log e+(1-2a)\log n\le O(1)$. Order is the maximum leaf size. Replay requires a nontrivial split, at most $64$ target vertices and at most $4|V(F)|+1$ tree nodes. The sampling proof gives existence of an extension. It makes no assertion about the distribution of the glued copies.
\par\smallskip
% End chapters/arcs10.tex
% Begin chapters/marked10.tex
\chapter{Marked stars and a change of centre}\label{ch:marked10}
\begingroup
\def\Ns{\mathcal N}\def\HH{H_{s,t}}\def\kk{K_{s,t}}
\def\arxiv#1{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\def\qedend{\hfill\qedsymbol}
\def\boxnote#1{\par\smallskip\noindent\colorbox{paper}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\vspace{4pt}\color{ink}#1\vspace{4pt}}}\par}
\colorlet{blueblack}{ink}\colorlet{seagreen}{accent}\colorlet{rust}{warm}
\noindent\textbf{Review status.} We separate two proofs. The weighted estimate below reconstructs the stored certificate. The first proof gives a stronger exponent and is a proposal for independent review. It is absent from the frozen solver. References in square brackets are local to this chapter.
\section{A marked edge in a subdivided complete bipartite graph}
Let $s\ge3$ and $t\ge1$ be fixed integers. Start with $\kk$, add an edge between two vertices in its $s$-vertex part, then subdivide \emph{every} edge once, using distinct new vertices. Write $\HH=(K^+_{s,t})'$ for this graph. We seek a subgraph, with no inducedness condition or prescribed vertex labels.
\begin{theorem}[Proposed bound]\label{thm:centre10} For every such $s,t$,
\[
   \ex(n,\HH)=O_{s,t}\!\left(n^{\,3/2-1/(2s)}\right).
\]
For $t$ sufficiently large in terms of $s$, this gives the correct order of magnitude. For $s=3$ the order is $\Theta_t(n^{4/3})$ for every $t\ge1$.
\end{theorem}

\subsection{What changes upon adding an edge?}
The one-subdivision $(K_{s,t})'$ is a subgraph of $\HH$. Thus the lower bound for $(K_{s,t})'$ in Conlon--Janzer--Lee [1, Corollary 1.9] applies to $\HH$ when $t$ is sufficiently large. Every $\HH$ also contains $C_6$, the subdivision of a triangle. The classical lower bound for $\ex(n,C_6)$ gives the last assertion. The upper bound is proved directly below.

Here are the exponents for the ranges in which the cited results apply. The lower endpoint in the last column uses the large-$t$ result.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & LPY [2] & Weighted & Proposed & Lower [1]\\
\midrule
$s=3$ & outside range & $11/8$ & $4/3$ & $4/3$\\
$s=4$ & $17/12$ & $7/5$ & $11/8$ & $11/8$\\
$s=5$ & $57/40$ & $17/12$ & $7/5$ & $7/5$\\
\bottomrule
\end{tabular}
\end{center}
For $4\le s\le t$, the exponent in [2] exceeds the one proved here by $1/(2s(s-1))$.
For smaller $t$ we make no general claim of optimality.

\subsection{The key step}
Fix $s-1$ roots and a centre $c$. Count a colour $b$ only if $c$ itself is an admissible centre for $b$ and the old roots in the sense of Section~45.4. At most $t$ of them support more than a fixed number $M=M(s,t)$ of such centres. Adjacency to $c$ alone does not suffice (Proposition~\ref{prop:sharp11}). Otherwise we make $c$ a new root, use one old leg to mark an edge, and choose $t$ new centres greedily. This bounds the contribution of all large extension sets without a weighted second moment.

\section{Light pairs and marked stars}
All constants below may depend on $s,t$. We write $A\lesssim B$ if $A\le C_{s,t}B$. Put $\beta=3/2-1/(2s)$. We shall work with a bipartite graph of controlled maximum degree. Neither a minimum degree nor a balanced bipartition is needed.

\subsection{Reduction to bounded maximum degree}
In an $n$-vertex $\HH$-free graph with $m>0$ edges take a cut containing at least $m/2$ edges. Among subgraphs of the cut choose a graph on $N$ vertices with $e$ edges maximising $e/N^\beta$. Write $D=e/N$. It is enough to show $D\lesssim N^{\beta-1}$, since $m/(2n^\beta)\le e/N^\beta$.

Take $K=256$. There are $q\le2N/K$ vertices of degree exceeding $KD$. If $q>0$, keep all of these and a uniform $q$-subset of the other vertices. Every edge incident with a high vertex survives with probability at least $q/N$. By maximality, every outcome has at most $e(2q/N)^\beta$ edges. Thus at most $2^\beta(q/N)^{\beta-1}e\le e/2$ edges touch high vertices. Delete these edges and keep all vertices. The resulting graph $G=(X,Y)$ satisfies
\[
 e(G)\ge ND/2,\qquad \Delta(G)\le KD.
\]
The case $q=0$ is immediate. We can assume $D^3\ge C_*N$ with $C_*$ as large as needed, because $\beta-1\ge 1/3$. In particular, $D$ exceeds all fixed thresholds used below.

\subsection{Local abundance of light pairs}
Write $\Ns(v)$ for a neighbourhood. Take $Q=L=|V(\HH)|+1$. A pair of distinct vertices on one side is \emph{light} if its codegree is in $[1,L]$, and \emph{heavy} if it exceeds $L$. There is no heavy $Q$-clique on either side. Otherwise place the $s+t$ original vertices of $K^+_{s,t}$ on this clique and greedily choose a different common neighbour for each edge.

Every two distinct elements of a single neighbourhood have positive codegree. For $2\le r\le s$, a subset of size $h\ge R(Q,r)$ of such a neighbourhood contains $\gtrsim h^r$ light $r$-cliques. Indeed, every $R(Q,r)$-subset contains one by Ramsey's theorem, and each clique belongs to exactly $\binom{h-r}{R(Q,r)-r}$ such subsets.

\subsection{The configurations to be counted}
Let $W$ count ordered injective configurations
\[
    c-z_i-a_i\quad(1\le i\le s),\qquad a_1-y-a_2,
    \qquad c,a_i\in X,\quad z_i,y\in Y.
\]
Require all $ca_i$, the pair $a_1a_2$, every $z_i z_j$ with $i\ne j$, and $z_1y,z_2y$ to be light. We call $c$ the centre, the $a_i$ the roots, $z_i$ the leg colours and $y$ the mark. The pair $a_1a_2$ is joined by a two-edge path through $y$. All the light-pair conditions are used only to control counting and collisions.
\begin{center}
\begin{tikzpicture}[x=.92cm,y=.78cm,pt/.style={circle,inner sep=1pt,minimum size=5.8mm,text=white,fill=blueblack},seg/.style={line width=.8pt,draw=muted}]
\foreach \i in {1,...,4}{
  \draw[seg] (2*\i,1.8)--(2*\i,.68)--(5,-.4);
}
\draw[line width=1pt,rust] (2,1.8)--(3,1.8)--(4,1.8);
\node[pt,fill=rust] at (3,1.8) {$y$};
\foreach \i in {1,...,4}{
  \node[pt] at (2*\i,1.8) {$a_{\i}$};
  \node[pt,fill=seagreen] at (2*\i,.68) {$z_{\i}$};
}
\node[pt] at (5,-.4) {$c$};
\node[right,blueblack,font=\footnotesize\sffamily] at (9.1,1.8) {Fixed roots and mark};
\node[right,seagreen,font=\footnotesize\sffamily] at (9.1,.68) {Fresh leg colours};
\node[right,blueblack,font=\footnotesize\sffamily] at (9.1,-.4) {Fresh centre};
\end{tikzpicture}\par
{\footnotesize\color{muted}Keep the top row. Use $t$ disjoint sets of fresh vertices to obtain $H_{4,t}$.}
\end{center}

\section{A lower bound by pairing paths}
\begin{lemma}\label{lem:pair10} If $D^3\ge C_*N$ with $C_*$ sufficiently large, then
\begin{equation}
      W\gtrsim D^{2s+2}. \tag{45.1}
\end{equation}
\end{lemma}
\textit{Proof.} We repeatedly use a simple observation. If at most $C A$ nonnegative terms, each at most $C B$, have sum at least $\delta AB$, then $\gtrsim A$ terms are $\gtrsim B$. This follows by discarding terms below $\delta B/(2C)$.

\subsection{Three-edge paths}
Let $P(c,y)$ count paths $c-z-a-y$ with $ca$ and $zy$ light. We have
\[
                  \sum_{c\in X,\,y\in Y}P(c,y)\asymp ND^3. \tag{45.2}
\]
The upper bound follows from the degree cap. Vertices $z\in Y$ of degree at least $D/4$ carry at least $ND/4$ incidences. By the degree cap there are $\gtrsim N$ such vertices, and each gives $\gtrsim D^2$ ordered light pairs $c,a$ in its neighbourhood. There are at most $KND$ incidences $(a,z)$, each supporting at most $KD$ choices of $c$. Thus $\gtrsim ND$ incidences support $\gtrsim D$ choices each. Grouping these incidences by $a$ gives $\gtrsim N$ vertices $a$, each with $\gtrsim D$ such neighbours $z$. Choose a light ordered pair $z,y$ among those neighbours, then any supported $c$. This proves equation~(45.2).

\subsection{Holding the other legs fixed}
Group the paths in equation~(45.2) by $(c,z)$. Each group has at most $(KD)^2$ paths. Hence $\gtrsim N$ centres $c$ each have $\gtrsim D$ colours $z$ with $\gtrsim D^2$ choices of $(a,y)$. Call the latter colours good for $c$. Each good colour also supports $\gtrsim D$ distinct terminals $a$ with $ca$ light.

At such a centre choose an ordered light clique of $s-1$ good colours $(z,z_3,\ldots,z_s)$, in $\gtrsim D^{s-1}$ ways. Choose a supported $(a,y)$ for $z$, avoiding $y\in\{z_3,\ldots,z_s\}$, at a cost of only $O_s(D)$ discarded choices. Choose distinct terminals $a_3,\ldots,a_s$ greedily, avoiding $a,c$. This gives at least a constant times $ND^{2s-1}$ partial configurations.

\subsection{Pairing without collisions}
Group by $(c,y,(z_j,a_j)_{3\le j\le s})$. There are $O(N^2D^{2s-4})$ groups. Each entry within one group is identified by $(z,a)$. Each value in either coordinate occurs at most $L$ times, by lightness of $zy$ and $ca$, respectively. From $h$ entries greedily extract at least $h/(2L-1)$ with both coordinates distinct.

On the extracted entries, colour a pair red if the two $z$'s are heavy, blue if the two $a$'s are heavy and the pair is not red, and green otherwise. Neither red nor blue has a $Q$-clique. Both coordinate pairs have positive codegree, through $c$ and $y$. Ramsey's theorem and double counting give $\gtrsim h^2$ green pairs for $h\ge (2L-1)R_3(Q,Q,2)$. Each gives a marked star, and its ordered data recover the group and both entries. Groups below threshold lose $O(N^2D^{2s-4})$ entries, at most half the total for large $C_*$. Cauchy--Schwarz gives $W\gtrsim (ND^{2s-1})^2/(N^2D^{2s-4})=D^{2s+2}$.\qedend

\section{Turning the centre into a root}
For an ordered list $T=(u_1,\ldots,u_{s-1})$ of distinct old roots in $X$ and $b\in Y$, let $C_b(T)$ consist of all $w\in\Ns(b)\setminus T$ admitting distinct colours $v_j\ne b$ with
\[
 w-v_j-u_j \text{ a path},\qquad wu_j\text{ and } bv_j\text{ light}\qquad(1\le j<s).
\]
We use $T$ also for its underlying set. Fix one witnessing list per candidate $w$ for each $(T,b)$. Call $b$ large for $T$ if $|C_b(T)|>M$, where $M=t+L(1+ts)$.

\begin{lemma}[Change of centre]\label{lem:centre10} For every fixed pair $(T,c)$ there are at most $t$ large colours $b$ for $T$ with $c\in C_b(T)$. The bound is local to $c$.
\end{lemma}

\textit{Proof.} Suppose there are at least $t+1$. Use $c$ as a new root. Since $cu_1$ is light, fix a common neighbour $y_*$ of $c,u_1$. Reserve $t$ of the large colours $b_1,\ldots,b_t$ distinct from $y_*$. We now build an entirely new copy, with marked path $c-y_*-u_1$.

For $j=1,\ldots,t$ choose $w_j\in C_{b_j}(T)$, excluding $c$ and earlier centres. Forbid the colours $y_*,b_1,\ldots,b_t$ and all earlier witness colours on the $s-1$ old legs. There are at most $1+t+(t-1)(s-1)\le 1+ts$ forbidden colours. If a forbidden colour $v$ occurs in a witness, then $vb_j$ is light. Hence all centres it excludes lie in $\Ns(v)\cap\Ns(b_j)$, a set of size at most $L$. The union over all witness positions still costs at most $L$ for each forbidden colour. At most $t+L(1+ts)=M$ candidates are lost, so the strict cutoff leaves a choice.

Write $v_{j,i}$ for the witness from $w_j$ to $u_i$. The new roots are $c,u_1,\ldots,u_{s-1}$. The centres $w_j$ are distinct and outside this list. The $st+1$ subdivision vertices are exactly
\[
 \{y_*\}\ \cup\ \{b_j:1\le j\le t\}\ \cup\
 \{v_{j,i}:1\le j\le t,\ 1\le i<s\}.
\]
All are distinct by the exclusions above. This is $\HH$, a contradiction. The new legs need no lightness condition. The original marked edge can be discarded because the embedding is not required to be induced.\qedend

\begin{center}
\begin{tikzpicture}[x=1.22cm,y=.8cm,
dot/.style={circle,inner sep=2.6pt,minimum size=6mm,fill=accent,text=white},
leg/.style={circle,inner sep=2pt,draw=ink,minimum size=6mm},
desc/.style={font=\sffamily\footnotesize,text=muted}]
\node[dot] (c) at (0,0) {$c$};
\node[leg] (b) at (2,0) {$b_j$};
\node[dot,fill=ink] (w) at (4,0) {$w_j$};
\node[leg] (v) at (6,0) {$v_{j,1}$};
\node[dot] (u) at (8,0) {$u_1$};
\node[leg,draw=warm,text=warm] (y) at (4,1.35) {$y_*$};
\draw[thick] (c)--(b)--(w)--(v)--(u);
\draw[thick,warm] (c)--(y)--(u);
\node[desc,below=3pt of c]{New root};
\node[desc,below=3pt of w]{New centre};
\node[desc,below=3pt of u]{Old root};
\node[desc,right=3pt of y,yshift=2.3pt,text=warm]{Fixed mark};
\end{tikzpicture}
\end{center}
The top path is kept for all $j$. The lower paths are disjoint outside their two ends. Each $w_j$ also sends one path to each of $u_2,\ldots,u_{s-1}$.

\subsection{Counting the two cases}
In a counted star put $T_i=(a_j)_{j\ne i}$ in index order. The witnesses are precisely the $z_j$ with $j\ne i$. Each $ca_j$ and each $z_i z_j$ is light, so $c\in C_{z_i}(T_i)$ for every $i$.

\textbf{Some $z_i$ is large for $T_i$.} Fix $i$, $c$ and the other $s-1$ legs, in $O(ND^{2s-2})$ ways. Lemma~\ref{lem:centre10} leaves at most $t$ choices of $z_i$. There are at most $KD$ choices of $a_i$ and at most $L$ of $y$, since $a_1a_2$ is light. This costs $O(ND^{2s-1})$ over all $i$.

\textbf{All $z_i$ are small for their lists.} Fix all roots and $y$, in $O(N^{s-1}D^2)$ ways by first choosing $a_1-y-a_2$. Take a maximal collection of these stars with distinct centres and pairwise disjoint leg colours. It has size at most $t-1$. A specified centre supports at most $L^s$ stars. A specified used colour in position $i$ permits at most $M$ centres and $L^{s-1}$ choices of the other colours. Every star hits the collection in a centre or a colour, so there are at most $(t-1)(L^s+s^2ML^{s-1})$ stars per fixed choice.

Combining the two cases and equation~(45.1) gives
\[
 D^{2s+2}\lesssim ND^{2s-1}+N^{s-1}D^2.
\]
Thus $D^3\lesssim N$ or $D^{2s}\lesssim N^{s-1}$. Since $s\ge3$, both imply $D\lesssim N^{(s-1)/(2s)}$.\qedend

For $s=4$ the alternatives come from $D^{10}\lesssim ND^7+N^3D^2$. They give $D\lesssim N^{1/3}$ or $D\lesssim N^{3/8}$, so the upper bound is $O(N^{11/8})$ in the reduced graph.

\section{Why the path weight is legitimate}
\begin{proposition}[Weighted estimate]\label{prop:weighted10}
For every fixed $s\ge3,t\ge1$, the marked subdivision satisfies $\ex(n,\HH)=O_{s,t}(n^{1+s/(2s+2)})$.
\end{proposition}
We reconstruct the weighted proof used by SparseFlag, without using Lemma~\ref{lem:centre10}. Use the reduction above with $\beta=1+s/(2s+2)$. We check its lower count first. In this section $W_{\rm w}$ counts only marked stars with $P(c,y)\ge\eta D^3/N$, each of weight $1/P(c,y)$. Thus each weight is at most $R=N/(\eta D^3)$.

\subsection{Cleaning the path family}
Use $P$ from equation~(45.2), always counted \emph{before} cleaning. For each $c$, discard colours $z\in\Ns(c)$ with fewer than $\epsilon D$ choices of $a$ with $ca$ light and $az$ an edge. Each of $O(ND)$ possible $(c,z)$ loses at most $\epsilon D\cdot KD$ paths. On the surviving colours join light pairs, then repeatedly remove a colour of current light degree below $\rho D$. If $q$ colours are removed at this stage, together they span at most $q\rho D$ light pairs by the deletion order. The local Ramsey estimate gives $\gtrsim q^2$ pairs if $q\ge Q$, so $q=O(1+\rho D)$. Each removed colour costs at most $(KD)^2$ paths per centre.

Let $P'(c,y)$ count the surviving paths, requiring only their first colour $z$ to survive at $c$. Choose $\epsilon,\rho>0$ sufficiently small. The surviving total is $\gtrsim ND^3$. Now discard endpoint pairs with $P'<\eta P$ or $P<\eta D^3/N$. Their total cost is at most $\eta\sum P+\eta ND^3$. First choose $\eta>0$ small enough, then choose $C_*$ large enough that $P'\ge\eta^2D^3/N$ exceeds all fixed thresholds on retained pairs. There
\[
 \sum\frac{(P')^2}{P}\ \ge\ \eta\sum P'\ \gtrsim\ ND^3 .
\]
All sums here are restricted to retained pairs. The deletion bound concerns paths and precedes the use of weights.

\subsection{Compatibility of the two marked legs}
For fixed retained $(c,y)$, every surviving path has at least $\rho D$ surviving colours $b$ light to its first colour. Among $O(D)$ possibilities, $\gtrsim D$ choices of $b$ are compatible with $\gtrsim P'$ paths each. For each such $b$, the matching and Ramsey argument in the proof of Lemma~\ref{lem:pair10} gives $\gtrsim (P')^2$ compatible path pairs. The number of pairs with a distinguished $b$ is therefore $\gtrsim D(P')^2$. Since each pair occurs $O(D)$ times among at most $(P')^2$ pairs, $\gtrsim(P')^2$ pairs have $\gtrsim D$ common choices of $b$.

Remove $y$ from these choices and select an ordered light $(s-2)$-clique in $\gtrsim D^{s-2}$ ways, using a singleton for $s=3$. Each colour has at least $\epsilon D$ terminal choices before the exclusion of finitely many used vertices. The auxiliary $b$ is no longer counted. Thus
\[
 W_{\rm w}\gtrsim D^{2s-4}\sum(P')^2/P\gtrsim ND^{2s-1}.
\]
This verifies the claimed mass even when the path counts vary widely. The same selections with weight one give equation~(45.1), by Cauchy--Schwarz on at most $N^2$ endpoint pairs.

\subsection{A direct verification of the weighted lower bound}\label{sec:weightedmass11}
For Proposition~\ref{prop:spokes10} we need only the total weight. It can already be obtained at the pairing step of Lemma~\ref{lem:pair10}, before any use of the change of centre. Keep the original denominator $P(c,y)$. For a group $g=(c,y,(z_j,a_j)_{3\le j\le s})$ write $h_g$ for its size and $P_g=P(c,y)$. Then $h_g\le P_g$ and for each $(c,y)$ there are at most $(KD)^{2s-4}$ possible tails.

Discard groups below the fixed Ramsey threshold from the pairing step. Discard also those with $P_g<\eta D^3/N$. The latter loss is at most
\[
       N^2(KD)^{2s-4}\eta D^3/N=O_{s,t}(\eta ND^{2s-1}).
\]
Choose $\eta$ sufficiently small and then $C_*$ sufficiently large. The retained groups satisfy $\sum_g h_g\gtrsim ND^{2s-1}$. Each produces $\gtrsim h_g^2$ ordered stars of weight $1/P_g$. Since the ordered star determines its group,
\[
 W_{\rm w}\gtrsim\sum_g\frac{h_g^2}{P_g}
     \ge \frac{(\sum_g h_g)^2}{\sum_g P_g}
     \gtrsim ND^{2s-1}.
\]
The last inequality uses $\sum_gP_g\le (KD)^{2s-4}\sum_{c,y}P(c,y)\lesssim ND^{2s-1}$. This argument explains the backward reference from Chapter~\ref{ch:lp10}. The preceding cleaning argument also keeps track of the separate path families needed to read the archived calculation.

\section{Relaxed stars and the weighted second moment}
\textbf{Blocking sets.} Fix the full ordered roots and a legal mark $y$ with $a_1a_2$ light. For each $i$ allow all injective stars with the required edges and with $ca_j$ light for $j\ne i$. Drop every other lightness requirement on legs or colours, and every path threshold. A maximal packing with distinct centres and disjoint leg colours has fewer than $t$ members. Record all their leg colours. For each selected centre also record \emph{all} common neighbours with one fixed old root $a_j$, $j\ne i$. A collision at this centre forces a recorded colour even when the legs change. Take the union $B$ for all $i$. It hits every relaxed family, has size at most $B_0=s(t-1)(s+L)$, and is chosen once per full list and mark.

\textbf{Restoring a missing root.} Charge a counted star to a hit $z_i=b\in B$, allowing overcounting. Put $x=a_i$. Let $T$ record the other roots, and retain $y$ only if $i>2$. Use $C_b$ from the change-of-centre argument on the old roots alone, now with cutoff $M'>1+L(1+B_0)$. The contribution for $|C_b|\le M'$ is $O(RN^{s-1}D^2)$ by fixing all roots, $y$, the hit, then the centre and old colours.

For each fixed $T$ let $m_b=0$ for small sets. For larger sets let $m_b$ count completions. When $i\le2$, a completion is the pair $(x,y)$, including the restored mark. When $i>2$, $y$ is fixed and a completion is just $x$. Require $x\in\Ns(b)$ outside the old roots, $b\ne y$, and a legal marked path whose endpoints form a light pair. Do not constrain the centre. Every completion forces $b\in B$. Indeed, otherwise exclude $x$ as a centre, and exclude witnesses using a colour in $B\cup\{y\}$. Each forbidden colour excludes at most $L$ centres by lightness with $b$. A remaining centre gives a relaxed star avoiding $B$. This contradiction uses no weight on a relaxed star.

Each $b$ allows at most $KD$ choices for $x$ and at most $L$ for a missing $y$. For a fixed $T$ and completion the full roots and mark are now fixed. Thus all eligible $b$ belong to the same $B$, independent of $b$. Hence $\max m_b\lesssim D$ and $\sum_b m_b\lesssim H$, where $H=D^2$ for $i\le2$ (a marked path starting at one fixed endpoint) and $H=N$ otherwise. Put $S_c=\sum_{b\sim c}m_b$. Draw $Q$ colours independently from $\Ns(c)$ proportionally to $m_b$ if $S_c>0$. A repeat or a light pair is certain. The union bound and summation over $c$ give
\[
 \sum_c S_c^2\lesssim KD\sum_b m_b^2+L\Big(\sum_b m_b\Big)^2
 \lesssim D^2H+H^2\lesssim H^2.
\]
Here $D^2\lesssim N$ follows by counting light pairs in neighbourhoods as in equation~(45.2), using codegree at most $L$.

\textbf{Return to the actual stars.} Let $I(T,c)$ indicate actual large-set contributions. For each $(T,c)$, fixing $b$ and a completion leaves at most $L^{s-1}$ choices, hence there are $O(S_c)$ stars. Cauchy--Schwarz gives $W_i^2\lesssim AH^2\sum_{T,c}w_{T,c}^2$, with $A$ the number of lists $T$. For $i\le2$, $A\le N^{s-1}$, $w=RI$ and $\sum I\lesssim ND^{2s-2}$ by counting old legs. For $i>2$, $A\lesssim N^{s-2}D^2$ and $w=1/P(c,y)$ on the support of $I$, zero elsewhere. Choose one realisation per supported pair. The two retained legs allow at most $P^2$ choices, so
\[
 \sum w^2\le R\sum w\lesssim R D^{2s-6}\sum_{c,y}P(c,y)\lesssim RND^{2s-3}.
\]
Here $W_i$ is the contribution with hit at $i$ in the large-set case. Both large branches give $W_i\lesssim N^{1+s/2}D^{s-2}$. Combining with the small branch gives $ND^{2s-1}\lesssim N^s/D+N^{1+s/2}D^{s-2}$ and hence $D\lesssim N^{s/(2s+2)}$, as claimed.
For $s=4$ this reads $ND^7\lesssim N^4/D+N^3D^2$. The two alternatives give $D\lesssim N^{3/8}$ or $D\lesssim N^{2/5}$, so the original argument gives $e\lesssim N^{7/5}$.

\clearpage
\subsection{How much does the change of centre require?}
These tests concern Lemma~\ref{lem:centre10} in an arbitrary $\HH$-free bipartite graph. The lemma uses no density assumption. We retain $L,M,T$ from its statement.

\begin{proposition}[Sharpness of the local count]\label{prop:sharp11}
For $t>s\ge3$ the bound $t$ in Lemma~\ref{lem:centre10} is attained. Already for $s=t=3$ there is no uniform bound if membership $c\in C_b(T)$ is replaced by adjacency $c\sim b$, or if the condition that each $bv_j$ be light is omitted from the definition of $C_b(T)$.
\end{proposition}
\begin{proof}
On one shore $X$ take $c$, the $s-1$ vertices of $T$ and disjoint sets $W_i$ of $M+1$ further vertices each. All colours below are on $Y$. A private colour for $(w,u)$ has precisely these two neighbours and is distinct for each pair. Since the unsubdivided graph is connected and every edge becomes a path of length two, any embedding places all original vertices on one shore.

\term{Equality.} Use exactly $t$ sets and take $\Ns(b_i)=\{c\}\cup T\cup W_i$. Supply a private colour for each $(w,u)\in(\bigcup_i W_i)\times T$. Then $W_i\subset C_{b_i}(T)$. For $c$ use $s-1$ different $b_j$ with $j\ne i$. The codegrees of $c,u$ and of $b_i,b_j$ are $t$ and $s$, respectively, and the private witnesses satisfy both lightness tests. Thus $c$ is admissible for all $t$ large colours.

In $X$ the only vertices of degree at least $t$ are $c$ and $T$, so all are needed as roots. The vertex $c$ has degree exactly $t$. Its legs exhaust the colours $b_i$, leaving no colour for a mark between old roots. In $Y$ only the $t$ vertices $b_i$ have degree at least three, fewer than the $s+t$ original vertices required.

\term{Adjacency alone.} Now put $s=t=3$, take arbitrarily many sets, keep the private colours and set $\Ns(b_i)=\{c\}\cup W_i$. Each $b_i$ is large and adjacent to $c$. Yet $c$ has no common neighbour with either old root. In $X$ only $c$ and the two old roots can have degree at least four. No two of them can be marked. In $Y$ all original vertices would have to be $b_i$, whose only pairwise common neighbour is $c$.

\term{Absence of the colour test.} Keep these $b_i$, replace all private colours by $v_1,v_2$, and put $\Ns(v_j)=\{u_j,c\}\cup\bigcup_i W_i$. Each $w\in W_i\cup\{c\}$ has a unique common neighbour $v_j$ with $u_j$. The relaxed test accepts every such $w$ for $b_i$. Forbidding $v_1$ alone eliminates the entire set. In $X$ only $c$ can have degree at least four. In $Y$ at least four of the six original vertices would have to be $b_i$. In any partition of these originals into two triples at least two cross edges then have both ends of type $b_i$. Both would need $c$ as their subdivision vertex.
\end{proof}

\section{Comparisons with the literature}
Write $b_0=3/2-1/(2s)$ for the bound in Theorem~\ref{thm:centre10} and $b_1=3/2-1/(2s+2)$ for the original weighted claim. The comparison below uses the part in which the extra edge is placed, even when the other part is smaller.

\subsection{The exact same graph}
Liu, Peng and Yang [2] treat this graph in Theorem 1.3 of the third arXiv version. The journal's Theorem 3 uses a parameter $a$ and adds an edge in the part of size $a+1$. Setting $a=s-1$ gives, for $4\le s\le t$,
\[
 b_{\rm LPY}=1+\frac{(s-1)^2+1}{2(s-1)s}
   =\frac32-\frac{s-2}{2(s-1)s}.
\]
Thus $b_{\rm LPY}-b_1=1/[s(s-1)(s+1)]$ and $b_{\rm LPY}-b_0=1/[2s(s-1)]$. In particular at $s=4$ these gaps are $1/60$ and $1/24$. Theorem 1.4 in the preprint gives a bound for forbidding an entire family, including degenerate choices of subdivision vertices. Its conclusion supplies some member of the family. One cannot require it to supply the chosen nondegenerate graph.

\subsection{Coverage for small values of $t$}
Theorem 1.12 of [1] bounds the graph made from $(K_{t,s})'$ by adding one vertex adjacent to all $s$ original vertices on the marked side. Keeping just two of those adjacencies gives $\HH$. With path length two their bound is
\[
 b_{\rm old}=1+\frac{t}{2t+1}=\frac32-\frac1{4t+2}.
\]
Janzer's Theorem 4 [3] gives the same bound. Take the join of an independent set of size $s-1$ and a clique of size $t+1$ before subdividing. The clique accommodates one marked endpoint and all $t$ opposite vertices. Theorem 1.3 of [4] with $k=2$ and base $\kk$ also suffices here using the usual complete bipartite bound with smaller part $t$ when $t\le s$.

\boxnote{Thus $b_{\rm old}\le b_1$ exactly when $2t\le s$, and $b_{\rm old}\le b_0$ exactly when $2t+1\le s$. For instance, $H_{4,2}$ already has upper bound $7/5$ from [1]. The large-$t$ comparison is different.}

\subsection{Why the ordinary subdivision theorem does not settle this}
The bound for $(\kk)'$ in [1, Theorem 1.8] has exponent $b_0$. The containment $(\kk)'\subseteq\HH$ gives $\ex(n,(\kk)')\le\ex(n,\HH)$, in the direction needed for the lower bound only. The proof in [1, \S4] eventually obtains roots sharing a neighbour. However, Lemma 4.5 and Corollary 4.6 there already assume no $(\kk)'$ in order to bound an earlier packing. An $\HH$-free host can contain $(\kk)'$. The initial marked-star count and the change of centre in Lemma~\ref{lem:centre10} address this distinction.

\section{Containment tests and sources}
\subsection{Two ways a more general result could apply}
The subdivision of any bipartite graph has only cycles of length divisible by four. Our graph has a six-cycle. This rules out direct containment in the one-subdivisions of bipartite graphs in [5, Corollary 4.5], even when the required neighbourhood hypergraph is partite.

There is also an obstruction for powers of balanced rooted trees. Let a tree $T$ have independent roots $R$, with $\rho=e(T)/|V(T)\setminus R|$. Suppose every nonempty set $U$ of nonroots meets at least $\rho|U|$ edges. Glue copies along $R$ with no further overlaps. If this power contains $\HH$ and $t\ge2$, then
\[
             2-1/\rho\ \ge\ 1+t/(2t+1).
\]
Indeed, suppose $\rho<2$, since otherwise the conclusion is immediate. For any set $U$ of nonroots, the edges with both ends in $U\cup R$ number at most $\rho|U|$. This follows by subtracting the balance inequality for the complementary nonroots from $e(T)$, and also holds for an empty complement. Taking $|U|=1$ shows that a nonroot cannot have two root neighbours. Thus roots have mutual distance at least three. A cycle in the power must pass through at least two distinct roots, because a single copy is a tree and changing copies is possible only at roots. Each six-cycle therefore contains exactly two opposite roots.

Write the $t$ six-cycles as $a_1\,y\,a_2\,z_{2j}\,b_j\,z_{1j}\,a_1$. If $a_1$ were a root, then every $z_{2j}$ would be a root, impossible since they share $a_2$. Likewise $a_2$ is not a root. The opposite roots must be $y$ and $b_j$ for each $j$. The connected set $U=\{a_1,z_{11},\ldots,z_{1t}\}$ of nonroots lies in one copy. Its union with $R$ spans $a_1y$ and the $2t$ edges on the paths $a_1-z_{1j}-b_j$. Thus $\rho(t+1)\ge 2t+1$, as required. This rules out a direct deduction at the predicted tree-power exponent when $2t+1>s$.

\subsection{References and theorem locators}
{\small\setlength{\parskip}{3pt}
[1] D. Conlon, O. Janzer and J. Lee. \emph{More on the extremal number of subdivisions}. \arxiv{1903.10631v2}, Theorems 1.8, 1.12, Corollary 1.9 and \S4.

[2] X.-C. Liu, D. Peng and X. Yang. \emph{Turán numbers of subdivisions of multipartite graphs}. Discuss. Math. Graph Theory 46 (2026), 727--749. \href{https://doi.org/10.7151/dmgt.2631}{DOI 10.7151/dmgt.2631}. \arxiv{2112.13119v3}.

[3] O. Janzer. \emph{Improved bounds for the extremal number of subdivisions}. \arxiv{1809.00468}, Theorems 3--4 and discussion of $C_6$.

[4] D. Conlon, O. Janzer, T. Jiang, J. Kim, J. Lee, H. Liu, S. Longbrake and L. Yepremyan. \emph{A proof of the rational exponents conjecture}. \arxiv{2610.18713v1}, Theorem 1.3.

[5] T. Jiang, S. Longbrake and L. Yepremyan. \emph{Rational exponents near $3/2$}. \arxiv{2607.19607v1}, Corollary 4.5.\par}
\endgroup
\clearpage\section{What the machine checks}
The marked pair is ordered first. Choosing an orientation and a vertex cover of size $s$ in the suppressed graph is enough when the only possible internal edge of the cover is this pair. Map the remaining $t$ original vertices to different centres, and the degree-two vertices to the corresponding subdivision slots. Extra edges of the host are harmless. A duplicated subdivided edge would need two slots, so the injectivity check is essential.

At $s=4$ the weighted certificate yields $7/5$ and the centre argument gives $11/8$. At $s=3$ the \emph{released} certificate already gives $11/8$ on \code{F11}. The two occurrences of $11/8$ have different meanings. No registered bound changes here.

\subsection{Reading the witness for F11}
The five rows of the input matrix are
\[
    \mathtt{0011100/0001011/0110010/1100000/1000101}.
\]
Use labels $0,\ldots,4$ on the row shore and $5,\ldots,11$ on the column shore. Suppress the seven degree-two columns, retaining their labels on the corresponding paths. Take $0,1,3$ as roots. Column $8$ is the mark on $0,1$. Read the other columns in root order at the two centres.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 vertex/.style={circle,minimum size=6mm,inner sep=.5pt,text=white,fill=ink,font=\small\sffamily},
 colour/.style={vertex,fill=accent},
 edge/.style={line width=.85pt,draw=muted}]
\foreach \x/\root/\hi/\lo in {-3/0/7/9,0/1/10/11,3/3/6/5}{
 \draw[edge] (0,2.25)--(\x,0)--(0,-2.25);
 \node[colour] at (.5*\x,1.125) {\hi};
 \node[colour] at (.5*\x,-1.125) {\lo};
}
\draw[line width=1pt,warm](-3,0)--(0,0);
\node[vertex,fill=warm] at (-1.5,0) {8};
\foreach \x/\root in {-3/0,0/1,3/3}{\node[vertex] at (\x,0) {\root};}
\node[vertex] at (0,2.25) {2};
\node[vertex] at (0,-2.25) {4};
\node[anchor=west,text=muted,font=\sffamily\small] at (3.7,1.8) {Centre 2\quad $7,10,6$};
\node[anchor=west,text=warm,font=\sffamily\small] at (3.7,0) {Mark\quad $0$--$8$--$1$};
\node[anchor=west,text=muted,font=\sffamily\small] at (3.7,-1.8) {Centre 4\quad $9,11,5$};
\end{tikzpicture}
\end{center}

The middle row stays fixed. The upper and lower triples of colours are disjoint and avoid the mark. All fourteen edges of the matrix appear in the drawing. Thus this particular input is the whole $H_{3,2}$. Its order-eight flag keeps three roots and a mark and draws four new labels at a time.

For a concrete illustration of Lemma~\ref{lem:centre10}, take the upper star, omit root $3$ and keep $T=(0,1)$. Turning centre $2$ into a root allows the path $2$--$7$--$0$ to become the new mark. In the proof we would then need two \emph{new} centres from large sets. The drawing identifies the roles only. It does not assert the existence of large sets in this twelve-vertex graph.

\par\smallskip
% End chapters/marked10.tex
% Begin chapters/register10.tex
\chapter{Proof register and review boundary}\label{ch:register10}
\section{Which assertion was checked?}
This chapter records the A2 review. For the revised A3 review see page~\pageref{sec:register21}. Three questions matter. Does the stored proof replay on this matrix? Do the cited lemmas prove the claimed inequality under precisely the checked conditions? Has a review policy admitted the proof? The first can be answered by a finite computation. The second requires reading the arguments. The third is fixed by the release.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Stored cohort & Reviewed & Research & External & All\\
\midrule
History at order 14 & 1,464&86&25&1,575\\
Blind 44 &58&3&11&72\\
Blind 45 &54&4&14&72\\
Blind 46 &52&5&15&72\\
Blind 47 &49&21&2&72\\
Reused inputs after round 46 &0&5&0&5\\
\midrule
Records &1,677&124&67&1,868\\
\bottomrule
\end{tabular}
\end{center}

The unit is a stored result, identified by cohort and key. The five reused matrices appear in two contexts. Each blind row concerns the original full-solver column of that release. We have drawn no new sample. Historical screening retained older proofs when no stronger proof was stored. The replay therefore selects a stored certificate attaining the listed power, possibly in an earlier schema. It gives no timing comparison.

\term{Reading the index.} In the A2 index, \code{upper} denotes the selected power and \code{reviewed\_upper} the retained policy bound. An empty reviewed equality cell carries no equality assertion. The field \code{source} is relative to the extracted release. The selector chooses a JSON member or the keyed proof in an archive stream. The two digests bind the original file bytes and the parsed certificate separately. The original locator is retained. Its page numbers refer to the original review. Chapter~\ref{ch:cases21} adds the blind rounds. Nested proof steps require their own checks.

\term{How to use the printed lists.} The next three lists cover the 111 historical rows whose selected power is strictly below their reviewed fallback. Literature wins, joint updates and other research wins are disjoint here. A winning projection can conceal another witness with the same value.
% Begin chapters/rows10.tex
\clearpage\section{External winners in the historical set}
For each contraction the cycle cost has already been included. The pair $(b,p)$ means $O(N^b(\log N)^p)$, with the external result as a premise. A zero in the last column denotes a constant-factor bound. The reviewed column gives an exponent only. Source numbers and parameter restrictions appear in Chapter~\ref{ch:hosts10}.
\begin{center}\small\renewcommand{\arraystretch}{1.09}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llllr@{}}\toprule
Key & Host & Reviewed & $b$ & $p$\\
\midrule
R11-C10 & Blow/7 & $5/3$ & $13/8$ & $7/4$\\
R07-B01 & Blow/8 & $5/3$ & $29/18$ & $16/9$\\
R10-A09 & Blow/8 & $5/3$ & $29/18$ & $16/9$\\
R12-C03 & Blow/8 & $5/3$ & $29/18$ & $16/9$\\
R13-C09 & Blow/8 & $5/3$ & $29/18$ & $16/9$\\
R09-C01 & Grid & $5/3$ & $3/2$ & $0$\\
R05-C01 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R06-C01 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R07-B09 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R07-C06 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R08-C07 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R10-A01 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R11-A02 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R11-C01 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R12-A01 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R13-C08 & H/5/6 & $3/2$ & $4/3$ & $0$\\
R08-A07 & H/5/8 & $3/2$ & $4/3$ & $0$\\
R12-C01 & H/5/8 & $8/5$ & $4/3$ & $0$\\
R07-A06 & JS/5 & $9/5$ & $113/64$ & $0$\\
R07-B06 & P/6/4 & $5/3$ & $3/2$ & $0$\\
R07-A05 & P/6/5 & $5/3$ & $3/2$ & $0$\\
R10-C02 & P/7/4 & $5/3$ & $3/2$ & $0$\\
R13-C02 & P/7/4 & $5/3$ & $3/2$ & $0$\\
R10-A08 & Prism/8 & $5/3$ & $3/2$ & $0$\\
R14-A04 & ThetaBlow/5 & $7/4$ & $5/3$ & $0$\\
\bottomrule\end{tabular*}\end{center}
The key is an archive label. For instance, the path in \code{R07-B09} is
$15,25,13,17,10,24,5,23$ in the original zero-based ordering. The labels of its interior disappear. The image table still uses the original surviving labels. Renumbering them before looking up the image would change the test.
\clearpage\section{Joint updates in the historical set}
The two halves of the list read downwards. Each entry gives the input, the inherited reviewed exponent, the joint exponent and the number of updates. Every row refers to Theorems~\ref{thm:reflect10} and~\ref{thm:block10}. For the exact labels, parent indices and the terminal dual, look up the key in the joint register.
\begin{center}\small\renewcommand{\arraystretch}{1.09}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccrclccr@{}}\toprule
Key & Rev. & Joint & $u$ &  & Key & Rev. & Joint & $u$\\
\midrule
R03-C07 & $5/3$ & $13/8$ & 3 & \quad & R09-A02 & $5/3$ & $13/8$ & 9\\
R03-R03 & $253/152$ & $13/8$ & 4 & \quad & R09-A03 & $13/10$ & $5/4$ & 8\\
R03-R04 & $253/152$ & $13/8$ & 3 & \quad & R09-R02 & $5/3$ & $13/8$ & 6\\
R03-R05 & $253/152$ & $13/8$ & 4 & \quad & R09-R04 & $7/4$ & $26/15$ & 4\\
R03-R06 & $253/152$ & $13/8$ & 3 & \quad & R09-R05 & $7/4$ & $26/15$ & 3\\
R04-R02 & $253/152$ & $13/8$ & 3 & \quad & R09-R06 & $7/4$ & $26/15$ & 3\\
R04-R03 & $253/152$ & $13/8$ & 4 & \quad & R10-B04 & $7/5$ & $5/4$ & 6\\
R04-R04 & $253/152$ & $13/8$ & 5 & \quad & R10-R01 & $5/3$ & $13/8$ & 5\\
R05-B04 & $4/3$ & $5/4$ & 6 & \quad & R10-R03 & $5/3$ & $13/8$ & 5\\
R05-B10 & $7/4$ & $26/15$ & 6 & \quad & R10-R04 & $7/4$ & $26/15$ & 3\\
R05-C05 & $5/4$ & $6/5$ & 4 & \quad & R10-R06 & $7/4$ & $26/15$ & 4\\
R05-R02 & $24457/13987$ & $26/15$ & 3 & \quad & R10-R07 & $5/3$ & $13/8$ & 8\\
R05-R04 & $24457/13987$ & $26/15$ & 2 & \quad & R11-B02 & $13/11$ & $7/6$ & 8\\
R05-R07 & $5/3$ & $13/8$ & 9 & \quad & R11-R01 & $5/3$ & $13/8$ & 5\\
R05-R08 & $5/3$ & $13/8$ & 5 & \quad & R11-R03 & $5/3$ & $13/8$ & 5\\
R05-R09 & $7/4$ & $26/15$ & 4 & \quad & R11-R04 & $7/4$ & $26/15$ & 3\\
R05-R10 & $7/4$ & $26/15$ & 4 & \quad & R11-R05 & $7/4$ & $26/15$ & 4\\
R05-R12 & $7/4$ & $26/15$ & 4 & \quad & R11-R06 & $7/4$ & $26/15$ & 4\\
R06-C05 & $9/5$ & $43/24$ & 7 & \quad & R12-A05 & $6/5$ & $7/6$ & 5\\
R06-R01 & $5/3$ & $13/8$ & 4 & \quad & R12-B01 & $6/5$ & $7/6$ & 7\\
R06-R02 & $5/3$ & $13/8$ & 6 & \quad & R12-R01 & $5/3$ & $13/8$ & 5\\
R06-R04 & $7/4$ & $26/15$ & 3 & \quad & R12-R02 & $5/3$ & $13/8$ & 5\\
R06-R05 & $7/4$ & $26/15$ & 4 & \quad & R12-R03 & $5/3$ & $13/8$ & 4\\
R06-R08 & $5/3$ & $13/8$ & 7 & \quad & R12-R04 & $7/4$ & $26/15$ & 3\\
R07-C02 & $4/3$ & $6/5$ & 7 & \quad & R12-R05 & $7/4$ & $26/15$ & 3\\
R07-R01 & $5/3$ & $13/8$ & 4 & \quad & R13-C06 & $9/5$ & $43/24$ & 7\\
R07-R02 & $5/3$ & $13/8$ & 5 & \quad & R13-R02 & $5/3$ & $13/8$ & 5\\
R07-R03 & $5/3$ & $13/8$ & 5 & \quad & R13-R04 & $7/4$ & $26/15$ & 3\\
R07-R06 & $7/4$ & $26/15$ & 3 & \quad & R13-R12 & $7/4$ & $26/15$ & 6\\
R08-A05 & $6/5$ & $7/6$ & 5 & \quad & R14-B03 & $5/4$ & $6/5$ & 6\\
R08-B03 & $11/9$ & $6/5$ & 6 & \quad & R14-B06 & $9/7$ & $5/4$ & 6\\
R08-R01 & $5/3$ & $13/8$ & 4 & \quad & R14-R02 & $5/3$ & $13/8$ & 4\\
R08-R03 & $5/3$ & $13/8$ & 4 & \quad & R14-R03 & $5/3$ & $13/8$ & 4\\
R08-R04 & $7/4$ & $26/15$ & 3 & \quad & R14-R05 & $7/4$ & $26/15$ & 3\\
R08-R05 & $7/4$ & $26/15$ & 3 & \quad &  &  &  & \\
\bottomrule\end{tabular*}\end{center}
\clearpage\section{Other research winners in the historical set}
The remaining seventeen records are indexed below. The route indicates where to begin reading the argument. Every nested child and the hypotheses of the final step must still be inspected.
\begin{center}\small\renewcommand{\arraystretch}{1.09}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llccl@{}}\toprule
Key & Route & Reviewed & Research & Chapter\\
\midrule
R06-C06 & batch & $5/3$ & $3/2$ & 28,47\\
R08-A04 & batch & $8/5$ & $3/2$ & 28,47\\
R08-C04 & batch & $5/3$ & $3/2$ & 28,47\\
R12-C02 & batch & $5/3$ & $3/2$ & 28,47\\
R13-A04 & batch & $5/3$ & $3/2$ & 28,47\\
R14-A10 & batch & $27/16$ & $5/3$ & 28,47\\
F11 & marked, 3 roots & $7/5$ & $11/8$ & 45\\
R08-B09 & closure6 & $3/2$ & $4/3$ & 35,40,47\\
R11-B10 & closure8 & $11/8$ & $4/3$ & 35,40,47\\
R10-B06 & spokes & $10/7$ & $7/5$ & 34,39,47\\
R11-A05 & residual & $7/4$ & $5/3$ & 5,29,34,47\\
R13-A09 & edge-lift & $5/3$ & $8/5$ & 5,35,36,47\\
R13-B03 & spokes & $10/7$ & $7/5$ & 39,47\\
R05-C06 & marginal & $5/3$ & $3/2$ & 29,47\\
R06-C02 & marginal & $5/3$ & $3/2$ & 29,47\\
R07-C01 & marginal & $5/3$ & $3/2$ & 29,47\\
R11-C02 & marginal & $5/3$ & $3/2$ & 29,47\\
\bottomrule\end{tabular*}\end{center}
\subsection{The other fourteen marked-star certificates}
Each input here has four roots. The released weighted exponent is $7/5$, the unweighted exponent $17/12$, and the reviewed fallback $10/7$. The first group reuses inputs from the preceding blind set after disclosure. It must be kept separate from the nine new blind examples.
\begin{center}\small\renewcommand{\arraystretch}{1.09}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcl@{}}\toprule
Cohort & $t$ & Keys\\
\midrule
After round 46 & 5 & J044, J048, J052, J061\\
After round 46 & 6 & J054\\
Round 47 & 5 & K004, K011, K014, K022, K066\\
Round 47 & 6 & K038, K041, K051\\
Round 47 & 7 & K058\\
\bottomrule\end{tabular*}\end{center}
For \code{F11}, $s=3$ and $t=2$. The unweighted and weighted calculations give $7/5$ and $11/8$. The candidate Theorem~\ref{thm:centre10} would instead give $4/3$. The printed and electronic registers always retain the released values.
% End chapters/rows10.tex

\clearpage
\section{Review notes for the next reader}
\term{External transfers.} For all 67 selected external records an independent reconstruction checks the injection and the parameters. There are 14 path reductions and 21 records with a positive logarithmic loss. Sixty negative tests exercise the checks. This validates the reductions conditional on the quoted results. It does not establish priority or the best available bound.

\term{Joint updates.} For the 69 historical witnesses the independent script checks 325 updates with 805 new labels. It rejects 123 altered inputs. Every one of these schedules uses equal shore sizes in its template and permits one common mirror per update. The general statements in Chapters~\ref{ch:block10}--\ref{ch:arcs10} require the separately supplied arguments. The historical sample does not test every case of those statements.

\term{Marked stars.} The 15 displayed certificates each carry an unweighted and a weighted plan, each with six branches. The script reconstructs their rows and tests primal feasibility, nonnegative multipliers and cancellation in all 180 systems. Ninety negative controls change an image, a branch list, a dual coefficient, a row, a slot or a price. The verifier uses part of the post-disclosure diagnostic and adds separate checks. It should not be counted as two independent implementations. In particular the six branches do not supply a certificate for the new Theorem~\ref{thm:centre10}.

\term{Individual reviews.} Chapter~\ref{ch:cases16} completes the sixteen historical case studies. The ten direct winners and six combined proofs all give constant-factor upper bounds. Ten have matching lower bounds in this audit. None of these reviews changes A2.

\section{Reproduction}
To check a registered result, match the ordered matrix and the certificate digest before comparing the bounds. The finite checks include the tables, joint witnesses, inclusions and marked systems. Complete replay of the historical decisions requires the corresponding archived verifier. No discovery search is needed.

The recorded counterexamples and negative controls identify which hypotheses each check tests. The dependency list keeps the weighted count separate from the proposed change of centre. It also distinguishes sharing a trace from using a projected exponent.

\clearpage
\section{What would the change of centre imply?}\label{sec:impact11}
Take the fifteen marked-star records, five spoke records and ten \code{Plus} inclusions. For each the archive gives an injection of the current target into $H_{s,t}$. Only the last column below assumes Theorem~\ref{thm:centre10}.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Evidence & $s$ & Records & Stored & Conditional\\\midrule
Marked star, \code{F11} &3&1&$11/8$&$4/3$\\
Marked stars &4&14&$7/5$&$11/8$\\
Spokes &4&5&$7/5$&$11/8$\\
External \code{Plus} &4&10&$17/12$&$11/8$\\\bottomrule
\end{tabular*}
\end{center}

\term{Reconstructing the injections.} Label the roots $0,\ldots,s-1$, mark the pair $0,1$ with label $s$, and put centre $j$ at $j(s+1)$ for $1\le j\le t$. Its internal vertex on the way to root $i$ is $j(s+1)+1+i$. In the first two rows check the stored images directly. For the last row first translate the external numbering. Check the map on the entire current vertex set, testing injectivity and every required edge.

For \code{R10-B06}, \code{R13-B03}, \code{B028}, \code{K009} and \code{K025}, suppress the degree-two shore. Check that the resulting edges are distinct, that every edge meets the four roots and that at most one edge is internal to the roots. Place that edge, if present, at the marked pair. Each remaining nonroot has its own centre, and the suppressed vertices occupy different slots. For \code{R10-B06} first shorten a five-edge path. Restoring it costs $O(N^{4/3})$ by Lemma~\ref{lem:ear10} and does not change $11/8$.

\term{Counting inputs.} Five ordered matrices occur twice, first in round 46 and then after disclosure. The thirty rows give twenty-five distinct ordered matrices, without taking a quotient by graph isomorphism. For \code{F11} the input is all of $H_{3,2}$, so the six-cycle lower bound matches the proposed power. For the other twenty-four matrices the inclusions transfer upper bounds only. A lower bound for a larger forbidden graph does not transfer in this direction.

This calculation concerns the three selected routes. It makes no assertion that these are the only possible inclusions or that the resulting powers improve every published estimate.
% End chapters/register10.tex
\partline{XIII\enspace Case reviews}
% Begin chapters/cases16.tex
\chapter{Sixteen historical proofs}\label{ch:cases16}
Each archive key identifies an ordered matrix. We prove the selected upper bound directly, without assuming the previously registered bound or an external reference value. Write $F_k$ for the matrix at key $k$ in the historical cohort. In the table $O$ and $\Theta$ refer to the power $n^b$ for ordinary, non-induced copies.

\begin{theorem}[The sixteen historical bounds]\label{thm:cases16}
For the sixteen graphs below, $\ex(n,F_k)=O_k(n^b)$ with the displayed power. For the ten rows marked $\Theta$, there is also a positive constant lower bound times $n^b$ for all sufficiently large $n$.
\end{theorem}

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrllcr@{}}
\toprule
Key & Shores & Edges & Proof & $b$ & Order & Page\\
\midrule
% Begin chapters/summary16.tex
R06-C06 & $13\times 13$ & 44 & Batch 2 & $3/2$ & $\Theta$ & \pageref{batch:R06-C06}\\
R08-A04 & $13\times 13$ & 32 & Batch 2 & $3/2$ & $\Theta$ & \pageref{batch:R08-A04}\\
R08-C04 & $15\times 15$ & 43 & Batch 2 & $3/2$ & $\Theta$ & \pageref{batch:R08-C04}\\
R12-C02 & $12\times 15$ & 39 & Batch 2 & $3/2$ & $\Theta$ & \pageref{batch:R12-C02}\\
R13-A04 & $15\times 14$ & 48 & Batch 2 & $3/2$ & $\Theta$ & \pageref{batch:R13-A04}\\
R14-A10 & $11\times 11$ & 46 & Batch 3 & $5/3$ & $O$ & \pageref{batch:R14-A10}\\
R05-C06 & $8\times 12$ & 29 & Cycle 8 & $3/2$ & $\Theta$ & \pageref{marg:R05-C06}\\
R06-C02 & $15\times 15$ & 44 & Cycle 10 & $3/2$ & $\Theta$ & \pageref{marg:R06-C02}\\
R07-C01 & $15\times 15$ & 42 & Cycle 10 & $3/2$ & $\Theta$ & \pageref{marg:R07-C01}\\
R11-C02 & $12\times 10$ & 31 & Cycle 10 & $3/2$ & $\Theta$ & \pageref{marg:R11-C02}\\
R11-A05 & $14\times 14$ & 47 & Residual & $5/3$ & $O$ & \pageref{marg:R11-A05}\\
R10-B06 & $19\times 11$ & 39 & Spokes & $7/5$ & $O$ & \pageref{sec:r10b06}\\
R13-B03 & $17\times 9$ & 34 & Spokes & $7/5$ & $O$ & \pageref{sec:r13b03}\\
R13-A09 & $14\times 14$ & 47 & Edge link & $8/5$ & $O$ & \pageref{sec:lift16}\\
R08-B09 & $10\times 10$ & 24 & Closure 6 & $4/3$ & $\Theta$ & \pageref{sec:inverse16r08}\\
R11-B10 & $13\times 16$ & 33 & Closure 8 & $4/3$ & $O$ & \pageref{sec:inverse16r11}\\
% End chapters/summary16.tex
\bottomrule
\end{tabular*}\end{center}

\noindent\textit{Proof.} Sections~\ref{sec:batch16}--\ref{sec:audit-inverse16} give all upper estimates, including their constants up to factors depending only on the input. In the nine cases with $b=3/2$ a four-cycle occurs in the input itself. For \code{R08-B09}, using row labels first and starting at zero, the cycle
\[
                        0,\ 18,\ 4,\ 10,\ 8,\ 13,\ 0
\]
has six distinct vertices. In each case $C\subseteq F_k$ implies $\ex(n,F_k)\ge\ex(n,C)$. The constructions of Theorem~\ref{thm:lower10} give the stated lower bounds. The remaining six claims are upper bounds only.\hfill\qedsymbol

\clearpage
% Begin chapters/batch16.tex
\section{Six batch extensions}\label{sec:batch16}

For each matrix the selected proof starts with a complete $r$ by $r$ rectangle and introduces every other label once. The union $H$ has the same vertex set as the target $F$. We check that the identity map carries $F$ into $H$. Extra edges matter twice. They can support later choices, but cannot supply a lower-bound witness in $F$.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccrrrrrr@{}}
\toprule
Key & $a\times b$ & $r$ & $e(F)$ & $e(H)$ & Steps & $J$ & $A$ & $B$\\
\midrule
R06-C06 & $13\times13$ & 2 & 44 & 48 & 16 & 16 & 78 & 78\\
R08-A04 & $13\times13$ & 2 & 32 & 48 & 21 & 17 & 78 & 78\\
R08-C04 & $15\times15$ & 2 & 43 & 56 & 22 & 18 & 105 & 105\\
R12-C02 & $12\times15$ & 2 & 39 & 50 & 22 & 18 & 66 & 105\\
R13-A04 & $15\times14$ & 2 & 48 & 54 & 19 & 19 & 105 & 91\\
R14-A10 & $11\times11$ & 3 & 46 & 57 & 12 & 12 & 55 & 55\\
\bottomrule
\end{tabular*}
\end{center}

\term{The common argument.}
We recheck the part of Theorem~\ref{sf42:count} needed for these six schedules. Fix a bipartite host with $e>0$ edges and at most $n$ vertices per shore. Put $W=\HomS(K_{r,r},G)$, $L=\HomS(K_{r-1,r},G)$ and $R=\HomS(K_{r,r-1},G)$. Select a uniform seed homomorphism. Expose fresh labels one at a time by uniform draws with replacement from the common neighbourhood of their pins.

If a new $r$ by $r$ rectangle uses the latest row, its column set is the set of pins. Extend its previously drawn rows to $r$ old rows adjacent to all the pins. This extension depends only on labels. By induction their rectangle has uniform law. Given the ordered pin images $y$, its row images are independent uniform choices from a fibre of size $d(y)$. The next draw uses fresh randomness and this same conditional law. This proves the invariant for every rectangle, also after exchanging shores. Old \emph{labels} must be distinct. Their host images need not be.

For a new row, conditional on the past, hitting a given earlier row has probability at most $1/d(y)$. Averaging against $d(y)^r/W$ gives $L/W$ since $r\ge2$. The seed gives the same estimate by identifying two rows. The column bound is $R/W$. A batch of size $h$ on a shore with $u$ older labels contributes $uh+\binom h2$ comparisons. Including the seed gives $A=\binom a2$ and $B=\binom b2$. There is no conditioning on previous success. With $k=1$ no weak pin loss occurs even for repeated pin sets, whose distinct count is $J$.

If $F$ is absent, every map collides. Thus
\[
 n^{2r}(e/n^2)^{r^2}\le W\le AL+BR\le (A+B)n W^{1-1/r}.
\]
The first step is convexity applied to $d(y)$ and then to the degrees. The last is Hölder on each shore. Hence $e\le(A+B)^{1/r}n^{2-1/r}$. A cut costs at most a factor of two. Both choices of the larger deletion count give this same estimate, using the multipliers $(1/r^2,1/r,1/r^2)$ of Chapter~\ref{sf42:batch} and retaining the factor $(A+B)^{1/r}$.

\clearpage
\subsection{How to read the schedules}
All indices below start at one. A seed $I\times J_0$ joins the indicated rows and columns. An entry $X_I(J_0)$ adds rows $I$ at columns $J_0$. An entry $Y_I(J_0)$ adds columns $I$ at rows $J_0$. Read each line left to right. The four numbers after $C_4$ give two rows followed by two columns \emph{of the input}. In the lists of extra edges, $i\!:\!j,k$ means delete the two incidences $(i,j)$ and $(i,k)$ from the finished $H$ to recover $F$. In particular, an extra edge remains available to subsequent steps.

\subsection{R06-C06}\label{batch:R06-C06}
\noindent Seed\quad $8,12\ \times\ 5,10,\qquad C_4\quad 1,7,5,9$.
\begin{center}\small\setlength{\tabcolsep}{1.5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
{\scriptsize\color{muted}1}\enspace $X_{1,6,7,9}(5,10)$ & {\scriptsize\color{muted}2}\enspace $Y_{1,6,11,13}(8,12)$ & {\scriptsize\color{muted}3}\enspace $X_{2}(1,6)$ & {\scriptsize\color{muted}4}\enspace $X_{3}(10,13)$\\
{\scriptsize\color{muted}5}\enspace $X_{4}(1,13)$ & {\scriptsize\color{muted}6}\enspace $X_{5}(1,11)$ & {\scriptsize\color{muted}7}\enspace $X_{10}(5,6)$ & {\scriptsize\color{muted}8}\enspace $X_{11}(11,13)$\\
{\scriptsize\color{muted}9}\enspace $X_{13}(6,11)$ & {\scriptsize\color{muted}10}\enspace $Y_{2}(6,8)$ & {\scriptsize\color{muted}11}\enspace $Y_{3}(1,6)$ & {\scriptsize\color{muted}12}\enspace $Y_{4}(7,9)$\\
{\scriptsize\color{muted}13}\enspace $Y_{7}(1,9)$ & {\scriptsize\color{muted}14}\enspace $Y_{8}(7,12)$ & {\scriptsize\color{muted}15}\enspace $Y_{9}(1,7)$ & {\scriptsize\color{muted}16}\enspace $Y_{12}(6,9)$\\
\bottomrule\end{tabular*}\end{center}
\noindent Extra edges\quad $1\!:\!10$, $6\!:\!5$, $8\!:\!1$, $12\!:\!6$.

The first two steps enlarge opposite shores of the seed. Every later pin pair lies in one enlarged shore and has the two opposite seed labels as witnesses. For instance step 12 uses rows 7 and 9 with common columns 5 and 10. The two four-label batches each incur $2\cdot4+6=14$ comparisons on their respective shores. The square gives the lower bound, and the upper estimate uses $A+B=156$.

\subsection{R08-A04}\label{batch:R08-A04}
\noindent Seed\quad $1,12\ \times\ 6,8,\qquad C_4\quad 5,12,6,11$.
\begin{center}\small\setlength{\tabcolsep}{1.5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
{\scriptsize\color{muted}1}\enspace $Y_{13}(1,12)$ & {\scriptsize\color{muted}2}\enspace $X_{3}(6,8)$ & {\scriptsize\color{muted}3}\enspace $Y_{11,12}(3,12)$ & {\scriptsize\color{muted}4}\enspace $X_{5}(6,11)$\\
{\scriptsize\color{muted}5}\enspace $X_{7}(6,13)$ & {\scriptsize\color{muted}6}\enspace $Y_{10}(1,7)$ & {\scriptsize\color{muted}7}\enspace $Y_{9}(1,12)$ & {\scriptsize\color{muted}8}\enspace $Y_{7}(3,12)$\\
{\scriptsize\color{muted}9}\enspace $Y_{5}(1,3)$ & {\scriptsize\color{muted}10}\enspace $Y_{4}(3,5)$ & {\scriptsize\color{muted}11}\enspace $Y_{3}(1,12)$ & {\scriptsize\color{muted}12}\enspace $Y_{2}(1,3)$\\
{\scriptsize\color{muted}13}\enspace $X_{10}(7,8)$ & {\scriptsize\color{muted}14}\enspace $Y_{1}(3,10)$ & {\scriptsize\color{muted}15}\enspace $X_{13}(1,7)$ & {\scriptsize\color{muted}16}\enspace $X_{11}(8,13)$\\
{\scriptsize\color{muted}17}\enspace $X_{9}(3,9)$ & {\scriptsize\color{muted}18}\enspace $X_{8}(3,8)$ & {\scriptsize\color{muted}19}\enspace $X_{6}(7,12)$ & {\scriptsize\color{muted}20}\enspace $X_{4}(2,5)$\\
{\scriptsize\color{muted}21}\enspace $X_{2}(11,12)$\\
\bottomrule\end{tabular*}\end{center}
\noindent Extra edges\quad $1\!:\!2,3,6,8,13$, $3\!:\!1,5,6,7,8,11$, $12\!:\!3,7,8,9,12$.

The seed need not be a square of the input. Here even $(1,6)$ is an extra edge. Step 7 reuses the pins of step 1, and step 11 uses them again. At step 11 the old columns common to rows 1 and 12 are 6, 8, 9 and 13. Step 13 can then use columns 7 and 8 because rows 3 and 12 are common to both. Repeated pins explain the difference between 21 steps and 17 distinct sets. The upper estimate again uses 156.

\clearpage
\subsection{R08-C04}\label{batch:R08-C04}
\noindent Seed\quad $1,7\ \times\ 6,8,\qquad C_4\quad 1,3,1,6$.
\begin{center}\small\setlength{\tabcolsep}{1.5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
{\scriptsize\color{muted}1}\enspace $Y_{9,10}(1,7)$ & {\scriptsize\color{muted}2}\enspace $X_{6}(9,10)$ & {\scriptsize\color{muted}3}\enspace $X_{5}(9,10)$ & {\scriptsize\color{muted}4}\enspace $Y_{3,7,11}(5,6)$\\
{\scriptsize\color{muted}5}\enspace $X_{11}(8,10)$ & {\scriptsize\color{muted}6}\enspace $X_{10}(8,10)$ & {\scriptsize\color{muted}7}\enspace $Y_{2,4}(10,11)$ & {\scriptsize\color{muted}8}\enspace $X_{12}(3,11)$\\
{\scriptsize\color{muted}9}\enspace $X_{2}(7,11)$ & {\scriptsize\color{muted}10}\enspace $X_{3}(6,10)$ & {\scriptsize\color{muted}11}\enspace $X_{13}(2,4)$ & {\scriptsize\color{muted}12}\enspace $Y_{15}(6,12)$\\
{\scriptsize\color{muted}13}\enspace $Y_{13}(10,13)$ & {\scriptsize\color{muted}14}\enspace $X_{9}(2,13)$ & {\scriptsize\color{muted}15}\enspace $Y_{14}(9,10)$ & {\scriptsize\color{muted}16}\enspace $Y_{12}(9,10)$\\
{\scriptsize\color{muted}17}\enspace $Y_{5}(2,6)$ & {\scriptsize\color{muted}18}\enspace $Y_{1}(1,3)$ & {\scriptsize\color{muted}19}\enspace $X_{15}(13,14)$ & {\scriptsize\color{muted}20}\enspace $X_{14}(6,9)$\\
{\scriptsize\color{muted}21}\enspace $X_{8}(8,9)$ & {\scriptsize\color{muted}22}\enspace $X_{4}(3,11)$\\
\bottomrule\end{tabular*}\end{center}
\noindent Extra edges\quad $1\!:\!9,10$, $5\!:\!10,11$, $6\!:\!3,9,11$, $7\!:\!6$, $9\!:\!2$, $10\!:\!10,13,14$, $11\!:\!8$.

Step 8 adds row 12 at columns 3 and 11. Rows 5 and 6 witness this pair, so step 12 can then use rows 6 and 12. The earlier printed choice of columns 7 and 11 would also have been supported. It would, however, have missed $(12,3)$ of the target. The archived certificate has the correct pair. The table in Chapter~\ref{sf42:batch} now agrees at all 22 steps. The loss sum is 210.

\subsection{R12-C02}\label{batch:R12-C02}
\noindent Seed\quad $9,11\ \times\ 2,4,\qquad C_4\quad 1,3,1,6$.
\begin{center}\small\setlength{\tabcolsep}{1.5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
{\scriptsize\color{muted}1}\enspace $Y_{8,10}(9,11)$ & {\scriptsize\color{muted}2}\enspace $X_{12}(2,4)$ & {\scriptsize\color{muted}3}\enspace $Y_{14}(11,12)$ & {\scriptsize\color{muted}4}\enspace $X_{1}(8,10)$\\
{\scriptsize\color{muted}5}\enspace $Y_{6}(1,9)$ & {\scriptsize\color{muted}6}\enspace $X_{8}(2,4)$ & {\scriptsize\color{muted}7}\enspace $X_{7}(4,14)$ & {\scriptsize\color{muted}8}\enspace $X_{6}(4,8)$\\
{\scriptsize\color{muted}9}\enspace $X_{5}(2,10)$ & {\scriptsize\color{muted}10}\enspace $X_{4}(4,8)$ & {\scriptsize\color{muted}11}\enspace $X_{2}(2,10)$ & {\scriptsize\color{muted}12}\enspace $X_{10}(4,8)$\\
{\scriptsize\color{muted}13}\enspace $X_{3}(6,10)$ & {\scriptsize\color{muted}14}\enspace $Y_{15}(8,12)$ & {\scriptsize\color{muted}15}\enspace $Y_{13}(6,11)$ & {\scriptsize\color{muted}16}\enspace $Y_{12}(5,11)$\\
{\scriptsize\color{muted}17}\enspace $Y_{11}(2,5)$ & {\scriptsize\color{muted}18}\enspace $Y_{9}(7,12)$ & {\scriptsize\color{muted}19}\enspace $Y_{7}(4,9)$ & {\scriptsize\color{muted}20}\enspace $Y_{5}(8,9)$\\
{\scriptsize\color{muted}21}\enspace $Y_{3}(4,10)$ & {\scriptsize\color{muted}22}\enspace $Y_{1}(1,3)$\\
\bottomrule\end{tabular*}\end{center}
\noindent Extra edges\quad $1\!:\!10$, $4\!:\!4$, $5\!:\!10$, $8\!:\!4$, $9\!:\!2,4,8$, $11\!:\!2,8,10$, $12\!:\!4$.

The two shores incur different losses. In step 12 the old rows supporting columns 4 and 8 are 4, 6, 9 and 11. The last step uses rows 1 and 3 supported by columns 6 and 10. The 12 row labels incur 66 comparisons, while the 15 column labels incur 105. Retaining the larger deletion count in either branch gives $e\le\sqrt{171}\,n^{3/2}$ in a bipartite host. No external transfer is needed.

\clearpage
\subsection{R13-A04}\label{batch:R13-A04}
\noindent Seed\quad $7,14\ \times\ 7,13,\qquad C_4\quad 1,4,2,13$.
\begin{center}\small\setlength{\tabcolsep}{1.5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
{\scriptsize\color{muted}1}\enspace $X_{1,3,4,9}(7,13)$ & {\scriptsize\color{muted}2}\enspace $Y_{5,9,11,14}(7,14)$ & {\scriptsize\color{muted}3}\enspace $X_{2}(11,14)$ & {\scriptsize\color{muted}4}\enspace $X_{5}(9,14)$\\
{\scriptsize\color{muted}5}\enspace $X_{6}(5,7)$ & {\scriptsize\color{muted}6}\enspace $X_{8}(5,11)$ & {\scriptsize\color{muted}7}\enspace $X_{10}(7,9)$ & {\scriptsize\color{muted}8}\enspace $X_{11}(7,11)$\\
{\scriptsize\color{muted}9}\enspace $X_{12}(13,14)$ & {\scriptsize\color{muted}10}\enspace $X_{13}(5,13)$ & {\scriptsize\color{muted}11}\enspace $X_{15}(5,9)$ & {\scriptsize\color{muted}12}\enspace $Y_{1}(1,14)$\\
{\scriptsize\color{muted}13}\enspace $Y_{2}(1,4)$ & {\scriptsize\color{muted}14}\enspace $Y_{3}(3,7)$ & {\scriptsize\color{muted}15}\enspace $Y_{4}(1,9)$ & {\scriptsize\color{muted}16}\enspace $Y_{6}(3,4)$\\
{\scriptsize\color{muted}17}\enspace $Y_{8}(7,9)$ & {\scriptsize\color{muted}18}\enspace $Y_{10}(3,14)$ & {\scriptsize\color{muted}19}\enspace $Y_{12}(4,9)$\\
\bottomrule\end{tabular*}\end{center}
\noindent Extra edges\quad $3\!:\!7$, $4\!:\!7$, $7\!:\!13,14$, $9\!:\!13$, $14\!:\!9$.

After step 2 the row pool is $\{1,3,4,7,9,14\}$ and the column pool is $\{5,7,9,11,13,14\}$. Every later pair in a pool has both opposite seed labels as witnesses. Step 19, for example, uses rows 4 and 9 with common columns 7 and 13. There are $4+2\cdot25=54$ edges, six more than the input needs. Here $A+B=196$, giving a bipartite bound $14n^{3/2}$.

\subsection{R14-A10}\label{batch:R14-A10}
\noindent Seed\quad $6,7,9\ \times\ 7,8,9$.
\begin{center}\small\setlength{\tabcolsep}{1.5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
{\scriptsize\color{muted}1}\enspace $X_{1,4,5}(7,8,9)$ & {\scriptsize\color{muted}2}\enspace $Y_{3,5,10}(6,7,9)$ & {\scriptsize\color{muted}3}\enspace $X_{2}(7,9,10)$ & {\scriptsize\color{muted}4}\enspace $X_{3}(5,9,10)$\\
{\scriptsize\color{muted}5}\enspace $X_{8}(3,5,7)$ & {\scriptsize\color{muted}6}\enspace $X_{10}(5,7,9)$ & {\scriptsize\color{muted}7}\enspace $X_{11}(5,8,9)$ & {\scriptsize\color{muted}8}\enspace $Y_{1}(4,6,7)$\\
{\scriptsize\color{muted}9}\enspace $Y_{2}(4,5,9)$ & {\scriptsize\color{muted}10}\enspace $Y_{4}(1,4,6)$ & {\scriptsize\color{muted}11}\enspace $Y_{6}(4,6,9)$ & {\scriptsize\color{muted}12}\enspace $Y_{11}(5,6,9)$\\
\bottomrule\end{tabular*}\end{center}
\noindent Extra edges\quad $4\!:\!8,9$, $5\!:\!8,9$, $6\!:\!5,7,10$, $7\!:\!5,8,10$, $9\!:\!9$.

The two pools after step 2 are $\{1,4,5,6,7,9\}$ and $\{3,5,7,8,9,10\}$. A triple in either pool has the three opposite seed labels as witnesses. Each initial batch incurs $3\cdot3+3=12$ same-shore comparisons. The last five singleton steps on each side bring its total to $3+12+6+7+8+9+10=55$. The exponent is $5/3$, with bipartite coefficient $110^{1/3}$. The seed belongs to $H$. No three rows in $F$ have three common columns. We claim only the upper bound here.

\term{Conclusions.} The first five squares above survive deletion of the listed edges. The square construction in Theorem~\ref{thm:lower10} therefore gives $\Theta(n^{3/2})$ for each of these five targets. The six selected proofs use 112 batches and 134 fresh labels. The five alternative rank-three schedules give weaker bounds on the first five inputs.
\par\smallskip
% End chapters/batch16.tex
% Begin chapters/marginal16.tex
\clearpage
\section{Five proofs from cycle marginals}\label{sec:marginal16}

Four inputs use an even cycle directly. A fifth uses one after removing two specified vertices. We give enough of each schedule to recover its target on paper. A label denotes a vertex of the target throughout a schedule. Labels start at zero, with rows followed by columns.

\term{Reading a draw.}
Start with the cyclic list called mark $0$. Copy the indicated parent, replacing the removed entries by the inserted entries in the listed correspondence. The new list is another cycle. All earlier cycles remain. New vertices in one draw must be sampled together. The last column counts all marks created in the full certificate. Gaps in the mark numbers come from suppressing cycles unnecessary for this shorter proof. In all five tables the union of the displayed cycles gives exactly the graph under consideration. For the last table this is the graph after removal of the two vertices.

\term{Why a substitution works.}
Pad each side of a bipartite host to $n$ vertices and suppose the host has at least one edge. Start with the uniform side-preserving homomorphism of the seed cycle of length $m$. At each step, the unchanged positions of a proposed cycle already have the projection of this law. Given the full past, sample the inserted positions uniformly subject to all the new edges. In each table these are exactly the edges of the new cycle incident with its inserted positions. An existing completion is given by the removed entries of the parent, since repetitions are allowed. Marginalizing over the inherited positions restores the uniform cycle law. If two marks use the same draw, the new edges must agree for both marks. We verify this explicitly below.

\term{Costs.}
Write $W$ for the cycle count and $U_i$ for its count after deleting position $i$. Reveal a draw one position at a time under its joint law. Let $s$ record the inherited positions of its mark and the earlier positions in this draw. Write $b(s,z)$ for the number of completions with next image $z$ and $b(s)=\sum_z b(s,z)$. An earlier label may lie outside the mark. Given the past, the probability of matching that label is at most $\max_z b(s,z)/b(s)$ on positive fibres. Since $s$ has mass $b(s)/W$, averaging gives at most $U_i/W$. Indeed, choose one maximizing $z$ per $s$ and delete that position. Every surviving tuple determines $s$, hence $z$. This also handles the seed. No step conditions on the success of the preceding injections.

If the target has shores $a,b$, put $C=\binom a2+\binom b2$. In an avoiding graph the assignment must collide. The union bound of Theorem~\ref{sf42:loss} gives $W\le C\max_i U_i$.

\clearpage
\subsection{Two checks on the exponent}
Write $e$ for the host edge count. The three archived fold sequences have the following image sizes, counting the initial set.
\[
 C_6:\ 6,3,2,1\qquad C_8:\ 8,4,2,1\qquad C_{10}:\ 10,5,4,2,1.
\]
Each fold reflects one half-cycle across a pair of opposite vertices. To check a fold, fix the opposite vertices and every position in one half. Map each position in the other half to its mirror. The two folds about this axis preserve the shores. Their inverse images of any edge subset have total size twice that of the subset. Lemma~\ref{sf42:fold} applied to a single edge and to the edges left after deletion yields
\[
                 (e/n)^m\le W,\qquad U_i\le nW^{1-2/m}.
\]
For an independent check let $B$ be the host incidence matrix between the two shores and $\sigma$ its largest singular value. Then $e\le n\sigma$ and
$W=\operatorname{tr}((BB^{\mathsf T})^{m/2})\ge\sigma^m$. Deleting one cycle position leaves a path of length $m-2$. Its count is a bilinear form on two all-ones vectors with matrix $(BB^{\mathsf T})^{(m-2)/2}$ or its opposite-shore analogue. Thus $U_i\le n\sigma^{m-2}$. These inequalities give the same comparison.

Together with the collision estimate this gives $W^{2/m}\le Cn$, hence
\[
                      e\le\sqrt{C}\,n^{3/2}.
\]
In the archived exponent calculation let $x,w,u$ denote base-$n$ logarithms of $e,W,\max_i U_i$ for $n>1$. The three left sides are
\[
 mx-w-m,\qquad w-u,\qquad mu-(m-2)w-m.
\]
Their upper bounds are $0,\log_n C,0$. The multipliers $1/m,1/2,1/(2m)$ sum the left sides to $x-3/2$. The finite factor $\sqrt C$ is recovered before taking a limit.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule Input & Shores & Edges & $m$ & Draws & Marks & $C$\\\midrule
R05-C06 & $8,12$ &29&8&9&24&94\\
R06-C02 & $15,15$ &44&10&14&72&210\\
R07-C01 & $15,15$ &42&10&12&46&210\\
R11-C02 & $12,10$ &31&10&9&37&111\\
R11-A05 child & $13,13$ &41&6&15&23&156\\
\bottomrule\end{tabular}
\end{center}
The four direct targets contain the squares specified below. The point-line construction of Chapter~41 therefore gives the matching lower bound $\Omega(n^{3/2})$ in each case. A random cut transfers the upper bounds to general hosts with a constant loss.

\clearpage
\subsection{R05-C06 and R06-C02}
\phantomsection\term{R05-C06.}\label{marg:R05-C06}
\noindent Seed $0$ in cyclic order $(0,10,2,13,7,11,1,12)$.
\begin{center}\small
\begin{tabular}{@{}rrrllr@{}}
\toprule Draw & Mark & Parent & Removed & Inserted & All new marks\\\midrule
1 & 1 & 0 & $13$ & $15$ & 1\\
2 & 2 & 0 & $10$ & $17$ & 2\\
3 & 4 & 0 & $1,12$ & $6,18$ & 4\\
4 & 8 & 4 & $11$ & $9$ & 4\\
5 & 12 & 2 & $2$ & $3$ & 3\\
6 & 15 & 12 & $7,13$ & $4,19$ & 2\\
7 & 17 & 15 & $0,17$ & $5,8$ & 2\\
8 & 19 & 17 & $12$ & $14$ & 2\\
9 & 21 & 15 & $11$ & $16$ & 3\\
\bottomrule\end{tabular}
\end{center}
Draw 3 replaces the interior of the path $0,12,1,11$ by $18,6$. The new edges are $0$--$18$, $18$--$6$ and $6$--$11$. The full construction preserves four new marks here. The table keeps one. The two shores contribute 28 and 66 possible collisions. The square has rows $0,2$ and columns $10,17$. This proves the order $n^{3/2}$.

\phantomsection\term{R06-C02.}\label{marg:R06-C02}
\noindent Seed $0$ in cyclic order $(0,15,10,25,5,24,3,18,6,21)$.
\begin{center}\small
\begin{tabular}{@{}rrrllr@{}}
\toprule Draw & Mark & Parent & Removed & Inserted & All new marks\\\midrule
1 & 1 & 0 & $3$ & $9$ & 1\\
2 & 2 & 0 & $6,21$ & $13,22$ & 2\\
3 & 5 & 1 & $10,25$ & $14,27$ & 4\\
4 & 8 & 2 & $0$ & $7$ & 4\\
5 & 13 & 5 & $15$ & $20$ & 4\\
6 & 18 & 13 & $5,24$ & $2,29$ & 5\\
7 & 23 & 18 & $14$ & $4$ & 6\\
8 & 27 & 1 & $18$ & $28$ & 7\\
9 & 34 & 23 & $0,21$ & $8,26$ & 10\\
10 & 44 & 2 & $3,24,18$ & $12,16,23$ & 6\\
11 & 50 & 44 & $13$ & $1$ & 6\\
12 & 56 & 34 & $20$ & $17$ & 5\\
13 & 61 & 23 & $27$ & $19$ & 7\\
14 & 69 & 44 & $5$ & $11$ & 4\\
\bottomrule\end{tabular}
\end{center}
Draw 10 uses mark 2. The old path $5,24,3,18,13$ becomes $5,16,12,23,13$. The correspondence in the table is ordered by the inserted labels, so the three changes must be simultaneous. The two shores contribute $105+105$ comparisons. Rows $2,4$ and columns $19,27$ give the matching square. The resulting order is $n^{3/2}$.

\clearpage
\subsection{R07-C01 and R11-C02}
\phantomsection\term{R07-C01.}\label{marg:R07-C01}
\noindent Seed $0$ in cyclic order $(0,22,1,21,8,24,12,26,4,25)$.
\begin{center}\small
\begin{tabular}{@{}rrrllr@{}}
\toprule Draw & Mark & Parent & Removed & Inserted & All new marks\\\midrule
1 & 1 & 0 & $4$ & $10$ & 1\\
2 & 2 & 0 & $8$ & $13$ & 2\\
3 & 6 & 2 & $0,22$ & $6,28$ & 4\\
4 & 8 & 0 & $1,21$ & $3,16$ & 2\\
5 & 10 & 8 & $8,24$ & $14,29$ & 2\\
6 & 12 & 10 & $12$ & $2$ & 2\\
7 & 15 & 6 & $4,12,6,26,25$ & $5,7,9,17,18$ & 2\\
8 & 17 & 15 & $17$ & $19$ & 2\\
9 & 20 & 15 & $18$ & $27$ & 4\\
10 & 23 & 15 & $1,28$ & $11,20$ & 8\\
11 & 30 & 15 & $24$ & $23$ & 8\\
12 & 39 & 23 & $21$ & $15$ & 8\\
\bottomrule\end{tabular}
\end{center}
Draw 7 needs five new labels. Mark 6 contains the path $28,6,25,4,26,12,24$. Replace its interior to give $28,9,18,5,17,7,24$. Mark 15 then supports draws 8 through 11. There are $105+105$ comparisons, regardless of this reuse. The square with rows $5,7$ and columns $17,19$ gives the lower half of the order $n^{3/2}$.

\phantomsection\term{R11-C02.}\label{marg:R11-C02}
\noindent Seed $0$ in cyclic order $(3,12,6,18,1,15,0,16,7,17)$.
\begin{center}\small
\begin{tabular}{@{}rrrllr@{}}
\toprule Draw & Mark & Parent & Removed & Inserted & All new marks\\\midrule
1 & 1 & 0 & $3$ & $5$ & 1\\
2 & 2 & 0 & $6$ & $11$ & 2\\
3 & 4 & 0 & $15$ & $19$ & 4\\
4 & 8 & 0 & $7,16$ & $8,14$ & 8\\
5 & 16 & 8 & $0$ & $2$ & 4\\
6 & 23 & 0 & $12$ & $21$ & 5\\
7 & 25 & 4 & $1,18$ & $4,20$ & 6\\
8 & 31 & 23 & $3,17$ & $10,13$ & 3\\
9 & 34 & 31 & $7$ & $9$ & 3\\
\bottomrule\end{tabular}
\end{center}
Draw 8 uses mark 23, which contains $21,3,17,7$. After replacement the path is $21,10,13,7$. Draw 9 retains $13$ and replaces $7$. The unequal shores give $66+45$ comparisons. Rows $0,1$ and columns $15,19$ give a square. Thus this input also has order $n^{3/2}$.

The four full schedules agree with those in Chapter~32. Maximum simultaneous marking is a separate question. The upper bounds here require only the displayed cycles.

\clearpage
\subsection{R11-A05 and its two removed labels}\label{marg:R11-A05}
The original matrix has 14 rows, 14 columns and 47 edges. Delete row label 2 and column label 19. They are adjacent and have degrees three and four. This removes six edges. Relabel the remaining vertices consecutively in increasing order. The graph is connected with minimum degree at least two, so no further vertex is peeled.
\noindent Seed $0$ in cyclic order $(0,16,7,14,10,22)$.
\begin{center}\small
\begin{tabular}{@{}rrrllr@{}}
\toprule Draw & Mark & Parent & Removed & Inserted & All new marks\\\midrule
1 & 2 & 0 & $0,16$ & $4,24$ & 2\\
2 & 3 & 0 & $10,14$ & $9,17$ & 3\\
3 & 6 & 2 & $22$ & $20$ & 1\\
4 & 7 & 6 & $10$ & $8$ & 1\\
5 & 8 & 3 & $22$ & $23$ & 1\\
6 & 9 & 8 & $0$ & $11$ & 1\\
7 & 10 & 9 & $9,23$ & $6,15$ & 2\\
 & 11 & 9 & $7,16$ & $6,15$ & \\
8 & 12 & 11 & $11$ & $3$ & 1\\
9 & 13 & 10 & $17$ & $18$ & 1\\
10 & 14 & 13 & $7$ & $12$ & 1\\
11 & 15 & 14 & $11,16$ & $1,21$ & 2\\
12 & 17 & 15 & $6,18$ & $2,25$ & 3\\
13 & 20 & 17 & $15$ & $13$ & 1\\
14 & 21 & 20 & $2$ & $5$ & 1\\
15 & 22 & 12 & $15$ & $19$ & 1\\
\bottomrule\end{tabular}
\end{center}
\term{Two marks from draw 7.}
Mark 9 is $(11,16,7,17,9,23)$. Replacing $9,23$ yields mark 10. Replacing $7,16$ instead yields mark 11. In both cases the new edges form precisely the path $11,15,6,17$. Use the same random path for the two marks. Draws 8 and 9 then use different parents. This is where agreement of the full kernel matters. The child bound is $O(n^{3/2})$ by $78+78$ comparisons. Its square has child rows $1,2$ and columns $13,15$.

\term{Returning to the original input.}
Apply the maximal-density reduction of Chapter~5 at power $5/3$. On $N$ vertices we have $\Theta(ND)$ edges in a bipartite graph of maximum degree $O(D)$. When $D^2=O(N)$ we are done. Otherwise double counting common neighbours gives $\Omega(D^4)$ squares. For each edge $uv$ its opposite-edge link between the two neighbourhoods excluding $u,v$ avoids the child. A child copy there would extend by $u,v$, swapping the two ends if necessary. Extra incidences are allowed. The link has $O(D)$ vertices, so its edge count is $O(D^{3/2})$. Summing gives
\[
                 D^4\lesssim ND^{5/2},\qquad ND\lesssim N^{5/3}.
\]
The final dual uses only $3x-5\le0$ with multiplier $1/3$. The child square gives no matching $5/3$ lower bound. The charged order is $6+2=8$.
\par\smallskip
% End chapters/marginal16.tex
% Begin chapters/feedback16.tex
\clearpage
\section{Two marked stars at power seven fifths}\label{sec:spokes16}

The two certificates use Proposition~\ref{prop:spokes10}. There is just one full centre in each application. The extension argument for many full centres in Chapter~\ref{ch:marked10} is unnecessary. We give the two finite reductions and then prove the common estimate independently, to rule out any dependence on the proposed change of centre.

\subsection{R10-B06}\label{sec:r10b06}
The input has 19 rows and 11 columns, with 39 edges. Use the original zero-based numbering throughout the reduction. Compress
\[
                      0,\ 22,\ 15,\ 25,\ 11,\ 20 .
\]
The four internal neighbourhoods are respectively $\{0,15\},\{22,25\},\{15,11\},\{25,20\}$. The end edge $0$--$20$ is \emph{already present}. Thus the operation deletes five edges, leaving 34. Reversing it costs $O(N^{4/3})$ by Lemma~\ref{lem:ear10}. Both the short edge and the long path are required in the original target.

Each remaining row has degree two. Suppressing it gives the following edges, read in order of the row labels shown. The endpoints are original column labels.
\[
\begin{array}{r|rrrrrr}
 i&0&1&2&3&4&5\\
 \text{ends}&20,21&20,23&28,29&24,27&24,26&19,28\\[2pt]
 i&6&7&8&9&10&12\\
 \text{ends}&26,28&19,29&21,28&27,29&23,24&20,26\\[2pt]
 i&13&14&16&17&18\\
 \text{ends}&21,24&19,20&27,28&23,29&21,29
\end{array}
\]
The roots are $20,24,28,29$. Row $2$ marks the pair $28,29$. Vertex $21$ sees all four roots. The centres $19,23,26,27$ miss $24,28,29,20$ respectively. No two suppressed rows give the same pair. This verifies every edge of the required subdivision, including distinctness of the subdividing vertices.

\subsection{R13-B03}\label{sec:r13b03}
All 17 rows of the original matrix already have degree two. No compression is used. The edge table is
\[
\begin{array}{r|rrrrrr}
 i&0&1&2&3&4&5\\
 \text{ends}&22,23&18,21&17,23&18,25&17,20&19,24\\[2pt]
 i&6&7&8&9&10&11\\
 \text{ends}&20,22&19,25&17,25&22,24&17,22&17,24\\[2pt]
 i&12&13&14&15&16\\
 \text{ends}&22,25&21,22&19,21&19,23&18,20
\end{array}
\]
The roots are $17,18,19,22$. Row $10$ marks $17,22$. Vertex $25$ sees all four. The centres $20,21,23,24$ miss $19,17,18,18$ respectively. In particular two of them require exactly the same triple of roots. They must be given distinct images. There is no repeated edge of the suppressed graph.

\subsection{The count shared by the two proofs}
Write $F'$ for either 26-vertex subdivision just described. Apply the maximal-density reduction of Chapter~\ref{ch:structural} to an $F'$-free graph at exponent $7/5$. We have a bipartite graph on $N$ vertices with at least $ND/2$ edges and maximum degree at most $KD$. The parameter $D$ is the edge count divided by $N$ before deleting edges incident to high vertices. When $D^3\le C_* N$, the desired estimate follows at once. Assume $C_*$ is a sufficiently large fixed constant and $D$ exceeds every fixed threshold below.

Call a pair on one side light when its codegree lies in $[1,L]$, with $L>26$ fixed. Among $q=26$ vertices in a neighbourhood there is a light pair. Otherwise any nine of them can serve as original vertices of the suppressed graph, and the seventeen edge colours can be chosen greedily and distinctly. By double counting, every $u$ vertices in a neighbourhood, $u\ge q$, span at least $\binom u2/\binom q2$ light pairs.

For $c\in X,y\in Y$ count paths $c-z-a-y$ with $ca$ and $zy$ light, writing $P(c,y)$ for their number. The vertices $z$ of degree at least $D/4$ carry at least $ND/4$ incidences. Hence the number of triples $c,z,a$ with $ca$ light is $\gtrsim ND^2$. Group by $(a,z)$. There are $O(ND)$ groups of size $O(D)$, so $\gtrsim ND$ of them have size $\gtrsim D$. Group again by $a$ to get $\gtrsim N$ vertices each with $\gtrsim D$ such neighbours $z$. Choose a light ordered pair $z,y$ in this set and take a supported $c$. Thus $\sum P(c,y)\gtrsim ND^3$.

Discard centres $c$ with fewer than $\epsilon D^2$ distinct light neighbours. Each such neighbour supports at most $LKD$ paths there. Also discard endpoint pairs with $P<\eta D^3/N$. The respective costs are at most $\epsilon L K ND^3$ and $\eta ND^3$. Fix $\epsilon,\eta$ small, then $C_*$ large. In each retained group there are at least $P/L$ different intermediate vertices $a$, since $ca$ is light. These vertices lie in the neighbourhood of $y$. Choosing ordered light pairs $a,b$ gives $\gtrsim P^2$ path pairs. Pairs using the same first colour cost at most $LP$ by lightness of $zy$. The remaining two paths and the mark through $y$ give a star on two marked roots. Weight it by $1/P(c,y)$ using the original path count. Its total mass over the retained groups is $\gtrsim ND^3$.

Append two more light neighbours of $c$ and distinct fresh colours. Each forbidden colour rules out at most $KD$ neighbours. Avoiding the bounded number of previously used vertices and colours leaves $\gtrsim D^2$ choices at each step. Thus the weighted mass $W$ of the four-root configurations satisfies
\[
                                 W\gtrsim ND^7 .
\]

\term{Why a repeated triple is allowed.}
Call an ordered triple deficient if it admits at most $B(1+KD)$ distinct possible centres with light legs in distinct colours, for a fixed $B>26$. If all four triples obtained by omitting one root are nondeficient, add the four required partial centres in their prescribed order. Forbid all used vertices and colours after every choice. A colour forbids at most $KD$ centres, and an old centre forbids itself. Even the second request for the same triple can be met. This constructs $F'$. Thus every counted star has a deficient triple.

If the omitted root is marked, its complementary triple and a centre cost $O(N^3D)$ choices. There are at most $L^3$ old leg choices, then $O(D)$ choices for the mark $y$ beside the retained marked root. At fixed $c,y$, the missing path has at most $P(c,y)$ choices, cancelling the weight. If the omitted root is unmarked, choose the mark and its two endpoints in $O(ND^2)$ ways, the third old root in $O(N)$ ways and the centre in $O(D)$ ways. The old legs cost at most $L^3$. The missing two-edge path has $O(D^2)$ choices and the weight is at most $N/(\eta D^3)$. Either case costs $O(N^3D^2)$. We obtain
\[
               ND^7\lesssim W\lesssim N^3D^2,
               \qquad D^5\lesssim N^2 .
\]
Both targets therefore satisfy $\ex(N,F)=O(N^{7/5})$, including the path restoration in \code{R10-B06}. In log coordinates the witness is
\[
 (x-n-d)+\tfrac15(n+7d-w)+\tfrac15(w-3n-2d)=x-\tfrac75n .
\]
The coordinate $w$ belongs to this reduction alone. The older bound $10/7$ and the normalized square cut both have zero final multiplier.
\par\smallskip

\clearpage
\section{The edge link in R13-A09}\label{sec:lift16}
The old register pointed to a rectangle inequality on the basis of the name \code{edge-lift}. Inspecting the child reveals a different proof. Its type is \code{rolling2}. We first give a constant-factor bound for that child and then check the lifted calculation.

\subsection{The ordered child}
The matrix has 14 rows, 14 columns and 47 edges. Delete row $6$ and column $21$ in zero-based global numbering. They are nonadjacent. The deleted row has neighbours $15,16,17,20,22,24,25,27$ and the deleted column has neighbours $0,1,3,4,5,9,10,12$. Each has degree eight. Renumber the remaining labels in increasing order, starting at zero. In the child $H$, the thirteen row neighbourhoods are
\[
\begin{array}{c|l}
0\text{--}3 &(16,18,25),\ (15,19,21),\ (14,24),\ (21,22)\\
4\text{--}7 &(15,22,25),\ (14,20),\ (13,17,19),\ (17,20)\\
8\text{--}11 &(14,23),\ (13,16),\ (21,23),\ (19,20,24)\\
12 &(13,18).
\end{array}
\]
This graph is connected, has 31 edges and minimum degree two. No peeled labels have to be restored.

\term{First witness.}
Start with the square $\{4,11\}\times\{14,19\}$. An entry $(U\mid i,j)$ adds the labels in $U$ at pins $i,j$. Read across each line.
\[
\begin{array}{lll}
(20,21\mid4,11)&(6\mid19,20)&(1\mid19,21)\\
(25\mid4,6)&(24\mid4,11)&(23\mid4,11)\\
(22\mid4,11)&(13\mid4,6)&(0\mid13,25)\\
(18\mid0,4)&(17\mid4,6)&(16\mid0,4)\\
(15\mid1,4)&(12\mid13,18)&(10\mid21,23)\\
(9\mid13,16)&(8\mid14,23)&(7\mid17,20)\\
(5\mid14,20)&(3\mid21,22)&(2\mid14,24).
\end{array}
\]
For example the pair $13,25$ is supported by $4,6$. The 21 insertions use 15 distinct pin sets. Each has two old witnesses when used. The 48 edges cover all 31 required edges. The loss count is $A=2\binom{13}2=156$.

\term{Second witness.}
Take an open path on $0,\ldots,9$. At a start $i$ replace positions $i,i+1$ by the next two unused labels. Keep the whole union, including discarded path edges. The starts are
\[
                    1,\ 5,\ 3,\ 7,\ 1,\ 5,\ 3,\ 7 .
\]
The injection in order of the child labels is
\[
\begin{array}{r|l}
0\text{--}12 &0,15,17,23,19,8,4,6,25,2,21,13,11\\
13\text{--}25&3,9,14,1,5,10,12,7,20,22,24,16,18.
\end{array}
\]
It is a bijection onto the 26 labels of the union. Dropping just the edges $\{11,14\}$ and $\{16,21\}$ from the 33-edge union gives the image of $H$. These are path labels, independent of the original numbering of $F$.

\subsection{A constant at the endpoint}
Apply the two schedules to a single minimum-degree subgraph of an $H$-free graph of order $M$. Write $D'$ for the pruning scale, $e'$ for the edge count after pruning and $W$ for its normalized fourth moment. Theorem~\ref{thm:square10} gives $(D')^2W\le156M$. The three-edge bridge in Theorem~\ref{thm:bridge10} gives
\[
       1\le \frac{20}{D'}+136\sqrt{MW/e'} .
\]
Indeed the ten initial positions contribute $2\binom52=20$ comparisons. The remaining $156-20$ involve a fresh position. If $D'>40$, use $e'\ge MD'$ and the square bound to obtain $(D')^3\le 4\cdot136^2\cdot156 M$. Smaller $D'$ is immediate. Hence $\ex(M,H)=O(M^{4/3})$.

Take an $F$-free graph and apply the maximal-density reduction at $8/5$. On $N$ vertices the reduced bipartite graph has $\Theta(ND)$ edges and maximum degree $O(D)$. We may assume $D^2$ is a sufficiently large multiple of $N$. Summing pairs of incident edges gives $\Omega(ND^2)$ common-neighbour incidences. By convexity over at most $N^2$ pairs this yields $\Omega(D^4)$ four-cycles.

For each edge $uv$ take the bipartite link between $N(u)\setminus\{v\}$ and $N(v)\setminus\{u\}$. It avoids $H$. Indeed, by connectivity an embedding has a consistent orientation. Put each missing root at the endpoint adjacent to its required shore, reversing the designation of $u,v$ if necessary. The extra edge between the roots is allowed. This restores all sixteen missing edges with distinct root images.

The link has order $O(D)$, so its edge count is $O(D^{4/3})$. Counting a square once for each of its four edges gives
\[
         D^4\lesssim ND\cdot D^{4/3},
         \qquad D^{5/3}\lesssim N,\qquad ND\lesssim N^{8/5}.
\]
Thus the endpoint itself holds. We did not pass to a limit in the child's exponent.

\subsection{Reading the child coordinates}
In log scale a link with at least a constant times $D^3/N$ edges exists by averaging. Pad it with isolates to order comparable to $D$, then prune inside the link. Let $v$ be its degree exponent relative to the outer order, and $u$ the exponent of its own normalized fourth moment. The nonzero terms of the final dual are precisely
\[
 (x-n-d)+\tfrac35(2d-n-v)+\tfrac15(v-u)
            +\tfrac15(2v+u-d)=x-\tfrac85 n .
\]
The two child rows use the same pruned link. There is no identification of $u$ with a moment on the original host. When $2d\le n$ the parent bound is already sufficient, and $v=u=0$ satisfies the projected rows. The order is ten path positions plus two anchors. Neither the incumbent $5/3$ nor Theorem~\ref{thm:rect10} is a premise.
\par\smallskip
% End chapters/feedback16.tex
\clearpage
% Begin chapters/inverse16.tex
\section{Two closure proofs at power four thirds}\label{sec:audit-inverse16}

The two winning proofs use a square and a closed walk on the same graph. Each schedule has its own labels and its own random experiment. Their common quantity is the numerical trace $T_4$ of this graph. The distinction matters most for \code{R11-B10}. The eight-cycle closure with trace convexity alone gives $\delta\le2(1-2\delta)$, hence power $7/5$ as in Chapter~\ref{ch:inverse10}. Adding the square estimate on the same graph gives $4/3$. The archived proof uses no open-path witness.

\subsection{Reduction and cancellation}
Let $M>0$ count edges in any $N$-vertex graph avoiding the target. Take a cut of size $e_0\ge M/2$. Repeatedly delete vertices of degree less than $D=e_0/(2N)$, losing at most $ND$ edges. The graph $G$ left over has minimum degree at least $D$, at least $ND$ edges and no copy of the target. No path shortening or second pruning occurs in either proof.

Write $a_v=1/\deg_G(v)$, let $S_{uv}=\one_{uv\in E(G)}\sqrt{a_u a_v}$ and put $T_{2i}=\operatorname{tr}(S^{2i})/2$. We need the following two finite bounds, where $A$ and $L$ count all same-shore pairs of distinct labels in the respective unions.
\[
              D^2T_4\le AN,\qquad
              D T_m^2\le L^2 T_4 T_{2m-6}.
\]
For the first bound apply Theorem~\ref{thm:square10} to the square schedule. Each pair of pins has two old witnesses. Their images may coincide. The conditional distribution of the new image is proportional to inverse degree on the common neighbourhood. Averaging the largest atom against the weighted pin law gives at most $N/(D^2T_4)$ per comparison.

For the second bound apply Theorem~\ref{thm:closure10} to the width-two schedule. Updating overlapping arcs is allowed since each update preserves the unconditional cycle law. In detail, if $u,y,z,w$ is the updated arc with fixed endpoints, let $R_i(u,w)=(S^i)_{uw}/\sqrt{a_ua_w}$. The chance to hit any one old image with the first fresh position is bounded, given the past, by
\[
 \max_{y\sim u} a_y R_2(y,w)/R_3(u,w).
\]
On averaging, the endpoint mass cancels $R_3$. The resulting weighted inner product has squared norms bounded by $T_{2m-6}$ and $T_4/D$, with factor $1/T_m$ outside. Reversal covers the other fresh position. The two new labels lie on opposite shores. For a seed comparison place one label in the block and the other outside. A union bound over $L$ pairs now applies without conditioning on previous success.

For $m=6,8$, the inequality $2m-6\ge m$ and the spectrum of $S$ give $1\le T_{2m-6}\le T_m$. Consequently
\[
              D T_m\le L^2 T_4,\qquad
              D^3\le A L^2N,\qquad
              M\le4(AL^2)^{1/3}N^{4/3}.
\]
The second inequality uses $T_m\ge1$. This proves a constant-factor endpoint once the two schedules have been supplied.

\subsection{How to read the finite witnesses}
We list the column neighbours of each row in order, starting with row zero. Column labels follow the rows. In each square schedule the first two batches use the two seed columns and the two seed rows, respectively. Thereafter every unplaced label has exactly two neighbours in the target, both already placed. Insert each such label with these neighbours as pins. For a row insertion the original two seed rows witness its pins, and for a column insertion the original two seed columns do so. All target edges between the already placed labels must also be checked.

In each cycle schedule start with labels $0,\ldots,m-1$ in cyclic order. A start $p$ at step $i$, counting from zero, places the new labels $m+2i,m+2i+1$ at positions $p,p+1$ modulo $m$. Keep all former edges. Each step adds three edges. The displayed injection sends target labels in order to labels of this union. In particular the images of a row and its listed neighbours must have been adjacent at some stages, which can differ from edge to edge.

\subsection{R08-B09}\label{sec:inverse16r08}
The ten rows have the following 24 incidences.
\[
\begin{array}{lllll}
(13,18)&(15,19)&(11,14)&(17,19)&(10,12,18)\\
(14,17)&(11,15,16)&(14,16)&(10,13,19)&(12,16,17).
\end{array}
\]
Begin with $\{6,8\}\times\{16,17\}$. Insert rows $0,4,9$, then columns $11,14,15,19$. Among these first eleven labels, every required edge touches a seed label and has been drawn. The single insertions in order are $1,2,3,5,7,10,12,13,18$. For instance row $3$ takes pins $17,19$ and column $13$ takes pins $0,8$. This gives eleven batches, 36 edges and $A=2\binom{10}{2}=90$.

For $m=6$ the starts are $0,4,2,0,4,2,0$. The injection is
\[
\begin{array}{r|l}
0\text{--}9 &18,10,0,12,14,6,2,4,16,8\\
10\text{--}19 &17,1,11,19,5,7,3,9,15,13.
\end{array}
\]
For example the neighbours $10,12,18$ of row $4$ map to $17,11,15$. The sixth step creates the edge $14$--$17$ and the fifth creates $14$--$11$ and $14$--$15$. The union has 27 edges on ten labels per side. The injection uses all twenty labels. Thus $L=90$, $T_{2m-6}=T_6$ and $D^3\le729000 N$.

\subsection{R11-B10}\label{sec:inverse16r11}
Here the thirteen rows have 33 incidences.
\[
\begin{array}{llll}
(13,18)&(14,19,23,26)&(16,25)&(15,23)\\
(26,28)&(15,20,24)&(19,27)&(13,28)\\
(14,21,24)&(17,20,25)&(13,16,22)&(18,27)\\
(17,21,22).
\end{array}
\]
Begin with $\{7,10\}\times\{13,19\}$. Insert rows $1,2,3,4,5,8,9,12$, then columns $18,27$. All required edges among the first fourteen labels touch a seed label and are present. The single insertions are
\[
             0,6,11,14,15,16,17,20,21,22,23,24,25,26,28.
\]
For instance, $11$ uses $18,27$, supported by $7,10$, and $26$ uses $1,4$, supported by $13,19$. This gives seventeen batches, 54 edges and $A=\binom{13}{2}+\binom{16}{2}=198$.

For $m=8$ the starts are $0,1,2,3,4,5,6,7,0,1,2,3,4$. The injection is
\[
\begin{array}{r|l}
0\text{--}12 &30,7,22,1,18,3,21,29,5,10,26,33,14\\
13\text{--}20 &28,6,2,24,12,32,8,11\\
21\text{--}28 &15,27,0,4,23,19,20,16.
\end{array}
\]
For row $1$ the image $7$ has adjacent images $6,8,0,19$. The seed supplies $6,0$, the first step supplies $8$, and the sixth supplies $19$. The union has 47 edges and seventeen labels per side. The rows map to the shore of the original odd positions. The numerical parity of a fresh label need not agree with the parity of its position. The five unused labels $9,13,17,25,31$ remain in the comparison count. Thus $L=2\binom{17}{2}=272$. Since $T_{10}\le T_8$, we obtain $D^3\le14648832 N$.

\subsection{Checking the final multiplier}
In the stored systems let $j=m/2$ and normalize the size coordinate to one. In both cases the entire winning combination is
\[
 (x-1-\delta)+\tfrac13\big[(2\delta+t_2-1)
                 +(\delta+t_j-t_2)-t_j\big]
                  =x-\tfrac43.
\]
The last summand inside the brackets is trace nonnegativity in log scale. The starting bounds $3/2$ and $11/8$ have zero final weight. The rank-three alternative, the unweighted square price and any open path bound can all be removed without changing the proof. The first cut alone leaves each starting price unchanged. At the resulting point the closure violations are $1/2$ and $3/8$, respectively.

For $0\le\delta\le1/3$, set $x=1+\delta$, $t_1=2\delta$, $t_2=\delta$ and $t_3=\cdots=t_7=0$. This satisfies both systems, including trace convexity. At $\delta=1/3$ it matches the dual objective. This is feasibility in the relaxation only. The finite proof already covers sparse hosts.
\par\smallskip
% End chapters/inverse16.tex
\clearpage
\section{What survives removal of the incumbent}\label{sec:record16}
Ten winning schedules consist of direct applications of Chapters~28 and~29. In the remaining six cases we can read the proof from the nonzero terms of the final dual. Write $x,n,d$ for the logarithms of the edge count, order and degree scale, respectively. Put $a=x-n-d$. We suppress bounded additive errors. In the following list $w$ is a private star variable, $u$ is the private fourth moment in a link, $v$ its log degree scale, and $t_i$ denotes the logarithm of $T_{2i}$ on one common host.
\begin{align*}
\text{Spokes}\qquad &a+\tfrac15(n+7d-w)+\tfrac15(w-3n-2d)
                      =x-\tfrac75 n,\\
\text{Residual}\qquad &\tfrac13(3x-5n)=x-\tfrac53n,\\
\text{Link}\qquad &a+\tfrac35(2d-n-v)+\tfrac15(v-u)
                         +\tfrac15(2v+u-d)=x-\tfrac85 n,\\
\text{Closure}\qquad &a+\tfrac13(2d+t_2-n)+\tfrac13(d+t_j-t_2)
                         -\tfrac13t_j=x-\tfrac43n.
\end{align*}
The first line applies twice. The last applies with $j=3$ and $4$. For the second line the substance lies in the proof of the residual row. Without checking its child, the displayed identity alone would merely restate the answer. Every coefficient of the incumbent vanishes in these six final combinations. Each input has its own auxiliary variables.

\term{Two corrections.} The earlier hand table for \code{R08-C04} failed target coverage at one edge. The corrected step is on page~\pageref{batch:R08-C04}. The old index for \code{R13-A09} invoked Theorem~\ref{thm:rect10}. Its actual child is the rolling path on page~\pageref{sec:lift16}, which gives the endpoint with a constant factor. Neither change requires editing a stored certificate.

\term{What the audit establishes.} The electronic register distinguishes an assertion in this chapter from an equality stored in the software. In particular the matching six-cycle for \code{R08-B09} is a separate mathematical check. The archived equality field is empty. The identifiers, rational calculations and finite schedules are tested by independent calculations for all sixteen cases. The validity of the arguments for arbitrarily large hosts is a matter of mathematical review. These internal checks make no change to A2 and establish no priority over the literature.
% End chapters/cases16.tex
% Begin chapters/cases21.tex
\chapter{Twenty-one proofs from the blind rounds}\label{ch:cases21}\label{p:index}
In the historical archive of Chapter~\ref{ch:register10}, the initial A3 policy left twenty-one research conclusions open. Let $F_k$ be the original
matrix at key $k$ in its blind round. The prefixes B, H, J and K refer to
rounds 44, 45, 46 and 47 respectively.

\begin{theorem}[The twenty-one blind-round bounds]\label{thm:cases21}
For each key in the table there are constants $c_k,C_k>0$ such that
\[
                 c_k n^\ell\le\ex(n,F_k)\le C_k n^b
\]
for every sufficiently large $n$. For the six starred entries the powers agree.
\end{theorem}

\begin{center}\small\setlength{\tabcolsep}{2.7pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrclr@{}}
\toprule
Key & Upper proof & $b$ & $\ell$ & Lower & Original labels & Page\\
\midrule
% Begin chapters/summary21.tex
\hyperref[p:B028]{\texttt{B028}} & Spokes & $7/5$ & $4/3$ & $C_6$ & $0,23,6,22,13,21$ & \pageref{p:B028}\\
\hyperref[p:B031]{\texttt{B031}} & Walk & $\color{accent}\mathbf{3/2}^{*}$ & $3/2$ & $C_4$ & $0,23,4,24$ & \pageref{p:B031}\\
\hyperref[p:H008]{\texttt{H008}} & Lift & $7/4$ & $5/3$ & $K_{3,3}$ & $3,5,11\mid 15,16,20$ & \pageref{p:H008}\\
\hyperref[p:H036]{\texttt{H036}} & Walk & $\color{accent}\mathbf{3/2}^{*}$ & $3/2$ & $C_4$ & $0,14,2,23$ & \pageref{p:H036}\\
\hyperref[p:H041]{\texttt{H041}} & Walk & $\color{accent}\mathbf{3/2}^{*}$ & $3/2$ & $C_4$ & $0,14,7,21$ & \pageref{p:H041}\\
\hyperref[p:J010]{\texttt{J010}} & Crown & $13/8$ & $3/2$ & $C_4$ & $0,11,7,15$ & \pageref{p:J010}\\
\hyperref[p:J012]{\texttt{J012}} & Walk & $\color{accent}\mathbf{3/2}^{*}$ & $3/2$ & $C_4$ & $1,13,7,20$ & \pageref{p:J012}\\
\hyperref[p:J020]{\texttt{J020}} & Crown & $13/8$ & $3/2$ & $C_4$ & $0,13,2,14$ & \pageref{p:J020}\\
\hyperref[p:J029]{\texttt{J029}} & Crown & $13/8$ & $3/2$ & $C_4$ & $0,13,3,15$ & \pageref{p:J029}\\
\hyperref[p:J041]{\texttt{J041}} & Gluing & $\color{accent}\mathbf{3/2}^{*}$ & $3/2$ & $C_4$ & $0,12,11,14$ & \pageref{p:J041}\\
\hyperref[p:K005]{\texttt{K005}} & Crown & $13/8$ & $3/2$ & $C_4$ & $0,9,1,11$ & \pageref{p:K005}\\
\hyperref[p:K009]{\texttt{K009}} & Spokes & $7/5$ & $4/3$ & $C_6$ & $1,22,2,25,12,23$ & \pageref{p:K009}\\
\hyperref[p:K013]{\texttt{K013}} & Crown & $13/8$ & $3/2$ & $C_4$ & $0,20,2,21$ & \pageref{p:K013}\\
\hyperref[p:K015]{\texttt{K015}} & Gluing & $71/42$ & $3/2$ & $C_4$ & $1,12,2,14$ & \pageref{p:K015}\\
\hyperref[p:K025]{\texttt{K025}} & Spokes & $7/5$ & $4/3$ & $C_6$ & $0,23,8,16,12,19$ & \pageref{p:K025}\\
\hyperref[p:K040]{\texttt{K040}} & Crown & $13/8$ & $3/2$ & $C_4$ & $0,12,2,18$ & \pageref{p:K040}\\
\hyperref[p:K044]{\texttt{K044}} & Crown & $26/15$ & $5/3$ & $K_{3,3}$ & $2,8,9\mid 10,15,16$ & \pageref{p:K044}\\
\hyperref[p:K055]{\texttt{K055}} & Three pins & $\color{accent}\mathbf{5/3}^{*}$ & $5/3$ & $K_{3,3}$ & $1,4,6\mid 9,10,11$ & \pageref{p:K055}\\
\hyperref[p:K060]{\texttt{K060}} & Lift & $27/16$ & $5/3$ & $K_{3,3}$ & $0,1,3\mid 9,13,15$ & \pageref{p:K060}\\
\hyperref[p:K065]{\texttt{K065}} & Crown & $13/8$ & $3/2$ & $C_4$ & $0,13,10,23$ & \pageref{p:K065}\\
\hyperref[p:K070]{\texttt{K070}} & Residual & $7/4$ & $5/3$ & $K_{3,3}$ & $0,1,3\mid 11,16,19$ & \pageref{p:K070}\\
% End chapters/summary21.tex
\bottomrule
\end{tabular*}
\end{center}

\noindent\textit{Proof.} The last column leads to the upper arguments. In
every row the indicated graph $H$ is a subgraph of $F_k$ before any
simplification. Thus $\ex(n,F_k)\ge\ex(n,H)$, and
Theorem~\ref{thm:lower10} gives the left inequality. Labels start at zero,
rows before columns. Read a cycle in cyclic order. A bar separates
the two triples of a biclique.\hfill\qedsymbol

\clearpage
\begingroup
\setlength{\tabcolsep}{4pt}
% Begin chapters/logic21.tex
\section{Which inequalities prove the bound?}\label{p:logic}

Take an $F$-free sequence with limiting edge exponent $x\ge1$, and put
$d=x-1$. Take a subsequence if needed. The size coordinate $n$ in the
archive is normalized to one. The symbol $d$ here is the exponent of
the degree scale, distinct from both a finite degree and the search
level 14. In the detailed proofs we return to local notation. Constants
may depend on the fixed forbidden graph. We use ordinary, non-induced
containment.

\subsection{Rebuild each LP and read its dual}
The initial 22 rows consist of a previous upper bound, the two directions
of $x=n+d$, $d\ge0$, and the moment constraints
\[
 t_1+d\le n,\quad 0\le t_j\le t_{j-1}\ (2\le j\le7),\quad
 2t_{j-1}\le t_{j-2}+t_j\ (3\le j\le7).
\]
For every recorded solve we check a feasible rational point with
$x=b$, all branches and a nonnegative combination of rows giving
$x-bn\le0$ identically. This proves optimality in that LP. The proof
for graphs still requires a justification of the rows used, including
any scalar bound brought in from elsewhere.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlll@{}}
\toprule
Cases & Positive rows, in order & Weights & Source\\
\midrule
3 & $x-n-d,\ n+7d-s,\ s-3n-2d$ & $1,1/5,1/5$ & Spokes\\
4 & $x-n-d,\ x+d-2n$ & $1/2,1/2$ & Path\\
7 & $8x-13n$ & $1/8$ & Crown, $r=4$\\
1 & $15x-26n$ & $1/15$ & Crown, $r=5$\\
1 & $4x-7n$ & $1/4$ & K070\\
5 & $qx-pn$, incoming $b=p/q$ & $1/q$ & Base proof\\
\bottomrule
\end{tabular*}
\end{center}

The last five are H008, J041, K015, K055 and K060. Their LPs
simply return the incoming bound. The batch argument and the
four proof trees below discharge it independently. For the other
sixteen the incoming row has zero final coefficient. There are
$21+16=37$ solves, $37\cdot22+22=836$ row evaluations and
$21\cdot22+22=484$ final rows. Each counted solve is a verification
of both witnesses, without rerunning the search.

\subsection{One host for the shared moments}
Take a cut retaining half the edges or more, with $m_0$ edges.
Prune degrees below $D=m_0/(2N)$, leaving at least $ND$ edges.
On the remaining vertices set $a_u=1/d_u$ and
$S_{uv}=\mathbf1_{uv\in E}\sqrt{a_ua_v}$. Along a common
subsequence take $t_j=\lim\log_N(\tfrac12\operatorname{tr} S^{2j})$.
The eigenvalues have absolute value at most one and include $\pm1$.
Monotonicity and Cauchy--Schwarz give the stated constraints, with
$\tfrac12\operatorname{tr}S^2=\sum_{uv\in E}a_u a_v\le N/D$.
For $0\le d\le1/3$ one may instead set
$(t_1,t_2,t_3,\ldots)=(2d,d,0,\ldots)$ as in Proposition 39.3.

\clearpage
\subsection{A zero multiplier and a private variable}

B028, K009 and K025 each add a square constraint $2d+t_2\le 1$.
Although its final multiplier is zero, the submitted schedules
can be validated directly. The recorded schedules
give the ordered seed, new labels, pins and the available old witnesses
at each step, including auxiliary labels. Each new label attaches
to two pins with at least two older common neighbours.

In the host above, write $q(y,w)=\sum_{z\sim y,z\sim w}a_z$ and
$W=\tfrac12\operatorname{tr}S^4$. Give each homomorphism of the
initial square probability proportional to the product of its four
vertex weights, including repeated images. Draw a new label with
probability $a_z/q(y,w)$ on common neighbours. Any new square uses
the pins and an old common neighbour, which can be completed to an
old square. Given the pin images only, that old neighbour has the
same conditional law as the independent new draw. This proves by
induction that each square has the seed marginal, including the
pin law $a_y a_w q(y,w)^2/W$.

Against an arbitrary past image the new atom is at most $1/(Dq(y,w))$.
Averaging gives, on either side,
\[
 \Pr(\text{one collision})
 \le \frac{\sum_{y,w}a_y a_w q(y,w)}{DW}
 =\frac{\sum_z a_z(\sum_{y\sim z}a_y)^2}{DW}
 \le \frac{\sum_y d_y a_y^2}{DW}
 \le \frac{N}{D^2W}.
\]
The same bound holds for the initial pair on each shore. Coverage
forces at least one collision. The fixed union bound gives
$D^2W=O(N)$, proving the row of Theorem 35.1. At low density
the formal assignment above satisfies this row as well.

The spoke count may use a different subgraph selected by maximizing
a density ratio. Project its finite bound to the original sequence
first. With $5d\le2$, the private value $s=1+7d$ satisfies both star
rows at the original $x$. There is no equality involving a moment
from the other subgraph. For J012 the three-edge replacement is
paid for at the scalar endpoint. The same projection principle applies
to the lift and crown estimates, which export only bounds on $x$.

\subsection{Lower bounds and the meaning of equality}

For each input, the check enumerates subsets of the smaller shore.
For a fixed subset and a fixed opposite cardinality, taking opposite
vertices in descending order of their degrees into the subset maximizes
the edge count. This computes
$m_2(F)=\max_{H\subseteq F,\,e(H)\ge2}(e(H)-1)/(v(H)-2)$ exactly.
For all 21 inputs the lower bound $2-1/m_2(F)$ from deletion is
at most the displayed lower exponent. The cycles and bicliques in
the index give that exponent by Theorem 41.1 and the constructions
below. The direction is important. If $H\subseteq F$, every
$H$-free graph is $F$-free. A gap here only means the witnesses
tested in this review do not determine the order of growth.
% End chapters/logic21.tex
\clearpage
% Begin chapters/batch21.tex
\section{K055. The seed and the lower witness}\label{p:batch}\label{p:K055}
K055 has eight rows, twelve columns and 38 edges. To prove the upper
bound, add 13 edges for a schedule as in
Theorem~28.2. To prove the lower bound, go back to the original
matrix. The two uses of $K_{3,3}$ have quite different requirements.

\begin{center}
% Begin tables/batch-matrix.tex
\begin{tikzpicture}[x=.79cm,y=-.48cm,font=\sffamily\small]
\foreach \x in {0,...,11}{\node[muted] at (\x,-1) {\the\numexpr\x+8\relax};}
\foreach \y in {0,...,7}{\node[muted] at (-1,\y) {\y};}
\foreach \v in {0,...,12}\draw[black!12] (\v-.5,-.5)--(\v-.5,7.5); \foreach \w in {0,...,8}\draw[black!12] (-.5,\w-.5)--(11.5,\w-.5);
\draw[warm,thick] (1,0) circle[radius=2.4pt];
\draw[warm,thick] (2,0) circle[radius=2.4pt];
\draw[warm,thick] (5,0) circle[radius=2.4pt];
\fill[ink] (6,0) circle[radius=2.5pt];
\fill[ink] (7,0) circle[radius=2.5pt];
\fill[ink] (8,0) circle[radius=2.5pt];
\draw[warm,thick] (11,0) circle[radius=2.4pt];
\draw[warm,thick] (0,1) circle[radius=2.4pt];
\fill[accent!12] (1,1) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (1,1) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[accent!12] (2,1) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (2,1) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[accent!12] (3,1) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (3,1) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[ink] (4,1) circle[radius=2.5pt];
\fill[ink] (5,1) circle[radius=2.5pt];
\fill[ink] (7,1) circle[radius=2.5pt];
\draw[warm,thick] (8,1) circle[radius=2.4pt];
\fill[ink] (9,1) circle[radius=2.5pt];
\draw[warm,thick] (10,1) circle[radius=2.4pt];
\fill[ink] (1,2) circle[radius=2.5pt];
\fill[ink] (8,2) circle[radius=2.5pt];
\fill[ink] (9,2) circle[radius=2.5pt];
\fill[ink] (1,3) circle[radius=2.5pt];
\fill[ink] (2,3) circle[radius=2.5pt];
\fill[ink] (10,3) circle[radius=2.5pt];
\fill[accent!12] (1,4) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (1,4) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[accent!12] (2,4) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (2,4) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[accent!12] (3,4) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (3,4) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[ink] (5,4) circle[radius=2.5pt];
\fill[ink] (8,4) circle[radius=2.5pt];
\fill[ink] (11,4) circle[radius=2.5pt];
\fill[ink] (0,5) circle[radius=2.5pt];
\draw[warm,thick] (1,5) circle[radius=2.4pt];
\fill[ink] (2,5) circle[radius=2.5pt];
\fill[ink] (4,5) circle[radius=2.5pt];
\fill[ink] (6,5) circle[radius=2.5pt];
\fill[ink] (8,5) circle[radius=2.5pt];
\fill[ink] (9,5) circle[radius=2.5pt];
\draw[warm,thick] (10,5) circle[radius=2.4pt];
\fill[accent!12] (1,6) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (1,6) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[accent!12] (2,6) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (2,6) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[accent!12] (3,6) ++(-.49,-.49) rectangle ++(.98,.98);
\fill[accent] (3,6) ++(-3.15pt,-3.15pt) rectangle ++(6.3pt,6.3pt);
\fill[ink] (6,6) circle[radius=2.5pt];
\draw[warm,thick] (8,6) circle[radius=2.4pt];
\fill[ink] (11,6) circle[radius=2.5pt];
\fill[ink] (0,7) circle[radius=2.5pt];
\draw[warm,thick] (1,7) circle[radius=2.4pt];
\draw[warm,thick] (2,7) circle[radius=2.4pt];
\draw[warm,thick] (4,7) circle[radius=2.4pt];
\fill[ink] (7,7) circle[radius=2.5pt];
\fill[ink] (8,7) circle[radius=2.5pt];
\fill[ink] (9,7) circle[radius=2.5pt];
\fill[ink] (10,7) circle[radius=2.5pt];
\end{tikzpicture}
\space% End tables/batch-matrix.tex

{\small
\textcolor{ink}{$\bullet$}\enspace Input edge \qquad
\textcolor{accent}{\rule{5pt}{5pt}}\enspace Input edge in the lower witness
\qquad \textcolor{warm}{$\circ$}\enspace Added edge}
\end{center}

\noindent
The nine squares in the figure belong to rows $1,4,6$ and columns
$9,10,11$. All nine edges are present in the input. In contrast,
the seed of the following construction uses the extra edges
$(1,16),(5,9),(7,9),(7,10)$. It would be invalid to infer the
lower bound from that seed alone.

\subsection{The schedule and its collision costs}
At every step the old witnesses see all three pins \emph{before}
the new labels are introduced. Each new label is joined to precisely
those pins among the old positions. The last columns charge each
same-side pair the first time both of its labels exist.
\begin{center}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.92\linewidth}{@{\extracolsep{\fill}}rllllr@{}}
\toprule
Step & Pins & Old witnesses & New labels & Left & Right\\
\midrule
% Begin tables/batch-ledger.tex
$0$ & \multicolumn{3}{l}{Seed $\{1,5,7\}\times \{9,10,16\}$} & $3$ & $3$\\
$1$ & $9,10,16$ & $1,5,7$ & $0,4,6$ & $12$ & $0$\\
$2$ & $1,5,7$ & $9,10,16$ & $8,12,17,18$ & $0$ & $18$\\
$3$ & $9,16,17$ & $1,5,7$ & $2$ & $6$ & $0$\\
$4$ & $9,10,18$ & $1,5,7$ & $3$ & $7$ & $0$\\
$5$ & $1,4,6$ & $9,10,16$ & $11$ & $0$ & $7$\\
$6$ & $0,1,4$ & $9,10,16$ & $13$ & $0$ & $8$\\
$7$ & $0,5,6$ & $9,10,16$ & $14$ & $0$ & $9$\\
$8$ & $0,1,7$ & $9,10,16$ & $15$ & $0$ & $10$\\
$9$ & $0,4,6$ & $9,10,16$ & $19$ & $0$ & $11$\\
% End tables/batch-ledger.tex
\midrule
& \multicolumn{3}{l}{Total over the two shores} & $28$ & $66$\\
\bottomrule
\end{tabular*}
\end{center}
For example the four new right labels at step 2 contribute
$4\cdot3+\binom42=18$ pairs. The last term counts collisions within
one batch. The 51 edges of the template comprise the nine seed
edges and three for each of the fourteen new labels.

\clearpage
\subsection{The probability argument}
Take a cut of an $N$-vertex graph retaining at least half its edges.
Pad both shores to $N$ with isolated vertices. This cannot introduce
K055. Let $m>0$ be the number of edges of the cut and denote the
side-preserving labelled homomorphism counts of $K_{3,3},K_{2,3}$
and $K_{3,2}$ by $W,L,R$ respectively. Repetitions are allowed.

Sample the seed homomorphism uniformly. Given the past, draw each
new image independently and uniformly from the common neighbourhood
of the pin images. Every labelled $K_{3,3}$ in the running template
has a uniform homomorphism as its marginal. Indeed a newly completed
one must use the pins on the opposite shore. Extend its old same-side
labels to a triple of old witnesses. By induction, given just the pins,
the images of that triple are independent uniform choices from their
common neighbourhood. The fresh randomness uses only the pins, so the
same product law holds for the new triple. This proves the invariant.

For a left update write $y$ for the ordered pin images and $d(y)$ for
their common degree. Their marginal is $d(y)^3/W$. Given the full past,
a collision with any specified earlier left label has probability at
most $1/d(y)$ on the support. Averaging gives
$\sum_y d(y)^2/W=L/W$. The same calculation holds for a pair in the
seed and, by sequential exposure, within a batch. Right updates cost
$R/W$. We never condition on earlier success. An injective template
would contain the target. Thus avoidance implies
\[
 W\le 28L+66R,\qquad
 \max(L,R)\le N W^{2/3},\qquad
 W\ge \frac{(\sum_y d(y))^3}{N^6}\ge \frac{m^9}{N^{12}} .
\]
The second bound uses H\"older on $N^3$ ordered triples. The last uses
$\sum_y d(y)=\sum_{v\ {\rm left}}d_v^3\ge m^3/N^2$.
Hence $m\le94^{1/3}N^{5/3}$. In either dominant branch, with $u$ the
log coordinate for the larger collision count and $w$ for $W$,
\[
 \tfrac19(9x-12n-w)+\tfrac13(w-u)+\tfrac19(3u-3n-2w)
 =x-\tfrac53 n .
\]

\subsection{A matching construction for the original graph}
For a power of two $q$, use two copies of $\mathbb F_{q^2}\times
\mathbb F_q^\times$. Join $(x,a)$ and $(y,b)$ if $M(x+y)=ab$,
where $\bar z=z^q$ and $M(z)=z\bar z$. Every vertex has degree
$q^2-1$. If three distinct left vertices have a common neighbour,
their first coordinates $x_i$ are distinct. Put $z=(x_1+y)^{-1}$,
$d_i=x_i-x_1$. Division by the first norm equation gives
\[
 M(z)+\operatorname{Tr}(z/\bar d_i)
       =(a_i/a_1-1)/M(d_i),\qquad i=2,3 .
\]
Subtracting gives a nonzero linear functional of $z$ fixed at a
constant, since $d_2\ne d_3$ and $z+\bar z$ is nonzero off
$\mathbb F_q$. On that line $z=z_0+th$, the first equation is quadratic
with leading coefficient $M(h)\ne0$. There are at most two solutions,
each determining $y,b$. Thus the graph avoids $K_{3,3}$ and hence K055.
Its $2q^2(q-1)$ vertices and $q^2(q-1)(q^2-1)$ edges, with padding
between successive orders, prove $\operatorname{ex}(N,\mathrm{K055})
=\Theta(N^{5/3})$. This also verifies the other $K_{3,3}$ lower
witnesses on page~\pageref{p:index}.
% End chapters/batch21.tex
\clearpage
% Begin chapters/lp21.tex
\section{Seven linear programs with one decisive cut}\label{sec:sevenlp21}
In each calculation the final dual has positive coefficients only on the
density row and the rows of one construction. Each endpoint has a
constant-factor proof. Vertex lists below use the original zero-based
labels, rows first and then columns. A cycle closes by returning to its
first vertex.

\subsection{Three subdivisions with a marked pair}\label{p:spokes}\label{p:B028}\label{p:K009}\label{p:K025}
In B028, K009 and K025 every row has two ones. Suppressing each row
gives a graph $J$ on the columns. The column pairs are distinct. For
each four-element set $R$ below, every edge of $J$ meets $R$.
Exactly one lies inside $R$. We call its endpoints the marked pair.
The second table lists every remaining column except the full centre
and gives all its missing neighbours in $R$. These data recover $J$.

\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Input & $R$ & Marked pair (row) & Full centre\\
\midrule
B028 & $15,16,21,23$ & $21,23$ (0) & $22$\\
K009 & $18,19,22,23$ & $22,23$ (1) & $24$\\
K025 & $16,18,23,24$ & $16,23$ (8) & $19$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}ll@{}}
\toprule
Input & $v\mapsto R\setminus N_J(v)$\\
\midrule
B028 & $17\mapsto\{21,23\},\ 18\mapsto\{23\},\ 19\mapsto\{21\},\
          20\mapsto\{21,23\}$\\
K009 & $20\mapsto\{22\},\ 21\mapsto\{23\},\ 25\mapsto\{18,19\},\
          26\mapsto\{18,19\},\ 27\mapsto\{23\}$\\
K025 & $17\mapsto\{24\},\ 20\mapsto\{18\},\ 21\mapsto\{18,24\},\
          22\mapsto\{23\}$\\
\bottomrule
\end{tabular}
\end{center}

These are the hypotheses of Proposition 39.2. The following count
isolates the role of the one full centre. It requires neither the
candidate Theorem 45.1 nor Lemma 45.3.

\paragraph{Degree reduction.}
Fix one of the three subdivisions $F$. Take a cut of an $F$-free
host retaining at least half its edges. Maximize $e/N^{7/5}$ over
nonempty subgraphs of the cut, using $N,e$ for the selected order and
edge count. Put $D=e/N$. It suffices to show $D=O(N^{2/5})$.
If $q>0$ vertices have degree above $KD$, $K=256$, retain them
together with a uniform $q$-subset of the other vertices. Indeed,
$q\le 2N/K$. Each edge touching a high vertex survives with probability
at least $q/N$. Every sample has at most $e(2q/N)^{7/5}$ edges.
Thus at most $2^{7/5}(q/N)^{2/5}e<e/2$ edges touch high vertices.
Delete these edges. The graph $G=(X,Y)$ now has at least $ND/2$
edges and maximum degree at most $KD$, also when $q=0$. We may
assume $D^3>C_*N$ with $C_*$ a sufficiently large fixed constant.

\paragraph{Weighted mass.}
A pair of distinct vertices on one side is light if its codegree lies in
$[1,40]$. Every ten vertices in a neighbourhood contain a light pair.
Otherwise assign the at most ten vertices of $J$ to them and choose
the at most eighteen subdividing vertices greedily and distinctly.
Double counting ten-subsets gives $\Omega(u^2)$ light pairs among any
$u\ge10$ vertices in a neighbourhood.

Let $P(c,y)$ count paths $c,z,a,y$ with $c,a\in X$, $z,y\in Y$, and
both $ca$ and $zy$ light. Their sum is $\Omega(ND^3)$. Indeed the
vertices of degree at least $D/4$ in $Y$ carry at least $ND/4$
incidences. Each such $z$ supplies $\Omega(D^2)$ light pairs $c,a$
in its neighbourhood, giving $\Omega(ND^2)$ triples by the degree cap.
There are $O(ND)$ incidences $(a,z)$, each supporting $O(D)$ choices of
$c$. Thus $\Omega(ND)$ of them support $\Omega(D)$ choices.
Grouping again by $a$ gives $\Omega(N)$ vertices each with $\Omega(D)$
such neighbours $z$. Choose a light ordered pair $z,y$ among them,
then any supported $c$.

Discard $c$ with fewer than $\epsilon D^2$ light partners and pairs
$(c,y)$ with $P(c,y)<\eta D^3/N$. The lost mass is at most
$(40K\epsilon+\eta)ND^3$. Choose $\epsilon,\eta$ sufficiently small,
then $C_*$ sufficiently large. At a retained pair there are at least
$P(c,y)/40$ distinct intermediates $a$, by lightness of $ca$. They
lie in $N_G(y)$. Their ordered light pairs give $\Omega(P(c,y)^2)$
pairs of paths. Those using the same first colour $z$ cost at most
$40P(c,y)$ by lightness of $zy$. Each surviving pair gives a full
centre $c$ with two marked roots joined through $y$ and distinct leg
colours. Give it weight $1/P(c,y)$ using the original count. The total
weight is $\Omega(ND^3)$. Append two further light partners of $c$ as
roots with fresh leg colours. Each old colour excludes at most $KD$
partners, leaving $\Omega(D^2)$ choices per step. All labels are
distinct. The ordered configurations have mass $W=\Omega(ND^7)$.

\paragraph{Completing the other centres.}
Call a triple of roots deficient if at most $64(1+KD)$ possible centres
support three light legs to them in distinct colours. If all four triples
in a configuration were nondeficient, assign each remaining column to a
triple containing its neighbours, omitting any one of its missed roots.
An old centre-side vertex forbids one centre, and an old colour forbids
at most $KD$ possible centres. There are fewer than 64 old labels even
with the extra legs. Hence one could greedily embed $F$, a contradiction.
Different columns may request the same triple, as do 21 and 27 of K009.

For a deficient triple omitting a marked root, choose the triple and
centre in $O(N^3D)$ ways, their leg colours in at most $40^3$ ways
and $y$ next to the retained marked root in $O(D)$ ways. The missing
path has at most $P(c,y)$ choices, cancelling its weight. For a deficient
triple omitting an unmarked root, choose the marked path in $O(ND^2)$
ways, the third root in $O(N)$ ways and the centre in $O(D)$ ways.
The retained leg colours have bounded multiplicity. The last leg has
$O(D^2)$ choices and each weight is at most $N/(\eta D^3)$.
Both counts yield $W=O(N^3D^2)$, hence $D^5=O(N^2)$.

\paragraph{Host and dual.}
In local logarithmic coordinates for $e,N,D,W$ we have
\[
 (x-n-d)+\tfrac15(n+7d-w)+\tfrac15(w-3n-2d)=x-\tfrac75 n .
\]
After projection to the original sequence take $n=1$, $x=1+\delta$,
$d=\delta$. Proposition 39.5 allows the private coordinate
$w=1+7\delta$, since $5\delta\le2$ implies $w\le3+2\delta$.
No stationary moment is identified with the count on the selected
subgraph. The square cut has zero final multiplier for all three
records. Their upper bounds are $O(N^{7/5})$.

\subsection{Four programs using one-position updates}\label{p:rolling}
We use the single-position argument in Chapter 36. For the target to
be embedded take a cut with $e_0$ edges retaining at least half the
host edges and prune degrees below $D=e_0/(2N)$. The remaining edge
count $e$ satisfies $ND\le e\le2ND$. Start a walk on a fixed shore
according to the law $d_v/e$ and at each step choose a uniform neighbour.
Every oriented edge at its prescribed parity is uniform. A segment
$(u,v,w)$ has mass $1/(e d_v)$. Redrawing the middle image conditional
on the endpoints preserves the path law by factorization of the
transition probabilities.

A previously exposed label may depend on the whole active path. Bound the
conditional probability of hitting it by the largest atom for the given
endpoints. Averaging with the unconditional endpoint law cancels the
denominator and gives
\[
 \Pr(\text{one specified old image is hit})
 \ \le\ \frac1e\sum_{u,w}\max_{v\sim u,\,v\sim w}d_v^{-1}
 \ \le\ \frac{N^2}{eD},
\]
where empty maxima are zero. The seed and each uniform neighbour added
at the front of a path cost at most $1/D$ per earlier comparison.
No step conditions on previous injectivity.

For a sweep from an old row $(x_0,\ldots,x_{m-1})$, prepend a uniform
neighbour $y_0$ of $x_0$, then replace $x_i$ by $y_{i+1}$ between $y_i$
and $x_{i+1}$ for $0\le i\le m-2$. Drop the last old position.
Reversibility and the update law leave a stationary new row. The union
contains every edge $x_i y_i$, including the last. Any old row remains
available with its original marginal, even if it has been used before.
The order of the program is fixed before the draws.

A union of paths covering the forbidden target cannot have an injective
outcome. A union bound gives $1\le A/D+B N^2/(eD)$ for constants
depending only on the finite program. Either $D\le2A$ or
$eD\le2BN^2$. In the first case $e\le2ND$ gives $eD=O(N^2)$ as well.
Thus $e^2\le2NeD=O(N^3)$. The projected log identity is
\[
        \tfrac12(x-n-d)+\tfrac12(x+d-2n)=x-\tfrac32 n .
\]

\paragraph{Finite sweeps.}
Label position $j$ of row $i$ by $im+j$. The template has horizontal
path edges and vertical edges to the same position of the specified
parent. The table records all omitted template edges after applying
the injection to the input.

\begin{center}\small
\begin{tabular}{@{}lclll@{}}
\toprule
Input & $m$ & Parents of rows $1,2,\ldots$ & Edges used & Omitted edges\\
\midrule
B031 & 4 & $0,0,0,1,2,4,6$ & $50/52$ & $(2,10),(24,25)$\\
H036 & 5 & $0,0,0,1$ & $38/40$ & $(2,17),(3,8)$\\
H041 & 5 & $0,0,0,1$ & $37/40$ & $(3,13),(7,22),(8,9)$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{J012 and the three-edge reduction.}\label{p:J012}
The path $(0,14,8,24)$ has internal neighbourhoods $\{0,8\}$ and
$\{14,24\}$. Replace it by the new edge $(0,24)$, leaving 23 labels
and 36 edges. On the active path $0,\ldots,7$, update positions
$(1,3,5,2,4,6)$ three times in succession, then $1,3$. Assign fresh
labels $8,\ldots,27$ in order. The last frame is
$(0,26,23,27,24,22,25,7)$. The union has 47 edges and contains the
reduced graph, with $(0,24)$ sent to $(0,20)$. By Lemma 34.1, restoring
the three-edge path costs $O(\operatorname{ex}(N,C_4))=O(N^{3/2})$.
Thus this reduction is used only for the scalar bound at $3/2$.
It need not preserve a shared moment for $1/3<\delta\le1/2$.

\clearpage
\paragraph{Injection vectors.}
Each first line gives the images of the original rows and the next gives
the images of the columns, both in increasing label order. A dash denotes
a deleted label. Checking consecutive positions and vertical edges in
the sweeps, or the union of the 21 frames for J012, verifies coverage.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
\phantomsection\label{p:B031}B031 & $7,15,11,27,18,28,22,16,20,25,2,9,5,30,13,0$\\
     & $4,14,21,29,10,17,1,19,6,8,31,26,23,12,24,3$\\
\phantomsection\label{p:H036}H036 & $1,3,5,14,9,19,7,21,12,10,17,15,23$\\
     & $22,6,11,8,24,18,4,13,20,2,0,16$\\
\phantomsection\label{p:H041}H041 & $5,3,12,9,14,17,7,1,19,10,23,15,21$\\
     & $20,6,13,8,22,2,11,4,0,16,18,24$\\
J012 & $0,19,11,12,24,17,2,13,\text{--},18,23,4$\\
     & $9,7,\text{--},10,14,3,22,21,16,15,27,1,20$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Matching tests in the original input}
All seven lower witnesses are in the input before any compression
or addition of template edges. By Theorem 41.1, an $F$ containing
$C_{2r}$ satisfies
$\operatorname{ex}(N,F)\ge\operatorname{ex}(N,C_{2r})$.
For $r=2,3$, take the incidence graph of points and affine lines of
$\mathbb F_q^r$ in the $q$ directions $(1,a,\ldots,a^{r-1})$.
Two points determine at most one line. In a six-cycle the three directions
would have to be distinct and linearly dependent, impossible in dimension
three by the Vandermonde determinant. Thus for $r=2,3$ respectively this
graph avoids $C_{2r}$ and has $2q^r$ vertices and $q^{r+1}$ edges.
Choosing the largest power of two with $2q^r\le N$ and padding gives
the claimed lower order for every sufficiently large $N$.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Input & Cycle in $F$ & Conclusion for $\operatorname{ex}(N,F)$\\
\midrule
B028 & $0,23,6,22,13,21$ & $\Omega(N^{4/3})$, $O(N^{7/5})$\\
K009 & $1,23,5,24,13,22$ & $\Omega(N^{4/3})$, $O(N^{7/5})$\\
K025 & $8,23,0,19,12,16$ & $\Omega(N^{4/3})$, $O(N^{7/5})$\\
B031 & $0,23,4,24$ & $\Theta(N^{3/2})$\\
H036 & $0,14,2,23$ & $\Theta(N^{3/2})$\\
H041 & $0,14,7,21$ & $\Theta(N^{3/2})$\\
J012 & $1,13,7,20$ & $\Theta(N^{3/2})$\\
\bottomrule
\end{tabular}
\end{center}

The independent linear programming check reconstructs the suppressed
graphs, the temporary paths of each sweep, every update, every required
edge, the lower cycles and both sets of active dual coefficients. Its 43
negative tests apply to decoded mathematical data after authenticating
the original certificates. No stored exactness claim is needed.
% End chapters/lp21.tex
\clearpage% Begin chapters/path21.tex
\subsection{Why the three-edge reduction is safe in J012}

Here the reduction is a useful test of what may be shared across
different parts of a proof. The input has degree-two vertices 14 and 8.
Compressing the path on the left yields one edge of the reduced graph.
The square on the right already occurs in the original graph.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,font=\small\sffamily,
   v/.style={circle,draw=ink,inner sep=0pt,minimum size=6mm,fill=white},
   w/.style={v,draw=accent,fill=accent!9}]
 \node[v](a) at (0,0){0}; \node[w](b) at (1,0){14};
 \node[w](c) at (2,0){8}; \node[v](d) at (3,0){24};
 \draw[accent](a)--(b)--(c)--(d);
 \draw[->,muted](3.6,0)--(4.6,0);
 \node[v](u) at (5.2,0){0};\node[v](v) at (7,0){24};
 \draw[warm,dashed](u)--(v);
 \node[w](e) at (9,.6){1};\node[v](f) at (10.6,.6){13};
 \node[w](g) at (10.6,-.6){7};\node[v](h) at (9,-.6){20};
 \draw[accent](e)--(f)--(g)--(h)--(e);
 \node[muted] at (1.5,-1.28){Original path};
 \node[muted] at (6.1,-1.28){Temporary edge};
 \node[muted] at (9.8,-1.28){Original square};
\end{tikzpicture}
\end{center}

Let $F'$ denote the compressed graph. Call an edge in the host usable
if it has 24 alternative three-edge paths with pairwise disjoint
interiors. A copy of $F'$ on usable edges extends to the original
25-vertex input. Only 21 vertices of that copy other than the two
endpoints could block the alternatives at its distinguished edge.

For each other edge take a maximal collection of such paths. Its
interiors form a set of at most 46 vertices. Retain vertices randomly
and independently with probability $1/2$, keeping an unusable edge
only when its endpoints survive and its set is missed. A surviving
four-cycle would provide a path missing the blocking set of any
one of its edges. Hence the expected number of retained edges is
at most $\operatorname{ex}(N,C_4)$. Every unusable edge is retained
with probability at least $2^{-48}$. It follows that
\[
 \operatorname{ex}(N,\mathrm{J012})
 \le\operatorname{ex}(N,F')+2^{48}\operatorname{ex}(N,C_4)
 =O(N^{3/2}).
\]
This verifies the finite cost in Lemma 34.1 at precisely the scale
needed. Deleting these edges could change a fourth moment at this
scale. The final dual for J012 uses no such moment.

\subsection{The first sweep in B031}

The first two rows of B031's template show why the old vertices must
still count when a draw is made. The left-to-right replacement sequence
and the resulting two rows are
\[
\begin{array}{r@{\quad}l}
\text{Prepend}&4,0,1,2,3\\
\text{Redraw}&4,5,1,2,3\\
             &4,5,6,2,3\\
             &4,5,6,7,3\\
\text{Drop the endpoint}&4,5,6,7
\end{array}
\qquad
\begin{tikzpicture}[baseline=-7mm,x=11mm,y=-11mm,thick,font=\small\sffamily]
  \draw[muted](0,0)--(3,0);
  \draw[accent](0,1)--(3,1);
  \foreach \x in {0,...,3}{
   \draw[accent](\x,0)--(\x,1);
   \node[draw=muted,fill=white,circle,inner sep=1.5pt,minimum size=5mm] at (\x,0){\x};
   \node[draw=accent,fill=paper,circle,inner sep=1.5pt,minimum size=5mm] at (\x,1){\the\numexpr4+\x\relax};
  }
\end{tikzpicture}
\]
When label 7 is drawn between 6 and 3, label 0 is no longer on
the active path. Its image could still be hit. The estimate on
page~\pageref{p:rolling} bounds a collision against that old image
without imposing any independence on it. The construction uses
row zero again for its next two sweeps.
% End chapters/path21.tex
\clearpage
{\linespread{1.04}\selectfont\setlength{\parskip}{1.5pt}% Begin chapters/block21.tex
\section{Eight joint redraw certificates}\label{p:joint}

The records J010, J020, J029, K005, K013, K040 and K065 have upper
exponent $13/8$. The upper exponent for K044 is $26/15$. All eight
estimates have a constant factor. We verify the hypotheses of
Theorem~42.2 and give the argument in the two cases needed
here. There is no claim of equality.

\subsection{Two reflection certificates}

For $r=4,5$ put $\bar i=2r-1-i$. Use the crown $H_r$ on rows
$0,\ldots,r-1$ and columns $r,\ldots,2r-1$ with precisely the edges
$i\bar j$ for $i\ne j$. Set $m=r(r-1)$. For distinct rows $p,q$, the
involution swapping $p,q$ and $\bar p,\bar q$ fixes the remaining set $S$.
Its two moving halves $\{p,\bar q\}$ and $\{q,\bar p\}$ have no edges
between them. The fold $pq$ sends $p$ to $q$ and $\bar q$ to $\bar p$
and fixes the rest. The following words, applied from left to right,
contract every edge to one edge. The counts include the initial graph.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
$r$ & Fold word & Successive edge counts & Final edge\\
\midrule
4 & \texttt{32 31 01 03 21} & $12,7,5,4,2,1$ & $(1,7)$\\
5 & \texttt{43 42 41 10 41 20 30} & $20,13,10,7,6,3,2,1$ & $(0,5)$\\
\bottomrule
\end{tabular}
\end{center}

For completeness, take a bipartite host of shore sizes $N,N$ and $E>0$
edges. Let $t(T)$ be the probability that a uniform independent assignment
respecting shores satisfies the edge set $T\subseteq E(H_r)$. For either
fold $\rho$ and its opposite $\rho'$, conditioning on $S$ gives
\[
 t(T)^2\le t(\rho^{-1}T)t((\rho')^{-1}T),
 \qquad |\rho^{-1}T|+|(\rho')^{-1}T|=2|T|.
\]
Indeed the two moving halves are conditionally independent, so
Cauchy--Schwarz duplicates each half in turn, with the fixed indicators
unchanged. Every $t(T)>0$. A maximizer of
$\log t(T)-(|T|/m)\log t(E(H_r))$ has both inverse images maximizing
as well. Taking inverse images in reverse word order ends at either the
empty or the full edge set, both of value zero. Evaluating on one edge
gives the following lower bound for the number $W$ of shore-preserving
homomorphisms of the crown, as in Lemma~37.2.
\[
 W\ge N^{2r-2m}E^m.
\]

Let $\mu$ be the uniform law on these maps. On either shore start from
an arbitrary pair of positions. For every missing position $p$, fold it
towards one selected position $q$ of the pair, fixing the other as an
anchor. On the column shore use the corresponding opposite orientation.
The inverse image enlarges the current set by $p$. If its images agree
with probability $b$, then after this enlargement the probability is at
least $b^2$. Indeed, given $X_S$, the two halves have independent
reflected laws and the fixed anchor prescribes the same image on both.
Conditional squaring followed by Jensen's inequality proves the claim.
This is the direct case of Lemma~37.3. The route has $r-2$ steps. The
stored words for all $r(r-1)$ same-shore pairs were also checked directly.

\subsection{A new endpoint against the whole past}

A bag assigns formal labels to the $2r$ positions of $H_r$. Start with
the positions themselves and retain all bags, taking $J$ to be the union
of all their edges. At each prescribed parent replace the two endpoints
$U=\{p,\bar q\}$ of one edge by distinct fresh labels. The exterior
neighbourhood of $U$ consists of precisely the $2r-4$ positions of $S$
for the reflection above. In particular the only other moving positions
are the two mirror endpoints.

Sample the first bag from $\mu$. Given the entire history, draw the two
new images jointly, uniformly over ordered pairs compatible with the
boundary and the internal edge. The parent pair ensures positive support.
There are no constraints between the two moving halves. Thus the kernel
is the conditional law under $\mu$ given the entire exterior, and also
given the boundary alone. Since the parent is predetermined, induction
gives the unconditional law $\mu$ on every bag, including when several
updates use the same parent. This realizes a homomorphism $J\to G$
without conditioning on earlier success.

Write $\eta$ for the largest probability of any same-shore pair collision
in a single bag. Fix a fresh endpoint $y$, an arbitrary older label on
the same shore with image $Z$, and let $T$ denote the parent's boundary
images. Put $p_v(t)=\Pr_\mu(X_y=v\mid X_S=t)$. Conditional on the history
the collision probability is $p_Z(T)$. Consequently
\[
 \Pr(Y_y=Z)^2
 \le \mathbb E\!\left[\sum_v p_v(T)^2\right]
 =\Pr_\mu(X_y=X_{\sigma y})\le\eta .
\]
The inequality follows from Jensen and $p_Z^2\le\sum_v p_v^2$.
The equality uses the parent's marginal and conditional independence
of the reflected halves. It holds even if $Z$ was created outside the
parent. The two new endpoints lie on opposite shores, so all possible
collisions are covered by this argument and the initial bag estimate.
These are the specializations of Lemmas~42.3 and~42.5.

If the input $F$ embeds in $J$ and the host is $F$-free, every draw
must have a collision. For $L=|V(J)|$ and $M=\binom L2$, the union
bound yields $1\le M\sqrt{\eta}$. Propagation along $r-2$ anchored
steps implies that a whole shore collapses with probability at least
$c=M^{-2^{r-1}}$.

\subsection{Restoring arbitrary hosts and checking the LP}

Set $\beta=2-(r-1)/(m-r)>1$. Starting with a nonempty $F$-free
graph on $n$ vertices with $e_0$ edges, take a cut retaining at least
half its edges. Choose a subgraph maximizing $e/N^\beta$, counting
both shores in $N$. Of its vertices let $s$ exceed degree $Ke/N$,
where $K\ge4$. If $s>0$, retain them and $s$ other vertices chosen
uniformly without replacement. Each of the $h$ edges incident with
a high-degree vertex survives with probability at least $s/N$.
Maximality implies
\[
 h\le 2^\beta(s/N)^{\beta-1} e
 \le 2^\beta(2/K)^{\beta-1}e\le e/2
\]
for fixed sufficiently large $K$. The case $s=0$ needs no deletion.
Remove these $h$ edges, keep all vertices and pad both shores to $N$
by isolates. The resulting host satisfies
$\Delta\le 2KE/N$ and $E/N^\beta\ge e_0/(4n^\beta)$, as in
Lemma~37.6. The padding cannot create a target copy, since all these
targets have positive minimum degree.

Both possible shore collapses now give the same estimate,
\[
 cN^{2r-2m}E^m\le cW\le N\Delta^r\le (2K)^r E^r N^{1-r},
 \qquad
 E^{m-r}\le (2K)^r M^{2^{r-1}}N^{2m-3r+1}.
\]
This proves the asserted constant-factor bounds. In the local
exponent calculation, the homomorphism row and the collapse row
have weights $1/(m-r)$ each. The resulting projected inequalities
are $8x\le13$ and $15x\le26$ respectively, for normalized edge
exponent $x$. In every archived final LP the only positive multiplier
is $1/(m-r)$ on this projected row. The remaining 22 multipliers
are zero. No identification of auxiliary moments from different
hosts is needed for these conclusions.

\subsection{The eight explicit embeddings}

The table records $s$ updates and a union with $L$ vertices. A minus sign
means the injection interchanges shores, as ordinary containment allows.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrc@{}}
\toprule
Record & Rows & Columns & $e(F)$ & $r$ & $s$ & $L$ & $e(J)$ & Direction\\
\midrule
J010 & 9 & 9 & 27 & 4 & 6 & 20 & 42 & $+$\\
J020 & 10 & 8 & 29 & 4 & 6 & 20 & 42 & $-$\\
J029 & 9 & 9 & 27 & 4 & 6 & 20 & 42 & $+$\\
K005 & 9 & 9 & 27 & 4 & 7 & 22 & 47 & $+$\\
K013 & 11 & 11 & 33 & 4 & 8 & 24 & 52 & $+$\\
K040 & 10 & 9 & 30 & 4 & 9 & 26 & 57 & $-$\\
K044 & 10 & 8 & 35 & 5 & 6 & 22 & 62 & $-$\\
K065 & 12 & 12 & 36 & 4 & 8 & 24 & 52 & $+$\\
\bottomrule
\end{tabular}
\end{center}
Start from bag zero. The $j$th item $h/xy$ below, with $j$ counted
from one and $x,y$ single digits, copies bag $h$ and replaces positions
$x,y$ by labels $2r+2j-2,2r+2j-1$ in that order. Each update adds
$2r-3$ edges. In each entry the two lists following the schedule are
the images of the target rows and columns in the matrix order of the
corresponding evidence file. For example, in J010 the second step
uses parent one. Its position zero still has label 8, so the new
column label 11 is adjacent to 8. This covers the edge of row 4
and column 5 of the input, using zero-based indices.

\begingroup\small
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:J010}\textbf{J010}\quad\texttt{0/04 1/15 2/04 3/15 4/04 5/15}\par
$(0,10,14,16,8,18,3,1,2)\quad (17,7,4,9,6,11,5,13,19)$
\end{minipage}\par
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:J020}\textbf{J020}\quad\texttt{0/05 0/06 0/14 0/15 0/24 0/35}\par
$(6,5,17,7,19,15,11,4,9,13)\quad (10,14,1,16,0,3,2,18)$
\end{minipage}\par
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:J029}\textbf{J029}\quad\texttt{0/04 0/05 1/06 1/14 2/15 4/27}\par
$(0,12,3,10,16,14,18,2,1)\quad (9,19,17,13,4,15,6,7,5)$
\end{minipage}\par
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:K005}\textbf{K005}\quad\texttt{0/04 1/05 2/06 3/14 4/15 5/17 6/24}\par
$(1,14,2,20,18,16,10,12,3)\quad (7,19,11,17,13,21,15,6,9)$
\end{minipage}\par
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:K013}\textbf{K013}\quad\texttt{0/04 1/15 2/04 3/15 4/04 5/15 6/04 7/15}\par
$(1,12,8,20,3,0,10,18,16,2,22)\quad (15,11,7,17,23,21,6,4,19,9,5)$
\end{minipage}\par
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:K040}\textbf{K040}\quad\texttt{0/04 1/05 2/06 3/14 4/15 5/17 6/24 7/26 8/27}\par
$(23,15,13,11,9,7,21,19,25,6)\quad (14,2,3,20,18,22,16,24,12)$
\end{minipage}\par
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:K044}\textbf{K044}\quad\texttt{0/05 0/07 0/08 0/16 0/26 0/35}\par
$(11,5,17,7,15,19,21,9,8,6)\quad (0,1,12,18,16,2,4,3)$
\end{minipage}\par
\noindent\begin{minipage}{\linewidth}
\phantomsection\label{p:K065}\textbf{K065}\quad\texttt{0/04 1/15 2/04 3/15 4/04 5/15 6/04 7/15}\par
$(1,3,10,8,16,20,22,2,12,18,0,14)\quad (21,5,17,7,13,23,6,19,15,11,9,4)$
\end{minipage}\par
\endgroup

The maps are injective and cover all 244 input edges. The block verifier checks the 56 steps, the local and projected LPs,
and 104 negative tests. On each of the 15 nonempty ordered two-by-two
hosts it tests the kernel, child marginal and mirror identities for one
representative update of each crown.
% End chapters/block21.tex
\par}
\clearpage
% Begin chapters/reductions21.tex
\section{Five reductions and their child proofs}\label{p:children}

For H008, J041, K015 and K060, the last step in the base certificate
descends to a whole-graph \texttt{diagram}. The older A1 policy
withheld that importer, even when the surrounding lifts and gluings
were admissible. The four complete final conclusions also lack
matching A2 entries. K070 uses a separate residual cut with a
rank-three child. In particular its reference is the batch argument
of Chapter 28, together with Chapter 5. A generic reference to the
marginal rule would leave the actual child unexamined.

We prove each final upper bound with a constant factor. Only the
last improvement and all its necessary descendants are used. Earlier
alternative upper bounds supply no premises. All copies required in the conclusions are
injective ordinary subgraphs.

\subsection{Common reductions and the labels they act on}

Label the rows from zero and then the columns. In the table $L$
deletes the indicated opposite roots and then peels the labels in
brackets in order. $G_j$ removes a cycle of length $j$ except for
its shared edge. A superscript $+$ adds this edge before splitting.
Read left to right, retaining the \emph{original} labels throughout
this table. The last two columns give the innermost and final powers.

\begin{center}
\small
\begin{tabular}{@{}llcc@{}}
\toprule
Key & Reductions from the input & Child & Final\\
\midrule
H008 & $L(11,19),\ L(12,3)[10,1],\ G_4^+(15,9),$ & $3/2$ & $7/4$\\
     & $G_4(20,5),\ G_4(18,5)$ &&\\
J041 & $G_4(11,12),\ G_4(21,3),\ G_4(21,7),\ G_6^+(16,9)$ & $3/2$ & $3/2$\\
K015 & $G_4^+(4,18),\ L(5,14)[0,13],$ & $45/29$ & $71/42$\\
     & $G_4(6,18),\ G_4^+(2,19)$ &&\\
K060 & $L(3,15)[6,7]$ & $17/11$ & $27/16$\\
K070 & $L(0,10)$ & $5/3$ & $7/4$\\
\bottomrule
\end{tabular}
\end{center}

The reduction register gives the order of every
child in original labels. Hereafter each innermost matrix has its
own consecutive row and column labels. The independent check rebuilds
each induced matrix, including any completed edge. It checks both
sides of each split, their intersection, the absence of uncovered
edges, and the displayed end interchange on the cycle. The two
length-three paths for the six-cycle have only their endpoints
in common. The cycle bounds used here are $O(n^{3/2})$ for $C_4$
and $O(n^{4/3})$ for $C_6$ by the even-cycle bound.

\paragraph{Why a lift preserves the endpoint.}
Suppose the nonempty connected child has bound $O(n^b)$, $1\le b<2$.
Use the degree reduction of Chapter 5 at
$a=T(b)=1+1/(3-b)$ itself. In a subgraph maximizing $m/N^a$ put
$D=m/N$. Deleting high degrees and taking a cut retains
$\Omega(ND)$ edges with maximum degree $O(D)$. Indeed if $t$ vertices
have degree above $KD$, then $t\le 2N/K$. Sampling $t$ other vertices
and using maximality bounds the edges incident with that set by
$2^a(t/N)^{a-1}m$ for $t>0$. Choose $K$ large. When $D^2$ exceeds a
large multiple of $N$, counting wedges twice by convexity gives
$\Omega(D^4)$ squares. Otherwise the desired bound already holds.

For an edge $uv$ in the cut graph, the link between its two
neighbourhoods, excluding the endpoints, has order $O(D)$. If it
has more than a large constant times $D^b$ edges, prune degrees
below the target order $f$ at cost $O_f(D)$ and find the child.
Connectedness allows one global orientation, so $u,v$ can be
assigned to the deleted roots. Reverse the peel in the pruned link
before adjoining them. Each peeled label has at most one neighbour
already placed in the link and the degree threshold permits
avoidance of all used images. Both roots then have every needed
incidence. Thus in an avoiding host the sum of link sizes in edges,
four times the square count, is $O(ND^{1+b})$. This gives
$D^{3-b}=O(N)$. Maximality transfers the bound to the original host.

\paragraph{Why the gluing is valid.}
Let the main piece have order $h$. A bad host edge admits a set
of at most $h-2$ other vertices blocking every cycle copy at its
specified edge. The good edges avoid the main piece, since the
cycle can then avoid its private vertices and swap ends if needed.
Sample vertices independently with probability $1/2$. Retain a bad
edge when its ends survive and its chosen blocking set is avoided.
The retained edges avoid the cycle, by considering its specified
edge, and each bad edge survives with probability at least $2^{-h}$.
This proves the maximum of the two powers. Any added edge only
strengthens the target. Neither operation identifies counts from
different host graphs.

\subsection{H008. All fifteen overlap patterns}\label{p:H008}

The child is \texttt{11100/10011/01111/11100/01100}. Start with
$Q=\{0,1\}\times\{2,3\}$, attach $4$ to $0,1$ and $5$ to $2,3$,
and put $R=\{4,5\}$. Both additions have two old witnesses.
Use the cleaned extensions of Chapter 12 with richness threshold
$K>70$. In a regularized host with degrees comparable to $d$ and
at most $N$ vertices, all but $O_K(N^2)$ labelled squares admit
such an extension. The cleaning guarantees richness on every
seed pair having at least two common neighbours in the seed.
Here and below regularization at a proposed power $a$ is used
under a putative failure of $O(n^a)$, so $d/N^{a-1}$ can tend
to infinity.

For an overlap $S$ containing $R$, let $m$ encode the positions
of $S$ in the initial square by bits $0,1,2,3$. For
$m=0,\ldots,14$, respectively, passing fold indices starting at
zero are
\[
             0,1,0,2,3,4,5,6,7,8,9,10,11,12,13.
\]
For example fold zero is $(0,0,5,1,*,4,2,3,2,3)$. The star has
neighbours $6,7$ of colours $2,3$. These colours have at least
two common seed neighbours. For every fold the check joins the
two tips of every degree-two star before computing components,
verifies that stars are independent of degree at most two and
checks all ordinary edges between coloured labels. A passing fold
uses each shared colour at most once. After deleting labels of
shared colours it is injective on each remaining component.

Choose just one extension per surviving square. Ten extensions
agreeing on $S$ and disjoint off $S$ would realize the child by
assigning different private components to different extensions
and placing stars last. The extra tip edges put both tips in one
extension. More than seventy choices suffice to avoid even all
seed positions and the other stars. Therefore a maximal disjoint
subfamily in any such fibre has at most nine members. Its private
images hit all members, so each belongs to some fibre fixing one
additional position, with at most $9\cdot6^2$ choices of position
and image. Once the square is fixed there is at most one extension.
Induction yields bounded fibres over $R$, and hence $O(N^2)$
squares in all. The wedge bound $d^4\lesssim N^2+Nd^2$ gives
the required $3/2$. The two lifts give $5/3$ and then $7/4$.

\subsection{J041. Seven copies from a single screened family}\label{p:J041}

The child has rows
\[
 \mathtt{1111000},\ \mathtt{1100100},\ \mathtt{0110000},\
 \mathtt{1001011},\ \mathtt{1000110},\ \mathtt{0011001},\
 \mathtt{0000011}.
\]
In the eight-slot support, take pair $(2,5)$ with witnesses $3,4$.
The arms $(x,y,z,a,b)$ are $(3,2,5,0,1)$ and $(4,5,2,7,6)$,
adding edges $ya,ab,bx$. Both central witnesses are on the same
shore. Write $c_{uv}$ for codegree at the images of slots $u,v$.
The mass lemma of Chapter 6 applies with three blocks, three
reciprocals and a common orientation. It gives injective maps of
total weight $W\gtrsim Nd^4$ under the simultaneous restrictions
\[
 c_{03}\ge c_{25}\ge c_{15},\qquad
 c_{47}\ge c_{25}\ge c_{26},\qquad
 c_{25},c_{03},c_{47}\ge T=\gamma d^2/N.
\]
Each map weighs $1/(c_{25}c_{03}c_{47})$. In particular, the
second arm may use the reverse order of the central pair.
The common orientation in the lemma concerns the witness shore.
No product of separate probabilities of satisfying the arms
is assumed.

\paragraph{Private loads.}
For every view $R$ in the table and every listed pin $i$, bound
$B_{R,i}=\sum_\rho\max_v W(R=\rho,i=v)$. The last columns count
free sums and unused reciprocal factors in the actual orders.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Preserved slots & Private pins & $u$ & $\ell$\\
\midrule
$0,1,2,3,4,5,6$ & $7$ & 1 & 1\\
$0,1,5,7$ & $2,3,4,6$ & 2 & 0\\
$2,3,7$ & $0,1,4,5,6$ & 2 & 0\\
\bottomrule
\end{tabular}
\end{center}

A used denominator is at least the codegree of the two later
neighbours paying for that slot, so the corresponding kernel sums
to at most one. A degree sum costs $O(d)$. Unused factors cost
$T^{-1}$ each. Each factor can be spent only once. For instance
with the second view and pin $2$, sum $6$ against $(4,7)$ and
$4$ against $(2,5)$ before taking the maximum. Then sum $1$
against $(0,3)$, pay for $3,5$ by the later neighbours $5,7$,
and leave $0,7$ free. Only private slots were summed before the
maximum. Remaining private sums may move outside it by
$\max_v\sum_y f(v,y)\le\sum_y\max_v f(v,y)$. The verifier checks
these conditions on all ten orders. Consequently
\[
 B_{R,i}\lesssim N^u d^{4-u+\ell}T^{-\ell},
 \qquad B_{R,i}/W\lesssim N^{-1}(N/d)^2=o(1)
\]
when $d/\sqrt N\to\infty$. The associated LP takes all variables
equal to $1/2$. Half each of $\eta\le\theta_0$ and
$\eta+\theta_0\le 1$ proves optimality.

\paragraph{The actual overlap.}
Begin with one copy. From it grow two separate chains, each
retaining the three views in table order in its immediate parent
and using fresh positions elsewhere. This uses
$8+2(1+4+5)=28$ distinct positions, including unused auxiliaries.
At each view delete any nonempty fibre of current weight at most
\[
             28\sum_{i\notin R}\max_v W(R=\rho,i=v)
\]
with original loads on the right. Each fibre is charged once, so
the loss is $o(W)$. A surviving parent certifies that the required
fibre survives, with exactly the same slot assignments. The union
bound over at most 28 occupied images leaves an extension avoiding
all old images in private positions. This establishes the entire
construction within a single family.

Assign labels $0,1,2,3$ of a nine-vertex pattern to initial slots
$0,5,1,6$. In each chain assign $5$ at slot $7$ of the first new
copy, $4,8$ at slots $3,2$ of the second, and $6,7$ at slots $4,5$
of the third. In pattern order the two maps to child labels are
\[
 (5,7,10,11,0,1,2,8,9),\qquad
 (5,7,10,11,3,4,6,12,13).
\]
The common labels are precisely the first four. The covered edges
of the pattern used here are
$02,08,14,15,24,35,47,48,57,67,68$.
Their two images give exactly the child edges. This proves the
upper bound after reversing the four gluings. In the original
input $(0,12,11,14)$ is a four-cycle. Incidence graphs of finite
projective planes give the matching $\Omega(n^{3/2})$ lower bound
by taking powers of two as orders and padding with isolates.
Thus J041 has order of growth $\Theta(n^{3/2})$.

\subsection{K015. Summing the fork estimates without a logarithm}\label{p:K015}

The child is \texttt{111011/110110/101001/000101/011100}.
We use the level-four record and the cutoff, combined mass and
local cost results of Chapter 15. A base record has rows $D,E$
at $X,i,j$ and $C$ at $X,j$. It requires rich pairs
$DE,DC,EC,Xi,Xj$. A rich pair admits a private common neighbour.
Choose the richness cutoff $K$ larger than all expanded test orders.
For every test add a different private vertex for every required
rich pair. An injection into this expanded graph forbids the
corresponding configuration, since the private vertices can be
realized greedily in the original host.

\paragraph{Checking the thirteen hypotheses.}
The two cutoff tests use a rich square $DE$ by $Xi$ with four
disjoint additional row-column pairs $a_s,z_s$, each with edges
to the opposite base pair and to each other. Require either
$Xz_s$ rich throughout or $Da_s,Ea_s$ rich throughout. The
fixed-root test has four records sharing $X,i,C,E$ and an
additional row at $X,j_s$ rich to $E$ for each of the last three.
In the paired family add a second record with $P,Q,k$ in place
of $D,E,j$. The four light tests make one of $DP,DQ,EP,EQ$
rich. The four local tests at $(a,t)=(D,k),(E,k),(P,j),(Q,j)$
adjoin four new rows at $X,t$ rich to $a$. In the strong family
add $B$ at $X,i,k$, $C$ at $k$, and richness of $BC,BD,BE,Xk$.
Its two local tests use $(D,k),(E,k)$.

The checker reconstructs all thirteen graphs from these definitions
and verifies the named and numerical injections. For example the
paired $DP$ test receives the eleven child labels in order at
\[
             X,j,k,[DP],i,\ C,E,Q,D,[Xj],P ,
\]
where brackets denote distinct private neighbours. Thus $DP$ must
be light in a surviving paired tuple. All images, including the
three cutoff injections, are listed in the reduction register.
The fixed-root implication uses both cutoff tests. Once each
triple has at most six common neighbours, the graph of possible
$(D,j)$ at fixed $X,i,C,E$ has maximum degree at most six.
More than $36$ edges would give a four-edge matching, realizing
the fixed-root test by the usable-row property of Chapter 15.

\paragraph{A single choice of threshold.}
Under failure of the endpoint, regularize with
$d/N^{16/29}\to\infty$. Set $\mu=d^2/N$ and
$H=\lceil L\mu^{1/3}\rceil$ with fixed $L$ larger than $K$ and
twice the local exception bound plus two. Fix $H$ before either
deletion. Richness is tested in $G_0$, strength in the first
cleaned graph $G_1$, and marks in the second graph $G$. The edge
cleanings and the combined mass theorem apply since $\mu\to\infty$
and $H=O(\mu)$. Write $P_h,S_h,U_h$ for the paired, strong and
weak weights when $h\le h_i<2h$ for dyadic $h$, with
$h_i=|N_G(X)\cap N_G(i)|$. Before selecting any one scale,
\[
          d^6/N\lesssim\sum_{h\ge c\mu}(P_h+S_h+U_h).
\]
Here the three weights per tuple are $h_i^{-1}$,
$H^{-1}h_i^{-2}$ and $h_i^{-3}$, respectively. Large classes
at $X,i,C$ supply compatible pairs because each root or second
column blocks boundedly many partners. Small classes supply the
other two families by the rich paths of the combined mass theorem.
The uniformity in $h$ is essential.

For a local test at $(a,t)$, at most a constant number of rows
at $X,t$ in $G_1$ are rich to $a$, since four outside the reserved
labels would realize the test. At fixed $X,t$ this leaves $O(N/d)$
choices for $a$ by counting light pairs with those rows. Indeed
all but a bounded number are light to each such $a$ and every
row has $O(N/d)$ light partners at $X$. Conversely at fixed $X,a$
the sum of group sizes over exceptional $t$ is $O(N)$, using
$O(N/d)$ light partners of degree $O(d)$ and boundedly many other
members per group. For a marked second column of size at least
$h$ there are thus $O(N/h)$ choices of $t$.

\begin{itemize}
\item In the paired case, $X,D,P$ cost $O(N^2)$ by lightness and
$i$ costs a constant. The first plan chooses $E$ at $X,i$ and
$j$ at $D,E$, each at cost $O(h)$. Recover $C$ by the local
test at $P,j$, then $Q,k$ by a fixed root. The second plan
chooses $C$ at $X$ for $O(d)$ and uses the fixed-root rule twice.
The third plan chooses $j$ at $X,P$ for $O(N/h)$ and recovers
$D,E$ by the column cutoff, then $C,Q,k$ as before. Including
weights gives $P_h\lesssim\min(N^2h,N^2d/h,N^3/h^2)$.
\item In the strong case choose $X,k$, then $E$ at cost $O(N/d)$
by the local test. Both $B,C$ are rich to $E$ at $X,k$ and have
boundedly many choices. The ordered path gives $q(B,E)\le h_i$,
so $i$ costs $O(h)$. With $X,i,C,E$ fixed, recover $D,j$.
Thus $S_h\lesssim N^3/(dHh)$.
\item Weak triples $X,A,C$ cost $O(N^2H)$, and $B$ at $X,C$
costs $O(NH/d)$ by the second cleaning. The ordered path bounds
the cost of $i$ at $A,B$ by $O(h)$. The bounded class at
$X,i,C$ supplies $D,E,j$. Thus $U_h\lesssim N^3H^2/(dh^2)$.
\end{itemize}

The single-bucket LP gives only an exponent. As in Section 20.7,
sum over scales directly. Split the paired sum at
$h=\sqrt d$ and sum both geometric tails. Sum the other two
from $c\mu$ up, using the same $H$ throughout. This gives
\[
 \frac{d^6}{N}\lesssim N^2\sqrt d+
       \frac{N^3}{dH\mu}+\frac{N^3H^2}{d\mu^2}
 \lesssim N^2\sqrt d+N^{13/3}d^{-11/3}.
\]
Thus $d^{11}\lesssim N^6$ or $d^{29}\lesssim N^{16}$. Both
contradict regularization. The actual child therefore has the
constant-factor power $45/29$. The inner gluings preserve it,
$T(45/29)=71/42$, and the outer square preserves that bound.

\subsection{K060. A named centre in two different templates}\label{p:K060}

The child has rows
\[
 \mathtt{101110},\ \mathtt{111000},\ \mathtt{101011},\
 \mathtt{011100},\ \mathtt{100101},\ \mathtt{010100}.
\]
Delete $5,7,3,10,11$ in this order using the strong reduction
of Chapters 11 and 13. At degree two, request a good wedge on
the two current neighbours. For every outstanding tip pair
containing the erased vertex, require its partner as a named
centre of this new wedge and insert the necessary edges. Count
the added edges in all later degrees. A named centre subsumes
an anonymous request. This yields
\[
 \begin{array}{c|rrrrrrr}
 \text{survivor}&0&1&2&4&6&8&9\\ \hline
 \text{list}&D&E&C&b_0&X&j&i\\
 \text{return}&j_0&j_1&X&j_2&D&E&C
 \end{array}
 \qquad (0,2,*),\ (2,4,*),\ (8,9,1).
\]
For instance removing $5$ requests tips $7,9$. Removing $7$
then forces $9$ as a centre for tips $1,3$. Removing $3$
subsequently forces $1$ as a centre on $8,9$.

The list template has good rectangles $DE$ by $Xij$ and $DEC$
by $Xj$, and good wedges $(X,i;b_0),(C,b_0;X)$. The return
template has three good rectangles $DEC$ by $Xj_s$, $s=0,1,2$.
The named request maps to $(j,i;E)$ in the list and $(E,C;j_1)$
in the return. Both are internal to the indicated rectangles.
The anonymous requests in the return involve $X$ and one $j_s$
each. No wedge between two different return columns is needed.
The verifier checks every edge and request in both injections.
Five levels of wedge cleaning suffice to reverse the deletions
in the original host.

Apply the Short lists theorem in Chapter 11 with one extra row
and three return columns. The latter force fewer than three
choices of the final column at fixed $X,D,E,C$, so the improved
unweighted count $W_0$ applies. With $J$ the square count,
$P$ the sum of squared group multiplicities and $\mu=d^2/N$,
the inequalities are
\[
 d^4\lesssim J,\qquad J^2\lesssim Nd^2 P,\qquad
 \mu^2 P\lesssim W_0\lesssim N^3/d .
\]
They imply $d^{11}\lesssim N^6$. This proves $17/11$ for the
child and $T(17/11)=27/16$ for the input.

\subsection{K070. The residual cut uses three pins}\label{p:K070}

After deleting the original labels $0,10$, use the remaining
labels in increasing order, renumbered $0$ through $17$.
Begin with $\{1,3,8\}\times\{9,14,15\}$. Each row below lists
pins, three common neighbours already present, and a fresh batch
joined to those pins.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Pins & Old witnesses & New labels\\
\midrule
$1,3,8$ & $9,14,15$ & $17$\\
$9,14,17$ & $1,3,8$ & $0,2,6$\\
$0,1,2$ & $9,14,17$ & $11$\\
$0,1,3$ & $9,14,17$ & $10,16$\\
$1,2,6$ & $9,14,17$ & $13$\\
$0,6,8$ & $9,14,17$ & $12$\\
$10,16,17$ & $0,1,3$ & $4$\\
$9,11,17$ & $0,1,2$ & $7$\\
$9,15,17$ & $1,3,8$ & $5$\\
\bottomrule
\end{tabular}
\end{center}
The 45 template edges include all edges of the actual child.
Some are additional edges. Checking common neighbours only in
the final template would allow a circular argument. The replay
uses the partial graph immediately before each row.

For a bipartite host with at most $N$ vertices per shore and $m$
edges write $W,L,R$ for its ordered homomorphism counts of
$K_{3,3},K_{2,3},K_{3,2}$. Sample the initial homomorphism uniformly,
then extend independently with replacement in each pin neighbourhood.
Every labelled $K_{3,3}$ remains uniform. Indeed a newly formed
one uses exactly the three pins opposite its fresh labels. Its
old same-side labels can be extended to a witnessing old triple.
Conditional on the pins, these old images have the product law,
and the new images use that same law independently. This is an
unconditioned process until all collision costs have been counted.

For each pair of same-side positions the collision probability
is at most $L/W$ or $R/W$, since the pin distribution is proportional
to the cube of its common degree. This includes two positions in
the same new batch. There are $\binom92=36$ pairs per shore,
including three initial pairs per shore. Thus avoidance gives
$W\le36(L+R)$ when $W>0$. This is also Chapter 28's batch inequality
with $k=1$, where all nine small-neighbourhood loss terms vanish.
H\"older gives $L,R\le N W^{2/3}$, and two convexity inequalities
give $W\ge m^9/N^{12}$. Hence $m=O(N^{5/3})$.

For either dominant collision count with logarithm $u$, the
three exponent rows are $9x-12n-w$, $w-u$ and $3u-3n-2w$.
Their multipliers $1/9,1/3,1/9$ give $x-5n/3$.
The lift gives $T(5/3)=7/4$. In the outer LP the only positive
multiplier is $1/4$ on $4x-7n\le0$. The endpoint follows from
the finite estimates above.

\paragraph{Scope.} Original four-cycles for H008, K015, K060
and K070 are respectively $(0,16,3,19)$, $(1,12,2,14)$,
$(0,9,1,13)$ and $(0,11,1,12)$. They give lower power $3/2$.
For H008, K060 and K070 the complete bipartite witnesses on page~\pageref{p:index} improve this to $5/3$ by the norm construction. None of these four has a matching lower bound in this review. The five checks apply to the fixed conclusions
and do not certify arbitrary imports through the same engines.
% End chapters/reductions21.tex
\endgroup
\clearpage
% Begin chapters/registry21.tex
\section{Which conclusions enter the register?}\label{sec:register21}
Chapter~\ref{ch:register10} preserves the A2 snapshot for the original
1,868 records. To trace an entry across policies keep the cohort, key,
ordered matrix and certificate digest together. A proof with a different
winning construction on the same input requires its own justification.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Stored cohort & Inherited & Registered & Rule & External & All\\
\midrule
History at order 14 & 1,464 & 86 & 0 & 25 & 1,575\\
Blind 44 & 58 & 2 & 1 & 11 & 72\\
Blind 45 & 54 & 3 & 1 & 14 & 72\\
Blind 46 & 52 & 5 & 0 & 15 & 72\\
Blind 47 & 49 & 20 & 1 & 2 & 72\\
Reused after round 46 & 0 & 5 & 0 & 0 & 5\\
\midrule
Revised A3 & 1,677 & 121 & 3 & 67 & 1,868\\
\bottomrule
\end{tabular*}
\end{center}

\term{Upper bounds.} The 121 registered certificates consist of the
69 historical joint updates, the 15 marked-star proofs, the 16
conclusions of Theorem~\ref{thm:cases16} and the 21 conclusions of
Theorem~\ref{thm:cases21}. Three further records use the rank-two
schedule rule. With the 1,677 inherited results, this accounts for
1,801 admitted upper bounds. The 67 uses of external theorems are
listed separately. The conditional calculations of
Section~\ref{sec:impact11} change none of these entries.

\term{Lower bounds.} The exact counts retained under A2, initial A3
and revised A3 are respectively 659, 672 and 678.
The last increment comprises B031, H036, H041, J012, J041 and K055.
Only J041 had an equality in the raw output. The original lower
witness must be checked even in that case. These are counts of
certificates. Several certificates can concern the same graph.

\term{Finite checks.} The independent check reconstructs the witnesses and all 37
rational primal and dual pairs. It rejects 321 prescribed alterations
after decoding the inputs. A separate calculation
checks the correspondence of the new entries with the old register,
including the proof labels, theorem references and the lower
witnesses in the original matrices. These checks complement the
arguments for arbitrary hosts.

\term{Finding a proof.} In the comparison index the
fields \code{status}, \code{reviewed\_upper} and \code{reviewed\_exact}
preserve A2. The fields \code{a3\_status}, \code{a3\_upper} and
\code{a3\_exact} refer to the revised A3 decisions. The case page is the entry point
for the individual argument. A search with a different budget can
return a different proof. The registration of a particular witness
does not license every output from the same search procedure.
% End chapters/registry21.tex
% End chapters/cases21.tex
% Begin chapters/cases14.tex
\chapter{Fourteen stronger bounds on recomputation}\label{ch:cases14}

The graph B027 illustrates the distinction between an input and a proof.
The archive records an application of a subdivision theorem with exponent
$17/12$. The earlier internal review retains $10/7$. A new calculation on
exactly the same matrix gives $7/5$. What permits us to take the last step?

\begin{theorem}[Fourteen fixed-budget bounds]\label{thm:cases14}
For each input $F$ in the table there are constants $c_F,C_F>0$ such that
\[
      c_F n^\ell\ \le\ \ex(n,F)\ \le\ C_F n^b
\]
for all sufficiently large $n$.
\end{theorem}

\begin{center}
\small\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcrrrrlr@{}}
\toprule
Key & Size & Archive & Old A3 & $b$ & $\ell$ & Lower witness & Page\\
\midrule
% Begin chapters/summary14.tex
\hyperref[new:B009]{\code{B009}} & $q=4$ & $5/3$ & $5/3$ & $\mathbf{13/8}$ & $3/2$ & $0,10,4,12$ & \pageref{new:B009}\\
\hyperref[new:B020]{\code{B020}} & $q=4$ & $5/3$ & $5/3$ & $\mathbf{13/8}$ & $3/2$ & $0,12,8,20$ & \pageref{new:B020}\\
\hyperref[new:B027]{\code{B027}} & $t=5$ & $17/12$ & $10/7$ & $\mathbf{7/5}$ & $4/3$ & $0,20,1,25,6,18$ & \pageref{new:B027}\\
\hyperref[new:B039]{\code{B039}} & $q=4$ & $5/3$ & $5/3$ & $\mathbf{13/8}$ & $3/2$ & $0,12,5,13$ & \pageref{new:B039}\\
\hyperref[new:B045]{\code{B045}} & $q=5$ & $7/4$ & $7/4$ & $\mathbf{26/15}$ & $5/3$ & $0,1,6\mid 8,10,11$ & \pageref{new:B045}\\
\hyperref[new:B055]{\code{B055}} & $t=6$ & $17/12$ & $10/7$ & $\mathbf{7/5}$ & $4/3$ & $0,21,6,18,9,19$ & \pageref{new:B055}\\
\hyperref[new:B071]{\code{B071}} & $q=4$ & $5/3$ & $5/3$ & $\mathbf{13/8}$ & $3/2$ & $0,12,4,16$ & \pageref{new:B071}\\
\hyperref[new:B072]{\code{B072}} & $q=4$ & $5/3$ & $5/3$ & $\mathbf{13/8}$ & $3/2$ & $1,10,3,13$ & \pageref{new:B072}\\
\hyperref[new:H004]{\code{H004}} & $t=6$ & $17/12$ & $10/7$ & $\mathbf{7/5}$ & $4/3$ & $0,11,1,28,6,17$ & \pageref{new:H004}\\
\hyperref[new:H005]{\code{H005}} & $t=5$ & $17/12$ & $10/7$ & $\mathbf{7/5}$ & $4/3$ & $2,18,4,17,5,13$ & \pageref{new:H005}\\
\hyperref[new:H033]{\code{H033}} & $q=4$ & $5/3$ & $5/3$ & $\mathbf{13/8}$ & $3/2$ & $1,10,3,13$ & \pageref{new:H033}\\
\hyperref[new:H039]{\code{H039}} & $q=6$ & $9/5$ & $9/5$ & $\mathbf{43/24}$ & $5/3$ & $1,6,7\mid 11,14,16$ & \pageref{new:H039}\\
\hyperref[new:H049]{\code{H049}} & $q=4$ & $5/3$ & $5/3$ & $\mathbf{13/8}$ & $3/2$ & $0,11,1,12$ & \pageref{new:H049}\\
\hyperref[new:H053]{\code{H053}} & $t=5$ & $17/12$ & $10/7$ & $\mathbf{7/5}$ & $4/3$ & $2,18,3,17,4,19$ & \pageref{new:H053}\\
% End chapters/summary14.tex
\bottomrule
\end{tabular*}
\end{center}

\noindent The letters B and H designate blind rounds 44 and 45.
The archive column gives the original winning bound.
Old A3 is the internal bound retained before the fourteen new reviews.
The last column points to the embedding data. Original labels start at
zero with rows first. Read four or six successive labels as a cycle and
two triples separated by a bar as the shores of a $K_{3,3}$.

\term{Proof.} The listed subgraphs are present in the original inputs.
Theorem~\ref{thm:lower10} proves the lower bounds. For the upper bounds
we give nine joint extensions of a crown of order $2q$ in
Section~\ref{sec:crown14} and five marked subdivisions with four roots and
$t$ centres in Section~\ref{sec:star14}. The arguments give constant
factors before taking logarithms. Section~\ref{sec:host14} explains
why the outer calculation needs only the resulting edge bound.\hfill\qedsymbol

\clearpage
\begingroup
\setlength{\tabcolsep}{3.3pt}
\setlength{\parskip}{2.2pt}
\linespread{1.045}\selectfont
% Begin chapters/joint14.tex
\section{Nine joint extensions on crowns}
\label{sec:crown14}

The inputs B009, B020, B039, B045, B071, B072, H033, H039 and H049 admit
a direct application of the joint extension theorem (Theorem~\ref{thm:block10}).
Here the templates have a useful extra property. Each draw replaces either
one edge or two disjoint edges, and its exterior neighbourhood is exactly the
fixed set of a reflection. This permits a short proof specialised to these
certificates. We give the counting argument, including the transfer from
a general host, to make explicit why no other inequality in the global
linear program is needed.

\subsection{A single template and its folds}

For $q\in\{4,5,6\}$ let $D_q$ have rows $i=0,\ldots,q-1$ and columns
$\widehat{\imath}=2q-1-i$. Join $i$ to $\widehat{\jmath}$ for $i\ne j$.
Thus $D_q$ has $m=q(q-1)$ edges. For distinct $i,j$, transposing their
two missing edges exchanges the sets
\[
 A=\{i,\widehat{\jmath}\},\qquad B=\{j,\widehat{\imath}\}
\]
and fixes $S=V(D_q)\setminus(A\cup B)$. Write $\sigma$ for this involution.
Each half spans one edge. There are no edges from $A$ to $B$. The fold
$f_{ij}$ sends $A$ to $B$ by $\sigma$ and fixes $B\cup S$.

Let $G$ be a bipartite host with $N$ vertices on either side and $E>0$ edges.
Let $W$ count homomorphisms of $D_q$ respecting the two sides. First we prove
\begin{equation}\label{eq:audit-crown-density}
 W\ \ge\ N^{2q}(E/N^2)^m.
\end{equation}
For $T\subseteq E(D_q)$, write $t(T)>0$ for the probability that independent
uniform images respect every edge of $T$. Positivity follows by mapping the
two shores to a single edge. Conditional on the images of $S$, write $I$
for the indicator of the requirements within $S$ and $a,b$ for the
probabilities of satisfying those meeting $A,B$, respectively. The conditional
product structure gives $t(T)=\mathbb E[Iab]$. The two inverse images
$f_{ij}^{-1}T$ and $f_{ji}^{-1}T$, taken within $E(D_q)$, have probabilities
$\mathbb E[Ib^2]$ and $\mathbb E[Ia^2]$. Their edge counts sum to $2|T|$.
Consequently Cauchy--Schwarz implies that any maximiser of
\[
 h(T)=\log t(T)-\frac{|T|}{m}\log t(E(D_q))
\]
has both inverse images as maximisers.

Apply $f_{i0}$ successively for $i=1,\ldots,q-1$ to collapse the rows to
$0$. The columns then in use are $\widehat{1},\ldots,\widehat{q-1}$.
Next apply $f_{1i}$ for $i=2,\ldots,q-1$ to collapse those columns to
$\widehat{1}$ while fixing row $0$. Taking inverse images in reverse order
therefore carries any maximiser to $\varnothing$ or $E(D_q)$. Both have
value zero. Testing $h$ on a single edge proves
\eqref{eq:audit-crown-density}.

\clearpage\subsection{The law of the extension and the cost of a collision}

Write $\mu$ for the uniform homomorphism law. Under $\mu$, conditional on an
assignment to $S$ in its support, the assignments to $A$ and $B$ are
independent and identically distributed after reflection. Indeed their
allowed assignments form a Cartesian product, with corresponding factors
equal. Each factor includes the requirement that the two endpoints map to
an edge.

Start with a copy (bag) of $D_q$ sampled from $\mu$. At each prescribed
step use a predetermined earlier bag as parent. Keep the parent's labels
outside $U$, assign unused labels to $U$, and keep all previously created
bags. Here $U$ equals $A$, $B$ or $A\cup B$. In all three cases
$N_{D_q}(U)\setminus U=S$. Given the entire past, draw the new edge or edges
using fresh randomness and the above conditional factor or product of
factors, evaluated on the parent's $S$. This is the conditional law of $U$
given the parent's complementary positions, even for the single-edge draw
where the other half is retained. Averaging over the parent proves inductively
that every bag has marginal $\mu$. The resulting assignment respects all
edges of the union $J$. The process continues after every coincidence.

Let $\eta$ be the largest probability under $\mu$ that two distinct
positions on the same shore have equal images. For a fresh position $y$ let
$p_v(s)$ be its image distribution given the fixed set assignment $s$.
For any earlier label on its shore, the past determines both its image
$Z$ and the parent's boundary $s$. Even when $Z$ lies outside the parent,
\[
 \Pr(Y=Z)^2=(\mathbb E p_Z(s))^2
   \le \mathbb E\sum_v p_v(s)^2
   =\Pr_\mu(X_y=X_{\sigma y})\le\eta .
\]
The equality on the right uses the parent marginal and the conditional
product law within a single template. It requires no independence between
$Z$ and $s$. A pair born in one step, including the initial bag, has
collision probability at most $\eta$.

Suppose $F$ embeds in $J$ and $G$ is $F$-free. Every realisation must have
a collision. Since each draw adds equally many labels on both sides, there
are $M=2\binom{L/2}{2}$ possible same-shore pairs among the $L$ labels.
A union bound gives $1\le M\sqrt\eta$.

To propagate the resulting collision, let $\delta(T)$ be the probability
that all positions of $T$ on one shore have equal images under $\mu$.
For $|T|\ge2$, choose $z\in T$ and $v$ on that shore outside $T$.
Transpose the two missing edges at $z,v$. Every other member of $T$
belongs to $S$ and provides a common anchor. Given $X_S$, the probability
of equality on $T\cup\{v\}$ is the square of the conditional probability
of equality on $T$, by the two independent mirror draws. Hence
$\delta(T\cup\{v\})\ge\delta(T)^2$. Starting at a pair attaining $\eta$,
after $q-2$ additions the entire shore collides with probability at least
$c=M^{-2^{q-1}}$.

\clearpage\subsection{The first draw for B020}\label{sec:draw14}
The parent has positions $0,\ldots,7$. Keep $2,3,4,5$ and redraw $0,1,6,7$ as $8,9,10,11$. An internal edge must be kept even after the old images are fixed.
{% Begin chapters/draw14.tex
\begin{center}
\begin{tikzpicture}[x=.94cm,y=1cm,
 dot/.style={circle,draw=ink,fill=white,thick,minimum width=6.5mm,font=\small\sffamily,inner sep=.4pt},
 keep/.style={circle,draw=accent,fill=accent!8,thick,minimum width=6.5mm,font=\small\sffamily,inner sep=.4pt},
 alt/.style={circle,draw=warm,fill=warm!9,thick,minimum width=6.5mm,font=\small\sffamily,inner sep=.4pt}]
\foreach \x/\tag in {0/{Initial bag},7.4/{First child}} {
 \begin{scope}[shift={(\x,0)}]
 \node[font=\bfseries\small] at (2.46,0.81) {\tag};
 \foreach \i in {0,...,3}{
  \foreach \j in {0,...,3}{
   \ifnum\i=\j\relax\else
   \draw[muted!50,line width=.6pt] (1.63*\i,0) -- (1.63*\j,-2.36);
   \fi}}
 \draw[warm,line width=1.6pt] (0,0)--(1.63,-2.36) (1.63,0)--(0,-2.36);
 \foreach \i/\t/\b in {2/2/5,3/3/4}{
  \node[keep] at (1.63*\i,0){\t};\node[keep] at (1.63*\i,-2.36){\b};}
 \end{scope}}
\foreach \i/\t/\b in {0/0/7,1/1/6}{
 \node[dot] at (1.63*\i,0){\t};\node[dot] at (1.63*\i,-2.36){\b};}
\foreach \i/\t/\b in {0/8/11,1/9/10}{
 \node[alt] at (7.4+1.63*\i,0){\t};\node[alt] at (7.4+1.63*\i,-2.36){\b};}
\draw[ink,very thick,-{Stealth[length=3mm]}] (5.26,-1.18)--(7.03,-1.18);
\node[font=\small] at (6.14,-.81) {Draw};
\end{tikzpicture}
\end{center}

\noindent\small Each orange edge has two fresh endpoints. The four green vertices retain their images. The grey edges to those four vertices restrict the choices of both endpoints. There are no edges between the two orange pairs.
% End chapters/draw14.tex
\par}
% Begin chapters/branch14.tex
\subsection{A collision between different branches}

The prescription for H039 uses six draws. In this diagram each box
names a bag and lists its new labels. Each arrow links a parent to its
child. The order of sampling is the numerical order of the bags.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 old/.style={rounded corners=2pt,draw=muted,thick,fill=paper,align=center,
   font=\small\sffamily,inner sep=4pt,minimum width=2.25cm},
 new/.style={old,draw=accent,fill=mint!13!white},
 test/.style={old,draw=warm,fill=warm!9!white},
 edge/.style={-Stealth,thick,draw=muted}]
\node[old] (b0) at (0,0) {Bag 0\\$0,\ldots,11$};
\node[old] (b1) at (-3,-1.55) {Bag 1\\$12,13$};
\node[test] (b2) at (3,-1.55) {Bag 2\\$\mathbf{14},15$};
\node[new] (b3) at (-4.48,-3.18) {Bag 3\\$\mathbf{16},17$};
\node[old] (b4) at (-1.52,-3.18) {Bag 4\\$18,19$};
\node[old] (b5) at (1.52,-3.18) {Bag 5\\$20,21$};
\node[old] (b6) at (4.48,-3.18) {Bag 6\\$22,23$};
\foreach \u/\v in {0/1,0/2,1/3,1/4,2/5,2/6}{\draw[edge] (b\u)--(b\v);}
\end{tikzpicture}
\end{center}

When bag 3 is born, label $14$ belongs to bag 2 and is absent from
the parent bag 1. Its image $Z$ can still be strongly correlated with
the boundary used for label $16$. In the collision inequality on the
preceding page, $p_Z(s)$ is evaluated at the \emph{observed} value
of $Z$. The estimate $\max_v p_v(s)^2\le\sum_v p_v(s)^2$ is pointwise.
Only afterwards do we average over the history. This is why the
argument reaches a label on another branch without any assumption
about its distribution given the boundary.

Among all nine constructions there are 144 pairs born together on
one shore and 844 pairs born at different times. The table on
page~\pageref{sec:jointtable14} counts both types.
% End chapters/branch14.tex
\clearpage\subsection{A constant-factor bound on arbitrary hosts}

Put $\beta=2-(q-1)/(m-q)>1$. For a general $F$-free graph with $e_0>0$
edges on $n$ vertices, take a cut with at least $e_0/2$ edges and maximise
$e/N^\beta$ over its nonempty subgraphs, where $N$ counts vertices on both
sides together. In a maximiser, let $s$ vertices of degree above $Ke/N$
meet $h$ edges. Then $s\le2N/K$. If $s>0$, retain these vertices and
choose $s$ others uniformly from their complement, taking $K\ge4$.
The expected retained edge count is at least $hs/N$ and by maximality
is at most $e(2s/N)^\beta$. Choosing $K$ so that
$2^\beta(2/K)^{\beta-1}\le1/2$ gives $h\le e/2$, also true for $s=0$.
Delete these $h$ edges and pad each side to $N$ by isolates. The result
has $E\ge e/2$, maximum degree $\Delta\le 2KE/N$, and
$E/N^\beta\ge e_0/(4n^\beta)$. Each input has no isolated vertex, so
padding preserves exclusion of $F$.

In this one host, a collapsed shore allows at most $N\Delta^q$ assignments.
By \eqref{eq:audit-crown-density},
\[
 c N^{2q-2m}E^m\le cW\le N\Delta^q
       \le (2K)^q E^q N^{1-q}.
\]
Thus $E^{m-q}\le c^{-1}(2K)^q N^{2m-3q+1}$, proving
$\operatorname{ex}(n,F)=O(n^\beta)$ with no logarithmic loss.
Both choices of the collapsed shore give this same estimate. With
$x=\log_N E$ and $w=\log_N W$, the two leading rows are
\[
 mx-w\le 2m-2q,\qquad w-qx\le 1-q+O(1/\log N).
\]
The second error accounts for the displayed finite constant. Weighting
each row by $1/(m-q)$ eliminates $w$. The additional global row is the
integer multiple of $x\le\beta$ shown below, with the constant normalised
to one. Its dual multiplier alone certifies the new optimum.

\begin{center}
\begin{tabular}{@{}rrrrcc@{}}
\toprule
$q$ & $m$ & $m-q$ & $2m-3q+1$ & Projected row & Multiplier\\
\midrule
4 & 12 & 8 & 13 & $8x\le13$ & $1/8$\\
5 & 20 & 15 & 26 & $15x\le26$ & $1/15$\\
6 & 30 & 24 & 43 & $24x\le43$ & $1/24$\\
\bottomrule
\end{tabular}
\end{center}
The incumbent, trace and density rows have zero final dual weights.
The argument establishes a full upper bound before combining any of these
rows. In particular it needs no simultaneous realisation of unrelated
optimising hosts.

\clearpage\subsection{The nine finite inclusions}\label{sec:jointtable14}

Number target vertices by rows first and columns next, starting at zero.
For the union, bag zero has labels $0,\ldots,2q-1$. At each draw give the
updated positions consecutive new labels in increasing order of position.
A two-position draw adds $2q-3$ edges. A four-position draw adds $4q-6$.
For each target edge the independent check records the earliest bag
containing its image.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrl@{}}
\toprule
Input & $q$ & $e(F)$ & Draws & $L$ & $e(J)$ & $M$ & $\beta$ & Lower witness in $F$\\
\midrule
B009 & 4 & 27 & 6 & 20 & 42 & 90 & $13/8$ & $0,10,4,12$\\
B020 & 4 & 36 & 5 & 28 & 62 & 182 & $13/8$ & $0,12,8,20$\\
B039 & 4 & 27 & 5 & 18 & 37 & 72 & $13/8$ & $0,12,5,13$\\
B045 & 5 & 36 & 7 & 24 & 69 & 132 & $26/15$ & $0,1,6\mid 8,10,11$\\
B071 & 4 & 27 & 6 & 20 & 42 & 90 & $13/8$ & $0,12,4,16$\\
B072 & 4 & 30 & 6 & 20 & 42 & 90 & $13/8$ & $1,10,3,13$\\
H033 & 4 & 27 & 6 & 20 & 42 & 90 & $13/8$ & $1,10,3,13$\\
H039 & 6 & 49 & 6 & 24 & 84 & 132 & $43/24$ & $1,6,7\mid 11,14,16$\\
H049 & 4 & 27 & 7 & 22 & 47 & 110 & $13/8$ & $0,11,1,12$\\
\bottomrule
\end{tabular}
\end{center}
Four entries specify a cycle in cyclic order. Two triples separated by a
bar specify all nine edges of a $K_{3,3}$. By Theorem~\ref{thm:lower10},
these give lower exponents $3/2$ and $5/3$, respectively, on the original
graphs. None of the nine intervals closes.

\term{Four-position draws.}
B020 alternates $\{0,1,6,7\}$ and $\{2,3,4,5\}$ five times in total,
starting with the former and always using the previous bag. At the first
draw the fresh labels $8,9,10,11$ occupy those four positions. The two
internal edges are $\{8,10\}$ and $\{9,11\}$. For example, target row
$0$ maps to $2$ and its neighbours $12,20,22$ map to $6,10,11$.
The first of these three edges is in the initial bag, the other two in
the first child. Replacing the four new coordinates independently would
fail to enforce the internal edges. In a two-by-two host missing just the
edge $(1,1)$, conditioning the boundary on all zero indices allows three
equally likely endpoint pairs per edge, and independent marginals would
put mass $1/9$ on the missing pair.

\term{Different parents.}
H039 uses parent list $(0,0,1,1,2,2)$ and position pairs
\[
 (0,6),\ (0,9),\ (1,7),\ (1,11),\ (2,8),\ (3,6).
\]
Its first row maps to $16$ with neighbours $9,11$, both edges first
appearing in bag three. A comparison of the fresh label $16$ with label
$14$ of bag two is a comparison across branches. The estimate for $Z$
above applies because label $14$ is already known before the third draw.

\term{Reversing the shores.}
In B045 each parent is the most recent bag.
The images in the following table are distinct, and the eight input rows map to the
column shore of $J$.
The first row requires the five neighbours $12,14,2,3,4$ of label $8$.
The first two arise at draws two and three and the last three already
occur in bag zero. This reversal preserves the undirected inclusion.

\clearpage
\subsection{The complete schedules and injections}\label{sec:images14}
Read each pair of lines as follows. The first gives successive draws. An
entry $p(i,j)$ means to copy bag $p$ and replace positions $i,j$.
A four-entry list replaces all four positions at once. Number the child bags
consecutively from one. Start fresh labels at $2q$ and assign them in
increasing order of position within a draw. The second line lists the
images of the target vertices in input order, with a vertical bar between
rows and columns.

\begin{center}
\small\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}ll@{}}
\toprule
Target & Parent and slots, then the image of every vertex\\
\midrule
% Begin chapters/images14.tex
\phantomsection\label{new:B009}\textbf{B009} & \texttt{0(0,4) 1(0,5) 2(0,6) 3(1,4) 4(1,5) 5(1,7)}\\
& \textcolor{accent}{\texttt{0 10 14 3 1 8 2 18 12 | 6 4 15 5 19 9 17 7 11}}\\[.38em]
\phantomsection\label{new:B020}\textbf{B020} & \texttt{0(0,1,6,7) 1(2,3,4,5) 2(0,1,6,7) 3(2,3,4,5) 4(0,1,6,7)}\\
& \textcolor{accent}{\texttt{2 0 13 8 20 12 24 9 3 21 16 17 | 6 14 23 22 19 4 18 15 10 26 11 5}}\\[.38em]
\phantomsection\label{new:B039}\textbf{B039} & \texttt{0(0,4) 1(1,5) 2(0,4) 3(1,5) 4(0,4)}\\
& \textcolor{accent}{\texttt{1 3 12 8 0 10 2 14 16 | 11 4 5 7 9 6 17 15 13}}\\[.38em]
\phantomsection\label{new:B045}\textbf{B045} & \texttt{0(0,5) 1(0,6) 2(0,7) 3(0,8) 4(1,5) 5(1,6) 6(1,7)}\\
& \textcolor{accent}{\texttt{8 11 19 21 15 6 13 9 | 12 22 14 2 18 16 3 4 1 20}}\\[.38em]
\phantomsection\label{new:B071}\textbf{B071} & \texttt{0(0,4) 1(1,5) 2(0,4) 3(1,5) 4(0,4) 5(1,5)}\\
& \textcolor{accent}{\texttt{1 12 8 0 2 16 10 18 3 | 19 15 17 4 5 6 7 9 11}}\\[.38em]
\phantomsection\label{new:B072}\textbf{B072} & \texttt{0(0,4) 1(1,5) 2(0,4) 3(1,5) 4(0,4) 5(1,5)}\\
& \textcolor{accent}{\texttt{0 10 14 8 18 12 3 1 16 2 | 9 7 4 11 15 19 17 6 5 13}}\\[.38em]
\phantomsection\label{new:H033}\textbf{H033} & \texttt{0(0,4) 1(0,5) 2(0,6) 3(1,4) 4(1,5) 5(1,7)}\\
& \textcolor{accent}{\texttt{2 0 3 1 8 14 12 16 18 | 15 4 9 7 5 19 17 6 11}}\\[.38em]
\phantomsection\label{new:H039}\textbf{H039} & \texttt{0(0,6) 0(0,9) 1(1,7) 1(1,11) 2(2,8) 2(3,6)}\\
& \textcolor{accent}{\texttt{16 0 1 5 4 2 3 12 14 | 17 6 7 8 15 9 19 10 23 13 11 21}}\\[.38em]
\phantomsection\label{new:H049}\textbf{H049} & \texttt{0(0,4) 1(0,5) 2(0,6) 3(1,4) 4(1,5) 5(1,7) 6(2,4)}\\
& \textcolor{accent}{\texttt{16 18 10 3 1 12 2 14 20 | 19 13 15 17 11 21 9 7}}\\[.38em]
% End chapters/images14.tex
\bottomrule
\end{tabular}
\end{center}

\term{Reproducible checks.}
The independent verifier reconstructs all 54 draws,
including every boundary, mirror and internal edge, and checks the 286
target edges and all 134 anchored pair routes. The per-edge records,
injections, schedules and witness data are in the joint register.
The script also checks both local dual identities, the starting and
final primal and dual vectors and the lower witnesses. For the alteration
bound it enumerates all nonempty row subsets and takes the largest column
sums for each prescribed column count, thus maximising the induced edge
count at those sizes.

As a separate stress test, use all 15 nonempty ordered two-by-two hosts
for each of the three crowns. By symmetry it suffices to inspect the
transposition of indices $0,1$. The 720 supported boundary assignments
give 1,440 conditional mirror identities. This finite test supplements the
general calculation above.
% End chapters/joint14.tex
\clearpage
% Begin chapters/stars14.tex
\section{Five four-root certificates}\label{sec:star14}

\textbf{Claim.} For each of B027, B055, H004, H005 and H053,
\[
         c_F n^{4/3}\ \le\ \operatorname{ex}(n,F)\ \le\ C_F n^{7/5}.
\]
The constants are positive and the inequalities hold for all sufficiently
large $n$. We verify the weighted estimate of
Proposition~\ref{prop:weighted10}, at $s=4$. Neither the proposed Theorem~\ref{thm:centre10}
nor the change-of-centre Lemma~\ref{lem:centre10} enters the argument.

\subsection{Embedding certificates}

Let $H_{4,t}$ be the one-subdivision of $K_{4,t}$ with a single edge added
on the four-vertex shore \emph{before} subdivision. Call the vertices of that shore roots. Order the roots with the endpoints of the added edge first. Call the $t$ opposite vertices centres. Label rows from zero and columns from the
number of rows. In each input every column has two neighbours, and no two
columns have the same pair. Suppress each column to an edge on the rows,
keeping its original label.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrll@{}}
\toprule
Input & Roots in order & Mark & Centres & Missing legs $u:S$\\
\midrule
\phantomsection\label{new:B027}B027 & $1,6,2,3$ & 25 & $0,4,5,7,8$ & $0:2\quad5:6\quad7:1,6$\\
\phantomsection\label{new:B055}B055 & $6,9,3,8$ & 18 & $0,1,2,4,5,7$ & $4:9\quad5:9,3\quad7:6,9$\\
\phantomsection\label{new:H004}H004 & $1,6,2,9$ & 28 & $0,3,4,5,7,8$ & $3:2\quad7:1,9\quad8:1,2$\\
\phantomsection\label{new:H005}H005 & $2,4,0,1$ & 18 & $3,5,6,7,8$ & $3:2\quad7:0$\\
\phantomsection\label{new:H053}H053 & $2,3,1,6$ & 18 & $0,4,5,7,8$ & $0:2\quad4:1,6\quad5:2$\\
\bottomrule
\end{tabular*}
\end{center}

The mark column joins the first two roots. The notation $u:S$ lists
the roots $S$ missing at centre $u$. Every other centre--root pair has
its own column. There are no further edges in the suppressed graph.
For example, B027 uses columns $20,18,11$ from centre $0$ to roots
$1,6,3$, respectively. Its fourth slot, to root $2$, is unused.
Thus $F\subseteq H_{4,t}$ for the listed $t$, so an $F$-free graph is
$H_{4,t}$-free. The containment is in the required direction.

The independent check enumerates all triples and quadruples meeting every
suppressed edge and spanning at most one such edge. For this orientation
each input has zero such triples and exactly one such quadruple.
No symmetry assumption is needed. In particular, the partial stars at
distinct centres may have different absent legs. Each extension keeps
four roots and the mark, and uses five fresh vertices. This explains
the order ten used in the certificates.

Each input itself contains a six-cycle, recorded with its column labels
in the star register. For completeness, take the incidence graph of the
one-dimensional subspaces and totally isotropic two-dimensional subspaces
in a symplectic space of dimension four over $\mathbb F_q$. Each shore has
$(q^4-1)/(q-1)$ vertices, each of degree $q+1$ (use the two-dimensional
quotient $P^\perp/P$ at a point $P$, then count incidences).
Three pairwise orthogonal points span at most two dimensions, so cannot
form a triangle on three different lines. This excludes six-cycles.
Taking powers of two $q$ of order $n^{1/3}$ small enough to fit and adding
isolates proves the lower bound. The two exponents remain distinct.

\clearpage
\subsection{One graph and the lower count}

Write $A\lesssim B$ for $A\le C_t B$. Use either target exponent
$\beta=7/5$ or $\beta=17/12$, treating the two proofs separately.
Given a nonempty $H_{4,t}$-free graph with $m$ edges on $n$ vertices,
take a bipartite cut retaining at least $m/2$ edges. Choose a subgraph
maximising $e/N^\beta$ on $N$ vertices with $e$ edges and put $D=e/N$.
It suffices to bound $D\lesssim N^{\beta-1}$ since
$m/(2n^\beta)\le e/N^\beta$.

For a large constant $K$, let $q\le 2N/K$ count the vertices of degree
above $KD$. If $q>0$, keep them and $q$ other vertices chosen uniformly
without replacement. Each edge incident with the high set survives
with probability at least $q/N$. Every outcome has at most
$e(2q/N)^\beta$ edges. Thus at most $2^\beta(q/N)^{\beta-1}e\le e/2$
edges touch that set. Delete them, retaining all vertices. When $q=0$
no deletion is necessary. We work throughout in this one bipartite graph
$G=(X,Y)$ with at least $ND/2$ edges and maximum degree $KD$.
We may assume $D^3>C_*N$ for a sufficiently large fixed $C_*$. Otherwise $ND=O(N^{4/3})$ already suffices.

Choose $Q=L=|V(H_{4,t})|+1$. Distinct vertices on one shore are light
when their codegree is between $1$ and $L$, and heavy above $L$.
A heavy $Q$-clique on either shore would give all original vertices
and allow distinct subdivision vertices greedily. Consequently any
$h\ge Q$ vertices in a single neighbourhood span $\gtrsim h^2$ light
pairs, by counting $Q$-subsets. All their codegrees are positive there.

Let $P(c,y)$ count paths $c-z-a-y$ with $c,a\in X$, $z,y\in Y$,
and $ca,zy$ light. Then
\[
                        \sum_{c,y}P(c,y)\asymp ND^3 .
\]
Indeed, vertices of $Y$ of degree at least $D/4$ carry at least $ND/4$
edges. There are $\gtrsim N$ such vertices $z$, each supporting
$\gtrsim D^2$ ordered light pairs $(c,a)$ in its neighbourhood.
Of the $O(ND)$ incidences $(a,z)$, each supporting at most $KD$ choices
of $c$, at least a constant times $ND$ support $\gtrsim D$ choices.
Hence $\gtrsim N$ vertices $a$ each have $\gtrsim D$ such neighbours.
Choose a light ordered pair $(z,y)$ among them, then a supported $c$.
The reverse estimate follows from the degree cap.

For each $c$, keep colours $z\sim c$ supporting $\gtrsim D^2$ of
these paths, choosing the implied threshold small enough.
Since each pair $(c,z)$ supports at most $(KD)^2$ paths, there are
$\gtrsim N$ centres with $\gtrsim D$ retained colours apiece. Each
retained colour permits $\gtrsim D$ terminals $a$ with $ca$ light.

\clearpage
\subsection{Pairing paths before applying the weight}

At each such centre choose three mutually light retained colours
$z,z_3,z_4$. There are $\gtrsim D^3$ choices, since every fixed
$R(Q,3)$-subset of the retained neighbourhood contains a light triangle.
Choose a supported $(a,y)$ for $z$, avoiding $y=z_3,z_4$ at a cost of
$O(D)$ paths. Choose distinct supported $a_3,a_4$ outside $\{c,a\}$.
This produces $\gtrsim ND^7$ partial configurations.

Group by $g=(c,y,z_3,a_3,z_4,a_4)$ with $h_g$ entries $(z,a)$ and
write $P_g=P(c,y)$. We have $h_g\le P_g$ and at most $O(N^2D^4)$
groups. In one group, any given $z$ occurs at most $L$ times by
lightness of $zy$, and any $a$ occurs at most $L$ times by lightness
of $ca$. A greedy matching keeps at least $h_g/(2L-1)$ entries with
no repeated coordinate. On these entries colour a pair red for heavy
first coordinates, blue for heavy second coordinates if not red,
and green otherwise. No red or blue $Q$-clique exists.
The first coordinates share $c$ and the second share $y$. Thus a
green pair gives light pairs in \emph{both} coordinates. Counting
subsets of size $R(Q,Q,2)$ in this three-colouring gives
$\gtrsim h_g^2$ green pairs above a fixed size threshold.

Discard groups below that threshold and groups with $P_g<\eta D^3/N$.
Their combined loss in entries is
$O(N^2D^4+\eta ND^7)$. First take $\eta$ small, then $C_*$ large.
At least a constant times $ND^7$ entries remain.
Two ordered green partners give the first two legs of an injective star
\[
 c-z_j-a_j\quad (1\le j\le4),\qquad a_1-y-a_2 .
\]
All $ca_j$, $a_1a_2$, $z_1y,z_2y$, and all distinct $z_jz_k$ are light.
Each resulting ordered star determines its group and partners. Use
weight $1$ for $W_0$ and $1/P_g$ for $W_1$, retaining the original
denominator. Since $\sum_gP_g\le (KD)^4\sum_{c,y}P(c,y)\lesssim ND^7$,
Cauchy--Schwarz gives
\[
 W_0\gtrsim\frac{(\sum_g h_g)^2}{N^2D^4}\gtrsim D^{10},
 \qquad
 W_1\gtrsim\frac{(\sum_g h_g)^2}{\sum_g P_g}\gtrsim ND^7.
\]
In particular $1/P_g\le R=N/(\eta D^3)$. No prediction of the
conditional distribution of the mark is used.

For the local LP, let $p=\log\sum P(c,y)$, $w=\log W_j$ and take
$u=\log(D^{-4}\sum_g h_g^2/P_g^j)$ on retained groups for mode
$j=0,1$. This auxiliary quantity suffices for the exact lower rows.
Writing $n_0=\log N$, $d=\log D$, we obtain $n_0+3d\le p$,
$2p-2n_0\le u$ or $p\le u$ respectively, and $u+4d\le w$,
up to bounded additive constants.

{\small% Begin chapters/legs14.tex
\begin{center}
\begin{tikzpicture}[x=.84cm,y=.54cm]
\foreach \x/\r in {1/1,2/6,3/2,4/3} {\node[accent,font=\bfseries\small] at (\x,0){\r};}
\node[font=\small] at (-.35,0){Centre};
\foreach \i in {0,...,4} {\draw[muted!45] (.5+\i,-.5)--(.5+\i,-5.5);}\foreach \i in {0,...,5}{\draw[muted!45] (.5,-.5-\i)--(4.5,-.5-\i);}
\foreach \y/\u/\a/\b/\c/\d in {1/0/20/18/--/11,2/4/24/14/12/15,3/5/10/--/16/21,4/7/--/--/22/19,5/8/9/13/17/23}{
\node[accent,font=\bfseries\small] at (-.35,-\y){\u};
\foreach \x/\v in {1/\a,2/\b,3/\c,4/\d} {
\node[font=\small] at (\x,-\y){\v};}}
\draw[warm,very thick,rounded corners=1.2pt] (.51,-.51) rectangle (2.49,-1.49);
\begin{scope}[shift={(10,-2.88)},x=1cm,y=1cm]
\foreach \ang/\v in {90/0,30/20,-30/1,-90/25,-150/6,-210/18}{\coordinate (p\v) at (\ang:1.52);}
\draw[warm,line width=1.3pt] (p0)--(p20)--(p1)--(p25)--(p6)--(p18)--cycle;
\foreach \v in {0,1,6}{\node[circle,draw=accent,fill=accent!9,minimum width=7mm,inner sep=0pt] at (p\v){\v};}
\foreach \v in {20,25,18}{\node[draw=warm,fill=white,minimum width=7mm,minimum height=6mm,inner sep=0pt] at (p\v){\v};}
\end{scope}
\end{tikzpicture}
\end{center}

\noindent\small In B027 the column labels identify the four possible legs in root order. A dash indicates a missing leg. The six-cycle on the right uses the highlighted entries at centre $0$ and the original mark $25$.
% End chapters/legs14.tex
\par}

\clearpage
\subsection{Blocking collisions and restoring the deleted root}

Fix all roots and the mark $y$, with $a_1a_2$ light.
For each position $i$ relax the family to all injective stars with the
required edges and $ca_j$ light for all $j\ne i$.
Impose no test on $ca_i$. Drop the threshold and all colour tests. Choose a maximal packing
with distinct centres and disjoint sets of leg colours. It has at most
$t-1$ stars, since $t$ would realise $H_{4,t}$. Record their leg
colours. For each packed centre also record its common neighbours
with one chosen root $a_j$, $j\ne i$. This costs at most $L$ more
per centre and catches a centre collision even when all colours change.
The union $B$ over all four choices of $i$ has size at most
$B_0=4(t-1)(4+L)$ and hits every relaxed family. It is fixed once
per ordered root list and mark.

Charge an actual star to any position $i$ with $b=z_i\in B$.
Remove $x=a_i$. Write $T$ for the three other roots in their positions,
retaining $y$ in $T$ exactly when $i>2$. For a colour $b$ define $C_b$
using only the three other roots. A vertex $w$ belongs to $C_b$ if
it is adjacent to $b$, outside those roots, and admits distinct colours
$v_j\ne b$ with $w-v_j-a_j$ a path and both $wa_j,bv_j$ light
for $j\ne i$. The original centre belongs to $C_b$. Fix one witness
per member. Choose $M>1+L(1+B_0)$.

\textbf{Small sets.} If $|C_b|\le M$, first choose all roots and $y$
in $O(N^3D^2)$ ways by starting from the marked path. There are
boundedly many choices for the hit in $B$, its position, the centre and
the three other colours, the last by lightness of $ca_j$.
This contribution is $O(N^3D^2)$ or $O(RN^3D^2)$.

\textbf{Large sets.} For fixed $T$ put $m_b=0$ on small sets. Otherwise
count completions with $x\sim b$ outside the remaining roots, $b\ne y$,
and a legal mark (the marked endpoints are a light pair joined through
$y$). A completion includes $y$ when $i\le2$ and consists of $x$
alone otherwise. Every completion forces $b\in B$ for that full list.
Indeed, if $b\notin B$, forbid $x$ as centre and all colours of
$B\cup\{y\}$ on the old legs. A forbidden colour $v$ occurring in
any position excludes at most $L$ centres in total, since $bv$ is
light and each such centre is adjacent to both. Some witness survives,
giving a relaxed star avoiding $B$, a contradiction.

Thus $\max_b m_b\lesssim D$ by the degree cap and at most $L$ marks
per light pair. Also $\sum_b m_b\lesssim H$, where $H=D^2$ for
$i\le2$ and $H=N$ otherwise. Indeed, there are $O(H)$ completions
ignoring $b$, and for each the same fixed $B$ covers every eligible
$b$. Counting only the actual weighted stars at this step could
destroy that uniformity.

\clearpage
\subsection{The second moment and the LP projection}

For each fixed $T$ put $S_c=\sum_{b\sim c}m_b$. When $S_c>0$ draw
$Q$ independent colours with probabilities $m_b/S_c$ in the neighbourhood
of $c$. A repeated colour or a light pair is certain. A union bound over
pairs of draws, followed by summation over $c$, gives
\[
 \sum_c S_c^2\lesssim KD\sum_b m_b^2+
                L\Big(\sum_b m_b\Big)^2
             \lesssim D^2H+H^2 .
\]
The first term pays for repeats. In the second term each light pair
has at most $L$ common centres. These draws take place for the fixed
completion counts only.

Fix a hit position in the large case. At $(T,c)$ each hit and completion
permit at most $L^3$ choices for the old colours. Write $A$ for an upper
bound on the number of lists, $V$ for an upper bound on the number
of supported $(T,c)$, and $G=D^2H+H^2$. The two kinds of positions give
\[
\begin{array}{c|ccc}
 & A&H&V\\ \hline
 i\le2& N^3&D^2&ND^6\\
 i>2& N^2D^2&N&ND^6
\end{array}
\]
up to constant factors. Count three old legs from a centre for $V$,
using at most $L$ choices for a retained mark. Cauchy--Schwarz over
$(T,c)$ bounds the square of the unweighted contribution by $O(AVG)$.
In the weighted case for $i\le2$ multiply this by $R^2$.
For $i>2$ all contributions at $(T,c)$ share the weight $w_{T,c}=1/P(c,y)$
on the actual support, zero elsewhere. The two retained marked paths
and one further leg give
\[
 V'=\sum_{T,c}w_{T,c}\lesssim
 D^2\sum_{c,y:P(c,y)>0}P(c,y)^2/P(c,y)\lesssim ND^5.
\]
Hence $\sum w_{T,c}^2\le RV'$ and the weighted square is $O(RAV'G)$.

Take a largest contributing branch and, within $G$, a largest term.
The selected contribution is positive and controls the whole count up to a fixed factor. We never take a logarithm of zero or impose the smaller summand as an upper bound. The resulting upper exponents
for $e=ND$ are as follows.
\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
&Low $D$ & Small & Mark, diag. & Mark, light & Other, diag. & Other, light\\
\midrule
Unit weight&$4/3$&$11/8$&$7/5$&$7/5$&$7/5$&$17/12$\\
Path weight&$4/3$&$11/8$&$7/5$&$7/5$&$11/8$&$7/5$\\
\bottomrule
\end{tabular}
\end{center}
For instance the final entry follows from $N^2D^{14}\lesssim
(N/D^3)(N^2D^2)(ND^5)N^2$, giving $D^{10}\lesssim N^4$.
Taking the maximum within each row and using the stronger estimate
gives $7/5$ without a logarithmic loss.

The independent verifier tests all local rows, primal points and
nonnegative duals with exact fractions. In the final 24-row LP
the only positive multiplier is $1/5$ on $5x-7n_0\le O(1)$, where
$x=\log e$. This projected bound holds for the original graph by
maximality. No moment from another reduction is needed.
The order variable is now normalised to one. The previous point $x=10/7$, $n_0=1$ violates the new row by $1/7$.
The earlier literature value $17/12$ plays no role in this deduction.
% End chapters/stars14.tex
\endgroup
\clearpage
% Begin chapters/registry14.tex
\section{Which rows enter the last step?}\label{sec:host14}

For each of the fourteen inputs there is a single positive multiplier in
the last outer dual vector. Here $x$ denotes the edge exponent with the
order exponent normalised to one. The internal variables of a joint draw
or a star have already been eliminated.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Construction & Inputs & Rows per input & Active row & Weight\\
\midrule
Crown $D_4$ & 7 & 23 & $8x\le13$ & $1/8$\\
Crown $D_5$ & 1 & 23 & $15x\le26$ & $1/15$\\
Crown $D_6$ & 1 & 23 & $24x\le43$ & $1/24$\\
Four marked roots & 5 & 24 & $5x\le7$ & $1/5$\\
\bottomrule
\end{tabular*}
\end{center}

Multiplying the active row by the last entry gives the desired inequality
even after all other rows are deleted. The matching primal point shows
that those other rows do not lower the optimum further. The finite bounds
proved above justify the active rows on the original host. In particular,
the local paths counted after deleting high-degree vertices need never
be equated with moments on a graph obtained by a minimum-degree deletion.

\subsection{Checking the auxiliary square row}

Each four-root calculation also uses $2\delta+t_2\le1$ before the final
step. Here $\delta=x-1$. Start with rows $0,1$ and two auxiliary columns
joined to both. Attach all remaining rows to those columns. Each original
column now has two older pins with two distinct common neighbours.
Attach that column to its two pins. This construction gives a square
schedule for the entire input. If the input has $m$ rows and $k$ columns,
the collision charge in Theorem~\ref{thm:square10} is exactly
$\binom{m}{2}+\binom{k+2}{2}$. Omitting the auxiliary labels would change
the charge.

Use the same bipartite cut and pruning for this row and for the trace
rows, as in Proposition~\ref{prop:common11}. The square estimate
$D^2 T_4\le AN$ gives the required inequality along the common subsequence.
At $0\le\delta\le1/3$ the formal choice $t_1=2\delta$, $t_2=\delta$ and
$t_j=0$ for $j\ge3$ satisfies all the moment inequalities. This is an
extension of the scalar exponent to feasible coordinates. No assertion
of graph realisability is needed in this range.

\clearpage
\section{Two registers on the same inputs}\label{sec:register14}

Use the ordered input matrix, order $14$, budget $100$ and work limit
$100\,000$ with all default routes. This calculation can revisit a matrix
seen at a different order or with fewer available routes in the original
blind rounds. For every input compare the canonical certificate of the
whole calculation with the record in the corresponding register.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Status & Archive & Recomputed & Recomputed\\
& Final & Initial & Final\\
\midrule
Inherited & 1,677 & 1,668 & 1,668\\
Individually registered & 121 & 126 & 140\\
Rank-two rule & 3 & 3 & 3\\
External & 67 & 57 & 57\\
Research pending & 0 & 14 & 0\\
\midrule
Total & 1,868 & 1,868 & 1,868\\
Admitted upper bounds & 1,801 & 1,797 & 1,811\\
Matching bounds retained & 678 & 678 & 678\\
\bottomrule
\end{tabular*}
\end{center}

The last two lines count overlapping subsets of the total.
The columns refer to the same ordered list of inputs. They cannot be
added. Relative to the archive, nineteen recomputed upper bounds improve.
Five in round 46 agree with proofs already recorded after that round.
The other fourteen are precisely those in Theorem~\ref{thm:cases14}.
None of their lower witnesses closes the interval.

\term{Scope.} For the five marked inputs $7/5$ saves $1/60$ over the
archived $17/12$ and $1/35$ over the former internal $10/7$.
The proposed $11/8$ from Section~\ref{sec:impact11} remains outside the
proof. The registration covers the checked computation with its ordered
input and winning construction. The archive in Chapter~\ref{ch:cases21}
remains unchanged.

\term{Reproduction.} The review uses two indices. One lists the archive, the other the fourteen new proofs. The latter
records the member of the recomputation archive and the digest of its
complete certificate. The independent checks verify the 472 original edges, the joint schedules, the local linear
programs and the outer duals. The analytic estimates on arbitrary hosts
are given in this chapter.
% End chapters/registry14.tex
% End chapters/cases14.tex
\partline{XIV\enspace Reverse discovery}
% Begin chapters/reductions14.tex
\chapter{Replacing edges by paths}\label{ch:reductions14}

A certificate may take a large graph apart and apply a theorem to a
smaller graph. For example, compressing the sixteen two-edge paths in
\code{R10-A05} gives a base with eleven vertices. The bound $3/2$ for
that base gives $7/5$ for the input. What happens if a single two-edge
path is replaced by a four-edge path? The base is unchanged. The lifting
argument must now leave room for two more vertices on a particular edge.

We use ordinary, non-induced copies. A bound $b$ in this chapter always
means $\ex(n,F)\le C_F n^b$ for all $n$. We record the constant-factor
conclusions explicitly because substituting a bound with an unspecified
subpolynomial loss would change a hypothesis in the lifting argument.

\section{The base graph}

\begin{proposition}[Four base certificates]\label{prop:base14}
Let $H$ be a connected simple bipartite graph with an edge and let $K$
be its core obtained by iteratively removing vertices of degree at most
one. Each of the following tests gives the indicated bound for $H$.
\begin{enumerate}
\item If $K$ is empty, take $\beta=1$.
\item If $K$ is an even cycle of length $g$, take $\beta=1+2/g$.
\item If $K$ has girth $g$ and deleting one vertex gives a forest, take
$\beta=1+2/g$.
\item Start with at most $r$ vertices on each shore, $r\ge2$. Suppose
the rest of $K$ can be added in two independent sets in succession,
each new vertex having at most $r$ earlier neighbours. Take $\beta=2-1/r$.
\end{enumerate}
\end{proposition}

\begin{proof}
Prune vertices of current degree less than $|V(H)|$ in the host, losing
at most $|V(H)|n$ edges. If the remainder is nonempty, any copy of $K$
can be extended by inserting the removed vertices of $H$ in reverse order.
Each requires at most one prescribed neighbour, and all earlier images
can be avoided. For the empty core start with the empty copy.

The second case uses the even-cycle theorem [1]. In the third case the
cycle forces feedback vertex number at least one, and the deletion gives
equality. Apply Liu and Yang [2, Theorem 1.1] to $K$, colouring every
host edge differently. This gives the ordinary upper bound even though
the theorem concerns rainbow copies. No matching ordinary lower bound
follows from this use of colours.

For the last case take the complete two-stage graph of Grzesik, Janzer
and Nagy [3, Definition 1.4] with multiplicity $|V(H)|$. Embed the first
set in its starting $K_{r,r}$. At each stage extend every earlier
neighbourhood to an $r$-set on the opposite shore of the current
complete construction. Even an empty neighbourhood can be padded.
Each resulting $r$-set has enough distinct new vertices for all demands
assigned to it. No within-stage edges need to be realised. This embeds
$K$, so [3, Theorem 1.5] applies by subgraph monotonicity.
\end{proof}

\term{Finite checks.}
Every peeling layer must be exactly the current set of vertices of
degree at most one. For the feedback rule the recorded simple cycle
gives an upper bound on the girth. Testing each edge for a shorter
alternative path after suppressing that edge gives the converse.
On deleting the specified vertex, the identity $e=v-c$ with $c$ the
number of components detects a forest. For the two-stage rule the
root capacities apply separately to the two shores. The two independent
sets must be disjoint and exhaust the remaining vertices. An arbitrary
$r$-degenerate ordering alone would be insufficient.

\section{One minimum length, many prescribed lengths}

\begin{theorem}[Path transfer with two additional vertices]\label{thm:path14}
Write $H=(A,B,E)$ as in Proposition~\ref{prop:base14}. Suppose
$\ex(n,H)\le C_H n^\beta$ with $1\le\beta\le2$. Choose positive integral
lengths $h_e$ of the same parity and let $k=\min_e h_e$.
Replace every $e$ by a path of $h_e$ edges. All internal vertices must
be new and distinct across the paths. Add distinct new vertices $u_A,u_B$
adjacent respectively to all of $A$ and all of $B$. Write $J$ for the
result. For every subgraph $F\subseteq J$ with an edge,
\[
                  \ex(n,F)=O\bigl(n^{\,1+1/(k+2-\beta)}\bigr).
\]
\end{theorem}

For equal lengths this is the upper bound of Conlon and coauthors
[4, Theorem 1.3]. We give the details for all lengths here. Their treatment
of short paths motivates the first step. The unequal lengths enter twice,
in a tree attached to one side and in a repeated replacement operation.
It suffices to force $J$.

\subsection{Passing to comparable degrees}

Put $r=k+2$, $s=1/(r-\beta)$ and $q=|V(J)|$. The case $s=1$ is trivial.
Otherwise, if the bound fails, take a sequence of $J$-free bipartite graphs
with $e/n^{1+s}\to\infty$ by retaining a cut containing half the edges.
In each graph choose a subgraph of order $N$ and size $e$ maximising
$e/N^{1+s}$. For any designated $l$ vertices, $1\le l\le N/2$,
the number of edges meeting these vertices is at most
\[
                    2^{1+s}(l/N)^s e .
\]
Indeed, add $l$ other vertices uniformly without replacement. Each
incident edge survives with probability at least $l/N$ and maximality
bounds the induced edge count by $(2l/N)^{1+s}e$.

Choose $\theta=2^{-5\lceil 1/s\rceil}$. Vertices of degree greater
than $2e/(\theta N)$ number at most $\theta N$. Removing them costs
at most $e/8$ edges. Next remove vertices of current degree below
$e/(4N)$ until none remain, losing at most another $e/4$.
Write $m,D$ for the order and maximum degree of the remaining graph $G$.
Thus
\[
       \delta(G)\ge\lambda D,\qquad D/m^s\longrightarrow\infty,
       \qquad \lambda=\theta/8.
\]
All constants below are independent of this diverging ratio.

\subsection{Why a concentration of short paths already embeds the target}

Use oriented simple paths. Every edge is good, and $f_1=1$.
For $2\le j\le k$, call a path admissible if its proper subpaths of
positive length are good. It is good if also at most $f_j$ admissible
$j$-paths have its ordered endpoints. With $t=|A|$ and
$\eta=(\lambda/2)^r/(4r^2)$, choose recursively
\[
 f=f_{j-1},\qquad R_j=\left\lceil4(q+t+3)(f/\eta)^t\right\rceil,
 \qquad f_j=R_j(j-1)^2 f^2.
\]
The endpoints of an admissible but non-good $j$-path have $R_j$
internally disjoint $j$-paths between them. Indeed, otherwise a maximal
such family of admissible paths would supply at most $(R_j-1)(j-1)$
internal vertices hitting them all. For a specified hit and its position
there are at most $f^2$ choices because both pieces are good.
This contradicts the threshold. Call such endpoint pairs heavy.

Fix a vertex $v$. We claim there are at most $\eta D^j$ admissible
non-good $j$-paths with $v$ in the second position. Write $\Gamma_i(w)$
for endpoints of simple paths of length exactly $i$ starting at $w$.
Failure of the claim would give at least $(\eta/f)D^j$ heavy pairs in
$X\times Y=N(v)\times\Gamma_{j-1}(v)$, since the suffix starting at $v$
is good. Put $T=D^{j-1}$. For $t$ independent uniform samples from
$X$, let $U$ be their common heavy neighbourhood in $Y$. If $d_y$
counts heavy neighbours in $X$, then convexity, padding to $T$ terms,
gives
\[
       \EE |U|=\sum_{y\in Y}(d_y/|X|)^t
                  \ge T(\eta/f)^t.
\]
Samples with a repetition contribute at most $T\binom t2/(\lambda D)$.
Consequently there are distinct $x_a\in X$ for $a\in A$ with
$|U|\ge T(\eta/f)^t/2$ once $D$ is large.

Fix $a_0\in A$ and set $W=\Gamma_{j-1}(x_{a_0})$. Bipartiteness
puts $U$ and $W$ on opposite shores. Each $u\in U$ has at least $R_j$
neighbours in $W$ from its internally disjoint paths to $x_{a_0}$.
Both sets have size at most $T$, so
\[
       \frac{e_G(U,W)}{|U|+|W|}
          \ge \tfrac14 R_j(\eta/f)^t\ge q+t+3.
\]
Prune vertices of degree below $q+t+3$ in this bipartite subgraph.
Some graph remains. Now remove $v$ and the chosen $x_a$, leaving
minimum degree greater than $q$.

Use a tree consisting of the star from $u_B$ to $B$, and for each
$ab\in E$ attach an arm of length $h_{ab}-j$ at $b$. A zero arm ends
at $b$. There are at most $q$ vertices, and parity allows every arm
end to lie in $U$. Embed the tree greedily in the pruned graph.
Join each $x_a$ to the corresponding arm end by one of its heavy
paths. At each step at most $q$ occupied vertices have to be avoided
internally, and each forbids at most one of the disjoint choices. Shared
ends of zero arms cause no difficulty. With $v$ as $u_A$ this constructs
$J$, proving the claim.

\subsection{A family with unique short segments}

At least $m(\lambda D/2)^r$ simple oriented $r$-paths exist for large $D$.
A bad segment of length at most $k$ contains a shortest bad segment
and this one is admissible. For each length $j$ and starting position
the claim bounds the number of affected paths by
$m\eta D^jD^{r-j}$. There are at most $r^2$ choices. Thus a positive
fraction of the original lower bound remains. This argument is empty
when $k=1$.

Label the vertices independently and uniformly by $0,\ldots,r$ and keep
paths whose positions have those labels. For every interval of length
from $1$ to $k$ and every occurring ordered pair of endpoint images,
choose uniformly one occurring segment, independently for each key.
Keep paths agreeing with all chosen segments. Every retained position
sequence before this second selection uses distinct keys, each with
at most $f_k$ options. Linearity of expectation in both selections
leaves a family $\mathcal P$ of size at least $cmD^r$ for a fixed $c>0$.
Two members agreeing at both ends of an interval of length at most
$k$ now agree on the entire interval.

\subsection{Making one path longer without disturbing another}

Write a path as $uQv$ with $Q$ a $k$-path from $x$ to $y$.
If any $h_e>k$, put $M=q+2$ and repeatedly remove a whole nonempty
group meeting either condition below, using its current size.
\begin{enumerate}
\item At a fixed pair $(x,v)$ there are fewer than $M$ distinct suffixes
$Qv$. Each suffix permits at most $D$ predecessors $u$. At most
$Mm^2D$ paths are lost altogether.
\item At a fixed $Q$ fewer than $M$ last vertices $v$ occur. There are
at most $mD^k$ middle paths, hence at most $MmD^{k+1}$ losses.
\end{enumerate}
A key charged in either rule disappears permanently. The survivor
family can be empty.

For a surviving $Q$, the second condition allows a fresh $z$ with
suffix $Qz$. The first condition then supplies at least $M$ distinct
suffixes from $x$ to $z$. They are internally disjoint. A shared
internal vertex must have the same position in both, and the two
intervals back to $x$ and forward to $z$ each have length at most $k$.
Uniqueness would make the suffixes identical.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.9cm,thick,every node/.style={font=\small}]
\draw[muted,dashed] (0,0) .. controls (1.8,1.8) and (5.2,1.8) .. (7,0);
\draw[accent,line width=1.3pt] (0,0)--(4,0);
\draw[warm,line width=1.3pt] (4,0)--(5.5,0)--(7,0);
\draw[ink,->] (7,0)--(9,0);
\foreach \x/\name in {0/x,4/y',5.5/z,7/y}
  \fill[ink] (\x,0) circle (2.1pt) node[below] {$\name$};
\node[muted,above] at (3.5,1.31) {old $Q$, length $k$};
\node[accent,above] at (2,0) {new $Q'$, length $k$};
\node[warm,above] at (5.5,0) {$+2$};
\node[above] at (8,0) {fixed tail};
\end{tikzpicture}
\end{center}
Choose a suffix $Q'z$ whose interior avoids all currently used vertices
and append $zy$, which exists because $Qz$ occurred. Each forbidden
vertex prevents at most one suffix, so the choice is possible as long
as at most $q$ vertices are occupied. Replace $Q$ by $Q'zy$.
The initial $Q'$ itself occurs in a surviving path. It can be replaced
again, keeping the new tail fixed. The witness for $Q'$ need not begin
at the same $u$. Only the original end $x$ must stay adjacent to $u$.

\subsection{Slices and the three alternatives}

Fix $u,v$ and join $x$ to $y$ if $uQv$ survives. The label classes of
$x,y$ are disjoint even if $k$ is even, and each edge determines $Q$.
Different edges in the slice have internally disjoint middle paths.
A shared internal position $i$ would satisfy $2\le i\le k$, so agreement
propagates to $u$ and $v$ by short intervals. No internal position can
be an endpoint or an apex by the labels.

A copy of $H$ in this slice has a consistent orientation by connectedness.
Interchange the two apex roles if necessary. The middle paths realise
the uniform-length version with both apices. Apply $(h_e-k)/2$ replacements
on each edge from the $x$ end. Every intermediate copy has order at
most $q$. This forces $J$, which is impossible. Thus the slice has
at most $C_H(2D)^\beta$ edges, since each side is contained in the
neighbourhood of its respective apex. Summing over slices gives
\[
       cmD^{k+2}\le C_H 2^\beta m^2D^\beta + M m^2D + M mD^{k+1}.
\]
The last two terms can be omitted for equal lengths. For large $D$ absorb
the last term into the left and use $D\le D^\beta$. We get
$D^{k+2-\beta}=O(m)$, contradicting $D/m^s\to\infty$.
This proves Theorem~\ref{thm:path14} before taking logarithms.
\hfill\qedsymbol

For the exact projection put $z=\log_m D$ and $p=\log_m|\mathcal P|$.
In the limit $p\ge1+(k+2)z$. One summand pays at least a third of
the mass. The alternatives give respectively
\[
\begin{array}{rclcl}
 p&\le&2+\beta z&\Longrightarrow&z\le 1/(k+2-\beta),\\
 p&\le&2+z&\Longrightarrow&z\le 1/(k+1),\\
 p&\le&1+(k+1)z&\Longrightarrow&z\le 0.
\end{array}
\]
Take the maximum over the alternatives. The first bound is largest.
For a list of positions the checker may also pay for a gap of length
$g$ by at most $D^g$ walks instead of a free vertex with $m$ choices.
For any fixed number of walk payments, taking the shortest gaps
minimises the power of $D$. This explains all extra rows generated
by \code{transfer}. On \code{lengthen01}, fifteen lengths are two
and one is four. The base has the fourth certificate of
Proposition~\ref{prop:base14} with $r=2$. The three limits on $z$ are
$2/5,1/3,0$, giving the same $7/5$ as in the equal-length example.

\term{What must be checked.}
Reconstruct the two base shores, all paths, their complete edge coverage
outside the apices and the connected simple base. Check that each
present apex has neighbours on only one base shore, with distinct roles
when both are present. Omitted apices or missing incident edges are
handled by subgraph inclusion. For unequal paths verify the minimum
length, common parity, each auxiliary tree, the interval implications
and every LP branch. Checking a local LP by itself would allow all
combinatorial hypotheses to go missing.
\par\smallskip

\section{Odd paths and cube witnesses}

\begin{proposition}[Recovering compressed paths]\label{prop:ear14}
Compress a simple path of odd length $l\ge3$ with all internal vertices
of degree two to a single edge, retaining that edge if already present.
If the compressed graph has bound $b$, the original graph has bound
$\max\{b,1+2/(l+1)\}$.
\end{proposition}

\begin{proof}
Write $q$ for the order of the original graph. For each host edge
whose endpoints admit fewer than $q$ internally disjoint simple
$l$-paths, the interiors of a maximal such family hit every such path.
The hitting set avoids both endpoints and has size at most $(l-1)(q-1)$.
Sample each vertex independently with probability $1/2$. Keep a
deficient edge when its endpoints are sampled but its hitting set is
missed. Each has a constant survival probability bounded away from zero.
No surviving $(l+1)$-cycle is possible, by using its other $l$ edges
against the hitting set of any one edge. Thus the number discarded as
deficient is $O(n^{1+2/(l+1)})$ by [1]. After finding the compressed
graph on the remaining edges, lift its specified edge in the original
host. Among $q$ disjoint alternatives one avoids all other images.
\end{proof}

Iterate in reverse order. For the final reduced graph check injectivity
of its assignment to words of length $d$ and Hamming distance one for
each required edge. This operation uses the cube as a \emph{forbidden
supergraph}. The ambient graph in the Turán problem remains arbitrary.
The next input supplies the two numerical bounds. The dimension $d$
here is unrelated to the Flag order.

\begin{theorem}[Quintero, two instances of Theorem 1 in {\rm [5]}]\label{thm:cubebound14}
The cubes $Q_4,Q_5$ have respective bounds
$\frac{141577}{82944}$ and $\frac{441123}{249856}$.
\end{theorem}

\term{Verification of the cited estimate.}
We detail the proof for these dimensions, following the reflection and
codegree arguments of Bernardo Quintero [5, Sections 2--5]. The larger
dimension recursion in that work is unnecessary. Write $m=2^{d-1}$,
$D=(d-1)m$, $a=(m-1)/D$, $b=a+\epsilon$. The desired bound is $2-b$.
Use the parameters
\[
 \tau=(1-b)/d,\quad \rho=b(1-b),\quad
 \gamma=d-1/b,\quad \Psi(b)=db-1-(d-2)b^2.
\]
Substitution gives
\[
\begin{array}{crrcl}
 d&\epsilon&D\epsilon&&\text{small-codegree check}\\
 4&119/82944&119/3456&&D\epsilon\le\rho/6\\
 5&29/249856&29/3904&&D\epsilon\le\Psi(b).
\end{array}
\]
For $d=5$ the expression $\Psi(a)/(D-d+2)$ equals $29/249856$.
In both rows $1/d<b<1/(d-1)$, $0<\tau<\rho$ and
$D\epsilon<\gamma\tau<\tau$.

\subsection{The count that must be large}

Suppose the claimed estimate fails. Pass to a bipartite $Q_d$-free
host sequence, maximise the ratio of edges to order to the power $2-b$,
and remove the edges meeting vertices of degree above a sufficiently
large multiple of the average. Keep these vertices isolated. The
incident-edge calculation in the proof of Theorem~\ref{thm:path14}
with $s=1-b$ shows that at least half the edges remain. For the resulting
order $n$, density $p=2e/n^2$ and $L=pn^b$ we have
\[
 L\to\infty,\qquad \Delta(G)\le \Delta=Cnp,\qquad
 e(G[W])\le C L|W|^{2-b}
\]
for a fixed $C$ and every vertex set $W$. Suppress constants depending
only on dimension. Set $r=n^{-\tau}$. Two vertices are close when equal
or when their codegree $c$ is at least $r\Delta$. All other pairs are far.

For a vertex set $U$, put $t_y=|N(y)\cap U|$. A set of $m$ vertices
contains a $d$-subset with fewer than $m$ common neighbours. Otherwise
one could embed a parity class there and choose its opposite class
greedily, since the $m$ vertices would be on a single shore.
When $t_y\ge m$, double counting $m$-subsets of $N(y)\cap U$ shows
that a fixed positive proportion of its $d$-subsets have this property.
Each occurs at most $m-1$ times as $y$ varies. Consequently
\[
           \sum_{y\in N(x)}(1+t_y)^{d-1}\ll\Delta+|U|^d.
\]
Take a subset of the close neighbours of $x$, excluding $x$, of size
at most $\lfloor\Delta^{1/d}\rfloor$. The sum of its codegrees with $x$
is $O(\Delta)$, so its size is $O(1/r)$. Since $\Delta r^d\to\infty$,
the cap cannot bind. Thus every close neighbourhood has size
$s_0=O(1/r)$ or less. In particular, choosing a neighbour of a known
image and up to $d-1$ further neighbours of that new image in a fixed
union of boundedly many close neighbourhoods costs only $O(\Delta)$.
The union may depend on all previously exposed images.

Let $H_i$ count labelled homomorphisms of $Q_i$, and put
$Z=H_2/(n^4p^4)$. On the $H_i$ maps, join two maps if their images
are adjacent pointwise. An ordered edge is a $Q_{i+1}$ map and a
four-cycle homomorphism is a $Q_{i+2}$ map. Two applications of
Cauchy--Schwarz give $H_{i+2}\ge(H_{i+1}/H_i)^4$.
Thus $2^{-i}\log H_i$ is convex. Extrapolating from $0,1$ and then
from $1,2$ gives $Z\ge1$ and
\[
 H_i\ge n^{2^i}p^{i2^{i-1}},\qquad
 (H_{d-1}/H_{d-2})^4\ge n^{2m}p^{dm}Z^{D/2}.
\]

Say a parity spreads if some distance-two pair in it has far images.
The $Q_{d-1}$ maps failing this on one parity number $O(n\Delta^{m/2})$.
Start on that parity and explore opposite vertices in connected
distance-two order. Each new vertex shares a known neighbour with
the explored part, so all its unknown neighbours have images close to
that known image. Apply the preceding $O(\Delta)$ estimate at each step.
This count is $o(H_{d-1})$, since $m/2-1-(d-2)mb/2>0$.
Delete the corresponding ordered edges in the graph on $Q_{d-2}$
maps. Every four-cycle homomorphism left spreads on both parities
of $Q_d$. If $M$ counts all such maps, the four-cycle inequality yields
\[
              \frac{M}{n\Delta^m}\gg L^D n^{-D\epsilon}Z^{D/2}.
              \tag{A}
\]

\subsection{The upper estimate by reflection}

The estimate from [5, Proposition 4] in this notation is
\[
  M\ll n\Delta^m(r^2+\Delta^{-1/2})
          +\Delta^{m-d}\sum_{x,z\ \mathrm{far}} c(x,z)^d.        \tag{B}
\]
A transposition of two bits, optionally complementing both, fixes a
set $T$ and exchanges two open quarters with no edges between them.
A half is $T$ together with one quarter. Count as exceptional those
maps in $M$ on which some half fails to spread on one parity, and let
$P$ be their number.

A positive fraction of $M$ collapses a particular same-parity pair,
since the graph is bipartite and $Q_d$-free. With $R$ a marked set
constrained to be constant, write $M_R$ for this restricted count.
On requiring spread of both parities in both halves for the current
reflection, condition on the images on $T$ and the common marked image.
The two half counts multiply. By Cauchy--Schwarz
\[
            M_R\le P+\sqrt{M_{R_1}M_{R_2}},
\]
where $R_i$ keeps the marks on $T$ and copies the marks of quarter
$i$ to both quarters. Both sets must be nonempty to recover the common
image. Translate the pair to zero and a word beginning in $11$.
Duplicating $00$ across the complemented interchange gives zero and
$e_1+e_2$. From the even words supported on the first $j$ coordinates,
duplicate $10$ on bits $j,j+1$ by the ordinary interchange and then
$00$ by the complemented one. The resulting set is all even words
supported on $[j+1]$. Both operations leave a fixed mark.
At the end an entire parity would be constant, so the last count is zero.
At each of boundedly many steps, if the current count is at least
$cM$ and $P<cM/2$, the chosen successor has size at least $c^2M/4$.
This proves $M\ll P$.

Fix an exceptional half on parity $X$, omitting the quarter $00$ on
bits $1,2$, and let $H$ be its $X$ positions. Every distance-two
pair in $H$ is close. The opposite positions $Y$ in quarter $11$
have all neighbours in $H$ and cover it. This incidence graph is a
$(d-2)$-cube with two leaves on each of these $Y$ positions.
If all remaining $X$ images are close to some image in $H$, explore
this graph first from one $X$ image at cost $n$ and $O(\Delta)$ per
$Y$ position. Reserve for last the two common neighbours of a pair
witnessing spread in $X$. Both lie outside quarter $11$. Every other
$Y$ still has a known neighbour in $H$, so the same exploration estimate
applies using the union of close neighbourhoods of the images of $H$.
All $X$ are now known since $d>2$. Each reserved choice costs at most
$r\Delta$, giving $O(n\Delta^m r^2)$.

Otherwise translate a position far from all of $H$ to zero and call
$X$ even. Put $R_i=\{x\in X:\text{some bit among the first }i
\text{ is }1\}$. Count maps in $M$ where zero is far from $R_i$ and
distance-two pairs within $R_i$ changing bit $2$ or bit $d$ are close.
Call the count $K_i$. The present case is covered by $K_2$ up to a
fixed multiplicity. Interchange bits $1,i+1$ for $2\le i\le d-2$.
The far pair $0,e_2+e_d$ is fixed. No required close pair crosses
the open quarters, since neither distinguished bit moves.
Duplicating $10$ therefore preserves the constraints on $R_{i+1}$.
If $Y$ spreads on both halves, Cauchy--Schwarz gives at most
$\sqrt{M K_{i+1}}$. Otherwise $3m/4$ positions on $Y$ are connected
by close pairs, and the same holds on $H\subset X$ using only changes
of bit $d$ and one other bit. Indeed omitting bit $d$ leaves masks
meeting $\{1,2\}$, connected under single-bit changes. A perfect matching
links the two large sets by some cube edge. Start there and follow
both close connections, then ordinary edges. This costs at most a constant
times
\[
 n\Delta\,s_0^{3m/2-2}\Delta^{m/2}\ll n\Delta^{m-1/2}
\]
by $s_0^d\ll\Delta$ and substitution of $d=4,5$.

Finally $R_{d-1}=X\setminus\{0\}$. Remove zero and its $d$ neighbours.
For $e_j$ choose $\ell\in\{2,d\}\setminus\{j\}$ and
$w_j=e_j+e_k$ with $k\notin\{j,\ell\}$. Given image $z$ at zero, the
product of the $d$ codegrees with the images of $w_j$ is bounded by
the average of their $d$th powers. For each summand fix that $w_j$
image and omit coordinate $\ell$ from even words. Their remaining
masks are nonempty. Each mask of size at least two corresponds to an
even vertex $x$ paired with the remaining odd vertex $x+e_\ell$.
The other neighbours of this odd vertex correspond to single-bit changes
of the mask, hence have images close to the image of $x$. Starting at
the two-element mask of $w_j$, visit masks of size at least two in
connected order. These $m-d$ steps also expose the singleton masks.
They cost $O(\Delta^{m-d})$. The image pair at zero and $w_j$ is far,
so summing gives the last term of (B). Iterating the preceding
square-root estimate with this terminal bound just as for $M_R$
establishes (B).

\subsection{Paying for the far pairs}

We show
\[
              \sum_{x,z\ \mathrm{far}} c(x,z)^d
                  \ll n\Delta^d L^d Z n^{-D\epsilon}.             \tag{C}
\]
Put $u_0=L n^{-\rho}$. For $u\ge u_0$ the number of $z$ with
$c(x,z)\ge u\Delta$ is $O((L/u)^{1/b})$, uniformly in $x$.
Indeed take these $z$ on one side and $N(x)$ padded by dummy vertices
to size $\lceil\Delta\rceil$ on the other. The density is at least
$u/2$ if the first set is nonempty. Sample the larger side down to
the smaller, preserving at least the density on some choice.
The induced edge bound forces the smaller size to be
$O((L/u)^{1/b})=O(n^{1-b})$. This cannot be the padded side since
$\Delta/n^{1-b}\to\infty$. Sum dyadically over
$u_0\Delta\le c(x,z)<r\Delta$. The resulting contribution per $x$
is $O(\Delta^d L^{1/b} r^\gamma)$ since $\gamma>0$.
This suffices by $\gamma\tau>D\epsilon$.

For $d=5$, codegrees below $u_0\Delta$ cost at most
\[
 (u_0\Delta)^{d-2}H_2
      \ll n\Delta^d L^d Z n^{-\Psi(b)} ,
\]
using $\sum c(x,z)^2=H_2$. For $d=4$ this test is insufficient.
Here the eight even positions form four antipodal pairs.
Each odd neighbourhood is a transversal of these pairs and any two
of the eight neighbourhoods differ in at least two coordinates,
since two distinct odd vertices have at most two common neighbours.

A relation of density $\mu$ in a fourth Cartesian power contains a
random complete box with probability at least $\mu^{16}$. Indeed choose
one independent uniform value per coordinate, then duplicate coordinates
successively by independent uniform values. Each duplication gives
at least the square of the probability so far by conditioning on all
other coordinates. In a set of size $h$, apply this to ordered distinct
quadruples having at least eight common neighbours. A complete box
using eight distinct vertices embeds $Q_4$ by the antipodal description
and greedy choice of odd images. All eight vertices must lie on one
shore since intersecting transversals share a vertex and each has a
common neighbour. Thus a box of this relation requires a repeated vertex,
of probability at most $28/h$. For $h$ above a fixed constant, at least
half of all ordered quadruples are consequently distinct-entry tuples
having fewer than eight common neighbours.

Fix $x$ and consider the sets $N(x)\cap N(z)$ of sizes between that
constant and $u_0\Delta$, excluding the upper endpoint.
Take the union of their latter quadruples as a relation $W$ on the
padded $N(x)$ of size $N_0=\lceil\Delta\rceil$. Each tuple belongs
to at most seven such sets. Colour it by one witnessing $z$.
Write $P$ for its full box probability and $\mu=|W|/N_0^4$.
A full box cannot repeat vertices across coordinates. Repetition
within one coordinate costs at most $P^{1/2}/N_0$ by the duplication
inequality. With eight distinct vertices, two required odd neighbourhoods
must have the same colour or we get $Q_4$. Fix two coordinates where
these two transversals differ, and expose everything except the second
transversal's two values there. The face keeping the first transversal's
values at these two coordinates must already lie in $W$, with probability
at most $P^{1/4}$ by two more duplications. Its first transversal fixes
the colour $z$, so each fresh value must be in $N(x)\cap N(z)$.
Consequently
\[
   \mu^{16}\le P\le 4P^{1/2}/N_0+28u_0^2 P^{1/4},
   \qquad \mu\ll N_0^{-1/8}+u_0^{1/6}.
\]
The sum of the small fourth powers for this $x$ is at most
$14|W|+O(n)$. As $b/6<1/8$ and $4(1-b)-\rho/6>1$, this is
$O(\Delta^4 L^{1/6}n^{-\rho/6})$. Summing and using $\rho/6\ge D\epsilon$
proves (C) also in dimension four.

Now $r^2+\Delta^{-1/2}=O(n^{-D\epsilon})$. Combining (A), (B)
and (C) gives $L^{D-d}Z^{D/2-1}=O(1)$, impossible since $D>d$,
$Z\ge1$ and $L\to\infty$. This completes the check of the two
instances of [5].\hfill\qedsymbol

\term{Two applications.}
For \code{R07-A02} the lengths seven and eleven contribute at most
$5/4$ and $7/6$ respectively by Proposition~\ref{prop:ear14}.
The injection into $Q_4$ therefore gives $141577/82944$.
For \code{R07-A06} a direct injection into $Q_5$ gives $441123/249856$.
The bit strings and the rational arithmetic certify the applications.
The cited cube theorem remains an explicit mathematical dependency.
\par\smallskip

\section{Sources for the reductions}
\begingroup\small
\noindent [1] Z.~Füredi and M.~Simonovits.
\emph{The history of degenerate (bipartite) extremal graph problems}.
Theorems 2.32 and 4.6.
\href{https://arxiv.org/abs/1306.5167v2}{arXiv:1306.5167v2}.\par
\noindent [2] X.-C.~Liu and X.~Yang.
\emph{Rainbow Turán numbers of graphs with feedback vertex number one}.
Theorem 1.1.
\href{https://arxiv.org/abs/2607.07157v2}{arXiv:2607.07157v2}.\par
\noindent [3] A.~Grzesik, O.~Janzer and Z.~L.~Nagy.
\emph{The Turán number of blow-ups of trees}.
Definition 1.4 and Theorem 1.5.
\href{https://arxiv.org/abs/1904.07219}{arXiv:1904.07219}.\par
\noindent [4] D.~Conlon, O.~Janzer, T.~Jiang, J.~Kim, J.~Lee, H.~Liu,
S.~Longbrake and L.~Yepremyan.
\emph{A proof of the rational exponents conjecture}.
Theorem 1.3 and Section 3.
\href{https://arxiv.org/abs/2610.18713}{arXiv:2610.18713}.\par
\noindent [5] B.~Quintero.
\emph{Improved Turán bounds for hypercubes in every dimension at least four}.
Theorem 1 and Sections 2--5, preprint.
\href{https://hexagonmath.org/2612.06825v1}{Hexagon 2612.06825v1}.
\endgroup
% End chapters/reductions14.tex
% Begin chapters/counts14.tex
\chapter{Separating ordinary homomorphism counts}\label{ch:counts14}

Let $F$ be a fixed simple bipartite graph with an edge. Write $W(J)$ for the
number of labelled homomorphisms from a bipartite graph $J$ to a host $G$.
A map can identify vertices. Neither shore has a prescribed image.
For instance, $W(K_2)=2e(G)$. Forbidding $F$ means forbidding an injective
map preserving its edges, with no condition on nonedges.

A linear program proposes a possible size of $W(J)$ for each of several
graphs $J$. We can use those sizes to decide which two flags to multiply.
The validity of the resulting inequality must be independent of the
proposed sizes. We start by specifying the graph on which we do the
multiplication.

\section{Choosing the graph once}

\begin{lemma}[A host for all the counts]\label{lem:hostcounts14}
Suppose the upper exponent $\alpha=\alpha(F)$ exceeds one.
There is a sequence of $F$-free bipartite graphs of order $N\to\infty$
and average degree $D$ with all degrees between $cD$ and $CD$, where
$c,C>0$ are fixed, such that $\log_N D\to\alpha-1$.
For the endpoint test, if $\beta>1$ and $\ex(n,F)/n^\beta$ is unbounded,
there is such a sequence with $D/N^{\beta-1}\to\infty$ in place of the
specified logarithmic limit.
\end{lemma}

\begin{proof}
Take a sequence attaining the upper limit, or a sequence on which the
endpoint ratio diverges. A bipartite cut keeps at least half the edges by
averaging. Fix $1<\gamma<\alpha$ in the first case and $\gamma=\beta$ in
the second. In each cut choose a subgraph on $m$ vertices with $e$ edges
maximizing $e/m^\gamma$. This ratio tends to infinity, so $m\to\infty$.
In the first case, with $n$ the original order, we have
\[
 \log_m e \ \ge\ \gamma+(\alpha-\gamma+o(1))\log_m n
 \ \ge\ \alpha-o(1).
\]
The coefficient of $\log_m n$ is eventually positive. The upper limit for
the hereditary class gives the reverse bound up to $o(1)$.

For a fixed $K\ge4$, let $s$ count the vertices of degree greater
than $Ke/m$. The degree sum gives $s\le 2m/K$. When $s>0$ keep them and
choose $s$ other vertices uniformly. Every edge touching the high set
survives with probability at least $s/m$. Maximality of the ratio bounds the number
retained by $e(2s/m)^\gamma$. Thus at most
$2^\gamma(2/K)^{\gamma-1}e$ edges touch the high set. Choose $K$ so this
is at most $e/4$. Delete that set and repeatedly remove vertices of
current degree below $e/(4m)$. These removals cost at most another $e/4$
edges. The graph left has $N\ge m/K$ by the degree sum and all its
degrees are comparable with $e/m$. This proves both claims.
\end{proof}

\clearpage
\section{Products before logarithms}

Work on the graphs of Lemma~\ref{lem:hostcounts14}, with $D\to\infty$.
Write $A\lesssim B$ if $A\le C'B$ for a constant independent of the host.
Write $A\asymp B$ when both comparisons hold. Every count used below
is positive, since a bipartite pattern can be mapped to a single edge.
For a finite proof one subsequence suffices to define
\[
 \delta=\lim\log_N D,\qquad x=1+\delta,\qquad
 h_J=\lim\log_N W(J).
\]
Indeed $1\le W(J)\le N^{|V(J)|}$. The coordinates \code{n} and \code{d}
represent $1$ and $\delta$. The search order is a separate integer.

\begin{proposition}[Rules on one graph]\label{prop:calculus14}
The following reductions, rooted products, moment inequalities and
positive cancellations hold on the same host, up to constant factors.
They give simultaneous linear inequalities in the displayed limits.
\end{proposition}

\begin{proof}
\emph{Reduction.} Components contribute multiplicatively, with one
factor $N$ for each isolated point and value $1$ for the empty graph.
Deleting a leaf costs a factor comparable with $D$, since each remaining
map has between $cD$ and $CD$ extensions. Thus we retain the multiplicity
of every connected component of the $2$-core. Reordering vertices and
interchanging the two shores preserve ordinary counts. For a connected
$J$ with an edge and shores of sizes $a,b$,
\[
 ND^{\max(a,b)}\lesssim W(J)\lesssim ND^{a+b-1}.
\]
For the lower bound map the smaller shore to one vertex, then choose
the other images independently among its neighbours. For the upper bound
extend along a spanning tree. Deleting an edge while retaining all
vertices can only increase the count. Identifying two positions on the
same shore gives the count of maps satisfying that equality and hence
can only decrease the count.

\emph{Gluing.} Let $A,B$ have equally many distinct ordered roots.
Give them disjoint private vertices, identify like roots and suppress
duplicate edges. Use only bipartite products. Write $a(u),b(u)$ for the
numbers of extensions of each ordered root tuple $u$, zero when infeasible.
Even tuples with repeated entries must be included. Cauchy--Schwarz gives
\[
 W(A*B)^2
   =\Big(\sum_u a(u)b(u)\Big)^2
   \le\sum_u a(u)^2\sum_u b(u)^2
   =W(A*A)W(B*B).
\]
In the code the private sets are $U,V$. Discard omitted positions first.
No edge from $U$ to $V$ survives. A root edge can be required by both
flags, since its indicator squares to itself. With \code{split} enabled
only $B$ requires the root edges, so they disappear in $A*A$ alone.
Form the product before peeling. In particular the square of a two-edge
path rooted at its ends is a four-cycle.

\clearpage
\emph{Equal neighbourhoods.} Suppose $t$ distinct positions have
identical open neighbourhoods. They are independent. For each map $\phi$
of the remaining graph, let $c_\phi$ count the available images of one
such position. Retaining $i$ of them gives $W_i=\sum_\phi c_\phi^i$.
Here $0^0=1$. For $0\le j<i<t$, H\"older's inequality gives
\[
           W_i^{t-j}\le W_j^{t-i}W_t^{i-j}.
\]
Independent choices with replacement are essential. Using injective
extensions would replace powers by falling factorials.

\emph{Closed walks.} Let $A_G$ be the adjacency matrix and
$m_i(v)=(A_G^{2i})_{vv}$. Cauchy--Schwarz applied to
$A_G^{i-1}e_v$ and $A_G^{i+1}e_v$ gives
$m_i(v)^2\le m_{i-1}(v)m_{i+1}(v)$. All terms are positive under the
degree condition. The ratios are nondecreasing, so moving a unit from
the smaller index to the larger cannot decrease the product. Hence for
$i,j\ge1$,
\[
        m_i(v)m_j(v)\le m_1(v)m_{i+j-1}(v)
               \le \Delta(G)m_{i+j-1}(v).
\]
Multiply by the number of extensions of any remaining graph rooted at
$v$ and sum over $v$. Two cycles of lengths $2i,2j$ meeting only at
their root and attached nowhere else can therefore be replaced in an
upper bound by a cycle of length $2(i+j-1)$ and a factor $O(D)$. A
closed walk of length two is counted by a single edge. The
\code{fuse} test requires two distinct components after removing the
root, each with all original degrees two and exactly two neighbours of
the root. Each such component is a path joining the two attachments.

\emph{Elimination.} A product comparison has a signed integral vector
of powers, left minus right. If a positive count has coefficients
$p,-q$ in two comparisons, with $p,q>0$, take powers $q/g,p/g$,
where $g=\gcd(p,q)$, and multiply. Cancel the common count on the
two sides. Replacing a leaf contribution by $D$ uses the upper or lower
estimate in the required direction. There are only finitely many
operations, so the loss is a constant. Taking logarithms now gives
the asserted linear rows.
\end{proof}

\par\smallskip

\term{A check on the product.}
A three-vertex path embeds in the star $K_{1,2}$, whereas its rooted
square does not embed there. Injective counts on both sides of the
gluing identity would already fail in this example. Cancellation also
requires the same count on both sides. An equal symbol on two different
regularized graphs supplies no such identity.

\clearpage
\section{Which collisions are compulsory?}

\begin{proposition}[A whole forbidden core]\label{prop:collide14}
If the $2$-core of $F$ is empty then $\ex(n,F)=O_F(n)$. Suppose
instead that it consists of one connected graph $P$. For all sufficiently
large hosts as above, let $\Pi$ consist of all unordered pairs of
distinct same-shore vertices of $P$. Then
\[
 W(P/p)\le W(P)\le\sum_{q\in\Pi} W(P/q)\qquad(p\in\Pi).
\]
In particular $W(P)\lesssim ND^{|V(P)|-2}$. If identifying a set
$T$ of at least two same-shore vertices of $P$ gives a tree $A$, then
$W(A)\lesssim W(P-T)$.
\end{proposition}

\begin{proof}
An injection of the entire core extends by reversing the peeling order.
At each step at most one old neighbour is prescribed and fewer than
$f=|V(F)|$ images must be avoided. This includes starting the tree
components. For a forest, any graph with more than $fn$ edges has a
nonempty subgraph of minimum degree at least $f$, by repeatedly removing
lower degrees, proving the first assertion.

Every map of $P$ must therefore identify two positions. Opposite shores
cannot collide because $P$ is connected and the host is bipartite.
Counting the union gives the sum. Each quotient is connected with
$|V(P)|-1$ vertices, so the spanning-tree estimate gives the stated
envelope. In the tree case put $B=P-T$. For an injection of $B$ there
are at most $|T|-1$ unused images adjacent to the entire union of the
neighbourhoods of $T$. Otherwise we could embed $P$. Thus
$\operatorname{inj}(A,G)\le(|T|-1)\operatorname{inj}(B,G)$.
Both $A$ and $B$ are forests. For any fixed forest with $v$ vertices
and $r$ components, injective and ordinary counts are both comparable
with $N^rD^{v-r}$. In the greedy lower bound avoid at most $v$ images
at each choice. This proves the last assertion.
\end{proof}

For \code{pin}, the code requires $B$ to be a forest and each of its
components to contain at most one neighbour of the merged vertex.
Connectivity of $P$ gives at least one per component. The resulting
graph is indeed a tree. Neither this test nor the collision sum may be
applied solely because a pattern occurs inside $F$.

The quotient inequalities $h_{P/p}\le h_P$ hold simultaneously.
The reverse inequality holds for \emph{some} pair, since the sum has
bounded length. The program groups identical reduced rows and takes
the maximum over the remaining alternatives. If it uses the envelope
it needs no choice of pair. For several cyclic components or an oversized
core the local seed supplies only counting variables. It grants no
local exclusion. Different components could even use opposite orientations.

\clearpage
\section{Using a large forbidden graph with small flags}

Write $U,V$ for the two shores of the original $F$. Call a tuple
\emph{bad} if its common neighbourhood has size below $f=|V(F)|$.
Every injection of $V$ has some $u\in U$ whose neighbourhood image is
bad. Otherwise we can embed all of $U$ successively, avoiding at most
$f-1$ previously used images. Enlarging a bad tuple preserves badness.
These observations involve all of $F$, even when it is disconnected.

\begin{lemma}[One group of positions]\label{lem:onecover14}
Let $r=\max_{u\in U}\deg_F(u)$ and $2\le t\le r$. Then
$W(K_{r,t})\lesssim N^r$.
\end{lemma}

\begin{proof}
For each ordered $t$-tuple $Y$, including repetitions, let $S$ be its
common neighbourhood and $z=|S|$. The count is $\sum_Y z^r$. Terms
with $z<2f$ cost $O_F(N^t)$. Otherwise put $m=|V|$. There are at
least $(z/2)^m$ injections of $V$ into $S$. For each $u\in U$ fix an
ordered list of $r$ distinct slots containing its neighbourhood. Every
injection gives some bad list image. Each ordered bad image accounts for
at most $|U|z^{m-r}$ injections, so a fixed positive fraction of the
$z^r$ tuples are bad. Conversely any such tuple permits at most $(f-1)^t$
choices of $Y$. Summing and using $t\le r$ proves the bound.
\end{proof}

Partition $V$ into $V_1,V_2$. Let $a,b$ be the two maxima of
$|N_F(u)\cap V_i|$ over $u\in U$, allowing different maximizers. On
groups of $a,b$ slots place $s$ witnesses adjacent to every slot, and
two private witnesses each adjacent to all slots of its own group.
Call this bipartite graph $L$.

\begin{lemma}[Two groups of positions]\label{lem:twocover14}
If $a,b\ge2$ and $1\le s\le\min(a,b)$ then
$W(L)\lesssim N^2D^{a+b}$.
\end{lemma}

\begin{proof}
Fix the shared images $Y$ and private images $p_1,p_2$, with repetitions
allowed. Write $S_i$ for the common neighbourhood of $Y,p_i$ and
$z_i=|S_i|$. Their contribution is $z_1^az_2^b$. For $z_1<2f$ bound
the first factor by a constant and allow all $N$ choices of $p_1$.
The sum is at most a constant times
\[
        N W(K_{s+1,b})\lesssim N^2D^{s+b}\le N^2D^{a+b}.
\]
The other small-set case uses $s\le b$. Counting an overlap twice is
harmless for this upper bound.

\clearpage
For both $z_i\ge2f$, successively inject $V_i$ into $S_i$ avoiding
all occupied images in both groups. Even if $S_1=S_2$, there are at least
$(z_1/2)^{|V_1|}(z_2/2)^{|V_2|}$ choices. Extend each neighbourhood
to fixed lists of $a,b$ slots in the respective groups. At most
$|U|z_1^{|V_1|-a}z_2^{|V_2|-b}$ injections can give one specified
ordered bad pair of lists, where badness refers to the union. Therefore
a positive fraction of the slot tuples are bad.

For each bad tuple the shared images have at most $(f-1)^s$ choices.
Keep both private adjacency requirements. Dropping badness and
distinctness after removing the shared witnesses leaves a sum bounded by
\[
  (f-1)^s W(K_{1,a})W(K_{1,b})\lesssim N^2D^{a+b}.
\]
No independence of the two candidate sets has been used.
\end{proof}

\par\smallskip

\begin{center}
\begin{tikzpicture}[x=8mm,y=7mm]
\foreach \i in {0,1,2,3,4}{
  \foreach \j in {1.5,2.5}{
    \draw[muted!70] (\i,0)--(\j,2.8);
  }
}
\foreach \i in {0,1,2}{\draw[accent,thick] (\i,0)--(0,2.8);}
\foreach \i in {3,4}{\draw[warm,thick] (\i,0)--(4,2.8);}
\foreach \i in {0,1,2}{\fill[accent] (\i,0) circle(2.5pt);}
\foreach \i in {3,4}{\fill[warm] (\i,0) circle(2.5pt);}
\foreach \j in {1.5,2.5}{\fill[ink] (\j,2.8) circle(2.5pt);}
\fill[accent] (0,2.8) circle(2.5pt) node[above=2pt] {$p_1$};
\fill[warm] (4,2.8) circle(2.5pt) node[above=2pt] {$p_2$};
\node[above,ink] at (2,2.94) {$Y$};
\node[below,accent] at (1,-.1) {$a=3$};
\node[below,warm] at (3.5,-.1) {$b=2$};
\node[anchor=west,text width=63mm,align=left,font=\small] at (5.2,1.4)
{The two shared witnesses see all five slots. Removing them leaves the two coloured stars. Dropping the private edges as well would lose the useful powers of $D$.};
\end{tikzpicture}
\end{center}

\subsection{Why the collision branches cannot be intersected}

Take the bipartite incidence graph on two copies of $\mathbb F_q^2$,
with $(a,b)$ joined to $(c,d)$ when $b=ca+d$, for primes $q$. It has
$N=2q^2$ vertices and degree $q$. Two distinct vertices in the same
shore have at most one common neighbour. In particular this graph is
$K_{2,3}$-free. Choosing the ordered images of the two-point shore gives
\[
 W(K_{2,3})=Nq^3+Nq(q-1),\qquad
 W(K_{2,2})=Nq^2+Nq(q-1).
\]
For distinct images with a common neighbour there are $Nq(q-1)$ choices,
by first fixing that neighbour. Identifying a prescribed pair on the
three-point shore gives only $W(K_{2,2})$. Its fraction tends to zero.
The other shore supplies the large collision. Regularity cannot justify
imposing every alternative at once.

\clearpage
\section{Exact duality and the endpoint}

\begin{theorem}[A certificate for the independent count program]\label{thm:finiteLP14}
For the rows above, suppose every branch $i$ has a nonnegative rational
combination of its rows equal identically to $x-b_i\mathsf n$, where
$\mathsf n=1$. Put $b=\max_i b_i\ge1$. Then $\alpha(F)\le b$.
Additional rows may be used if they hold on the same host sequence,
with every relevant alternative included. If all the rows used have
uniform finite-factor versions on the hosts of
Lemma~\ref{lem:hostcounts14} and $b>1$, then
$\ex(n,F)=O_F(n^b)$ for the fixed proof.
\end{theorem}

\begin{proof}
The forest case was proved directly. For the first claim it suffices to
treat $\alpha(F)>1$. Choose the first
sequence of Lemma~\ref{lem:hostcounts14}. Choose a single convergent
subsequence for all the variables, and, when necessary, a fixed selection
of the finitely many alternatives that occur along it. The normalized
rows hold there. The indicated sum gives $x\le b_i$ with $x=\alpha(F)$.

For the second claim use the endpoint sequence of that lemma with
$\beta=b$ if the bound fails. Evaluate the same rows on \emph{unscaled}
logarithms, replacing $\mathsf n,\mathsf d,x,h_J$ respectively by
$\log N,\log D,\log(ND),\log W(J)$. A finite-factor version means
that the left side of each row is at most a fixed constant, on at least
one complete branch for each sufficiently large host. The exact same
multipliers now give
\[
                \log(ND)-b_i\log N\le O(1).
\]
There are finitely many branches, so $D/N^{b-1}$ stays bounded.
This contradicts the choice of sequence. A term known only to be
$o(\log N)$ would not give this conclusion.
\end{proof}

The elementary bounds $1\le D\le N$ hold eventually on these hosts.
In particular the
finite comparisons of this chapter suffice at any endpoint $b>1$.
For a graph containing a cycle, an upper exponent of one would contradict
the random deletion lower bound of Chapter~3 applied to that cycle.

\term{What replay checks.}
Each branch supplies one rational multiplier per row. Summing with
these multipliers leaves coefficient $1$ at $x$, $-b_i$ at
\code{n}, and zero at every other coordinate. Replay also checks every
primal inequality and the value $x=b_i$. This proves optimality for the
listed relaxation. A feasible vector need not be realized by a graph.
The largest branch optimum must be recorded, even when another branch
has a much stronger dual bound.

\clearpage
\section{Reading the certificate for a six-cycle}

For the six-cycle example write $M_j=W(C_{2j})$, with $M_1=ND$, and $m_j=\lim\log_N M_j$.
Identifying any same-shore pair of $C_6$ gives a square with one leaf.
The quotient bound and the reverse collision branch give $m_3=m_2+\delta$.
The initial program admits $(\delta,m_2,m_3)=(1,3,4)$.

The first group of accepted rows contains the one-group cover
$m_2\le2$ and the rooted product $6\delta\le m_3$. To see the latter,
glue a three-edge path at its endpoints to two isolated roots.
Its mixed count is comparable with $ND^3$. The two squares count $M_3$
and $N^2$. Thus $D^6\lesssim M_3$. The first new optimum is
$(2/5,2,12/5)$, since $6\delta\le2+\delta$ and the displayed point
satisfies all rows.

Next glue a single edge and a three-edge path at their endpoints.
The mixed graph is a square. The two self-products give a single edge
and a six-cycle. The new row
\[
      M_2^2\le M_1 M_3,\qquad 2m_2\le1+\delta+m_3
\]
has excess $4-1-2/5-12/5=1/5$ at the preceding point. At finite scale
the cancellation is particularly short,
\[
 M_3^2\lesssim D^2M_2^2\le D^2 M_1 M_3,\qquad
 D^6\lesssim M_3\lesssim ND^3.
\]
Hence $\delta\le1/3$. The final vector $(1/3,5/3,2)$ attains this
value, yielding the upper bound $4/3$ for the edge exponent.

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Stage & $\delta$ & $m_2$ & $m_3$ & $x$\\
\midrule
One reduced collision branch & $1$ & $3$ & $4$ & $2$\\
After the first four rows & $2/5$ & $2$ & $12/5$ & $7/5$\\
After the mixed product & $1/3$ & $5/3$ & $2$ & $4/3$\\
\bottomrule
\end{tabular}
\end{center}

\term{Discovery and proof.}
For an unseen coordinate the search alternates between the lower and
upper estimates of Proposition~\ref{prop:calculus14} to price candidates.
A positive excess may exclude only this trial extension. On admitting
a new coordinate, the program restores its full interval and optimizes
over all branches. The limits of seven rounds and six rows per round affect
which proofs it finds. They imply no completeness statement.
Only scalar conclusions can be compared with a separate portfolio
without a further common-host argument.

\par\smallskip
% End chapters/counts14.tex
% Begin chapters/conditional14.tex
\chapter{Conditional laws on bag trees}\label{ch:conditional14}

Consider two squares sharing the edge $au$, with rows $a,b,c$ and columns
$u,v,w$. Their incidence matrix is
\[
   \begin{pmatrix}1&1&1\\1&1&0\\1&0&1\end{pmatrix}.
\]
To sample one square after the other, which law should we put on the
shared edge? On the path with vertices $0,1,2,3$ in order, the three
successive edges extend to a square homomorphism in $2,3,2$ ways in
each fixed direction. Indeed an oriented edge $ij$ in a tree has
$\deg(i)+\deg(j)-1$ such extensions. Sampling a uniform oriented edge
would already distort the first square.

Our first two constructions preserve the exact law seen on the shared
positions. The third construction compares laws with different roots.
All three give inequalities on a single deterministic host. The random
choices used to prove them can be made in separate experiments.

\section{A common sampling argument}

Let $F$ be a fixed simple bipartite graph with at least one edge,
$f=|V(F)|$ and $C=\binom f2$. We forbid ordinary subgraphs.
Write $N=|V(G)|$, $D=2e(G)/N$ and $\Delta=\Delta(G)$ for a simple
host with an edge. All homomorphisms are labelled and may identify
nonadjacent vertices. There is no prescribed orientation of the shores.

A forest of bags $B_i\subseteq V(F)$ covers the vertices and edges of $F$.
We visit parents before children. Require that the bags containing any
given vertex form a connected subtree. Consequently
\[
 S_i=B_i\cap\bigcup_{j<i}B_j
     =B_i\cap B_{\mathrm{parent}(i)}
\]
at a nonroot, and $S_i=\varnothing$ at a root. Indeed the path to any
earlier occurrence passes through the parent. Conversely the indicated
parent condition preserves connected occurrences inductively.

Give each bag a probability law on maps into $G$ respecting its required edges.
Suppose adjacent laws have identical marginals on their ordered
intersection. Draw a root according to its law. At a child retain the
images on $S_i$ and draw all fresh images jointly according to the
conditional bag law, using fresh randomness. By induction the retained
tuple has precisely the required marginal, so the conditioning value
belongs to the support almost surely. Averaging out this tuple gives
the prescribed law on the whole child. This proves the claim for all
bags, even when some intersections are empty.

Write $X_y$ for the image of $y$. Suppose $y$ is introduced at bag $i$
after $z$ has appeared. Write $p_v(S_i)=\Prb(X_y=v\mid X_{S_i})$ in
the single-bag experiment. Given the entire earlier history,
$X_z$ is known and the probability of a collision is $p_{X_z}(S_i)$.
Hence
\begin{equation}\label{eq:condold14}
 \Prb(X_y=X_z)\ \le\ \EE\max_v p_v(S_i).
\end{equation}
We may bound the right side by exposing more information in the
single-bag experiment. If $H$ determines $X_{S_i}$, conditional
expectation and convexity give
\[
 \EE\max_v p_v(S_i)
 \le \EE\max_v\Prb(X_y=v\mid H).
\]
Neither step conditions on earlier injectivity. A uniform bound on all
pairs, including those born together, must be at least $1/C$ in an
$F$-free host, by the union bound applied to the resulting homomorphism.

\section{Rectangles with a long shore}

\begin{theorem}[Rectangular bags]\label{thm:rectangles14}
Let $k\ge2$. In the preceding forest suppose every bag has at most $k$
vertices on at least one shore of $F$, and every intersection $S_i$
has at most $k$ on each shore. Put
$W=|\operatorname{Hom}(K_{k,k},G)|$ and
$J=|\operatorname{Hom}(K_{k,k-1},G)|$.
On every $F$-free host,
\[
       W\le C J,\qquad
       \ex(N,F)\le \tfrac12 C N^{2-1/k}.
\]
\end{theorem}

\begin{proof}
For an ordered $k$-tuple $\mathbf z$ of host vertices, including possible
repetitions, let $c(\mathbf z)$ count its common neighbours. We have
$W=\sum c(\mathbf z)^k$ and $J=\sum c(\mathbf z)^{k-1}$.
Choose a short shore of each bag, adding dummy positions to reach $k$.
Draw its ordered tuple with mass $c(\mathbf z)^k/W$. Given the tuple,
draw every position of the other shore independently and uniformly
from its common neighbourhood. A tuple with no choices has zero mass.
This imposes even the missing cross edges of the bag.

Any at most $k$ positions on each shore have the marginal of a
uniform $K_{k,k}$ homomorphism. Indeed we can ignore unmarked long
positions and add further independent ones up to $k$. The mass of each
admissible full assignment becomes $c(\mathbf z)^k/(Wc(\mathbf z)^k)$.
Permutations within shores and exchange of shores preserve that law.
Thus the separator laws agree even when the short shore changes.

Two fresh positions on opposite shores cannot coincide. Two on the
same shore coincide with probability $J/W$, by conditioning in the
square marginal on the $k$ opposite images. For a fresh and an earlier
position apply~\eqref{eq:condold14}. If the fresh position is long,
reveal all $k$ short positions in addition to $X_{S_i}$. Independence
still applies even if $k$ long positions are already retained.
If the fresh position is short, mark the retained long positions and
complete them to $k$, integrating out all other long positions.
In this square marginal the short positions are conditionally independent
given the marked long ones. In either case the new image is uniform
on the common neighbourhood of an exposed opposite tuple $\mathbf Z$.
The expected maximum given only the retained images is bounded by
\[
   \EE\frac{1}{c(\mathbf Z)}
   =\frac{1}{W}\sum_{c(\mathbf z)>0} c(\mathbf z)^{k-1}=J/W.
\]
The last equality uses $k\ge2$. Summing over pairs gives $W\le CJ$.

Collapsing one shore to one vertex and applying convexity gives
$ND^k\le\sum_v\deg(v)^k\le W$. H\"older on $N^k$ tuples gives
$J^k\le N^kW^{k-1}$. Thus $0<W\le C^kN^k$, which proves the edge bound.
The edgeless case is immediate.
\end{proof}

\term{What is averaged?} On a three-vertex star with $k=2$,
$W=8$ and $J=6$. If the opposite tuple consists of the two leaves,
the conditional collision probability is $1$, exceeding $J/W$.
The expectation over the separator in~\eqref{eq:condold14} is essential.

\term{A projected row.} Write $w,j$ for the logarithmic exponents
of $W,J$ on the common host of Chapter~51 and $\delta$ for that of $D$.
The verifier uses
\[
  1+k\delta-w\le0,\qquad w-j\le0,\qquad
  kj-(k-1)w-k\le0.
\]
Weights $1,k,1$ give $k\delta\le k-1$. At $k=2$, $J$ is a tree count
and the substitution $j=1+2\delta$ is valid on the almost regular host.
For the opening matrix the archived witness uses bags
$\{a,b,u,v,w\}$ and $\{c,u,w\}$. The first completes the edge $bw$
and uses three independent long draws. The intersection is $\{u,w\}$.
This explains how order $2k=4$ suffices for the marginal of a bag with
five vertices. At $\delta=2/3$ the projected row has excess $1/3$.
\par\smallskip

\section{A walk and its reflection}

For a cycle of length $2k$, assign each vertex of $F$ a permanent position
in $\mathbb Z/(2k)$. Positions must be distinct within each bag. Every
edge must be covered with its ends at consecutive positions.
Vertices never present together may have the same position. Their
images in different samples need not agree. For each new vertex $y$
in a bag require a path of $k$ cycle edges containing the positions
of all retained vertices and omitting the position of $y$. The path
can depend on $y$.

\begin{theorem}[Cycle bags]\label{thm:cycle14}
Suppose the forest has these properties with $k\ge3$. Let $A$ be
the adjacency matrix of a bipartite $F$-free host $G$ and set
$M_j=\operatorname{tr}(A^{2j})$. Then
\[
 M_k\le C^2\Delta M_{k-1},\qquad
 \ex(N,F)=O_F(N^{1+1/k}).
\]
\end{theorem}
\begin{proof}
Give each bag the indicated marginal of a uniform $C_{2k}$ homomorphism.
Permanent positions guarantee agreement on separators. Unused positions
are integrated out. First consider two distinct positions in the full
cycle experiment. Positions at odd distance cannot collide in a bipartite
graph. At distance $2a$, with $1\le a\le k-1$, a collision at $v$ forces
two closed walks at $v$, of lengths $2a$ and $2k-2a$. With
$\mu_j(v)=(A^{2j})_{vv}$ their total count satisfies
\[
 \sum_v\mu_a(v)\mu_{k-a}(v)
    \le \sum_v\mu_1(v)\mu_{k-1}(v)\le\Delta M_{k-1}.
\]
Indeed $\mu_j(v)$ is the $j$th moment of the squared eigenvalues with
weights given by squared eigenvector coordinates at $v$. At a nonisolated
vertex it is positive and log-convex by Cauchy--Schwarz. The product
at a fixed index sum is largest at an endpoint. Isolates contribute zero.
Put $\rho=\Delta M_{k-1}/M_k$.

For a fresh $y$ and any earlier $z$, reveal the images $H$ on the
protecting path. Let $E$ be the ordered images of its endpoints.
Direct both halves from the same first endpoint. Given $E$ the two
walks are independent uniform length-$k$ walks with those endpoints,
because the set of completions is their Cartesian product. This includes
the case of equal endpoint images whenever feasible.
The position $y$ is internal to the complementary path. Let $y'$ be
the position at the same distance from the first endpoint on the
revealed path.

\begin{center}
\begin{tikzpicture}[x=1.04cm,y=.84cm,thick]
 \draw[accent] (0,0)--(1,1)--(2.4,1)--(3.8,1)--(4.8,0);
 \draw[ink] (0,0)--(1,-1)--(2.4,-1)--(3.8,-1)--(4.8,0);
 \draw[dashed,muted,thin] (1,1)--(1,-1);
 \foreach \a in {1,2.4,3.8}{
    \fill[accent] (\a,1) circle (2.6pt);
    \fill[ink] (\a,-1) circle (2.6pt);}
 \foreach \a in {0,4.8} \fill[ink] (\a,0) circle (3pt);
 \node[left] at (0,0) {$s$};
 \node[right] at (4.8,0) {$t$};
 \node[above,accent] at (1,1) {$y'$};
 \node[below,ink] at (1,-1) {$y$};
 \node[right,accent,font=\small\sffamily] at (5.55,.9) {Revealed path};
 \node[right,ink,font=\small\sffamily] at (5.55,-.9) {Fresh walk};
\end{tikzpicture}

{\small Two walks of length four from $s$ to $t$. The upper path contains
all retained positions.}
\end{center}

Write $p_v(H)=\Prb(X_y=v\mid H)$ and similarly for $E$.
Conditional independence gives $p_v(H)=p_v(E)$. Using
\eqref{eq:condold14}, the enlarged information and Cauchy--Schwarz,
\[
\begin{aligned}
 \Prb(X_y=X_z)&\le\EE\max_v p_v(H)
      \le\Big(\EE\sum_v p_v(H)^2\Big)^{1/2}\\
    &=\Big(\EE\sum_v p_v(E)^2\Big)^{1/2}
      =\Prb(X_y=X_{y'})^{1/2}\le\sqrt{\rho}.
\end{aligned}
\]
The second equality uses the two independent copies given $E$.
Pairs born together have collision probability at most
$\min(1,\rho)\le\sqrt\rho$. Thus $1\le C\sqrt\rho$.

The constant vector in the Rayleigh quotient gives $M_k\ge D^{2k}$.
H\"older applied to the squared eigenvalues gives
$M_{k-1}^{k-1}\le M_1 M_k^{k-2}$ with $M_1=ND$. Combining the finite
inequalities gives
\[
 D^{2k}\le M_k\le C^{2(k-1)}\Delta^{k-1}ND.
\]
If the claimed endpoint failed, Lemma~\ref{lem:hostcounts14} would give
bipartite hosts with $\Delta=O(D)$ and $D/N^{1/k}\to\infty$.
The display forces $D^k=O(N)$ on those hosts, a contradiction.
\end{proof}

\term{A conditional identity that fails.}
On the path $0,1,2,3$ the length-three walks from $1$ to $2$ are
$1012,1212,1232$. Their first internal position has probabilities
$1/3,2/3$ on $0,2$. The probability that two such draws agree is
$5/9$. Given the revealed walk $1012$, the probability of matching
its first internal position is only $1/3$. Equating the match
probability to the sum of squares before averaging over the revealed
walk would be incorrect.

\term{Elimination.} With $m_j$ the exponent of $M_j$, weights
$1,k-1,1$ on the respective rows
\[
 2k\delta\le m_k,\qquad m_k\le\delta+m_{k-1},\qquad
 (k-1)m_{k-1}\le 1+\delta+(k-2)m_k
\]
give $k\delta\le1$. The implementation requires $3\le k\le7$ and
$2k\le d$. For every new vertex it reconstructs the first admissible
path in cyclic order, even if different vertices need different paths.
\par\smallskip

\section{Shared labels and cuts of a tree}

Peel vertices of degree at most one from $F$ until the remainder $F_0$
has minimum degree at least two. Assume $F_0$ is nonempty and write
$U,V$ for its shores in either order. We first seek distinct images for
all vertices of $V$, called slots. Some $U$-vertices will be represented
by labels drawn during this construction. Others will be chosen only
after their entire neighbourhoods have received images.

Place a tree on $V$ and put a bag $B_v$ of labels at each slot $v$.
Each of the $L$ labels must occur on a nonempty connected subtree.
Every exceptional vertex $u$ in a subset $P\subseteq U$ has its own
distinct label, present in every neighbouring slot. Other labels and
extra incidences are allowed. For an edge $e=vw$ of the tree let
$S_e=B_v\cap B_w$ and $s_e=|S_e|$.

For each $u\in U\setminus P$, mark its $b_u$ neighbouring slots in $F_0$.
Require
\[
 T_u=\bigcap_{v\in N_{F_0}(u)}B_v,\qquad t_u=|T_u|\ge1.
\]
Choose a set $C_u$ of $b_u-1$ tree edges whose removal gives regions,
each containing exactly one mark. On either side of each cut edge there
is a mark, so connected occurrences force $T_u\subseteq S_e$ on the cut.
Define
\[
 A_u=t_u+\sum_{e\in C_u}s_e,\qquad
 q=\max\Big(\{1\}\cup\{s_e:e\text{ a tree edge}\}
              \cup\{A_u/t_u:u\in U\setminus P\}\Big).
\]
Here $q\ge2$. If some $u$ is nonexceptional then $A_u\ge b_ut_u$
and $b_u\ge2$. Otherwise take a leaf slot. Each of its at least two
neighbours in $F_0$ has a label also present at a different slot,
so the incident separator contains at least two labels.

\begin{theorem}[Shared labels]\label{thm:labels14}
A witness as above implies $\ex(n,F)=O_F(n^{2-1/q})$, with the
witness fixed.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:hostcounts14}, failure would give a sequence of
bipartite $F$-free hosts with minimum degree $D_0$, maximum degree at
most $K D_0$ for a fixed $K$, and
\[
                 D_0/N^{1-1/q}\longrightarrow\infty.
\]
In particular $D_0$ tends to infinity and is comparable with the
average degree $D$. An embedding of $F_0$ then extends greedily to
$F$ in reverse peeling order. Each added vertex has at most one already
specified neighbour and must avoid fewer than $f$ used images.

\term{Changing the root.}
Write $X_v$ for slot images and $Y_j$ for label images. For images $y$
of a set $S$ of labels let $c_S(y)$ count their common neighbours,
with $c_\varnothing=N$. Draw the root slot uniformly from $V(G)$.
At each visited slot, draw the new labels independently and uniformly
from its neighbourhood. A child slot is drawn uniformly from the common
neighbours of the labels of its incoming separator. This set contains
the parent image. Connected occurrences ensure that exactly the separator
labels are already known. We allow collisions throughout.

For a full assignment satisfying all slot-label incidences, its
probability under any rooting lies between $K^{-L}W_*$ and $W_*$, where
\[
   W_*=\frac{1}{ND_0^L}\prod_e\frac{1}{c_{S_e}(Y_{S_e})}.
\]
Indeed there is one root choice, one factor per tree edge and a
reciprocal degree for the first draw of each label. Thus changing the
root costs at most $K^L$ on every event. The same comparison holds
when running the process independently on a connected region, using
only the labels that occur there.

\term{Lower bounds at the separators.}
Reroot at an endpoint of a separator $S$ of size $s$. For a fixed $y$
the root must take one of $c_S(y)$ possible values and the specified
labels each cost at most $1/D_0$. In the original law,
\[
 \Prb(Y_S=y)\le \frac{K^L c_S(y)}{ND_0^s},\qquad
 \EE\frac1{c_S(Y_S)}\le K^L\frac{N^{s-1}}{D_0^s}.
\]
The second estimate sums over at most $N^s$ tuples of positive
common degree. With $\epsilon=(4K^L|V|)^{-1}$, let $\mathcal G$ be
the event that every tree edge satisfies
\begin{equation}\label{eq:sep52}
        c_S(Y_S)\ge\epsilon D_0^s/N^{s-1}.
\end{equation}
Markov's inequality and the union bound give $\Prb(\mathcal G)\ge3/4$.

\term{A mark inside a new region.}
Fix a nonexceptional vertex, suppress its subscript, and root the
whole tree at a mark. We may process entire regions in parent-before-child
order. Consider a child region with entry slot $v$, mark $w$ and
incoming separator $S$ of size $s$. Given the whole past, all inherited
labels in the region occur in $S$, since they must cross its incoming
edge. Let $y$ be their known tuple.

Compare the actual next region with an independent run on that region,
rooted at $v$ and conditioned on $Y_S=y$. The actual entry image is
uniform among the $c_S(y)$ possibilities. The independent conditional
entry weights are proportional to $\deg(x)^{-s}$ there. Subsequent
transitions agree, so the actual conditional law is bounded by $K^s$
times this conditioned regional law.

In the unconditioned independent run the denominator
$\Prb(Y_S=y)$ is at least $c_S(y)/(N(KD_0)^s)$. To estimate the
numerator $\Prb(X_w=x,\ Y_S=y)$, change the regional root to $w$.
This costs at most $K^L$. The mark costs $1/N$ and prescribing each
of the $s$ labels costs at most $1/D_0$ at its first draw, regardless
of whether it occurs at $w$. To see this, integrate out the last
prescribed draw first, using the same bound for every preceding history,
and iterate. Taking the ratio gives the pointwise estimate
\begin{equation}\label{eq:region52}
 \Prb(X_w=x\mid\text{entire past})\le \frac{K^{L+2s}}{c_S(y)}.
\end{equation}
Different cuts may have overlapping separators.

\term{Charging failed extensions.}
Call the marked image tuple $X$ bad if it has fewer than $f$ common
neighbours. Prescribe $X$ and $Y_T$. The root mark and the common labels
cost at most $1/(ND_0^t)$ in the rerooted process. For each subsequent
region charge~\eqref{eq:region52} on the event that its incoming
separator meets~\eqref{eq:sep52}. Crucially, that event is known
\emph{before} entering the region. More precisely, first drop all
other separator indicators from $\mathbf 1_{\mathcal G}$. Integrate
the indicator of the last prescribed mark conditional on the past,
multiply by the known incoming indicator, then bound the product by
$K^{3L}N^{s-1}/(\epsilon D_0^s)$. Repeat backwards. Conditioning on
all future separator successes at the outset would change the transition
laws.

Each bad tuple allows at most $f^t$ choices of $Y_T$, since every such
label must be adjacent to all the marks. Summing over at most $N^b$
tuples and paying the change of whole-tree root gives
\[
\begin{aligned}
 \Prb(\mathcal G,\ X\text{ bad})
 &\le K^L f^t(K^{3L}/\epsilon)^{b-1}
       \frac{N^b}{ND_0^t}
       \prod_{e\in C_u}\frac{N^{s_e-1}}{D_0^{s_e}}\\
 &= O\big(N^{A-t}/D_0^A\big).
\end{aligned}
\]
The exponent uses $b-1$ cut edges and counts a repeated separator
label once at each applicable transition.

\term{Finishing the embedding.}
A fresh label hits an older image with probability at most
$(L+|V|)/D_0$. A child slot on its incoming lower bound hits an
older image with probability at most
$(L+|V|)N^{s-1}/(\epsilon D_0^s)$, or $(L+|V|)/N$ for an empty
separator. This counts collisions between distinct components as well.
Since $s\le q$ and $A/t\le q$, all these bounds and the bad-tuple bounds
tend to zero when $D_0/N^{1-1/q}\to\infty$. The witness is fixed.
Thus with positive probability $\mathcal G$ holds, all chosen images
are distinct and no tuple is bad. Use the exceptional labels as images
of $P$, discard the auxiliary labels and assign each remaining vertex
of $U$ in turn. It has at least $f$ choices and fewer than $f$ old images
to avoid. This embeds $F_0$, a contradiction.
\end{proof}

\section{What a conditional certificate contributes}

The last argument bounds failure by a sum. On a common host the degree exponent
$\delta$ satisfies at least one inequality in the following list.
\[
  \delta\le0,\qquad
  s_e\delta\le s_e-1 \ \ (s_e>0),\qquad
  A_u\delta\le A_u-t_u \ \ (u\notin P).
\]
Otherwise all failure terms on $\mathcal G$ vanish. Each alternative
is a left half-line in the same scalar. Their union is exactly the
weakest inequality, $\delta\le1-1/q$. Imposing all of them would even
impose $\delta\le0$. The same proof on finite hosts gives
$D=O(N^{1-1/q})$ under the stated degree comparability, by choosing a
large enough fixed multiple to make the sum of failures less than $3/4$.
This distinction matters when using the finite version of the LP.

For example, take $F$ with rows $110,011,101$, with row vertices
$0,1,2$ and column slots $3,4,5$. Give the first two rows their own
labels $a,b$ and choose the path $3,4,5$ with bags
$\{a\},\{a,b\},\{a,b\}$. Row $2$ marks slots $3,5$, with common
label $a$. Cutting $45$ costs two separator labels, so $A=3$ and
$q=3$, giving $5/3$. Cutting $34$ costs one, so $A=2$. The largest
separator still has size two, and now $q=2$, giving $3/2$.
Either cut certifies its own bound. The choice of which cut to use is
a search decision.

The label order is the maximum of $s_e+2$ over transitions and
$b_u+1+|\bigcup_{e\in C_u}S_e|$ over failed neighbourhoods.
A repeated label occupies a single position in that union. This counts
local positions, whereas $A_u$ counts powers in a probability estimate.
The verifier reconstructs the peeling order, incidence sets, connectivity,
cuts, sizes, all alternatives and the weakest row. For rectangles and
cycles it checks the earlier intersections, edge coverage and local
positions before reconstructing the products. In each case the
projected row must be strictly violated at the submitted preceding
optimum. The subsequent joint LP must be checked separately if its
value is used. None of these tests relies on reproducing the search.
\par\smallskip
% End chapters/conditional14.tex
% Begin chapters/crown14.tex
\chapter{Joint extensions on a crown}\label{ch:crown14}

For the cubic graph at the end of this chapter a single new vertex
cannot be the last update on a cube. Its three neighbours would already
occupy all three adjacent positions. Introducing two adjacent vertices
together leaves each one a neighbour whose image has not been prescribed.
We explain exactly where this difference enters the probability estimate.

\section{How to read an extension}

Let $H=H_a$ have positions $L_i,R_i$ for $0\le i<a$, with
$L_iR_j$ an edge precisely when $i\ne j$. Write $m=a(a-1)$ and
assume $a\ge4$. The certificate gives one colour $i$ to every vertex
of the fixed bipartite target $F$, on its designated shore. Every target
edge has different colours at its ends. The map into $H$ may repeat a
position between bags. Within one bag it must be injective.

A bag $B$ contains a nonempty set $U$ of new vertices and a set $S$
of old vertices. Its intersection with the entire past must be $S$,
and either $S$ is empty or a single earlier bag contains it. Every
vertex is introduced and every target edge occurs in a bag. These
conditions imply that each vertex persists along any path of bags
on which it is needed. They are checked even if the search has used a
different representation during elimination.

A convenient way to find such lists is to eliminate $U$ in reverse order.
Keep its remaining neighbourhood $S$ and complete $S$ to a clique
before continuing. When the next vertex of $S$ is eliminated its bag
contains the whole of $S$, so it supplies an earlier parent in the
forward order. A fill edge records a need to keep two vertices together.
It places no adjacency demand on their images. A bag of order $b>a$
needs at least $b-a$ pairs reusing a colour across the two shores.
They form a matching of nonedges of the target. This test prunes a
search. Passing it does not supply the common colour assignment.

\begin{lemma}[Marginals of a joint draw]\label{lem:glue14}
Let $G$ be a bipartite graph with at least one edge. There is a random
homomorphism from $F$ to $G$ whose law on each bag equals the indicated
marginal of a uniform ordinary homomorphism $X:H\to G$.
\end{lemma}

\begin{proof}
Every empty intersection starts a fresh sample. At a nonempty
intersection keep the old values. With fresh randomness sample all
new positions jointly, conditional on these values in $X$. Integrate
out the positions not displayed in the bag. The parent has the
specified law by induction. Its ordered marginal on $S$ is exactly
the law needed in the child, since the same vertices have the same
positions. In particular, events of zero mass in the conditioning
distribution are never used. The law of total probability proves
the induction step. Each covered edge is consequently an edge with
probability one. No choice is conditioned on the success of earlier
injectivity tests.
\end{proof}

\section{Folds on two moving edges}
For $i\ne j$, set $A=\{L_i,R_j\}$, $B=\{L_j,R_i\}$ and
$T=V(H)\setminus(A\cup B)$. Simultaneously interchanging $i,j$
on the two shores gives an involution $\sigma$ fixing $T$.
No edge joins $A$ to $B$. Write $\rho$ for the map folding
$B$ onto $A$ by $\sigma$ and fixing the rest. The reverse fold is
$\bar\rho$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\name/\col/\first/\second in {0/A/accent/i/j,3.6/T/muted/k/k,7.2/B/warm/j/i}{
\node[font=\sffamily\bfseries,text=\col] at (\x,1.75){$\name$};
\node[circle,fill=\col,inner sep=3.6pt,label=left:{$L_{\first}$}] (l\name) at (\x,1){};
\node[circle,fill=\col,inner sep=3.6pt,label=left:{$R_{\second}$}] (r\name) at (\x,-1){};
}
\draw[accent,line width=1.3pt] (lA)--(rA);
\draw[warm,line width=1.3pt] (lB)--(rB);
\foreach \i in {A,B}{
\draw[pale,line width=.85pt] (l\i)--(rT) (r\i)--(lT);
}
\draw[muted,densely dotted] (2.47,-1.35) rectangle (4.25,1.38);
\node[align=center,font=\footnotesize\sffamily,fill=white,inner sep=2pt,text=ink] at (3.6,0) {one pair shown\\$k\notin\{i,j\}$};
\node[font=\footnotesize\sffamily,text=accent] at (0,-1.66) {both positions free};
\node[font=\footnotesize\sffamily,text=warm] at (7.2,-1.66) {old positions allowed};
\end{tikzpicture}
\end{center}

\begin{lemma}[Density under folding]\label{lem:fold14}
Let $W=\operatorname{hom}(H,G)$, $N=|V(G)|$ and $D=2e(G)/N$.
For $J\subseteq E(H)$ let $t_J$ denote its homomorphism density
on all $2a$ positions, including isolated ones. Then
\[
 t_J\le t_{E(H)}^{|J|/m},\qquad W\ge N^{2a}(D/N)^m .
\]
\end{lemma}
\begin{proof}
First sample the $2a$ images independently and uniformly. Conditional
on $T$, write $I$ for satisfaction of the constraints internal to $T$,
and $p,q$ for the probabilities of satisfying the respective remaining
constraints of the two halves. Independence gives
$t_J=\mathbb E[Ipq]$. Duplicating either side gives
\[
 t_J^2\le t_{\rho^{-1}J}t_{\bar\rho^{-1}J},\qquad
 |\rho^{-1}J|+|\bar\rho^{-1}J|=2|J|.
\]
Indeed the preimages are taken inside $E(H)$. Fixed edges occur once
on each side, and moving edges occur twice on just one side.

Fold $L_i$ onto $L_0$ successively for all $i\ne0$. Every edge now
has its other endpoint outside $R_0$. Fold $R_j$ onto $R_1$ for
$j\ge2$ without moving $L_0$. The composite maps all edges to one
edge. All densities are positive since $G$ has an edge. Maximise
$\log t_J-(|J|/m)\log t_{E(H)}$ over $J$. Both fold preimages of
any maximiser still maximise. Apply preimages of the displayed folds
in reverse order. The final set is empty or full, so the maximum
is zero. Take $J$ to consist of a single edge for the second assertion.
\end{proof}
\section{The separator need not be fixed}

A new position $y$ is \emph{protected} if it has a neighbour $z$
outside the prescribed positions $S$. The position $z$ may itself
be new or absent from the displayed bag. For the fold determined by
the edge $yz$, call $\{y,z\}$ the side $A$. Thus $S\cap A$ is empty,
but $S\cap B$ need not be empty. Let $\eta$ be the maximum probability
that two distinct positions on one shore have the same image under $X$.
Use both shores in this maximum.

\begin{lemma}[A collision across bags]\label{lem:hit14}
For a protected new position the probability that its value coincides
with any specified previously sampled vertex is at most $\sqrt\eta$.
Some entire shore collapses with probability at least
$\eta^{2^{a-2}}$.
\end{lemma}
\begin{proof}
Conditionally on $X_T$, the two halves are independent and identically
distributed under reflection. Indeed the allowed assignments form a
Cartesian product, and the uniform measure on it is a product.
Put $p_v(P)=\Pr(X_y=v\mid X_P)$. The values prescribed in $B$ cannot
alter the conditional law in $A$ once $T$ is known. Hence
\[
 p_v(S)=\mathbb E[p_v(S\cup T)\mid X_S]
       =\mathbb E[p_v(T)\mid X_S].
\]
This intermediate equality is needed because $S$ need not be contained
in $T$. In the actual construction let $Y$ be the new image and $Z$
the old image. The full past fixes $Z$, and the conditional law of $Y$
given that past is the single-bag kernel on $S$. Thus
\[
\begin{aligned}
 \Pr(Y=Z)&\le\mathbb E\max_v p_v(S)
 \le\bigl(\mathbb E\textstyle\sum_v p_v(S)^2\bigr)^{1/2}\\
 &\le\bigl(\mathbb E\textstyle\sum_v p_v(T)^2\bigr)^{1/2}
 =\Pr(X_y=X_{\sigma y})^{1/2}.
\end{aligned}
\]
The middle inequality uses conditional Jensen and the true marginal
of $S$. No independence between $Z$ and $S$ was assumed.

Start from a same-shore pair attaining $\eta$. If $P$ is the current
set of equal positions, swap one of its indices with a missing index.
At least one member of $P$ stays fixed. If $p$ is the probability of
equality on $P$ given this fixed set of the reflection, then equality
on the enlarged set has probability $\mathbb E p^2\ge(\mathbb E p)^2$.
The fixed member forces the two copies to agree on the same value.
After $a-2$ enlargements we have the assertion.
\end{proof}

\begin{theorem}[Protected joint extensions]\label{thm:guard14}
If every new position is protected in a valid list, then
\[
 \ex(N,F)=O_F\bigl(N^{2-(a-1)/(m-a)}\bigr).
\]
\end{theorem}
\begin{proof}
We may assume $F$ has an edge. Let $M=\binom{|V(F)|}{2}$.
In the same birth batch two same-shore positions collide with
probability at most $\eta$. Opposite shores cannot collide, since
the carrier is connected and the host bipartite. For different
batches use Lemma~\ref{lem:hit14}. In an $F$-free host all outcomes
have some collision, giving $1\le M\sqrt{\eta}$. Consequently at least
a proportion $M^{-2^{a-1}}$ of the homomorphisms collapse one specified
shore. These maps have at most $N\Delta^a$ choices, where $\Delta$
is the maximum degree. On the common hosts of Lemma~\ref{lem:hostcounts14},
\[
 N^{2a}(D/N)^m\le W\le M^{2^{a-1}}N\Delta^a,\qquad \Delta=O(D).
\]
This gives $D^{m-a}=O_F(N^{m-2a+1})$ and the stated estimate by the
finite-factor part of the host lemma. Equivalently, the two rows are
$m\delta+2a-m\le h_H$ and $h_H\le1+a\delta$. They use precisely
the same ordinary homomorphism count.
\end{proof}

\section{When all neighbours are prescribed}
To see where the argument can fail, take $H_4$ and the path on
$0,1,2,3$ as host. Prescribe all three neighbours of $L_0$.
Of the 70 maps, 50 identify $L_0$ and $L_1$. Every same-shore pair is
equivalent, so $\eta=5/7$. For 36 maps the three neighbours all
land at the same internal point. Then $L_0$ has two equiprobable
choices. The other 34 maps determine its image. Therefore
\[
 \mathbb E\sum_v p_v(S)^2=(36/2+34)/70=26/35>5/7.
\]
This refutes the intermediate squared-mass estimate in the absence
of protection. It does not refute the theorem under its hypotheses.

\begin{theorem}[Deletion estimate]\label{thm:deletion14}
With the bag and colour conditions alone,
$\ex(N,F)=O_F(N^{2-1/(a-1)})$.
\end{theorem}
\begin{proof}
Let $U=\operatorname{hom}(H-y,G)$, independent of the choice of $y$
by the automorphisms of the crown. Given the remaining positions of a
uniform $X$, let $c$ be the number of valid images for $y$.
Each extendible deletion map has probability $c/W$ in this marginal.
Consequently $\mathbb E[1/c]\le U/W$. The law is uniform on these $c$
values. A same-bag pair therefore collides with probability at most
$U/W$. For an old image, convexity of the maximum gives
$\max_v p_v(S)\le\mathbb E[1/c\mid X_S]$. Apply the past-conditioning
argument of Lemma~\ref{lem:hit14} to get the same bound.
Thus $W\le MU$.

Apply Lemma~\ref{lem:fold14} after removing the edges at $y$.
The new density is $NU/N^{2a}$, because the isolated position is still
sampled. The fraction of edges retained is $(a-1)/a$. It follows that
$U^a\le N^aW^{a-1}$, whence $W\le M^aN^a$. Combining with the lower
bound for $W$ proves the result. To replay the elimination, put
$u=\lim\log_N U$. Add the inequalities
\[
 m\delta+2a-m\le h_H,\qquad h_H\le u,\qquad
 au\le a+(a-1)h_H
\]
with weights $1,a,1$. The resulting inequality is
$m\delta\le m-a$.
\end{proof}

\section{A complete cubic example}
The old optimum for the independent program on \code{W022} has
$\delta=2/3$. On a cube the projected protected inequality
$8\delta\le5$ has excess $1/3$. The excess justifies spending time on
this candidate. The following data justify using the inequality.

Number the rows $0$ through $8$ and the columns $9$ through $17$.
The rows and corresponding colours, followed by the column colours,
are
\[
\begin{array}{ccc}
\mathtt{010000101}&\mathtt{100001010}&\mathtt{001110000}\\
\mathtt{010000011}&\mathtt{100010010}&\mathtt{001000101}\\
\mathtt{100100100}&\mathtt{001101000}&\mathtt{010011000}
\end{array}
\]
\[
 (1,0,1,0,1,2,3,0,0)\qquad(2,2,3,2,2,1,0,3,3).
\]
Here each parent number refers to an earlier row of the table.
\begin{center}
\begin{tabular}{rrll}
\toprule
Bag&Parent&Old vertices&New vertices\\\midrule
0&--&$\varnothing$&$2,5,6,7,11,12,14$\\
1&0&$2,5,6,14$&$8,13$\\
2&1&$5,6,8,13,14$&$16$\\
3&2&$6,13,14,16$&$4$\\
4&3&$4,6,14,16$&$1,9$\\
5&2&$5,6,8,16$&$15$\\
6&5&$5,8,15,16$&$10$\\
7&6&$5,10,15,16$&$3$\\
8&7&$3,5,10,15$&$0,17$\\\bottomrule
\end{tabular}
\end{center}
For example, in the final bag the two new positions are $L_1,R_3$.
Their edge covers the adjacency of $0$ and $17$. They protect one
another. The earlier images of $10,15$ occupy $R_2,R_0$, and those
of $3,5$ occupy $L_0,L_2$. All six positions are distinct. The
same checks on the other rows give an extension with three joint
updates. Since $m=12$ we obtain $1+\delta\le13/8$.

A single root bag cannot contain the 18 vertices. In a construction
using only singletons after that bag, the last vertex sees three old
neighbours. They must occupy distinct adjacent positions in its birth
bag. This uses all three possible guards. This is an obstruction for
the protected cube rule with singleton updates, with no conclusion
about different proofs or different carriers.
% Begin chapters/lastbag14.tex
\begin{center}
\begin{tikzpicture}[x=1cm,y=.92cm,old/.style={circle,draw=ink,fill=white,minimum size=5.9mm,inner sep=0pt},
new/.style={old,fill=accent,draw=accent,text=white},emptypos/.style={old,draw=muted,dashed}]
\foreach \i in {0,1,2,3}{
 \foreach \j in {0,1,2,3}{
 \ifnum\i=\j\else\draw[pale,line width=.65pt] (0,-\i)--(4.4,-\j);\fi
 }
 \node[anchor=east,text=muted] at (-.34,-\i){$L_{\i}$};
 \node[anchor=west,text=muted] at (4.74,-\i){$R_{\i}$};
}
\foreach \i/\j in {0/2,2/0,1/0,1/2,0/3,2/3}
  \draw[ink,thin] (0,-\i)--(4.4,-\j);
\draw[accent,line width=1.9pt](0,-1)--(4.4,-3);
\foreach \i/\textv in {0/3,2/5}\node[old] at (0,-\i){\textv};
\foreach \i/\textv in {0/15,2/10}\node[old] at (4.4,-\i){\textv};
\node[emptypos] at (0,-3){};
\node[emptypos] at (4.4,-1){};
\node[new] at (0,-1){0};
\node[new] at (4.4,-3){17};
\node[anchor=west,align=left,font=\sffamily\small,text=ink] at (6,-.3){Old vertices\\$3,5,10,15$};
\node[anchor=west,align=left,font=\sffamily\small,text=accent] at (6,-1.5){Draw together\\$0$ and $17$};
\node[anchor=west,align=left,font=\sffamily\small,text=muted] at (6,-2.7){Unused positions\\$L_3$ and $R_1$};
\end{tikzpicture}
\end{center}
The last bag of \code{W022}. Dark edges are the target edges in the
bag. The coloured edge provides both guards. The two empty circles
still take part in the sampled homomorphism.

\term{A separate check after scoring.}
Under the same carrier, same rule and global colours, four of the six
improved inputs have the minimum-degree obstruction above. For
\code{W015} with $a=5$, enumerate the possible singleton eliminations.
For each remaining set the filled graph is determined by paths with
all internal vertices already removed. There are 878 reachable sets under
the capacity and guard tests, 815 of them nonempty and small enough to
serve as a root. For each such set keep all its valid root colourings,
up to simultaneous permutation. Also extend every solution on each
admissible one-vertex deletion, testing all five colours against the
filled separator and the original edges. This recurrence is exhaustive
by restricting a solution to the vertices born before the last one.
It gives no solution for the full set. In contrast \code{W014} has a
singleton witness with the deletion rule. The checker
supplies that witness and reproduces the
finite counts. This comparison was made after the test was scored.
% End chapters/lastbag14.tex
\par\smallskip
% End chapters/crown14.tex
% Begin chapters/verdict14.tex
\chapter{From a proof file to an upper bound}\label{ch:verdict14}

A computation may output three different numbers for the same matrix.
In the archived run \code{N007} the prior search claims $13/8$.
The initial review accepts $5/3$ from that prior. The independent
counting argument gives $7/4$. The strongest supported conclusion in
that review is $5/3$. Replaying the arithmetic for $7/4$ does not
settle whether the stronger $13/8$ is true.

\section{Separate the claims}
Fix the ordered matrix throughout. Write $p$ for the prior submitted
upper exponent and $r$ for the upper exponent admitted from that prior.
If none is available put $r=+\infty$. A valid record has $p\le r$.
Let $u$ be the final independent LP upper exponent. Do not identify
two samples or host graphs across the two derivations.

\begin{proposition}[Admission of a combined claim]\label{prop:verdict14}
Suppose that the prior review supports the finite value $r$ if available
and that a complete count certificate proves $u$. Then
\[
 b_{\rm claim}=\min(p,u)\le b_{\rm review}=\min(r,u),
 \qquad \alpha(F)\le b_{\rm review}.
\]
The full submitted upper bound can be accepted on these grounds if
$b_{\rm claim}=b_{\rm review}$. If the inequality is strict, the
independent bound $u$ remains available on its own.
\end{proposition}
\begin{proof}
Monotonicity gives the first inequality. Each admitted argument bounds
the very same extremal function, so both conclusions apply and the
smaller exponent is valid. In the strict case $p<r$ and $p<u$.
Neither finite admitted bound implies $p$ by numerical comparison.
These statements require no common random variables in the two
proofs. Equality of two upper bounds supplies no lower bound.
\end{proof}

\term{Scope of the result.}
The gate reports an upper exponent. An endpoint estimate with a
constant factor requires the corresponding finite proof, for example
Theorem~\ref{thm:guard14} or the last clause of
Theorem~\ref{thm:finiteLP14}. No such conclusion is inferred from
a bare exponent returned by a different method. A prior matching
lower bound is retained only when already admitted and consistent.
The extra rules admit no new lower bounds. The proposed change of
centre in Chapter~45 remains outside the approved dependencies.

\section{Reading a certificate backwards}

\begin{enumerate}
\item Bind the graph, level and canonical digest. Replay the entire
prior certificate. In a reduction check the actual base, any removed
vertices, all path interiors, the placement of the endpoints and the
specified external theorem. For a mixed-length certificate rebuild
the heavy and light alternatives and verify the rational arithmetic.
A successful check of the last fractions alone is insufficient.
\item For discovery reconstruct the seed from the ordered matrix.
Every atom must come from an allowed count. Each product uses positive
powers. Cancel only identical factors on the same host. A proposed
cut without its construction contributes no inequality.
\item Rebuild the common rows and the alternatives. Every branch
needs its own feasible dual. Check that its sum has coefficient one
on $x$, coefficient minus the upper bound on the normalising variable
and zero on every other coordinate. A feasible primal point with the
same objective certifies optimality for that finite system.
Use the largest upper over all alternatives.
\item For the second and third formats check each conditional witness.
For the third also verify the fold, the ordered separators, colours,
guards or deletion estimate and the final elimination. The review
reconstructs the row list again, beginning with the independent seed.
No row from the prior LP is imported. A failed heuristic attempt
and a positive pricing score are both silent about validity.
\item Apply Proposition~\ref{prop:verdict14}. The older fields in a
proof file are retained so that its identity can be checked. The
new decision is a separate object. The depth schedule, the price
ordering and a choice of vertex numbering are search instructions.
They have no standing as inequalities.
\end{enumerate}

\section{Scope of the initial review}

The following inventory counts file occurrences. A graph may occur
at several stages, including both controls of a comparison.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Source&Replayed&Claim admitted&Weaker bound\\\midrule
Fixed-budget baseline&1,868&1,812&56\\
Independent discovery files&417&389&28\\
Mixed path example&1&1&0\\\midrule
Total&2,286&2,202&84\\\bottomrule
\end{tabular}
\end{center}

For the 417 discovery files the middle column concerns the combined
claim. All 417 independent LP conclusions pass on their own.
These files comprise the 234 paired historical records, 178 records
from blind comparisons, and five worked examples. The six files in
the examples group include one additional path proof. In the most
recent comparison \code{W011} timed out in both programs. There are
no proof files for that pair, and it remains a failure in the
experimental denominator of 36. Among the six improvements, the
protected cube proof for \code{W022} is given in Chapter~53.

The baseline reuses the original budgeted searches with twelve
strict replacements. At the previous policy gate 1,800 of the submitted
baseline bounds passed. The additional twelve comprise nine equal-length
subdivisions, one layered construction and two embeddings into cubes.
The latter rely explicitly on the preprint cited in Chapter~50.
The 56 other submissions still rely on earlier external inferences
outside this extension. The archived selection of Chapter~49 uses
a different selection rule and retains its original totals.

\clearpage\section{Checking the files}
Each index entry records the proof digest, ordered matrix, source, scope and retained value. Check first that the file and matrix agree with the entry. Then replay the entire submitted derivation, recording the conclusion of the independent linear program separately. A check of that program alone need not support the stronger combined claim.

For a JSON certificate saved as \code{certificate.json}, the standard verification command is
\begin{verbatim}
python3 -ISB SparseFlag-Verify.pyz certificate.json --a3
\end{verbatim}
This uses the current review policy. The historical comparison below concerns the original decisions on the archived files.
The checks verify finite deductions against the stated mathematical
premises. They do not constitute a formalisation of those premises or
a comparison with all published bounds.
\par\smallskip

% Begin chapters/refusal14.tex
\section{Reproducing the original refusal}
Consider N007, a record from the first discovery comparison.
There are two claims to test. The first uses the better of the prior and the independent linear program. The second uses the linear program alone. To distinguish the claims, keep the input matrix, both derivations and the proposed bound unchanged. Change only which conclusion the verifier is asked to check.

The archived verifier retains a weaker bound for the first claim and exits with status
3. For the second claim it returns the independent upper bound with status 0. Altering the
submitted value inside the proof gives an invalid file instead.
The distinction is visible even if a solver happens to print the
same number in two different runs.

\begin{center}
\begin{tabular}{lrr}
\toprule
Discovery records&Full claim&Independent LP\\\midrule
Earlier blind comparison&34 of 36&36 of 36\\
Second comparison, both versions&62 of 72&72 of 72\\
Third comparison, both versions&54 of 70&70 of 70\\
Historical pairs and examples&239 of 239&239 of 239\\\bottomrule
\end{tabular}
\end{center}
Here the denominator counts available proof files. The second and
third comparisons include both versions for each successful pair.
The first includes only its discovery arm.
% End chapters/refusal14.tex
% End chapters/verdict14.tex
\partline{XV\enspace Review of the remaining proofs}
% Begin chapters/diagram15.tex
\chapter{Two short lists inside an edge link}\label{ch:w020case15}

\begin{theorem}[W020]\label{thm:w020case15}
Let $F$ have the following ordered rows, with the row labels $0,\ldots,7$
followed by the column labels $8,\ldots,13$.
\[
\begin{array}{cccc}
\mathtt{100001}&\mathtt{101110}&\mathtt{101100}&\mathtt{110101}\\
\mathtt{111101}&\mathtt{010111}&\mathtt{101110}&\mathtt{011101}
\end{array}
\]
Then $\ex(n,F)=O(n^{27/16})$ for ordinary injective copies.
\end{theorem}

\begin{proof}
Delete the ends $5,11$ of an edge. Relabel the remaining vertices
from zero in increasing order. The resulting graph $H$ has rows
\[
\mathtt{10001},\ \mathtt{10110},\ \mathtt{10100},\ \mathtt{11001},\
\mathtt{11101},\ \mathtt{10110},\ \mathtt{01101}.
\]
It is connected. In particular its row $4$ meets every column except
$10$, which is joined to row $1$ sharing column $7$ with $4$.
We first prove $\ex(n,H)=O(n^{17/11})$ by checking both tests in
Theorem~\ref{mk:main}. We include the count to show how an ordinary
copy, with either orientation, suffices for the later lift.

\section{Which vertices can be put back?}

\term{The degree scale.}
For either claimed power $b$, failure gives avoiding bipartite
graphs $G_0$ on at most $N$ vertices with $\Theta(Nd)$ edges,
degrees between $d$ and $O(d)$, and $d/N^{b-1}\to\infty$.
Indeed, as in Proposition~\ref{prop:regular}, take a cut retaining
at least half the edges and maximize $M/N^b$ over its subgraphs
with $M>0$ edges on $N$ vertices. The $s$ vertices of degree above
$256M/N$ satisfy $s\le N/128$. For $s>0$ add a uniform $s$-subset
of their complement. Every incident edge appears with probability
at least $s/N$, and the induced graph has at most $M(2s/N)^b$ edges.
Removing those $s$ vertices therefore costs at most $M/4$ for both
powers. Peel vertices of degree below $d=M/(2N)$ at cost at most
$M/2$. This proves the claim. In both applications $d^2/N\to\infty$.

\term{Marking in the original host.}
Use this reduction for $H$ at $b=17/11$.
A wedge $(u,v;w)$ has distinct tips $u,v$ and a common neighbour $w$.
Write $h_0$ for the codegree of its tips in $G_0$. Mark the wedge
at level zero if $h_0<40$. At each of five rounds retain old marks
and mark a wedge if more than $h_0/8$ other common neighbours
complete a square containing a previous mark. The sum of $h_0$
over marked wedges on both shores starts at most $40^2N^2$.
A marked wedge lies in at most $h_0$ squares, and each such square
can account for at most four new marks. Thus each round increases
the sum by at most $32$ times its former value. Both the number
of final marks and the number of squares containing one are $O(N^2)$.
Call a wedge good at level $t$ if unmarked then, using $t=5$ by default.

\term{Deletion and reversal.}
Use $(u,v;*)$ for the existence of a good centre. Put
$R_1=(7,11;*)$, $R_2=(7,9;*)$. In the following table all labels belong
to $H$, and the requests are those left \emph{after} each deletion.
\[
\begin{array}{ccl}
\text{erased}&\text{current neighbours}&\text{requests}\\ \hline
0 & 7,11&R_1\\
2 & 7,9&R_1,\ R_2\\
10& 1,5&R_1,\ R_2,\ (1,5;*)\\
1 & 7,9&R_1,\ (7,9;5)\\
5 & 7,9&R_1,\ R_2
\end{array}
\]
Erasing $1$ forces $5$ to be a centre for $7,9$ because $1,5$
were requested as tips. Both required edges are already present.
This named centre supplies $R_2$. Erasing the centre itself restores
the anonymous request.

Follow the table upwards starting at level five. At each restoration
take a centre witnessing the current request on the neighbour pair,
using $5$ itself when restoring $1$. At level $t\ge1$ the pair has
$h_0\ge40$ common neighbours. At most $h_0/8$ choices produce a
level-$(t-1)$ mark in the square with this centre. Exclude also the
centre and at most eleven occupied images. A fresh choice remains,
with all four wedges good one level earlier. In particular the
restored $5$ is a valid named centre, and the square restoring $1$
provides $(1,5;7)$. All other outstanding requests persist by
nesting. This is the specific reversal of Lemma~\ref{rt:lem:reverse}.

\term{Two forbidden configurations.}
A good rectangle includes every edge and every internal wedge on
both shores, with distinct labels. The list configuration consists of
\[
 \{D,E\}\times\{X,i,j\},\qquad
 \{D,E,C\}\times\{X,j\}
\]
as good rectangles and one extra row $b_0$ with good wedges
$(X,i;b_0)$ and $(C,b_0;X)$. The return configuration consists of
the three good rectangles $\{D,E,C\}\times\{X,j_s\}$ for $s=0,1,2$,
with distinct $j_s$ different from $X$. The maps are
\[
\begin{array}{c|rrrrrrr}
\text{survivor}&3&4&6&7&8&9&11\\ \hline
\text{list}&j&X&i&C&E&b_0&D\\
\text{return}&E&D&C&X&j_1&j_2&j_0
\end{array}
\]
The three surviving rows have neighbour sets $\{7,8,11\}$,
$\{7,8,9,11\}$ and $\{8,9,11\}$. Both maps carry all ten edges
into the indicated configurations. In the list map $X$ witnesses
both $R_1$ and $R_2$, using $(C,b_0;X)$ for $R_2$. In the return map $D$
witnesses both via the pairs $X,j_0$ and $X,j_2$. We need no
wedge on two different $j_s$. By reversal either configuration
would embed $H$, even though the maps choose opposite orientations.

\section{Why both lists are short}

\term{Cleaning once.}
From $G_0$ remove any edge at which more than $K N/d$ wedges
centred at one of its endpoints are marked, with $K$ a sufficiently
large fixed constant. Each mark charges only two edges, so this costs
$O(Nd/K)$ edges. The resulting $G$ has $\Theta(Nd)$ edges and maximum
degree $O(d)$. Keep all marks defined in $G_0$. At a surviving edge
$XC$ at most $KN/d$ rows $B$ in $G$ make $(B,C;X)$ marked.

Write $h$ for codegree in $G$, $\mu=d^2/N$, and
$J=\sum h(h-1)$ over ordered distinct pairs on either shore.
This counts squares with the two pairs ordered. Summing wedges by
their centres and using convexity gives $\sum h=\Theta(Nd^2)$.
Cauchy--Schwarz and $\mu\to\infty$ give
\[
 J\gtrsim d^4,\qquad \sum h^2=J+O(Nd^2)=O(J),\qquad N^2=o(J).
\]
A failed square contains a mark. Only $O(N^2)$ squares fail.

\term{Keeping many choices at once.}
Name the shores so that at least half the squares satisfy
$h(A,B)\le h(X,i)$ for rows $A,B$ and columns $X,i$.
Write $h_i=h(X,i)$ with $X$ understood. Among the $h_i$ common
neighbours retain in $V_i$ those with at most $\delta h_i$ failed
partners over $X,i$, for a small constant $\delta>0$.
Discarded members cost $O(N^2/\delta)$ squares in all, by charging
more than $\delta h_i$ failures per omission.

Keep a column pair if $h_i\ge c\mu$ and at least $ch_i^2$ ordered
distinct pairs $A,B\in V_i$ satisfy $h(A,B)\le h_i$. Call these pairs
eligible. The two cutoffs cost at most $c^2d^4$ squares and
$c\sum h_i^2$ eligible pairs, respectively. Thus
$\sum_{\rm kept} h_i^2\gtrsim J$ for $c$ small and then
$\delta<c/8$ fixed. In each kept group $|V_i|\ge ch_i$, and at least
$ch_i/2$ rows $B$ have at least $ch_i/2$ eligible partners, by averaging.

Call a nonfailed square $X,D,E,i$ with $D,E\in V_i$ and kept $X,i$
a tip. For each $D\in V_i$ at least $|V_i|-1-\delta h_i$ rows work
as $E$. Thus there are $\gtrsim J$ tips. Each admits
$\gtrsim h_i$ other rows in $V_i$ forming nonfailed squares with
both $D,E$ over $X,i$, since at most $2+2\delta h_i$ choices are lost.

\term{Pairing.}
Group tips by $X,D,E$ with multiplicity $g$ and put $h=h(D,E)$.
There are at most $\sum h=O(Nd^2)$ groups and the sum of $h$ over
groups is at most $\sum_{D,E}h(D,E)^2=O(J)$. Dropping groups
with $g<\gamma\mu$ or $g<\gamma h$ costs $O(\gamma J)$ tips.
Drop also row pairs with more than $\gamma^2 h^2/4$ failed ordered
column pairs. Each row pair accounts for at most $h^2$ tips, so this
costs $O(N^2/\gamma^2)$. For fixed small $\gamma$ we have
\[
 \sum g\gtrsim J,\qquad P=\sum g^2,\qquad J^2\lesssim Nd^2P .
\]
Each group gives at least $g(g-1)-\gamma^2h^2/4\gtrsim g^2$
ordered distinct tips $i,j$ whose square on $D,E$ succeeds.
Take an extra row $C$ for the tip $j$ as above in $\gtrsim h_j$
ways. The successful squares certify both good rectangles in the
list test. No incidence of $C$ with $i$ is assumed.

\term{Recovering the rows.}
For fixed $X,C,i$ arising this way let $S$ consist of
$b\in V_i\setminus\{C\}$ with $(b,C;X)$ good. Every such $b$ also
gives $(X,i;b)$ good because it has a nonfailed partner.
We have $D,E\in S$ and a third member would supply $b_0$.
Consequently $S=\{D,E\}$ for every realization with these inputs.
Choose $B$ among the rows with at least $ch_i/2$ eligible partners,
excluding the at most three rows of $S\cup\{C\}$.
This leaves $\gtrsim h_i$ choices.
Count the tuples $(X,C,B,i,D,E,j)$ once each. They recover both tips
and both extra rows, giving a total $W\gtrsim \mu^2P$.

\term{Recovering the columns.}
The edge $XC$ costs $O(Nd)$ choices and $B$ costs $O(N/d)$
because $(B,C;X)$ is marked. At fixed $X,C,B$, for each possible
$i$ take all eligible partners $A$ of $B$ outside $S\cup\{C\}$,
calling this set $A_i$. We have $|A_i|\gtrsim h_i$. The union has
size $O(N/d)$ since each $(A,C;X)$ is marked, even though $S$
depends on $i$. Each $A$ occurs for at most $h(A,B)$ columns, and
$h_i\ge h(A,B)>0$ for these columns. Hence
\[
 \#\{i\}\lesssim\sum_i |A_i|/h_i
 =\sum_{A\in\bigcup_i A_i}\sum_{i:\,A\in A_i}1/h_i\lesssim N/d .
\]
Recover $D,E$ from $S$ in at most two orders. With $X,D,E,C$
fixed there are at most two possible $j$, since a third gives
the return configuration. Thus $Wd\lesssim N^3$. Combining,
\[
 d^{10}/N^3\lesssim\mu^2J^2/(Nd^2)\lesssim W\lesssim N^3/d .
\]
This contradicts $d/N^{6/11}\to\infty$. In the order
$d^4\lesssim J$, $d^2=N\mu$, $J^2\lesssim Nd^2P$,
$P\mu^2\lesssim W$, $Wd\lesssim N^3$, the normalized log
multipliers are $(2,2,1,1,1)/11$. This proves the child bound.

\section{Putting back the two ends of the edge}

Start afresh at power $27/16$ with an $F$-free host and degree
scale $d$. Write $J$ for its ordered square count. The same wedge
estimate gives $J\gtrsim d^4$. For each edge $uv$ take the bipartite
graph between $\Nbr(v)\setminus\{u\}$ and $\Nbr(u)\setminus\{v\}$.
Its order is $O(d)$, and the sum of the edge counts of these links
is $J$, since each square is counted at its four edges.

Every link avoids $H$. Indeed, connectedness puts the rows of any
copy on one side and the columns on the other. Assign $5$ to the
endpoint seeing all column images and $11$ to the one seeing all
row images. The edge $uv$ supplies their mutual incidence. Both
endpoints are outside the copy, so this would realize $F$.

A link with the most edges has $m\gtrsim J/(Nd)$ edges on $s=O(d)$
vertices. Peel degrees below $m/(2s)$, leaving at least $m/2$ edges.
Its remaining minimum degree $D$ satisfies $J\lesssim Nd^2D$.
If the remaining order is $t$, then the child bound gives
$tD/2\le\ex(t,H)\lesssim t^{17/11}$, whence $D\lesssim d^{6/11}$.
Thus $d^{16/11}\lesssim N$, contradicting the choice of host.
Each of the three log rows has multiplier $11/16$.
Only the proved bound on $\ex(t,H)$ crosses from the first count
to the second. No moments from different hosts are identified.
\end{proof}

\term{Scope of the check.}
The earlier $22/13$ step supplies no premise. The final portfolio
LP gives weight $1/16$ to the incumbent row $16x-27n\le0$ and
zero to every other row. Its conclusion therefore rests on the
specific tree just proved. The check admits only this ordered input
and archived portfolio, and makes no assertion of a matching lower bound.
\par\smallskip
% End chapters/diagram15.tex
% Begin chapters/crowns15.tex
\chapter{Sixteen crown extensions}\label{ch:crowns15}

\begin{theorem}[Archived joint draws]\label{thm:crowncases15}
For each ordered matrix $F$ in the index below, with $q$ given there and
$m=q(q-1)$, there are positive constants $c_F,C_F$ such that for all
sufficiently large $n$,
\[
 c_F n^\ell\le\ex(n,F)\le C_F n^\beta,\qquad
 \beta=2-\frac{q-1}{m-q}.
\]
In particular the upper bound holds with exponent $13/8$ on eleven
inputs and $26/15$ on five.
\end{theorem}

\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrr@{}}
\toprule
Input & Files & Size & $e(F)$ & $q$ & $t$ & $L$ & $e(J)$ & $\ell$ & $\beta$\\
\midrule
N007 & 1 & $8\times8$ & 25 & 4 & 4 & 16 & 32 & $3/2$ & $13/8$ \\
N017 & 1 & $7\times7$ & 23 & 4 & 3 & 14 & 27 & $3/2$ & $13/8$ \\
V012 & 2 & $9\times9$ & 35 & 5 & 5 & 20 & 55 & $23/15$ & $26/15$ \\
V015 & 2 & $7\times7$ & 22 & 4 & 4 & 16 & 32 & $3/2$ & $13/8$ \\
V025$^{-}$ & 2 & $8\times8$ & 26 & 4 & 5 & 18 & 37 & $3/2$ & $13/8$ \\
W006$^{-}$ & 1 & $9\times9$ & 44 & 5 & 8 & 26 & 76 & $5/3$ & $26/15$ \\
W009$^{-}$ & 1 & $7\times7$ & 26 & 4 & 7 & 22 & 47 & $38/25$ & $13/8$ \\
W012 & 1 & $7\times7$ & 23 & 4 & 4 & 16 & 32 & $3/2$ & $13/8$ \\
W013 & 1 & $8\times8$ & 32 & 4 & 5 & 18 & 37 & $48/31$ & $13/8$ \\
W018$^{-}$ & 1 & $10\times9$ & 39 & 5 & 6 & 22 & 62 & $5/3$ & $26/15$ \\
W025 & 1 & $9\times9$ & 48 & 5 & 4 & 18 & 48 & $5/3$ & $26/15$ \\
W027 & 1 & $6\times6$ & 22 & 4 & 2 & 12 & 22 & $32/21$ & $13/8$ \\
W029 & 1 & $6\times6$ & 19 & 4 & 2 & 12 & 22 & $3/2$ & $13/8$ \\
W030 & 1 & $6\times6$ & 20 & 4 & 2 & 12 & 22 & $3/2$ & $13/8$ \\
W031 & 1 & $9\times9$ & 48 & 5 & 4 & 18 & 48 & $5/3$ & $26/15$ \\
W033 & 2 & $8\times8$ & 25 & 4 & 5 & 18 & 37 & $3/2$ & $13/8$ \\
\bottomrule
\end{tabular*}
\end{center}
Starting with one crown, each of the $t$ draws adds a new copy and
two fresh labels. The union $J$ has
$L=2q+2t$ vertices and $m+(2q-3)t$ edges. A minus sign indicates that
the injection sends the target rows to the column shore of $J$.
The size is the number of rows times the number of columns of $F$.

Twenty files give sixteen distinct ordered inputs. The V inputs occur
at both \code{dev4} and \code{dev5} in round five. In round six
\code{W033} occurs at both \code{dev5} and \code{dev6}.
Each repetition has the same prior proof. Each $\ell$ comes from a specific witness. In every case the certified
upper bound here exceeds that witness exponent.

\clearpage
\section{Why a single projected row suffices}

\begin{proof}[Proof of Theorem~\ref{thm:crowncases15}]
Section~\ref{sec:targets56} gives the lower witnesses for
Theorem~\ref{thm:lower10}. For the upper bound put $\widehat i=2q-1-i$.
The crown $H_q$ has edges $i\widehat j$ for distinct $0\le i,j<q$.
Each draw in Section~\ref{sec:images56} replaces one such edge $A$.
Simultaneously swapping $i,j$ on both shores interchanges $A$ and
$B=\{j,\widehat i\}$. No edges run between them. The exterior
neighbours of $A$ form precisely the fixed set $T$ of this reflection.
This is the boundary requirement of Chapter~\ref{ch:block10}.
The child retains $T\cup B$. Both new positions protect one another
as in Chapter~\ref{ch:crown14}. Here the exact boundary allows a
direct calculation even though $B$ is retained.

Use the uniform law $X$ on ordinary homomorphisms of $H_q$ to a
bipartite $F$-free host $G$ with an edge. Given $X_T$, the two edges have
independent identical laws after reflection. The possible assignments
form a Cartesian product. Draw $A$ jointly from this conditional law
using its parent's $T$ and fresh randomness. This is also the law given
$T\cup B$. Integrating against the parent's law preserves the full bag
law. In particular the process continues after collisions.

Write $\eta$ for the largest collision probability of a distinct
same-shore pair under $X$. Given the past, let $p_v$ be the probability
that one fresh endpoint $Y$ takes value $v$. For any earlier image $Z$,
\[
 \Pr(Y=Z)^2=(\mathbb E p_Z)^2
 \le\mathbb E\sum_v p_v^2\le\eta.
\]
The sum averages to the collision probability with the reflected
endpoint, since the parent has the required marginal. For labels
born together use the single-bag law. The union is connected, so
opposite shores cannot collide. Since $F\subseteq J$, exclusion of $F$
forces a collision. Thus $1\le M\sqrt\eta$, with $M=2\binom{q+t}{2}$.

Starting from a maximising pair, interchange a member of the equal
set with a missing member of its shore. Another member stays fixed.
Conditional on the fixed positions, the probability that both copies
agree with this anchor is the square of the one-copy probability.
By Jensen, after $q-2$ additions a specified whole shore collapses
with probability at least $\eta^{2^{q-2}}\ge M^{-2^{q-1}}$.

On the endpoint hosts of Lemma~\ref{lem:hostcounts14}, put
$N=|V(G)|$, $D=2e(G)/N$. By Lemma~\ref{lem:fold14} and the bound
$N\Delta^q$ on collapsed assignments,
\[
 N^{2q}(D/N)^m\le \operatorname{hom}(H_q,G)
 \le M^{2^{q-1}}N\Delta^q=O_F(ND^q).
\]
Thus $D=O_F(N^{\beta-1})$, ruling out an unbounded endpoint ratio.
\end{proof}

\clearpage
\section{The five draws for W033}\label{sec:W033}

Read rows from the left and number the columns $8$ through $15$.
The eight rows in order are
\[
\begin{array}{cccc}
\mathtt{11000100}&\mathtt{00110010}&\mathtt{00011101}&\mathtt{01100001}\\
\mathtt{00101001}&\mathtt{10000110}&\mathtt{01010010}&\mathtt{10001001}.
\end{array}
\]
Bag zero is the cube. Each subsequent bag copies the one immediately
above it, replacing the indicated two positions. The remaining columns
of the table give the labels at the four row and four column positions.

\begin{center}
\begin{tabular}{rcrrrr@{\qquad}rrrr}
\toprule
Bag & Positions & 0&1&2&3&4&5&6&7\\
\midrule
0 & -- &0&1&2&3&4&5&6&7\\
1 & $0,4$ &8&1&2&3&9&5&6&7\\
2 & $0,5$ &10&1&2&3&9&11&6&7\\
3 & $0,6$ &12&1&2&3&9&11&13&7\\
4 & $1,4$ &12&14&2&3&15&11&13&7\\
5 & $1,5$ &12&16&2&3&15&17&13&7\\
\bottomrule
\end{tabular}
\end{center}
For example, the first draw keeps positions $1,2,5,6$ as its boundary.
Positions $3,7$ are the reflected edge and carry no constraints on
$0,4$. The new images at $8,9$ must be adjacent. They are sampled
jointly. Later replacements leave the edges of this first child in $J$.

To check the inclusion, take the following images of the rows and
columns respectively,
\[
 (3,10,2,1,14,12,8,16)\qquad(17,5,11,6,15,13,9,7).
\]
For each input row, list the first bags covering its edges in order of
increasing input column.
\[
\begin{array}{c|cccc}
\text{row}&0&1&2&3\\
\text{bags}&5,0,3&2,2,2&0,4,3,0&0,2,0\\[2pt]
\text{row}&4&5&6&7\\
\text{bags}&4,4,4&5,3,3&1,1,1&5,5,5
\end{array}
\]
For row $0$ these are the edges of label $3$ to $17,5,13$.
This checks all 25 edges using 16 distinct labels out of 18.
A single copy of the cube would have too few labels.

With $x=1+\log_N D$ and $w=\log_N\operatorname{hom}(H_4,G)$,
the two estimates give $12x-w\le16$ and
$w-4x\le -3+O_F(1/\log N)$. Adding gives the limiting row
$8x\le13$. At the starting value $5/3$ the excess is $1/3$.
The multiplier $1/8$ on this row gives the final upper exponent $13/8$.

\clearpage
\section{The ordered inputs and their lower witnesses}\label{sec:targets56}

To recover a matrix, write each integer of its middle column in
binary using exactly the column count in the index, including leading
zeros. The most significant bit is the first column. Number all row
vertices and then all column vertices consecutively, starting at zero.
For example, the first row of \code{W033} has code
$196=128+64+4$ and neighbours $8,9,13$.

\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Input & Row codes & Witness\\
\midrule
N007 & $164,90,133,11,112,100,82,137$ & $C(0,8,2,13)$ \\
N017 & $81,13,112,74,102,27,44$ & $C(0,7,2,9)$ \\
V012 & $171,388,267,232,82,118,368,358,20$ & $A(16,31)$ \\
V015 & $104,11,84,73,51,38,21$ & $C(0,7,3,10)$ \\
V025 & $165,73,52,131,169,7,82,88$ & $C(0,10,2,13)$ \\
W006 & $267,300,509,483,398,171,118,384,342$ & $K(1,2,4\mid 9,14,15)$ \\
W009 & $67,13,27,90,105,101,60$ & $A(14,26)$ \\
W012 & $50,45,69,35,25,92,82$ & $C(0,8,3,12)$ \\
W013 & $19,157,227,172,56,208,178,117$ & $A(16,32)$ \\
W018 & $457,168,306,265,75,344,392,192,61,111$ & $K(0,4,9\mid 12,15,18)$ \\
W025 & $127,494,306,279,500,150,475,325,284$ & $K(0,1,4\mid 11,12,15)$ \\
W027 & $57,26,46,37,15,51$ & $A(12,22)$ \\
W029 & $57,21,49,14,42,7$ & $C(0,7,1,11)$ \\
W030 & $46,50,25,41,53,22$ & $C(0,6,1,10)$ \\
W031 & $198,150,78,509,431,195,278,119,506$ & $K(0,1,4\mid 10,15,16)$ \\
W033 & $196,50,29,97,41,134,82,137$ & $C(0,8,5,13)$ \\
\bottomrule
\end{tabular*}
\end{center}

The four entries of $C$ form a four-cycle in the order given. The two
triples in $K$ give all nine edges of a $K_{3,3}$. These supply lower
exponents $3/2$ and $5/3$ respectively. Each $A(v,e)$ gives the
alteration exponent $2-(v-2)/(e-1)$ on an indicated subgraph.
For \code{V012} omit vertices $8,17$ and retain all other vertices
and their induced edges. In the other three cases take the whole input.

\term{Use of the original LP.}
With $w=\log_N\operatorname{hom}(H_q,G)$, the two limiting rows in
coordinates $(x,w,1)$ are $(m,-1,2q-2m)$ and $(-q,1,q-1)$.
Both choices of collapsed shore give these same rows. Weights
$1/(m-q)$ on each eliminate $w$. In the final portfolio LP only the
row $(m-q)x\le 2m-3q+1$ has nonzero dual weight, again $1/(m-q)$.
Thus the earlier incumbent, the trace constraints and the independent
counting proof contribute no hypothesis to this projection. This
direct argument supplies the previously missing prior bound in
Proposition~\ref{prop:verdict14}.

\clearpage
\section{Schedules and injections}\label{sec:images56}

Entry $p(i,j)$ copies bag $p$ and replaces positions $i,j$.
Bag zero is the identity. Draw $s$, starting at one, assigns
$2q+2s-2,2q+2s-1$ in that order. The second line gives the images
of the target rows and columns. In a bag, positions $i<q\le j$
are adjacent exactly when $i+j\ne 2q-1$.

\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}ll@{}}
\toprule
Input & Draws and injection\\
\midrule
N007 & $0(0,4)\ 1(1,5)\ 2(0,4)\ 3(1,5)$ \\
& $12,1,3,0,10,14,2,8\mid 11,7,13,9,5,15,4,6$ \\[2pt]
N017 & $0(0,5)\ 0(1,4)\ 0(1,5)$ \\
& $1,10,8,12,0,3,2\mid 4,6,9,7,11,13,5$ \\[2pt]
V012 & $0(0,5)\ 0(0,8)\ 1(1,7)\ 1(2,6)\ 2(3,5)$ \\
& $1,4,18,16,0,10,2,3,14\mid 13,17,8,11,6,9,15,7,19$ \\[2pt]
V015 & $0(0,4)\ 1(0,5)\ 2(0,6)\ 3(1,4)$ \\
& $3,14,8,1,12,2,10\mid 5,13,9,7,6,15,11$ \\[2pt]
V025 & $0(0,4)\ 1(1,5)\ 2(0,4)\ 3(1,5)\ 4(0,4)$ \\
& $5,15,4,11,6,7,13,17\mid 8,14,0,2,16,1,10,3$ \\[2pt]
W006 & $0(0,5)\ 1(0,8)\ 2(1,7)\ 3(2,6)\ 4(3,5)\ 5(3,9)\ 6(4,8)\ 7(0,6)$ \\
& $25,21,15,19,17,23,13,6,9\mid 14,12,18,20,3,22,4,16,24$ \\[2pt]
W009 & $0(0,4)\ 1(0,5)\ 2(0,6)\ 3(1,4)\ 4(1,5)\ 5(1,7)\ 6(2,4)$ \\
& $21,11,13,19,17,15,7\mid 18,16,2,3,14,20,12$ \\[2pt]
W012 & $0(0,4)\ 0(0,5)\ 1(1,4)\ 2(1,5)$ \\
& $10,8,12,3,1,2,14\mid 7,6,4,9,13,15,5$ \\[2pt]
W013 & $0(0,4)\ 1(0,6)\ 1(1,4)\ 2(2,4)\ 2(2,6)$ \\
& $14,2,10,8,12,16,1,3\mid 9,17,5,7,13,6,15,11$ \\[2pt]
W018 & $0(0,5)\ 0(0,8)\ 1(1,7)\ 1(2,6)\ 2(3,9)\ 3(0,6)$ \\
& $7,13,11,17,15,9,19,5,6,8\mid 1,18,3,2,14,4,0,20,10$ \\[2pt]
W025 & $0(0,6)\ 0(1,6)\ 0(2,5)\ 0(2,6)$ \\
& $0,4,12,3,2,10,1,14,16\mid 9,11,6,13,5,17,8,7,15$ \\[2pt]
W027 & $0(0,5)\ 0(1,4)$ \\
& $0,10,1,8,3,2\mid 4,11,5,9,7,6$ \\[2pt]
W029 & $0(0,5)\ 0(1,4)$ \\
& $0,8,2,3,10,1\mid 11,6,5,9,7,4$ \\[2pt]
W030 & $0(0,5)\ 0(1,4)$ \\
& $0,2,3,8,1,10\mid 4,7,6,5,11,9$ \\[2pt]
W031 & $0(0,5)\ 1(0,7)\ 1(0,8)\ 2(1,9)$ \\
& $10,12,14,3,2,0,16,1,4\mid 17,8,7,9,13,15,11,6,5$ \\[2pt]
W033 & $0(0,4)\ 1(0,5)\ 2(0,6)\ 3(1,4)\ 4(1,5)$ \\
& $3,10,2,1,14,12,8,16\mid 17,5,11,6,15,13,9,7$ \\[2pt]
\bottomrule
\end{tabular}
\end{center}
For each target edge, locate its two image labels in a common bag and
test the position sum there. Across the sixteen matrices the checker
records a first such bag for each of 477 edges, reconstructs 70 draws
and verifies 232 anchored pair expansions.

\par\smallskip
% End chapters/crowns15.tex
% Begin chapters/residual15.tex
\chapter{Three cube schedules and two linear programs}\label{ch:residual15}

\begin{theorem}\label{thm:residual15}
The ordered inputs V013, W002 and W035 satisfy $\ex(n,F)=O(n^{5/3})$.
For V020 and V029 the estimate is $O(n^{4/3})$.
\end{theorem}

\section{Retaining a uniform cube law}
\begin{proof}[Proof for the first three inputs]
Take a bipartite cut with at least half the host edges and pad each shore
to $n$. Write $e$ for its edge count, assumed positive. Number the
positions of the cube $0,\ldots,7$, with $i$ adjacent to $4+j$ exactly
when $0\le i,j<4$ and $i\ne j$. The following schedules use zero-based
target labels, with rows preceding columns. The initial mark lists the
images of the eight positions in order. Each pair of parentheses
specifies one joint draw.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Input & Initial mark & Fresh labels\\\midrule
V013 & $0,5,2,4,11,7,10,9$ & $(3),(6),(8),(1)$\\
W002 & $0,7,1,5,12,8,13,9$ & $(2,10),(3,14),(4,11),(6,15)$\\
W035 & $0,5,1,7,13,8,15,9$ & $(2,12),(3,14),(4,10),(6,11)$\\
\bottomrule
\end{tabular}
\end{center}

A mark below is recovered from its parent by permuting the four
indices simultaneously on both sides, then inserting the fresh labels
at the specified positions. In the table $j/\pi/I$ means parent $j$,
permutation in image order $\pi$, and positions $I$ in order of
insertion. Number marks consecutively from zero, left to right, then
down each column. All parent numbers refer to earlier draws.

\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule
Step & V013 & W002 & W035\\\midrule
1 & $0/2103/2$ & $0/0123/17,\,0/0321/17$ & $0/0123/17,\,0/0321/17$\\
2 & $1/0321/5$ & $0/0123/34,\,0/2103/27$ & $0/0123/24,\,0/2103/24$\\
3 & $2/0123/4,\,1/0123/4$ & $0/0123/24,\,0/2103/24$ & $3/0123/34,\,3/2103/27$\\
4 & $3/3102/0$ & $4/0123/16,\,4/0231/17$ & $3/0123/16,\,3/0312/36$\\
\bottomrule
\end{tabular}
\end{center}

For example, the first W002 draw inserts a row and a column and
requires the edges $(0,10),(1,10),(2,10),(2,12),(2,13)$.
Both new marks require exactly these five new edges. At every step,
substitution in the table gives all the edges between the fresh labels
and the old ones and within the fresh set, with no extra requirement
on old labels. Their union with the initial cube has respectively
$24,32,32$ edges and equals the given input. Sample uniformly among
completions, even after a collision. Lemma~\ref{sf42:complete} gives
each mark the uniform homomorphism law of the cube.

\clearpage
Write $W$ for the side-preserving cube count and $U_i$ for its deletion
count at position $i$. Charge every fresh label to its position in the
first mark of its draw. Each coefficient below counts earlier labels
on the same shore, including those outside that mark.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Input & $c_0$ & $c_1$ & $c_2$ & $c_3$ & $c_4$ & $c_5$ & $c_6$ & $c_7$ & $C$\\\midrule
V013 & 5&1&6&3&5&5&2&3&30\\
W002 & 0&12&8&8&11&1&9&7&56\\
W035 & 0&12&7&9&11&1&9&7&56\\
\bottomrule
\end{tabular}
\end{center}
If the host avoids the target, Theorem~\ref{sf42:loss} gives
$W\le\sum_i c_iU_i\le C\max_i U_i$. We can check the density comparison
without appealing to any general conjecture on cube counts. Apply the
following maps in order to the current set of edges, writing the images
of all eight positions as a word.
\[
 02234557,\quad03234565,\quad11234467,\quad02234557,\quad01334566 .
\]
In each word the moved positions and their images are disjoint sets with no edge
between them. Interchanging the sets by
the indicated pairs preserves the cube. The composite sends every edge to
$(3,4)$. Lemma~\ref{sf42:fold} applied to one edge and to the nine edges
left after a deletion gives
\[
  (e/n^2)^{12}\le W/n^8,\qquad U_i/n^7\le (W/n^8)^{3/4}.
\]
Thus $e^{12}\le n^{16} W$ and $W^{1/4}\le Cn$. This gives
$e\le C^{1/3}n^{5/3}$. In the submitted LP the multipliers are
$1/12,1/3,1/36$ for the single edge, the collision loss and the
twelfth power of the deletion comparison.
\end{proof}

\section{V020 and one complete centre}
\begin{proof}[Proof for V020]
Suppress the columns. In column order the eight edges on the rows are
\[
 25,\ 04,\ 03,\ 23,\ 15,\ 24,\ 45,\ 01 .
\]
The cover $\{0,2,5\}$ contains just the marked edge $25$.
The other vertices $1,3,4$ meet the cover in $\{0,5\},\{0,2\}$
and $\{0,2,5\}$ respectively. Only $4$ is complete to the cover.
These are precisely the hypotheses of Proposition~\ref{prop:spokes10}
with $h=3$. For the weighted count $W$ there, the lower and upper
bounds are $ND^5\lesssim W\lesssim N^2D^2$ on the selected graph,
when $D^3/N$ is large. Dropping a marked root cancels the reciprocal
path weight. Dropping the other root uses $O(ND^2)$ marked paths,
$O(D)$ deficient centres and $O(D^2)$ choices of a missing leg with
weight $O(N/D^3)$. This proves $D^3=O(N)$ in either range.
In the final dual the private variable $w$ cancels by
\[
 (x-n-d)+\tfrac13(n+5d-w)+\tfrac13(w-2n-2d)=x-\tfrac43n .
\]
The square row has multiplier zero. Neither the change of centre in
Chapter~45 nor an identification of counts on different hosts is needed.
\end{proof}

\section{V029 and two uses of the same fourth moment}
\begin{proof}[Proof for V029]
Start with the square on $\{16,17\}$ and $\{9,10\}$.
Attach $11,\ldots,15$ to both $16,17$. Attach the nine rows
$0,\ldots,8$ in order, using the following pairs of columns.
\[
\begin{gathered}
 (11,14),\ (10,15),\ (10,12),\ (9,13),\ (9,15),\\
 (13,14),\ (10,11),\ (12,14),\ (11,13).
\end{gathered}
\]
Each pair has the two original common neighbours. The newly added
edges recover all 18 target edges. For a second schedule start at the
path $(0,1,2,3,4,5)$ in a separate label space and alternate replacements
of positions $(1,2)$ and $(3,4)$, for seven draws. Use labels $6,7$
on the first draw, then consecutive pairs through $18,19$. The union
of the paths has 26 edges. An injection in target label order is
\[
 (13,2,7,19,0,15,4,11,17,18,3,5,8,16,12,1).
\]
For instance the image of row $0$ is $13$, with neighbours $5,12$
coming from the draw of $12,13$. The same substitution in all nine
pairs checks coverage.

Use one bipartite cut and one minimum-degree pruning as in
Chapter~\ref{ch:square10}. On this graph put $T_4=\tfrac12\operatorname{tr}(S^4)$.
Theorem~\ref{thm:square10} gives $D^2T_4\lesssim N$ and the path part
of Theorem~\ref{thm:bridge10} gives $e\lesssim NT_4$.
Since $ND\le e$, we have $D^3\lesssim N$. The exact dual is
\[
 \tfrac23(x-n-d)+\tfrac13(2d+t_2-n)+\tfrac13(x-n-t_2)=x-\tfrac43n .
\]
Only the two finite schedules and the density row have positive weight.
\end{proof}
\par\smallskip
% End chapters/residual15.tex
% Begin chapters/external15.tex
\chapter{Fifty-six cited upper bounds}\label{ch:external15}

For \code{B032} and \code{B048}, the trace argument in the inverse
search gives $10/7$. Both graphs fit inside the same 34-vertex
honeycomb graph. This inclusion proves $4/3$ by a cited theorem. The
distinction matters when measuring what the search discovered on its own.

\begin{theorem}[Cited bounds for the fixed baseline]\label{thm:external15}
For the 56 ordered inputs below, with $F$ the indicated input and
$(b,a)$ read from its row,
\[
                 \ex(n,F)=O_F\bigl(n^b(\log n)^a\bigr).
\]
Each conclusion uses the cited theorem for the graph in the first
column. All copies are ordinary subgraphs.
\end{theorem}

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\noindent\begin{tabularx}{\linewidth}{@{}lrr>{\raggedright\arraybackslash\ttfamily}X@{}}
\toprule
Graph & $(b,a)$ & Count & \textnormal{Ordered inputs}\\\midrule
$H_{5,6}$ & $(4/3,0)$ & 12 &
R05-C01 R06-C01 R07-B09 R07-C06 R08-C07 R10-A01 R11-A02 R11-C01 R12-A01 R13-C08 H014 H030\\
$H_{5,8}$ & $(4/3,0)$ & 12 &
R08-A07 R12-C01 B032 B047 B048 B049 B052 H052 J005 J034 J060 K024\\
$H_{7,6}$ & $(4/3,0)$ & 1 & J057\\
$P_{6,4}$ & $(3/2,0)$ & 1 & R07-B06\\
$P_{6,5}$ & $(3/2,0)$ & 1 & R07-A05\\
$P_{7,4}$ & $(3/2,0)$ & 2 & R10-C02 R13-C02\\
$C_8\mathbin{\Box} K_2$ & $(3/2,0)$ & 1 & R10-A08\\
$T\mathbin{\Box} P_4$ & $(3/2,0)$ & 4 & R09-C01 H012 H015 J014\\
$\theta_{3,5}[2]$ & $(5/3,0)$ & 1 & R14-A04\\\midrule
$C_{12}[2]$ & $(23/14,12/7)$ & 9 &
B046 B057 H042 H043 H054 J009 J016 J071 K067\\
$C_{14}[2]$ & $(13/8,7/4)$ & 4 & R11-C10 B005 H046 H071\\
$C_{16}[2]$ & $(29/18,16/9)$ & 8 &
R07-B01 R10-A09 R12-C03 R13-C09 B012 H050 J025 J031\\
\bottomrule
\end{tabularx}
\endgroup

\section{What an exponent means here}
The last 21 inputs have $a>0$. Taking logarithms and dividing by
$\log n$ gives a contribution $a\log\log n/\log n\to0$, so the
limsup exponent is at most $b$. An estimate $O_F(n^b)$ would be
stronger. In particular, an application requiring a pure power at
the endpoint cannot use those 21 conclusions as such. The other
35 estimates hold with a constant factor at the displayed power.
None of the 56 receipts asserts a matching lower bound.

\clearpage
\section{The six theorem applications}

\begin{proof}[Proof of Theorem~\ref{thm:external15}]
Let $K$ be the graph after the path compressions described below, and
$D$ the graph in the first column. An injection $K\hookrightarrow D$
taking every edge to an edge implies $\ex(n,K)\le\ex(n,D)$, since a
$K$-free graph must be $D$-free. We detail the definitions used to
check the maps against the literature. The quoted upper bounds are
the mathematical inputs. We verify their applicability and each
reduction, taking the proofs of the cited results as given.

\term{Honeycombs, cylinders and one prism.}
We use Gao, Janzer, Liu and Xu, \emph{Extremal number of graphs
from geometric shapes}, \href{https://arxiv.org/abs/2303.13380v3}{arXiv:2303.13380v3}.
For $H_{k,\ell}$ start with a $k$ by $\ell$ array. Join consecutive
columns within a row without wrapping. Add a vertical edge from
$(i,j)$ to $(i+1,j)$ exactly when $i<k$ and $i\equiv j\bmod 2$,
numbering both coordinates from one. Merge the even columns of
the first row into one vertex and the odd columns of the last row
into another. Remove duplicate edges. This gives
$(k-1)\ell+2$ vertices. In each case $k$ is odd and all
widths are even, so Theorem~1.2 gives $4/3$.

For $P_{k,\ell}$ keep all $k\ell$ vertices distinct and take columns
modulo $\ell$. Each $(i,j)$ with $i<k$ has two forward neighbours,
$(i+1,j)$ and $(i+1,j+(-1)^i)$. On an odd row the shift is $-1$,
as in the paper after changing the summation index. Both dimensions
are at least two, and Theorem~1.4 gives $3/2$. The prism has two
disjoint eight-cycles joined at corresponding vertices. Its half-length
is four, the threshold in Theorem~1.1. This application gives no
bound for a six-prism.

\term{Tree times a path.}
Use the tree on $0,\ldots,6$ with edges $01,12,13,34,35,56$ and
the path on four vertices. The first graph is connected with six
edges. Both factors have an edge. Requiring exactly one coordinate
to move along an edge gives the Cartesian product, so Theorem~1.2 of
Bradač, Janzer, Sudakov and Tomon, \emph{The Turán number of the grid},
\href{https://arxiv.org/abs/2203.05485v1}{arXiv:2203.05485v1}, gives $3/2$.

\term{Two kinds of blow-up.}
The notation $D[2]$ replaces every vertex by two independent vertices
and each edge by a $K_{2,2}$. In $\theta_{3,5}$ five three-edge paths
share their two ends and have ten distinct interior vertices. Doubling
the ends as well gives 24 vertices. Theorem~1.4 of Janzer, Methuku
and Nagy, \emph{On the Turán number of the blow-up of the hexagon},
\href{https://arxiv.org/abs/2006.05897v2}{arXiv:2006.05897v2}, gives $5/3$.
For $C_{2k}[2]$ use Theorem~1.15 of Janzer, \emph{Rainbow Turán
number of even cycles, repeated patterns and blow-ups of cycles},
\href{https://arxiv.org/abs/2006.01062v3}{arXiv:2006.01062v3}. The
ordinary single-cycle estimate at $r=2$ gives
\[
 (b,a)=\left(2-\frac1r+\frac1{k+r-1},\frac{4k}{r(k+r-1)}\right)
       =\left(\frac32+\frac1{k+1},\frac{2k}{k+1}\right)
\]
for $k=6,7,8$. These 21 injections have no path compressions.

\clearpage
\term{Reversing the compressions.}
In 45 files $F=K$. For each path in the other eleven files check
distinct vertices and the exact two neighbours of every interior
vertex in the current graph. Delete the interior and join the ends,
retaining an existing edge. We list all fourteen lengths in edges,
in compression order.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Lengths & Inputs\\\midrule
$7$ & \code{R07-B06 R07-B09 R11-A02 R11-C01 R12-A01 H030}\\
$5$ & \code{R08-C07 H014}\\
$5,7$ & \code{R08-A07}\\
$11,5$ & \code{R10-A08}\\
$3,3$ & \code{J014}\\\bottomrule
\end{tabular}
\end{center}
Every length $l$ is odd and gives $1+2/(l+1)\le b$ in its own row.
Every application here starts with $a=0$. Reverse the list by
Proposition~\ref{prop:ear14} to obtain the claimed bound for $F$.

\term{Finite verification.}
Number rows from zero and then columns starting at the number of rows.
For each surviving label the certificate gives an integer in the first
column graph. Decode these integers into the coordinates just described.
Check distinct images on the entire surviving vertex set and test
each adjacency by its coordinate rule. The independent check across
the 56 files accounts for 1,518 surviving vertices and 2,220 required
edges, counted with multiplicity across files. It also recomputes both
powers, including all logarithmic losses, from the cited hypotheses.
This completes the reductions.
\end{proof}

\section{Two inclusions that can be read off the same graph}

\begin{center}
\begin{tikzpicture}[x=1.24cm,y=.86cm,
    pt/.style={circle,fill=white,draw=ink,line width=.5pt,inner sep=0pt,
       minimum size=5.5mm,font=\sffamily\scriptsize}]
\foreach \id/\xx/\yy in {0/1/4,1/4/5,2/3/4,3/5/4,4/7/4,
    5/1/3,9/2/3,6/3/3,10/4/3,7/5/3,11/6/3,8/7/3,12/8/3,
    17/1/2,13/2/2,18/3/2,14/4/2,19/5/2,15/6/2,20/7/2,16/8/2,
    21/1/1,25/2/1,22/3/1,26/4/1,23/5/1,27/6/1,24/7/1,28/8/1,
    29/2/0,30/4/0,31/6/0,32/8/0,33/5/-1}
    \coordinate (v\id) at (\xx,\yy);
\foreach \p in {0,2,3,4} \draw[ink] (v1)--(v\p);
\foreach \p in {29,30,31,32} \draw[ink] (v33)--(v\p);
\draw[ink] (v5)--(v12) (v17)--(v16) (v21)--(v28);
\foreach \p/\q in {0/5,2/6,3/7,4/8,9/13,10/14,11/15,12/16,
                     17/21,18/22,19/23,20/24,25/29,26/30,27/31,28/32}
    \draw[ink] (v\p)--(v\q);
\foreach \p in {0,...,33} \node[pt] at (v\p) {\p};
\foreach \p in {17,21} \node[pt,fill=accent,draw=accent,text=white] at (v\p) {\p};
\foreach \p in {12,16,28,32} \node[pt,fill=warm,draw=warm,text=white] at (v\p) {\p};
\end{tikzpicture}
\end{center}
In $H_{5,8}$ delete \textcolor{accent}{\textbf{17 and 21}} to obtain
\code{B032} with 42 edges. Start again and delete
\textcolor{warm}{\textbf{12, 16, 28 and 32}} to obtain \code{B048}
with 39 edges. In both cases the recorded map is onto the remaining
vertices and hits every remaining edge.
\par\smallskip
% End chapters/external15.tex
% Begin chapters/cases15.tex
\chapter{What changed in the register?}\label{ch:cases15}

Of the 84 entries that retained a weaker bound in Chapter~54,
28 used an earlier proof that was stronger than the independent LP.
The other 56 used published or preprint theorems. We separate the
two groups, since an improvement in the register can come from
verifying a citation even when the search has not produced a new inequality.

\begin{proposition}\label{prop:cases15}
For each of the 28 discovery entries in the first group,
the prior proof alone establishes the submitted upper exponent.
All 417 independent LP conclusions stand unchanged.
\end{proposition}
\begin{proof}
Use $p,r,u$ as in Proposition~\ref{prop:verdict14}. The submitted
value is $p<u$ for all 28 entries. The next table groups them by
the actual proof used. We identify repetitions by the complete
prior document and ordered input, not merely the numerical value.
\begin{center}
\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Proof & Files & Inputs & $p$ & Justification\\\midrule
Edge link & 2 & 1 & $27/16$ & Theorem~\ref{thm:w020case15}\\
Four pairs in the crown & 14 & 11 & $13/8$ & Theorem~\ref{thm:crowncases15}\\
Five pairs in the crown & 6 & 5 & $26/15$ & Theorem~\ref{thm:crowncases15}\\
Cube marginals & 4 & 3 & $5/3$ & Theorem~\ref{thm:residual15}\\
Marked subdivision & 1 & 1 & $4/3$ & Theorem~\ref{thm:residual15}\\
Square and bridge & 1 & 1 & $4/3$ & Theorem~\ref{thm:residual15}\\\midrule
Total & 28 & 22 &&\\\bottomrule
\end{tabular}
\end{center}
The preceding three chapters establish $r=p$ for the submitted
priors. Hence $\min(r,u)=p$. This compares two final conclusions.
It uses no joint choice of their hosts or auxiliary random variables.
The independent LP uses exactly the earlier rows.
\end{proof}

\term{Example.}
For N007, $p=13/8$, the original $r$ was $5/3$ and $u=7/4$.
The five-eighths power of the degree scale now follows from the
four-pair crown argument. The independent LP still gives $7/4$.
The original claim, the initial review and the new review can all
be recovered from the same unchanged file.

\clearpage
\section{Scope and reproduction}

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Submission & Files & Initial review & Final review\\\midrule
Fixed-budget baseline & 1,868 & 1,812 & 1,868\\
Discovery, full conclusion & 417 & 389 & 417\\
Mixed path example & 1 & 1 & 1\\\midrule
Total & 2,286 & 2,202 & 2,286\\\bottomrule
\end{tabular}
\end{center}

\term{Records and graph classes.}
The 2,286 records have 2,236 distinct document digests. The 84 changes affect 78 classes. In 16 other files an independent proof matches or improves on the earlier bound. W011 timed out without a certificate in either run.

The index records equality explicitly in 690 entries. The Atlas groups matrices up to row and column permutations and transposition, keeping one representative with the best upper bound per class. Of the 1,845 representatives, 625 record equality directly and 238 more match an independently checked lower bound. Thus 863 classes have a determined exponent.

\term{Exponents and endpoints.}
Theorem~\ref{thm:external15} supplies the other 56 upper bounds
conditional only on the cited literature as mathematical input.
Thirty-five of them are pure-power estimates. For the remaining
21, retain the power of $\log n$ when stating an endpoint estimate.
The index records it separately. In particular the admission of all
entries concerns upper exponents. It establishes neither publication
priority nor the completeness of the search. No result uses the
proposed change of centre in Chapter~45.

\term{Comparing reviews.}
For N007 the proof file is unchanged. The earlier review retained the weaker upper bound from Chapter~54. The argument in this part justifies the stronger prior on that same input. For W020 the relevant step is the edge-link estimate of Theorem~\ref{thm:w020case15}. To compare the records, first identify the ordered input and the certificate, then check the statement used for the selected construction.

The independent case check binds the whole prior, the ordered
matrix, the search order, the selected construction and its upper
exponent. An unlisted portfolio does not inherit an admission
by reusing the input name. A changed file
must pass the complete replay before the register is consulted.

\par\smallskip
% End chapters/cases15.tex
\clearpage\renewcommand{\blocktitle}{Guide}
\markboth{A guide to the proofs}{}\reviewguide
\section*{From the target to the final exponent}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr@{}}
Restoring paths of different lengths & \pageref{thm:path14}\\
A single host for every counting inequality & \pageref{lem:hostcounts14}\\
What a dual proves in the presence of collisions & \pageref{thm:finiteLP14}\\
An even cycle and a shared set of labels & \pageref{thm:cycle14}, \pageref{thm:labels14}\\
Why the old positions need not be fixed & \pageref{lem:hit14}\\
Keeping a guard or counting deletions & \pageref{thm:guard14}, \pageref{thm:deletion14}\\
Separating a candidate from an admitted upper bound & \pageref{prop:verdict14}
\end{tabular*}

\backmatter
\end{document}